%% file: manuscript.tex
\documentclass[11pt,a4paper,oneside]{report}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=22mm,top=24mm,bottom=24mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{fancyhdr,microtype,xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{24,63,89}
\definecolor{link}{RGB}{3,88,125}
\definecolor{ruleline}{RGB}{129,159,168}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,
            linktoc=all,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=0,
            pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Construction of the three-dimensional Ising conformal field theory},
  pdfauthor={},pdfsubject={The scaling limit of the nearest-neighbour Ising model on the cubic lattice},
  pdfkeywords={Ising model, critical point, conformal field theory, operator product, stress tensor},
  bookmarksdepth=1}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\allowdisplaybreaks[1]
\numberwithin{equation}{chapter}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\makeatletter
\def\@makechapterhead#1{\par\begingroup\raggedright
  \noindent\textcolor{link}{\sffamily\bfseries\small CHAPTER \thechapter}\par\nobreak
  \vspace{4pt}{\color{ink}\normalfont\LARGE\bfseries #1\par}\nobreak
  \vspace{7pt}{\color{ruleline}\hrule height .55pt}\vspace{14pt}\endgroup}
\def\@makeschapterhead#1{\par\begingroup\raggedright
  \noindent{\color{ink}\normalfont\LARGE\bfseries #1\par}\nobreak
  \vspace{7pt}{\color{ruleline}\hrule height .55pt}\vspace{14pt}\endgroup}
\renewcommand*\section{\@startsection{section}{1}{\z@}%
  {-3.3ex \@plus -.9ex \@minus -.2ex}{1.7ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{ink}\raggedright}}
\renewcommand*\subsection{\@startsection{subsection}{2}{\z@}%
  {-2.8ex \@plus -.8ex \@minus -.2ex}{1.3ex \@plus .2ex}%
  {\normalfont\large\bfseries\color{ink}\raggedright}}
\renewcommand*\l@chapter[2]{\ifnum\c@tocdepth>\m@ne
  \addpenalty{-\@highpenalty}\vskip 2.4pt
  \begingroup\leftskip 0pt\rightskip 2.2em\parfillskip -2.2em
  \parindent 0pt\hangindent 2.2em\relax
  \def\numberline##1{\hb@xt@2.2em{\bfseries ##1\hfil}}%
  \leavevmode #1\nobreak\hfil\nobreak\hb@xt@2.2em{\hss #2}\par\endgroup\fi}
\makeatother
\newcommand{\division}[2]{\par\addvspace{16pt}\noindent
  \makebox[2.2em][l]{\color{ink}\sffamily\bfseries #1}%
  {\color{ink}\sffamily\bfseries #2}\par\nobreak\vspace{2pt}\noindent
  \hspace*{2.2em}{\small\itshape\csname steps#1\endcsname}%
  \par\nobreak\vspace{4pt}}

\newcommand{\grouphead}[2]{\addtocontents{toc}{\protect\division{#1}{#2}}}
\newcommand{\footlinks}{\sffamily\footnotesize
  \hyperref[sec:tour]{Proof tour}\enspace\textcolor{ruleline}{/}\enspace
  \hyperref[sec:assembly]{Proof of convergence}\enspace\textcolor{ruleline}{/}\enspace
  \hyperref[sec:audit]{By subject}\enspace\textcolor{ruleline}{/}\enspace
  \hyperlink{contents}{Contents}}
\fancypagestyle{plain}{\fancyhf{}%
  \fancyfoot[L]{\footlinks}\fancyfoot[R]{\sffamily\small\thepage}}
\newenvironment{chapterguide}{\par\begingroup\small\setlength{\parindent}{0pt}%
  \setlength{\parskip}{3pt}\raggedright}{\par\endgroup
  \vspace{7pt}{\color{ruleline}\hrule height .35pt}\vspace{4pt}}
\newcommand{\entry}[1]{\hyperref[#1]{\ref*{#1}}\enspace}
\newcommand{\road}[2]{\hyperref[#1]{#2\nobreak\hspace{.2em}%
  {\sffamily\upshape\mdseries\scriptsize(p.\,\pageref*{#1})}}}
\newcommand{\chap}[1]{\hyperref[ch:#1]{Chapter~\ref*{ch:#1}}}
\newcommand{\sect}[1]{\hyperref[#1]{\S\ref*{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doilink}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\hexpaper}[1]{\href{https://hexagonmath.org/#1}{Hexagon~#1}}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf 1}
\newcommand{\1}{\mathbf 1}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\Sph}{\mathcal S}

\newcommand{\lat}[1]{\langle #1\rangle}
\newcommand{\laa}[1]{\langle #1\rangle}
\newcommand{\emp}{\varnothing}
\newcommand{\TV}{\mathrm{TV}}

\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\rpart}{Re}
\DeclareMathOperator{\ipart}{Im}

\begin{document}
\input{./opening.tex}
\clearpage
\pagenumbering{arabic}
\input{./guide.tex}
\input{./chapters.tex}

\input{./references.tex}
\end{document}

%% file: opening.tex
\pagenumbering{roman}
\thispagestyle{empty}
\pdfbookmark[0]{Construction of the three-dimensional Ising CFT}{opening}
\noindent{\sffamily\small\color{ink}15 DECEMBER 2026}\par
\vspace{14mm}
\noindent{\LARGE\bfseries\color{ink}
Construction of the three-dimensional\\[3pt]
Ising conformal field theory\par}
\vspace{6mm}
{\color{ruleline}\hrule height .6pt}
\vspace{6mm}
\noindent\textbf{Abstract.}
We construct the spin field of the nearest-neighbour Ising model
on the cubic lattice from finite probability spaces. At criticality,
normalization by one variance gives a limit as the lattice spacing
tends to zero through all positive values. The limit is non-Gaussian
and conformally covariant with spin dimension strictly between
$1/2$ and $3/4$. Its local fields admit convergent operator products.
A conserved traceless tensor of dimension three implements the
conformal charges.

The proof separates existence of a conformal accumulation law from
convergence of the lattice fields. Random currents control whole
spin configurations across gaps. This allows us to pass to local
algebras and to compare the information in deformations of a disk.
A maximum of a continuous functional gives a conformal law.
We bound the length of every visit of the lattice fields to a
neighbourhood of this law. A first exit would give a second law
whose backward dilations approach the maximum, which is impossible.

\vspace{5mm}
\noindent{\large\bfseries\color{ink}The finite construction}\par
\smallskip
\noindent Take an integer $r\ge12$ and $N=r^2$. On the cube
$[-N,N]^3\cap\Z^3$ give a spin assignment weight
$\prod_{x\sim y}(1+v\sigma_x\sigma_y)$, using each internal edge
once. Write $p_N(v)$ for the mean of the central spin with the
boundary fixed to plus. Compute
\[
                 v_N^-=\max_{0\le j<N^2,\ j\in\Z}
                    \frac{j}{N^2}\bigl(1-p_N(j/N^2)^2\bigr).
\]
Use the \emph{value} of the maximum as $v$ and sample with
\emph{free} boundary. Set $d_r^-$ equal to the ceiling of the
standard deviation of $\sum_z(1+|z|^2/r^3)^{-r}\sigma_z$ in this law.
The random distribution
\[
                  \frac{1}{d_r^-}\sum_z\sigma_z\,\delta_{z/r}
                  \ \Longrightarrow\ \Phi
\]
gives the spin field. All finite choices use rational weights
and integer comparisons. The critical coupling and the scaling
dimension are both absent from the prescription.

\medskip
\noindent{\small\textbf{Note.} The preprint of Chang, Liu, Ma and Xu~\cite{clmx}
appeared independently while this manuscript was in preparation.}\par

\vfill
\noindent{\sffamily\small
\road{thm:main}{The theorem}\quad
\road{sec:tour}{Proof tour}\quad
\road{sec:assembly}{Convergence}\quad
\road{sec:audit}{By subject}\quad
\road{sec:pinrule}{Finite cubes}\quad
\hyperlink{contents}{Contents}}\par
\clearpage
\phantomsection
\pdfbookmark[0]{Contents}{contents}
\hypertarget{contents}{}
\tableofcontents

%% file: guide.tex
\chapter{The theorem and the proof}\label{ch:guide}

A spin on the cubic lattice has no adjustable normalization. A continuum
spin field does. We fix it by one test and ask whether every sequence of
magnifications gives the same correlations in these units. This is the
part of the construction for which a conformally invariant subsequence
would be insufficient.

\section{Statement and conventions}\label{sec:statement}

Use zero-field spins $\sigma_z\in\{-1,1\}$ on $\Z^3$ with the same
ferromagnetic coupling $\beta$ on every unoriented nearest-neighbour
bond. Write $\beta_c$ for the infimum of couplings with positive plus
magnetization. Take infinite volume at $\beta_c$ before changing scale.
For $h(x)=\exp(-|x|^2)$ put
\begin{equation}\label{eq:field}
 s_R^2=\Var\sum_z h(z/R)\sigma_z,\qquad
 X_R(f)=\frac{1}{s_R}\sum_z f(z/R)\sigma_z,\qquad
 b_R=R^3/s_R,\qquad f\in\Sph(\R^3).
\end{equation}
Here $\Sph$ is the Schwartz space and $R\ge1$ is real. For a
M\"obius transformation $g$, write $\lambda_g=|\det Dg|^{1/3}$.
The pullback of an ordinary function is composition, so
$g^*\Phi(f)=\Phi((f/\lambda_g^3)\circ g^{-1})$ off the pole.

\begin{theorem}[The spin-generated Ising theory]\label{thm:main}
The laws of $X_R$ converge on $\Sph'(\R^3)$ as $R\to\infty$.
All joint Schwartz moments converge. The finite free measures
on the opening page have the same limit $\Phi$.
\begin{enumerate}
\item The field has Euclidean symmetry, spin reversal symmetry
and reflection positivity. Its even correlations are
locally integrable and real analytic at distinct points. There are
no terms supported on the diagonals. The fourth cumulant is strictly
negative on every four nonzero nonnegative smooth compact tests.
\item For a single $\Delta$ with $1/2<\Delta<3/4$,
\begin{equation}\label{eq:maincovariance}
                     \lambda_g^{\Delta}g^*\Phi
                         \ \overset{\rm law}{=}\ \Phi
\end{equation}
for each $g$ on compact tests off its pole. In particular the
two-point function is $c_\sigma |x-y|^{-2\Delta}$, with $c_\sigma$
fixed by $\E\Phi(h)^2=1$.
\item Radial reflection gives a positive Hilbert space after quotient
by null vectors. The dilation generator $D$ has discrete nonnegative
spectrum with finite multiplicities. Its finite-energy states give
local fields with symmetric, real analytic correlations at distinct
points and convergent expansions across separating spheres. There
is a nonzero, symmetric, traceless, conserved stress tensor of
dimension three. Its fluxes give the conformal Ward identities
away from coincident points.
\end{enumerate}
\end{theorem}

\paragraph{What is constructed.}
By the Ising CFT we mean the reflection-positive Euclidean theory
generated by this spin. The fields are labelled by finite sums of
dilation eigenvectors. Each field is obtained by shrinking a finite
linear combination of spin products. The vacuum, derivatives,
conformal action and products give a three-dimensional system of
conformally covariant correlation functions in the sense of
\cite[Definition~2.1]{moriwaki}. See Theorem~\ref{thm:stressfields}
and the explicit expansion \eqref{eq:cluster}. The stress tensor
implements these symmetries by \eqref{eq:allfieldcharges}.
Uniqueness concerns the lattice limit in the specified units.
No classification of theories with given symmetries enters the proof.

\paragraph{Scales and norms.}
Write $Q_r=[-r,r]^3$. Lattice sums and spin observations use its
integer points, with $\partial Q_r$ the layer $|z|_\infty=\lfloor r\rfloor$.
Spheres and conformal maps use Euclidean length. Put
\begin{equation}\label{eq:units}
 G(z)=\E\sigma_0\sigma_z,\qquad
 \chi_r=\sum_{z\in Q_r\cap\Z^3}G(z),\qquad
 A_r=\chi_r/r^3,\qquad M_r=r^3 A_r^2.
\end{equation}
The point unit is $b_R\asymp A_R^{-1/2}$. A lattice $n$-point
function at distinct scaled locations is multiplied by $b_R^n$,
whereas a test carries a volume factor $R^{-3}$ per insertion.
The symbols $c,C$ denote positive constants, possibly different at
each use. Fixed shapes, orders of moments and prescribed gaps may
enter them. The notation $u\asymp v$ means $cv\le u\le Cv$.

\paragraph{Changing units.}
Let $\mathcal K$ be the space of subsequential laws of $X_R$.
For a law $Q$ of $X$ write $S_b Q$ for the law of
\[
                 \frac{X(f(\cdot/b))}{\|X(h(\cdot/b))\|_2}
                 \quad\text{as a function of }f,\qquad b>0 .
\]
This takes the law at $R$ exactly to that at $bR$. Compactness,
strict positivity of the pair on a fixed separated box and convergence
of moments give a continuous two-sided action on $\mathcal K$.
The same formula works if the ratios of radii tend to $b$, by the
uniform test bound in Lemma~\ref{lem:contacts}. At a fixed law
the normalizing factor is continuous and multiplicative in $b$,
hence a power.

\bookmarksetup{depth=2}
\section{A tour of the estimates}\label{sec:tour}

First we find a conformal law $P$ among the limits. We then
bound how far the lattice laws can travel while close to $P$.
The \road{sec:assembly}{proof of convergence} uses both arguments
to rule out an exit from a small neighbourhood of $P$.

\medskip
\begin{center}
\begin{tikzpicture}[x=1mm,y=1mm,
   stage/.style={font=\small,align=center,inner sep=0pt,
                 text width=76mm},
   widepart/.style={stage,text width=162mm},
   flow/.style={->,>=stealth,draw=ruleline,line width=.65pt}]
\node[widepart] (start) at (0,0)
 {{\sffamily\bfseries\color{ink}Estimates for the critical lattice}\\[2pt]
 \road{lem:contacts}{Compactness}\quad
 \road{thm:allfourth}{Strict fourth cumulant}\quad
 \road{cor:rotations}{Rotations}\quad
 \road{thm:spinwindows}{Prediction across a gap}};
\node[stage] (choice) at (-42,-25)
 {{\sffamily\bfseries\color{ink}On the space of limiting laws}\\[2pt]
 \road{thm:sweepbound}{Disk comparisons} give a continuous\\
 $\mathcal F$ with $\mathcal F(S_b Q)$ nondecreasing in $b$.\\
 At a \road{thm:sweepchoice}{maximum} a
 \road{eq:conemarkov}{modular identity}\\
 implies \road{thm:diskspin}{conformal covariance}.};
\node[stage] (change) at (42,-25)
 {{\sffamily\bfseries\color{ink}On the original lattice}\\[2pt]
 The trace of the \road{thm:exactcurrent}{translation current}\\
 bounds the change of \road{thm:meshvariation}{each spin ratio}.\\
 The rescaled trace \road{cor:zerotrace}{tends to zero} on\\
 approach to any scale-invariant law.};
\node[stage] (rigid) at (-42,-57)
 {{\sffamily\bfseries\color{ink}At a maximizing law $P$}\\[2pt]
 A \road{eq:sweepback}{backward limit} at $P$ makes $Q$ a\\
 maximum too, so its orbit is constant.\\[3pt]
 $S_{b_j}Q\longrightarrow P,\quad b_j\to0
             \quad\Longrightarrow\quad Q=P.$};
\node[stage] (length) at (42,-57)
 {{\sffamily\bfseries\color{ink}Near a conformal limit $P$}\\[2pt]
 The \road{thm:counting}{radial spectrum} and a finite set of\\
 \road{thm:augraph}{moments} give a \road{thm:exitlength}{length bound}\\
 for each part of a visit from its endpoints.};
\node[widepart] (exit) at (0,-83)
 {{\sffamily\bfseries\color{ink}The first exit}\\[2pt]
 Repeated exits along $K^n$, $K=8$, would give $Q\ne P$ with $S_{K^{-j}}Q\to P$ by the \road{eq:backwardratios}{length estimate}.\\
 This contradicts the constant orbit of $Q$. Thus the lattice \road{thm:onelimit}{converges at all scales}.};
\draw[flow] (-42,-6) -- (-42,-13);
\draw[flow] (42,-6) -- (42,-13);
\draw[flow] (-42,-37) -- (-42,-46);
\draw[flow] (42,-37) -- (42,-46);
\draw[flow] (-9,-36) -- (10,-46);
\draw[flow] (-42,-67) -- (-42,-74);
\draw[flow] (42,-67) -- (42,-74);
\end{tikzpicture}
\end{center}

\noindent One conformal law suffices for the \road{thm:products}{operator products}
and \road{thm:stressfields}{conformal charges}. To justify the opening
prescription, plus pins locate the coupling within $O(A_{r^2})$.
Coupling the signs of clusters turns a loss in pair correlations
into an $L^2$ error $O_f(r^{-\kappa})$, $\kappa>0$, between the
\road{thm:pinfield}{rational cubes} and $X_r$ at the same scale
\eqref{eq:finitesample}.

\clearpage
\subsection{Uniform control before taking a limit}

\paragraph{Collisions and the covariance.}
Deleting sites costs at most the variance explained by a nonnegative
linear predictor \eqref{eq:positiveloss}. Predict two spins from
their midplane. Summing the costs on annuli \eqref{eq:planeannuli}
gives $\chi_s/\chi_R\le C(s/R)^{1+\eta}$. The same power controls
\road{eq:contact}{near-collisions} at every order. For the pair,
continue \road{eq:onegap}{one time gap} in axial and diagonal frames.
A complex angle gives radial covariance.

\paragraph{The fourth cumulant and the bubble.}
Let $d_R$ be $J=-U_4/2$ on four uniform averages over $Q_R$,
divided by $A_R^2$. The \road{eq:bubblefourth}{two bounds} give
\[
       d_R\asymp M_R/B_R,\qquad B_R=\sum_{z\in Q_R\cap\Z^3}G(z)^2 .
\]
For the lower bound, \road{eq:transport}{four currents} visit
one common site. For the upper, delete the component of
\road{eq:barelower}{one current}. Count \road{eq:hitsweep}{visits
within distance $R$} to gain $B_R$ in the first moment while
paying it only once in the second.

If $B_R/M_R\to\infty$, then $d_R\to0$. One positive shell average
\eqref{eq:spheredelete} now accounts for the variance lost by
radial tests on deletion. The \road{eq:spheremean}{spherical mean}
forces the limiting pair $c/|x|$, so $M_{R/2}/M_R\to1/2$.
Thus whenever $B_R/M_R$ is large, \eqref{eq:contraction} gives
$B_R/M_R\le C+\tfrac34 B_{R/2}/M_{R/2}$. Iteration bounds
the ratio. This makes $J\ge c_K A_R^2$ at diameter at most $KR$
and the outer shell a fixed fraction of $B_R$.

\paragraph{The two powers.}
Iterate the shell bound for one power. For the other combine
the strict fourth with \road{lem:rigid}{rigidity} at growth
$\chi_R\propto R^2$. We will use \eqref{eq:bothpowers} in the form
\begin{equation}\label{eq:tourpowers}
         c(R/s)^{p_-}\le A_s/A_R\le C(R/s)^{p_+},
     \qquad 1<p_-<p_+<3/2,\qquad 1\le s\le R .
\end{equation}
Thus $2\Delta\in[p_-,p_+]$ whenever the power exists.

\paragraph{Rotations at every order.}
The pairs are now summable along a line. High even powers bound
\road{eq:spinop}{one spin between transfers}, hence all complex
time gaps. Smoothing lengths gives angular growth
$e^{(3m/4)|\operatorname{Im}z|}$ at order $m$.
Reflection gives \road{eq:angleconvex}{convexity in the order}.
Interpolating up to $4n$ reduces the exponent to two through
order $n$. The first nonzero frequency is four, so
\eqref{eq:perioderror} gives a power saving. Removing the
smoothing gives \road{thm:allmesh}{rotations on the mesh}.

We use the affine code description in \emph{Arithmetic tensor geometry}
\cite[Appendix~A]{atg} to count \road{cut:current}{current allocations}.
Folding at a plane leaves its parity rows free. A \road{cut:arm}{change of source}
preserves the first hit, bounding escape in \eqref{eq:minrow}
without a factor for the number of hit sites.

\paragraph{The whole exterior.}
For functions $U,V$ of the spins inside $Q_s$ and outside
$Q_{R-1}$, respectively, Theorem~\ref{thm:spinwindows} gives
\[
          |\Cov(U,V)|\le C\sqrt{A_R/A_s}\,\E|U|\,\E|V|,
                           \qquad R\ge C_0s .
\]
For a rare assignment of the exterior, its probability cancels in conditioning.
Add a sourceless current to one joining two sites. Their component
misses \road{lem:flagexposure}{independent flags} of density $1-e^{-t}$
with probability $e^{-tV}$ for $V$ sites in the test region. Prediction through
\road{thm:uniformprojection}{layers with holes} makes the costs
multiply. On most annuli the volume exceeds $c\chi_r$ and the spin
potential is bounded by $C M_r$ (Theorem~\ref{thm:thick}).
The \road{thm:targetcapacity}{hitting estimate} gives
\road{thm:bareannuli}{capacity at least $c/A_r$ on the first current}.
For a normalized field of strength $1\le t\le s^6$, outside probability
$Ct^{-3}$ a spin average there has squared mean at least
$I=c\log t-C$ times its zero-field variance \eqref{eq:shelltest}.
The \road{eq:pathprediction}{cost of missing the field} is at most
$e^{-I/2}$. Increasing two fields together bounds the log odds of
the extreme assignments and the cost of replacing pins \eqref{eq:twosaturation}.

Read a cube of radius $d$ at precision $1/\chi_d$ per site.
On average its spin sum retains a \road{eq:noisecov}{fixed fraction}
of its covariance with any increasing test. On a much wider band,
readings at this precision predict the band average. Comparing the two
estimates across layers gives \road{thm:screening}{screening to every power}.

\clearpage
\paragraph{What the noisy readings determine.}
Partition into $O(j)$ cubes. The $j$th root absorbs their density cost
$e^{Cj}$ in \eqref{eq:patchmoment}. The two-copy overlap \eqref{eq:overlap}
gives $\|F_{n,j}\|_2^{1/j}\le C j^{p_+/6}$, so the
\road{eq:hermitetail}{likelihood series} converges at fixed precision.
Take the mesh limit, increase precision, then shrink the region.
The two sides become independent given the germ common to all
neighbourhoods of the separator (Theorem~\ref{thm:collarmarkov}).
At fixed accuracy one finite partition works for all tests (Lemma~\ref{lem:finitecollar}).

\paragraph{Can a second signal cross the annulus?}
Average the common site in \eqref{eq:transport} over shells to gain
an inverse logarithm \eqref{eq:pairmiss}. For two collars, raising
precision from $T$ to $16T$ gives the same gain after subtracting
one spin term \eqref{eq:readingrank}. Divide the centred density
at radii $a<b$ by $\sqrt{A_b/A_a}$. Its largest absolute $2\times2$
minor $D_2(a,b)$ vanishes for rank one. Weighted
\road{cut:shell}{Cauchy--Binet} uses the \emph{same pair} of shell
configurations in both kernels and gives
\[
           D_2(a,c)\le\tfrac12 D_2(a,b)D_2(b,c),\qquad a<b<c .
\]
By \eqref{eq:fixedrank} we have $D_2\le1$ at a fixed large ratio.
Iteration gives a power saving \eqref{eq:testminor}. A relative radius
change $h$ costs at most $O(h)$ of the mutual information
\eqref{eq:thinlayer}, including at \road{lem:flatpatch}{edges and corners}.
The limiting kernel identifies dilation on the spin.

\subsection{Finding a conformal law}

\paragraph{Locality of the transfer matrix.}
For transfer $T$ through one lattice spacing put $H=-\log T$.
If $L$ acts on a site or bond and $B$ acts at distance $r$,
both of norm one, Theorem~\ref{thm:operator} gives
\[
            \|[e^{-\mathrm i tH}Le^{\mathrm i tH},B]\|
                                         \le C e^{\pi|t|-r/8}.
\]
The support of $B$ can be arbitrarily large. The torus
\road{eq:transfersum}{sum rule} and a \road{eq:walkbound}{walk count} give
\road{eq:opmargin}{contraction by $124/125$} at $\beta_c$.
Four exponentials in \eqref{eq:diamond} give the spatial rate.

\paragraph{From the spin to all measurements.}
The \road{eq:waveoperatorbound}{line sum} of Theorem~\ref{thm:gaps}
bounds a spin between cuts for continuation to real time.
Open a patch of the transfer plane. A log cross ratio bound $b$ gives
a trace norm bound $\cosh(b/2)$ in \eqref{eq:openednorm}. A spin representative
recovers the observation along every sequence giving the law
(Theorem~\ref{thm:planealgebra}).

Test a ball observation against a spacelike separated spin.
Taking the separating direction as Euclidean time gives one analytic
function for both orders. On $O(j)$ squares,
\eqref{eq:patchmoment} gives moment growth $j^{p_+/4}$ and the tail
\eqref{eq:planetail}. Up to energy $L$ a plane spin average at radius $r$
costs $C\sqrt{k_P(r)}(1+rL)^{p_+/6}$, allowing removal of the cutoff
\eqref{eq:cliplimit}. A boost by $\mathrm i\pi$ gives commutation in
opposite wedges (Lemmas~\ref{lem:oppositewedges} and~\ref{lem:twowedges}).
To generate patches by balls, cover a separator in a slab at relative
gap $0<u\le1$. The information cost is $C u^{-2}$
(Theorem~\ref{thm:planeentropy}). For a strip,
\road{eq:striprecovery}{one isometry} restores the near end after attaching
an independent copy of the rest. With exterior truncation this gives
propagation at speed one (Theorem~\ref{thm:planeflight}).

\paragraph{From an information inequality to a symmetry.}
Deform two disjoint arcs of a cone cut outwards. For nested finite
factors the entropy difference $10+01-00-11$ is conditional mutual
information $H$. Put $W(t)=U_{01}(t)U_{11}(-t)-U_{00}(t)U_{10}(-t)$
for the modular groups. For interior and exterior contractions $L,M$,
purification gives
\[
      \int_\R|\langle L\Omega,W(t)M\Omega\rangle|^2
                  \frac{\pi\,\dd t}{2\sinh^2(\pi t)}
                     \le 4H .
\]
One \road{eq:relativequadratic}{quadratic maximum} controls a
\road{eq:purifiedtrial}{spin reading}, bounds the
\road{eq:smallentropy}{trials} and expresses $H$ by two squares
\eqref{eq:conditionaldefect}. The kernel \eqref{eq:logkernel} turns one
into the bound above by \eqref{eq:modularmellin}. The same measurements
approximate all four algebras and their information
(Proposition~\ref{prop:nestedreadings}). If $H$ tends to zero, continuity
and density give $W(t)=0$, Hypothesis~M in \eqref{eq:conemarkov}.

\clearpage
\paragraph{Why the slit closes.}
The four lattice cuts may fail to be nested. Open a slit and
pass to ordered patches at positive width \eqref{eq:gapforms}.
At each end condition on half a square and bound the information
between a band of relative height $s$ and the exterior. The kite
subdivision \eqref{eq:kitelog}, \eqref{eq:cornerfar} controls
angles up to $\pi$. Two crossing lines cost $O(s)$ in logarithmic
mean \eqref{eq:crossinglines}. The \road{thm:tapered}{strip estimate}
uses \road{eq:tworeadings}{two readings}. Read the neighbours,
leaving a pure state, then the strip to recover its entropy.
A \road{eq:shellrotation}{rotation of the labels} gives power $p_-$
against distant matrices. Two coverings give $\lambda=(p_--1)^2/(2p_--1)$.
Under a time change the four exterior information changes lie in
\road{eq:graphinterval}{one interval}. Its length counts the end
disks once \eqref{eq:graphends}, even for noncommuting choices.

At one limiting law use resolution $r$, end size $s$, tip radius
$\delta_*=s\eta^{2\lambda/p_-}$ and slit width $w=c\eta\delta_*$.
The ends, isolated middle and cell uncertainty cost
$O(s\log(2r)+\eta^\lambda+1/(r w^2))$ on a fixed radius interval.
Take the spin limit first. With $\eta=r^{-1/(2+7\lambda)}$ and
$\delta_*=\eta^{3\lambda}$ the cost is $O(\eta^\lambda)$ by \eqref{eq:twoslits}.
Lemma~\ref{lem:slitjoin} recovers the full modular groups.

\paragraph{How to force equality.}
In $2S(D)-S(2D)$ the length terms cancel. Subtract
\road{eq:finiteK}{one entry per corner}. A \road{eq:pathdoubling}{path reversal}
now costs only differences between closures. Two passages through
a frame fix the constant per component \eqref{eq:finiteconstant}.
Undo doubling by \eqref{eq:cutBrec} to recover $H$ in mixed differences.
Smooth in radius with $\varphi\ge0$. Write $g,g_{\Gamma(r)}$ for the
circle and cut slopes and a bar for angular mean. Interpolate the first
change with the larger second arc fixed. Write $r=r_1(u)$ for the
profile and $m(u)=\max_\theta\partial_u\log r$. For fixed large $k$,
\[
 0\le H^\varphi\le\int_0^1 m(u)
     \left[\overline{r\,g(r/k)}-g_{\Gamma(r)}(1)\right]\dd u .
\]
Move one support by height $h$. Matching each end to a regular
polygon with relative side loss $\delta$ shifts the ramps at the two ends
of the middle interval. The middle costs \road{eq:bothdelays}{telescope} over
$\asymp1/\delta$ joint shifts, leaving $O(h)$ by \eqref{eq:linearheight},
hence error $O(h\delta)$ per move. On each of $M$ parts sample
$M^3$ angles with density matched to the initial $r_1$. Only the
logarithmic derivative at the moving support enters \eqref{eq:sweeppush},
so one mesh serves both second arcs. The weights \eqref{eq:sweepweight}
give angular mean and $M^3$ errors of order $M^{-4}$ sum to $O(M^{-1})$
in Theorem~\ref{thm:sweepbound}.

In the integral replace $r\,g(r/k)$ by $k$ times the circle
reading at $r/k$, and the subtracted slope by the reading on
$\Gamma(r)$. This \road{eq:sweepL}{function} has logarithmic derivative
at least $H^\varphi$. Take a countable positive combination
$\mathcal F$ detecting every law with a positive mixed cost.
At a maximum all mixed costs vanish.
Near any radius $w_*$, choose a mesh with integrated cost at most
$\delta^2$ by \eqref{eq:outeraverage}. Some radius between
$w_*+\delta$ and $w_*+2\delta$ costs $O(\delta)$. The outward
shift absorbs the mesh error by \eqref{eq:edgemargin}.
Lemma~\ref{lem:edgeorder} gives convergence of the modular groups,
hence Hypothesis~M at $w_*$ in Theorem~\ref{thm:sweepchoice}.

\paragraph{Two tips determine the action.}
Invert one tip of a disk. Exchanging disjoint parts of a cut gives a
wave equation for its modular form. Its angular mean gives an Abel
integral at either tip. Taking the finite difference
\eqref{eq:tiprectangle} at both tips lets the integrations commute. With time axis
$e_0$ and tip distances $a,b$ the result is
\[
        (a+b)K_{x,e_0}(a,b)
             =abH+(b-a)(D-P(x))-C(x,e_0)
\]
on tests inside the smaller concentric diamond of radius $\min(a,b)$.
Here $H$ generates time translations. A receding tip gives the
circle mean \eqref{eq:chargecircle}, and wedges fix the linear
part of $C$ in the spatial centre.

Use a \road{cut:modular}{distant test} orthogonal to the point
spin. This kills the leading term of the kernel
\eqref{eq:spinouter} for every measurement on a small disk, even
after modular motion. Clipping a spin smear costs
$\log^{p_+/4}(2/r)$ and differentiation in a strip one further
logarithm. The power saving survives in \eqref{eq:spinDderiv}.
Thus dilation acts by
a scalar on the spin at zero. Equations \eqref{eq:diskcharge} and
\eqref{eq:diskspin} give both conformal actions on products.
Continuation gives \eqref{eq:maincovariance} at a maximizing law $P$.

If $S_{b_j}Q\to P$ with $b_j\to0$, then
$\mathcal F(Q)\ge\mathcal F(P)$. Hence $Q$ also maximizes,
so $S_bQ=Q$ for all $b$ and $Q=P$. We still need uniqueness.

\clearpage
\subsection{Controlling a visit to the maximizing law}

\paragraph{The translation current.}
The local sum for $-\log T$ in \eqref{eq:sumH} gives the translation
current. Two \road{eq:logshift}{forward shifts} identify its contact
as a derivative even at equal times. Opening a layer \eqref{eq:openednorm}
gives bounded spin representatives $B_{\mu i}$ with exponential
tails. For the exterior spins $\mathcal E_r$ we prove
\[
             \|\E[B_{\mu i}(0)\mid\mathcal E_r]\|_\infty
                                      \le C r^{-3}.
\]
Otherwise rescaling at successive maxima gives a nonzero insertion
with zero charges. To exclude it, separate blocks by gaps of relative
width $2\delta$. Strips left open on a wall require sampling the
next collar with probability $O(\delta^{p_--1})$. The resulting
\road{eq:abexpand}{tree} has exponential tails in depth and size
\eqref{eq:abtreeweight}. Repeated signs estimate the joint density
of block and exterior \eqref{eq:posteriorerror}. Redistributing
inaccurate readings bounds the influence at distance $m$ by
$C\min(\varepsilon,e^{-cm})$ at every outcome. Resampling gives
exponential screening (Theorem~\ref{thm:readingswap}).

A \road{eq:siteallocation}{tensor identity} divides predictions
among readings and recovers log densities from one-site conditionals
\eqref{eq:abdlrfinite}. Sum by distance \eqref{eq:rowlayers}.
Reflection gains a grid spacing $a$ in the linear term. The cost
$a^{p_-+2}$ per site is summable over $O(a^{-3})$ sites, so the
charges determine $\mathcal T$ (Theorem~\ref{thm:gapcharges}).

\paragraph{The trace measures changes of scale.}
Divide the interpolated moment at $RX$ by the pair at $(0,Re_1)$
to the power $|X|/2$. In this ratio $m_X(R)$ each mark subtracts
\road{eq:pairward}{half the pair response}, cancelling the leading
term on each annulus \eqref{eq:holemove}. For the site trace
$U$ of \eqref{eq:common} and small $\beta>0$ set
\[
 d(r)=r^3\|\E[U(0)\mid\mathcal E_r]\|_\infty,\qquad
 D_\beta(R)=\max\left\{R^{-\beta},
        \sup_{r\ge1,\ r\in\Z}d(r)\min(r/R,R/r)^\beta\right\}.
\]
Then $|\dd m_X/\dd\log R|\le C_XD_\beta(R)$ on separated even
lists (Theorem~\ref{thm:meshvariation}). These responses detect
the trace (Theorem~\ref{thm:tracedetection}), so it vanishes at
a scale-invariant law. Rotations give power decay of the skew part.
The pair slope then fixes every conformal velocity coefficient
\eqref{eq:commonvelocity}.

\paragraph{Radial theory at one law.}
At a conformal law, prediction between sphere germs at log radius
ratio $0<t<1$ costs at most $\exp(Ct^{-2})$ in squared Hilbert--Schmidt
norm. Thus $\log N_{\rm rad}(L)\le C(1+L^{2/3})$ for the state count through
energy $L$ (Theorem~\ref{thm:counting}). Project the spin lists
through $L$. They span this finite space, so we can prepare any
state of energy $L$ with no lower components \eqref{eq:productball}.
The absolute product tail from $L$ costs $e^{-tL}$ times the two
boundary norms. Predicting
to a further sphere gives norm convergence \eqref{eq:vectortail}.
In nested products each index occurs twice, retaining the full
weight \eqref{eq:treeweight}, also for derivatives at fixed spheres.

A component of energy $\nu$ on a sphere of radius $r$ scales
as $r^{-\nu}$. The bound $Cr^{-3}$ for $\mathcal T$ at both
ends forces $\nu=3$. A small loss in the powers is harmless at
a peak below, since three is isolated (Lemma~\ref{lem:localenergy}).
For spin-even states of zero average under $O(3)$, prediction costs
$Cs^{1+2\Delta}$ at radius ratio $s$ (Lemma~\ref{lem:oddenergy}).
This excludes energy two for the special conformal derivatives of
the tensor. On the grid the second window gains $R^{-2\Delta}$,
so the covariances in \eqref{eq:griddecaypair} are summable even
before cubic averaging.

\paragraph{What a finite set of moments detects.}
For $K=8$ keep just $t_n=d(K^n)$. Since $r^{-3}d(r)$ is
nonincreasing, the intermediate scales are controlled by
\[
          \varepsilon_n=\max\{K^{-\beta n},
                   \sup_{i\ge0}K^{-\beta|n-i|}t_i\}.
\]
On $[K^n,K^{n+1}]$ we have $D_\beta\le K^{3+\beta}\varepsilon_n$.
Each ratio changes by $O_X(\varepsilon_n)$. Near one conformal law
choose a finite vector $x_n$ of moments of spin averages on a grid.
Its step $v_n=x_{n+1}-x_n$ is $O(\varepsilon_n)$ and
$d(r)=N(v_n)+o(\varepsilon_n)$ throughout the interval for a norm
$N$ given by exterior prediction (Lemma~\ref{lem:visitpeak}).
At a peak $t_n=\varepsilon_n$ this gives $|v_n|\ge c\varepsilon_n$.

\clearpage
\paragraph{Why one grid suffices.}
Divide each axis into eight intervals and keep the middle four
at every subdivision. An average over $B^2$ cells at $B=K^l$
then gives the coarse spin exactly. The gap at each face and
the small norm \eqref{eq:signalnorm} allow a noisy channel whose
conditional log densities evolve by a compact analytic map.
A binary reading fixes the unit, preserving a radius $c B^{-3}$
for this map \eqref{eq:chartbound}.
At the conformal law a test inside the gap at a vertex evolves
by radial prediction \eqref{eq:auobsrad}. A step multiplies
energy-$E$ states by $B^{-E}$, with remainder $O_d(B^{-jd})$ in
operator norm after $j$ steps if we keep $E<d$ \eqref{eq:gridpower}.

Linearize the observation identities at every level. On invariant
components with $0<E\le3$, summing over sites \eqref{eq:auallocate}
changes the multiplier to $B^{3-E}$. The growth bound \eqref{eq:auvar}
on a variation excludes $0<E<3$ and leaves a periodic vector $A$
at three (Theorem~\ref{thm:gridresponse}). In units fixed by a
pair, the response at distinct points $X$ is
\[
 \lim_{\delta\downarrow0}
 \left(I_\delta(X)-\frac{|X|F(X)}{2F(Y)}I_\delta(Y)\right),
 \qquad
 I_\delta(X)=\int_{\dist(z,X)>\delta}
              \langle A(z)\phi_X\rangle\,\dd z .
\]
Here $F$ is the spin moment and $Y$ the reference pair. Split
the pair integral at its bisecting plane and subtract at each mark.
Putting the other spins and the reference spin in two columns of
\eqref{eq:mixedminor} makes the difference integrable both for
points \eqref{eq:tracepoint} and for averages \eqref{eq:gridshellerror}.
For repeated cells the cost of a collision within $t$ is
$O(t^{2-2\Delta-\eta})$ by \eqref{eq:gridcollision}.
Use the same fine levels for every target grid and restore its
variance by \eqref{eq:commonresponse}. Every level now has the
same normalized moment derivatives. They determine the entire
variation (Theorem~\ref{thm:gridtangent}). Since $A$ ranges over
a finite-dimensional space, finitely many moments suffice.
Inverting the remaining equations on a complement
\eqref{eq:momentinverse} controls the error along the lattice.

To see how the trace controls these coordinates, compute the change
of the same ratio of cell moments twice. Integrate the lattice
derivative in log radius and differentiate the observation law on the
grid. Shrinking the cells gives the same subtracted integrals.
The reconstruction \eqref{eq:tracefinite} recovers a smeared insertion
from those integrals with error $O(a^{p_--1-\eta})$ for cell side $a$
and small $\eta>0$. Thus \eqref{eq:tworesponses} identifies the grid derivative
with $\log K$ times the rescaled trace. This explains the lower
bound at a peak.

To use inversion on this grid, recover separated spin ratios to
accuracy $O(\varepsilon_n)$. Follow each mark down through
$C\log(1/\varepsilon_n)$ levels. The spin gap controls the error
from finer scales, the discount the cumulative change of the
observation laws (Theorem~\ref{thm:pointreadout}).

\paragraph{Why the total length is small.}
Inversion exchanges inner and outer spin lists. A finite
difference in scale isolates their energy-three pairing
\eqref{eq:gridfilter}. The pairing is positive at $P$ by radial
reflection. In it the transfer is symmetric up to $O(\varepsilon_n)$.
For each shift it suffices to test translation above energy three
\eqref{eq:rowdifference}. Six shifts then reduce the projected
derivative to $B^3$ equal terms at this accuracy \eqref{eq:gridadjoint}.
This gives the one-form of Theorem~\ref{thm:gridform}, with
$M(0)$ positive definite and
\[
          \alpha(x_n)=M(0)v_n+o(\varepsilon_n),
          \qquad |\mathrm d\alpha(x_n)|\le C\varepsilon_n .
\]
A Lipschitz contraction of the graph of
$(|\alpha|^2+|\mathrm d\alpha|^2)^{1/2}$ gives an approximate
potential. Its increase at a peak is at least $c\varepsilon_n^2$
by \eqref{eq:visitgain}. A gradient inequality bounds its value.
On any subinterval $[a,b]$ of a sufficiently late visit, the indices
where $\varepsilon_i$ exceeds both endpoint contributions form one
interval of peaks \eqref{eq:visitends}. Sum \eqref{eq:visitstep}
there and two geometric series at the ends to get
\begin{equation}\label{eq:tourlength}
                 \sum_{i=a}^b\varepsilon_i
                      \le C(\varepsilon_a^\theta+\varepsilon_b^\theta)
                  \qquad(0<\theta\le1).
\end{equation}
This is Theorem~\ref{thm:exitlength}. At an exit the last term
may have a positive limit. The following argument explains why
the estimate suffices.

\clearpage
\bookmarksetup{depth=1}
\section{How the estimates imply convergence}\label{sec:assembly}

A visit near a maximum may end with a large step. Apply the length
estimate only up to the last index still inside. It forces every separated moment ratio
to converge along the backward orbit of the exit law.

\begin{theorem}[Convergence at all radii]\label{thm:onelimit}
For any maximizing law $P$ of Theorem~\ref{thm:sweepchoice},
$X_R\Rightarrow P$ as $R\to\infty$.
\end{theorem}

\begin{proof}
The law $P$ is conformal by Theorems~\ref{thm:sweepchoice}
and~\ref{thm:diskspin}. Use the compact space of \sect{sec:latticeblocking}.
The laws $Y_n$ at $K^n$, spread over mesh cells, have the same
limits as the atomic fields at these radii. If $Y_{n_i}\to Q$,
then $Y_{n_i+j}\to S_{K^j}Q$ for every fixed integer $j$.
In particular $P$ occurs on the progression. Round radii giving
$P$ down to powers of $K$. Any joint limit of the rounded laws
and the ratios of radii satisfies $S_bQ=P$ for some $b\in[1,K]$.
Hence $Q=S_{1/b}P=P$.

Suppose convergence fails. Choose a ball about $P$ within the
neighbourhood of Theorem~\ref{thm:exitlength} that $Y_n$ leaves
infinitely often. Choose starts $a_\nu\to\infty$ with $Y_{a_\nu}\to P$
and first exits $b_\nu$ after these starts. Then $b_\nu-a_\nu\to\infty$
by the fixed offsets. Pass to a subsequence with $Y_{b_\nu}\to Q\ne P$.
By \eqref{eq:microinput}, \eqref{eq:microzero} and \eqref{eq:visitdiscount},
the discounts are bounded and $\varepsilon_{a_\nu}\to0$. Hence
\eqref{eq:exitlength} bounds $\sum_{i=a_\nu}^{b_\nu-1}\varepsilon_i$
uniformly in $\nu$.

For a separated even list $X$ take the ratio $m_X$ of \sect{sec:meshtrace}.
Fix $j\ge0$ and put $c=b_\nu-j-1$. For all large $\nu$, $a_\nu\le c<b_\nu$.
Use \eqref{eq:meshvariation}, \eqref{eq:visittrace} and
Theorem~\ref{thm:exitlength} on $[a_\nu,c]$ to get
\[
 |m_X(K^{c+1})-m_X(K^{a_\nu})|
   \le C_X\int_{K^{a_\nu}}^{K^{c+1}}D_\beta(R)\,\frac{\dd R}{R}
   \le C'_X(\varepsilon_{a_\nu}^\theta+\varepsilon_c^\theta).
\]
Let $\nu\to\infty$ first. The left side tends to
$|M_X(S_{K^{-j}}Q)-M_X(P)|$ and the lower limit on the right
is $C'_X\liminf_\nu\varepsilon_{b_\nu-j-1}^\theta$. Thus by Fatou,
\begin{equation}\label{eq:backwardratios}
  \sum_{j\ge0}|M_X(S_{K^{-j}}Q)-M_X(P)|^{1/\theta}
     \le C''_X\liminf_\nu\sum_{i=a_\nu}^{b_\nu-1}\varepsilon_i<\infty .
\end{equation}
Here we extend the reversed finite lists by zeros.

The ratios are continuous and separate the laws by
\sect{sec:latticeblocking}. Thus every backward limit is $P$,
so $S_{K^{-j}}Q\to P$, contradicting \eqref{eq:sweepback}.
This gives $Y_n\to P$ and rounding down as above gives all real radii.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take a maximum by Theorem~\ref{thm:sweepchoice}. Combine
Theorem~\ref{thm:onelimit} with tightness on $\Sph'$ and
uniform moment bounds in Lemma~\ref{lem:contacts}. For item one
use \sect{sec:analyticlists}, Proposition~\ref{prop:pairangle},
Corollary~\ref{cor:rotations} and Theorem~\ref{thm:allfourth}.
Theorem~\ref{thm:diskspin} gives item two with \eqref{eq:continuumcomparison}.
For item three use \sect{sec:radial} and Theorems~\ref{thm:counting}
and~\ref{thm:products}. Lemma~\ref{lem:measuredstate} identifies
the tensor. Its flux \eqref{eq:stressflux}, Corollary~\ref{cor:allfields}
and Theorem~\ref{thm:stressfields} give the charges and the field
system. Theorem~\ref{thm:pinfield} gives the finite cubes.
\end{proof}

\clearpage
\section{Entry points for checking the proof}\label{sec:audit}

The running title links to the chapter outline. The footer returns to this index.

\begin{description}
\setlength{\itemsep}{3pt}\setlength{\parsep}{0pt}
\raggedright
\item[Random currents.]
In the \road{cut:current}{parity equations}, which rows are free after
folding? The \road{cut:arm}{first hit} must be recoverable without
summing over the plane. For the \road{eq:bubblefourth}{fourth bound} compare
\road{prop:counts}{four colours} with \road{eq:hitsweep}{truncated visits}.

\item[Interpolation and rotations.]
Why does \road{prop:pairangle}{radial covariance} suffice for
\road{cor:uppergrowth}{strict growth}? To continue all gaps take
\road{eq:powerrow}{high powers} at fixed width. Check
\road{sec:commonline}{ties}, \road{lem:seams}{overlaps} and
\road{eq:subfrequency}{growth below frequency four}.

\item[Prediction and capacity.]
Compare \road{thm:positivecut}{prediction} with
\road{eq:minrow}{deletion} to get the \road{eq:spheremean}{sphere identity}.
With holes, track the \road{eq:rowmaximum}{largest row} through the
\road{thm:cubehit}{cube estimate}. How do \road{eq:targetdouble}{two hits}
bound the \road{eq:targetenergy}{charge energy}?

\item[Conditional laws.]
Follow \road{thm:bareannuli}{single-current capacity} to
\road{eq:oddsderivative}{pinning} and \road{eq:crossodds}{rare assignments}.
For the \road{thm:collarmarkov}{separating germ}, take the mesh limit
at \road{lem:finiteprecision}{fixed precision} before removing the noise.
Check the \road{eq:noisecov}{covariance bound for partial observations}.

\item[The leading spin.]
Follow the \road{eq:diagonalpair}{close pair} to
\road{eq:readingrank}{two collars}. Check the common indices in the
\road{cut:shell}{minor} and the passage from a
\road{thm:kernellimit}{limiting kernel} to \road{cut:modular}{dilation}.

\item[Locality.]
Is the \road{thm:operator}{transfer bound} uniform in support size?
For \road{thm:planeflight}{speed one} combine the
\road{lem:transversecut}{transverse cut}, \road{lem:twowedges}{opposite wedges}
and \road{thm:planeadditivity}{generation by balls}.

\item[Information.]
For the \road{cut:transfer}{reduced state}, one
\road{lem:finitecollar}{finite reading} must work for all
\road{eq:planeinfomixture}{matrix tests}. To close the
\road{eq:twoslits}{slit} compare \road{eq:shellrotation}{shell rotations},
\road{eq:tworeadings}{two spin readings} and \road{eq:bandenvelope}{the band estimate}.

\item[Operator algebras.]
Do the \road{prop:nestedreadings}{same measurements}
recover the \road{thm:graphsplit}{separated algebras} and their information?
Follow \road{eq:conditionaldefect}{two squares} through
\road{lem:modularconvergence}{operator convergence} to the
\road{thm:fixedgap}{test on fixed cuts}.

\item[Geometry and entropy.]
In the \road{eq:widthsides}{width estimate}, expand the disk or shrink
the hole. Check the \road{eq:exteriorsign}{sign}, \road{eq:finiteK}{corners},
\road{eq:finiteconstant}{frame} and \road{thm:cutbalance}{two ends}.
For the \road{thm:sweepbound}{slope} verify the
\road{eq:sweepweight}{angular weights} and \road{eq:sweepsum}{total error}.

\item[Conformal covariance.]
At a \road{thm:sweepchoice}{maximum}, \road{eq:outeraverage}{averaging}
gives the \road{eq:conemarkov}{modular identity}. Follow
\road{prop:conewave}{waves} and \road{thm:tipinversion}{Abel inversion}
to the \road{eq:diskspin}{action on spins}.

\item[Lattice stress.]
Check the \road{eq:gapnewton}{zero gap} in the time derivative.
The \road{thm:microscopicstress}{$r^{-3}$ bound} uses
\road{eq:rowlayers}{sums by distance} to exclude a nonzero
\road{thm:gapcharges}{field with zero charges}. Compare
\road{thm:torque}{rotations} and \road{cor:zerotrace}{dilations}.

\item[Radial quantization.]
From \road{eq:germtransport}{germs} to the \road{cut:sphere}{state count},
check \road{eq:productball}{preparation} and \road{eq:fieldmotion}{transport}.
For \road{eq:treeweight}{nested products} use \road{eq:ballreplace}{disjoint balls}
and the \road{eq:vectortail}{tail}. Compare \road{eq:microcharge}{lattice}
and \road{eq:stressflux}{continuum} fluxes for \road{eq:pullcharges}{all generators}.

\item[Observation grids.]
For the \road{thm:aboperator}{analytic step}, check
\road{eq:posteriorerror}{signs}, \road{eq:bandcomparison}{resampling}
and \road{cut:cell}{cell likelihoods}. From the
\road{eq:gridpower}{energy cutoff} follow \road{eq:gridcollision}{repeated cells}
and the \road{eq:commonresponse}{variance} to \road{eq:momentinverse}{finitely many moments}.

\item[Analytic dynamics.]
For the \road{thm:exitlength}{length bound}, compare the
\road{lem:tworesponses}{two derivatives} at a peak. Follow
\road{lem:filter}{finite differences} and \road{eq:unitshift}{six shifts}
to the \road{thm:gridform}{curl bound}. Sum the
\road{eq:visitstep}{gain on the middle interval}.

\item[Finite volumes.]
Check the \road{lem:pinlow}{coupling from plus pins}. How does the
\road{lem:signcoupling}{choice of component signs} transfer the
\road{eq:pinpair}{pair bound} to \road{eq:finitesample}{test sums}?
\end{description}

%% file: chapters.tex
\grouphead{I}{Spin correlations and strict growth}
\input{./02-currents.tex}
\input{./03-lattice.tex}
\input{./04-separator.tex}
\input{./05-fourth.tex}
\input{./06-rotations.tex}
\input{./07-power.tex}
\grouphead{II}{Prediction and separation of spin observations}
\input{./08-pairs.tex}
\input{./09-losses.tex}
\input{./10-targets.tex}
\input{./11-passage.tex}
\input{./12-volume.tex}
\input{./13-targetset.tex}
\input{./14-windows.tex}
\input{./15-collars.tex}
\input{./16-kernels.tex}
\grouphead{III}{Locality, measurements and conformal symmetry}
\input{./17-transfer.tex}
\input{./18-planes.tex}
\input{./19-information.tex}
\input{./20-motion.tex}
\input{./21-arcs.tex}
\input{./22-graphs.tex}
\input{./23-generators.tex}
\addtocontents{toc}{\protect\newpage}
\grouphead{IV}{Geometry and the choice of a conformal law}
\input{./24-corners.tex}
\input{./25-slits.tex}
\input{./26-patches.tex}
\input{./27-fixed.tex}
\input{./28-mesh.tex}
\input{./29-height.tex}
\input{./30-normalization.tex}
\input{./31-maximum.tex}
\grouphead{V}{Lattice translations and changes of scale}
\input{./32-blocks.tex}
\input{./33-prediction.tex}
\input{./34-stress.tex}
\grouphead{VI}{Local fields at the conformal law}
\input{./35-radial.tex}
\input{./36-products.tex}
\grouphead{VII}{Analytic change of scale on a grid}
\input{./37-selection.tex}
\input{./38-cells.tex}
\input{./39-analytic.tex}
\input{./40-linear.tex}
\grouphead{VIII}{Length, convergence and the finite model}
\input{./41-visits.tex}
\input{./42-pairing.tex}
\input{./43-limit.tex}
\input{./44-finite.tex}

%% file: 02-currents.tex
\chapter{Random currents and a common observation site}\label{ch:currents}
\begin{chapterguide}
Two currents give the deletion identity \eqref{eq:sumdelete}
for spin copies. Four currents give a lower bound on a fourth
cumulant by counting visits to a common site. We give the
argument of \cite{onebubble} in the form used here.
Proposition~\ref{prop:counts} works at fixed total current.
Proposition~\ref{prop:transport} sums over totals.
\par\smallskip
\road{sec:switch}{Spin products and current components}\enspace\textcolor{ruleline}{/}\enspace
\road{eq:wick}{Domination by pairs}\enspace\textcolor{ruleline}{/}\enspace
\road{app:transport}{Four colours and a common site}.
\end{chapterguide}

\section{Spin products and current components}
\label{sec:switch}
\subsection{Finite graphs and boundary data}
On a finite loopless graph $D=(V_D,E_D)$ let $\sigma_x\in\{-1,1\}$.
Each edge coupling $K_e\ge0$ includes the inverse temperature.
At zero field put
\[
 Z_D=2^{-|V_D|}\sum_\sigma
       \exp\Big(\sum_{e=xy}K_e\sigma_x\sigma_y\Big),\qquad
 \langle A\rangle_D=\frac{2^{-|V_D|}}{Z_D}\sum_\sigma
       A(\sigma)\exp\Big(\sum_{e=xy}K_e\sigma_x\sigma_y\Big).
\]
For a vector $f$ write $\sigma(f)=\sum_x f(x)\sigma_x$.
An argument in a correlation function can be a site, a coefficient
vector or the corresponding spin sum. We set $G(x,y)=\langle
\sigma_x\sigma_y\rangle$ and $G(f,h)=f^{\mathsf T}Gh$ in counting
measure. For four centred spin sums $A_j$ let $U_4$ be their joint
fourth cumulant and $J=-U_4/2$. Thus
\begin{equation}\label{eq:definition}
  2J(A_1,A_2,A_3,A_4)
     =\sum_{ij\mid kl}G(A_i,A_j)G(A_k,A_l)
                  -\langle A_1A_2A_3A_4\rangle,
\end{equation}
where the pairings are $12\mid34,13\mid24,14\mid23$.
For site arguments $J\ge0$ by the switching argument below. In particular $J(a,z,z,b)=G(a,z)G(z,b)$.
We give the counting arguments on an arbitrary finite graph.
This will allow us to use the same identities after deleting
vertices or adding leaves. The two-current construction is the
switching method of \cite[Section~3.2 and Appendix~A.2]{adc}.

\subsection{Counting with prescribed boundaries}

A current $n$ assigns an integer $n_e\ge0$ to each edge, with
weight $w(n)=\prod_e K_e^{n_e}/n_e!$. Its boundary $\partial n$
consists of the vertices of odd total degree. If $A$ is a list of
vertices, also write $A$ for the set of vertices of odd multiplicity
in the list when specifying a boundary. Juxtaposition in a source
set means addition modulo two. In particular $aa=0$, where $0$
is the empty set. Put $\sigma_A=\prod_{x\in A}\sigma_x$.
Expanding each exponential in the spin sum and averaging the
independent reference signs gives
\begin{equation}\label{eq:current}
 Z_D\langle\sigma_A\rangle_D=\sum_{\partial n=A}w(n).
\end{equation}
Indeed a term survives exactly when the total power of every spin
is even. For several independent currents the superscripts in
$\PP^{A,B}$ and $\E^{A,B}$ specify their respective sources.
Whenever a source set has zero mass, a formula involving its
probability is understood after multiplication by that mass.

For $k$ currents, first fix their total $M$, distinguish the $M_e$
copies of each edge and count assignments of the copies to $k$
colours. Each assignment contributes the same factor
\begin{equation}\label{eq:mult}
 c_M^{(k)}=Z_D^{-k}\prod_e \frac{K_e^{M_e}}{M_e!}
\end{equation}
to a product of $k$ spin moments. For prescribed multiplicities
$n_e^{(j)}$ the multinomial factor
$\prod_e (M_e!/\prod_j n_e^{(j)}!)$ recovers the product of the
current weights divided by $Z_D^k$. The same count works with
an event indicator depending on the currents, since it is constant
on assignments with the same colour multiplicities.

\paragraph{Counting allocations by the partial boundary.}\phantomsection\label{cut:current}
Split the labelled copies into two sets. For two colours let
$D_i$ be the incidence matrix of set $i$ over $\mathbb F_2$,
and $x_i$ the indicator of colour one there. At fixed total $M$
the first boundary $A$ determines the other one. The allowed
allocations have matrix
\[
 {\bf1}_{D_1x_1+D_2x_2=A}
     =\sum_b{\bf1}_{D_1x_1=b}{\bf1}_{D_2x_2=A+b}.
\]
The partial boundary $b$ is the common index across this cut.
This is the binary case of the affine code description in
\emph{Arithmetic tensor geometry} \cite[Appendix~A]{atg}.
Indeed group rows by $D_1x_1$ and columns by $A+D_2x_2$.
Each feasible $b$ gives a block of ones, with disjoint rows
and columns for different $b$. If $b_0$ is feasible, the set of
such indices is
\[
                b_0+(\operatorname{im}D_1\cap\operatorname{im}D_2).
\]
Its cardinality is the rank of the matrix of allocations. Every
block has $|\ker D_1|$ rows and $|\ker D_2|$ columns. In using
this count we keep any connectivity condition separately.

For two colours with $\partial M=A+B$, a choice of first-colour
boundary $A$ is feasible precisely when every connected component
of $M$ contains an even number of elements of $A$. Necessity is
the degree sum formula. For sufficiency, join the elements of $A$
in pairs within each component and take the symmetric difference
of the paths. Addition of any fixed such edge set bijects splits
with first boundary zero to splits with first boundary $A$.
This proves equality of the counts for all feasible boundaries.
Equivalently one may switch colours along a path chosen from
the total, thereby changing both boundaries at the two ends.

The count for the split $A+B,0$ always dominates that for $A,B$.
Consequently
$\langle\sigma_{A+B}\rangle\ge\langle\sigma_A\rangle
\langle\sigma_B\rangle$. With $B=xy$ the difference is
$\partial_{K_{xy}}\langle\sigma_A\rangle$, so spin moments
increase with the couplings. They are nonnegative by
\eqref{eq:current}. We use these
zero-field Griffiths inequalities also to compare free subgraphs,
by adding isolated spins and then increasing couplings. Every
fixed product thus has a free limit. Its value is the supremum
over finite sets containing its support. This proves translation
invariance in the translation-invariant case. Convergence of all
spin products implies convergence of finite marginal probabilities
by expansion of the indicators of spin configurations.

\paragraph{Order with fields and pins.}\phantomsection\label{sec:association}
A law is associated if increasing functions have nonnegative
covariance whenever both have finite second moments. For one real
input, twice the covariance is the expectation of
$(f(X)-f(X'))(g(X)-g(X'))$ for independent copies $X,X'$.
Association passes to independent products by conditioning on one
factor, and to increasing functions of the inputs.

Suppose a positive weight $w$ on subsets of a finite set is log
supermodular, that is, $w(A\cap B)w(A\cup B)\ge w(A)w(B)$.
Each site's conditional odds of inclusion then increase in the
other bits. Starting from the empty set, update one bit at a time
in cyclic order. Include it if a fresh uniform variable exceeds
the conditional probability of exclusion. Every bit is increasing
in all these inputs, so the bits are associated. A full cycle has
positive transition probabilities and preserves the given law.
Pass to the limit to get association for that law.

Identify a spin configuration with its plus set. Each ferromagnetic
bond weight is log supermodular, and each single-site factor for a
real field satisfies equality. Products and restrictions to fixed
spins preserve the inequality. Raising fields or boundary spins
increases the update probabilities, so the same uniforms couple
the two laws in order. Both conclusions pass to finite marginals
in free exhaustion.

Nonnegative fields can be represented by couplings to a common
auxiliary spin fixed to plus, called the ghost. An even product
has the same mean if we free the ghost, and an odd product becomes
even by including the ghost.

\subsection{One visit, four marks and two visits}

Connectivity refers to the occupied union of the two currents.
In the $ij,0$ law mark the component $C_{ij}$ of $i$ and $j$.
If $i=j$ this is the component of that site, possibly a singleton.
The same convention applies to marked pairs in other laws.
Switching gives
\begin{align}
 G(i,j)\PP^{ij,0}(l\in C_{ij})&=G(i,l)G(l,j),\label{eq:visit}\\
 J(i,j,k,l)&=G(i,j)G(k,l)
       \PP^{ij,kl}(i,j,k,l\text{ in one component}).\label{eq:meet}
\end{align}
For \eqref{eq:visit} the split $il,lj$ is feasible exactly when
$l$ lies in the marked component of the $ij,0$ split. For
\eqref{eq:meet}, the four-source and vacuum split is always
feasible. All three pairings are feasible if the four marks are
together, and exactly one is feasible otherwise. Subtract the
four-source count from the sum over pairings, divide by two and
sum \eqref{eq:mult}. Count the marks with multiplicity in this
argument. In particular repeated arguments are allowed.

Upon deleting vertices we extend by zero a spin moment with
\emph{any} of its arguments on a deleted site, even when a removed
argument occurs twice. The cancellation of repeated sources
applies on the surviving graph only.

\paragraph{The correction for two visits.}
In the $ab,0$ law let $C_*=C_{ab}$, let $G'$ be the pair on
the complement of $C_*$ and put $d=G(i,l)-G'(i,l)$. We have
\begin{align}
 G(a,b)\E^{ab,0} d &= J(a,b,i,l),                            \label{eq:firstloss}\\
 G(a,b)\PP^{ab,0}(i,l\in C_*)
    &=G(i,l)\{G(a,i)G(b,l)+G(a,l)G(b,i)\}\nonumber\\
    &\hspace{8mm}{}-G(a,b)\E^{ab,0} d^2 .                   \label{eq:visits}
\end{align}
Expose $C_*$. Since crossing counts vanish, the exterior weights
factor from the interior, leaving two independent sourceless
currents. Replacing one exterior vacuum partition by its partition
with sources $il$ multiplies the weight by $G'(i,l)$. This counts
precisely the disconnections of the two marked components in
the $ab,il$ law. Subtraction from the full pair product gives
\eqref{eq:firstloss} by \eqref{eq:meet}. For the second formula
switch $il$ on the event $i\leftrightarrow l$. The new second
current has sources $il$ and forces this event. Before switching,
the connection is either in $C_*$ or in the exterior, where its
conditional probability is $G'(i,l)^2$ by the same switch in two
vacua. Hence
\[
 G(a,b)\big[\PP^{ab,0}(i,l\in C_*)+\E^{ab,0}G'(i,l)^2\big]
    =G(i,l)\langle\sigma_a\sigma_b\sigma_i\sigma_l\rangle .
\]
Use $G'(i,l)=G(i,l)-d$ and \eqref{eq:firstloss} to get
\eqref{eq:visits}, including $i=l$ and $a=b$.

In particular, discarding the nonnegative correction in
\eqref{eq:visits} gives the upper bound on two visits. We will
also need the correction itself in Section~\ref{sec:erasure}.

For nonnegative spin tests $i,V$ and site weights $\pi\ge0$
it follows that
\begin{equation}
 \left(\sum_x\pi_x G(i,x)G(x,V)\right)^2
  \le 2 G(i,V)
       \sum_{x,y}\pi_x\pi_y G(i,x)G(x,y)G(y,V).
 \label{eq:weightedvisits}
\end{equation}
For fixed endpoints multiply the marked law by the pair.
Integrate also over the endpoints against $i$ and $V$.
By \eqref{eq:visit} the sum in parentheses is the first moment
of the $\pi$-mass of the component. The double sum times two
bounds the second moment by \eqref{eq:visits}, combining the
two equal chain sums. The total mass is $G(i,V)$, so apply
Cauchy--Schwarz.

\subsection{Domination by pairs}
For a list of labels $I$ at arbitrary sites let
$S_I=\lat{\prod_{i\in I}\sigma_{z_i}}$ and $G_{ij}=S_{\{i,j\}}$.
For even lists and a chosen pair $i,j$,
\begin{equation}
 0\le G_{ij}S_{I\setminus\{i,j\}}\le S_I
 \le\sum_{k\ne i}G_{ik}S_{I\setminus\{i,k\}}.
 \label{eq:wick}
\end{equation}
To see the upper bound, use the count in
Section~\ref{sec:switch}. In the two-colour sector with all labels
in the first current, the component of $i$ contains at least one
other label. On the event that it contains $k$, switch the pair
$i,k$ to the second colour. This is a bijection since in the
target sector the connection is automatic, also when the labels
coincide. Sum over $k$ and use the union bound. The lower bound
is the Griffiths inequality. Iteration gives Wick domination,
the sum of pair products over all pairings.

\subsection{Two copies with a common observation}\label{sec:replica}

We shall test the sum of two independent spin configurations
$X,X'$ on the same graph. Put $\Sigma=X+X'$. Under the
$ab,0$ current law delete the marked component $C=C_{ab}$.
Given $C$, write $\E_{-C}$ for the law of two independent
spin samples $U,U'$ on its complement, both set to zero
on $C$. For any function $H$,
\begin{equation}\label{eq:sumdelete}
 \tfrac12\E[(X_a-X'_a)(X_b-X'_b)H(\Sigma)]
       =G(a,b)\E^{ab,0}\E_{-C}H(U+U').
\end{equation}
One may sum in $a,b$ with weights $f(a)g(b)$. The tests
used below are an exponential for fields, an indicator for
fixed spins and a power of a quadratic form for moment bounds.

To prove the identity put $s=\Sigma/2$ and $t=(X-X')/2$.
At each site exactly one is a sign. The interaction of the two
copies on $ij$ is $2K_{ij}(s_i s_j+t_i t_j)$ and the insertion
is $2t_a t_b$. Expand in the two bond terms. The component of
the $t$ bonds at $a$ contains $b$ by parity, and $s$ vanishes
throughout it. This also holds for $a=b$ and an isolated $a$.
No occupied bond leaves this component, so the exterior
contributes two spin partitions with the specified test on
their sum.

For fixed component $C$ with edge multiplicities $n_e$ the
interior coefficient, before division by the two full partitions,
is
\[
           2^{1-|C|+\sum_e n_e}\prod_e K_e^{n_e}/n_e! .
\]
Each site in $C$ has reference probability $1/2$ of carrying
a $t$ sign. This coefficient agrees with the current weight
because the binary incidence matrix in the
\road{cut:current}{current tensor} has rank $|C|-1$ on the
component. Indeed one can prescribe all colours off a spanning
tree freely, then solve the first boundary on the tree from
the leaves inwards. The last parity and the second boundary
are automatic. Thus the number of allocations of the edge
copies is exactly the power of two above, giving
\eqref{eq:sumdelete} with the marked component law.

\section{Four colours and a common site}
\label{app:transport}

\subsection{The inequality at a fixed total}

Place four labels at $x_1,\ldots,x_4$, allowing coincidences.
Fix a labelled multigraph $M$ of edge copies with this boundary
modulo two. Give each copy one of four colours. Let $L$ count
assignments with all four sources in colour one. For a pairing $\pi$, let $R_\pi$ count those
with the pair containing $x_1$ in colour one and the other pair in
colour two. Unspecified colours have no sources. Let $T$ count the
latter assignments in which the four marks are connected in the
union of the two source colours.

\begin{proposition}\label{prop:counts}
The meeting count $T$ is the same for all three pairings. We have
\begin{equation}\label{eq:twototalsquadratic}
 L^2\le\sum_\pi R_\pi^2,\qquad
 \sum_{\pi<\rho}(R_\pi-T)(R_\rho-T)\le T^2,\qquad
 R_\pi\ge T .
\end{equation}
In particular for any two distinct pairings,
\begin{equation}
       R_\pi R_{\pi'}\le T(R_\pi+R_{\pi'}).                 \label{eq:total}
\end{equation}
\end{proposition}
\begin{proof}
Fix the two vacuum colours first, with even boundary in each. In each remaining
component every feasible choice of first-colour boundary gives
the same number of allocations, by symmetric difference with
one such choice. Feasibility means even size in every component.
Each component has an even number of labels, counted with
multiplicity. If all four are together, all three pairings and
the one-colour boundary are feasible. Otherwise the sizes are
two and two, so just their pairing and the one-colour boundary
are feasible. Thus $T$ is
common to the three pairings, $R_\pi\ge T$, and $L=\sum_\pi R_\pi-2T$.

It remains to prove $L^2\le\sum_\pi R_\pi^2$. We make two
independent copies of the colouring problem on the very same
labelled edges. The square is taken at this stage, so it will
be enough to determine the sign of a single expectation.

Label the colours by
$F=\mathbb F_2^2$, put $q(p)=p_1p_2$ and $J_0p=(p_2,p_1)$.
At every vertex take eight independent fair signs
$s_p,t_p$ ($p\in F$), independently from vertex to vertex. Set
\[
    \phi_{h,i}=\tfrac12(-1)^{q(i)}
                 \sum_{p\in F}(-1)^{i\cdot p}s_p t_{p+h}.
\]
All mixed monomial expectations of these sixteen variables at
one vertex are nonnegative. To check this, write the two sign
vectors as
\[
 s_p=(-1)^{a q(p)+u\cdot p+c},\qquad
 t_p=(-1)^{b q(p)+v\cdot p+d}.
\]
The four binary coefficients for each function on $F$ are unique,
so the parameters are independent uniform bits or pairs of bits.
Put $\lambda=u+v$. When $a=b$, the only nonzero entries have
$i=\lambda+bJ_0h$, and there
\[
        \phi_{h,i}=2(-1)^{(v+b\lambda)\cdot h+c+d+q(\lambda)} .
\]
Conditionally on $a,b,\lambda$, the sign is a uniform random
affine character in $h$, so products have mean zero or a positive
power of two, including one. When $a\ne b$, the four-term sum
$\frac12\sum_p(-1)^{q(p)+z\cdot p}=(-1)^{q(z)}$ gives
\[
   \phi_{h,i}=(-1)^{(J_0\lambda)\cdot i+(v+b\lambda)\cdot h+
                            c+d+q(\lambda)+b\,i\cdot h}.
\]
Conditional on the event $a\ne b$ alone, the variables
$J_0\lambda,v+b\lambda,c+d+q(\lambda),b$ are independent
and uniform. Indeed, $b$ is fair on this event. At fixed $b$
the first two are an invertible linear change of $u,v$, and the
third uses the independent fair bit $c+d$. A product has mean
one if all four coefficients in its combined sign exponent
vanish and zero otherwise.

At each edge $xy$ the scalar product of the two $\phi$ vectors
is $(\sum_p s_p(x)s_p(y))(\sum_p t_p(x)t_p(y))$, by orthogonality
of the signed Walsh matrix $O_{ip}=(-1)^{q(i)+i\cdot p}/2$ applied
at each $h$. Index the four labels by the four different $i\in F$.
Take the expectation of the product of these scalar products over
the labelled edges, with an insertion $\prod_i\phi_{0,i}(x_i)$.
Expansion in $\phi$ gives a nonnegative answer by the single-site
calculation, also at a vertex carrying several labels. For the
expansion in $s,t$, let $C_M(\bm p)$ count allocations with
source colour $p_i$ prescribed for each label, adding the
sources modulo two at each vertex. The cut of \sect{sec:switch} is now between
two copies of the same total. At $h=0$ the vertex insertion uses
the \emph{same} colour in both copies. Thus the expectation is
\[
         \sum_{\bm p}\Big(\prod_i O_{i p_i}\Big) C_M(\bm p)^2 .
\]
Indeed at each edge the $s,t$ colours are independent choices,
and averaging the signs imposes the prescribed boundaries.
A common label only at the marks is exactly what gives a square.
An odd number of occurrences of any inserted
colour gives zero. The coefficient for the four equal insertions
after summing their common colour is $\sum_p\prod_i O_{ip}=-1/4$.
The coefficient for each specified partition into pairs in distinct
colours, summed over those colours, is $1/4$ by row orthogonality
and subtraction of the equal insertions. Explicitly, for a pairing
$ij\mid kl$ the sum over all $p,p'$ of $O_{ip}O_{jp}O_{kp'}O_{lp'}$
is zero, and its $p=p'$ part is $-1/4$. Thus the expectation is
$(\sum_\pi R_\pi^2-L^2)/4$. Substitution of $R_\pi=T+B_\pi$
and the expression for $L$ gives
$\sum_{\pi<\pi'}B_\pi B_{\pi'}\le T^2$. Since $B_\pi\ge0$, each product $B_\pi B_{\pi'}$ is at most $T^2$,
which is \eqref{eq:total}.
\end{proof}

\subsection{A common site for four sources}

\begin{proposition}[Four rows at one site]\label{prop:transport}
On a finite zero-field ferromagnet or in its free limit, take
four sites $x_1,\ldots,x_4$, possibly repeated. Put $a_i(u)=G(x_i,u)$
and $H_{ij}(u,v)=a_i(u)a_j(v)+a_i(v)a_j(u)$. For any finitely
supported $w\ge0$,
\begin{align}
 \left[\sum_u w(u)\prod_{i=1}^4 a_i(u)\right]^2
 &\le J(x_1,x_2,x_3,x_4) \nonumber\\
 &\quad{}\times \sum_{ij\mid kl}\sum_{u,v}w(u)w(v)G(u,v)^2
                               H_{ij}(u,v)H_{kl}(u,v).
 \label{eq:transport}
\end{align}
The outer sum uses \emph{any two} of the three pairings.
\end{proposition}

\begin{proof}
Fix a labelled total $M$. Let $N_u$ count assignments with
boundary $x_i u$ in colour $i$ for all four colours, and put
$S_M=\sum_u w(u)N_u$. For a pairing $\pi=ij\mid kl$, group
colours $i,j$ and $k,l$. Fix the total within each group.
The split with boundaries $x_i u,x_j u$ is possible exactly
when the component of $x_i,x_j$ visits $u$. Its count then
equals that for the pair and a vacuum, by \eqref{eq:visit}
at fixed total. The two group counts multiply. Thus
\[
 S_M=R_\pi\E_\pi Z,\qquad
 Z=\sum_{u\in C_1\cap C_2} w(u),
\]
where $\E_\pi$ averages over the $R_\pi$ assignments and
$C_1,C_2$ are the marked components in the two groups.
Each group contains one source colour and one vacuum colour.
We may permute the four colours to put the sources in the
order used in $R_\pi$.

For positive counts Cauchy--Schwarz gives $S_M^2/R_\pi\le R_\pi\E_\pi Z^2$.
Add this for the two chosen pairings. Since \eqref{eq:total}
gives $1/R_\pi+1/R_{\pi'}\ge1/T$,
\[
                     S_M^2\le T\sum_{\pi} R_\pi\E_\pi Z^2 .
\]
If a chosen $R_\pi$ or $T$ is zero, \eqref{eq:total} and
the count give $S_M=0$. Products $R_\pi\E_\pi$ are then
interpreted as sums.

Take square roots, multiply by $c_M^{(4)}$ from \eqref{eq:mult}
and sum over totals with Cauchy--Schwarz. The sum of $N_u$
is the product of the four rows at $u$, and the sum of $T$
is $J$ by \eqref{eq:meet}. On expanding $Z^2$ the two groups
are independent after summation. In group $ij$ the two-visit
mass at $u,v$ is at most $G(u,v)H_{ij}(u,v)$ by
\eqref{eq:visits}, dropping the subtracted square. Multiplying
the two bounds gives \eqref{eq:transport}. Only spin moments
remain, so we can pass to free exhaustion.
\end{proof}

%% file: 03-lattice.tex
\chapter{Plane prediction and compactness}\label{ch:lattice}
\begin{chapterguide}
Theorem~\ref{thm:positivecut} compares deletion with prediction.
On a single plane it gives a lower bound on susceptibility growth.
This rules out concentration at coincident points at every order.
Away from coincidence, even a list with tied time coordinates has a
uniform analytic approximation. For a pair, one complex time
then gives rotation invariance in the limit.
\par\smallskip
\road{sec:positivecut}{Positive prediction}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:prediction}{Growth on one plane}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:change}{Deleting bonds}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:real}{Compactness and transfer}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:mesh}{Polynomial interpolation}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:analyticlists}{Separated lists}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:pairangle}{Rotation of the covariance}.
\end{chapterguide}

\section{Prediction with nonnegative coefficients}
\label{sec:positivecut}

Cutting out an observed set can decrease a spin covariance.
The following bound pays for that decrease by a linear prediction
from the set. Requiring all predictor coefficients to be
nonnegative will let us apply pointwise bounds on the pair kernel.

\begin{theorem}[Positive prediction]\label{thm:positivecut}
On a finite zero-field ferromagnetic Ising graph $D$ let $S$
be any set of vertices. Write $D-S$ for the induced graph after
deletion, extending its spin sums by zero at removed sites.
For a linear combination $U$ of spins with nonnegative coefficients
put
\[
 p_S(U)=\max_{\lambda\ge0,\,\lambda\ne0}
      \frac{\E_D[U L_\lambda]}{(\E_D L_\lambda^2)^{1/2}},
     \qquad L_\lambda=\sum_{i\in S}\lambda_i\sigma_i .
\]
Set $p_\varnothing=0$. The support of $U$ may meet $S$. Then
\begin{equation}\label{eq:positiveloss}
  0\le \E_D U^2-\E_{D-S}U^2\le p_S(U)^2 .
\end{equation}
For two such sums $F,H$,
\begin{equation}\label{eq:positivemixed}
 0\le\E_D FH-\E_{D-S} FH\le2p_S(F)p_S(H).
\end{equation}
If $S$ separates their supports, so that no component of $D-S$
meets both, then
\begin{equation}\label{eq:positivecut}
               2\E_D[FH]\le p_S(F+H)^2.
\end{equation}
\end{theorem}
\begin{proof}
Keep the couplings of $D-S$ fixed. On the set $E_S$ of bonds
touching $S$, write $J^0$ for the given couplings. For
$0\le J\le J^0$ put
\[
    V(J)=\min_{\lambda\ge0}\E_J (U-L_\lambda)^2 .
\]
Finite energy gives strict positive definiteness of every spin
Gram matrix, uniformly on this compact rectangle. Thus the minimizer
is unique, bounded and continuous, by taking limits in the minimum.
Put $W=U-L_\lambda$ at this optimum and $h_i=\E_J[W\sigma_i]$.
First variations in the coefficients give
\begin{equation}\label{eq:active}
       h_i\le0\ (i\in S),\qquad
       \lambda_i h_i=0\ (i\in S).
\end{equation}
The derivative of the minimum is the partial derivative at the
minimizer, by bounding the difference quotient with the two
respective minimizers and using continuity. In either available
direction on a bond $ij\in E_S$,
\begin{equation}\label{eq:conegradient}
  \partial_{J_{ij}}V
     =\operatorname{Cov}_J(W^2,\sigma_i\sigma_j)
     =U_{4,J}(W,W,\sigma_i,\sigma_j)+2h_i h_j\le2h_i h_j .
\end{equation}
For the last sign, Ding, Song and Sun, \cite{dss},
Corollary~1.3, bound the covariance of $i,j$ in every real field
by its value at zero. Its second derivative at zero along the
signed coefficients of $W$ is exactly the cumulant displayed here.

For $\delta>0$ maximize $V(J)-\delta\sum_{e\in E_S}J_e$ on
the rectangle. At a maximizer we may decrease each positive
bond $ij\in E_S$. Thus $\partial_{J_{ij}}V\ge\delta$ and
$h_i h_j>0$ by \eqref{eq:conegradient}. It follows from
\eqref{eq:active} that every site with $\lambda_i>0$ is
isolated. At such a site $h_i=0$ says that the coefficient
of $W$ vanishes. Hence all coefficients of $W$ are
nonnegative. Griffiths gives $h_i\ge0$ everywhere, so
$h_i=0$ on $S$. This rules out every positive bond in $E_S$.

At $J=0$ the predictor simply removes the terms of $U$ on $S$.
We have shown that
\[
 V(J^0)\le V(0)+\delta\sum_{e\in E_S} J_e^0
         = \E_{D-S} U^2+\delta\sum_{e\in E_S} J_e^0 .
\]
Minimization along each nonnegative ray gives
$V(J^0)=\E_D U^2-p_S(U)^2$. Send $\delta$ to zero to obtain
\eqref{eq:positiveloss}. Its lower bound follows from Griffiths,
including the terms with removed sites.

Apply the result to $tF+t^{-1}H$. Drop the nonnegative separate
losses and minimize $(t p_S(F)+t^{-1}p_S(H))^2$ over $t>0$.
This gives \eqref{eq:positivemixed}. When $S$ separates,
$\E_{D-S}FH=0$. Taking $t=1$ before bounding $p_S(F+H)$ gives
\eqref{eq:positivecut}.
\end{proof}

For a cover $S=\bigcup S_j$ split the nonnegative predictor
into pieces on a subordinate partition. Its squared norm
dominates the sum of the squared norms of the pieces. Thus
Cauchy--Schwarz gives $p_S(U)^2\le\sum_j p_{S_j}(U)^2$.
If the variance on each $S_j$ is at least
$g_j(\sum_{i\in S_j}\lambda_i)^2$ for all $\lambda_i\ge0$, then
\begin{equation}\label{eq:patchcost}
     p_S(U)^2\le\sum_j
        \frac{\big(\max_{x\in S_j}\E_D[U\sigma_x]\big)^2}{g_j}.
\end{equation}
One can take $g_j=\min_{x,y\in S_j}G_D(x,y)$ if positive.
Alternatively pair with a spin sum $B$ having
$\E_D[B\sigma_i]\ge b>0$ on $S_j$ and take
$g_j=b^2/\E_D B^2$ by Cauchy--Schwarz.
For fixed finite $S$ all estimates pass to free exhaustion
by positivity of the limiting spin Gram matrix.
If two tests lie on one side of a separating set $S$, weakening any
bonds on the other side or incident to $S$ costs no more than
deleting $S$, again by Griffiths.

\section{Growth from prediction on one plane}
\label{sec:prediction}

\paragraph{Infinite volume and two-point bounds.}
The plus magnetization $m_+$ at zero field also equals the
limit of the free infinite-volume mean $m(h)$ as the common field
$h$ decreases to zero \cite[(1.3)]{ads}. Use the weight
$e^{h\sum_z\sigma_z}$ with $h>0$. For partition functions
$Z_+,Z_f$ on $Q_R$ with exterior plus spins and free boundary,
convexity, boundary comparison and Griffiths give
\[
 h m_+\le \frac1{|Q_R|}\log\frac{Z_+(h)}{Z_+(0)}
 \le \frac1{|Q_R|}\log\frac{Z_f(h)}{Z_f(0)}+O_\beta(R^{-1})
 \le h m(h)+O_\beta(R^{-1}).
\]
Here $|Q_R|$ counts sites. Only $O(R^2)$ bonds change, and
the slopes at zero on the plus side and at $h$ on the free side
bound the respective secants. Let $R\to\infty$. Conversely the
plus mean at the centre of any fixed cube in field $h$ dominates
$m(h)$. Send $h\downarrow0$ first, then enlarge the cube.

Thus the two definitions give the same $\beta_c$. At this coupling
Aizenman, Duminil-Copin and Sidoravicius
\cite[Corollary~1.5 and Proposition~B.1]{ads} give uniqueness
by reflection positivity in dimension three. For the critical pair $G$,
Aizenman and Duminil-Copin \cite[Proposition~5.1, Theorem~5.6 and
Corollary~5.8]{adc} give the following estimates. The axial pair is
decreasing, and for $r=|z|_\infty\ge1$ and $L\ge l\ge1$,
\begin{align}
      c r^{-2}\le G(|z|_1e_1)&\le G(z)\le G(r e_1)\le C\chi_r/r^3,
                 \notag\\
      \chi_L&\le C(L/l)^2\chi_l .                     \label{eq:slide}
\end{align}
Indeed the axial value at $r$ is bounded above by every value
in the cube of radius $r/3$. The lower bound uses (5.39) there
and the infinite critical correlation length. Constants absorb
rounding and the fixed $\beta_c$.

Predict two spins on opposite sides of a plane. A large variance
in the plane makes a nonnegative predictor expensive. Summing
this cost over annuli will bound the plane mass
\[
            P_r=1+\sum_{\substack{l\le r\\l=1,2,4,\ldots}}\chi_l/l
\]
by a constant times its last summand. For a reflected-current
estimate on the axial pair see Duminil-Copin and Panis
\cite[Theorem~1.3]{dp}. Our starting bound $\chi_r\ge cr$
follows by summing \eqref{eq:slide}.

\begin{theorem}[A uniform lower exponent]\label{thm:tracegrowth}
There are $c>0$ and $0<\eta<1$ such that for $L\ge r\ge1$,
\begin{equation}
 P_r\le C\chi_r/r,\qquad
 \chi_L/\chi_r\ge c (L/r)^{1+\eta}.
 \label{eq:tracegrowth}
\end{equation}
In addition, uniformly for $|x|_\infty=r\ge1$,
\begin{equation}
                     G(x)\asymp\chi_r/r^3.
 \label{eq:tracepower}
\end{equation}
\end{theorem}

\begin{proof}
Use maximum distance, write $g_j=G(je_1)$ and let $S_l$ be the
square of radius $l$ in the plane $x_1=0$. For dyadic $l$,
\begin{equation}\label{eq:plmass}
               \sum_{y\in S_l}G(y)\asymp P_l .
\end{equation}
For the upper bound sum \eqref{eq:slide} on dyadic shells.
For the lower bound, expanding $P_l$ gives each $G(z)$ in
the cube weight at most $C/(1+|z|)$. The axial upper comparison
therefore gives $P_l\le C\sum_{j=0}^l(1+j)g_j$. On the square
rim at radius $i$ there are at least $c(1+i)$ sites with pair
at least $g_{2i}$, by the axial lower comparison. Use that $g_j$
is decreasing. We also have $P_{2l}\le C P_l$ by \eqref{eq:slide}.

\paragraph{One square.}
For nonnegative coefficients on $S_l$ put
$L=\sum_y\lambda_y\sigma_y$. Pair $L$ with
$B=\sum_{y\in S_{2l}}\sigma_y$. By \eqref{eq:plmass} and translation,
$\E LB\ge c P_l\sum_y\lambda_y$ and $\E B^2\le C l^2 P_l$.
Cauchy--Schwarz gives
\begin{equation}\label{eq:planepositive}
                \E L^2\ge c\frac{P_l}{l^2}
                                      \Big(\sum_y\lambda_y\Big)^2 .
\end{equation}
This uses the full variance of the square, including contributions
from distances much smaller than $l$.

\paragraph{Summing the squares.}
Take dyadic $R\ge2$ and $U=\sigma_{-(R/2)e_1}+\sigma_{(R/2)e_1}$.
For dyadic $m\ge2R$ the square $S_m$ together with the
surface $\partial Q_m$ separates the two sites. Thus
\eqref{eq:positivecut} and subadditivity give
\[
         2g_R\le p_{S_m}(U)^2+p_{\partial Q_m}(U)^2 .
\]
The last term is $O(A_m)$. Indeed pair a nonnegative
predictor on the surface with $\sum_{z\in Q_{2m}}\sigma_z$.
This sum has variance at most $C m^3\chi_m$ and pairing
at least $\chi_m$ with each surface spin. As in
\eqref{eq:planepositive}, the resulting lower bound on
the predictor variance is $c A_m(\sum_y\lambda_y)^2$.
Each surface spin pairs with $U$ by at most $C A_m$,
giving the estimate. Now $A_m\to0$ by \eqref{eq:slide}.

Partition the plane into $S_R$ and $S_l\setminus S_{l/2}$ for
$l=2R,4R,\ldots$. On the part at $l$, $\E[U\sigma_y]\le C A_l$
by \eqref{eq:slide}. By \eqref{eq:planepositive} the squared
prediction on that part costs at most $C A_l^2 l^2/P_l$.
Sum up to $m$ and let $m\to\infty$. This gives
\begin{align}
 \frac{g_R}{A_R}
 &\le C\sum_{l=R,2R,\ldots}\frac{A_l}{A_R}
                                  \frac{\chi_l}{lP_l}\notag\\
 &\le C'\sum_{j\ge0}\min\left\{2^{-j},\frac{\chi_R}{R P_R}\right\}
 \le C''\sqrt{\frac{\chi_R}{R P_R}} .                  \label{eq:planeannuli}
\end{align}
For $l=2^j R$ the first factor is at most $C2^{-j}$.
The second is at most one and at most $C2^j\chi_R/(RP_R)$
by \eqref{eq:slide}. In the last step use the geometric mean.

\paragraph{Choosing the radius.}
Given dyadic $r\ge2$, choose dyadic $R\ge r$ with
\[
     \frac{\chi_R}{R}\le\frac43
         \inf_{\substack{l\ge r\\ l\ {\rm dyadic}}}\frac{\chi_l}{l}.
\]
The infimum is positive by the initial lower bound. Now
$\chi_{2R}\ge(3/2)\chi_R$, so the shell contains mass at least
$\chi_R/2$. Every pair there is at most $g_R$, giving $g_R\ge c A_R$.
By \eqref{eq:planeannuli},
\[
          P_r\le P_R\le C\chi_R/R\le C'\chi_r/r .
\]
Since $P_r-P_{r/2}=\chi_r/r$, we get $P_{r/2}\le(1-c)P_r$.
Iteration gives \eqref{eq:tracegrowth} on dyadic radii and
\eqref{eq:slide} handles rounding. Take a fixed $M$ so large
that $\chi_{Mr}\ge2\chi_{3r}$ for every $r\ge1$. The shell
beyond $3r$ gives $g_{3r}\ge c\chi_r/r^3$ at integer $r$.
The two axial comparisons now give \eqref{eq:tracepower}.
\end{proof}

\subsection{A remote hole and an intact box}
\label{sec:change}

Use maximum distance and write $g_a=G(0,a)$ for the full pair.
Let $H$ result from deleting or weakening any bonds of the
critical lattice. Write $G_H$ for its free pair, with zero rows
at any deleted vertices. We use the following two consequences
of positive prediction also in finite subgraphs.

\begin{lemma}[Two deletion estimates]\label{lem:hole}
If the changes are confined to bonds touching $Q_s$, then
\begin{equation}\label{eq:hole}
 0\le G(a,b)-G_H(a,b)\le C g_a g_b/A_s
                     \qquad (|a|,|b|\ge4s).
\end{equation}
If all internal bonds of $Q_R$ are intact, then
\begin{equation}\label{eq:box}
 0\le G(x,y)-G_H(x,y)\le C A_R
                     \qquad (x,y\in Q_{R/2}).
\end{equation}
Both statements allow translates of the indicated cubes, with
distances measured from the translated centre.
\end{lemma}
\begin{proof}
For \eqref{eq:hole} delete $S=Q_s$ by Griffiths. On $S$
the two rows are at most $C g_a,C g_b$ and the mutual
pairs at least $c A_s$, by \eqref{eq:tracepower} and
\eqref{eq:slide}. Apply \eqref{eq:patchcost} with one set,
then \eqref{eq:positivemixed}. For \eqref{eq:box} delete the
layer just outside $Q_R$. Both row bounds are $C A_R$ and
the mutual lower bound is $c A_R$, giving the result.
\end{proof}

\section{Compactness and the two transfer directions}
\label{sec:real}

Write $M_{R,n}$ for the measure giving mass
$s_R^{-n}\langle\prod_i\sigma_{z_i}\rangle$ to each tuple
$(z_1/R,\ldots,z_n/R)$, repetitions allowed.
\begin{lemma}[Compactness and collisions]\label{lem:contacts}
The family \eqref{eq:field} is tight. Every limit is stationary
and invariant under signed coordinate permutations and spin reversal.
Along any convergent subsequence $M_{R,n}$ converges vaguely to
the moment measure $M_n$ of the limit. The moments determine the law.
For each compact $K\subset\R^3$, $n\ge2$ and $0<\delta\le1$,
\begin{equation}\label{eq:contact}
 M_{R,n}\big\{X\in K^n:\min_{i<j}|x_i-x_j|\le\delta\big\}
             \le C_{n,K}(\delta+R^{-1})^{1+\eta},
\end{equation}
with $0<\eta<1$ from \eqref{eq:tracegrowth}. In particular $M_n$
has no diagonal mass. It has locally bounded density off the diagonals.
\end{lemma}
\begin{proof}
Restricting the variance sum to $|z|_\infty,|w-z|_\infty\le R$ and,
for the upper bound, completing the square and summing
\eqref{eq:slide} on shells gives $s_R^2\asymp R^3\chi_R$.
Hence $b_R^2\asymp A_R^{-1}\le C R^{2-\eta}$. For
$t=(1+|z|_\infty)/R$, \eqref{eq:tracepower} gives
\begin{equation}\label{eq:point}
 b_R^2 G(z)\le C
 \begin{cases}
 t^{-2+\eta}&(t\le1),\\
 t^{-1}&(t\ge1).
 \end{cases}
\end{equation}
Use \eqref{eq:tracegrowth} below scale $R$ and \eqref{eq:slide}
above it. The same comparisons give a positive lower bound on
each compact annulus.

For $p(f)=\sup_x(1+|x|)^6|f(x)|$, tiling by cubes of side
$\lfloor R\rfloor$ and summing their $L^2$ norms gives
$\|X_R(|f|)\|_2\le Cp(f)$. Wick domination gives the $2k$-th
moment bound $(2k-1)!!(Cp(f))^{2k}$. These bounds imply tightness
on $\Sph'$ and uniform integrability. Explicitly, in the Hermite
basis $e_\nu$ the numbers $p(e_\nu)$ grow at most polynomially,
by the oscillator ladder identities and Sobolev embedding.
The expectation of $\sum_\nu(1+|\nu|)^{-m}|X_R(e_\nu)|^2$
is uniformly bounded for large fixed $m$ and bounded balls for this
norm are relatively compact for the norm with exponent $m+1$.
The latter space embeds continuously in $\Sph'$. Variance one
persists and the moment bound determines all joint test laws.
Lattice shifts approximating real translations suffice by the
uniform seminorm bound. The other symmetries hold on each mesh.

The moment measures are positive with uniform local mass bounds
by testing against products of nonnegative cutoffs. Thus convergence
on test products implies vague convergence. By stationarity
$M_2(\dd x,\dd y)=\dd x\,\nu(\dd(y-x))$ and
\begin{equation}\label{eq:displacement}
     \nu_R=(R^3/s_R^2)\sum_z G(z)\delta_{z/R}
                    \longrightarrow\nu\quad\text{vaguely}.
\end{equation}
Indeed testing $M_{R,2}$ against $\psi(x)\varphi(y-x)$ for compact
continuous tests gives the Riemann sum for $\psi$ times
$\nu_R(\varphi)$. Take $\int\psi=1$.

Fix $i<j$ in \eqref{eq:contact}. For Wick pairings joining $i,j$,
the cost of proximity is at most a constant times
\[
       \nu_R(Q_\delta)\le C\chi_{\max(1,R\delta)}/\chi_R
                     \le C'(\delta+R^{-1})^{1+\eta}.
\]
In every other pairing the two labels belong to independent pair
factors. On $K^2$ each coordinate marginal of $M_{R,2}$ gives
at most $C_K R^{-3}$ to a grid point by \eqref{eq:slide}.
Summing the second label within distance $\delta$ of the first
therefore costs $C_K(\delta+R^{-1})^3$. All other factors have
bounded mass on $K^2$. Sum over pairs to get \eqref{eq:contact}
by \eqref{eq:wick}. Applying the bound in slightly larger open
sets and sending $\delta$ to zero excludes all contacts.
Off the diagonals the density bound follows directly from
\eqref{eq:point} and \eqref{eq:wick}.
\end{proof}

\paragraph{Transfer matrices.}
Use a cylinder infinite along a lattice axis, free
in the other two directions. In a coordinate direction a transfer
matrix is $D(\bigotimes_v(e^{\beta_c ss'})_{s,s'=\pm1})D$, with
$D$ the exponential of half the within-slice bond weight. Divide
by the top eigenvalue. In the diagonal frame with coordinates
$(A,B,C)=(z_1+z_2,z_1-z_2,z_3)$ keep even $A$ slices, with a
fixed transverse rectangle in $B,C$. The parity of $B$ equals
that of $A$. Edges to the next slice change $B$ by $\pm1$ and
keep $C$ fixed, and within-slice edges are along $C$. The
even-to-odd transfer $J$ with half energies on the ends therefore
has transpose as the next transfer. Use $JJ^{\mathsf T}/\|J\|^2$
on even slices. Interchanging $A,B$ gives the other diagonal.
In both constructions the resulting $T$ is a positive semidefinite
contraction with a unit Perron vector $\Omega$. Taking free cylinder
length to infinity gives the expectations between these vectors by
the finite matrix Perron theorem. Width going to infinity at fixed
mesh gives the Gibbs state by uniqueness. At any finite width the
real spin moments are bounded by the full-lattice ones by Griffiths.

Write $\delta=1/R$ or $\sqrt{2}/R$ for a time step in physical
orthonormal coordinates. Let $V_j$ be multiplication by the spin
at the $j$-th transverse site. For grid gaps $u_j\in\delta\Z_{\ge0}$
the normalized expectation is
\begin{equation}
 H_m(\bm u)=b_R^m
 \lat{\Omega,V_1 T^{u_1/\delta}V_2\cdots T^{u_{m-1}/\delta}V_m\Omega}.
 \label{eq:transfer}
\end{equation}
Put $T^0=I$ for spins on one slice. Continue the positive gaps
jointly to $\rpart u_j>0$ by this formula, with $0^w=0$ for
$\rpart w>0$. The function is holomorphic and bounded by $b_R^m$
since every factor is a contraction.

\paragraph{Removing the width at fixed mesh.}\phantomsection\label{sec:transferwidth}
For $\rpart w>0$, $t^w$ is continuous on $[0,1]$ and zero
at the origin. Approximate it uniformly by polynomials with
zero constant term. By spectral calculus and telescoping, at
fixed $R$ we approximate \eqref{eq:transfer} uniformly in the
width by a finite linear combination of positive grid moments.
These converge by Gibbs uniqueness. This determines the
infinite-width values even at complex gaps. The crude bound
gives locally uniform convergence by normal families.

\begin{lemma}[Moving one group across a gap]\label{lem:chambers}
Use an axial or face-diagonal time direction. Suppose that two
groups of sites have a time gap at least $a>0$ in physical units
and that the sites within each group are separated by at least $a$
in Euclidean distance. Translate one group in the time direction,
keeping the order of the two groups. As a function of the new gap
the normalized moment has a bounded holomorphic interpolation on
$\rpart u>a/2$. The bound depends only on $a$ and the number of
sites. In a diagonal direction vary the gap by whole two-slice
steps, allowing either parity of the initial gap.
\end{lemma}
\begin{proof}
For the axial gap use $T^{u/\delta}$. In diagonal time include
both kinds of slices. On the direct sum of the two slice spaces put
\[
 S=\frac1{\|J\|}\begin{pmatrix}0&J\\ J^{\mathsf T}&0\end{pmatrix},
 \qquad
 f_{u,p}(t)=(\operatorname{sgn}t)^p |t|^{2u/\delta}
       \quad(t\ne0),\qquad f_{u,p}(0)=0 .
\]
Let $p$ be the parity of the number of single steps $2u/\delta$
in the original gap. At all grid gaps of this parity,
$f_{u,p}(S)=S^{2u/\delta}$ gives the transfer on the required
block. This is a holomorphic contraction for $\rpart u>0$.
For the \road{sec:transferwidth}{width limit}, approximate $f_{u,p}$
on $[-1,1]$ by polynomials of parity $p$ vanishing at zero.

For large $R$ split off a length $k\delta\in[a/8,a/5]$ at
each end of the gap. In diagonal time this removes $S^{2k}$
on each side, leaving $f_{u-2k\delta,p}(S)$. In either frame the
middle factor is contractive for $\rpart u>a/2$. Each squared
end norm is the normalized moment of the list with its
reflection, with minimum separation $a/4$ or more. Apply
\eqref{eq:point} and \eqref{eq:wick}. For bounded $R$ use
$b_R^m$ directly.
\end{proof}

\section{Local polynomial interpolation}
\label{sec:mesh}

\begin{lemma}[From grid lines to a complex box]\label{lem:gridchart}
Take a box in $d$ real variables with grid coordinates
$\{-l,\ldots,l\}^d$ for a positive integer $l$. Suppose that
on each coordinate line the grid values extend holomorphically
to the disc of radius $4l$ about zero with bound $A$. For
$1\le m\le c_d\sqrt l$ there is a polynomial $P_m$ of degree at
most $m$ in each variable with grid error $C_d A e^{-c'_dm}$
and bound $C_d A$ in a complex neighbourhood of the real box of
width $c'_d l$.
\end{lemma}
\begin{proof}
For $j=0,\ldots,m$ use $j+1$ nodes maximizing the absolute
Vandermonde determinant on the integer interval $[-l,l]$.
Each Lagrange cardinal function has magnitude at most one on the
grid by replacing its own node in that determinant. The
one-variable interpolation operator has grid norm at most $j+1$.
Taylor approximation on the line and reproduction of polynomials
give a one-coordinate grid error at most $C A(j+2)4^{-j}$.
Tensor interpolation $P_j$ on the box therefore has error
$C_d A(j+2)^d 4^{-j}$ by telescoping the $d$ operators.

A polynomial of degrees at most $m$ has sup norm on the real box
at most twice its grid sup norm. Apply the one-dimensional
polynomial Markov inequality in each variable and move a real
maximum to a nearest grid point, losing a fraction at most
$C_d m^2/l$ of the real supremum. Hence the real norms of
$P_j-P_{j-1}$, $j\ge1$, are bounded by
$C_d A(j+2)^d 4^{-j}$. After rescaling to $[-1,1]$, a polynomial
$P$ of degree at most $j$ grows on the Bernstein ellipse of
parameter $\rho>1$ by at most $\rho^j$. Apply the maximum
principle to $w^{-j}P((w+w^{-1})/2)$ on $|w|\ge1$, including
infinity. Apply this in each variable with $\rho^d=2$.
Summing the differences from $P_0$ bounds $P_m$ by $C_d A$
on the product of ellipses. Reduce $c'_d$ to fit the required
neighbourhood and the grid error.
\end{proof}

We will reuse the last step for other polynomials. Suppose
$P_j$, $1\le j\le m$, have degrees at most $D j$ per variable
and approximate the same bounded grid data to $C e^{-c j}$.
If $(Dm)^2/l$ is sufficiently small, the real bound for
$P_j-P_{j-1}$ is $C'e^{-cj}$ for $j\ge2$. Choose
$\rho^{dD}<e^{c/2}$ in the ellipse argument. Then all $P_j$
are uniformly bounded in a common complex neighbourhood, with
width a fixed fraction of $l$.

\begin{lemma}[Extrapolation along a line]\label{lem:gridmove}
Let $F$ be holomorphic and bounded by $A$ on $|z|<8r$.
Given $q+1$ increasing real nodes $t_j$ in $[-r,r]$ with
spacing at least $\lambda r/q$, $q\ge1$, their Lagrange
weights $w_j(z)$ satisfy, for $|z|\le2r$,
\begin{equation}\label{eq:gridmove}
 \sum_j|w_j(z)|\le C_\lambda^q,\qquad
 \left|F(z)-\sum_j w_j(z)F(t_j)\right|\le 2A\,2^{-q}.
\end{equation}
In particular if $|F|\le\epsilon\le A$ on a subinterval of
length $\lambda r$ then $|F|\le C A^{1-\alpha}\epsilon^\alpha$
on $|z|\le2r$ for some $\alpha>0$ depending only on $\lambda$.
\end{lemma}
\begin{proof}
The $j$-th weight is bounded by
$(3q/\lambda)^q/(j!(q-j)!)$ for $0\le j\le q$.
Sum and use $q!\ge(q/e)^q$. The remainder is the integral
of $F(w)/(w-z)$ times
$\prod_j (z-t_j)/(w-t_j)$ on $|w|=7r$ with measure
$\dd w/(2\pi\ii)$. Every factor costs at most $1/2$.
For the last assertion use equally spaced nodes and balance
$C_\lambda^q\epsilon$ with $A2^{-q}$, rounding up to a
positive integer. If $\epsilon=0$ let $q\to\infty$.
\end{proof}

\paragraph{Evaluation on consecutive nodes.}
Let $p=\lfloor R^{1/8}\rfloor$. We also use interpolation at an
arbitrary real position on a uniform grid from the $2p+1$ consecutive
nodes about its nearest node. At ties average the two rules.
In step units with nearest node zero the evaluation is at $|s|\le1/2$.
The cardinal weight at $k\ne0$, $|k|\le p$, has magnitude
\[
 \frac{|s|}{|s-k|}
 \frac{(p!)^2}{(p-k)!(p+k)!}
 \prod_{j=1}^p(1-s^2/j^2)\le \frac{C}{1+|k|}.
\]
This follows by factoring $\prod_{j=-p}^p(s-j)$.
The central weight is at most one. Thus this rule reproduces
polynomials of degree $2p$ and has evaluation norm $O(\log(2p))$.

\section{Analytic estimates for separated spin lists}
\label{sec:analyticlists}

Write $\mathcal C_n$ for the open set of ordered $n$-tuples
of pairwise distinct points of $\R^3$. Denote by $[x]$ any nearest
lattice point to $x$ and put
\[
 D_{R,n}(X)=b_R^n
 \lat{\prod_{j=1}^n\sigma_{[R x_j]}},\qquad
 X=(x_1,\ldots,x_n).
\]
\begin{lemma}[Uniform analytic approximation]\label{lem:tuplechart}
Fix $a>0$. About each configuration with minimum
separation at least $a$ there is a complex ball of fixed radius
on which, for each integer $1\le m\le R^{1/4}$, there is a
polynomial of total degree at most $3nm$ uniformly bounded there.
On a smaller concentric real ball the polynomial approximates
$D_{R,n}$ to $C e^{-cm}$ on the grid $R^{-1}\Z^{3n}$ and to
$C(e^{-cm}+1/R)$ throughout. The radii and constants depend only
on $n,a$, with no diameter restriction.
\end{lemma}

\begin{proof}
One translation along a suitable line will separate all small
projections at once. We construct the line by moving groups of
points along face diagonals.

\paragraph{Separated projections.}
Suppose first that every coordinate difference between distinct
points has magnitude at least $\tau>0$, with $\tau<a/4$.
Order the points in each coordinate. Use the first position and
successive gaps in each order, an integer change of basis with
determinant $\pm1$. In a small box in these variables, varying
one gap translates a group across a gap at least $\tau/2$.
Thus on each grid line the data have a bounded holomorphic
interpolation on a disc of four times the half-width, by
Lemma~\ref{lem:chambers} with separation $\tau/2$ and translation
invariance. Apply Lemma~\ref{lem:gridchart} in $3n$ variables
with spacing $1/R$ and $m^2/R=o(1)$. The total degree stays
at most $3nm$ in the original variables.

\paragraph{Moving all ties.}
At the given list $X$ enumerate the $d$ coordinate differences
of magnitude less than $a/10$. Suppose $d>0$. For each such
difference $\alpha$ in coordinate $i$, choose $j$ in which the
same pair differs by at least $a/2$. Its projections on
$v=e_i+e_j$ differ by at least $2a/5$. Bisect a largest gap between them. This puts the cut
at distance at least $a/(10n)$ from every projection.
Let $A_\alpha$ equal $v$ at the points on the later side and
zero at the others.

For each grid tuple $W$ near $X$, consider the grid data
\[
          D_{R,n}\Big(W+\sum_{\alpha=1}^d s_\alpha A_\alpha\Big)
                 \qquad(s_\alpha\in R^{-1}\Z).
\]
Use a small fixed box of $\bm s$ about zero. Each cut keeps
a gap of at least $a/(10n)$ in its own projection and all
points stay separated by at least $a/2$. On each grid line
in $s_\alpha$ use Lemma~\ref{lem:chambers} across its cut with
separation $a/(20n)$ in unit coordinates. Translation by $v/R$
moves by two diagonal slices, also at odd cut gaps. Taking the
box small enough for the fourfold discs, Lemma~\ref{lem:gridchart}
gives a polynomial $Q_{W,m}(\bm s)$ with grid error $C e^{-cm}$
and a uniform bound in a fixed complex neighbourhood of zero.

\paragraph{One common line.}\phantomsection\label{sec:commonline}
For $\bm k\in\{1,\ldots,d+1\}^d$ set $A=\sum_\alpha k_\alpha A_\alpha$.
Take $r>0$ uniformly small. Then $f_W(t)=Q_{W,m}(t\bm k)$
is bounded on $|t|\le8r$ and approximates $D_{R,n}(W+tA)$
to $C e^{-cm}$ at grid $t\in[-r,r]$. Indeed $\bm k$ is integral.
Also at $X+(r/2)A$ all points stay separated by $a/2$ and
differences of magnitude at least $a/10$ retain magnitude
at least $a/20$.

Choose $\bm k$ so that at this shifted list all $d$ small
differences have magnitude at least $r/4$. With the other
indices fixed, changing $k_\alpha$ by one changes difference
$\alpha$ by $\pm r/2$, so it excludes at most one value.
At most $d(d+1)^{d-1}<(d+1)^d$ choices are excluded.
Use the separated case at the shifted list. Shrink the box
about $X$ and take a fixed interval $I\subset[-r,r]$ about
$r/2$ so that all $W+tA$, $t\in I$, lie in its real
approximation ball.

\paragraph{Returning to the original tuple.}
For each $m$ let $P_m$ be the polynomial of this shifted chart.
Take $q=\max(1,\lfloor\epsilon m\rfloor)$ and choose $q+1$
nearly equally spaced grid nodes $t_j$ in $I$. Rounding
equally spaced nodes in the middle half gives the spacing
in Lemma~\ref{lem:gridmove} for a fixed $\lambda>0$ since
$m/R=o(1)$. Use the \emph{same} weights for every $W$.
The polynomial
\[
        \widetilde P_m(W)=\sum_{j=0}^q w_j(0)P_m(W+t_j A)
\]
has total degree at most $3nm$. On the grid its error is at most
\[
       C2^{-q}+ C C_\lambda^q e^{-cm}\le C'e^{-c'm}
\]
by \eqref{eq:gridmove} applied to $f_W$ and the two grid estimates
at the common nodes, choosing $\epsilon>0$ small enough.
The complex bound follows from the ellipse argument after
Lemma~\ref{lem:gridchart}, applied to this sequence through
degree parameter $m$ in a grid box of fixed physical size.
The data there are bounded by \eqref{eq:point} and \eqref{eq:wick}.
In each use a grid centre within $O(1/R)$ of the prescribed
centre suffices after shrinking the final ball.

On a smaller ball Cauchy's estimate gives the rounding error
$O(1/R)$.
Bounded $R$ are harmless by $b_R\le CR$.
\end{proof}

On any field subsequence converging as in Lemma~\ref{lem:contacts},
take $m=\lfloor R^{1/4}\rfloor$ and apply normal families on small
balls. The limiting analytic functions are uniquely determined as
densities of $M_n$ there, since on the grid the error tends uniformly
to zero and the volume factors in \eqref{eq:field} give Riemann
sums. Thus $D_{R,n}$ converges locally uniformly to the analytic
density $F_n$ on distinct points. Any bounded change of rounding
has the same limit.
For the covariance density in the displacement variable
this proves, by \eqref{eq:point} and the lower comparison there,
\begin{equation}\label{eq:planedensity}
  0<F_2(0,x)\le C\big(|x|^{-2+\eta}+|x|^{-1}\big)\qquad (x\ne0).
\end{equation}
In particular its restriction to any plane is locally integrable.

\paragraph{The relative change in a pair.}
For $z\in\Z^3\setminus\{0\}$ and $|v|\le |z|/2$,
\begin{equation}\label{eq:fusegrad}
 |G(z+v)-G(z)|\le C (|v|/|z|)\, A_{|z|}.
\end{equation}
Use Lemma~\ref{lem:tuplechart} at scale $R=|z|$ with
$m=\lfloor R^{1/4}\rfloor$. On each fixed chart the first
derivative is bounded by Cauchy's estimate and the grid error
is $O(R^{-1})$. For nonzero integer $v$ with $|v|/R$ smaller
than the chart radius this gives the bound since $b_R^{-2}\asymp A_R$.
For larger $|v|/R$ use \eqref{eq:slide} at both points.

\section{Rotation of the covariance}\label{sec:pairangle}

To improve the growth exponent we need rotation invariance only
for the pair. We prove it with one time gap. The improved exponent
will then let us continue all gaps together in \chap{rotations}.

\begin{proposition}[Symmetry needed for the fourth cumulant]
\label{prop:pairangle}
Every limit in Lemma~\ref{lem:contacts} is reflection positive
across coordinate planes. Its covariance $K(x)=F_2(0,x)$ is
radial.
\end{proposition}
\begin{proof}
Condition on the spins in a lattice coordinate plane. The two
halves are independent with reflected conditional laws. Thus
reflection positivity holds for polynomials in tests in the
open half-space. Pass to the limit through planes at zero and
use stationarity. The exponential moment bounds give density of
polynomials by Fourier uniqueness on each finite set of readings,
then on their generated sigma field.

\paragraph{One complex time.}
Fix a coordinate two-plane, its perpendicular unit axis $e$ and
$y\in\R$. Write $e_\theta$ for the unit direction at angle $\theta$
in the plane. For $\gamma\in(\pi/4)\Z$ use $e_\gamma$ as time,
and put
\[
 K_\gamma(t,x)=K(t e_\gamma+x e_{\gamma+\pi/2}+y e).
\]
For each real $x$ this extends holomorphically in $t$ to
$\rpart t>0$, with
\begin{equation}\label{eq:onegap}
         |K_\gamma(t,x)|\le C(1+(\rpart t)^{-2}).
\end{equation}
Indeed approximate the transverse coordinates on the transfer grid
of \sect{sec:real}, with the even subgrid in the diagonal frame.
For $u=\rpart t$ split the real part of the power in \eqref{eq:transfer}
equally at its two ends. The imaginary power is a contraction.
By Cauchy--Schwarz each squared end norm is bounded by the
normalized axial or diagonal pair at time
$\delta\lfloor u/\delta\rfloor$, by spectral monotonicity.
Griffiths and \eqref{eq:point} give the bound, including the
zero step by $b_R\le CR$. First remove the width by
\eqref{eq:transfer} and the polynomial approximation in
\road{sec:transferwidth}{the fixed mesh argument}. Now take the
field subsequence by normal families. The time grids become
dense, so \sect{sec:analyticlists} identifies every real
positive-time value and hence the extension. The same argument
with varying transverse coordinates gives continuity in $x$.

\paragraph{An entire periodic average.}
For $r,\lambda>0$ average the log radius,
\[
 A(\theta)=\sqrt{\lambda/\pi}\int_{\R} e^{-\lambda l^2}
                     K(r e^l e_\theta+y e)\,\dd l .
\]
Near each real angle choose $\gamma$ so that for $s=\theta-\gamma$
both $\sin s$ and $\cos s$ are positive and bounded below.
The choice is possible with a fixed margin since the frames
are spaced by $\pi/4$. Substitute $e^v=r e^l\sin s$. For complex
$z$ in the resulting vertical strip, now put $s=z-\gamma$.
The continuation is
\[
 \sqrt{\lambda/\pi}\int_{\R}
   \exp\big(-\lambda(v-\log(r\sin s))^2\big)
           K_\gamma(e^v\cot s,e^v)\,\dd v .
\]
Indeed $\rpart\sin s>0$ and $\rpart\cot s>0$. Use the principal
logarithm. With $w=v-\log(r|\sin s|)$ one has
$\rpart(e^v\cot s)\ge c r e^{w-|\ipart z|}$, by
$\rpart\cot s=\sin(2\rpart s)/(2|\sin s|^2)$.
The absolute Gaussian is bounded by $C_\lambda e^{-\lambda w^2}$.
Thus \eqref{eq:onegap} gives locally uniform domination and
$|A(z)|\le C_{r,\lambda}e^{2|\ipart z|}$.
The strips agree on real overlaps, giving an entire function
of period $\pi/2$ by cubic symmetry. Its Fourier modes are in
$4\Z$. Shifting the contour to either height shows that only
the constant mode survives. Send $\lambda\to\infty$, using
\eqref{eq:planedensity} for the tails. This gives invariance
under rotations in each coordinate two-plane.
\end{proof}

%% file: 04-separator.tex
\chapter{Prediction on a sphere}\label{ch:separator}
\begin{chapterguide}
Compare the loss from deleting a shell with the variance explained
by one positive average on it. For one bound we minimize over
subgraphs and estimate how often a component leaves the shell.
For the other, use positive prediction from \chap{lattice}.
If the normalized fourth tends to zero, the two bounds agree
on radial tests and force the \road{eq:spheremean}{spherical mean}.
\par\smallskip
\road{sec:cutcompare}{The minimum over subgraphs}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:erasure}{The cost of erasing one component}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:depletedarm}{Reaching a plane after bond deletions}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:shellprediction}{From a shrinking shell to a sphere}.
\end{chapterguide}

\section{The minimum over subgraphs}\label{sec:cutcompare}

Write $G_c,J_c$ for the full critical correlations. Use maximum
distance, fix $L\ge1$ and put
\[
 X=\chi_R,\quad N=R^3,\quad
 V=Q_{LR}\cap\Z^3,\quad V^+=Q_{(L+1)R}\cap\Z^3,\quad
 Y=\one_V,\quad Y^+=\one_{V^+}.
\]
Our measure of the fourth cumulant at $R\ge1$ is
\begin{equation}\label{eq:block}
          \delta=\frac{J_c(Y^+,Y^+,Y^+,Y^+)}{(NX)^2}.
\end{equation}
As usual $G_{D-T}(f,f)$ omits the coefficients in $T$.

\begin{theorem}[Prediction and deletion]\label{thm:reversecut}
Let $D$ be any finite subgraph of the critical lattice with
couplings at most $\beta_c$. Take $T\subset V$ and $0\le f\le Y$.
Let $1\le s\le R$. For any signed predictor $b$ with
$|b|\le Y$ and $(l+Q_s)\cap\Z^3\subseteq T$ for each $l\in\supp b$,
\begin{equation}\label{eq:reversecut}
 G_{D-T}(f,f)\le G_D(f-b,f-b)
              + C_L X\|b\|_{\ell^1}
                    \left(\delta\,\frac{A_s}{A_R}\right)^{1/4}.
\end{equation}
The estimate passes to free exhaustion. In the other direction
Theorem~\ref{thm:positivecut} gives, for $B\ge0$ supported in $T$,
\begin{equation}\label{eq:forwardcut}
 G_D(f,f)-G_{D-T}(f,f)\le M^2G_D(B,B)
 \quad\text{if}\quad G_D(f,l)\le M G_D(B,l)\quad(l\in T)
\end{equation}
with $M\ge0$.
\end{theorem}

\begin{proof}
For $0\le t\le1$ let $u=f-tb$ and minimize
\[
     m(t)=\min_{B\subseteq T}G_{D-B}(u,u).
\]
It is the minimum of finitely many quadratics. At any $t$
take a minimizing graph $H$ and write $A=G_H$. We claim
\begin{equation}\label{eq:minrow}
     |(Au)_l|\le C_L X\left(\delta\,\frac{A_s}{A_R}\right)^{1/4}
                          \qquad(l\in\supp b).
\end{equation}
There is nothing to show at a deleted site. Otherwise take the
component $C_l$ of $l$ in two independent sourceless currents
on $H$, and put $\Delta_l A=A-G_{H-C_l}$. The two estimates
proved in \sect{sec:erasure} are
\[
 \E_l\Delta_l A(u,u)=(Au)_l^2,\qquad
 \E_l[\Delta_l A(Y,Y)^2]\le C_L N X^3\delta .
\]
Here $\E_l,\PP_l$ refer to these two currents.

If $C_l\subseteq T$, deleting it is an admissible change and
$\Delta_l A(u,u)\le0$ by minimality. On escape use the
entrywise inequality $\Delta_l A\ge0$ and $|u|\le2Y$.
Cauchy--Schwarz gives
\[
  (Au)_l^2\le 4\E_l[\Delta_l A(Y,Y)\one_{\{C_l\not\subseteq T\}}]
     \le C_L (N X^3\delta)^{1/2}\PP_l(C_l\not\subseteq T)^{1/2}.
\]
By Corollary~\ref{cor:depletedarm} with both marks at $l$,
this last probability is at most $C A_s$ even in the
minimizing graph. Since $A_R=X/N$, this proves \eqref{eq:minrow}.

Wherever the minimum is differentiable its derivative is
$-2\sum_l b_l(Au)_l$ for any minimizer. At zero,
$m(0)=G_{D-T}(f,f)$ by Griffiths and $f\ge0$. At one,
$m(1)\le G_D(f-b,f-b)$. Integrating \eqref{eq:minrow}
proves \eqref{eq:reversecut}. For \eqref{eq:forwardcut}, every
nonnegative predictor $\lambda$ on $T$ satisfies
\[
  G_D(f,\lambda)\le M G_D(B,\lambda)
     \le M\sqrt{G_D(B,B)G_D(\lambda,\lambda)}.
\]
Use \eqref{eq:positiveloss}.
\end{proof}

\section{The cost of erasing one component}\label{sec:erasure}

\subsection{The first and second moments}
The key point is that a fourth cumulant bounds a \emph{square}
of a loss in a covariance row. We use the row calculation of
\cite{onebubble}, then sum with Cauchy--Schwarz.

\begin{lemma}[One erasure]\label{lem:erasure}
On any finite zero-field ferromagnet $H$ let $A=G_H$.
For a vertex $l$ define $C_l$ and $\Delta_l A$ as above.
For any nonnegative test $Y$,
\begin{align}
  \E_l\Delta_l A(a,b)&=A(a,l)A(l,b),\label{eq:erasurefirst}\\
  \E_l[\Delta_l A(i,Y)^2]&\le A(i,l)J_H(i,l,Y,Y),\label{eq:jump}\\
  \E_l[\Delta_l A(Y,Y)^2]&\le A(l,Y)J_H(l,Y,Y,Y).
                                                    \label{eq:erasuresecond}
\end{align}
\end{lemma}
\begin{proof}
Put $A'=A-\Delta_l A$. Expose $C_l$ in the two vacua.
Replacing one exterior vacuum by a current with sources $ab$
multiplies its weight by $A'(a,b)$. Thus
\[
  \E_l A'(a,b)=A(a,b)\PP^{ab,0}(l\notin C_{ab}).
\]
This gives \eqref{eq:erasurefirst} by \eqref{eq:visit}.
On the same exterior count a visit to $i$, obtaining
\[
 \E_l[A'(a,i)A'(i,b)]
      =A(a,b)\PP^{ab,0}(i\in C_{ab},\,l\notin C_{ab}).
\]
Subtract this from the weight $A(a,i)A(i,b)$ of all visits
to $i$. Expanding the left after subtraction and using
\eqref{eq:erasurefirst} gives
\begin{align*}
 A(a,b)\PP^{ab,0}(i,l\in C_{ab})
    &= A(i,l)\{A(a,i)A(b,l)+A(a,l)A(b,i)\}\\
    &\quad -\E_l[\Delta_l A(i,a)\Delta_l A(i,b)] .
\end{align*}
The first term is precisely the first term of \eqref{eq:visits}.
Comparing the two remainders gives
\begin{align*}
 \E_l[\Delta_l A(i,a)\Delta_l A(i,b)]
   &=A(a,b)\E^{ab,0}\big[(A(i,l)-G_{H-C_{ab}}(i,l))^2\big]\\
   &\le A(i,l)J_H(a,b,i,l)
\end{align*}
by Griffiths and \eqref{eq:firstloss}. This includes all
coincidences. A zero source mass contributes zero.
Sum with $Y_aY_b$ for \eqref{eq:jump}. By the triangle
inequality in $L^2$ and Cauchy--Schwarz,
\[
  \|\Delta_l A(Y,Y)\|_2
       \le\sum_i Y_i\sqrt{A(i,l)J_H(i,l,Y,Y)}
       \le\sqrt{A(l,Y)J_H(l,Y,Y,Y)} .
\]
\end{proof}

\subsection{Comparison with the full critical fourth}

We recall the fourth-order case of the comparison of
Camia, Jiang and Newman \cite[Theorem~1]{cjn}. See their
unrefereed correction \cite[Theorem~1 and (15)]{cjner}.
Here is a proof from the sum of two spin copies.

\begin{lemma}[Monotonicity]\label{lem:mono}
For site arguments $J$ is nondecreasing in each coupling of
a finite zero-field ferromagnet. For the graphs $H$ in the
proof of Theorem~\ref{thm:reversecut} and $l\in V$,
\begin{equation}\label{eq:erasurebulk}
       G_H(l,Y)J_H(l,Y,Y,Y)\le C_L N X^3\delta .
\end{equation}
\end{lemma}
\begin{proof}
On a finite graph $D$ write $G=G_D$. For real fields $h$
put $\Phi_D(h)=\E_D e^{h\cdot\sigma}$ and
$m_D(v;h)=\partial_{h_v}\log\Phi_D(h)$, with $m_D$ zero
at absent vertices. Take the two copies $X,X'$ and sum
$\Sigma$ of \sect{sec:replica}. For the fixed bond $e=xy$ let
$\vec e=\{(x,y),(y,x)\}$ be its two orientations. Symmetrize the covariance, then apply
\eqref{eq:sumdelete} with test $\Sigma_v e^{h\cdot\Sigma}$.
Writing $D'=D-C_{ua}$ in the marked law gives
\begin{align*}
 \partial_{h_a}\langle\sigma_x\sigma_y\rangle_{D,h}
  &=\frac{\sum_{(u,v)\in\vec e}\E[(X_u-X'_u)(X_a-X'_a)
                            \Sigma_v e^{h\cdot\Sigma}]}
         {4\Phi_D(h)^2}\\
  &=\sum_{(u,v)\in\vec e}G(u,a)\E^{ua,0}
   \left[m_{D'}(v;h)\left(\frac{\Phi_{D'}(h)}{\Phi_D(h)}\right)^2\right].
\end{align*}
The mean is odd with first derivative $G_{D'}(v,\cdot)$
and third derivative $-2J_{D'}(v,\cdot,\cdot,\cdot)$ at zero.
The squared ratio is even, equals one at zero and has Hessian
$2(G_{D'}-G)$. Take three derivatives in $z,w,b$ at zero and
multiply by $-1/2$. Since the bond mean is the $K_e$ derivative
of the log partition function, this gives
\begin{align*}
 \partial_{K_e}J_D(a,z,w,b)
  &=\sum_{(u,v)\in\vec e}G(u,a)\E^{ua,0}\left[J_{D'}(v,z,w,b)\right.\\
  &\hspace{17mm}\left.{}+\sum_{\rm cyc}G_{D'}(v,z)
                           (G-G_{D'})(w,b)\right]\ge0 .
\end{align*}
The cycle is over $(z,w,b)$ with multiplicities. Use
\eqref{eq:meet} and Griffiths for the sign. Adding isolated
vertices also preserves the comparison by independence, since
the only new nonzero entries are $J(x,x,x,x)=1$. Hence
$J_H\le J_c$ entrywise.

Now translate $l$ by every $\tau\in Q_R\cap\Z^3$. There are
at least $N$ distinct translates, and $V+\tau\subset V^+$.
By positivity and translation invariance,
\[
 N J_H(l,Y,Y,Y)\le N J_c(l,Y,Y,Y)\le J_c(Y^+,Y^+,Y^+,Y^+).
\]
Also $G_H(l,Y)\le C_L X$ by \eqref{eq:slide}. This proves
\eqref{eq:erasurebulk}.
\end{proof}

\section{The cost of reaching a plane after arbitrary bond deletions}
\label{sec:depletedarm}

For a source pair $uv$ write $C(u,v)$ for the component of
$u$ in that current plus an independent vacuum, marking $u$
also when $u=v$. We need control of excursions of $C(u,v)$
both in the minimizing graph of Theorem~\ref{thm:reversecut}
and after revealing other components in \chap{fourth}. Either
operation can leave arbitrary holes.

Let $L$ have a distinguished boundary set $P$. Make a second
copy with the same couplings, identifying just the vertices
of $P$, and allow extra ferromagnetic bonds and sites on the
second side. Call the union $H$ and the image of $x$ on
the second side $x'$. Keep the two copies of any bonds in
$P$ separate. All couplings can be arbitrary nonnegative
finite numbers and all graphs in this construction are finite.

\begin{theorem}[One larger half]\label{thm:depletedarm}
For $u,v$ on the first side off $P$, in a current
with sources $uv$ and a vacuum on $H$, write $C_u$ for
the component of $u$ in the sum. Use a marked vertex also
for $u=v$. Then
\begin{align}
  G_H(u,v)\Pr_H^{uv,0}(C_u\cap P\ne\varnothing)
   &\le 2\big(G_H(u,v')+G_H(v,u')\big),\notag\\
  \Pr_H^{0,0}(C_u\cap P\ne\varnothing)
   &\le 2G_H(u,u').
 \label{eq:depletedarm}
\end{align}
The left sides can be evaluated with any of the second-side
bonds weakened or deleted, the same right sides retained.
On a zero normalizer take the mass of the event to be zero.
\end{theorem}

\begin{corollary}[Excursions outside a box]\label{cor:depletedarm}
In any finite subgraph $D$ of the cubic lattice
with couplings between zero and $\beta_c$, if $u,v$ lie
inside a coordinate box at distance at least $r\ge1$ from
its exterior, then
\begin{equation}
 G_D(u,v)\Pr_D^{uv,0}(C_u\text{ reaches the exterior})
                           \le C A_r .
\label{eq:depleted}
\end{equation}
In particular this bounds the corresponding mass for a
single current, since adding a vacuum can only add edges.
\end{corollary}
\begin{proof}
Take the six planes just outside the box. On each put all
vertices needed on a sufficiently large symmetric finite box,
with zero strengths where necessary. Put the original in-plane
bonds on the second side and the actual bonds strictly on
the first side, including the ones joining it to the plane,
in $L$. On the second side keep the reflected copy of $L$
with exactly the first-side strengths. Use separate parallel
bonds to bring the total on each second-side edge to $\beta_c$,
including missing edges. Merging parallel bonds preserves the
law of the total current by the binomial formula. Weakening
only second-side bonds now recovers the original graph.
Use the theorem, Griffiths and the full-lattice pair comparison at distances
at least $2r$. Sum the six estimates. An independent vacuum
only adds occupied edges.
\end{proof}

\subsection{Changing the graph of one current}

We use the following comparison here for a plane and in
\chap{fourth} for the complement of a random set.

\begin{lemma}[Misses on two graphs]\label{lem:twographs}
On a finite vertex set take graphs $D_0,D_1$ with couplings
$0\le K^0\le K^1$ agreeing on edges internal to $T^c$. Missing
bonds have strength zero. Fix $u,v\notin T$, possibly equal.
Let $m_{ij}$ be the mass of a miss of $T$ by the marked
component with sources $uv$ on $D_i$ and a vacuum on $D_j$,
using denominator $Z_{D_i}Z_{D_j}$. Then
\begin{equation}\label{eq:twomiss}
       m_{11}\le m_{10}=m_{01}\le\sqrt{m_{00}m_{11}} .
\end{equation}
\end{lemma}
\begin{proof}
On a miss the marked component is some $B\subseteq T^c$.
Its internal weight $w(B)$ is common to the four choices.
The vacant cut gives
\[
     m_{ij}=\sum_B w(B) z_i(B) z_j(B),\qquad
     z_i(B)=Z_{D_i-B}/Z_{D_i}.
\]
Here $z_1(B)\le z_0(B)$, since increasing a bond adds no more
to the log partition function on the deleted graph than on
the whole graph by Griffiths. Now use Cauchy--Schwarz.
\end{proof}

For the plane take $D_0=L$ with the extra sites isolated,
$D_1=H$ and $T$ the whole second side, including $P$.
A hit is exactly a visit to $P$. Thus the hit mass on two
copies of $H$ can only increase upon restoring second-side
bonds, since the total mass increases and the miss mass
decreases. This gives the comparison for weakened bonds
in Theorem~\ref{thm:depletedarm}.

Take the $uv$ current on $H$ but the vacuum on $L$ alone.
Denote the hit mass in this experiment by
$M_{uv}=G_H(u,v)-m_{10}$. Since
$2m_{10}\le m_{00}+m_{11}$ and $m_{00}\le G_H(u,v)$,
\begin{equation}\label{eq:onelargehit}
        G_H(u,v)\Pr_H^{uv,0}(C_u\cap P\ne\varnothing)
                =G_H(u,v)-m_{11}\le2 M_{uv}.
\end{equation}
Whether $u$ reaches $P$ can be checked entirely on the first
side. By parity $v$ then also reaches $P$, possibly in a
different first-side component.

\noindent\begin{minipage}[c]{.45\linewidth}
\centering
\begin{tikzpicture}[x=8.2mm,y=7.2mm,font=\small]
  \fill[link!7] (-3.05,-1.52) rectangle (0,1.55);
  \draw[ruleline,densely dashed] (0,-1.58)--(0,1.68) node[above,ink] {$P$};
  \foreach \i in {-1,1}{
    \draw[ink] (0,1)--(1.3*\i,1)--(2.5*\i,1)--(2.5*\i,-1)
          --(1.3*\i,-1)--(0,-1) (1.3*\i,1)--(1.3*\i,-1);
    \foreach \j in {-1,1}{
      \fill[ink] (2.5*\i,\j) circle (1.55pt)
                 (1.3*\i,\j) circle (1.55pt);
    }
  }
  \draw[ruleline,densely dotted,very thick] (2.5,1)--(3.55,0)--(2.5,-1);
  \fill[ruleline] (3.55,0) circle (1.6pt);
  \foreach \j in {-1,1}
    \filldraw[draw=ink,fill=white,thick] (0,\j) circle (2pt);
  \node[left] at (-2.5,1) {$u$};
  \node[left] at (-2.5,-1) {$v$};
  \node[above] at (2.5,1) {$u'$};
  \node[below] at (2.5,-1) {$v'$};
  \node[ink] at (-1.83,1.98) {$L$};
  \node[ink] at (1.83,1.98) {$L'$};
  \node[link] at (-1.85,-2.04) {$X,Y$};
  \node[link] at (1.85,-2.04) {$Z$};
  \draw[link,semithick,->] (1.56,-2.3) to[bend left=25] (-1.46,-2.3);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.51\linewidth}
In $M_{uv}$ the vacuum on $L$ gives $X$. The current on
$H$ gives $Y$ on $L$ and $Z$ on the reflected copy $L'$.
Fix all counts on extra bonds, shown dotted. Fold $L'$ onto
$L$. At each bond fix the total of the three counts and
label its copies. The three strengths agree, so all allocations
have the same weight with one factorial per total.
\end{minipage}\par\medskip

\subsection{Three colours and the first boundary site}

\begin{lemma}[The first boundary site]\label{lem:threecolourplane}
Take any finite multigraph $E$ of labelled
edges, boundary vertices $P$, and $u,v$ off $P$.
Colour each edge $X,Y$ or $Z$. Require $\partial X=0$,
and require $\partial Y$ off $P$ to be $\{u\}\triangle\{v\}$.
There is no constraint on $Z$ or on the parity of $Y$ at $P$.
Let $N_{uv}$ count the colourings in which $u$ reaches
$P$ in $X\cup Y$. Let $L_u$ count all colourings with
$\partial X=0$ and $\partial Y$ off $P$ equal to $\{u\}$.
Then
\[
          N_{uv}\le L_u+L_v,\qquad N_{uu}\le L_u .
\]
\end{lemma}

\begin{proof}
Order $P$. Given a hit, let $p$ be the first vertex of $P$
reached from either mark in $X\cup Y$. Charge it to a mark
reaching $p$, preferring $u$ in a tie. We inject the colourings
charged to $u$ into those counted by $L_u$. This also treats
$u=v$.

\paragraph{Fixing the first hit.}
Set $S=\{q\in P:q<p\}$. Switch $X,Y$ along a path from
$u$ to $p$ chosen from $X\cup Y$ alone. Then
\[
  \partial X=\{u,p\},\qquad
  (\partial Y)\setminus P=\{v\},\qquad
  u,v\text{ both miss }S\text{ in }X\cup Y.
\]
The fixed $X$ now connects $u$ to $p$ by parity. Let $B$ be
the union of all components of $S$ in $X\cup Y$. It misses
$u,v,p$, and every edge leaving it is $Z$.

\paragraph{The parity cut with free boundary.}\phantomsection\label{cut:arm}
Keep $X$ fixed, along with all colours on edges meeting $B$.
On the remaining edges outside $X$ a bit chooses $Y$ or $Z$.
Use the \road{cut:current}{binary code calculation} with the
rows of $P$ omitted from the incidence matrix $D$. Those rows
must stay free because only $Y+Z$ is constrained at $P$ in
the folded current. Writing $y$ for the bits of $Y$, we have
\[
                Dy=\mathbf1_v.
\]
Choose one solution $y_0$ from $D$ and $v$ alone, taking
the first in a fixed order. The given colouring guarantees
existence. The translation $y\mapsto y+y_0$ takes this affine
space bijectively onto $\ker D$. It removes the source $v$
without changing $X$ or the components of $S$.

\paragraph{Recovering the colouring.}
The first vertex reached from $u$ is still $p$. Switch $X,Y$
on the prescribed path from $u$ to $p$ for the \emph{new}
union. Now $X$ is even and $Y$ has just $u$ off $P$.
From this image recover $p$ as the first hit from $u$.
Undo the last switch, read off $B,X$ and hence $D$, add the
same $y_0$, then undo the first switch. This proves injectivity
with no factor $|P|$. For distinct marks the charge to $v$
similarly gives at most $L_v$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:depletedarm}]
In the folded experiment the source condition at $P$
fixes only the parity of $Y+Z$ after the extra bonds have
been fixed. This parity is already determined by the totals
since $X$ is even. Off $P$ the totals and $\partial Y$
determine $\partial Z$. Thus for compatible totals the mixed
hit count is exactly $N_{uv}$.

For $u=v$ the change from $N_{uu}$ to $L_u$ adds $u$
to $Y$ and toggles $u'$ in the second-side current.
The plane constraint is unchanged. With the same weights
the upper count therefore gives at most $G_H(u,u')$ after
summation and division by $Z_LZ_H$. For distinct marks use $N_{uv}\le L_u+L_v$.
In passing directly to $L_u$ we remove $v$ from the boundary
of $Y$ off $P$. This toggles $v'$ in the second-side current,
giving the source pair $u,v'$ on $H$. The other term gives
$v,u'$. In both cases an incompatible original total contributes
zero on the left. Thus
\[
       M_{uu}\le G_H(u,u'),\qquad
       M_{uv}\le G_H(u,v')+G_H(v,u').
\]
Use \eqref{eq:onelargehit} to finish.
\end{proof}

\subsection{Passing to the lattice}\label{sec:currentlimit}

We use \eqref{eq:depleted} to pass from finite graphs to the
full lattice with the marked component retained. Denote that
component in the current with sources $uv$ and a vacuum by $C(u,v)$.
For a fixed finite edge set $I$ and prescribed counts $m$ on $I$,
\eqref{eq:current} gives
\[
 \PP_D^A(n|_I=m)=
 \left(\prod_{e\in I}\frac{K_e^{m_e}}{m_e!}\right)
 \frac{\big\langle\sigma_{A+\partial m}
                \exp(-\sum_{e=xy\in I} K_e\sigma_x\sigma_y)
       \big\rangle_D}{\langle\sigma_A\rangle_D}.
\]
Indeed the exponential removes the edges $I$ from the remaining
partition sum, including the change of its normalization. Both
moments have limits independent of the exhaustion by convergence
of finite marginals. For any fixed even source set on the connected
lattice the denominator has a positive lower bound in all sufficiently
large boxes. The factorial weights therefore also justify summing over
any parities. This defines the limiting current law by consistency.
By \eqref{eq:depleted} the mass reaching the exterior of an
enclosing cube tends to zero for each fixed pair of marks,
uniformly in the finite graph. The corresponding probability
does so as well when the limiting pair is positive. Thus the marked
component is almost surely finite and its full law converges in
free exhaustion. This also gives tightness for the component in the single
source current, which is contained in $C(u,v)$.

\section{From a shrinking shell to a sphere}\label{sec:shellprediction}

Suppose that along a sequence $R\to\infty$,
\begin{equation}\label{eq:tight}
     \mu_R=X^{-1}\sum_zG_c(0,z)\delta_{z/R}
      \longrightarrow \mu=k(|x|)\dd x\quad\text{vaguely},
      \qquad \delta\longrightarrow0\quad\text{for every fixed }L .
\end{equation}
Here and in the rest of this chapter $|x|$ is Euclidean.
Assume $k$ is positive and
continuous off zero. By \eqref{eq:point} and $s_R^2\asymp NX$
we have $k(t)\le C t^{-2+\eta}$ for $0<t\le1$.
Write $\omega$ for uniform probability on $S^2$. For $r,t>0$
define
\begin{equation}\label{eq:spherekernel}
 B_r(t)=\int_{S^2} k(|t e_1-rn|)\,\dd\omega(n)
       =\frac{1}{2rt}\int_{|t-r|}^{t+r} u k(u)\,\dd u .
\end{equation}
Indeed $e_1\cdot n$ is uniform on $[-1,1]$. The power $\eta>0$
makes $u k(u)$ integrable at zero. Thus $B_r(t)$ is jointly
continuous, including on the diagonal, with $c_r=B_r(r)>0$.

For smooth radial $f,g$ of compact support write $f_R(z)=f(z/R)$,
\[
 P_f(t)=\int_{\R^3} f(x)k(|x-t e_1|)\,\dd x,\qquad
 (f,g)_\mu=\int f(x)P_g(|x|)\,\dd x .
\]
By \eqref{eq:tight},
\begin{equation}\label{eq:radialrows}
 \frac{G_c(f_R,l)}{X}=P_f(|l|/R)+o(1),\qquad
 \frac{G_c(f_R,g_R)}{NX}\longrightarrow(f,g)_\mu .
\end{equation}
The first convergence is uniform on compact sets of $l/R$,
since the translates of $f$ there form a compact family in
uniform norm with common compact support. The second follows
by a Riemann sum.

\begin{proposition}[One shell average]\label{prop:spherecut}
For $0<h<\min(1,r/4)$ delete $T_h=\{l\in\Z^3:\big||l|/R-r\big|<h\}$.
For every nonnegative smooth radial $f$ of compact support,
\begin{equation}\label{eq:spheredelete}
 \limsup_{R\to\infty}
 \left|\frac{G_c(f_R,f_R)-G_{-T_h}(f_R,f_R)}{NX}
                        -\frac{P_f(r)^2}{c_r}\right|\le C_{f,r}h^\eta .
\end{equation}
Here $G_{-T_h}$ is the free pair after deletion.
\end{proposition}

\begin{proof}
Take a smooth nonnegative radial $b$ of integral one supported
in $\big||x|-r\big|<h/2$ and set $B(l)=b(l/R)$. For large $R$
let $m,M$ be the minimum and maximum on $T_h$ of
$G_c(f_R,l)/G_c(B,l)$. For $\rho=m$ or $M$ we claim that
\[
 \rho=\frac{P_f(r)}{c_r}+O_{f,r}(h^\eta)+o_R(1),\qquad
 \frac{G_c(B,B)}{NX}=c_r+O_r(h^\eta)+o_R(1)
\]
where $o_R(1)$ is for fixed $h$. Indeed $P_b(t)$ is a
probability average of $B_s(t)$ with $|s-r|<h/2$. For these $s$
and $|t-r|\le h$, \eqref{eq:spherekernel} gives
\[
 |B_s(t)-c_r|\le C_r\left(h+\int_0^{2h}u k(u)\,\dd u\right)
                \le C'_r h^\eta .
\]
The first term covers the upper endpoint and the prefactor.
Also $P_f(t)=P_f(r)+O_{f,r}(h)$ by moving the smooth test.
Use \eqref{eq:radialrows} and the positive lower bound on $B_s(t)$
on this compact set.

Now \eqref{eq:forwardcut} gives the upper bound with $M$.
For the lower one use \eqref{eq:reversecut} with predictor
$mB$. At fixed $h$, $m$ is bounded and the predictor has
a buffer $s\asymp hR$ in maximum distance. Choose $L$ large
enough and divide both tests by a fixed constant depending
on $f,h$ to meet the size bounds. The error is $o(NX)$ since
$\|B\|_{\ell^1}=O(N)$, $A_s/A_R=O_h(1)$ and $\delta\to0$.
As $G_c(f_R,B)\ge mG_c(B,B)$, we get
\[
 m^2G_c(B,B)-o(NX)
 \le G_c(f_R,f_R)-G_{-T_h}(f_R,f_R)
 \le M^2G_c(B,B).
\]
This proves \eqref{eq:spheredelete}.
\end{proof}

\begin{corollary}[A spherical mean]\label{cor:separator}
Under \eqref{eq:tight}, for every $r>0$,
\begin{equation}\label{eq:spheremean}
           k(|x|)=\int_{S^2} k(|x-rn|)\,\dd\omega(n)
                          \qquad(|x|>r).
\end{equation}
\end{corollary}
\begin{proof}
Take nonnegative radial $f,g$ as above supported strictly inside
and strictly outside the sphere respectively. For small fixed
$h$ and large $R$ the deleted mixed entry is zero, since no
edge can cross the shell. Apply \eqref{eq:spheredelete}
to $f,g,f+g$ and subtract. Letting $h\downarrow0$ after
$R\to\infty$ gives, by \eqref{eq:radialrows},
\begin{equation}\label{eq:separator}
                  (f,g)_\mu=P_f(r)P_g(r)/c_r .
\end{equation}
Let $f$ approach unit mass at zero and $g$ uniform probability
on the sphere of radius $t>r$. Continuity at positive separation
gives $k(t)=k(r)B_r(t)/c_r$. For $t\ge4r$,
\[
          k(|t e_1-rn|)/k(t)=1+O(r/t)
\]
uniformly in $n$, by dividing \eqref{eq:fusegrad} by the
lower bound in \eqref{eq:tracepower} and taking the mesh limit
at the two fixed displacements. Thus $B_r(t)/k(t)\to1$ as
$t\to\infty$, so $k(r)=c_r$ and \eqref{eq:spheremean} follows.
\end{proof}

%% file: 05-fourth.tex
\chapter{The fourth cumulant and the bubble}\label{ch:fourth}
\begin{chapterguide}
The bubble is the sum of squared pairs out to radius $R$.
If its outer shell contributes a small fraction, then the
normalized fourth cumulant is small. By \chap{separator} this
forces the outer shells to grow too fast for that fraction to
vanish. A four-colour count then gives the strict fourth bound.
For a related approach using outward dilation see \cite{fourth}.
\par\smallskip
\road{sec:uniform}{The two bounds}\enspace\textcolor{ruleline}{/}\enspace
\road{eq:hitsweep}{Prediction by visits}\enspace\textcolor{ruleline}{/}\enspace
\road{eq:barelower}{A single current}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:fourthgrowth}{Excluding small fourth cumulants}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:fastgrowth}{Rigidity at the upper growth rate}.
\end{chapterguide}

\section{The two bounds}\label{sec:uniform}
Use maximum distance on the lattice. For $r\ge1$ write $\pi_r$
for uniform probability on $Q_r\cap\Z^3$. Recall that
$J=-U_4/2$ and $A_r=\chi_r/r^3$. Put
\[
 B_r=\sum_{|v|\le r}G(v)^2,\qquad M_r=r^3 A_r^2,\qquad
 d_r=J(\pi_r,\pi_r,\pi_r,\pi_r)/A_r^2.
\]
By \eqref{eq:tracepower} and \eqref{eq:slide} the outer shell
$Q_r\setminus Q_{r/2}$ contributes $\asymp M_r$ to $B_r$.
The question is how much the smaller radii can add.

\begin{theorem}[Bubble and uniform fourth]\label{thm:allfourth}
At criticality, uniformly for $R\ge1$,
\begin{equation}\label{eq:bubbleratio}
                        B_R\asymp M_R .
\end{equation}
For every fixed $K<\infty$ there is $c_K>0$ such that
\begin{equation}\label{eq:allfourth}
 J(x_1,x_2,x_3,x_4)\ge c_K A_R^2
       \quad(\operatorname{diam}\{x_1,x_2,x_3,x_4\}\le K R).
\end{equation}
In every limit in Lemma~\ref{lem:contacts} the fourth cumulant
density is strictly negative at all distinct points. The fourth
cumulant is strictly negative on any four nonnegative nonzero
smooth compact tests, including overlapping tests.
\end{theorem}

\begin{proposition}[One bubble in each direction]\label{prop:bubblecomparison}
For $R\ge1$ and $\operatorname{diam}\{x_1,x_2,x_3,x_4\}\le K R$,
\begin{equation}\label{eq:bubblefourth}
 \frac{J(x_1,x_2,x_3,x_4)}{A_R^2}\ge c_K\frac{M_R}{B_R},
       \qquad d_R\le C\frac{M_R}{B_R}.
\end{equation}
In particular $d_R\asymp M_R/B_R$.
\end{proposition}

\begin{proof}
For the lower bound take $w$ in \eqref{eq:transport} uniform
on a translate of
$Q_{R/2}$ at distances between $R$ and $C_K R$ from all four
marks. Each of the four rows there is comparable to $A_R$ by
\eqref{eq:tracepower} and \eqref{eq:slide}. The diameter of
the observation cube is at most $R$, so
$\sum_{u,v}w(u)w(v)G(u,v)^2\le C B_R/R^3$.
Consequently
\[
          c_K A_R^8\le
        J(x_1,x_2,x_3,x_4)\,C_K A_R^4 B_R/R^3 .
\]
This gives the first bound and, by averaging with $K=2$,
the lower bound on $d_R$.

\paragraph{The row of the block.}
For the upper bound write $U=\pi_R$ and $h(v)=G(U,v)$.
We use
\begin{equation}\label{eq:blockfourpower}
       h(v)\asymp A_{\max(R,|v|)},\qquad
       \sum_v h(v)^4\le C R^3 A_R^4 .
\end{equation}
For $|v|\le2R$ sum a row in $Q_{3R}(v)$ for the upper bound
and use $G(v,z)\ge c A_R$ throughout the block for the lower.
For $|v|>2R$ all distances to the block are comparable to $|v|$.
In particular $h(v)\asymp h(z)$ when $|v-z|\le R$.
By \eqref{eq:slide}, $A_{2^jR}\le C2^{-j}A_R$, so the fourth
powers at distances between $2^jR$ and $2^{j+1}R$ cost at most
$C2^{-j}R^3 A_R^4$.

\paragraph{Estimating prediction by visits.}
For a finite set $T$ let $q(v,T)$ be the probability that the
component $C_v$ of $v$ in two independent vacuum currents hits $T$.
By \sect{sec:currentlimit} the visit identities pass to the lattice.
We claim that
\begin{equation}\label{eq:hitsweep}
  G(U,U)-G_{T^c}(U,U)\le p_T(\sigma(U))^2
          \le \frac C{B_R}\sum_v h(v)^2 q(v,T).
\end{equation}
The first bound is \eqref{eq:positiveloss}. For the second take
any nonnegative predictor $\lambda$ supported on $T$. Count only
visits within distance $R$ of the starting site,
\[
                  Z_v=\sum_{z\in C_v,\ |z-v|\le R}\lambda_z .
\]
By \eqref{eq:visit} and the local comparison of $h$,
\[
 \sum_v h(v)\E Z_v
   =\sum_z\lambda_z\sum_{|v-z|\le R}h(v)G(v,z)^2
   \ge c B_R G(U,\lambda).
\]
In the second moment \eqref{eq:visits} gives
\[
 \sum_v\E Z_v^2
 \le 2\sum_{z,w}\lambda_z\lambda_w G(z,w)
        \sum_{\substack{|v-z|\le R\\ |v-w|\le R}}G(v,z)G(v,w)
 \le 2 B_R G(\lambda,\lambda).
\]
The last step is Cauchy--Schwarz. The same truncation thus
gives one factor $B_R$ in each moment. Since $Z_v$ vanishes
on a miss, another Cauchy--Schwarz gives
\[
 \left(\sum_v h(v)\E Z_v\right)^2
       \le \left(\sum_v h(v)^2 q(v,T)\right)\sum_v\E Z_v^2 .
\]
Initially only $v$ within $R$ of $T$ are needed.
Take the supremum over predictors to obtain \eqref{eq:hitsweep}.

\paragraph{Choosing the set in a single current.}
Sample $x,y$ with probability $U(x)U(y)G(x,y)/G(U,U)$.
Take one current with sources $xy$, and let $T$ be the
component of $x$, also marking it if $x=y$. We need
\begin{align}
 \E [G(U,U)-G_{T^c}(U,U)]
      &\ge\frac{2J(U,U,U,U)}{3G(U,U)}, \label{eq:barelower}\\
 \E q(v,T)&\le \frac{2h(v)^2}{G(U,U)}. \label{eq:bareupper}
\end{align}

Work first on a finite graph with four labelled marks. For the
pairing $1j\mid kl$, take one current with sources $1j$ and expose
the component $T$ of mark $1$. Its complement carries a vacuum.
Replacing that vacuum by a current with sources $kl$ gives the
mass
\[
          G(1,j)\,\E^{1j} G_{T^c}(k,l) .
\]
The term is zero if either of $k,l$ belongs to $T$. Thus it counts
exactly the part of the \emph{single} four-source current mass in
which the component of mark $1$ contains just the two labels $1,j$.
For distinct choices of $j$ these events are disjoint. This remains
true with repeated sites, since the condition counts labels with
multiplicity. Hence
\[
  \sum_{j=2}^4 G(1,j)\,\E^{1j} G_{T^c}(k,l)
           \le \lat{\sigma_1\sigma_2\sigma_3\sigma_4},
         \qquad \{k,l\}=\{2,3,4\}\setminus\{j\}.
\]
Subtract from the Wick sum and use \eqref{eq:definition}. Averaging
the four marks independently with law $U$ gives three equal terms,
each $G(U,U)\E[G(U,U)-G_{T^c}(U,U)]$. This proves
\eqref{eq:barelower}.

\paragraph{Restoring a vacuum.}
We record both directions, since \chap{windows} uses the reverse bound.
Write $q_V$ for the hitting probability on a finite graph $V$.
For fixed $T$ take one vacuum on $H=V\setminus T$ and one on $V$.
Let $b$ be the probability that $v$ misses $T$ in their union. Then
\begin{equation}\label{eq:restorevacuum}
              1-q_V(v,T)\le b\le\sqrt{1-q_V(v,T)}.
\end{equation}
Both sides are zero for $v\in T$. Otherwise apply
\eqref{eq:twomiss} with both marks at $v$, taking $D_0=H$
with the deleted sites isolated and $D_1=V$. The three miss
masses are $m_{00}=1$, $m_{10}=b$ and $m_{11}=1-q_V(v,T)$.

Now expose $T$ in the single current defining \eqref{eq:bareupper}.
Given $T$, its exterior is a vacuum on $H$. Add an independent
vacuum on $V$. By \eqref{eq:restorevacuum}, $q_V(v,T)\le2(1-b)$.
The expectation of $1-b$ is the ordinary marked visit
probability, with pair mass $G_V(x,v)G_V(v,y)$ by switching.
Average over $x,y$ to get
\eqref{eq:bareupper}.

For passage to the lattice use the tightness in
\sect{sec:currentlimit}, first at $x,y$ and then at $v$.
For each fixed finite $T$ the deleted pairs converge by
free exhaustion.

\paragraph{The upper bound.}
Average \eqref{eq:hitsweep} with this choice of $T$. The two
preceding bounds and \eqref{eq:blockfourpower} give
\[
 \frac{2J(U,U,U,U)}{3G(U,U)}
    \le \frac C{B_R G(U,U)}\sum_v h(v)^4
    \le \frac{C' R^3 A_R^4}{B_R G(U,U)} .
\]
This is the second estimate of \eqref{eq:bubblefourth}.
\end{proof}

\section{Excluding small fourth cumulants}\label{sec:fourthgrowth}
\begin{lemma}[A small fourth forces free-field pair growth]\label{lem:smallstep}
On every sequence $R\to\infty$ with $d_R\to0$,
\[
        \frac{\chi_{R/2}}{\chi_R}\longrightarrow\frac14,\qquad
        \frac{M_{R/2}}{M_R}\longrightarrow\frac12 .
\]
\end{lemma}
\begin{proof}
Put $N=R^3$, $X=\chi_R$. Up to the normalization of
\eqref{eq:field}, the limiting displacement measure is the
limit of
\[
 \mu_R=X^{-1}\sum_z G(z)\delta_{z/R}.
\]
Pass to a convergent subsequence using Lemma~\ref{lem:contacts}
and $s_R^2/(NX)\asymp1$, taking this ratio convergent as well.
Use \eqref{eq:displacement} and
the absence of mass on the boundary of $Q_1$. Thus $\mu(Q_1)=1$.
By Proposition~\ref{prop:pairangle} the density is radial, continuous
off zero by \sect{sec:analyticlists}.
By \eqref{eq:contact} there is no atom at zero.
By \eqref{eq:point} and \eqref{eq:tracepower} the radial
density $k(t)$ is positive for $t>0$ and bounded by $C/t$
for $t\ge1$, with $t$ the Euclidean distance.

For each fixed $L\ge1$ and $Y=\one_{Q_{LR}\cap\Z^3}$ we have
\begin{equation}\label{eq:allboxes}
 J(Y,Y,Y,Y)\le C_L(NX)^2 d_R .
\end{equation}
Indeed $B_{LR}\ge B_R$ and $M_{LR}\le C L M_R$ by \eqref{eq:slide},
so \eqref{eq:bubblefourth} gives $d_{LR}\le C L d_R$.
Use $A_{LR}\le C A_R$ and $|Q_{LR}\cap\Z^3|\le C_L N$.
Thus \eqref{eq:tight} holds. By \eqref{eq:spherekernel}
the spherical mean \eqref{eq:spheremean} for $t>r>0$ becomes
\begin{equation}\label{eq:sphereline}
             t k(t)=\frac{1}{2r}\int_{t-r}^{t+r}u k(u)\,\dd u .
\end{equation}
Multiply by $2r$ and differentiate in $r$. The value of
$u\mapsto u k(u)$ at each midpoint equals the average of
its endpoint values. By dyadic subdivision and continuity
the function is affine. Boundedness at infinity makes it constant.
Thus $k(t)=c/t$ and $\mu(Q_s)=s^2$. Since cube boundaries
have zero mass, the first limit in the lemma follows on every
further convergent subsequence.
The second limit follows by squaring the first and multiplying
by eight.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:allfourth}]
Put $D_R=B_R/M_R$. If $D_R\to\infty$ on any sequence, then
$R\to\infty$ and $d_R\to0$ by \eqref{eq:bubblefourth}.
Lemma~\ref{lem:smallstep} therefore gives a fixed threshold
above which $M_{R/2}/M_R\le3/4$. Since
$B_R-B_{R/2}\le C M_R$, we have
\begin{equation}\label{eq:contraction}
 D_R\le C_0+\tfrac34D_{R/2}\qquad(R\ge2),
\end{equation}
taking $C_0$ large enough also below the threshold.
Iteration down to $1\le r<2$ bounds $D_R$ uniformly.
This gives \eqref{eq:bubbleratio}, and the first half of
\eqref{eq:bubblefourth} now gives \eqref{eq:allfourth}.

Finally $b_R^4 A_R^2\asymp1$ by \eqref{eq:field} and the
variance comparison. Integrating \eqref{eq:allfourth} against
the four tests, taking the limit and using convergence of
moments gives the strict claim. Approximating distinct points
by nonnegative tests of unit integral in a fixed box proves
the assertion on densities.
\end{proof}

\section{Rigidity at the fastest possible growth}\label{sec:fastgrowth}
\begin{lemma}[Rigidity at the upper growth rate]\label{lem:rigid}
Let $\nu$ be the displacement measure of any limit
in Lemma~\ref{lem:contacts}. Then for $0<s<1$,
\begin{equation}
 \nu(Q_s)\ge s^2\nu(Q_1)>0 .
 \label{eq:lower}
\end{equation}
Equality at one such $s$ implies that the fourth cumulant vanishes.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:pairangle}, \eqref{eq:planedensity}
and the absence of contact mass in \eqref{eq:contact},
$\nu=k(|x|)\dd x$, with $k$ positive and real analytic on
$(0,\infty)$. By \eqref{eq:point}, $k(t)\le C/t$ for $t\ge1$.

We show that $t k(t)$ is nonincreasing. For $D\ge1$ set
\[
 H_D(t)=\int_{\R^2} e^{-|y|^2/D^2}
                k\big(\sqrt{t^2+|y|^2}\big)\dd y,\qquad t>0 .
\]
The matrix $(H_D(t_i+t_j))_{ij}$ is positive semidefinite for all
positive $t_i$. Take the first coordinate as time. The transverse Gaussian is the autocorrelation of
a suitably normalized Gaussian, so this follows by plane reflection
positivity with that transverse smear and time smears approximating
point masses. Compact cutoffs can be removed by the Gaussian tails
and the bound on $k$ away from zero. In particular $H_D$ is convex,
by the two-time quadratic form with coefficients $1,-1$.
Polar coordinates give
\[
 H_D(t)=2\pi e^{t^2/D^2}\int_t^\infty r e^{-r^2/D^2}k(r)\dd r,
 \qquad
 H_D'(t)=2tH_D(t)/D^2-2\pi t k(t).
\]
For fixed $t>0$ the first expression is $O_t(1+D)$. Thus
$-2\pi t k(t)$ is a pointwise limit of nondecreasing functions.
Scaling the cube gives
\[
 \nu(Q_s)-s^2\nu(Q_1)
 =s^2\int_{Q_1}\big[s k(s|x|)-k(|x|)\big]\dd x\ge0.
\]
In case of equality $t k(t)$ is constant on every
interval $[st,t]$ for $0<t<1$ by continuity and monotonicity.
Analyticity then gives $k(t)=c/t$ on $(0,\infty)$ with $c>0$.
Take a smooth $f$ of compact support
in the half-space $x^1>0$. The smeared field
$\Phi(\Delta_{\rm Lap} f)$ has zero reflection norm, since
$1/|x-y|$ is harmonic for $x\ne y$. Cauchy--Schwarz in the
reflection form against a product of three smeared fields gives
$\Delta_{{\rm Lap},1} F_4=0$ whenever a plane normal to the first
coordinate separates the first point from the others. This is
an open nonempty set. Real analyticity from \sect{sec:analyticlists}
extends the equation to
the connected configuration space of distinct points in $\R^3$.
One may move the points one at a time along paths avoiding finitely
many others, using intermediate positions disjoint from both lists.

Subtract the three pair products from $F_4$. With $x_2,x_3,x_4$
fixed and distinct, the difference is harmonic as a function of
$x_1$ off these points. For $j=2,3,4$ the difference lies by \eqref{eq:wick} between zero
and minus the sum of the two products without the pair $1,j$.
It is therefore bounded near $x_j$. All three singularities are
removable. The difference tends to zero at infinity, so it vanishes
by Liouville's theorem. There is no diagonal term.
\end{proof}

\begin{corollary}[Strict powers between arbitrary scales]
\label{cor:uppergrowth}
There are $\epsilon,\xi>0$ such that for all $1\le s\le R$,
\begin{equation}\label{eq:bothpowers}
 c(R/s)^{3/2+\xi}\le \chi_R/\chi_s\le C(R/s)^{2-\epsilon}.
\end{equation}
In fact $\limsup_{r\to\infty}\chi_{2r}/\chi_r<4$.
\end{corollary}
\begin{proof}
For the lower power recall that the outer shell
$Q_R\setminus Q_{R/2}$ contributes at least $c R^3 A_R^2$
to $B_R$ for $R\ge2$. By \eqref{eq:bubbleratio} this is
a fixed fraction, so $B_{R/2}\le(1-c')B_R$. Take
$2^{2\xi}=(1-c')^{-1}$. Iteration and monotonicity give
$B_R/B_s\ge c(R/s)^{2\xi}$. Use
$\chi_R\asymp R^{3/2}B_R^{1/2}$, again by \eqref{eq:bubbleratio}.

If the upper limit were at least four, take a convergent
field subsequence at $R=2r$ realizing that limit. The fraction
$\chi_r/\chi_R$ converges to $\nu(Q_{1/2})/\nu(Q_1)$ by
\eqref{eq:displacement} and absence of boundary mass. By
Lemma~\ref{lem:rigid} this is at least $1/4$, forcing equality.
The same lemma would give a vanishing fourth cumulant, contrary
to Theorem~\ref{thm:allfourth}. Hence $\chi_{2r}/\chi_r\le
2^{2-\epsilon}$ for all large $r$ and some $\epsilon>0$.
Iteration and rounding give the upper power.
\end{proof}

%% file: 06-rotations.tex
\chapter{From lattice symmetry to rotations}\label{ch:rotations}
\begin{chapterguide}
The strict susceptibility exponent makes the pair summable
along a line. We use this to bound one spin between two transfer
powers and then continue any number of gaps. As for a pair, a
complex angle controls the frequencies. At higher orders we use
reflection to reduce the growth below the first nonzero frequency.
\par\smallskip
\road{eq:operatorrow}{One spin}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:joint}{All gaps}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:highermesh}{The rotation estimate}\enspace\textcolor{ruleline}{/}\enspace
\road{eq:branch}{Overlapping frames}\enspace\textcolor{ruleline}{/}\enspace
\road{lem:dummy}{Splitting a list}\enspace\textcolor{ruleline}{/}\enspace
\road{lem:truncate}{One angular period}\enspace\textcolor{ruleline}{/}\enspace
\road{eq:subfrequency}{Growth below frequency four}.
\end{chapterguide}

\section{A joint bound on complex gaps}
\label{sec:joint}

Return to the axial and diagonal transfers of \sect{sec:real}.
For the pair, spectral monotonicity at the two ends gave
\eqref{eq:onegap}. Interior spins require a bound on arbitrary
vectors. The additional input is \eqref{eq:bothpowers}, proved
using rotations only for the pair. The two strict powers let
us use $3/4$ as a common upper exponent for one spin at short
distances.

\begin{theorem}[Simultaneous time continuation]\label{thm:gaps}
For $0<a\le1$, uniformly in the frame, cylinder width, mesh
and transverse site, spin multiplication $V$ satisfies
\begin{equation}\label{eq:spinop}
       \|b_R T^{a/(2\delta)} V T^{a/(2\delta)}\|
                      \le C a^{-3/4}.
\end{equation}
In particular, for arbitrary transverse grid sites, the cylinder
interpolation \eqref{eq:transfer} and its infinite-volume limit
satisfy
\begin{equation}\label{eq:gaps}
      \sup_{\rpart u_j\ge a}|H_n(\bm u)|
                   \le (C a^{-3/4})^n .
\end{equation}
There is no restriction on imaginary parts.
\end{theorem}

\begin{proof}
First we bound a sum of pairs along a time-ordered list.
Take $0<\epsilon<1/2$ in \eqref{eq:bothpowers}.
For $t=|z|_\infty/R>0$,
\eqref{eq:tracepower} and \eqref{eq:bothpowers} give
\begin{equation}\label{eq:linesum}
  b_R^2 G(z)\le C\big(t^{-3/2}+t^{-1-\epsilon}\big).
\end{equation}
For sites in time order at gaps at least $a/4$, the sum of
these bounds from any one site to all others is at most
$C a^{-3/2}$. Indeed the $j$-th site in either direction
has $t\ge cja$ and both powers are summable in $j$.

\paragraph{Powers of one spin.}
Fix the width. For a positive integer $k$ put $W=T^k V T^k$.
We claim the following bound entirely in the cylinder,
\begin{equation}\label{eq:operatorrow}
     \|W\|^2\le L_k,\qquad
     L_k=\sum_{j\ge1}\langle\Omega,V T^{2kj}V\Omega\rangle .
\end{equation}
The sum is finite by \eqref{eq:linesum} and Griffiths.

For any vector $v$ put $q_j=\|W^j v\|^2$. Symmetry and
Cauchy--Schwarz give $q_j^2\le q_{j-1}q_{j+1}$, hence
\begin{equation}\label{eq:spinmoment}
 \|Wv\|^2\le\|v\|^2\limsup_{m\to\infty}q_m^{1/m}.
\end{equation}
Indeed $q_1^m\le q_0^{m-1}q_m$ by log convexity, also if a term
vanishes. We will use this argument on the continuum reflection
space in \sect{sec:waveoperators}.

As $\Omega$ is strictly positive, expand $v/\Omega$ on the
slice in spin monomials, writing $v=\sum_I c_I V_I\Omega$.
For $m\ge1$ this gives
\begin{equation}\label{eq:powerrow}
 q_m=\langle v,W^{2m}v\rangle
  =\sum_{I,J}\overline{c_I} c_J
    \left\langle \sigma_I(0)
      \prod_{j=1}^{2m} \sigma((2j-1)k)\,
                        \sigma_J(4mk)\right\rangle .
\end{equation}
Times are in transfer steps, and the interior spins are at
the site of $V$.

Use Wick domination \eqref{eq:wick} and take absolute values of
the end coefficients. If a slice has $D$ spins, at most $2D$
labels are at the two ends. Pair them first. There are at most
$(2m+2D)^{2D}$ choices and each pair costs at most one.
For the remaining interior labels always pair the earliest with
a later one. The sum over its partners is at most $L_k$.
Between $m-D$ and $m$ pairs remain after the ends have been treated.
Consequently for $m>D$ the bound is
\[
   q_m\le
   \Big(\sum_I |c_I|\Big)^2 (2m+2D)^{2D}
                      \max(L_k^{m-D},L_k^m).
\]
Thus $\limsup_m q_m^{1/m}\le L_k$ at this fixed width.
By \eqref{eq:spinmoment} this proves \eqref{eq:operatorrow}.

If $a<4\delta$ use $b_R\le CR^{3/4}$ by \eqref{eq:bothpowers}. Otherwise choose
$k=\lfloor a/(2\delta)\rfloor$, so $a/4\le k\delta\le a/2$.
By contraction, Griffiths and \eqref{eq:linesum},
\[
 \|b_R T^{a/(2\delta)} V T^{a/(2\delta)}\|^2
       \le b_R^2\|W\|^2\le b_R^2 L_k\le C a^{-3/2}.
\]
This proves \eqref{eq:spinop}.

\paragraph{All gaps.}
Put the power $T^{a/(2\delta)}$ on both sides of every spin
in \eqref{eq:transfer}, using $T\Omega=\Omega$ at the outer ends.
The remaining powers have nonnegative real part and are
contractions, taking imaginary powers on the positive spectral
support. This proves \eqref{eq:gaps} in finite width.

Remove the width by the \road{sec:transferwidth}{polynomial
approximation} of \chap{lattice}. The limiting values retain
\eqref{eq:gaps}, transverse grid translations and time reflection.
All finite Gram inequalities obtained by splitting a transfer
pass to the limit as well, including splits at complex times with
positive real parts. Indeed the entries are the same products
with the gaps on the reflected side conjugated.
\end{proof}

\section{Rotations on the mesh}
\label{sec:highermesh}
The power error will distinguish small changes of scale from
rotation errors in \sect{sec:meshtrace}. Use $D_{R,n}$ from
\sect{sec:analyticlists}.
\begin{theorem}[Rotations on the mesh]\label{thm:allmesh}
For each $n$ and compact $K\subset\mathcal C_n$,
there are $C,\alpha>0$ such that
\[
 \sup_{X\in K,\ g\in O(3)}|D_{R,n}(gX)-D_{R,n}(X)|
       \le C R^{-\alpha}\qquad (R\ge1).
\]
Any bounded changes in lattice rounding are allowed. The exponent
may depend on $n$ and $K$.
\end{theorem}

\begin{corollary}[Euclidean symmetry]\label{cor:rotations}
Every sequence of meshes tending to zero admits a subsequence
converging to a field of variance one on $h$. Each such limit
has a Euclidean invariant law and reflection positivity across
every plane. The point functions converge locally uniformly at
distinct points to its real analytic moment densities.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:contacts} and \sect{sec:analyticlists} give
compactness and convergence at distinct points. There
Theorem~\ref{thm:allmesh} gives rotation invariance. By
\eqref{eq:contact} this suffices for every moment measure,
hence for the law. Transport coordinate reflection positivity
from Proposition~\ref{prop:pairangle} to all planes.
\end{proof}

To prove Theorem~\ref{thm:allmesh} we first smooth two lengths
per gap on an open set of lists. We will remove the smoothing
and reach every compact family using Lemma~\ref{lem:tuplechart}.

\subsection{Smoothing a length}
For $1\le B\le\log R$ put
\[
         \psi_B(l)=e^{-B(\cosh(l/2)-1)}\frac{\sin(Bl)}{\pi l}.
\]
We record two estimates. First, for $l_0>0$ fixed and $f$ bounded
by one and holomorphic on a fixed neighbourhood of $[-l_0,l_0]$,
\begin{equation}\label{eq:desmooth}
 \left|\int_{-l_0}^{l_0}f(l)\psi_B(l)\dd l-f(0)\right|
                \le C e^{-cB}.
\end{equation}
Split the sine into two exponentials, taking principal values at
zero, and shift the positive frequency up by a small fixed $h>0$
and the negative one down by $h$. The two half-residues sum to
$f(0)$. The horizontal errors decay exponentially in $B$ since
$h>1-\cos(h/2)$. The vertical errors do also if
$\cosh(l_0/2)\cos(h/2)>1$. Second, for $|s|\le\pi/2$,
\begin{equation}\label{eq:growthmesh}
          |\psi_B(w+\ii s)|\le C B e^{CB-cB\cosh(w/2)}.
\end{equation}
Indeed $\rpart\cosh((w+\ii s)/2)\ge\cosh(w/2)/\sqrt2$, and
the sine quotient costs at most $C B e^{B\pi/2}$. On the real
line one has the sharper bound $C B e^{-B(\cosh(w/2)-1)}$.

\subsection{Two lengths per gap}

Write $R_\theta$ for rotation by $\theta$ in the $(t,x)$ plane.
Keep arbitrary third coordinates
$y_i\in R^{-1}\Z$. At even order $m$, put $q=2(m-1)$.
Introduce one auxiliary vertex, carrying no spin, between each
two successive spins. Take the first planar position to be zero
and use successive planar steps
\begin{equation}
 r_j e^{l_j}(\cos(\theta+\varphi_j),\sin(\theta+\varphi_j)),
 \qquad 1\le j\le q,\qquad
 d\le|\varphi_j|\le 2d,\quad d=\pi/128 .
 \label{eq:steps}
\end{equation}
The $r_j$ range over a fixed compact interval in $(0,\infty)$.
The auxiliary vertex has no third coordinate. Average in each
$l_j$ with the weight $\psi_B$ above,
$1\le B\le\log R$. We will specify the interpolation used under
this integral.

Cover the angles by sectors. Choose
a time direction of angle $\gamma$ among multiples of $\pi/4$ so
that the cosine of each $\theta+\varphi_j-\gamma$ is positive
and both projections are bounded away from zero in absolute value.
Indeed one of the ordinary and diagonal frames has the angle
$\theta$ at distance at least $\pi/8$ from its axes, and
$|\varphi_j|\le2d$. Reverse both axes if necessary.
We use also the sector $|\theta|<d/2$ with $\gamma=0$, in which
the signs of the transverse projections can differ from step to
step, and its quarter turns. All sectors used below have a fixed
margin from the wrong signs. Choose a partition of a period
$\pi/2$ into finitely many arcs strictly inside their sectors,
with the arc $[-d/3,d/3]$ using this extra sector. There are
fixed overlapping neighbourhoods of each dividing line.
Repeat by quarter turns.

On such a sector write $\zeta_j=z+\varphi_j-\gamma$ and
$\epsilon_j=\operatorname{sgn}\sin(\rpart\zeta_j)$. For
$\bm v\in\R^q$ define
\[
 u_j=\epsilon_j e^{v_j}\cot\zeta_j,\qquad
 d_j=\epsilon_j e^{v_j},\qquad
 W_j=\psi_B\big(v_j-\log(r_j\epsilon_j\sin\zeta_j)\big).
\]
Here the perpendicular axis makes angle $\gamma+\pi/2$.
Use the branch of the logarithm on the right half-plane. The formula
\[
 \rpart\cot(x+\ii y)=\frac{\sin(2x)}{\cosh(2y)-\cos(2x)}
\]
gives the correct sign of each real time step.
Use the time interpolation $H_m$ of Theorem~\ref{thm:gaps}
on the grid of the frame, with time gaps $u_{2i-1}+u_{2i}$,
$i=1,\ldots,m-1$. The transverse planar positions are obtained
by summing the successive $d_j$ up to the spin in question.
In each $d_j$ separately use the consecutive-node interpolation
of \sect{sec:mesh} with $p=\lfloor R^{1/8}\rfloor$ and step
the grid spacing $\delta$
of this frame. Thus it is the transverse \emph{increments}
that are interpolated. Every resulting list of real transverse
sites belongs to the transfer grid. Write $\mathcal H_\gamma$
for this expression, with the third coordinates $\bm y$
unchanged. Define the branch on this sector by
\begin{equation}
 A_\gamma(z)=\int_{\R^q}
  \mathcal H_\gamma(\bm u,\bm d;\bm y)
   \prod_{j=1}^q W_j\dd\bm v.
 \label{eq:branch}
\end{equation}
The subscript denotes the sector as well as its time direction.
By cubic symmetry quarter-turned branches agree after translating
$z$ by $\pi/2$. The transverse interpolation is real and commutes
with sign reversal, including at ties.

\begin{lemma}[Bounds and real overlaps]\label{lem:seams}
For fixed $m$ the branches are holomorphic on
their strips. Uniformly on the chosen arcs and their fixed small
extensions,
\begin{align}
 |A_\gamma(z)|&\le E e^{(3m/4)|\ipart z|},&
 E&=C e^{CB}(\log(2R))^C,
 \label{eq:branchgrowth}\\
 |A_\gamma(\theta)-A_{\gamma'}(\theta)|&\le C e^{-cp}
 \quad\text{on real overlaps}.
 \label{eq:branchseams}
\end{align}
Constants can depend on the compact interval of lengths. We allow
them to increase at successive uses of $E$.
\end{lemma}
\begin{proof}
Translate $v_j$ by $\log(r_j|\sin\zeta_j|)$ and write $w_j$ for
the new variable. The real parts of the time steps are bounded
below by $c e^{w_j-|\ipart z|}$. The costs in \eqref{eq:gaps}
are thus at most $C e^{(3m/4)(|\ipart z|+\max_j|w_j|)}$. Each
transverse interpolation costs $C\log(2R)$. As in
\eqref{eq:growthmesh}, each weight is bounded by
$C B e^{CB-cB\cosh(w_j/2)}$. This proves normal domination and
\eqref{eq:branchgrowth}.

For real $z=\theta$ change variables back to $\bm l$ in
\eqref{eq:steps}. Each $u_j$ is the time projection and $d_j$
the transverse projection of the same step in physical coordinates.
The weight becomes $\prod_j\psi_B(l_j)$. On
$\max |l_j|\le\tfrac12\log R$, every time gap is at least
$c R^{-1/2}$ in either frame. Replace the time interpolation at
these real gaps by the consecutive-node rule in each gap. The
analytic time interpolation at each fixed tuple of transverse
nodes is bounded by $b_R^m\le C_m R^m$ on polydiscs of
radii half the gaps. The nodes are at distance $O(p/R)$, so the
Taylor polynomial through degree $2p$ on such a disc has error
at most $C R^m2^{-2p}$ on the nodes for large $R$. It is
reproduced by the rule. Telescoping in the gaps costs at most
$C e^{-cp}$, including the logarithmic factors.

All resulting spin positions are ordinary lattice points within
$C_m p/R$ of the target positions. Apply
Lemma~\ref{lem:tuplechart} at scale $R'=\sqrt R$ to the positions
multiplied by $R/R'$. Their minimum separation at that scale is
bounded below. Use degree parameter $\lfloor p/(3m)\rfloor$
for the chart of the $m$ spins, valid since
$(R')^{1/4}=R^{1/8}$. Convert the polynomial back to physical
coordinates and multiply by $(b_R/b_{R'})^m$, at most a fixed
power of $R$. It approximates all grid data at the nodes to
$C e^{-cp}$. Its total degree is at most $p$, and all node
coordinates in either frame are linear functions of the gaps
and transverse steps. Thus both tensor rules evaluate that same
polynomial at the target positions. In particular the diagonal
subgrid has the required agreement with the ordinary one.
Integrating these errors costs at most a power of $\log(2R)$.
The remaining tails have size $C e^{-c R^{1/4}}$ by the crude
bound $b_R^m$ and double exponential decay. This proves
\eqref{eq:branchseams}.
\end{proof}

\subsection{A positive kernel on the imaginary axis}

\begin{lemma}[Splitting the smoothed expression]\label{lem:dummy}
At $z=\ii h$, $h\in\R$, write $A^{(m)}(z)=A_0(z)$
on the sector about zero. For any $1\le k<m$,
\begin{equation}
 |A^{(m)}(\ii h)|^2
 \le A^{(2k)}_L(\ii h)\, A^{(2m-2k)}_R(\ii h),
 \label{eq:dummy}
\end{equation}
where the right sides are nonnegative expressions of the same
type. Double each part of the list by reflection at the auxiliary
vertex between spins $k$ and $k+1$. The reflected steps have
the same lengths and opposite offsets in reverse order. Carry
along the third coordinates under reflection.
\end{lemma}
\begin{proof}
First fix all $v_j$ and one choice of transverse nodes. By
transverse translation in the infinite-volume interpolation,
put the splitting vertex at transverse zero. Then positions in
each half depend only on the increments in that half. The last
transfer gap across the cut is the sum of two steps with positive
real parts. Split it into the product of the corresponding powers
at the auxiliary vertex, one belonging to each side.

More explicitly, in finite width, for a finite collection of
these halves with the specified relative positions, each right
half gives a column of the form
\[
 b_R^{m-k} T^{u_{2k}/\delta} V_{k+1}
 T^{(u_{2k+1}+u_{2k+2})/\delta}\cdots V_m\Omega
\]
with the evident convention at the last spin. Each left half gives
a row ending in $T^{u_{2k-1}/\delta}$. Products of a row and a
column are entries of a Gram matrix using the adjoints of the
rows as vectors. The adjoint operation reverses the order and
conjugates the time increments, preserving transverse positions.
The Gram inequalities pass to infinite volume by the construction
in Theorem~\ref{thm:gaps}.

When a step is reversed across the auxiliary vertex the same
transverse positions in reverse order require the opposite
transverse increment. Replacing $\varphi_j$ by $-\varphi_j$ gives
$\zeta'_j=-\overline{\zeta_j}$ and $\epsilon'_j=-\epsilon_j$.
Thus $u'_j=\overline{u_j}$, $d'_j=-d_j$ and
$W'_j=\overline{W_j}$. The node coefficients, reflected in sign
of the node, are unchanged. The interpolation sums and weights
factor over the two halves. Cauchy--Schwarz for the resulting
linear combinations gives exactly \eqref{eq:dummy}. For the
integrals one may first truncate $\bm v$ to compact boxes and
use finite sums there, since for fixed $R$ the interpolation
weights are piecewise continuous with finitely many changes on
such boxes. Absolute convergence of all three integrals then
gives the assertion. On a doubled list every gap again has two
independently integrated steps, including the middle gap.
\end{proof}

\subsection{Eliminating the nonconstant frequencies}

Fix even $n\ge2$. Take $N=4n$ and a common
$E\ge1$ in \eqref{eq:branchgrowth} at all even orders $2\le m\le N$.
A unit segment of the imaginary axis will control oscillation on
the real arc. The factor four below comes from the quarter turn.

\begin{lemma}[One angular period]\label{lem:truncate}
There is a fixed $\kappa>0$ such that for $Y=\kappa\log R$,
$1\le H\le Y/2$ and $A=A^{(m)}$, we have
\begin{equation}\label{eq:perioderror}
 |A(z)-A(0)|\le C_N\left(
 E e^{-2Y}+ e^{-4(H-|\ipart z|)}
       \sup_{H-1\le h\le H}|A(\ii h)|\right)
\end{equation}
on $|\rpart z|\le d/6$, $|\ipart z|\le H$.
\end{lemma}
\begin{proof}
Consider a dividing line with a fixed overlap of half-width $d_0$.
Put $\lambda=\pi/(2d_0)$ and
$M=C E e^{N(Y+1)}$. Up to heights $\pm Y$ the two-constants
principle gives
\begin{equation}
 |A_\gamma(z)-A_{\gamma'}(z)|
 \le M\left(C e^{-cp}/M\right)^{c' e^{-\lambda Y}}
 \le C e^{-c''R^{1/16}} .
 \label{eq:seamrate}
\end{equation}
Use \eqref{eq:branchseams} on the base of a rectangle of height
$Y+1$ above the overlap and \eqref{eq:branchgrowth} on the other
three sides. In horizontal coordinates $s$ centred on the dividing
line the harmonic measure of the base is at least
$\cos(\lambda s)\sinh(\lambda(Y+1-y))/\sinh(\lambda(Y+1))$
at height $y$. Use the same argument below. Choose $\kappa>0$
so that $\lambda\kappa<1/16$ on all overlaps, and use
$\log M=O(\log R)$.

Integrate the branch on each arc against
$2\cot(2(w-z))\,\dd w/(2\pi\ii)$ round the rectangle with that
arc as horizontal range and imaginary parts between $-Y$ and
$Y$. This kernel has period $\pi/2$ and residue one before the
factor $1/(2\pi\ii)$. Take a period whose endpoints are dividing
lines with the central arc in its interior. The sum picks up
$A(z)$ for $|\rpart z|\le d/6$, $|\ipart z|\le Y/2$. Vertical
sides cancel to $O((1+Y)e^{-c R^{1/16}})$, including at the
period boundary. The kernel is uniformly bounded there by the
fixed horizontal margin modulo the period.

On the top and bottom sides expand the cotangent in powers of
$e^{4\ii(w-z)}$ and $e^{-4\ii(w-z)}$, respectively. The resulting
frequencies $j\in4\Z$ have coefficients bounded by
$C E e^{(N-|j|)Y}$ by \eqref{eq:branchgrowth}, with conjugate
symmetry since the branches are real on the real line. The first
discarded frequency $2N+4$ costs at most $C E e^{-2Y}$ throughout
$|\ipart z|\le Y/2$, since $NY-(2N+4)Y/2=-2Y$.
Summing the geometric tail and including the vertical errors gives
\begin{equation}\label{eq:trunc}
 A(z)=\sum_{\substack{j\in4\Z\\ |j|\le 2N}} c_j e^{\ii jz}
          +O_N(E e^{-2Y}),\qquad c_{-j}=\overline{c_j}.
\end{equation}

Evaluate at $z=\ii(H-t)$ for $N+1$ distinct fixed $t\in[0,1]$.
The matrix $(e^{jt})_{t,j}$ is Vandermonde in $e^{4t}$ after
scaling each row. Thus $|c_j e^{-jH}|$ is bounded by $C_N$ times
the supremum in \eqref{eq:perioderror} plus $C_N E e^{-2Y}$.
Use negative $j$ and conjugate symmetry. On subtracting $A(0)$
each nonconstant term costs at most twice this bound times
$e^{-|j|(H-|\ipart z|)}$, giving \eqref{eq:perioderror}.
\end{proof}

\paragraph{Growth below the first frequency.}
For real $h\ge0$ let $M_m(h)$ be the larger of $E$ and
the supremum of $|A^{(m)}(\ii h)|$ over the allowed lists.
These families are closed under the two reflections in
Lemma~\ref{lem:dummy}. Taking $k=m/2-1$ gives
\begin{equation}\label{eq:angleconvex}
            M_m(h)^2\le M_{m-2}(h) M_{m+2}(h)
                     \qquad(4\le m\le N-2,\ m\text{ even}).
\end{equation}
Put $Y_m=2^{-m/2}Y$, with $R$ large enough that $Y_n\ge1$.
We bound $M_m(h)$ by $C_N E e^{2h}$ up to height $Y_m$
for $m=2,4,\ldots,n$. At order two use \eqref{eq:branchgrowth}.
Given the bound at order $m-2$, apply \eqref{eq:perioderror}
with $H=Y_{m-2}$. For $|\ipart z|\le H/2$ the factor
$e^{-4(H-|\ipart z|)}$ absorbs $e^{2H}$. Since
$|A^{(m-2)}(0)|\le E$, we have $M_{m-2}(h)\le C_N E$ up to $Y_m$.
Interpolate $\log M_m(h)$ between orders $m-2$ and $N$ by
\eqref{eq:angleconvex}. The weight at $N$ is $2/(N-m+2)$.
By \eqref{eq:branchgrowth} and $3N/4=N-n$ we get
\begin{equation}\label{eq:subfrequency}
 M_m(h)\le C_N E
   \exp\left(\frac{3N}{2(N-m+2)}h\right)
              \le C_N E e^{2h}\qquad (0\le h\le Y_m).
\end{equation}
Finally use \eqref{eq:perioderror} at order $n$ with $H=Y_n$.
On the real arc the factor $e^{-4Y_n}$ leaves
\begin{equation}\label{eq:smoothedconstant}
 |A^{(n)}(\theta)-A^{(n)}(0)|
      \le C_N E e^{-2Y_n}=C_N E R^{-\kappa 2^{1-n/2}}
                  \qquad (|\theta|\le d/6).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:allmesh}]
Let $X(\theta)$ be the list of $n$ spins in \eqref{eq:steps}
at $l_j=0$, $|\theta|\le d/6$. We claim
\begin{equation}
 |A^{(n)}(\theta)-D_{R,n}(X(\theta))|
 \le C(\log(2R))^C(e^{-cB}+1/R).
 \label{eq:takeoff}
\end{equation}
On the real axis change variables to $\bm l$. For $|l_j|\le l_0$
with $l_0$ small and fixed, use the interpolation argument of
Lemma~\ref{lem:seams} at scale $R$. Up to $C e^{-cp}$ the factor multiplying
the weights is the chart at $X(\theta)$ of degree parameter
$\lfloor p/(3n)\rfloor$, uniformly bounded and holomorphic in
a fixed complex neighbourhood of this box in $\bm l$. Apply the
two contour shifts of \eqref{eq:desmooth} in each variable.
Replacing an integral by evaluation at $l_j=0$ costs $C e^{-cB}$
times at most $(CB)^q$ for the others. The real domination in
Lemma~\ref{lem:seams} bounds the tails outside the box by
$C(\log(2R))^C e^{-c'B}$. The rounding bound for the chart
gives \eqref{eq:takeoff}.

With $B=c_1\log R$ and $c_1>0$ sufficiently small, the errors in
\eqref{eq:smoothedconstant} and \eqref{eq:takeoff} are
$O(R^{-\alpha_0})$ for some $\alpha_0>0$. Realize each planar
displacement by two equal steps with offset in $\pm(d,2d)$
and length interior to the chosen interval. This gives the
rotation estimate on an open ball. We may vary the initial
position by lattice translation and round the third coordinates
since bounded changes in rounding in both lists cost $O(1/R)$
by Lemma~\ref{lem:tuplechart}.

\paragraph{From an open ball to all configurations.}
Approximate $D_{R,n}(R_\theta X)-D_{R,n}(X)$ by the difference
of the two polynomials of Lemma~\ref{lem:tuplechart}, composing
one with $R_\theta$. Their real errors $O(1/R)$, complex bounds
and radii are uniform on compact paths and in $|\theta|\le d/6$.
A bound $O(R^{-b})$ on a ball of radius $r$, $0<b\le1$, gives
$O(R^{-b'})$ for some $b'>0$ out to $2r$ if the chart extends to
$8r$. Restrict to complex lines in real unit directions, apply
Lemma~\ref{lem:gridmove} on $[-r,r]$ and add back the real errors.
Finite chains of balls in the connected $\mathcal C_n$ and
compactness suffice for $K$. Signed permutations give the other
planes. Every orthogonal matrix is a product of a bounded number
of these small rotations and lattice reflections. Sum the errors
on the compact orbit of $K$. Odd moments vanish.
\end{proof}

%% file: 07-power.tex
\chapter{Growth and factorization of pairs}\label{ch:power}
\begin{chapterguide}
We collect the two powers for the pair function on the lattice
and in the limit. The bubble estimate of \chap{fourth} also
controls a close pair tested against two distant spins.
Only one of those spins will go to infinity in \chap{pairs}.
\par\smallskip
\road{sec:bubblecapacity}{The two exponents}\enspace\textcolor{ruleline}{/}\enspace
\road{eq:continuumcomparison}{Continuum bounds}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:diagonalpair}{A close pair against distant spins}.
\end{chapterguide}

\section{The two exponents}\label{sec:bubblecapacity}

Write Corollary~\ref{cor:uppergrowth} in the units $A_r=\chi_r/r^3$,
\begin{equation}
 c(L/r)^{p_-}\le A_r/A_L\le C(L/r)^{p_+}
       \quad(1\le r\le L),\qquad
 p_-=1+\epsilon,\quad p_+=3/2-\xi
 \label{eq:patchpowers}
\end{equation}
with $\epsilon,\xi>0$. We decrease $\epsilon$ to at most $1/4$.
By taking $\epsilon,\xi$ smaller we choose $1<p_-<p_+<3/2$
so that the lower bound still holds for some $p_*$ strictly
between $p_-$ and $p_+$. This leaves room for logarithms in
\eqref{eq:pinnedreading}. We also use the relative difference
bound for $g_a=G(0,a)$, from \eqref{eq:tracepower}
and \eqref{eq:fusegrad},
\begin{equation}\label{eq:grad}
          |g_{a+v}-g_a|\le Cg_a |v|/|a|
                        \qquad (0<2|v|\le |a|).
\end{equation}

Write $k(t)$ for the radial covariance of a subsequential law
at Euclidean distance $t$. On a coordinate axis with unit vector $e$,
$b_N^2 G(\lfloor Nt\rfloor e)\to k(t)$ for every fixed $t>0$ along
the defining subsequence. In the ratio at distances $r,t$ the common
factor $b_N^2$ cancels. Apply \eqref{eq:patchpowers} using
\eqref{eq:tracepower}. For an increment $h$, use \eqref{eq:grad}
first for $|h|<t/2$ and then continuity at the endpoints. Uniformly
in the law,
\begin{align}
 c(t/r)^{p_-}\le k(r)/k(t)&\le C(t/r)^{p_+} \quad (0<r\le t),\notag\\
 |k(t+h)-k(t)|&\le C |h|k(t)/t \quad (|h|\le t/2).
 \label{eq:continuumcomparison}
\end{align}
No scaling exponent has yet been assumed or obtained.

\section{A close pair against distant spins}\label{sec:diagonalpair}

In \eqref{eq:transport} let the common site range over a
logarithmic number of shells. When two sites in the squared
sum are on different shells, we can keep the leading coefficient
one. The cost of sites on the same shell is controlled by
\eqref{eq:bubbleratio}.

\begin{theorem}[Uniform pair factorization]\label{thm:allsqueeze}
On the critical lattice use the maximum norm. For $s=|x-y|>0$,
$L=\min(|x-a|,|x-b|)\ge4s$ and $m=G(x,a)G(y,b)$,
\begin{equation}\label{eq:pairmiss}
       0\le m-J(x,a,y,b)\le\frac{C m}{1+\log(L/s)} .
\end{equation}
The two remote distances may have arbitrary ratio. We will
send just one of them to infinity.
\end{theorem}

\begin{proof}
The lower bound follows from \eqref{eq:meet}, which also gives
the trivial upper bound $m$ on the difference. We may take
$L/s$ large. Use radii $r=4s,32s,\ldots$ in ratio eight through
$L/8$, with count $N\asymp\log(L/s)$. Put
\[
 W_r=\{u:r\le |u-x|<2r\},\qquad
 w_r(u)=\frac{\one_{W_r}(u)}{\sum_{v\in W_r}G(x,v)^2},
 \qquad w=N^{-1}\sum_r w_r .
\]
Thus $\sum w_r\asymp A_r^{-2}$ and $\sum_u w_r(u)G(x,u)^2=1$.

Apply \eqref{eq:transport} in the order $x,a,y,b$ with weight $w$
and pairings $xa\mid yb$, $xy\mid ab$. We get
\begin{align}
 \left[\sum_u w(u) G(x,u)G(y,u)G(a,u)G(b,u)\right]^2
   &\le J(x,a,y,b)\frac1{N^2}\sum_{r,t}D_{rt},\label{eq:diagonalpair}\\
 D_{rt}
   &=\sum_{u,v} w_r(u)w_t(v)G(u,v)^2
      \big[H_{xa}H_{yb}+H_{xy}H_{ab}\big].\notag
\end{align}
Here $H_{ij}=G(i,u)G(j,v)+G(i,v)G(j,u)$.
On $W_r$ the three ratios
\[
  G(y,u)/G(x,u),\qquad G(a,u)/G(a,x),\qquad G(b,u)/G(b,y)
\]
are $1+O(\rho_r)$ with $\rho_r=s/r+r/L$ by \eqref{eq:grad}.
Since $\sum_r\rho_r\le C$, the sum inside the square on the
left is $m(1+O(1/N))$.

\paragraph{One shell.}
For $r=t$ the bracket on the right is at most $C m A_r^2$.
For $u\in W_r$,
\[
       \sum_{v\in W_r} G(u,v)^2 \le B_{4r}\le C r^3 A_r^2
\]
by \eqref{eq:bubbleratio}. Hence $D_{rr}\le C m$.

\paragraph{Two shells.}
Take $r<t$, $u\in W_r$, $v\in W_t$ and put
$\gamma=r/t+\rho_r+\rho_t$. By \eqref{eq:grad} and
\eqref{eq:patchpowers}, $G(u,v)=G(x,v)(1+O(r/t))$
and $A_t/A_r\le C r/t$. Thus
\[
 H_{xa}H_{yb}=m G(x,u)^2(1+O(\gamma)),\qquad
 H_{xy}H_{ab}\le C m A_r A_t .
\]
Indeed the terms $G(x,u)G(a,v)$ and $G(y,u)G(b,v)$ give the
first leading product. Interchanging the two observations in
either term costs a relative $O(r/t)$. The normalization of
$w_r,w_t$ gives $D_{rt}=m(1+O(\gamma))$, with leading
coefficient one. By symmetry and $\sum_{r<t}\gamma\le C N$,
\[
      \frac1{N^2}\sum_{r,t}D_{rt}\le m(1+C/N).
\]
Substitution in \eqref{eq:diagonalpair} proves \eqref{eq:pairmiss}.
\end{proof}

%% file: 08-pairs.tex
\chapter{The leading spin in a group of points}\label{ch:pairs}
\begin{chapterguide}
To use the close-pair estimate \eqref{eq:pairmiss} on two groups
of spins, keep one pair of labels in each of two disjoint
components. For an odd group, moving one spin to infinity then
gives the coefficient of the leading spin. We need both the odd
and the even estimates in \chap{kernels}.
\par\smallskip
\road{sec:fusion}{Reducing spin lists to separated pairs}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:clusters}{One spin at infinity}.
\end{chapterguide}

\section{Reducing spin lists to separated pairs}\label{sec:fusion}

Write $S(I)$ for the spin moment at the sites $z_i$ of a
labelled list, with $S(\varnothing)=1$. Concatenation joins lists and $I-a$ drops one label.
By \eqref{eq:meet}, $M(a,b;c,d)=G(a,b)G(c,d)-J(a,b,c,d)$
is the mass in the sector $ab,cd$ where the two pairs lie
in distinct components. For two independent copies put
\begin{equation}\label{eq:twolistmoment}
  S_\Sigma(I)=\E\prod_{i\in I}(\sigma_{z_i}+\sigma'_{z_i})
       =\sum_{K\subseteq I} S(K)S(I-K)
       \le 2^{|I|}S(I)
\end{equation}
by Griffiths. In \chap{kernels} the factor $2^{|I|}$ will
only change the precision needed in a bound on noisy readings.

\begin{lemma}[Two lists of sources]\label{lem:lists}
On every finite zero-field Ising ferromagnet, for odd lists
$A,B$ and two extra labels $x,z$ one has
\begin{align}
 -\!\!\sum_{a\in A,b\in B}
 S_\Sigma((A-a)(B-b))\,M(a,z;x,b)
 &\le S(AB)G(x,z)-S(Az)S(xB) \notag\\
 &\le\sum_{a\in A,b\in B}
 S_\Sigma((A-a)(B-b))\,M(a,b;x,z).
 \label{eq:oddminor}
\end{align}
For two even lists,
\begin{equation}
 0\le S(AB)-S(A)S(B)\le \tfrac12
   \sum_{\substack{a,c\in A,\ a\ne c\\ b,d\in B,\ b\ne d}}
    S_\Sigma((A-a-c)(B-b-d))\,M(a,b;c,d).
 \label{eq:evenlists}
\end{equation}
\end{lemma}

\begin{proof}
On any free subgraph $D$ and for odd $U,V$,
\begin{equation}\label{eq:pullpair}
 S_D(UV)\le \sum_{u\in U,v\in V}G_D(u,v)S_D((U-u)(V-v)).
\end{equation}
In the sector $UV,0$ some component meets $U$ oddly, so
also $V$ oddly. Sum over a connected cross pair and switch
that pair into the second current as in \eqref{eq:wick}.

\paragraph{Keeping one pair on each side.}
Fix the set $I$ of all labels in one marked component and
let $J$ be the other labels. Expose the component and both
internal currents. The vacant cut leaves the two partition
sums on the complement $D$, with the prescribed sources
there. Keep a pair $cd$ from one colour of $J$ using
\eqref{eq:pullpair}. By Griffiths the remaining two moments
have product at most $S(J-c-d)$ on the full graph. The
factor $G_D(c,d)$ puts just $cd$ on the complement. Summing
back now leaves $c,d$ in one component disjoint from $I$.
Retain just that restriction, expose the component of $c,d$
and keep a pair $ab$ from one colour of $I$ on its complement.
The resulting bound is a sum of terms
\[
                 S(I-a-b) S(J-c-d) M(a,b;c,d).
\]
For a prescribed pair alone we simply keep it. The two retained
pairs may be in the same colour, since switching one whole pair
on the separation event puts them in different colours.
For fixed retained pairs the choice of $I$ is determined by
$I-a-b$. Summing the two remaining moments therefore costs at
most $S_\Sigma$ of all the remaining labels.

\paragraph{Even lists.}
The covariance in \eqref{eq:evenlists} is the mass in $AB,0$
where some component meets $B$ oddly. All other totals allow
switching $B$ to the second colour. At least two components
are then available on the exceptional event, since $|B|$ is even.
Sum over one of their label sets $I$ and divide by two.
Both $I$ and its complement among the labels meet $A,B$ oddly,
so we can keep a cross pair on each side. This proves
\eqref{eq:evenlists}.

\paragraph{Odd lists.}
In \eqref{eq:oddminor} the sectors $AB,xz$ and $Az,xB$
have identical masses on totals where every component meets
$Bz$ evenly, by switching $Bz$. Bound the two exceptional
masses separately.

In $AB,xz$ the component of $x$ contains $z$. Some offending
component lies outside this one since $|Bz|$ is even.
Take its labels for $I$. Keep $xz$ outside it and a cross
pair $ab$ from $I$, which meets $A,B$ oddly. This gives the
term with $M(a,b;x,z)$.

In $Az,xB$ a failure means $x,z$ are in different components,
since every component meets $xB$ evenly. Take $I$ from the
component of $z$. Keep $xb$ outside it from the second
colour and $az$ from $I$ in the first. This gives the term
with $M(a,z;x,b)$.

All counts allow coincident sites. The bounds pass to free exhaustion.
\end{proof}

\section{One spin at infinity}
\label{sec:clusters}

On the critical lattice put $\omega(h)=1/(1+\log(1/h))$
for $0<h\le1$, with $\omega(0)=0$ and $\omega(h)=1$ for $h>1$.

\begin{theorem}[Leading term for an odd group]\label{thm:oddgroup}
For any odd list $A$ the limit
$b(\sigma_A)=\lim_{|z|\to\infty}S(Az)/G(0,z)$ exists independently
of direction. If the sites of $A$ lie within $s\ge1$ of $x$
and those of an odd list $B$ are at distance at least $L\ge4s$
from $x$, then
\begin{equation}\label{eq:oddgroup}
 |S(AB)-b(\sigma_A)S(xB)|
   \le C\omega(s/L)
          \sum_{a\in A,b\in B} G(x,b)S_\Sigma((A-a)(B-b)).
\end{equation}
\end{theorem}
\begin{proof}
Take $|z-x|\ge L$. For $a\in A$ and $b\in B$, both
$M(a,b;x,z)$ and $M(a,z;x,b)$ are bounded by
$C\omega(s/L)G(x,b)G(x,z)$ by \eqref{eq:pairmiss} with near
labels $x,a$ and the row comparison \eqref{eq:grad}. Both
vanish if $a=x$. Dividing \eqref{eq:oddminor} by $G(x,z)$
therefore gives \eqref{eq:oddgroup} with $S(Az)/G(x,z)$ in
place of $b(\sigma_A)$.

Take $B=(w)$ and divide again by $G(x,w)$. Any two such ratios
for $w,z$ differ by at most $C\omega(s/L)\sum_{a\in A}S_\Sigma(A-a)$,
which tends to zero as $L\to\infty$. Their common limit equals
$b(\sigma_A)$ since $G(x,z)/G(0,z)\to1$ by \eqref{eq:grad}.
Let $z$ tend to infinity for general $B$.
\end{proof}

%% file: 09-losses.tex
\chapter{Two copies, external fields and fixed spins}\label{ch:losses}
\begin{chapterguide}
Lemma~\ref{lem:fold} compares connections in the signs of the sum and the
difference. Testing the sum in \eqref{eq:sumdelete} with an exponential
gives the effect of a field. Testing it with an indicator gives the exact
cost of conditioning in Theorem~\ref{thm:likelihood}.
\par\smallskip
\road{sec:vector}{Signs of the sum and the difference}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:magnetic}{Effect of a field on the covariance}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:pinlikelihood}{Prediction using a whole set of spins}.
\end{chapterguide}

\section{Signs of the sum and the difference}
\label{sec:vector}

At each site exactly one of the sum and difference signs is
active. We use this decomposition under reflection and under
exchange of two copies.

\begin{lemma}[Reflection and two sign systems]\label{lem:fold}
In a symmetric finite free box reflect by $\rho$ in $x_1=0$.
On the closed positive half put
\[
 t_p=(\sigma_p-\sigma_{\rho p})/2,\qquad
 s_p=(\sigma_p+\sigma_{\rho p})/2 .
\]
Given the support $A=\{p:t_p\ne0\}$ the two families of nonzero
signs are independent Ising models on the induced graphs. The
law of $A$ is positively associated. In particular the probability
of any increasing event in the open bonds of the difference signs
together with any increasing event in the open bonds of the sum
signs is at most the product of the probabilities.

These conclusions also hold for two independent zero-field copies
on a finite ferromagnetic graph, using $\sigma'_p$ in place of
$\sigma_{\rho p}$.
\end{lemma}
\begin{proof}
The paired interaction on a bond is $2\beta_c(t_pt_q+s_ps_q)$,
also from the plane to the next layer. Plane bonds have strength
$\beta_c$ and involve only $s$. This gives the two independent
systems at fixed $A$. For two copies simply double each coupling.

The weight of $A$ is the product of partition functions on $A$
and $A^c$, with the plane, if present, forced into $A^c$.
Each is log supermodular as a function
of its vertex set. Use normalized counting measure on all spins
and turn on the bonds with both endpoints present. The logarithm
of the partition function has nonnegative first and mixed second
derivatives in these bond strengths by the Griffiths inequalities
in \sect{sec:switch}. The increment upon adding a vertex increases
with the previous set. Complementation preserves log supermodularity,
and normalization factors cancel. Thus the law of $A$ satisfies
the \road{sec:association}{condition for association}.

Within each of the two systems expand each bond weight at strength
$J$ as $e^{-J}[1+(e^{2J}-1)\one_{\sigma_i=\sigma_j}]$ for its
signs. Choosing the equality term declares a bond open. Conditional
on the open graphs the signs of their components are independent
fair signs. In one sign system the conditional odds that an edge is open
given all the others are $e^{2J}-1$ if its ends are already
connected, and half that otherwise. The second case loses one
independent component sign. These odds increase with other open
edges and with $J$. Updating one bond at a time with common uniform
variables compares the graphs at two sets of strengths, including
zero for absent edges. The finite chains converge to their laws
by full support on the allowed configurations.

Thus given $A$ the two event probabilities are respectively
increasing and decreasing in $A$. The samples are conditionally
independent, so association gives the stated bound.
\end{proof}

\section{Effect of a field on the covariance}
\label{sec:magnetic}
For a finitely supported real field $h$, tilt the spin law
on $D$ by $e^{h\cdot\sigma}/Z_D(h)$ with
$Z_D(h)=\E_{D,0}e^{h\cdot\sigma}$. Thus $Z_D(0)=1$ and the
partition sum in the convention of \sect{sec:switch} is $Z_D Z_D(h)$.
Write $m_h(i)$ and $K_h(i,j)$
for the resulting means and covariances, extended by linearity.
A test $H(\Sigma)=e^{h\cdot\Sigma}$ in
\eqref{eq:sumdelete} gives for \emph{all real} $h$
\begin{equation}\label{eq:markedtilt}
 K_h(y,z)=G(y,z)\E_D^{yz,0}
        \left(\frac{Z_{D-C}(h)}{Z_D(h)}\right)^2,
        \qquad C=C_{yz}.
\end{equation}
Here $G$ and the currents on the right are at zero field on $D$.
In particular every covariance is nonnegative.

Suppose now $h\ge0$. Adding a spin $g$ coupled to the vertices
with strengths $h_i$ gives a zero-field graph $H$ with
$G_H(i,g)=m_h(i)$ and $G_H(i,j)=\lat{\sigma_i\sigma_j}_h$.
In the $yz,0$ law on $H$, the mass visiting $g$ is
$m_h(y)m_h(z)$ by \eqref{eq:visit}. The remaining mass is
$K_h(y,z)$. This description permits restrictions on the
first current before the second has been exposed.

\section{Prediction using a whole set of spins}
\label{sec:pinlikelihood}
In a finite zero-field ferromagnet compare the laws
$p_\pm(s)=\Pr(\sigma_T=s\mid\sigma_a=\pm1)$ of the same
observations under the two signs at $a$.

\begin{theorem}[The cost of missing the observations]\label{thm:likelihood}
Let $D$ be the component of $a$ in two independent vacuum
currents. The square root of the miss probability is bounded
by the Hellinger affinity,
\begin{equation}\label{eq:missaffinity}
   \sqrt{\Pr^{0,0}(D\cap T=\varnothing)}
    \le \sum_s\sqrt{p_+(s)p_-(s)}
    =\E\sqrt{\Var(\sigma_a\mid\sigma_T)} .
\end{equation}
In particular
\begin{equation}\label{eq:exteriorone}
       \E\big|\E[\sigma_a\mid\sigma_T]\big|^2
                \le \Pr^{0,0}(D\cap T\ne\varnothing).
\end{equation}
\end{theorem}
\begin{proof}
On a miss let $Y_s$ be the probability of assignment $s$
after deleting $D$ with free boundary. On a hit set $Y_s=0$.
Use \eqref{eq:sumdelete} with both marks at $a$ and test
$H(\Sigma)=\one_{\{\Sigma|_T=2s\}}$. The two original copies
must agree on $s$ and disagree at $a$. Each order of the two
signs at $a$ has probability $1/4$ and the insertion on
disagreement is $2$. On the deleted graph both copies must
give $s$, impossible if any observed site is missing. Thus
\begin{equation}\label{eq:representation}
        p_+(s)p_-(s)=\E^{0,0} Y_s^2 .
\end{equation}
Take the square root \emph{before} summing. Since $\sum_s Y_s$
is the miss indicator, the triangle inequality gives
$\sqrt{\Pr^{0,0}(D\cap T=\varnothing)}\le\sum_s\|Y_s\|_2$.
Bayes' rule gives the equality in \eqref{eq:missaffinity}.
Square and use Jensen to obtain \eqref{eq:exteriorone}.
\end{proof}

Hence on any graph $D$ of Corollary~\ref{cor:depletedarm},
for $\operatorname{dist}(\supp f,T)\ge r\ge1$,
\begin{equation}\label{eq:depletedprediction}
    \E_D\big|\E_D[\sigma(f)\mid\sigma_T]\big|^2
                            \le C A_r\|f\|_{\ell^1}^2 .
\end{equation}
Apply that corollary with both marks at each site of $\supp f$
in \eqref{eq:exteriorone}, then use the triangle inequality in $L^2$.

%% file: 10-targets.tex
\chapter{Projection on a layer with holes}\label{ch:targets}
\begin{chapterguide}
An annulus may have missing bonds on every scale. Theorem~\ref{thm:uniformprojection}
bounds prediction on a typical layer in terms of the \emph{remaining}
average correlation there. We use the bound even when this average is tiny.
\par\smallskip
\road{sec:uniformlayer}{Losses and the projection estimate}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:preserverow}{Propagation from small cubes}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:groupcost}{Two estimates on each cube}.
\end{chapterguide}

\section{Losses and the projection estimate}
\label{sec:uniformlayer}

Fix the full critical lattice $F$. We allow arbitrary bond
weakening or deletion in a subgraph $H$. Take zero rows at
missing sites, and let $V_B$ be uniform probability on a finite
nonempty set $B$. Use the maximum norm. By
\eqref{eq:bubbleratio} and \eqref{eq:patchpowers}, for
$|x|\asymp s$,
\[
 B_s/\chi_s\asymp A_s\asymp G(x)\asymp b_s^{-2}
                             \le C s^{-1-\epsilon}.
\]
For a nonnegative spin test $i$ use the positive projection
of Theorem~\ref{thm:positivecut}, in the notation
\[
 p_U(i)=\sup_{\pi\ge0,\ \supp\pi\subset U}
             \frac{G_H(i,\pi)}{\sqrt{G_H(\pi,\pi)}} ,
\]
omitting zero denominators and using value zero on
an empty set. Recall that $p_U(i)^2$ is subadditive in $U$
by \eqref{eq:patchcost}. Our second tool will be the weighted
two-visit inequality \eqref{eq:weightedvisits}, applied on $H$.

\paragraph{The geometry.}
In this chapter fix a centre $x$ and an integer $m\ge1$.
Write
\[
   E=E_m(x)=\{z:2m\le|z-x|\le6m\},\qquad
   V=V_E,\qquad \Sigma_t=\partial Q_t(x).
\]
Use an ordinary nested dyadic grid in the full
lattice with side lengths $s$ in sites. Set
$\nu=\epsilon/4$ with $\epsilon=p_--1\le1/4$. For a
subgraph $H$ of $F$ write
\begin{align}
 d_H(B)&=G(V_B,V_B)-G_H(V_B,V_B),\notag\\
 K_m(x,H)&=1+\sum_{s\le m}
       (s/m)^{\nu+3} A_m^{-1}
          \sum_{B\subset E,\ \mathrm{side}(B)=s}d_H(B).
 \label{eq:layerload}
\end{align}
The outer sum is dyadic and the inner sum uses
whole grid cubes. We abbreviate $K_m(x,H)$ to $K$.
The reference $G$ is always the full pair. The grid stays
fixed when the centre changes. We use $K_m(H)$ and $E_m$
for centre zero and $U_m=V_{E_m}$.
\begin{theorem}[Uniform projection]\label{thm:uniformprojection}
Take $P_0=(1-\epsilon)/(\epsilon-\nu)$ and choose an integer
$t$ uniformly in $[7m/2,4m]$. Then
\begin{align}
 \E_t p_{\Sigma_t}^H(i)^2
       &\le \frac{C K^{P_0}}{A_m}\,G_H(i,V)^2
               \quad (|i-x|\le m\ \text{or}\ |i-x|\ge8m).
                                             \label{eq:uniformprojection}
\end{align}
In particular if $i,j$ satisfy the two respective
conditions,
\begin{equation}
      G_H(i,j)\le \frac{C K^{P_0}}{A_m}
                       G_H(i,V)G_H(j,V).
 \label{eq:uniformproduct}
\end{equation}
The bounds also apply to nonnegative linear
combinations of sites on the same side, by
subadditivity and the triangle inequality in second
mean.
\end{theorem}

\section{Propagation from small cubes}
\label{sec:preserverow}

A small average loss on a cube need not give a good bound
at a specified site. We also use all the smaller cubes through
the site. Multiplying a fixed constant per step would lose a
power of the scale. The variance of an average of visit counts
keeps the leading coefficient equal to one.

A grid cube of side $s\le m$ passes if
$d_H(B)\le (s/m)^\nu A_s$. For $z\in H$ let $B(s)$
denote its grid cube. Set
\[
        a_s=G(z,V_{B(s)}),\qquad
        \alpha_s=G_H(z,V_{B(s)})/a_s,\qquad
        j=\log_2(m/s).
\]
In particular $a_s\asymp A_s$ and
$0\le\alpha_s\le1$. We claim, whenever $j$ is large,
\begin{equation}
 B(u)\text{ passes for every dyadic }1\le u\le s
          \quad\Longrightarrow\quad
                       \alpha_s\ge 1-C/j .
 \label{eq:passall}
\end{equation}
All constants here are independent of $m$. We
only apply this implication within $E$.

For $y\in B(u)$ and $u\le s$ we have
\begin{equation}
              |G(y,V_{B(s)})-a_s|\le C (u/s) a_s .
 \label{eq:boxtranslate}
\end{equation}
Translate the averaging cube. Its symmetric
difference lies in a fixed number of slabs of
thickness $O(u)$ within distance $O(s)$ of $z$.
On a dyadic shell of radius $v$ at most
$C\min(v^3,u v^2)$ sites in those slabs contribute,
each at cost $C A_v$. Sum using
\eqref{eq:patchpowers}, since the larger decay exponent
is strictly below two. The bound includes the innermost
sites.

Choose $\nu_0>0$ with $6\nu_0<\nu$. If $s<2^{\nu_0 j}$ then
$d_H(B(s))\le 2^{-\nu j} A_s$ gives directly
$1-\alpha_s\le C 2^{-(\nu-3\nu_0)j}$. Indeed the loss
at any one row is at most $s^3 d_H(B(s))$. Otherwise
use all dyadic sides
\[
      s2^{-\nu_0 j}\le u_1<\cdots<u_n\le s2^{-\nu_0 j/2},
                           \qquad n\asymp j.
\]
For the current with endpoints $z,w$ and a vacuum
on $H$, let $C_z$ be their marked component. Integrate
the masses in pair units against $w\sim V_{B(s)}$,
using zero for absent endpoints, and divide by $a_s$.
Denote this finite measure by $\mu$, of mass
$\alpha_s$. On it put
\[
       Z_i=\frac{V_{B(u_i)}(C_z)}{a_{u_i}},
                  \qquad Z=\frac1n\sum_i Z_i .
\]
Then for $c>0$ independent of $j$,
\begin{align}
     \int Z_i\dd\mu&\ge\alpha_{u_i}-C 2^{-c j},
                                             \label{eq:passmean}\\
     \int Z_i Z_l\dd\mu
       &\le\alpha_{u_i}+C(2^{i-l}+2^{-c j})
                                  \quad(i<l),\label{eq:passcross}\\
     \int Z_i^2\dd\mu&\le C.                  \label{eq:passdiag}
\end{align}
Indeed in the first moment average
$G_H(z,y)G_H(y,V_{B(s)})$ for $y\in B(u_i)$ and
divide by $a_{u_i} a_s$. Replacing the last factor
in the numerator by its full counterpart costs
$O(2^{-c j})$. The loss divided by $a_s$ is bounded
and has mean at most $C 2^{-(\nu-3\nu_0)j}$ on the smaller
cube. Apply Cauchy--Schwarz using the bounded second
moment of $G(z,y)/a_{u_i}$ there. Apply
\eqref{eq:boxtranslate} to the full row.

In \eqref{eq:visits} drop the squared loss. Take the initial
row to $B(u_i)$ first. Bound the middle and last
rows by the full ones. The last average costs
$(1+C 2^{-\nu_0 j/2})a_s$. From each first site the
middle average costs $(1+C u_i/u_l)a_{u_l}$ by
\eqref{eq:boxtranslate}. This leaves exactly
$\alpha_{u_i}$ as leading term. In the reverse
order use a square sum on the larger cube.
For $y$ uniform on the
larger cube and $y'$ fixed in the smaller cube,
\[
     \E_y[G(z,y)G(y,y')]\le C A_{u_l}^2
\]
by Cauchy--Schwarz and the bubble bound
$B_{2u_l}\le C u_l^3 A_{u_l}^2$. Thus the reverse order
costs $C a_{u_l}/a_{u_i}\le C 2^{i-l}$ after
normalization. The same square sum at equal sides
gives \eqref{eq:passdiag}.

Now use $\int(1-Z)^2\dd\mu\ge0$ to conclude
\begin{equation}
  \alpha_s\ge \sum_{i=1}^n\frac{2i}{n^2}\alpha_{u_i}
                   -C/j
        \ge \min_i\alpha_{u_i}-C/j .
 \label{eq:passrec}
\end{equation}
The coefficient $2i/n^2$ is the difference
$2/n-2(n-i)/n^2$. The nonnegative coefficients
sum to at least one. At each subsequent use
$\log_2(m/u_i)\ge(1+\nu_0/2)j$. The total error
is summable, bounded by $C'/j$ up to and including
the terminal estimate. This proves \eqref{eq:passall}.

\section{Two estimates on each cube}
\label{sec:groupcost}

Take $S$ the largest dyadic side at most $\tau m$ for a small
fixed $\tau>0$. We may assume $m$ large. For each present site
of a layer, increase the side of its grid cube from one to $S$.
Assign the site to the first failed cube, or to the last cube if
all pass. Present singletons pass. We give a bound also used
for the flags in \chap{volume}.

\begin{lemma}[Cost of one group]\label{lem:groupcost}
Let $B$ have side $s\le S$, with $U$ the sites assigned to it
on one layer. Suppose $G_H(i,z)\le q$ there. Then
\begin{equation}\label{eq:groupcost}
       p_U^H(i)^2\le\frac{C q}{A_s}
                    \min\big\{q,G_H(i,V_B)\big\}.
\end{equation}
The test $i$ can be any nonnegative linear combination of
spins. The rule also works with any fixed positive exponent
in the passing test, reducing $\tau$ accordingly.
\end{lemma}
\begin{proof}
For a first failure split $U$ among the children of $B$
and take $W$ uniform on the corresponding child. For a
final pass take $W=V_B$ on the whole group. In either case
$c A_s\le G_H(z,W)\le C A_s$ throughout the piece, by
\eqref{eq:passall} on the last passing cube and the full pair
bound. Testing \eqref{eq:patchcost} against $W$ gives the
bound $Cq^2/A_s$. For the other bound take any $\pi\ge0$ on
this piece and use \eqref{eq:weightedvisits} to get
\[
    c A_s^2 G_H(i,\pi)^2
       \le C G_H(i,W) q A_s G_H(\pi,\pi).
\]
Sum over the at most eight pieces by subadditivity, using
$G_H(i,W)\le 8G_H(i,V_B)$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:uniformprojection}]
Take an interval $I\subset[5m/2,5m]$ of length $wm$,
$0<w\le1$, $wm\ge 8$, and average over its integer layers.
Put
\[
 h=G_H(i,V),\quad q_I=\max_{t\in I,\ z\in\Sigma_t}G_H(i,z),
 \quad a=2(\epsilon-\nu),\quad b=1-\epsilon,\quad
 \theta=\frac{a}{a+b}.
\]
We claim
\begin{equation}\label{eq:uniformpre}
    \E_I p_{\Sigma_t}^H(i)^2
       \le \frac{C}{w A_m} K^{1-\theta} q_I^{2-\theta}h^\theta .
\end{equation}

Each cube in use lies in $E$ and meets a random layer with
probability at most $C s/(wm)$. Write $x_s=s/m$.
There are at most $K x_s^{-3-2\nu} A_m/A_s$ failed cubes
at side $s$ by \eqref{eq:layerload}. For the final passing
cubes at $S\asymp m$ this bound holds up to a constant since
$K\ge1$. Also $\sum_B G_H(i,V_B)\le C x_s^{-3}h$ at any one
side by disjointness. Using the two bounds of \eqref{eq:groupcost}
in turn, the contribution of side $s$ to the left side of
\eqref{eq:uniformpre} is at most
\begin{align*}
 \frac{C}{w A_m}\min\left\{
     K q_I^2 x_s^{-2-2\nu}(A_m/A_s)^2,\,
     q_I h x_s^{-2} A_m/A_s \right\}
 &\le \frac{C}{w A_m}\min\left\{
         K q_I^2 x_s^a,\ q_I h x_s^{-b}\right\}.
\end{align*}
Here we used $A_m/A_s\le C x_s^{1+\epsilon}$. Sum the two
geometric series on either side of $x_s^{a+b}=h/(Kq_I)$.
This gives \eqref{eq:uniformpre}, with zero rows immediate.

\paragraph{Removing the maximum.}
For $z$ with $5m/2<|z-x|<5m$ let $d(z)$ denote the distance
of $|z-x|$ to the nearer endpoint of this interval. Choose
$z$ maximizing
\[
            (d(z)/m)^{3/\theta}\,G_H(i,z)
\]
and put $r=|z-x|$, $d=d(z)$, $q=G_H(i,z)$. If $d<32$ the
maximum is at most $C h$ since $q\le |E|h\le C m^3 h$.
Otherwise take the interval from $r\pm d/4$ to $r\pm d/2$,
using the sign towards the source $i$. Every layer there
separates $i,z$, and $q_I\le 2^{3/\theta} q$. By the
positive separator inequality \eqref{eq:positivemixed} and
\eqref{eq:depletedprediction}, on each such layer
\[
       q^2\le C A_{\lfloor d/4\rfloor}p_{\Sigma_t}^H(i)^2 .
\]
Indeed a linear projection of $\sigma_z$ costs no more than
its conditional expectation. Since $A_{\lfloor d/4\rfloor}
\le C(m/d)^2 A_m$, averaging and applying \eqref{eq:uniformpre}
with $w=d/(4m)$ gives
\[
         q^2\le C(m/d)^3 K^{1-\theta}q^{2-\theta} h^\theta .
\]
Thus on the original interval $I_0=[7m/2,4m]$,
\begin{equation}\label{eq:rowmaximum}
    q_{I_0}\le C K^{(1-\theta)/\theta}h .
\end{equation}
Substitute this in \eqref{eq:uniformpre} to obtain
\eqref{eq:uniformprojection} with $P_0=2(1-\theta)/\theta$.
For bounded $m$ use singletons and
$\sum_E G_H(i,z)^2\le |E|^2 h^2$. Average the positive
separator inequality and apply Cauchy--Schwarz to get
\eqref{eq:uniformproduct}.
\end{proof}

%% file: 11-passage.tex
\chapter{Hitting a cube and crossing an annulus}\label{ch:passage}
\begin{chapterguide}
Theorem~\ref{thm:uniformprojection} of \chap{targets} permits
two changes of scale. Theorem~\ref{thm:cubehit} turns a sum of
hitting probabilities into an estimate for a whole cube.
Theorem~\ref{thm:remoteproduct} separates the losses due to
missing bonds at opposite ends of an intact annulus.
\par\smallskip
\road{sec:cubehits}{Hitting a cube}\enspace\textcolor{ruleline}{/}\enspace
\road{lem:flagexposure}{Two orders of exposure}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:twosided}{Holes on opposite sides of an annulus}.
\end{chapterguide}

\section{Hitting an entire cube in two vacuum currents}
\label{sec:cubehits}

Write $q_F(i,T)$ for the probability that the component of
$i$ in the sum of two independent ordinary vacuum currents
on $F$ hits $T$, including $i$ itself. Write $B_T$ for the
union of the components meeting $T$. Work first in a finite
graph, with absent sites omitted from the currents and
assigned zero rows. We use two orders of exposure to pass
from the squared row at one site to the cost of reaching
the whole cube, uniformly in the size of the distant set.

\begin{theorem}[From individual sites to a whole cube]\label{thm:cubehit}
Let $F$ be any subgraph of the cubic lattice with couplings at
most critical. With $E_R,U=U_R,K_R$ as in \eqref{eq:layerload}, for
any set $T$ outside $Q_{8R-1}$,
\begin{equation}\label{eq:cubehit}
    \Pr_F(B_T\cap Q_R\ne\emp)
    \le\frac{C K_R(F)^P}{A_R}\sum_z U(z)q_F(z,T)
\end{equation}
with $P=2P_0=2(1-\epsilon)/(\epsilon-\nu)$ and absolute $C$.
If the band $\{R\le |z|\le7R\}$ is intact at criticality,
$K_R(F)$ is bounded by an absolute constant.
\end{theorem}

\subsection{Choosing which components to expose first}
\label{sec:flagexposure}

For nonnegative finitely supported tests $i,j$ use the measure
on a marked component with mass equal to the pair,
\[
 \int f(C)\dd W_F^{i,j}
   =\sum_{a,b} i(a)j(b)G_F(a,b)\,\E_F^{ab,0} f(C_{ab}).
\]
Independently of the currents, flag each site $z$ of $F$ with
probability $1-e^{-t_z}$, independently over sites. Here $t_z\ge0$
vanishes off a finite set and may be infinite for a sure flag. Put $t(C)=\sum_{z\in C}t_z$
and let $T$ be the flagged set. In two vacua expose the components
meeting $T$, leaving $J=F-B_T$. Record the flags and these components
as a history $\mathcal L$.

\begin{lemma}[Two orders of exposure]\label{lem:flagexposure}
For bounded functions $Y$ of the history and $f$ of a component,
\begin{equation}\label{eq:flagexposure}
 \E_F^{0,0}\!\left[Y(\mathcal L)\int f(C)\dd W_J^{i,j}\right]
   =\int f(C)e^{-t(C)}\,
                  \E_{F-C}^{0,0}Y(\mathcal L)\dd W_F^{i,j}.
\end{equation}
Expectations include the flags. On the right use fresh flags and
vacua on $F-C$, with no flags on $C$. In either history any
remaining graph is computed by deleting exposed components from
the \emph{original} $F$. In particular on the right it still contains $C$.
\end{lemma}
\begin{proof}
Fix the marks $a,b$ and the flag locations. Count the two currents
of sources $ab,0$ in pair units with $C_{ab}$ missing every flag.
All edges out of an exposed component have zero count. If we
expose the flagged components first, their weights are those
of two vacua, with the pair inserted on the complement. This
gives the left side. If we expose $C_{ab}$ first, the complement
carries two vacua. Averaging the flags gives the factor $e^{-t(C)}$
and leaves the other flags independent. This also counts $a=b$,
with the site marked. Sum in $a,b$. In free exhaustion use
\eqref{eq:depleted} for tightness at the marks and flag sites.
\end{proof}

For a deterministic $T$, take $Y=f=1$. Then
\[
 Q_{F,T}(x,y)=G_F(x,y)-\E G_{F-B_T}(x,y)
             =\int \one_{\{C\cap T\ne\varnothing\}}\dd W_F^{x,y}.
\]
In particular $Q_{F,T}(x,x)=q_F(x,T)$. When $T=\{i\}$,
\eqref{eq:visit} gives
\begin{equation}\label{eq:onesitekernel}
         Q_{F,\{i\}}(x,y)=G_F(x,i)G_F(i,y).
\end{equation}
Order a general $T$ and let $F_i$ be the graph left after
removing all components at earlier sites. Exposing those
components leaves two vacuum currents on $F_i$. Consequently
\begin{equation}\label{eq:telkernel}
      Q_{F,T}(x,y)=
                \sum_{i\in T}\E G_{F_i}(x,i)G_{F_i}(i,y).
\end{equation}
In particular this kernel is positive semidefinite and
entrywise nonnegative, and
$Q_{F,T}(x,y)\le\sqrt{q_F(x,T)q_F(y,T)}$.
These identities hold for arbitrary overlaps of the sets
and marks.

\subsection{A distant observation with exceptional configurations removed}

\begin{proof}[Proof of Theorem~\ref{thm:cubehit}]
Write $S=Q_R\cap F$, $\rho=\Pr_F(B_S\cap T\ne\emp)$ and
$W=\sum_z U(z)q_F(z,T)$. Keep the full-lattice reference
in \eqref{eq:layerload}. Write $K(J)$ for that expression
evaluated on a graph $J$. It increases on deletion, by
Griffiths, and $K(F)\le C$ if the band is intact. In that case all sites of $E_R$ have
an intact neighbourhood of radius comparable to $R$.
In fact the free cube estimate \eqref{eq:box} gives loss
at most $C A_R$ for nearby pairs. At larger separation use
the full pair bound. For bounded $R$ use $G\le1$.

Order $T$ and $S$ separately. For $i\in T,j\in S$ first
expose the components at earlier sites of $T$, leaving $F_i$,
and then the components at earlier sites of $S$, leaving
$F_{ij}$. A component meeting both with least sites $i,j$
has conditional probability $G_{F_{ij}}(i,j)^2$. The
exposed vertices have already been set to zero. If
$K(F-B_{S\cup T})\le K_*$ then $K(F_{ij})\le K_*$ for
every such pair. Formula \eqref{eq:uniformproduct} and
Griffiths give on the latter event
\[
  G_{F_{ij}}(i,j)^2\le C_{K_*}
                  G_{F_{ij}}(j,U)^2 G_{F_i}(i,U)^2/A_R^2 .
\]
Sum over $j$ conditionally on the first exposure. The
conditional sum of the expectations of $G_{F_{ij}}(j,U)^2$
is $Q_{F_i,S}(U,U)\le G(U,U)\le C A_R$ by
\eqref{eq:telkernel}. Next sum over $i$. The sum of the
expected squared first-exposure rows is $Q_{F,T}(U,U)\le W$.
The probability of a hit with the displayed bound on total
loss is therefore at most $C_{K_*}W/A_R$. This counts at
least one component on every such hit. The replacement by the
bound on the earlier exposure was before taking the conditional
probability, since the total loss need not yet be observable.

On the other configurations expose $B_T$ first, in its entirety.
The hit is now decided. We have
\[
      \E[K(F-B_T)-K(F)]\le C W/A_R .
\]
Indeed at each cube the expected extra loss is
$Q_{F,T}(V_B,V_B)\le\sum_z V_B(z)q_F(z,T)$.
Sum over the grid cubes and then the weights $(l/R)^\nu$.
On the complement of $B_T$ in the graph, the conditional
expected further increase on exposing the components of $S$
is bounded by $C$. In this graph, with any deletions, each
site of $E_R$ costs at most $C A_R$ for a hit of $S$ by
\eqref{eq:depleted}. Apply the same quadratic bound and sum.
It follows that
\[
   \E\big[\mathbf1_{\rm hit} K(F-B_{S\cup T})\big]
                                  \le (K(F)+C)\rho + C W/A_R.
\]
Use Markov's inequality with $K_*=2(K(F)+C)$ to absorb
half of $\rho$. The factor $C_{K_*}$ from \eqref{eq:uniformproduct}
is at most $C K_*^{2P_0}$ with the projection exponent $P_0$.
Thus we may take $P=2P_0$ in \eqref{eq:cubehit}.
For an infinite graph first use finite targets and pass by
exhaustion. The relevant components are tight by \eqref{eq:depleted}
at each of the finitely many sites of the cube and band. Then
increase finite targets to $T$ by monotone convergence.
\end{proof}

\section{Holes on opposite sides of an annulus}
\label{sec:twosided}

Keep the maximum norm and the uniform probability $U_m$ on
$E_m=\{2m\le |z|\le6m\}$. We first record a two-sided version
of \eqref{eq:uniformproduct}. Suppose $K_m(J)\le C_0$, and
$i,j$ are on opposite sides, one in $Q_m$ and one outside
$Q_{8m-1}$. If $G_J(j,z)\asymp d$ throughout $E_m$, then
\begin{equation}\label{eq:bandcrossing}
             G_J(i,j)\asymp\frac{G_J(i,U_m)}{A_m}\,d .
\end{equation}
For the upper bound use \eqref{eq:uniformproduct}. For the
lower bound put $\pi=U_m$ in \eqref{eq:weightedvisits} to get
\[
   \big(G_J(i,U_m)d\big)^2
      \le C G_J(i,j)\,G_J(i,U_m) A_m d ,
\]
since $G_J(z,U_m)\le C A_m$. Cancel when positive. This argument
uses the average of the row from $i$ throughout, so it works
even if $i$ can reach the band only with very small probability.

\begin{theorem}[Separating the costs at the two ends]\label{thm:remoteproduct}
In the critical lattice delete arbitrary bonds touching $Q_{s-1}$
and arbitrary bonds not internal to $Q_L$, where $L/s$ is
sufficiently large. Write $D$ for the result, $H$ for the graph
with only the inner deletions and $J$ for the one with only the
outer deletions. Fix a sufficiently large absolute integer $M$
and put $m=Ms$. For $|x|<s$, $|a|\ge L$ define
\[
       \alpha_x=G_H(x,U_m)/A_m,\qquad h_a=G_J(a,0).
\]
Then, uniformly in the deletions,
\begin{equation}\label{eq:bothcomp}
                      G_D(x,a)\asymp\alpha_x h_a .
\end{equation}
Missing vertices can be isolated, with pairs at deleted
endpoints understood as zero.
\end{theorem}
\begin{proof}
Choose $M$ first and then take $L/m$ sufficiently large.
The bands with radii $m,8m$ are intact between one and
seven times their radius, so the corresponding quantities
in \eqref{eq:layerload} are bounded in all three graphs.
By \eqref{eq:bandcrossing} it suffices to show
\begin{equation}\label{eq:comparisonrows}
  G_D(a,z)\asymp h_a\quad(z\in E_m),\qquad
  G_D(x,U_m)\asymp\alpha_x A_m .
\end{equation}

\paragraph{The row from outside.}
In $J$ every $z\in Q_{6m}$ has row comparable to $A_m$
throughout $E_{8m}$ by \eqref{eq:box} at radius $L$.
By \eqref{eq:bandcrossing} at $8m$, $G_J(a,z)\asymp G_J(a,U_{8m})$
uniformly there, hence $G_J(a,z)\asymp h_a$. For $z\in E_m$
the two rows from $a,z$ to $Q_s$ are bounded by
$C h_a,C A_m$ and the pair floor on $Q_s$ is $c A_s$.
By \eqref{eq:positivemixed} and \eqref{eq:patchcost}, deleting
$Q_s$ therefore costs at most $C h_a A_m/A_s$ in $G_J(a,z)$.
The inner changes cost no more by Griffiths. Take $M$ large
to get the first comparison in \eqref{eq:comparisonrows}.

\paragraph{The row from inside.}
In $H$ the pair floor on $S=\partial Q_{\lfloor L/2\rfloor}$
is $c A_L$ by \eqref{eq:hole}, since the loss is at most
$C A_L^2/A_s$. For $y\in S$, we have $G_H(U_m,y)\le C A_L$.
Consequently \eqref{eq:uniformproduct} gives
$G_H(x,y)\le C\alpha_x A_L$. As above, deleting $S$ costs at
most $C\alpha_x A_L$ in $G_H(x,U_m)$. This bounds the cost of
the outer changes. Since $A_L/A_m$ is small this proves the
second comparison, also when $\alpha_x=0$.
\end{proof}

%% file: 12-volume.tex
\chapter{Volume on many annuli}\label{ch:volume}
\begin{chapterguide}
Flag sites independently. By Lemma~\ref{lem:flagexposure} a pair
on the remaining graph measures the volume of a marked component.
One specified visit in \eqref{eq:flagrow} controls a whole row.
Theorem~\ref{thm:thick} combines a lower bound on volume with an upper
bound on the spin potential, on most annuli.
\par\smallskip
\road{sec:componentloss}{Pair losses caused by the marked component}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:flagband}{Suppressing a crossing by testing its volume}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:thick}{Large marked components on most scales}.
\end{chapterguide}

\section{Pair losses caused by the marked component}
\label{sec:componentloss}

To measure several scales at once we need exponential tails
for the loss of pair mass. Use the marked measure
$W_J^{\pi,\omega}$ of \sect{sec:flagexposure} on a subgraph
$J$ with couplings at most critical. The tests $\pi,\omega$
are nonnegative of finite support. Write $G$ for the full
critical pair. For a finite symmetric array $M$ with nonnegative entries
put $Q_M(X)=\sum M_{xy}X_x X_y$ and
\[
 L_M^2=\operatorname{tr}(M G M G)
      =\sum_{x,y,z,w} M_{xy}M_{zw}G(x,z)G(y,w).
\]

Use the restriction of $G$ to the support of $M$. Write
$\lambda_M=\|G^{1/2} M G^{1/2}\|_{\rm op}$ and
$M:D=\sum_{x,y}M_{xy}D_{xy}$.

\begin{lemma}[Exponential moment of a loss]\label{lem:lossmoments}
For $u\ge0$ with $u\lambda_M\le c$,
\begin{equation}\label{eq:averagedloss}
 \int e^{u M:(G_J-G_{J-C})}\dd W_J^{\pi,\omega}
       \le C\sqrt{G(\pi,\pi)G(\omega,\omega)}\,e^{C u^2 L_M^2}.
\end{equation}
If a finite set $S$ contains the supports of $\pi$ and $M$,
one may replace $\sqrt{G(\omega,\omega)}$ by
$\|\E_J[\sigma(\omega)\mid\sigma_S]\|_2$.
\end{lemma}
\begin{proof}
Work first on a finite $J$. Take independent copies $\sigma,\sigma'$
and set $s=(\sigma+\sigma')/2$, $t=(\sigma-\sigma')/2$.
Conditional on the support of $s$, the two systems of nonzero
signs are independent ferromagnets on complementary sets. A
conditional product moment of $s$ increases in its support and
that of $t$ decreases. Association in Lemma~\ref{lem:fold} gives
\[
 \E\prod_i s_{x_i} t_{y_i}
           \le \E\prod_i s_{x_i}\ \E\prod_i t_{y_i}.
\]
Each moment on the right is at most the Wick sum with
kernel $G$ by expanding the replicas, taking absolute
values and using Wick domination in each copy.

Consequently both bilinear expressions
$\sum M_{xy}s_xt_y$ and $\sum M_{xy}\sigma_x\sigma'_y$ have
every even moment bounded by that of
$\sum M_{xy}Z_x Z'_y$ with independent centred Gaussians of
covariance $G$. This uses nonnegativity of $M$. For the Gaussian bilinear
form with singular values $\lambda_j$ of $G^{1/2} M G^{1/2}$
the exponential moment at $u$ is
\[
      \prod_j(1-u^2\lambda_j^2)^{-1/2}
          \le e^{C u^2 L_M^2}\qquad (|u|\lambda_M\le1/2).
\]
Indeed condition on the first vector and use
$\sum_j\lambda_j^2=L_M^2$. By the series for $\cosh$, both
spin bilinear forms have exponential moments bounded by
$2e^{C u^2 L_M^2}$ on the same interval.

Now $Q_M(\sigma)-Q_M(\sigma')=4\sum M_{xy}s_x t_y$.
Jensen in $\sigma'$ therefore gives the same bound with a
changed constant for $Q_M(\sigma)-\E Q_M(\sigma)$ on a smaller
interval. Expand the square and use the second bilinear bound
and Hölder to obtain
\[
 \E e^{u(\E Q_M(\sigma)-Q_M((\sigma+\sigma')/\sqrt2))}
       \le C e^{C u^2 L_M^2}\qquad(|u|\lambda_M\le 4c)
\]
for some absolute $c>0$.

For each deleted component take independent samples $U,U'$
on $J-C$, extended by zero. The conditional mean of
$Q_M((U+U')/\sqrt2)$ is $M:G_{J-C}$. By conditional Jensen
and \eqref{eq:sumdelete}, the left side of \eqref{eq:averagedloss}
is at most
\[
  \E\big[2t(\pi)t(\omega)
           e^{u(\E Q_M(\sigma)-Q_M((\sigma+\sigma')/\sqrt2))}\big].
\]
Only $t(\omega)$ can involve spins off $S$. Condition it on
the two copies in $S$. The predictor has $L^2$ norm
$2^{-1/2}\|\E_J[\sigma(\omega)\mid\sigma_S]\|_2$, bounded by
$\sqrt{G(\omega,\omega)}$. Apply Hölder with exponents $4,2,4$
to $t(\pi)$, this predictor and the exponential. Wick domination
bounds $\|t(\pi)\|_4$ by $C\sqrt{G(\pi,\pi)}$ and the preceding
estimate at $4u$ controls the last. In free exhaustion the
components of fixed marks are tight by \eqref{eq:depleted},
pairs converge on each fixed deleted set, and the predictor
on a fixed finite set converges by finite marginal convergence.
\end{proof}

\paragraph{The test for a sum of losses.}
For any family of disjoint grid cubes $B$ with side $s\le h$
in a region of diameter $O(h)$, put
$M_s=(s/h)^3\sum_B V_B\otimes V_B$. Then
\begin{equation}\label{eq:cubekernel}
 L_{M_s}^2=(s/h)^6\sum_{B,B'} G(V_B,V_{B'})^2
       \le h^{-6}\sum_{x,y\in Q_{C h}}G(x,y)^2
       \le C A_h^2
\end{equation}
by Jensen and \eqref{eq:bubbleratio} in translated coordinates.
For the kernel $M=A_h^{-1}\sum_{s\le h}(s/h)^\nu M_s$ we have
$L_M\le C$ by the triangle inequality, and $\sum M_{xy}\le C/A_h$.
Taking all whole grid cubes in $E_h$ gives the kernel
of $K_h-1$ in \eqref{eq:layerload}. Since $\lambda_M\le L_M$,
a fixed positive $u$ works for this kernel at every scale.

\section{Suppressing a crossing by testing its volume}
\label{sec:flagband}
If the marked component has too few sites in a separating
annulus it has a good chance to avoid all its flags. To
bound this probability we estimate the mean square of the
pair on the surviving graph. The initial graph can already
have holes.

Use $E=E_r$, $K_r(H)$ as in \eqref{eq:layerload}, and
$\Sigma_t=\partial Q_t$ with $t$ uniform over the integers
in $[7r/2,4r]$.
Allow an arbitrary translate of the entire setup.
A test on the inside is supported in $Q_r$ and one
on the outside in $Q_{8r}^c$. Both are nonnegative
measures of mass at most one, with full pair
energy at most $M A_r$. Let $H$ be a subgraph
with $K_r(H)\le M$. Fix an integer $1\le h\le r$.
Flag each present site of $E$ independently with probability $1-e^{-1/\chi_h}$.
In two vacua on $H$ delete all components meeting flags and
call the remaining graph $J$.

\begin{theorem}[A single annulus]\label{thm:flagband}
For opposite tests $i,j$,
\begin{equation}
  \E G_J(i,j)
       =\int \exp(-|C\cap E|/\chi_h)\dd W_H^{i,j}
       \le C_M (h/r)^c A_r
 \label{eq:flagband}
\end{equation}
with $c=\epsilon/4$. The tests may depend on $H$ and are fixed before
drawing the flags and currents.
\end{theorem}

To prove this bound we use the surviving row twice, first to
control the squared prediction on a layer, then to restrict
the cost of a flag outside a neighbourhood of that layer.

\subsection{Mean square of a remaining row}

\begin{proof}[Proof of Theorem~\ref{thm:flagband}]
It suffices to consider finitely supported tests, as in
Lemma~\ref{lem:lossmoments}. Truncation preserves both upper
bounds on a test by positivity of $G$. The two sides of the
identity in \eqref{eq:flagband} increase to their full values
by summing the nonnegative masses over the two endpoints.

Equation \eqref{eq:flagexposure} with both functions one gives
the identity in \eqref{eq:flagband}. We need the same calculation
with equal tests and \emph{one specified visit}. Let $i$ be
either test and put $f(z)=G_J(i,z)$. On the remaining graph
\eqref{eq:visit} identifies $f(z)^2$ with the mass visiting
$z$ under $W_J^{i,i}$. Hence
\begin{equation}\label{eq:flagrow}
 0\le f(z)\le C A_r\quad(z\in E),\qquad
 \sum_{z\in E}\E f(z)^2
   =\int |C\cap E|e^{-|C\cap E|/\chi_h}\dd W_H^{i,i}
   \le M\chi_h A_r/e .
\end{equation}
For the first bound use separation. For the last use
$x e^{-x}\le1/e$ and $G_H(i,i)\le M A_r$. We will need
both the pointwise and the summed bounds. Put
\[
              \omega=\epsilon/64 .
\]
We can assume $h/r$ smaller than any required
absolute constant, since otherwise the full pair
bound suffices.

Take a small fixed $\tau>0$ and the largest dyadic
$S\le\tau h$. If $\tau h<1$ use singletons for
the projection, giving
\[
       \E\E_t p_{\Sigma_t}^{J}(i)^2
                       \le C M A_r\chi_h/r
\]
by \eqref{eq:flagrow}, which suffices for bounded
$h$. Otherwise, at dyadic $s\le S$, let a cube
fail if
\[
                 d_J(B)>(s/h)^\omega A_s.
\]
Apply Lemma~\ref{lem:groupcost} with reference radius $h$,
exponent $\omega$, and $\tau$ sufficiently small. This uses
the passing test inside each individual cube and requires no
bound on $K_h(J)$. Since $G_J(i,z)\le C A_r$ throughout
the layer, the squared projection on the sites assigned to
$B$ of side $s$ is at most
\[
                    C (A_r/A_s) G_J(i,V_B).
\]
This covers both first failures and final passes.

At side $s$ take a uniform cube $B$ from the grid
cubes meeting at least one of the allowed layers.
There are comparable to $(r/s)^3$ such cubes. Write
$\E_B$ for their average. A given cube meets a
fraction at most $C s/r$ of the layers. Thus
its scale contributes to
$\E\E_t p_{\Sigma_t}^{J}(i)^2/A_r$
at most
\begin{equation}
   C (r/s)^2 (A_r/A_s)
        \E_B\E\left[\1_{\{\mathrm{fail}\}}
                   G_J(i,V_B)/A_r\right].
 \label{eq:flagprice}
\end{equation}
For final passes remove the indicator at $S$. By
\eqref{eq:flagrow} and disjointness of the cubes,
\begin{equation}
       \E_B\E (G_J(i,V_B)/A_r)^2
                                      \le C_M\chi_h/\chi_r.
 \label{eq:flagcubes}
\end{equation}
Thus the final pass cost is at most
$C_M(h/r)^{\epsilon/2}$. Indeed for all $s\le r$,
\begin{equation}
   (r/s)^2(A_r/A_s)\sqrt{\chi_s/\chi_r}
                 =\sqrt{(r/s) A_r/A_s}
                    \le C (s/r)^{\epsilon/2}.
 \label{eq:halfmargin}
\end{equation}

\subsection{Flags near and far from a failed cube}

Let $y$ be a corner of $B$ and choose
\[
              d=\lceil C_0 s(h/s)^{2\omega}\rceil.
\]
Take $C_0$ large enough below, $\tau$ small so
$32d\le h$, then $h/r$ small enough that the
$32d$ neighbourhoods are in $E$. The latter
restriction only concerns the cubes meeting a layer.
We split the failures into four possible causes.

\paragraph{Previous losses.}
The cubes with
$d_H(B)>\tfrac13(s/h)^\omega A_s$
have fraction at most
\[
            C M (r/s)^\nu(h/s)^\omega A_r/A_s .
\]
We also exclude $K_d(y,H)>2$. This costs a fraction
at most $C M (r/d)^\nu A_r/A_d$. Indeed in the
average over $B$, each smaller grid cube in that
sum occurs at most $C(d/s)^3$ times. Use
\eqref{eq:layerload} at $r$. Since
$A_s/A_d\le C(d/s)^{3/2}$, these two exclusions
cost in \eqref{eq:flagprice}, using just the
pointwise row bound, at most
\[
          C_M (s/r)^{2\epsilon-\nu-3\omega}.
\]

\paragraph{Flags within $16d$.}
Let $J^{\rm near}$ result from only the flags in
$Q_{16d}(y)$. The expected additional
loss $G_H(V_B,V_B)-G_{J^{\rm near}}(V_B,V_B)$
is at most
\[
          \chi_h^{-1}\sum_{z\in Q_{16d}(y)}G(z,V_B)^2
                               \le C B_d/\chi_h .
\]
Use a union bound on the marked hit in $H$ and the
single-visit identity, then the full square sum.
Thus the probability that the additional loss
exceeds $\tfrac13(s/h)^\omega A_s$ is at most
\[
           C(h/s)^{3\omega}\chi_s/\chi_h,
\]
since $B_d/B_s\le C d/s$. Apply Cauchy--Schwarz
in \eqref{eq:flagprice}, \eqref{eq:flagcubes} and
\eqref{eq:halfmargin}. The cost is at most
$C_M (s/r)^{\epsilon/2}(h/s)^{3\omega/2}$.

\paragraph{Distant flags without an intrusion.}
If none of the components meeting a flagged site
outside $Q_{16d}(y)$ enters $Q_d(y)$, all changes
from $J^{\rm near}$ to $J$ are outside $Q_d(y)$
or incident to the boundary. Isolating the interior
costs at most $C A_d$ in its pair averaged on $B$. Indeed
delete $\partial Q_{\lfloor d/2\rfloor}(y)$ in $J^{\rm near}$
and apply \eqref{eq:positiveloss}. The prediction from this
surface has squared norm at most $C A_d$ by
\eqref{eq:depletedprediction}, since $B\subset Q_{d/4}(y)$.
Choose $C_0$ so large
that $C A_d\le\tfrac13(s/h)^\omega A_s$.
This cause alone cannot complete a failure.

\paragraph{An intrusion from a distant flag.}
Let $I_B$ be the event that some component meeting a flag
outside $Q_{16d}(y)$ enters $Q_d(y)$. This event is determined
by the exposed components. Use its indicator in
\eqref{eq:flagexposure} to retain the surviving row,
\begin{equation}\label{eq:survivingintrusion}
  \E[\1_{I_B}G_J(i,V_B)]
    =\int e^{-|C\cap E|/\chi_h}
          \Pr_{H-C}^{0,0}(I_B)\dd W_H^{i,V_B}.
\end{equation}

For a fixed $D=H-C$ use \eqref{eq:cubehit} on $Q_d(y)$.
The target is the set of flagged sites beyond $16d$.
For a site $z$ of its testing annulus, the probability
of a hit of a flagged site at distance at most $2h$
from $y$ and beyond $16d$ costs at most
\[
                \chi_h^{-1}\sum_{w\in Q_{2h}(y)}G(z,w)^2
                               \le C A_h.
\]
Any more distant hit costs at most $C A_h$ by the
depleted excursion bound. This estimate averages
only flags and the vacua on $D$. Therefore
\begin{equation}
          \Pr_{H-C}^{0,0}(I_B)
                \le C K_d(y,H-C)^P A_h/A_d .
 \label{eq:flagfar}
\end{equation}

We now integrate the power of $K_d$ together with the row.
Average over $B$ as before, retaining only $K_d(y,H)\le2$.
Let $\mu$ be this average on pairs $(B,C)$ with weight
$e^{-|C\cap E|/\chi_h}\dd W_H^{i,V_B}/A_r$, and set $K=K_d(y,H-C)$.
Then for a fixed small $u>0$
\[
   \int 1\dd\mu\le C_M\sqrt{\chi_h/\chi_r},\qquad
   \int e^{uK}\dd\mu\le C_M\sqrt{A_s/A_r}.
\]
The first bound is \eqref{eq:flagcubes}, since integrating
the weight gives the mean surviving row. For the second
drop the exponential weight, use \eqref{eq:averagedloss}
with the kernel of $K_d-1$ in \eqref{eq:cubekernel}, and
recall that $G(V_B,V_B)\le C A_s$.
By Hölder with $\gamma=\epsilon/6$,
\begin{equation}\label{eq:survivingmoment}
 \int K^P\dd\mu
 \le C\left(\int 1\dd\mu\right)^{1-\gamma}
       \left(\int e^{uK}\dd\mu\right)^\gamma
 \le C_M \sqrt{\chi_h/\chi_r}\,(r/s)^{\epsilon/4},
\end{equation}
since $K^{P/\gamma}\le C e^{uK}$ and
$A_s\chi_r/(A_r\chi_h)\le(r/s)^3$.
Thus \eqref{eq:survivingintrusion} and \eqref{eq:flagfar}
give an intrusion cost in \eqref{eq:flagprice} of at most
\begin{align*}
 C_M (r/s)^{\epsilon/4}
       (r/s)^2 (A_r/A_s)(A_h/A_d)\sqrt{\chi_h/\chi_r}
 \le C_M' (h/r)^{\epsilon/4}(s/h)^{7\epsilon/4-3\omega}.
\end{align*}
Use \eqref{eq:halfmargin} at $h$,
then $(h/s)^2(A_h/A_s)^2\le C(s/h)^{2\epsilon}$
and $A_s/A_d\le C(h/s)^{3\omega}$.

In the three costs summed over $s$, the powers of $s/h$ are
positive and those of $h/r$ are at least $\epsilon/4$. Summing through $S$ gives
$C_M(h/r)^{\epsilon/4}$ for the mean squared projection
divided by $A_r$, for either test. Average the positive separator inequality
using Cauchy--Schwarz to obtain \eqref{eq:flagband}.
\end{proof}

\section{Large marked components on most scales}
\label{sec:thick}

We now iterate the single annulus estimate. A loss
in powers of the ratio in conditioning a marked
component would be too expensive for a single
application of Theorem~\ref{thm:flagband}. Instead
we compare the measure of a small number of visits
on many annuli to an experiment on two vacua
alone. In that experiment the loss in the pair
can be multiplied over selected annuli.

Fix $1\le s\le R/2$. On the full lattice take a probability
$\alpha$ in $Q_s$ with $G(\alpha,\alpha)\le M_0 A_s$, and
a \emph{single} site $y$ with $|y|\ge R$. Write
\[
     W=W_F^{\alpha,\delta_y},\qquad
     g_y=G(0,y),\qquad G(\alpha,y)\asymp g_y .
\]
Use $\Pr_W,\E_W$ for probability and expectation under $W$ normalized by its mass $G(\alpha,y)$.
All estimates are uniform in $y$. We can stop testing annuli
at scale $R$ even when $|y|/R$ is arbitrarily large. Translate
the geometry as needed.

Use the powers $r$ of $B_0=2^{18}$ with
\[
              64s\le r\le R/4096 .
\]
Write $\mathcal R$ for this set and $n$ for its
cardinality, so $\log(R/s)\le C(1+n)$. For this
section $E(r)=E_r$ as in \eqref{eq:layerload}, and
$V(r)$ is uniform on $E(r)$.

\begin{theorem}[Volume and potential on most annuli]\label{thm:thick}
For every $N<\infty$ and $0<\theta<1$
there is a $\delta>0$ such that except on a set
of $\Pr_W$-probability at most $C_N(s/R)^N$, at
least $(1-\theta)n$ of the radii satisfy
\begin{align}
     |C\cap E(r)|&\ge \delta\chi_r,\notag\\
     \max_{x\in E(r)}G(x,\one_{C\cap E(r)})&\le B_r/\delta.
 \label{eq:thick}
\end{align}
The constants, including $\delta$, may depend on
$M_0,\theta,N$.
\end{theorem}

\subsection{The exponential cost of losses on separated shells}

For every prescribed $L<\infty$, outside
$\Pr_W$-probability at most $C_L e^{-Ln}$,
\begin{equation}
    \sum_{r\in\mathcal R}\ \sum_{u=r/64,r,64r}
                  K_u(F-C)\le C_L n .
 \label{eq:manyloads}
\end{equation}
We give a kernel estimate that also deals with
concentration of the counted sites in very small
cubes. For each $u$ in \eqref{eq:manyloads} take
a symmetric positive semidefinite entrywise
nonnegative kernel $M_u$ supported on
$E(u)\times E(u)$ or on a fixed small enlargement,
say with radii $[u,7u]$. Suppose
\[
   \sum_{x,y} M_u(x,y)\le C/A_u,\qquad
 L_{M_u}^2=\operatorname{tr}(M_u G M_u G)\le C .
\]
Let $M$ be the sum of any subcollection of these
kernels. We have
\begin{align}
  \operatorname{tr}(M G M G)&\le C n,\qquad
       \|G^{1/2} M G^{1/2}\|_{\rm op}\le C,
 \label{eq:manyspectral}
\end{align}
using restrictions to the finite support. Indeed
factor through the direct sum of the kernel spaces.
The blocks $M_u^{1/2}G M_v^{1/2}$ have squared
Hilbert--Schmidt norm $\operatorname{tr}(M_u G M_v G)$.
For $u<v$ this is bounded by
$C A_v/A_u$ using the separated supports and the
two mass bounds. This is summable geometrically
even after a square root. Summation of squares
gives the first bound and the row and column sum
test gives the second, since the direct sum product
has the same nonzero spectrum.

The support of $M$ lies in $Q_l$, $l=\lfloor R/8\rfloor$,
since $7\cdot64/4096<1/8$. For $n>0$ this cube also contains
$Q_s$. Condition the far spin on $Q_l$ in
Lemma~\ref{lem:lossmoments}. By \eqref{eq:exteriorone} and
\eqref{eq:cubehit} with target $\{y\}$,
\begin{equation}\label{eq:farcondition}
 \|\E[\sigma_y\mid\sigma_{Q_l}]\|_2^2
   \le q_F(y,Q_l)
   \le \frac{C}{A_l}\sum_z U_l(z)G(z,y)^2
   \le C g_y^2/A_R .
\end{equation}
Here $K_l(F)=1$, a single-site hit costs the square of the
pair and $|z|\le 6l$ in the sum. The factor $g_y$ thus
cancels on dividing by the marked mass. By \eqref{eq:averagedloss}
and \eqref{eq:manyspectral}, for a fixed small $c>0$,
\begin{equation}
      \E_W \exp\{c\,M:(G-G_{F-C})\}
                 \le C \sqrt{A_s/A_R}\exp(C n).
 \label{eq:manymgf}
\end{equation}
The kernel for $K_u-1$ meets the two bounds by \eqref{eq:cubekernel}
and summability of the weights. Since
$\sqrt{A_s/A_R}\le C \exp(C n)$, exponential Markov
proves \eqref{eq:manyloads}.

\subsection{A product of local transmissions}

For $r\in\mathcal R$ put
\[
 I_r=V(r/64),\qquad O_r=V(64r),\qquad
              T_r(D)=G_D(I_r,O_r)/A_r.
\]
If $\mathcal B$ is any
subset of radii at which
$K_{r/64}(D),K_{64r}(D)\le M$, then
\begin{equation}
  G_D(\alpha,y)
             \le C g_y \prod_{r\in\mathcal B} C_M T_r(D).
 \label{eq:manyproduct}
\end{equation}
Indeed apply \eqref{eq:uniformproduct} successively
at the two cuts of each selected radius in increasing
order. Each new annular test is on the inside of
the next cut, and the far mark stays on the outside.
This gives the product of pairs between successive
tests divided by the product of $A_u$ at the cuts,
with a fixed factor at each. The first test pairs
with $\alpha$ at cost $C A_u$ for its own $u$.
Every link from an outer test to the next inner one
costs $C A_u$ at the latter scale. The final link
to $y$ costs $C g_y$, since $|y|\ge R$. The remaining factors
are $G_D(I_r,O_r)/A_{64r}$, bounded by $C T_r(D)$.
The empty product holds as well.

\subsection{The order of exposure on several annuli}

Fix $0<\vartheta<1$ and a large $D_0>0$. We show
that with a sufficiently small fixed $\delta_0>0$,
for any deterministic $\mathcal A\subset\mathcal R$
of size at least $\vartheta n$,
\begin{equation}
    \Pr_W\{ |C\cap E(r)|<\delta_0\chi_r\
                           (r\in\mathcal A)\}
                      \le C e^{-D_0 n}.
 \label{eq:manythin}
\end{equation}
All constants below can depend on $D_0,\vartheta,M_0$.
An initial bounded number of radii can be dropped
by reducing $\vartheta$ by a factor two and handling
bounded $n$ by the constant.

Take $0<\eta<1/2$ small to be determined. Drop
$r<2/\eta$ and call the remaining selected radii
$\mathcal A'$ with size $m\ge\vartheta n/2$ for
$n$ sufficiently large. Set $h_r=\lfloor\eta r\rfloor$.
In two vacua on $F$ flag the sites of each selected
$E(r)$ with probability $1-e^{-1/\chi_{h_r}}$, independently
across sites and annuli. Expose the
components touching those flags successively in
any fixed order of the annuli. Write $J_r$ for
the graph before the step at $r$, $J'_r$ for the
graph immediately after and $J$ for the final graph.
This is the reference probability measure, denoted
by $\mathbb P_0$. We have
\begin{align}
     Z=\mathbb E_0 G_J(\alpha,y)
        =\int\exp\left(-\sum_{r\in\mathcal A'}
                      \frac{|C\cap E(r)|}{\chi_{h_r}}\right)\dd W .
 \label{eq:manytilt}
\end{align}
At each step conditional on the previous exposures
the two remaining currents are vacua on $J_r$.
The identity follows from Lemma~\ref{lem:flagexposure}
applied to all selected annuli at once.

\paragraph{The cost of large losses.}
Call $r\in\mathcal A'$ good if
\begin{equation}\label{eq:manyprior}
        K_r(J_r),\ K_{r/64}(J),\ K_{64r}(J)\le M .
\end{equation}
The first test is before the step and the other two are
after all steps. Let $H$ be the event that at least $m/2$
radii are good. For any $L$ we can choose $M$ independently
of $\eta$ so that
\begin{equation}\label{eq:manybad}
   \mathbb E_0[\1_{H^c}G_J(\alpha,y)]
                     \le Z/2+C_L g_y e^{-Ln}.
\end{equation}

Apply \eqref{eq:flagexposure} with $Y=\one_{H^c}$ and $f=1$.
Given $C$ on the right of \eqref{eq:manytilt}, expose the
flags and two fresh vacua on $F-C$ in the same order.
The graphs in \eqref{eq:manyprior} still contain $C$.
Removing it can only increase the losses.

By \eqref{eq:manyloads} the initial sum of the three losses
on $F-C$ over $r\in\mathcal A'$ is at most $C_L n$ except
for mass at most $C_L g_y e^{-Ln}$, since the exponential
in \eqref{eq:manytilt} is at most one. Each additional loss
in $K_u$ has conditional mean at most $C$. In fact for
$u=r$ all earlier flags are at distance at least $c u$
from $E(u)$, and for $u=r/64,64r$ this holds for all flags.
For a pair in the testing cubes the mean extra loss is the
pair mass for a hit of these flags. It costs at most $C A_u$
by \eqref{eq:depleted} in $F-C$ for pairs closer than a
small multiple of $u$, and by the full pair bound otherwise.
Sum the weights in \eqref{eq:layerload}. Thus off the
exceptional set of $C$ the conditional mean of the total
is at most $C'_L n$. On $H^c$ the total exceeds $mM/2$.
Use $m\ge\vartheta n/2$ and Markov's inequality to bound
the conditional probability by $1/2$. This proves
\eqref{eq:manybad}.

\paragraph{Averaging the product.}
Fix $\mathcal B\subset\mathcal A'$ of size $\lceil m/2\rceil$.
If all its radii are good, \eqref{eq:manyproduct} and
$J\subset J'_r$ give the product below. Keeping just the first
condition in \eqref{eq:manyprior} we obtain
\[
 \1_{\{\mathcal B\ {\rm all\ good}\}}G_J(\alpha,y)
 \le C g_y\prod_{r\in\mathcal B}
       \big(C_M\1_{\{K_r(J_r)\le M\}} T_r(J'_r)\big).
\]
The advantage is that each factor is known at the end of its
step. Just before step $r$,
\begin{equation}\label{eq:manytrial}
 \mathbb E_0\big[\1_{\{K_r(J_r)\le M\}} T_r(J'_r)
                  \mid\text{past}\big]\le C_M\eta^c
\end{equation}
by Theorem~\ref{thm:flagband}, since the two tests $I_r,O_r$
meet its energy bounds for an absolute choice of $M$ or larger.
Condition in reverse order and sum over the possible subsets.
With \eqref{eq:manybad} this gives
\[
    Z\le Z/2+C_L g_y e^{-Ln}
        + C g_y 2^m(C_M\eta^c)^{\lceil m/2\rceil}.
\]
Choose $L>D_0+2$, then $M$ and then $\eta$ small enough
that $Z\le C g_y e^{-(D_0+1)n}$.
Finally choose $\delta_0$ so small that
$\delta_0\chi_r/\chi_{h_r}\le1$ at all retained
radii by \eqref{eq:bothpowers}. On the event in
\eqref{eq:manythin} the exponential in
\eqref{eq:manytilt} is at least $e^{-n}$.
This proves \eqref{eq:manythin}.

\filbreak
\subsection{Controlling concentration inside a shell}

For dyadic $d\le r$, let $B$ range over grid
cubes of side $d$ meeting $E(r)$. For any
$0<\zeta<2\xi$ put
\[
    U_r(C)=\max_{d,B}
                   (d/r)^\zeta |C\cap B|/\chi_d .
\]
For every prescribed $L$ and $\vartheta>0$, there
is a constant $M$ such that, except on a set of
$\Pr_W$-probability at most $C_L e^{-Ln}$,
at most $\vartheta n$ radii have $U_r(C)>M$.

Indeed for one choice of $d,B$ at each selected
radius take the kernel diagonal on $B$ with entries
$1/\chi_d$. Its $L$ bound is absolute by
$d^3 B_d\asymp\chi_d^2$, and the loss against it
is exactly $|C\cap B|/\chi_d$. The kernel mass
$d^3/\chi_d=1/A_d$ is at most $C/A_r$ and the
support is within the allowed enlargement for
\eqref{eq:manyspectral}. Use \eqref{eq:manymgf}
and sum the probabilities for the offending
choices. This costs at most
\[
     C e^{C n} \sum_{k\ge\vartheta n}
      \binom nk\left(\sum_{j\ge0}
                C 2^{3j}\exp(-c M 2^{j\zeta})\right)^k
\]
where $d=2^{-j}r$. Take $M$ sufficiently large.
If integer rounding is needed take $k\ge1$.

If $U_r(C)\le M$, for any $x\in E(r)$ dyadic
summation gives
\begin{equation}
 \sum_{y\in C\cap E(r)}G(x,y)
      \le C M\sum_{d\le r}(r/d)^\zeta B_d
                                    \le C_\zeta M B_r.
 \label{eq:thickpotential}
\end{equation}
Each shell uses a bounded number of cubes, including
the central site and the fixed multiple of $r$ at
the largest scale. In the last inequality use
$B_d/B_r\le C(d/r)^{2\xi}$ by \eqref{eq:bubbleratio}
and \eqref{eq:patchpowers}, with $\zeta<2\xi$. For $\delta\le \min(\delta_0,(C_\zeta M)^{-1})$ the
two successful tests give \eqref{eq:thick}.
Take $\vartheta=\theta/2$ here and in
\eqref{eq:manythin}, using a union bound over
at most $2^n$ subsets for the volume. Choose
$L,D_0$ large enough in terms of $N$ and the
fixed base $B_0$. This proves Theorem~\ref{thm:thick}.
\hfill$\square$

%% file: 13-targetset.tex
\chapter{Hitting probabilities and spin capacity}\label{ch:targetset}
\begin{chapterguide}
A current with a pair of sources grows when we add a vacuum. To estimate
this growth we need to know how often two vacua reach a prescribed set. We
use the cube and annulus estimates of \chap{passage}, then pay for the pair energy by
counting hits on two parts of the set. The application is
Corollary~\ref{cor:targetpotential}.
\par\smallskip
\road{sec:targetcapacity}{A distant set}\enspace\textcolor{ruleline}{/}\enspace
\road{lem:targetdamage}{After a hit}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:doubletarget}{Two parts}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:chargeenergy}{Charge energy}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:potential}{Equilibrium potential}.
\end{chapterguide}

\section{Hitting a set from a distant point}
\label{sec:targetcapacity}

Use the full critical pair in the definition
\begin{equation}\label{eq:capacity}
 \operatorname{cap}(S)=\max_{\substack{\pi\ge0,\ \pi\ne0\\
                                        \supp\pi\subset S}}
                 \frac{(\sum_z\pi_z)^2}{G(\pi,\pi)}
\end{equation}
for finite $S$, with value zero for the empty set. For nonempty
$S$ we can normalize to $\sum\pi=1$, so the maximum exists.
This capacity uses nonnegative weights, as does
Theorem~\ref{thm:positivecut}.
Use $F$ for the full critical lattice. For two ordinary
vacua on $D$ let $C_v$ be the component of $v$ in their sum
and $B_S$ the union of the components touching $S$. Write
$q_D(v,S)=\Pr_D(C_v\cap S\ne\varnothing)$ and $q=q_F$.
All missing marks have zero weight.

\begin{theorem}[An arbitrary target]\label{thm:targetcapacity}
If $S\subset Q_s$, $s\ge1$, $|v|\ge16s$ and
$g_v=G(0,v)$, then
\begin{equation}
               q(v,S)\le C g_v^2\operatorname{cap}(S)
                  \qquad\text{uniformly in } S .
 \label{eq:targetcapacity}
\end{equation}
\end{theorem}

The main issue is to pay for pairs of sites at all distances.
We will distribute charge on the set according to hit probabilities.
If two parts can both be hit, the sum of their probabilities
overcounts the hit of their union. This excess will bound a part
of the charge energy. To compare simultaneous hits with separate
hits, first control how far the components observed before a hit
can travel.

\subsection{The graph left by a component conditioned to hit}

Use the band $E_t$ of \eqref{eq:layerload} with uniform measure
$U_t$ and exponent $\nu$. Theorem~\ref{thm:cubehit}
gives for any graph $D$ left by deletions, with $T$ outside
$Q_{8t-1}(y)$,
\begin{equation}
 \Pr_D(Q_t(y)\leftrightarrow T)
  \le \frac{C K_t(y,D)^P}{A_t}\sum_z U_t(z-y)q_D(z,T).
 \label{eq:targetcube}
\end{equation}
In particular on $F$ with $T=\{v\}$, switching at a single
site gives $q(v,Q_s)\le C g_v^2/A_s$.
Exposing any finite list of vacuum components leaves two vacua
on their complement. This holds also in free exhaustion since
the components at fixed sites are tight by
Corollary~\ref{cor:depletedarm}.

Order $S$. If $D_i$ is the graph after removing the components
of earlier sites, \eqref{eq:telkernel} gives
\[
 Q_S(x,y):=G(x,y)-\E G_{F-B_S}(x,y)
  =\sum_{i\in S}\E G_{D_i}(x,i)G_{D_i}(i,y)
  \le\sqrt{q(x,S)q(y,S)} .
\]
Take $l=32s$, $|v|\ge16l$ and $q(v,S)>0$. Here we take $s$
integer by rounding down. Suppose that for some $L\ge1$,
\begin{equation}
        q(x,S)\le L (A_l/g_v)^2 q(v,S)
                      \qquad(l\le |x|\le7l).
 \label{eq:targetstrong}
\end{equation}
Let $\E_*$ and $\Pr_*$ condition on $C_v$ hitting $S$.
In the proof of Theorem~\ref{thm:targetcapacity} we will
use \eqref{eq:targetstrong} only on subsets with large hit
probability relative to their capacity.

\begin{lemma}[The other components after a hit]\label{lem:targetdamage}
Under \eqref{eq:targetstrong}, for every $x,y\in E_l$,
\begin{equation}\label{eq:hitpair}
  \E_*\big[G(x,y)-G_{F-C_v}(x,y)\big]\le C(1+\sqrt L)A_l .
\end{equation}
In particular $\E_* K_l(F-C_v)\le C(1+\sqrt L)$.
For $m\ge16l$ the conditional probability that another
component touches $S$ and reaches $\partial Q_m$ is at most
$C(1+\sqrt L)(A_m/A_l)^{1/P}$, with $P$ from \eqref{eq:targetcube}.
\end{lemma}

\begin{proof}
Let $I$ be the first site of $S$ in $C_v$. We first
estimate the additional loss on removing $C_v$ from $D_I$.
On a fixed graph $D$ flag just $v$ and keep the indicator
that its component contains $i$. By \eqref{eq:flagexposure},
\begin{equation}\label{eq:twosourceloss}
 \E_D^{0,0}\!\left[\one_{\{i\in C_v\}}(G_D-G_{D-C_v})(x,y)\right]
    =\int\left(G_D(v,i)^2-G_{D-C}(v,i)^2\right)\dd W_D^{x,y}.
\end{equation}
Indeed the probability of the recorded event in two vacua on
either graph is the square of the corresponding pair. It is zero
if either mark was removed. For $0\le b\le a$ use
$a(a-b)\le a^2-b^2\le2a(a-b)$ and \eqref{eq:firstloss}.
Thus \eqref{eq:twosourceloss} lies between
$G_D(v,i)J_D(v,i,x,y)$ and twice this quantity.

Take $D=D_i$ after the earlier exposures. The recorded event is
then exactly $I=i$, and $J_D(v,i,x,y)\le G_D(v,x)G_D(i,y)$.
Average the upper bound and sum over $i$ by \eqref{eq:telkernel}. For $x,y$ in the band of
\eqref{eq:targetstrong}, this gives
\begin{align}
 &q(v,S)\E_*\left[G_{D_I}(x,y)-G_{D_I-C_v}(x,y)\right]\notag\\
 &\hspace{18mm}\le C g_v Q_S(v,y)
      \le C\sqrt L A_l q(v,S).
 \label{eq:hitincrement}
\end{align}
The last step uses $Q_S(v,y)^2\le q(v,S)q(y,S)$.

We still have to restore the components exposed before $I$.
Reverse the order. Given $C_v$ on the hit, take the two remaining
vacua on $D=F-C_v$. Denote the union of their components meeting
$S$ by $B$. It contains all the earlier components. With
$\Delta_J=G-G_J$, Griffiths gives
\begin{equation}\label{eq:restoreprior}
 \Delta_D\le G-G_{D_I-C_v}
          \le \Delta_{F-B}+G_{D_I}-G_{D_I-C_v}.
\end{equation}
The first term uses the graph with $C_v$ put back. Comparing
both graphs with $D-B$ gives
\[
         \Delta_{F-B}\le\Delta_D+(G_D-G_{D-B}) .
\]
Given $C_v$, the last difference has mean $Q_{D,S\cap D}$
from \eqref{eq:telkernel}, at most $C A_l$ for $x,y$ in
the band by \eqref{eq:depleted} at the two sites. We use this
comparison only when $B$ comes near $x$.

\paragraph{A local bound on the earlier loss.}
For $l<|x|<7l$ put $r(x)=\min\{|x|-l,7l-|x|,l\}$. Let
\[
       N=\max_{x,y}\frac{\E_* \Delta_D(x,y)}{A_{r(x)}} ,
\]
where $x$ is as above and $l\le |y|\le7l$. This is finite at
each $l$. Fix such a pair and write $r=r(x)$. For dyadic
$1\le t\le\delta r$, with $0<\delta<1/64$, put $K_t=K_t(x,D)$.
Since $r(z)\asymp r$ throughout $E_t(x)$,
\begin{equation}\label{eq:priorlocal}
             \E_*(K_t-1)\le C N A_r/A_t .
\end{equation}
Indeed the expected loss in every averaging cube in
\eqref{eq:layerload} is at most $C N A_r$. At side $j$ there
are $O((t/j)^3)$ cubes and $\sum_{j\le t}(j/t)^\nu\le C$.

Given $C_v$, the probability that $B$ meets $Q_t(x)$ is at most
\begin{equation}\label{eq:hitfraction}
 \min\{1,C K_t^P A_l/A_t\}
   \le C A_l/A_t+C (K_t-1)(t/l)^{1/P}.
\end{equation}
Use \eqref{eq:targetcube} with target $S\cap D$ and
\eqref{eq:depleted} at distance comparable to $l$. For $K_t\le2$
keep the first bound. Otherwise take its power $1/P$, since
$P\ge1$ and $A_l/A_t\le C t/l$.

Classify by the first $t$ giving a hit. Then
$\Delta_{F-B}(x,y)\le C A_t$. For $t>1$ use \eqref{eq:box}
in the intact cube $Q_{t/2}(x)$ when $|x-y|\le t/4$ and
the full pair bound otherwise. At $t=1$ use $G\le1$.
With no hit the same argument at the largest scale gives
$C_\delta A_r$, also valid if there are no scales.
Combining the two bounds, at this pair
\[
 \Delta_{F-B}\le C_\delta A_r+(G_D-G_{D-B})
       +\sum_{t\le\delta r}\one_{\{B\cap Q_t(x)\ne\varnothing\}}
                                \min\{\Delta_D,C A_t\}.
\]
The first hit alone suffices in the sum, so $G_D-G_{D-B}$ occurs
just once. Given $C_v$ the minimum is fixed. In \eqref{eq:hitfraction}
use $\Delta_D$ with the first term and $C A_t$ with the second.
Averaging and applying \eqref{eq:priorlocal} gives
\[
 \E_*\Delta_{F-B}(x,y)
   \le C_\delta A_r+C N A_r
            \sum_{t\le\delta r}\big(A_l/A_t+(t/l)^{1/P}\big)
   \le C_\delta A_r+C'\delta^{1/P}N A_r .
\]
Choose $\delta$ so the last coefficient is at most $1/2$.
Now \eqref{eq:restoreprior} and \eqref{eq:hitincrement} give
$N\le C(1+\sqrt L)+N/2$.

On $E_l$ we have $r(x)=l$, giving \eqref{eq:hitpair}.
Summing the weights as in \eqref{eq:priorlocal} gives the bound
on $K_l$. Given $C_v$, apply \eqref{eq:targetcube} at $l$ on
$D$ with target $\partial Q_m$. The average hit probability
there is at most $C A_m$ by \eqref{eq:depleted}. Taking the
power $1/P$ bounds the conditional crossing probability by
$C K_l(D)(A_m/A_l)^{1/P}$. Average to conclude.
\end{proof}

\subsection{Two small parts of the target}\label{sec:doubletarget}

Let $S_i\subset Q_r(z_i)$, $i=1,2$, with
$R=|z_1-z_2|$, and assume $\min_i|v-z_i|\ge2 R$.
Suppose both translated versions of \eqref{eq:targetstrong}
hold, with $l=32r$ and the same $L$. Then, for
$R\ge C_L r$, we have
\begin{equation}
 \Pr(C_v\text{ hits both }S_1,S_2)
      \ge c_L \frac{A_R}{G(v,z_1)^2}\,q(v,S_1)q(v,S_2).
 \label{eq:targetdouble}
\end{equation}
Increase $C_L$ throughout as needed. The zero case
is immediate. Choose $m=M_L r$ integral so large
that the crossing bound in Lemma~\ref{lem:targetdamage}
is at most $1/2$. On each side order the set and
at a site $x$ let $E_x$ be the union of components
touching earlier sites of that side. With $D_x=F-E_x$
we obtain separately on each side
\[
  \sum_{x\in S_i}\E\big[
       \one_{\{E_x\subset Q_m(z_i)\}}G_{D_x}(v,x)^2\big]
                     \ge q(v,S_i)/2 .
\]
At the first hit $x$, all earlier components are distinct
from $C_v$. Given $E_x$, the chance of this first hit is
$G_{D_x}(v,x)^2$.

Take $x\in S_1,y\in S_2$. For prescribed earlier unions
$A,B$ in the respective cubes of radius $m$, we have
\begin{equation}\label{eq:earlierunions}
  \Pr(E_x=A,E_y=B)\ge\Pr(E_x=A)\Pr(E_y=B).
\end{equation}
The cubes are disjoint. The internal weights on $A,B$ agree
on both sides and all cuts are vacant. In a finite box the
ratio is $(Z_{F-A-B}Z_F/(Z_{F-A}Z_{F-B}))^2\ge1$ by Griffiths
on restoring bonds at $B$. Exhaust with $A,B$ fixed.
Given the unions, two vacua remain on $D=F-A-B$. There
$x,y$ both join $v$ with probability at least
$G_D(v,x)G_D(v,y)G_D(x,y)$.
Indeed take the lower bound in \eqref{eq:twosourceloss}
with $i=x$ and last pair $y,y$. The loss on the diagonal is
$\one_{\{y\in C_v\}}$ and $J_D(v,x,y,y)=G_D(v,y)G_D(x,y)$.

Set $g=G(v,z_1)\asymp G(v,z_2)$ and let $\alpha_x,\alpha_y$
be the inner factors of Theorem~\ref{thm:remoteproduct} at
radius $2m$ about $z_1,z_2$, respectively. By \eqref{eq:bothcomp},
\[
 G_{D_x}(v,x)\asymp G_D(v,x)\asymp\alpha_x g,\quad
 G_{D_y}(v,y)\asymp G_D(v,y)\asymp\alpha_y g,\quad
 G_D(x,y)\asymp\alpha_x\alpha_y A_R .
\]
For the graph with both holes take the intact outer radius
$\lfloor R/2\rfloor$ about the same centre,
taking $R/m$ sufficiently large. In the graph with
only the other hole, the row between the first centre
and $v$ is comparable to $g$. In fact the loss from
the other hole is at most $C g A_R/A_m$ by
\eqref{eq:hole} centred at the other hole.
For the last pair apply the single-hole comparison
at the opposite end as well. These estimates extend
by zero when a mark has no escape.

The product of the three rows is therefore bounded
below by $c A_R G_{D_x}(v,x)^2G_{D_y}(v,y)^2/g^2$.
The choices of the two first sites on one component
are disjoint as events. Sum the lower bounds, using
the product bound \eqref{eq:earlierunions} to separate the two
sums. This proves \eqref{eq:targetdouble}.

\subsection{Paying for the energy by overlaps}\label{sec:chargeenergy}

\begin{proof}[Completion of Theorem~\ref{thm:targetcapacity}]
Let $F_n$ be the supremum of $q(v,S)/(g_v^2\operatorname{cap}(S))$
in the theorem for sets of one through $n$ sites, over
all allowed radii and marks. It is finite, at most $C n$,
by the one-site switch and $\operatorname{cap}(S)\ge1$. We will
bound it independently of $n$.

Choose a cube $B_0$ containing $Q_s$ of side the least
power of two at least $2s+1$, hence at most $6s$. Use the
dyadic subdivision of this cube, with eight children down to
individual sites, ignoring empty intersections with $S$.
For each cube $B$ of side $b$ put $S_B=S\cap B$ and
$u_B=q(v,S_B)/g_v^2$. By \eqref{eq:targetcube},
$u_B\le C/A_b$. Indeed,
use $Q_s$ for $b\ge s$, and otherwise a cube of radius
$b$ about a site of $S_B$. Also
$u_D\le u_B\le\sum_{D}u_D\le8u_B$ for the children $D$.

Fix a small absolute $\alpha>0$. Stop at the first
cube with $u_B\le\alpha F_n\operatorname{cap}(S_B)$ on each
branch, or at a singleton of the grid. Call a cube
above stopping active. Start a measure $\lambda$ with mass
$u_{B_0}$ at the root. At each active cube split its
mass between its children proportionally to $u_D$.
On each stopped cube place its assigned mass according
to a minimizing probability in $\operatorname{cap}(S_B)$.
Before and at stopping set $\theta_B=\lambda(B)/u_B$.
Then $\theta_{B_0}=1$. At each active cube $B$ put
\[
   e_B=\sum_D u_D-u_B,\qquad
   t_B=\frac{\lambda(B)}{\sum_D u_D}\le\theta_B .
\]
Here $g_v^2 e_B$ is the expected number of children hit by
$C_v$ in excess of the first, and $\theta_D=t_B$ for each
child. The identity $t_B e_B=u_B(\theta_B-t_B)$ gives
\begin{equation}\label{eq:targetdeficits}
  \sum_{B\ {\rm active}}t_B^2 e_B
    \le\sum_{B\ {\rm active}}\lambda(B)(\theta_B-t_B)
    \le u_{B_0}.
\end{equation}
The last sum telescopes along each branch.

\paragraph{The energy of the charge.}
By the pair bounds and \eqref{eq:patchpowers},
\begin{equation}
     G(\lambda,\lambda)\asymp
          \mathcal E:=\sum_{B\subseteq B_0} A_b\lambda(B)^2
 \label{eq:targetenergy}
\end{equation}
where all descendants, including those below stopping,
are included. Indeed each pair occurs in common cubes
with a geometrically bounded sum of weights at most
a constant times its pair. Conversely group pairs of
distance at most $b$ in neighbouring cubes of side $b$,
including equal cubes, and use $2ab\le a^2+b^2$.
This also handles sites on different sides of a grid cut.
The sum on and below stopped cubes is at most
\[
  C\sum_{B\ {\rm stopped}}\lambda(B)^2/\operatorname{cap}(S_B)
                 \le C(1+\alpha F_n)u_{B_0},
\]
by the choice of charge and $u_B\le C$ on singletons.

For each active $B$ expand $A_b\lambda(B)^2$ over ordered
pairs of descendants at depth $d$, stopping sooner on any branch
that ends. Pairs involving a stopped cube cost in all at most
$C d u_{B_0}$. Indeed $A_b\lambda(B)\le C$ and each stopped
cube contributes to at most $d$ ancestors.

All remaining descendants $D$ are active, of side $r=2^{-d}b$.
Choose $z_D\in S_D$. They satisfy \eqref{eq:targetstrong} about
their centres with $L=C/\alpha$. In fact for
$32r\le |x-z_D|\le224r$ the definition of $F_n$ and activity give
\[
 q(x,S_D)\le C A_{32r}^2 F_n\operatorname{cap}(S_D)
           \le (C/\alpha) A_{32r}^2 u_D .
\]
Here $G(v,z_D)\asymp g_v$, and we take $d$ large enough that
$|v-z_D|\ge16\cdot32r$.

Use the separation constant $C_L$ of \eqref{eq:targetdouble}.
Each $D$ has at most $C_\alpha$ neighbours $D'$ with centre
distance $R<C_L r$, including itself. By $2ab\le a^2+b^2$,
their contribution in $B$ is at most
\[
 C_\alpha A_b\sum_D\lambda(D)^2
       \le C'_\alpha 2^{-d p_-}\sum_D A_r\lambda(D)^2 .
\]
Every $D$ has only one ancestor $d$ levels above it. Thus by
increasing $d$ in terms of $\alpha$ the total is at most
$\mathcal E/2$.

For $R\ge C_L r$ we have $R\le2s$ and $|v-z_D|\ge15s$.
Let $J$ be the smallest common ancestor of $D,D'$.
Both $\theta_D,\theta_{D'}$ are at most $t_J$. A hit of
both pieces hits two children of $J$, so \eqref{eq:targetdouble}
and $A_b\le C A_R$ give
\[
 A_b\lambda(D)\lambda(D')
  \le C_\alpha t_J^2 g_v^{-2}
         \Pr(C_v\text{ hits both } S_D,S_{D'})
  \le C_\alpha t_J^2 e_J .
\]
Each $J$ is used by at most $d$ ancestors $B$, counting
$J$ itself, with at most $8^{2d}$ ordered pairs per $B$.
By \eqref{eq:targetdeficits} the sum costs at most $C_{\alpha,d}u_{B_0}$.

Since $G(\lambda,\lambda)\ge u_{B_0}^2/\operatorname{cap}(S)$,
absorption, division by $u_{B_0}$ and the supremum give
$F_n\le C_{\alpha,d}+C\alpha F_n$ with $C$ absolute.
Choose $\alpha$ so that $C\alpha<1/2$, then $d$ as specified.
\end{proof}

\section{The equilibrium potential of the target}
\label{sec:potential}

We record a local consequence useful for a set carrying
a magnetic signal. For a finite nonempty $T$ choose a
capacity minimizer multiplied by $\operatorname{cap}(T)$, denoted
by $\mu$, and put $u=G\mu$. Then
$u\ge1$ on $T$ by testing a first variation towards
each point mass, and $G(\mu,\mu)=\operatorname{cap}(T)$.

\begin{corollary}[Low and high potential]\label{cor:targetpotential}
There is a constant $c>0$ such that for every $l\ge1$
and finite $E$,
\begin{align}
 \sum_{v:\,u(v)<c} q(v,T\cap Q_l(v))
                  &\le C B_l\,\operatorname{cap}(T),\notag\\
 |\{v\in E:u(v)\ge c\}|
                  &\le C\sqrt{G(\one_E,\one_E)\operatorname{cap}(T)} .
 \label{eq:targetpotential}
\end{align}
\end{corollary}
\begin{proof}
The second bound is Cauchy--Schwarz. If $u(v)<c$, then
for any $x\in Q_{2r}(v)$ the part of $u(x)$ due to sites
outside $Q_{4r}(v)$ is at most $C u(v)<1/2$ by the
pair bounds. Thus the restriction of $\mu$ to $Q_{4r}(v)$
has potential at least $1/2$ on $T\cap Q_{2r}(v)$.
Its energy is at most its mass since $u=1$ on the
support of $\mu$ by equality in the mean. Testing
against a minimizing probability and applying Cauchy--Schwarz
gives $\operatorname{cap}(T\cap Q_{2r}(v))\le4\mu(Q_{4r}(v))$.

For each $v$ of low potential use a union bound over dyadic
shells $r\le|z-v|<2r$ up through $r\le l$. Cover each shell by
a bounded number of cubes of radius at most $r/32$. By
Theorem~\ref{thm:targetcapacity} on each cube, and monotonicity of
capacity, the cost of the shell is at most
$C A_r^2\operatorname{cap}(T\cap Q_{2r}(v))$. For $r<32$ this
follows by the single-site identity and the bound on the number
of sites. The central site is absent since $c<1$. Sum over $v$,
using the capacity bound by $4\mu(Q_{4r}(v))$. Each charge is
counted $O(r^3)$ times. The sum of $r^3 A_r^2$ over these scales
is at most $C B_l$ by \eqref{eq:patchpowers} and the pair bounds.

\end{proof}

%% file: 14-windows.tex
\chapter{Uniform bounds for all spin observations}\label{ch:windows}
\begin{chapterguide}
First pass from the large component of \chap{volume} to a single current.
One ratio of partition sums gives the bound for all spin observations
in Theorem~\ref{thm:spinwindows}, the plus mean in Theorem~\ref{thm:plusshell}
and the pin approximation in Theorem~\ref{thm:pintilt}. Use the last
section for the tensor.
\par\smallskip
\road{sec:magneticrange}{Predicting a magnetic source from a single current}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:bareannuli}{Capacity on the first current alone}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:plusfields}{Detecting a field on many scales}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:spinwindows}{Separating rare assignments}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:twofields}{Two fields and the cost of pinning}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:allvectors}{Gains from spin and spatial parity}.
\end{chapterguide}

\section{Predicting a magnetic source from a single current}
\label{sec:magneticrange}
We use the maximum norm for lattice distances and for the
cubes $Q_s(x)$ throughout this chapter. A Euclidean separation
$R$ gives maximum-norm separation at least $R/\sqrt3$, so
\eqref{eq:patchpowers} converts estimates at comparable radii.

We now use the connected path in a \emph{single} current.
To survive in the covariance, it must miss the ghost also
after adding a second current. If the path passes through
a region with a large magnetic signal then the spins along
the path can predict the ghost. This gives an exponential
bound on the covariance in terms of the magnetizations,
even for a field acting from outside the region.

On a finite graph $V$ with nonnegative fields let $H$ denote
the graph with the ghost $g$ included. Use $m_z$ for the
magnetization $m_h(z)$, and use $K_h,Z_D(h)$ as in
\sect{sec:magnetic}.
For $T\subset V$ put $r_T=Z_{V\setminus T}(h)/Z_V(h)\le1$,
by spin positivity and Griffiths on the complement.
For a nonempty set $T$ of original vertices
write
\[
       I_h(T)=\sup_{\substack{b\ge0,\ b\ne0\\ \supp b\subset T}}
                 \frac{(\sum_z b_z m_z)^2}{G(b,b)}
\]
with the original zero-field pair on $V$. Write
$\E^{xy}$ for a \emph{single} ordinary current on $V$ with
boundary $xy$, and $T$ for its component of $x$. Use the
usual convention at coincident marks.

\begin{lemma}[Field cost along a current]\label{lem:pathprediction}
For any such graph and nonnegative fields,
\begin{equation}
 K_h(x,y)\le G(x,y)
         \E^{xy}\big[r_T\exp(-I_h(T)/2)\big].
 \label{eq:pathprediction}
\end{equation}
One can retain any further restriction on $T$ in this upper
bound and in the marked current mass for the covariance.
Interpret the bound as zero if the free sites are disconnected.
\end{lemma}

\begin{proof}
Expose $T$ in the first current of the $xy,\varnothing$
experiment on $H$ computing the covariance, requiring that
$T$ does not contain $g$. In units of the vacuum partition
sums, the distribution of this set is precisely the ordinary
single-current law times $G(x,y)r_T$, since on the other
sites only one vacuum partition changes. The second current
is as yet unexamined. The remaining factor in the covariance
is the probability that $g$ misses $T$ in two vacua, one on
$H\setminus T$, the other on $H$.

Restore $T$ in the first vacuum by \eqref{eq:restorevacuum}.
The miss probability is at most the square root of that for
two vacua on $H$. By \eqref{eq:missaffinity} at $a=g$ this
square root is at most the affinity of the laws $p_\pm$
on $T$ under fields $\pm h$.

For $b$ in the definition of $I_h(T)$ and $u\ge0$,
Cauchy--Schwarz and spin reversal give
\[
 \sum_s\sqrt{p_+(s)p_-(s)}
 \le \left(\lat{e^{-u\sigma(b)}}_h
           \lat{e^{u\sigma(b)}}_{-h}\right)^{1/2}
 = \lat{e^{-u\sigma(b)}}_h .
\]
Indeed the two exponentials cancel for each assignment on
$T$. The log of the last expression is at most
\[
                -u\sum_z b_z m_z+\tfrac12u^2 G(b,b).
\]
Its second derivative is $K_{h-u b}(b,b)\le G(b,b)$ by
Ding, Song and Sun \cite[Corollary~1.3]{dss}, since $b\ge0$
even where the field changes sign. Optimize first in $u$ and
then in $b$ to obtain \eqref{eq:pathprediction}.
\end{proof}

\section{Capacity on the first current alone}
\label{sec:bareannuli}

The test that predicts the ghost in
Lemma~\ref{lem:pathprediction} must be supported on a
single source current. Theorem~\ref{thm:thick} concerns
the larger component obtained by adding an independent
vacuum. We transfer that estimate to the single current
using Theorem~\ref{thm:targetcapacity}. The transfer costs
a change in the fraction of scales and in the capacity
constant but preserves an arbitrarily large probability
exponent. We use only critical zero-field bounds on the
components at this stage. The estimate for the central
plus mean will follow from the transfer.
Use the geometry of Theorem~\ref{thm:thick}. Fix $|y|\ge R\ge 2s$,
$s\ge1$, and a probability $\alpha$ on $Q_s$ with
$G(\alpha,\alpha)\le M_0 A_s$. Sample $x$ with mass proportional
to $\alpha_x G(x,y)$ and take the component $T$ at $x$ in one
ordinary current with sources $xy$ on the critical lattice.
Let $\mathcal R$ consist of powers of $2^{18}$ in
$[64s,R/4096]$, with $n=|\mathcal R|$.
The origin can of course be translated.

\begin{theorem}[Capacity of one source current]\label{thm:bareannuli}
For $N>0$ and $0<\theta<1$ there are constants
$K>32$ and $\epsilon_0>0$, depending only on $N,\theta,M_0$,
such that except with probability $C_{N,\theta,M_0}(s/R)^N$,
\begin{equation}
   \operatorname{cap}(T\cap\{r/K\le |z|\le Kr\})\ge \epsilon_0/A_r
       \quad\text{for at least }(1-\theta)n
                              \text{ radii }r\in\mathcal R.
 \label{eq:bareannuli}
\end{equation}
\end{theorem}

\begin{proof}
Add an independent vacuum and let $C$ be the resulting
component of $x$. Use $E(r)=E_r$ of \eqref{eq:layerload}.
Put $C_r=C\cap E(r)$. By Theorem~\ref{thm:thick} there
are $a>0,D<\infty$ such that except with probability
$C_{N,\theta,M_0}(s/R)^N$, all but at most $\theta n/4$
radii satisfy
\begin{equation}
    |C_r|\ge a\chi_r,\qquad
    \sup_{z\in E(r)}G(z,\one_{C_r})\le D B_r.
 \label{eq:bareinput}
\end{equation}
In particular $|C_r|\le C D\chi_r$ on this event by
the pair floor $c A_r$ on the annulus and
\eqref{eq:bubbleratio}. Hence
$G(\one_{C_r},\one_{C_r})\le C D^2\chi_r B_r$.

Given the single component $T$ and its marks, the
conditional probability of $z\in C$ is at most $q(z,T)$.
Indeed the first current off $T$ is a vacuum there, the
second a vacuum on the full lattice. Apply the lower bound
on the miss probability in \eqref{eq:restorevacuum}, then
pass by finite exhaustion as for \eqref{eq:bareupper}.

Fix a radius and set $T_r=T\cap\{r/K\le|z|\le Kr\}$.
Suppose $\operatorname{cap}(T_r)<\epsilon_0/A_r$. The part of $T$
beyond $Kr$ contributes at most $C K^{-p_-} A_r$ to
$q(z,T)$ at each $z\in E(r)$ by
Corollary~\ref{cor:depletedarm}. The part inside $r/K$
has the same bound by \eqref{eq:targetcube} on the full
lattice and \eqref{eq:patchpowers} when $r\ge K$.
We may ignore the bounded number of radii below $K$
for now. For $T_r$ take its equilibrium potential $u$,
zero in case of the empty set. Then
Corollary~\ref{cor:targetpotential} with
$l=\lceil(K+20)r\rceil$ gives
\begin{equation}
 \E\big[|\{z\in C_r:u(z)<c\}|\mid T,x,y\big]
          \le (C K^{-p_-}+C_K\epsilon_0)\chi_r .
 \label{eq:barelow}
\end{equation}
Here $B_l\le C_K A_r\chi_r$. On the event
\eqref{eq:bareinput} the number with $u(z)\ge c$ is
bounded deterministically by
\[
         C D\sqrt{\chi_r B_r\epsilon_0/A_r}
                      \le C' D \sqrt{\epsilon_0}\chi_r.
\]
First fix $K$ sufficiently large and then choose
$\epsilon_0$ sufficiently small. The last bound is
at most $a\chi_r/2$, and the right side of
\eqref{eq:barelow} is at most $a\chi_r/16$.
Thus conditional on any $T$ failing the capacity test
here, the probability of passing \eqref{eq:bareinput}
at this radius is at most $1/8$.

For large enough $n$ the ignored radii number at most
$\theta n/4$. If more than $\theta n$ fail
\eqref{eq:bareannuli}, at least $3\theta n/4$ retained
radii fail. By conditional Markov, with probability
at least $3/4$ at least half these failures persist
as failures of \eqref{eq:bareinput}. No independence
between the annuli is needed. The exceptional
bound gives \eqref{eq:bareannuli}. Bounded $n$ are
covered by increasing the constant.
\end{proof}

\section{Detecting a field on many scales}
\label{sec:plusfields}

We use the same capacity test for a boundary, a distant source
and a pair of fields. In all cases, a field on a cube or its
surface gives a magnetic signal at each scale above a threshold.
The charge built from a single current detects many such signals.

Take $\mu$ uniform on $Q_s$ or $\partial Q_s$, $s\ge1$, and
put $f=\mu/\sqrt{A_s}$. Fix any site $y$ at distance at least
$s/2$ from $\supp\mu$. For a nonnegative field $h$ of finite
support keep the partition ratio in the symmetric kernel
\[
        L_h(x,y)=G(x,y)\E^{xy}r_T(h),\qquad
        r_T(h)=Z_{F-T}(h)/Z_F(h)
\]
on the full lattice $F$. Thus $K_h\le L_h\le G$ entrywise by
\eqref{eq:pathprediction} in free exhaustion. Indeed
\eqref{eq:depleted} gives tightness of $T$,
and on each fixed $T$ the field ratios and $I_h(T)$ converge
by finite marginal convergence. For the supremum defining
$I_h$ restrict $b$ to probability vectors, whose denominators
are bounded away from zero on a fixed set.

\begin{lemma}[Covariance in a large field]\label{lem:shelltest}
For $t\ge1$ and $h\ge tf$,
\begin{equation}\label{eq:fieldkernel}
      K_h(f,y)\le C t^{-\omega} L_h(f,y)+C t^{-3}G(f,y)
\end{equation}
with absolute constants $C,\omega>0$.
\end{lemma}

\begin{proof}
Sample $x$ with mass proportional to $\mu(x)G(x,y)$ and $T$
from the ordinary single current with sources $xy$. For
$1\le t\le s^6$ we will prove
\begin{equation}\label{eq:shelltest}
     I_{tf}(T)\ge c\log t-C
        \quad\text{except on probability at most }C t^{-3}.
\end{equation}
Then $I_h\ge I_{tf}$ by Griffiths. In \eqref{eq:pathprediction}
retain $r_T(h)$ on the good set and drop both factors on the
exceptional set. This gives \eqref{eq:fieldkernel}.
For $t>s^6$ the field at $x$ is at least $ct/s^3\ge c\sqrt t$.
Since $x\in T$, spin positivity and Griffiths give
$r_T(h)\le1/\cosh h_x\le 2e^{-c\sqrt t}$ by retaining the
even powers at $x$ in the partition sum. The second term
alone now suffices.

For $w\in\supp\mu$ and $1\le r\le s$ the mass in $Q_r(w)$
is comparable to $(r/s)^{d_0}$, with $d_0=3$ for a cube and
$2$ for its surface. A normalized restriction $\alpha$ to a
piece of diameter at most $C_0r$ and mass at least
$c_0(r/s)^{d_0}$ has energy at most $C A_r$. Indeed, sum the
pair in dyadic shells of radius $u\le r$, using
$C(u/r)^{d_0}A_u$ with $d_0>p_+$. Beyond $r$ use $C A_r$.

Let $l=\lceil s t^{-1/6}\rceil$. For $l\le r\le s$,
\[
         t(r/s)^{d_0}\sqrt{A_r/A_s}\ge c .
\]
Thus $tf$ dominates $c\alpha/\sqrt{A_r}$ on the piece
$Q_r(w)\cap\supp\mu$. The partition function for this smaller
field relative to zero field is bounded by Wick domination and
the energy estimate. Keep the linear term in the numerator of
the magnetization, all remaining terms being nonnegative. By the
pair floor and Griffiths, for every fixed $K$,
\begin{equation}\label{eq:pluslocal}
           m_{tf}(z)\ge c_K\sqrt{A_r}
                      \qquad(|z-w|\le K r).
\end{equation}

Partition $\supp\mu$ by assigning sites to a nearest member of
a maximal subset of mutual distances greater than $l$, breaking
ties in a fixed order. Each piece about $w$ lies in $Q_l(w)$
and contains the restriction to $Q_{\lfloor l/3\rfloor}(w)$,
so its normalized energy is at most $C A_l$. Condition on $x$
belonging to this piece. Apply Theorem~\ref{thm:bareannuli}
about $w$ with the normalized restriction, the same $y$, small
radius $l$ and large radius $\lfloor s/2\rfloor$. Take $t$
sufficiently large so these radii are separated. With $N=18$
and $\theta=1/2$ the exceptional probability in each piece,
hence in the mixture, is at most $C(l/s)^{18}\le C' t^{-3}$.

All tested radii lie between $l$ and $s$, and there are at
least $(\log t)/(6\log(2^{18}))-C$ of them. Of the successful half keep radii with
consecutive ratios greater than $4K^2$, with the constant $K$
of \eqref{eq:bareannuli}. This loses only a fixed factor in
number. For each of the $m$ retained radii choose a probability
$\pi_r$ on $T$ between distances $r/K$ and $Kr$ from $w$ with
$G(\pi_r,\pi_r)\le C A_r$. At $r<u$ the cross energy satisfies
\[
 \frac{G(\pi_r,\pi_u)}{\sqrt{A_r A_u}}\le C\sqrt{A_u/A_r}
                                   \le C'(r/u)^{p_-/2}
\]
by separation. Hence $\sum_r\pi_r/\sqrt{A_r}$ has energy at
most $C m$, while its pairing with the means is at least $c m$
by \eqref{eq:pluslocal}. This gives \eqref{eq:shelltest}.
\end{proof}

\section{Separating all spin observations, including rare assignments}
\label{sec:spinwindows}

Four probabilities at zero field suffice for every assignment.
We estimate their ratio by increasing two fields together.
The error at finite field will also control replacement of a pin.

\begin{theorem}[Relative dependence across a gap]\label{thm:spinwindows}
On the full critical lattice, if $R\ge C_0 s$,
$s\ge1$, let $\mathcal A,\mathcal B$ be the spin sigma
fields on $Q_s$ and $\Z^3\setminus Q_{R-1}$. For any
integrable real $U,V$ measurable on the respective sets,
\begin{equation}
    |\operatorname{Cov}(U,V)|
           \le C\sqrt{A_R/A_s}\ \E|U|\ \E|V|.
 \label{eq:spinwindows}
\end{equation}
The joint distribution has density between
$1-C\sqrt{A_R/A_s}$ and $1+C\sqrt{A_R/A_s}$ relative
to the product. The order of the error is optimal.
\end{theorem}

\subsection{Odds with arbitrary fields and pins}\label{sec:logodds}

On disjoint nonempty sets $U,V$ in a finite ferromagnet $D$ let
$p_h(i,j)$ be the joint mass of assignments $i,j$ in a real field
$h$. Write $+$ and $-$ for the two constant assignments on either set.

\begin{lemma}[Extremal assignments]\label{lem:extremeodds}
The maximum absolute log cross ratio over all fields and assignments is
\begin{equation}\label{eq:crossodds}
 \sup_{h,i,i',j,j'}
 \left|\log\frac{p_h(i,j)p_h(i',j')}{p_h(i,j')p_h(i',j)}\right|
   =\log\frac{p_0(+,+)p_0(-,-)}{p_0(+,-)p_0(-,+)}
   =:\Gamma_D(U,V).
\end{equation}
The bound holds with any other sites pinned. It increases weakly
with the sets, the graph and the couplings. For $U=\bigcup_r U_r$
one has $\Gamma_D(U,V)\le\sum_r\Gamma_D(U_r,V)$.
\end{lemma}

\begin{proof}
Fix $h$ and set $H_i(j)=\log(p_h(i,j)/p_h(-,j))$. Both $H_i$
and $H_+-H_i$ increase in $j$. Indeed flip one site at a time
from $-$ through $i$ to $+$. Each increment is a conditional
log odds, increasing in the other pins by
\road{sec:association}{monotone coupling}. Hence
\[
 H_i(j)-H_i(j')\le H_+(+)-H_+(j'),\qquad
 H_{i'}(j')-H_{i'}(j)\le H_+(j')-H_+(-).
\]
Add and interchange $j,j'$ for the opposite sign. Even for
incomparable assignments the maximum at $h$ is therefore
$H_+(+)-H_+(-)$. It remains to show
\begin{equation}\label{eq:ghostodds}
   1\le\frac{p_h(+,+)p_h(-,-)}{p_h(+,-)p_h(-,+)}
       \le \frac{p_0(+,+)p_0(-,-)}{p_0(+,-)p_0(-,+)} .
\end{equation}

Attach a separate ghost to each set with common coupling $t>0$.
Their marginal table is proportional to
$\exp(J\epsilon\epsilon'+v\epsilon+w\epsilon')$.
Its log odds ratio is $4J\ge0$ by association. Adding fields
$-v,-w$ on the ghosts balances both signs, giving covariance
$\tanh J$. By Ding, Song and Sun \cite[Corollary~1.3]{dss}
this is bounded by their covariance with \emph{all} fields
removed. There the signs are already balanced and the pair
increases with the graph and couplings by Griffiths.
Send $t\to\infty$ to obtain \eqref{eq:ghostodds}, then take
limits of fields to impose other pins.

Exponentiate the cross ratio bound and clear denominators.
Summing over extra spins on each of the four assignments gives
the bound for smaller sets. For a partition of $U$, change $i$
to $i'$ one part at a time, keeping the other parts pinned.
The log ratios telescope, proving subadditivity. Refine a cover
to a partition by removing repetitions.
\end{proof}

In particular
$e^{-\Gamma_D}\le p_h(i,j)/(p_{h,U}(i)p_{h,V}(j))\le e^{\Gamma_D}$.
Indeed sum the same inequalities over $i',j'$. This step uses
no lower bound on either marginal.

\subsection{Two fields and one connecting component}
\label{sec:twofields}

Return briefly to a finite ferromagnet $D$. For disjointly
supported nonnegative fields $h,k$ introduce two ghosts $a,b$
with respective couplings $h,k$. Their zero-field pair $\rho$
satisfies
\begin{equation}\label{eq:ghostbalance}
     \frac{Z_D(h+k)}{Z_D(h-k)}=\frac{1+\rho}{1-\rho}
\end{equation}
by conditioning on the ghost signs. Use $L$ of \sect{sec:plusfields}
on $D$, so $L_{h+k}(h,k)$ means the kernel at field $h+k$
tested against $h$ and $k$.

\begin{lemma}[One connecting component]\label{lem:bridgecount}
For all such fields,
\begin{align}
 L_{h+k}(h,k)&\le\frac{\rho}{1-\rho^2}, \label{eq:bridgecount}\\
 0\le K_{h-k}(x,y)&\le
        \left(\frac{1+\rho}{1-\rho}\right)^2 K_{h+k}(x,y)
                           \qquad(x,y\in D). \label{eq:bridgeopposite}
\end{align}
\end{lemma}
\begin{proof}
Give a current its usual weight, allowing either boundary
$\varnothing$ or $ab$. Their probabilities are $1/(1+\rho)$
and $\rho/(1+\rho)$. This is also the vacuum law on merging
the ghosts, keeping the edges labelled. Before merging, the
probability of a connection between them is at most
\[
        \frac{\rho^2+\rho}{1+\rho}=\rho .
\]
Indeed in the empty sector add an independent vacuum and
use \eqref{eq:visit} to bound the probability by $\rho^2$.

Distinguish a component $T$ on real edges receiving precisely
one unit from each ghost, at $x,y$. Removing these units gives
an ordinary $xy$ component. The two removed weights are
$h_x k_y$. On the complement the merged vacuum contributes the
field partition sum, so in normalized units the mass is
$h_x k_y G_D(x,y)$ times the ordinary component law times
$Z_{D-T}(h+k)/Z_D(h+k)$. Summing with multiplicity gives
$L_{h+k}(h,k)$. Given this component the remainder has the
same two-sector law on $D-T$. Its probability of \emph{no}
connection between the ghosts is at least $1-\rho$ by the
preceding bound and Griffiths. Requiring this prevents double
counting and leaves only the $ab$ sector. Hence
$(1-\rho)L_{h+k}(h,k)\le\rho/(1+\rho)$.

For the second bound use \eqref{eq:markedtilt}. On each
complement $Z_{D-C}(h-k)\le Z_{D-C}(h+k)$ by expansion
and spin positivity. Use \eqref{eq:ghostbalance} on the
denominator. Both estimates pass to the full lattice at
fixed field supports as in \sect{sec:plusfields}.
\end{proof}

\subsection{The cost of increasing both fields}

Take $A,B$ to be cubes or their boundaries, of radii $s,R\ge1$,
with distance at least $\max(s,R)/2$ between the two sets.
The centres can be different. With $V_A,V_B$ the uniform
probabilities put
\[
        f=V_A/\sqrt{A_s},\qquad g=V_B/\sqrt{A_R},\qquad
        \kappa=G(f,g).
\]
For a singleton use radius one for separation and take the
corresponding test $f$ or $g$ to be the unit point mass.
The field bound \eqref{eq:fieldkernel} holds
for a single spin by $r_T(h)\le1/\cosh t$.
On the full lattice write $Z=Z_F$. The log ratio
\[
  P(t,u)=\log\frac{Z(tf+ug)}{Z(tf-ug)},\qquad P_*(w)=P(w,w)
\]
vanishes on the axes. Its mixed derivative is
\begin{equation}\label{eq:pinmixed}
  P_{tu}(t,u)=K_{tf+ug}(f,g)+K_{tf-ug}(f,g)\in[0,2\kappa]
\end{equation}
by the zero-field comparison. In particular $P$ increases
in each variable for $t,u\ge0$.

\begin{lemma}[Simultaneous saturation]\label{lem:twosaturation}
The limiting ghost pair satisfies
\begin{equation}\label{eq:twoghostspin}
    \rho_\infty=\tanh\big(P_*(\infty)/2\big)\asymp\kappa,
        \qquad P_*(\infty)=\log\frac{\Pr(A+,B+)}{\Pr(A+,B-)}.
\end{equation}
For $\kappa$ below an absolute positive constant and some $b>0$,
\begin{equation}\label{eq:twosaturation}
   P_*(\infty)\le C\kappa,\qquad
   0\le P_*(\infty)-P_*(w)\le C\kappa w^{-b}\qquad(w\ge1).
\end{equation}
\end{lemma}
\begin{proof}
Only the assignments $A+,B+$ and $A+,B-$, respectively,
survive after division by the common largest exponential. For the lower bound take
$t=u=1$. In
\[
        \rho=\frac{Z(f+g)-Z(f-g)}{Z(f+g)+Z(f-g)}
\]
the numerator contains $2G(f,g)$ and all remaining terms
are nonnegative. The denominator is bounded by Wick domination
since $G(f,f),G(g,g)\le C$ by the shell sum in
Lemma~\ref{lem:shelltest}. For the upper bound $\rho_\infty\le1$
suffices unless $\kappa$ is small.

Work first while $P_*(w)\le1$. On the square $[0,w]^2$ the
ghost pair is $\rho=\tanh(P/2)\le P_*(w)/2$. At $(w,u)$,
$0<u\le w$, put $h=wf+ug$. Use \eqref{eq:bridgeopposite}
to keep only the positive field up to a constant. Since $B$
is at distance at least $s/2$ from $A$, \eqref{eq:fieldkernel}
and \eqref{eq:bridgecount} give for $w\ge1$
\begin{align*}
   wu P_{tu}(w,u)
    &\le C w^{-\omega}wu L_h(f,g)+C w^{-3}wu\,\kappa\\
    &\le C w^{-\omega}\min\{wu\,\kappa,P_*(w)\}
                         +C w^{-3}wu\,\kappa .
\end{align*}
For the minimum we also used $L_h\le G$. The same estimate
holds on the other side $(u,w)$, since the distance is at
least $R/2$ and $L_h$ is symmetric.

Since $P$ vanishes on both axes,
\[
   w P_*'(w)=\int_0^w wu\big(P_{tu}(w,u)+P_{tu}(u,w)\big)
                                                    \,\frac{\dd u}{u}.
\]
Split at $u=1/w$, using the first term in the minimum below
the split and the second above. Decreasing $\omega$ to at
most one gives
\begin{equation}\label{eq:oddsderivative}
   0\le w P_*'(w)\le C w^{-\omega}\big(\kappa+P_*(w)\log w\big).
\end{equation}
Since $P_*(1)\le C\kappa$ by \eqref{eq:pinmixed}, integration
for $\log(\kappa+P_*)$ gives $P_*(w)\le C'\kappa$. Take $\kappa$
small enough that this is below $1/2$.
Continuity therefore extends the estimate to every $w$.
Integrate \eqref{eq:oddsderivative} from $w$ to infinity
to get the second assertion with $b=\omega/2$.
\end{proof}

\subsection{Two consequences of the same ratio}

\begin{proof}[Proof of Theorem~\ref{thm:spinwindows}]
Take $A=Q_s$ and $B=\partial Q_R$. Then $\kappa\asymp\sqrt{A_R/A_s}$
by the pair bounds. This is small for large $C_0$ by \eqref{eq:patchpowers}.
In free exhaustion, \eqref{eq:crossodds} and spin reversal give
$\Gamma_F(A,B)=2P_*(\infty)\le C\kappa$. Hence the density
bounds on $A,B$. By nearest-neighbour conditioning the law
inside given the entire exterior depends only on $B$.
This gives \eqref{eq:spinwindows}, including absolute
integrability of the product.

For sharpness take $U=\sigma(f)$ and $V=\sigma(g)$ on
these same sets. Their covariance is $\kappa$ and both
second moments are bounded.
\end{proof}

\begin{theorem}[Inside and outside a plus boundary]\label{thm:plusshell}
Pin $\partial Q_s$ plus. Write $p_s$ for the central spin mean
and $m_s(x)$ for the mean at $x$ outside the cube. Then
\begin{align}
      p_s&\asymp\sqrt{A_s},\label{eq:plusshell}\\
      m_s(x)&\asymp A_L/\sqrt{A_s}\qquad (|x|=L\ge2s).
                                                   \label{eq:outsideplus}
\end{align}
The exterior mean is unchanged if the whole cube is pinned plus.
\end{theorem}
\begin{proof}
Take $A=\partial Q_s$ and $B=\{y\}$ for $y=0$ or $y=x$.
Then $\rho_\infty$ in \eqref{eq:twoghostspin} is exactly
$\E[\sigma_y\mid A+]$, and $\kappa=G(V_A,y)/\sqrt{A_s}$.
Use the pair estimates at distances $s$ and $L$, respectively,
and nearest-neighbour conditioning for the last assertion.
\end{proof}

\subsection{Replacing a pin by a finite field}

Return to $A=Q_s$ or $\partial Q_s$, $B=\partial Q_R$,
$R\ge C_0s$, so $\kappa\asymp\sqrt{A_R/A_s}$. Write
$\mathcal E_A(t)=e^{t\sigma(f)}/Z(tf)$ and define $\mathcal E_B(u)$
similarly. At $\pm\infty$ use the indicator of the constant
assignment divided by its probability.

\begin{theorem}[Uniform replacement across a gap]\label{thm:pintilt}
For $t\ge1$, $e=\pm1$ and $b$ as in \eqref{eq:twosaturation},
\begin{equation}\label{eq:pintilt}
   \left\|\E[\mathcal E_A(e\infty)-\mathcal E_A(et)
                                  \mid\sigma_B]\right\|_\infty
                        \le C\kappa t^{-b}.
\end{equation}
The same holds interchanging $A,B$. For the inner field one
can condition on all spins at radii at least $R$. When
$A=\partial Q_s$, for the outer field one can condition on
all of $Q_s$.
\end{theorem}
\begin{proof}
For $e=1$ the ratio
\[
      r(j)=\frac{\E[\mathcal E_A(+\infty)\mid\sigma_B=j]}
                 {\E[\mathcal E_A(t)\mid\sigma_B=j]}
\]
increases in $j$. In the $tf$ field it is a constant times
the conditional probability of $A+$. Its logarithmic range is
\[
     \log\frac{r(+)}{r(-)}
        =P(\infty,\infty)-P(t,\infty)
        \le P_*(\infty)-P_*(t)\le C\kappa t^{-b}.
\]
Since the numerator and denominator both average to one, the
range of $r$ brackets one. The denominator is bounded by
$1+C\kappa$ by \eqref{eq:spinwindows}. This proves
\eqref{eq:pintilt}. Use spin reversal, interchange the two
sets and apply nearest-neighbour conditioning for the
remaining assertions.
\end{proof}

\subsection{Two sets, with any other observations pinned}

\begin{corollary}[Conditional odds]\label{cor:twoassigned}
For disjoint sets $B,D$ of lattice spins use the joint mass
$p(b,e)$ and its two marginals, with arbitrary further fields
of finite support and pins on other sites. The following bounds
hold also on free subgraphs with weakened bonds. Write
$O_L=\{z:|z|_\infty\ge L\}$. Then
\begin{align}
  \left|\log\frac{p(b,e)}{p_B(b)p_D(e)}\right|
       &\le C \sqrt{A_L/A_u}
       &&(B\subset Q_u(x),\ D\subset x+O_L),\notag\\
  \left|\log\frac{p(b,e)}{p_B(b)p_D(e)}\right|
       &\le C A_L/\sqrt{A_u A_v}
       &&(B\subset Q_u(x),\ D\subset Q_v(y),\ |x-y|=L)
                                                     \label{eq:conditionalodds}
\end{align}
when $L$ exceeds a sufficiently large fixed multiple
of the radii $u,v\ge1$ on the line in question. In the first
line the notation $x+O_L$ is the exterior about $x$.
The same estimates, with different constants, hold for
absolute log cross ratios. When $B$ has diameter at most $C_1 L$
and distance at least $c_1 L$ from $D$, the log bounds cost at
most a constant depending only on $c_1,C_1$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:extremeodds} in free exhaustion we need only
the zero-field ratio on the full lattice. In the first case
\eqref{eq:spinwindows} bounds each of the four densities after
division by the product of the marginals. Those marginals cancel
in the cross ratio. In the second case \eqref{eq:twosaturation}
on the containing cubes gives $\Gamma_F=2P_*(\infty)\le C\kappa$,
where $\kappa\asymp A_L/\sqrt{A_u A_v}$ is small by
\eqref{eq:patchpowers}. At bounded ratios cover $B$ by a bounded
number of patches of sufficiently small relative diameter and
use subadditivity. For bounded $L$ use the six incident edges
to bound the change of conditional log odds at one site.

For infinite sets the density bounds hold almost surely.
Condition first on finitely many spins and use finite events
on either side. Increase the conditioning by martingale
convergence, then extend from countable generating algebras.
Sites already pinned in either set may be omitted.
\end{proof}

\begin{corollary}[Separated observations in the limit]\label{cor:spinwindowslimit}
Write $k$ for the radial two-point density of a subsequential
limit, as in \eqref{eq:continuumcomparison}. In that limit the field inside
the open cube of radius $a$ and outside the closed cube of
radius $b\ge C_0a$ has joint law with density
\[
               1+O\big(\sqrt{k(b)/k(a)}\big)
\]
relative to the product. For a similarity-covariant limit
this error is of order $(a/b)^\Delta$ in supremum norm.
The same upper bound holds for balls up to a change of
constants.
\end{corollary}
\begin{proof}
Apply \eqref{eq:spinwindows} to bounded continuous
functions of finite lists of compact smears supported
in the two open sets and pass to the limit. The ratios
$A_{\lfloor bR\rfloor}/A_{\lfloor aR\rfloor}$ are
comparable in the limit to $k(b)/k(a)$ by the pair
estimates and convergence off the diagonal. The resulting
two bounds on rectangular probabilities extend by
additivity on disjoint rectangles and monotone limits
to the product sigma field. Smooth nonnegative tests in
smaller cubes give the lower comparison as on the lattice.
Use inscribed and circumscribed cubes for the ball version.
\end{proof}

\section{Gains from spin and spatial parity}
\label{sec:allvectors}

A spin-even observation needs two connections through the gap.
Oddness under a reflection forces one of them to be in a
difference of mirror spins. The gain of one further power from
that connection will be essential in summing the terms linear
in displacement in \chap{stress}.

\begin{theorem}[Even observations]\label{thm:allvectors}
Let $V$ be an integrable spin-even observation in $Q_s$. Put
$j=0$, or take $j=1$ if $V$ is also odd under reflection in
a coordinate plane through the centre. Define
\[
                 L_j(s,R)=(s/R)^j A_R/A_s .
\]
For $R\ge C_0 s$ and any integrable observation $W$ on $O_R$,
\begin{equation}\label{eq:evenwindows}
 |\Cov(V,W)|\le C L_j(s,R)\E|V|\,\E|W| .
\end{equation}
For two spin-even observations of respective types $j,k$ in
cubes of radii $s,u$ at centre distance $R\ge C_0\max(s,u)$,
the factor is $C L_j(s,R)L_k(u,R)$. The reflection axes may
differ. We allow $C_0$ to increase.
\end{theorem}

\subsection{The two connections}

Work first with bounded local functions and finite symmetric
free boxes. For $j=0$ take independent copies $\sigma,\tau$
and use
\[
    2\Cov(V,W)=\E[(V(\sigma)-V(\tau))(W(\sigma)-W(\tau))].
\]
The first difference is odd under reversal of either family
of signs in Lemma~\ref{lem:fold}. Indeed one reversal exchanges
the copies and the other also flips both. For $j=1$ use a
single sample folded in the odd plane. Now $\E V=0$ and $V$
itself has both oddness properties by the same argument.

Given the supports and open bonds, the sign of each component
is independent and fair. If one system has no component meeting
both observations, reverse that system on the components meeting
the inner cube. The product changes sign. Thus both systems
must connect the two bounding shells, folded in the second case.
By Lemma~\ref{lem:fold} the cost with supremum norms is at most
twice the product of the two connection probabilities.

\paragraph{Wiring.}
For either system and two sets of sites, require that all sites
of the sets carry signs of this system and that the signs are
constant on each set separately. Then the probability of any
open connection between the sets is bounded above by the
expectation of the product of the two common signs under this
requirement. In fact conditional on the support the probability
of the requirement increases with that support. It vanishes for
a missing site, and otherwise the two constant-sign indicators,
allowing either sign, expand with nonnegative coefficients in spin
products. Apply Griffiths. Tilting the support by this probability
increases the mean connection probability by association. Given
the support, making the signs equal is wiring by arbitrarily
strong ferromagnetic bonds. This only increases connectivity
by the bond comparison in Lemma~\ref{lem:fold}, and the wired
connection probability is the common-sign correlation.

In two copies apply this argument separately in each system
to the two shells. For either system the weights of common
signs $i,j$ are proportional to
$\Pr(\partial Q_s=i,\partial Q_R=j)^2$ by spin reversal.
For the folded sum signs use both shells including the plane.
Their weights are the corresponding probabilities to the first
power, since the unfolded shells each have a common sign.
Both correlations are at most $C\sqrt{A_R/A_s}$ in the limit by
\eqref{eq:spinwindows} and sign symmetry. This suffices for $j=0$.
In the folded difference system the plane carries no signs.
We estimate its connections a patch at a time.

\subsection{The cost of reflecting an assignment}

Use $\rho$ for reflection in $x_1=0$. Let $A,B$ be
cubes centred in the positive half at depths $h,u>0$,
with radii $\lfloor c_* h\rfloor,\lfloor c_* u\rfloor$,
or smaller, respectively, allowing single sites.
The constant $c_*>0$ will be sufficiently small.
Let the centres lie respectively on $\partial Q_s$,
$\partial Q_R$ with $s\le R/100$. For either constant
sign assignment on either cube let $F_A,F_B$ be its
indicator divided by its probability. We claim
\begin{equation}
 \left|\E[F_A F_B]-\E[F_A F_{\rho B}]\right|
       \le C\frac{h u}{R^2}\frac{A_R}{\sqrt{A_h A_u}}.
 \label{eq:assigndiff}
\end{equation}
Here $F_{\rho B}$ uses the same sign as $F_B$.

Take $F_A-1,F_B-1$ and let $H(z)$ be their correlation
at relative displacement $z$ of their centres.
The functions relative to their centres are invariant
under each coordinate reflection. Thus $H$ is even in
each coordinate. For an axial or face-diagonal step
$v$ we use
\begin{equation}
 |D_v H(z)|\le C R^{-2} Q,\qquad
 |H(z+v)-H(z)|\le C R^{-1} Q,\qquad
 Q=\frac{A_R}{\sqrt{A_h A_u}},
 \label{eq:assignstep}
\end{equation}
when $|z\cdot v|\ge R/4$, where $U_v H(z)=H(z+v)$
and $D_v=U_v+U_{-v}-2$.

Use the transfer matrices of \sect{sec:real}. Reverse $v$ if
necessary and reserve $n=\lfloor R/64\rfloor$ steps $v$ in the
centre of the gap. Take site planes on its two ends, at projections
differing by $n|v|_2^2$, even levels for a diagonal transfer. After
moving the second cube back by $nv$, both centres are at distance
at least $cR$ from the common cut. Take $c_*$ small enough to
leave this clearance also for the supports.

In a finite-width infinite cylinder the three entries are
$\langle f,T^{n+j}g\rangle$ for $j=0,\pm1$. To form $f,g$ sum
on each outer half with its centred observable, leaving the
spin assignment on the cut unsummed and including half of its
internal energy. Equivalently start with the Perron vector and
sum over the intervening slices as in \eqref{eq:transfer}.
The squared norms are the correlations of each observable
with its reflection in its own end plane. As width increases
these converge to the bulk correlations, at most $C A_R/A_h$
and $C A_R/A_u$ by \eqref{eq:conditionalodds}. Indeed each
radius, enlarged to one for singletons, has pair scale at least
$c A_h$ or $c A_u$. On $[0,1]$, $t^{n-1}(1-t)^j\le C_j R^{-j}$
for $j=1,2$ at large $R$. Apply this to the positive contraction
$T$ before passing to the limit. This gives \eqref{eq:assignstep}.
Bounded $R$ costs fixed constants by finite energy.

We compare normal displacements $u-h$ and $u+h$
at the same transverse displacement. If $u\ge R/2$,
sum the first difference in \eqref{eq:assignstep} in
the normal coordinate. If $u<R/2$, a transverse coordinate
$i$ of the displacement has modulus at least $R-s$.
For $v=e_i+e_1$ and $w=e_i-e_1$, use the identities
\begin{align*}
 D_{2e_1}+D_{2e_i}&=(U_v+U_{-v})D_w+2D_v,\\
 D_{2e_i}&=(U_{e_i}+U_{-e_i}+2)D_{e_i}.
\end{align*}
All shifted arguments retain projections of size at least $R/4$
in the directions used below. Hence \eqref{eq:assignstep} gives
\[
         |D_{2e_1} H(z)|\le C Q/R^2
                \qquad(|z_1|\le R/2+s+2)
\]
for large $R$. By evenness, summing from the origin
on the two parities gives
$|H(z+2e_1)-H(z)|\le C (|z_1|+1)Q/R^2$ in this range.
Sum from $|u-h|$ to $u+h$ to obtain
\eqref{eq:assigndiff}.

\subsection{Connecting through the difference signs}

For the last two cubes we claim
\begin{equation}
       \Pr(A\leftrightarrow B\text{ in difference signs})
            \le C\frac{h u}{R^2}\frac{A_R}{\sqrt{A_h A_u}}
 \label{eq:minusboxes}
\end{equation}
in the limit superior. By wiring, it suffices to bound the
common-sign correlation. In the unfolded spins a common
difference sign on $A$ requires one fixed sign there and its
opposite on the mirror, and similarly for $B$.

Work in a finite symmetric free box. Put $\mathcal P$ equal to
the spins on its reflection plane. Normalize the indicators
$F_A^i,F_B^j$ using the probabilities in this box. Write
\[
 a_i=\E[F_A^i\mid\mathcal P],\quad b_j=\E[F_B^j\mid\mathcal P],
 \quad q_{ij}=\E[F_A^iF_B^j\mid\mathcal P]\qquad(i,j=\pm).
\]
All three are between absolute positive constants by
Corollary~\ref{cor:twoassigned}, used for $A$ against the plane
together with $B$, and for $B$ against the plane. For bounded
depth the single-site log odds suffice. Given the plane, the two
halves are independent mirror copies with associated spins.
By conditional association $q_{ij}-a_i b_j$ has the
sign of the product of $i$ and $j$. Its mean absolute
value thus equals
\[
   \left|\E[F_A^i F_B^j]-\E[F_A^i F_{\rho B}^j]\right|.
\]
The common-sign expectation in the two wired difference
sets is exactly
\[
 \frac{\E[q_{++}q_{--}-q_{+-}q_{-+}]}
      {\E[q_{++}q_{--}+q_{+-}q_{-+}]} .
\]
The single-cube probabilities cancel by spin symmetry.
The denominator is bounded below. Replacing every
$q_{ij}$ in the numerator by $a_i b_j$ gives zero,
and the cost is at most $C\sum_{ij}\E|q_{ij}-a_i b_j|$.
Pass to the bulk limit in the unconditional correlations
of the normalized indicators and apply \eqref{eq:assigndiff}.
This proves
\eqref{eq:minusboxes}.

\subsection{The two whole boundaries}

Use the part of each of $\partial Q_s$ and $\partial Q_R$
strictly above the plane. At depths $H\le h<2H$ for
dyadic $H\le s$ the first surface is covered by at most
$C s/H$ cubes as in \eqref{eq:minusboxes}, with centres
on the surface. In fact each vertical face has just a
strip of width $O(H)$, and the top face is needed
only for $H$ comparable to $s$. Use cubes of radii
$\lfloor c_* h\rfloor$, or single sites at bounded
depth. There is the analogous cover with $R/U$ cubes
for $U\le u<2U$. Consequently
\begin{align}
 \Pr(\partial Q_s\leftrightarrow\partial Q_R
                         \text{ in difference signs})
 &\le C\sum_{H,U}\frac{s}{H}\frac{R}{U}
            \frac{H U}{R^2}\frac{A_R}{\sqrt{A_H A_U}}\notag\\
 &\le C\frac{s}{R}\sqrt{A_R/A_s}.
 \label{eq:minuswhole}
\end{align}
The geometric sums use \eqref{eq:patchpowers}.

\begin{proof}[Completion of Theorem~\ref{thm:allvectors}]
Multiply \eqref{eq:minuswhole} by the sum-sign bound
$C\sqrt{A_R/A_s}$. This gives \eqref{eq:evenwindows} with
supremum norms also for $j=1$.

For the first absolute moments, replace $V$ and $W$ by their
conditional means on shells of radii $\lceil C_2s\rceil$ and
$\lfloor R/C_2\rfloor$ respectively, for a fixed large $C_2$.
These replacements preserve the covariance by separation.
The inner one has the same parities. By \eqref{eq:spinwindows}
their supremum norms are at most $C\E|V|$ and $C\E|W|$.
The argument works directly for integrable functions since
the replacements depend on finitely many signs. Use the
proved bound at these radii and \eqref{eq:patchpowers}.

For two cubes put $m=\lfloor R/4\rfloor$ and let $W_m$ be the
conditional mean of $W$ on the shell of radius $m$ about its
centre. Since $2m<R/\sqrt3$, this shell is outside the radius-$m$
cube about $V$, even for Euclidean centre distance. By separation
$\Cov(V,W)=\Cov(V,W_m-\E W)$. Test \eqref{eq:evenwindows} for
$W$ against arbitrary functions on the shell to get
\[
          \|W_m-\E W\|_\infty\le C L_k(u,m)\E|W|.
\]
Apply \eqref{eq:evenwindows} for $V$ against $W_m-\E W$ to gain
the other factor $C L_j(s,m)$. Use \eqref{eq:patchpowers} to
replace $m$ by $R$.
\end{proof}

\paragraph{Passage to a limiting law.}
In any limiting law let $V,W$ have the same supports in open
sets, with the same parities. In the one-cube case
\begin{equation}\label{eq:evenlimit}
   |\Cov(V,W)|\le C(s/R)^j\frac{k(R)}{k(s)}\E|V|\,\E|W|,
       \qquad \frac{k(R)}{k(s)}\le C(s/R)^{p_-}.
\end{equation}
For two cubes use the product of the two factors. In particular
under similarity covariance with $p=2\Delta$,
\begin{equation}\label{eq:evenwindowslimit}
   |\Cov(V,W)|\le C(su/R^2)^p(s/R)^j(u/R)^k\E|V|\,\E|W|.
\end{equation}

Indeed pass first with bounded continuous cylinders, projecting
onto the required parities. As in Corollary~\ref{cor:spinwindowslimit}
the density bound gives passage in first mean and
\eqref{eq:continuumcomparison} compares the lattice ratios.
Euclidean symmetry allows a common rotation of the axes. This
also covers germs contained in the open regions. For observations
with independent auxiliary noises integrate out the noises first.
If only the exterior test is spin-even, the case $j=0$ still
holds. Under global spin reversal the inner test can be replaced
by its even part without changing the covariance or increasing
its first norm.

%% file: 15-collars.tex
\chapter{Screening and conditional independence}\label{ch:collars}
\begin{chapterguide}
A noisy observation screens changes across a separating region by
Theorem~\ref{thm:screening}. Pass to the limit at fixed precision for the
germ in Theorem~\ref{thm:collarmarkov}. For arbitrary lattice tests retain
just one finite reading in Lemma~\ref{lem:finitecollar}.
\par\smallskip
\road{sec:screening}{Screening by noisy observations in a separating region}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:noisydata}{What the noisy data retain in the limit}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:collarmarkov}{A spatial Markov property of the limiting field}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:conditionalcontinuum}{Conditional odds in the continuum}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:finitecollar}{One finite observation for all tests}.
\end{chapterguide}

\section{Screening by noisy observations in a separating region}
\label{sec:screening}

We use \eqref{eq:pintilt} uniformly over distant assignments.
We work from the outside of a cube towards its centre.
For an increasing observable $F$ supported off a finite
set $B$, write
\[
 D_h(F,B)=\E_h[F\mid B+]-\E_h[F\mid B-].
\]
The field $h$ is real of either sign, initially of finite
support. We use local real functions. This difference is
the oscillation of the conditional mean over assignments
on $B$. It increases with $B$ (as long as $B$ stays off
the support) and does not depend on fields on $B$.
Write $C_h$ for covariance. Observe spins in independent
standard normal noises,
\[
        Y_i=\sqrt{\tau_i}\,\sigma_i+W_i .
\]
The posterior field is $h_i+\sqrt{\tau_i}\,Y_i$.
We use a subscript $h,Y$ for this field. A zero
precision means no reading. All expectations over
readings refer to sampling the spin in the indicated
prior law first.

\begin{theorem}[Arbitrarily high powers of the ratio]
\label{thm:screening}
Let $1\le b\le R$, $l\ge1$ be integers,
and $F$ increasing on spins outside $Q_R$. Start with
any field $h$ supported outside $Q_R$. Give each site
of $Q_R$ a reading of precision at least $1/\chi_l$.
For each fixed $N>0$,
\begin{equation}
        \E_h D_{h,Y}(F,Q_b)
          \le C_N\left(\frac{\max(l,b)}{R}\right)^N
                           D_h(F,Q_R).
 \label{eq:screening}
\end{equation}
The same assertion holds with readings only on
$Q_R\setminus Q_b$ and with arbitrary additional
readings outside $Q_R$. In the latter case one may
instead condition on those readings first, using
the resulting field on both sides.
\end{theorem}
Fix a sufficiently large integer $H\ge C_0$ as in Theorem~\ref{thm:pintilt}.
The constants below may depend on $H$. We use $H B$ for the
concentric cube with radius multiplied by $H$.
\subsection{Oscillation and one clean test}

Adding observations decreases $D$ \emph{in expectation},
\begin{equation}
                   \E_h D_{h,Y}(F,B)\le D_h(F,B).
 \label{eq:dropobs}
\end{equation}
In fact the mean of $F$ given the observations and
$B+$ is increasing in the readings by association.
The law of the observations given $B+$ stochastically
dominates their original law, by a monotone coupling
of spins with identical added noise. Thus integrating
the mean against the original law gives at most
$\E_h[F\mid B+]$. Reverse the comparison for $B-$.
This also works for revealing exact spins off $B$
and for further readings conditional on earlier ones.
Precision increments can be treated as independent
additional readings, since the weighted sum at a
site is sufficient. The same argument applies with
some spins already fixed off $B$. Conditional on those
pins one uses the corresponding law for all remaining
observations. Finite-support tilts and pins of the
infinite system can be handled by finite exhaustion,
or directly by association and conditional independence
across a lattice layer.

\paragraph{One average in place of two pins.}
For $B=Q_d(z)$ put
\[
 Z_B=\frac1{|B|\sqrt{A_d}}\sum_{i\in B}\sigma_i,
 \qquad H B=Q_{Hd}(z).
\]
If $F$ and $h$ are supported off $H B$, then for every
$\delta>0$ there is a finite $M_\delta$ such that
\begin{equation}
    D_h(F,B)\le
        \delta D_h(F,H B)+M_\delta C_h(F,Z_B).
 \label{eq:cleanosc}
\end{equation}
Replace the two extreme assignments by tilts $\exp(\pm t Z_B)$.
Theorem~\ref{thm:pintilt}, with the two radii $d,Hd$, gives a
multiplicative error $1+O(t^{-b})$ on the exterior of $H B$,
with $b$ as in \eqref{eq:pintilt}.
Indeed the conditional densities of both the pins and the tilts
relative to the original exterior distribution are at least
$1/2$ by Theorem~\ref{thm:spinwindows}. The two densities may
now be multiplied by the same exterior weight $e^{h\cdot\sigma}$
and renormalized. The ratio is still $1+O(t^{-b})$.
Given the shell at $Hd$, the mean of $F$ is independent of
the tilt or pin inside. Its range is $D_h(F,H B)$.
This bounds the replacement cost by
$C t^{-b}D_h(F,H B)$.
The mean of $Z_B$ in the law with field $h$ is bounded
by an absolute constant, using a plus or minus shell
at distance comparable to $d$ about each site. Its
centred Laplace transform is bounded by $\exp(C u^2)$
at every real $u$, by integrating the signed-field
covariance upper bound and $G(Z_B,Z_B)\le C$, where
$G$ acts on the coefficients. For fixed $t$ truncate
each exponential at a large constant $M$. Its discarded
first moment can be made uniformly small, and the
normalizer of the original tilt is bounded below.
In covariance with $F$ the cost of truncation is at
most this first moment times $D_h(F,B)$ by conditioning
on $B$. The absolute covariance of $F$ with the
truncation is bounded by $tM C_h(F,Z_B)$ by adding
or subtracting it from $tM Z_B$ and using association.
This proves \eqref{eq:cleanosc}.

\paragraph{How much covariance remains.}
For finitely many readings and a finite spin sum $\sigma(b)$ with
$b\ge0$, suppose $b_i>0$ wherever $\tau_i>0$. Set
\[
        \lambda_b=\max_{i:\tau_i>0}\frac{\tau_i G(i,b)}{b_i},
\]
with value zero for no readings. For increasing $F$ and any prior field $h$,
\begin{equation}\label{eq:noisecov}
 e^{-\lambda_b} C_h(F,\sigma(b))
   \le \E_h C_{h,Y}(F,\sigma(b))\le C_h(F,\sigma(b)).
\end{equation}
Indeed write $Z(y)=\E_h[\sigma(b)\mid Y=y]$. Differentiation
of the posterior and the signed-field comparison give
\[
 0\le\partial_i Z(y)
   =\sqrt{\tau_i}\,C_{h,y}(\sigma_i,\sigma(b))
   \le\sqrt{\tau_i}\,G(i,b).
\]
Thus $Z(Y)$ and $\sum_i\sqrt{\tau_i}G(i,b)Y_i-Z(Y)$ both increase
in the spins and the independent noises. These inputs are
\road{sec:association}{associated} even under the field $h$.
By total covariance the drop on the right of \eqref{eq:noisecov} equals $C_h(F,Z(Y))$
in their joint law. Association and independence of the noise give
\[
 0\le C_h(F,Z(Y))
    \le\sum_i\tau_i G(i,b) C_h(F,\sigma_i)
    \le\lambda_b C_h(F,\sigma(b)).
\]
Indeed $C_h(F,Y_i)=\sqrt{\tau_i}C_h(F,\sigma_i)$.
Take an integer $q>\lambda_b$ and use $q$ rounds of readings of
precisions $\tau_i/q$, independent given the spins. Their sum
divided by $\sqrt q$ has the original law and is sufficient.
At each step the same argument applies conditionally on the previous
readings, since the prior changes only by a field. Hence at least a
fraction $(1-\lambda_b/q)^q$ of the covariance remains in expectation.
Let $q\to\infty$.

Suppose again that $F,h$ are supported off $H B$. Allow arbitrary
readings outside $H B$ and precisions $\tau_i\le1/\chi_d$ inside it.
Then
\begin{equation}\label{eq:weakosc}
 \E_h D_{h,Y}(F,B)
  \le \delta\,\E_h D_{h,Y}(F,H B)
                +C_\delta\,\E_h C_{h,Y}(F,Z_{H B}).
\end{equation}
Condition on the exterior readings first, obtaining the field $k$.
Drop the inside readings in the left side by \eqref{eq:dropobs}
and use \eqref{eq:cleanosc}. By association and comparison of
normalizations, $C_k(F,Z_B)\le C_H C_k(F,Z_{H B})$.
With $b$ the coefficients of $Z_{H B}$,
$\lambda_b\le \chi_{2Hd}/\chi_d\le C_H$ by a row sum.
Use \eqref{eq:noisecov} to restore the inside readings at cost
$e^{C_H}$. They leave $D_k(F,H B)$ unchanged.

\subsection{One contraction at a fixed ratio}

\begin{lemma}[One noisy band]\label{lem:onecontraction}
Let the field $h$ and the increasing test $F$ be supported
off $Q_{8HL}$. Give just the sites of
$P=Q_{5HL}\setminus Q_{2HL}$ readings of precision $1/\chi_m$.
For every $\eta>0$ there is $c_\eta>0$ such that
\[
       \E_h D_{h,Y}(F,Q_L)\le \eta D_h(F,Q_{8HL})
                  \qquad(1\le m\le c_\eta L).
\]
\end{lemma}

\begin{proof}
Write $D=D_h(F,Q_{8HL})$, $D_Y(B)=D_{h,Y}(F,B)$
and $K(X)=\E_h C_{h,Y}(F,X)$. Apply
\eqref{eq:cleanosc} to $Q_L$ after the readings.
By monotonicity and \eqref{eq:dropobs}, it suffices
to make $K(Z_{Q_L})$ at most an arbitrarily small multiple
of $D$. We will work with three radii. The patch radius $d$
is small compared with the reading scale $m$, so that
\eqref{eq:weakosc} can be iterated. We then take $m$ much
smaller than $L$ to predict the band average accurately.

Fix an integer $q\ge4/\epsilon$ and put $J=2q+3$. For an integer
$j\ge1$ take
\[
         d=\lfloor L H^{-(q+1)j}\rfloor,\qquad m=H^j d,
                   \qquad L\ge 2 H^{(q+1)j}.
\]
Here $\epsilon=p_--1$, and all constants below are
uniform in $j,L$. We first prove the estimate for this $m$.

Take a radius $v$ uniformly among the integers in
$[3HL,4HL]$. Partition $\partial Q_v$ into disjoint
patches by cutting its faces into squares of at most
$d$ sites on a side. Assign edges and corners to just
one face. Enclose each nonempty patch in a cube
$B=Q_d(z)$ about a site on it. Use a regular grid
on each face so the number of cubes is at most
$C(L/d)^2$, and at distance at most $u\ge d$ from
any point there are at most $C(u/d)^2$ of their
centres for each $v$.

At fixed readings reveal the spins of the patches
in any fixed order. After all reveals $F$ and
$Z_{Q_L}$ are conditionally independent. Their
conditional covariance before the reveals is thus
the sum of the expected products of the two martingale
increments. With the earlier patches fixed, the range
of the new conditional mean of $F$ is at most its
oscillation on the patch with those earlier pins.
Averaging the pins, this costs at most $D_Y(B)$ by
\eqref{eq:dropobs} applied to the patch, then
enlarging it. In particular we do not pin an earlier
patch and then change those pins on an overlapping
enlargement.

For each $x\in Q_L$ two patch assignments change the conditional
log odds of $\sigma_x$ by their log cross ratio with that spin.
By the second bound of \eqref{eq:conditionalodds} at radii $d,1$,
this costs at most $C A_L/\sqrt{A_d}$, uniformly in all earlier
pins and readings. Here we take $H$ sufficiently large.
The spin mean at log odds $u$ is $\tanh(u/2)$. Averaging the
sites and dividing by $\sqrt{A_L}$ gives oscillation at most
$C\sqrt{A_L/A_d}$ for $Z_{Q_L}$. Thus
\begin{equation}
           K(Z_{Q_L})\le
          C \sqrt{A_L/A_d}\ \E_v\sum_B \E_h D_Y(B).
 \label{eq:screenpatch}
\end{equation}

For each $B=Q_d(z)$ set $d_i=H^i d$ and $B_i=Q_{d_i}(z)$,
$0\le i\le j$. All these cubes are in $P$ and the precision
$1/\chi_m$ is at most $1/\chi_{d_i}$.
Iterating \eqref{eq:weakosc} with $\delta=H^{-J}$ gives
\[
   \E_h D_Y(B)\le C_J\sum_{i=1}^j H^{-J(i-1)}K(Z_{B_i})
                                      + H^{-Jj}D .
\]
The last term uses \eqref{eq:dropobs} and inclusion in $Q_{8HL}$.

Write $Z_P$ for the sum on $P$ divided by
$|P|\sqrt{A_L}$. For any site, the fraction of
radii at which it can lie in a cube $B_i$ is
$O(d_i/L)$. With the overlap bound on a face and
the nonnegativity of every covariance with a spin,
\[
      \E_v\sum_B K(Z_{B_i})
       \le C (L/d)^2 \sqrt{A_L/A_{d_i}}\, K(Z_P).
\]
By \eqref{eq:patchpowers} the square root is at most
$C H^i\sqrt{A_L/A_d}$. Sum with the preceding weights and
use $H^{-j}=d/m$ in \eqref{eq:screenpatch} to obtain
\begin{align}
  K(Z_{Q_L})&\le C (L/d)^2 (A_L/A_d) K(Z_P)
                       + C(L/d)^2(d/m)^J D .
 \label{eq:screencompare}
\end{align}
By the nearest-neighbour property one can replace
$F$ in $K(Z_P)$ by its prior conditional expectation
on $\partial Q_{8HL}$. This has range at most $D$,
and no reading lies outside that shell. To predict
$Z_P$ use the sum of its own readings multiplied
by $\sqrt{\chi_m}$ with the same normalization.
Its squared error in expectation is at most
$C\chi_m/\chi_L$. Hence
\[
                  K(Z_P)\le C D\sqrt{\chi_m/\chi_L}.
\]
This is where it matters that only one of the two
factors has to be predicted from the noisy data.

Both terms in \eqref{eq:screencompare} are now $O(H^{-j}D)$.
Indeed $\chi_u/\chi_v\le C(u/v)^{2-\epsilon}$ for $u\ge v$, so
\begin{align*}
 (L/d)^2 \frac{A_L}{A_d}\sqrt{\chi_m/\chi_L}
   &=\frac mL\sqrt{\frac{\chi_L}{\chi_m}}\,
           \frac dm\,\frac{\chi_m}{\chi_d}
     \le C(m/L)^{\epsilon/2}(m/d)^{1-\epsilon}\le C H^{-j},\\
 (L/d)^2(d/m)^J &\le 4 H^{(2q+2-J)j}=4H^{-j}.
\end{align*}
Apply \eqref{eq:cleanosc} at $Q_L$ with error parameter $\eta/2$,
then choose $j$ large enough to absorb its fixed constant.
For smaller $m$ the precision increases, so \eqref{eq:dropobs}
gives the same estimate. Take $c_\eta=H^{-(q+1)j}/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:screening}]
Choose $\eta=(8H)^{-N}$ in Lemma~\ref{lem:onecontraction}.
For $L\ge\max(b,l/c_\eta)$ with $8HL\le R$, keep the readings
off $Q_{8HL}$ and inside it just those on $P$, at precision
$1/\chi_l$. By \eqref{eq:dropobs} the mean oscillation
on $Q_L$ can only increase. Conditionally on the
retained exterior, the lemma gives
\[
    \E_h D_{h,Y}(F,Q_L)\le
               (8H)^{-N}\E_h D_{h,Y}(F,Q_{8HL}).
\]
Indeed the oscillation on $Q_{8HL}$ is unchanged by
any of its internal observations. Start at
$L=\max(b,\lceil l/c_\eta\rceil)$ and iterate at
successive multiples by $8H$. At the last scale use
inclusion in $Q_R$ and \eqref{eq:dropobs}. This proves
\eqref{eq:screening}, also for bounded ratios by
enlarging the constant.
\end{proof}

\section{What the noisy data retain in the limit}
\label{sec:noisydata}

On a bounded cube $B$ let $\phi_n$ be the field constant and
equal to $b_n\sigma_i$ on the cell $n^{-1}(i+[0,1)^3)$.
Suppose $X_n\Rightarrow\Phi$ along a subsequence. Observe
$Y_n=W+q\phi_n$ on $B$, with $W$ independent Lebesgue white
noise and $q$ a bounded nonnegative function. Write $\gamma$
for the noise law. This includes an observation of part of a
cell. The sufficient coordinate on each cell is the noise
in the direction of $q$ restricted to that cell, if nonzero.
The limiting data $Y=W+q\Phi$ are defined by mean-square
extension to $L^2$ tests, using the bounded integrals of the
pair kernel over rows on $B$. We may enlarge $B$ and set $q$
to zero where no measurements are made.

\paragraph{Taking a moment of order $j$.}
For each integer $j\ge1$ divide the test region into $O(j)$ pieces.
This allows a density cost exponential in $j$. Let $Z_i$ be
the contributions of at most $Cj$ pieces. Suppose they split
into at most $C$ classes, each with joint law bounded by $e^{Cj}$
times the product of its marginals. Then
\begin{equation}\label{eq:patchmoment}
 \|Z_i\|_k\le a k\quad(i\text{ arbitrary},\ k=1,2,\ldots)
 \quad\Longrightarrow\quad
        \Big\|\sum_i |Z_i|\Big\|_j\le C' a j .
\end{equation}
Indeed $k!\ge(k/e)^k$ gives $\E e^{|Z_i|/(2ea)}\le2$ for $a>0$.
Within one class the same exponential moment of the sum of
absolute values is at most $e^{Cj}2^{Cj}$. Keep the term of
degree $j$, take the $j$th root and sum the norms over classes.

\begin{lemma}[The moment kernels on a cube]\label{lem:overlap}
Write $F_{n,j}=\E\phi_n^{\otimes j}$. Uniformly in $n\ge1$, for even
$j\ge2$ and $f\in L^2(B)$,
\begin{align}
 \|F_{n,j}\|_{L^2(B^j)}^{1/j}
             &\le C_B j^{p_+/6},                    \label{eq:vmoment}\\
 \left\|\int_B f\phi_n\right\|_j
             &\le C_B j^{p_+/6}\|f\|_2 .            \label{eq:cubemoment}
\end{align}
\end{lemma}
\begin{proof}
The second assertion follows by pairing the first kernel with
$f^{\otimes j}$. To prove the first, take an independent copy
$\phi'_n$. By independence
\begin{equation}\label{eq:overlap}
 \|F_{n,j}\|_2^2=\E Z^j,\qquad Z=\int_B\phi_n(x)\phi'_n(x)\,\dd x .
\end{equation}
For $m=\lceil j^{1/3}\rceil$ we will show $\|Z\|_j\le C_B m^{p_+}$.
If $n\le m$ use $b_n^2\le C n^{p_+}$ by \eqref{eq:patchpowers}.

Otherwise partition the contributing sites into cubes of side
$l=\lceil n/m\rceil$ in lattice steps. For one cube let $D$ be
the part of $B$ covered by its cells, and $Z_D$ its contribution.
By the bubble estimate \eqref{eq:bubbleratio} the pair kernel on
this piece satisfies
\[
 \|F_{n,2}\|_{L^2(D^2)}^2
      \le C b_n^4 n^{-6}l^3 B_l
      \le C\left(\frac{l^3 A_l}{n^3 A_n}\right)^2
      \le C m^{2p_+-6}.
\]
For even $k$, Wick domination and the triangle inequality in $L^2(D^k)$
give
\[
 \|Z_D\|_k^{k/2}=\|F_{n,k}\|_{L^2(D^k)}
       \le (k-1)!!\,\|F_{n,2}\|_{L^2(D^2)}^{k/2}.
\]
Each pairing uses disjoint variables. Thus
$\|Z_D\|_k\le C k m^{p_+-3}$, also for odd $k$ by rounding up.

Colour periodically so cubes of one colour are separated by at
least $4C_0l$. There are $O_B(m^3)=O_B(j)$ cubes and a bounded
number of colours. Within a colour apply Theorem~\ref{thm:spinwindows}
to the first cube against the rest in each copy. Repeat on the
remaining marginal. Each step costs a bounded density ratio,
hence at most $e^{C_Bj}$ in all. By \eqref{eq:patchmoment},
$\|Z\|_j\le C_B j m^{p_+-3}\le C_B m^{p_+}$, as required.
\end{proof}

\begin{lemma}[Convergence at fixed precision]\label{lem:finiteprecision}
Write $T_n F$ for the density of the data law weighted by a spin
observable $F$, relative to $\gamma$. For fixed $B,q$, the set
\[
       \{T_nF:n\ge1,\ \E|F|^2\le1\}
\]
is relatively compact in $L^2(\gamma)$. This also holds for a
fixed finite number of copies with separate data and a joint $F$.

Along the given subsequence, $T_n1$ converges in $L^2(\gamma)$ to
the density of $Y$. The same convergence holds with weights given
by any fixed finite product of Lipschitz cylinders on smooth compact
spin tests. The corresponding posterior means converge jointly
in law and in all moments.
\end{lemma}

\begin{proof}
At each fixed order $j$ the kernels $F_{n,j}$ converge in $L^2(B^j)$
along the subsequence. At distinct points use Corollary~\ref{cor:rotations}.
The pair is bounded by $C_B|x-y|^{-p_+}$ even within a cell by
\eqref{eq:patchpowers}. Since $2p_+<3$, every Wick pairing is bounded
by a square integrable function. Odd kernels vanish. This also gives
relative compactness over all $n\ge1$. At infinity take a spin
subsequence. At finite limiting resolution use almost everywhere
convergence of the cell indices and continuity of the normalization.

\paragraph{One degree at a time.}
Set $A_{n,j}F=\E[F(q\phi_n)^{\otimes j}]$ in $L^2(B^j)$.
The Gaussian shift density
$\exp(W(q\phi_n)-\|q\phi_n\|_2^2/2)$ has Hermite coefficient
$(q\phi_n)^{\otimes j}/j!$. Thus the squared norm of degree $j$
in $T_n F$ is $\|A_{n,j}F\|_2^2/j!$. This normalization follows
by expanding the inner product $\exp\langle u,v\rangle$ of two
shift densities. At fixed mesh there are only finitely many shifts.

To keep the estimate uniform in the spin weight, multiply the
operator by its adjoint. The kernel is a single moment,
\begin{equation}\label{eq:readingcompact}
              A_{n,j}A_{n,j}^*=q^{\otimes 2j} F_{n,2j}
               \quad\text{on } B^j\times B^j .
\end{equation}
Consequently, with $t=\|q\|_\infty^2$, the Hilbert--Schmidt norm
and \eqref{eq:vmoment} give
\begin{equation}\label{eq:hermitetail}
 \sup_{\E|F|^2\le1}\frac{\|A_{n,j}F\|_2^2}{j!}
    \le \frac{t^j\|F_{n,2j}\|_2}{j!}
    \le \left(\frac{C_B t}{j^{1-p_+/3}}\right)^j
                              \qquad(j\ge1).
\end{equation}
This is summable for each $t$. For fixed $j$ take increasing
finite-rank orthogonal projections $P$ tending strongly to the identity.
The relative compactness of the kernels in \eqref{eq:readingcompact} gives
\[
 \|(1-P)A_{n,j}\|_{\rm op}^2
 \le \|(1-P)A_{n,j}A_{n,j}^*(1-P)\|_{\rm HS}\longrightarrow0
\]
uniformly in $n$. Thus finitely many coordinates approximate the
images of all the unit balls. For independent copies take tensor
products of these operator approximations. The errors add up to
a fixed factor by the uniform operator bounds, also on joint tests.

\paragraph{Identifying the limit.}
For the indicated weights, uniform second moments give subsequential
$L^2(\gamma)$ limits. Test against bounded continuous functions
of finitely many data coordinates. Smooth smears of $\phi_n$ converge
jointly with the original lattice smears. Indeed cell averages
differ from vertex values by $O(n^{-1})$ on compact sets, so the
pair bound makes the difference tend to zero in second mean.
Approximate nonsmooth $qf$ in $L^2(B)$ using \eqref{eq:cubemoment}.
This identifies each limit as the corresponding weighted density
of $Y$, including the case $F=1$.

Divide by the unweighted densities to get convergence of posterior
means in probability under the limiting data law, whose density is
positive almost surely under that law. The data laws converge in
total variation. Conditional Jensen and uniform spin moments give
uniform integrability at each order.
\end{proof}

\section{A spatial Markov property of the limiting field}
\label{sec:collarmarkov}
For an open set $O$ let $\mathcal F(O)$ be the completed
sigma field of the limiting spin smears supported in $O$.
Write
$Y_{O,t}=(\sqrt t\,\Phi+W)|_O$ for the observations with independent
white noise, using the same smooth compact tests. For any field
observable $Z\in L^2$,
\begin{equation}\label{eq:openreading}
      \E[Z\mid Y_{O,t}]\ \xrightarrow[t\to\infty]{L^2}\
                       \E[Z\mid\mathcal F(O)] .
\end{equation}
Indeed independence of $W$ allows us to replace $Z$ on the left by
the right hand side. Approximate the latter by a bounded Lipschitz
cylinder of smears in $O$. Applied to $Y_{O,t}/\sqrt t$, that cylinder
has error tending to zero in mean square. Use optimality of
conditional expectation. This applies also to unbounded $O$.

We will first pass to the continuum at fixed precision, then use
\eqref{eq:openreading} on a neighbourhood of a compact set $K$
and finally shrink to its germ
\[
 \mathcal G_K=\bigcap_{a>0}\mathcal F(\{x:\operatorname{dist}(x,K)<a\}).
\]

\begin{theorem}[Conditional independence at a separator]\label{thm:collarmarkov}
Let $K$ be a compact set and partition
$\R^3\setminus K$ into two disjoint open sets $U,V$.
In every subsequential limit,
\begin{equation}
       \mathcal F(U),\ \mathcal F(V)
       \quad\text{are conditionally independent given }
                                      \mathcal G_K .
 \label{eq:collarmarkov}
\end{equation}
They are also conditionally independent given
$\mathcal F(O)$ for every open neighbourhood $O$ of $K$.
For the latter assertion, condition just on the field in
$O$ observed in white noise at precision $t\ge1$. For
fixed Lipschitz cylinders $X,H$ on smooth compact tests
in $U,V$, respectively, every $N>0$ gives
\begin{equation}
   \E\left|\operatorname{Cov}(X,H\mid
                           (\sqrt t\,\Phi+W)|_O)\right|
                                  \le C_{X,H,O,K,N}\,t^{-N}.
 \label{eq:collarnoise}
\end{equation}
\end{theorem}

\begin{proof}
First take two nonnegative smooth tests $f,g$ with
compact supports in $U,V$, and consider their linear
observables. We use $n$ for the mesh denominator in
this section. The cell field is $b_n\sigma_i$ on
a cube of volume $n^{-3}$. For a bounded observation
window, the mesh data on the cells reduce to independent
noisy readings of individual spins. A whole observed
cell has precision $t b_n^2/n^3\asymp t/\chi_n$.
Cells cut by the window just have a reduced precision.
The spatial covariance uses weights equal to averages
on cells times $b_n/n^3$.

Choose $a>0$ sufficiently small so the $10a$
neighbourhood of $K$ is in $O$ and meets neither
test support. In any sufficiently fine mesh there
is a finite separating set $S$ within distance $a$
of $K$ with the corresponding sites of $f,g$ in
different components off $S$. For example take all
sites within distance $2/n$ of $K$. A segment along
a lattice edge going from $U$ to $V$ must meet $K$.
We will use only the full precision within distance
$4a$ of $K$ and allow any other observations of the
same form. Write $R=\lfloor an\rfloor$. Fix $c_0$ sufficiently
large and take $t$ so that $c_0 t^{-1/(3-p_-)}\le a/8$. Put
\[
       l=\left\lceil c_0 n\, t^{-1/(3-p_-)}\right\rceil .
\]
Then $l\le R/4$ for $n$ sufficiently large at fixed
$t$. By \eqref{eq:patchpowers},
$\chi_n/\chi_l\le C(n/l)^{3-p_-}$, so
$1/\chi_l$ is an admissible lower precision on the
indicated region.

Partition $S$ by a grid of side $l$, enclosing each
nonempty patch in a radius $l$ cube $B$ centred on
one of its sites. At most $C_{K,a}(R/l)^3$ cubes
are needed. Reveal the spins of the patches successively,
starting from the noisy data. At the end the two
linear observables are conditionally independent.
Use the martingale product argument of
\eqref{eq:screenpatch}. For the observable of $g$
each new conditional mean has range at most $C_{g,a}$,
uniformly in the earlier pins and readings. In fact, the first
bound of \eqref{eq:conditionalodds} for one test site against
the patch gives log odds variation at most $C\sqrt{A_R}$.
The mean is $1/2$-Lipschitz in the log odds and
$b_n\sqrt{A_R}\le C_a$. The same bound applies to the initial
oscillation of the $f$ observable on the whole cube of radius
$R$ about the centre of $B$.

For the actual range of the $f$ observable, average
out the earlier pins by \eqref{eq:dropobs} and
enlarge the patch to $B$. By Theorem~\ref{thm:screening}
the expectation of this oscillation is at most
$C_{f,a,M}(l/R)^M$ for any $M$. The conditioning on
all data beyond the radius $R$ can be done first.
Consequently the mean posterior covariance is
at most
\[
                       C_{f,g,a,M,K}(l/R)^{M-3}.
\]
It is nonnegative by association. In particular, on the
lattice with $Y$ the noisy data, the same argument gives
\begin{equation}\label{eq:allcollar}
 \E|\operatorname{Cov}(F,L\mid Y)|
          \le C_N t^{-N}\|F\|_\infty\|L\|_\infty
\end{equation}
for any two bounded increasing spin functions on opposite
sides at fixed positive distances from $K$. Use twice the
supremum norm for each initial oscillation and take $M$
sufficiently large. We may use a fixed finite number of
independent copies with joint increasing functions. Reveal
the patches in all the copies. The patch counts add, and
for a patch in one copy one can first average the observable
over all the other copies with their data and pins fixed.

For a Lipschitz cylinder $X$ on tests $f_i$ in $U$ let
$L_i$ be its Lipschitz constants in the respective slots.
Take a smooth nonnegative majorant $f$ of $\sum_i L_i|f_i|$
compactly supported in $U$. Both $X_n(f)+X$ and $X_n(f)-X$
are increasing on the mesh. Choose $g$ in $V$ for $H$ the same
way. The four association
inequalities, added in pairs, bound the absolute
posterior covariance by the linear one. Thus the
estimate holds for such cylinders. Bounded $t$
can be handled by second moments.
For fixed $t$ on a bounded window use
Lemma~\ref{lem:finiteprecision} with $q$ equal to $\sqrt{t}$
times the window indicator. The estimate therefore passes to
the limit. Enlarge bounded windows exhausting $O$
if necessary, using martingale convergence and the
same constants. Choose $M$ arbitrarily large to
obtain \eqref{eq:collarnoise}.

Apply \eqref{eq:openreading} to $X,H,XH$. The conditional
covariances converge in first mean and \eqref{eq:collarnoise}
forces the limit to vanish.
Density of bounded Lipschitz cylinders and monotone
limits give the conditional independence for the
open neighbourhood. Finally shrink neighbourhoods
to $K$ and use the reverse martingale theorem on the
same three variables. This gives \eqref{eq:collarmarkov}.
\end{proof}

All uses below condition on the entire germ. No identification
of that sigma field with the one generated by the linear trace
on a surface is required.

\section{Conditional odds in the continuum}
\label{sec:conditionalcontinuum}

Below, conditioning on an entire open set will occur in
particular on an unbounded plane strip. We need the estimate
with a constant independent of the conditioning region.

We use countable generating families of smears. A partition of unity
shows that the observations of a union of open sets generate the
join of their sigma fields.

For open sets $A,B,O$ use the least $L\ge0$ for
which
\begin{equation}
 e^{-L}\E[X\mid O]\E[Y\mid O]\le
       \E[XY\mid O]\le e^L\E[X\mid O]\E[Y\mid O]
 \label{eq:logdep}
\end{equation}
for all bounded nonnegative observations $X,Y$
on $A,B$ respectively, writing $O$ for conditioning
on $\mathcal F(O)$. Denote this number by
$\Lambda(A,B\mid O)$ and allow infinity.
Equivalently the conditional joint law has density
between these constants relative to its conditional
marginals. For each such $Y$ the conditional
expectation on $O\cup A$ is between
$e^{\pm L}\E[Y\mid O]$. These equivalences follow
by testing first on countable generating algebras
and then taking monotone classes, including
arbitrary tests on $O$. In particular one can
enlarge either of the two tested regions for an
upper bound. For an open cover by $A_1,\ldots,A_j$
one has
\begin{equation}
   \Lambda\Big(\bigcup_i A_i,B\mid O\Big)
     \le\sum_i\Lambda\Big(A_i,B\mid O\cup\bigcup_{k<i}A_k\Big)
 \label{eq:logchain}
\end{equation}
by successive conditioning. No disjointness
of the cover is required.

\begin{lemma}[Conditioning on other open sets]\label{lem:logdep}
There is a $p>1$ such that for
$A$ of diameter at most $s$ and at distance
at least $l>0$ from $B$, for every open $O$,
\begin{equation}
                \Lambda(A,B\mid O)
                     \le C_D(s/l)^{p/2}
                        \qquad (s\le D l).
 \label{eq:logsmall}
\end{equation}
Here $C_D$ depends on the fixed finite $D$.
$O$ may overlap either or both of the sets.
\end{lemma}

\begin{proof}
Take $p=p_-$ from \eqref{eq:patchpowers}. At mesh $1/n$ the
first estimate of \eqref{eq:conditionalodds} costs at most
$C(s/l)^{p/2}$ for small $s/l$ and large enough $n$. Use the
cover there for other fixed ratios. By Lemma~\ref{lem:extremeodds}
the bound is uniform in all signed fields of finite support.

For a bounded window $O'\subset O$ condition on $Y_{O',t}$.
On the mesh, each reading adds a signed field, including
on partly observed cells. Indeed the quadratic term of the log
likelihood is constant since $\sigma_i^2=1$. Thus the lattice
inequality holds for the posterior law even if $O'$ meets the test
supports. For bounded nonnegative Lipschitz cylinders take the joint
limit of the posterior means of $X,Y,XY$ at fixed $t$ by
Lemma~\ref{lem:finiteprecision}. The inequalities in \eqref{eq:logdep}
are closed. Exhaust $O$ by such windows using martingale convergence,
then let $t\to\infty$ by \eqref{eq:openreading}. Extend by bounded
approximation to all tests in \eqref{eq:logdep}.
\end{proof}

\section{One finite observation for all tests}
\label{sec:finitecollar}

Take two lattice spin tests $F,L$ supported, in rescaled
coordinates, in a compact region and outside a bounded open
neighbourhood of it. Inside the gap take a collar $C$ of a
separating surface, with positive room on both sides. We may
use finite unions of boxes. All these regions are fixed as the
mesh tends to zero. A fixed finite number of independent
copies is allowed, with joint tests on each side.

\begin{lemma}[One finite reading]\label{lem:finitecollar}
For any $\epsilon>0$ there is one finite-valued reading $W_0$
of the noisy field on $C$ such that at every sufficiently fine mesh
\begin{equation}\label{eq:planeinforead}
  \E\!\left[\sup_{\E|F|\le1,\ \E|L|\le1}
                   |\Cov(F,L\mid W_0)|\right]\le\epsilon .
\end{equation}
Use bins of finitely many box integrals, all of positive Gaussian
measure. The first norms in the supremum use the original spin
law. The tests may be chosen separately in each bin.
\end{lemma}

\begin{proof}
Take real tests, decreasing $\epsilon$ by a factor four to
handle real and imaginary parts. First use all the data
$Y=(W+\sqrt t\,\phi_n)|_C$.

\paragraph{Order comparison.}
Project the ends to two intervening lattice layers, one on
each side of $C$ and at positive distance from both $C$ and
its respective end. These may be boundaries of unions of
boxes. The projections have the same conditional covariance
given $Y$, by nearest-neighbour separation. For the exterior
test first condition it on its own innermost separating layer,
still beyond the intervening layer. Thus we may take each end
to be finite.

Consider $F$ at one end $A$ with intervening layer $I$. Write
$F_I=\E[F\mid\sigma_I]$ and put
\[
 r_a(i)=\frac{\Pr(\sigma_A=a\mid \sigma_I=i)}{\Pr(\sigma_A=a)},
             \qquad Z_I=r_+(\sigma_I)-r_-(\sigma_I).
\]
Let $b$ bound the absolute log cross ratios between $A$ and $I$.
It is bounded independently of the mesh by
Corollary~\ref{cor:twoassigned}, adding the costs for independent
copies. Then $r_a(i)\le e^b r_{a'}(i)$ for every $a,a'$ by
averaging the cross ratio inequality over the second layer
assignment. In particular $e^{-b}\le r_a(i)\le e^b$.

For $i'\ge i$ the ratio $r_a(i')/r_a(i)$ increases in $a$
by the odds argument of \eqref{eq:crossodds}. Its extreme values
bracket one by normalization. Subtract one and multiply by $r_a(i)$.
With $\Delta r_a=r_a(i')-r_a(i)$ this gives
\[
             e^b\Delta r_-\le\Delta r_a\le e^b\Delta r_+ .
\]
Sum with the weights defining $F_I$. Since $\E|F|\le1$,
both $e^bZ_I\pm F_I$ are bounded and increasing. At the other
end use $J,b',Z_J,L_J$ in the same way.

The posterior given all the noisy data is ferromagnetic with
signed fields. Association applied to these two pairs of functions,
adding the inequalities for equal signs and for opposite signs,
gives the common bound
\begin{equation}\label{eq:orderinterval}
 |\Cov(F,L\mid Y)|=|\Cov(F_I,L_J\mid Y)|
             \le e^{b+b'}\Cov(Z_I,Z_J\mid Y).
\end{equation}
This uses the full data before binning. The right side is
independent of the normalized tests, even for indicators divided
by arbitrarily small probabilities. By \eqref{eq:allcollar}
its mean is $O_N(t^{-N})$ for every $N$ on sufficiently fine
meshes at fixed $t$. Choose $t$ to make that mean at most
$\epsilon/2$.

\filbreak
\paragraph{Keeping the supremum through binning.}
It suffices to approximate the whole posterior on $I$.
Write $\pi_i=\Pr(\sigma_I=i)$ and $p_i$ for the density of
$Y$ given $\sigma_I=i$, relative to $\gamma$. Thus $p_i$ is
$T_n$ applied to the weight $\one_{\{\sigma_I=i\}}/\pi_i$.
We may first condition this weight on the spins entering $Y$.
By the gap between $I$ and $C$, Corollary~\ref{cor:twoassigned}
bounds the resulting function by a constant independent of
$i$ and the mesh. Hence all $p_i$ belong to one relatively
compact set in $L^2(\gamma)$ by Lemma~\ref{lem:finiteprecision}.

Use increasing finite partitions by bins of box integrals
generating the noise sigma field. At each stage take the common
refinement into disjoint boxes of positive volume, so the Gaussian
vector is nondegenerate. Earlier integrals are sums of the new
ones, so all earlier bin tests can be retained. Omit null bins
and let $P$ be conditional expectation on the partition under $\gamma$.
Thus $\sup_i\|p_i-Pp_i\|_1\to0$ uniformly in the mesh. Let
$\pi_Y,\pi_{W_0}$ denote the posteriors on $I$ given the full
reading and the bin. With $p=\sum_i\pi_i p_i$ we have
$p\pi_Y(i)=\pi_i p_i$ and $(Pp)\pi_{W_0}(i)=\pi_i Pp_i$, so
\begin{equation}\label{eq:binposterior}
 \E\|\pi_Y-\pi_{W_0}\|_{\ell^1}
       \le\sum_i\pi_i\|p_i-Pp_i\|_1+\|p-Pp\|_1 .
\end{equation}
This tends to zero without a factor for the size of the layer.

Finally write $m=\E[F\mid Y]$, $m_0=\E[F\mid W_0]$. Since
$\|F_I\|_\infty\le e^b$, we have $|m-m_0|\le
e^b\|\pi_Y-\pi_{W_0}\|_{\ell^1}$. Use
\[
 \Cov(F,L\mid W_0)
 =\E[\Cov(F,L\mid Y)\mid W_0]
  +\E[(m-m_0)\E[L\mid Y]\mid W_0].
\]
Bound the first integrand by \eqref{eq:orderinterval} and the
second by $e^{b+b'}\|\pi_Y-\pi_{W_0}\|_{\ell^1}$. Both bounds
are independent of the tests. Choose the partition after $t$
using \eqref{eq:binposterior} to finish.
\end{proof}

\begin{corollary}[Averaging out the noise]\label{cor:averagereading}
For $W_0$ as in Lemma~\ref{lem:finitecollar}, let
$\mathcal P F=\E[\E[F\mid W_0]\mid\sigma]$.
This map into functions of the collar spins preserves the mean,
contracts $L^1$ and satisfies
\begin{equation}\label{eq:averagereading}
 |\E[(F-\mathcal P F)L]|
     =|\E\operatorname{Cov}(F,L\mid W_0)|
     \le\epsilon\,\E|F|\,\E|L|
\end{equation}
in either order of the two ends. In any slightly enlarged
open collar still separated from both ends, there is a fixed
finite family of bounded Lipschitz cylinders on smooth compact
tests with the following property. For every $|F|\le1$ at
either end on every sufficiently fine mesh some member $Z$,
with $|Z|\le1$, satisfies
\begin{equation}\label{eq:planecompact}
                |\E[(F-Z)L]|\le\epsilon\,\E|L|
                     \qquad\text{for every }L\text{ at the other end}.
\end{equation}
\end{corollary}
\begin{proof}
Conditioning first on the spins gives
$\E[(\mathcal P F)L]=\E[\E[F\mid W_0]\E[L\mid W_0]]$.
Apply \eqref{eq:planeinforead}. In either direction
$\mathcal P F$ is a linear combination of bin probabilities
at the signal, with coefficients $\E[F\mid W_0=w]$ bounded by
$C\E|F|$ by separation.

For the second assertion start with half the error. The coefficients
now lie in the unit disk. Replace them by points of a fixed finite
net in that disk. Each bin probability is a Lipschitz function of
the box integrals by convolution with a nondegenerate Gaussian.
Replace the box tests by smooth compact tests in a slightly larger
collar. By the integrable pair bound this costs arbitrarily little
in second mean. In either direction the enlarged collar is
bounded and separated from the opposite end, so the common
density bound gives the same conclusion against all $L$ of
first norm one. The bin probabilities still sum
to one, so $|Z|\le1$.
\end{proof}

%% file: 16-kernels.tex
\chapter{Conditional probabilities across a gap}\label{ch:kernels}
\begin{chapterguide}
Use the joint density of noisy readings and the leading spin of
\chap{pairs} to control all two-by-two minors. After estimating a change
of radius by one thin layer, Theorem~\ref{thm:kernellimit} passes the
whole kernel to the limit. Its minor bound \eqref{eq:mixedminor}
compares exterior tests at different distances.
\par\smallskip
\road{sec:spinfactor}{One leading term for all spin windows}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:thinlayer}{Changing the observation radius}\enspace\textcolor{ruleline}{/}\enspace
\road{lem:flatpatch}{Faces, edges and corners}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:kernellimit}{The scaling limit of the complete spin kernel}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:spintangent}{Central and remote spin coefficients on the same field}.
\end{chapterguide}

\section{One leading term for all spin windows}
\label{sec:spinfactor}

Use the maximum norm for lattice radii as in \chap{windows}.
Take integer radii and write $\Sigma_u=\partial Q_u$ and
$d(s,R)=\sqrt{A_R/A_s}$. At large ratios this is
the scale of the covariance between the two spin regions
by Theorem~\ref{thm:spinwindows}. We will approximate the
covariance to arbitrary accuracy \emph{in these units}
by a form of rank one. Alternating two copies then gives
a power of the ratio.

\begin{theorem}[Uniform spin factorization]\label{thm:spinfactor}
There are $c>0,C<\infty$ with the
following property. For $F$ an integrable function on
$Q_s$, define
\begin{equation}\label{eq:allcoeff}
      b(F)=\lim_{|z|\to\infty}\frac{\E[F\sigma_z]}{G(0,z)}.
\end{equation}
The limit exists, is independent of direction, and
$|b(F)|\le C\E|F|/\sqrt{A_s}$. For every integrable $L$
on the entire exterior $O_R=\{|x|_\infty\ge R\}$, $R\ge C_0s$,
\begin{equation}\label{eq:spinfactor}
  |\operatorname{Cov}(F,L)-b(F)\E[\sigma_0 L]|
     \le C(s/R)^c\,d(s,R)\,\E|F|\,\E|L|.
\end{equation}
In particular the bound holds pointwise on conditional
probabilities, and $b(F)=0$ for spin-even $F$.
\end{theorem}

\subsection{Two noisy collars}

We first estimate the joint density of all readings in two
collars. The limit \eqref{eq:allcoeff} exists on each finite
cube by Theorem~\ref{thm:oddgroup} and expansion in spin
monomials. By spin order and \eqref{eq:outsideplus},
\[
 \|\E[\sigma_z\mid\sigma_{Q_s}]\|_\infty
           \le C G(0,z)/\sqrt{A_s}\qquad(|z|\ge2s).
\]
Thus $|b(F)|\le C\E|F|/\sqrt{A_s}$.

Use the cell field $\phi_u$ from \sect{sec:noisydata} at
resolutions $u=s,R$ on the fixed regions
\[
      C_s=\{2<|x|<4\},\qquad C_R=\{1/4<|x|<1/2\}
\]
respectively, in maximum norm. Write $d=d(s,R)$ and take
$R/s$ large. Give the two regions independent white noises
$W_u$ with laws $\gamma_u$ and precisions $0\le t_u\le T$.
Given the spins, the reading $Y_u=W_u+\sqrt{t_u}\phi_u$
has density
\[
 \Lambda_u(w)=\exp\{\sqrt{t_u}w(\phi_u)-t_u\|\phi_u\|_2^2/2\}
\]
relative to $\gamma_u$. Write
$\mathcal R(U,V)=\Cov(U,V)-b(U)\E[\sigma_0 V]$,
where only the spins are averaged.

\begin{lemma}[Two noisy observations]\label{lem:fullcollars}
With $\omega$ as in \sect{sec:clusters},
\begin{equation}\label{eq:readingrank}
   \|\mathcal R(\Lambda_s,\Lambda_R)\|_{L^2(\gamma_s\otimes\gamma_R)}
                      \le C_T d\,\omega(s/R).
\end{equation}
\end{lemma}
\begin{proof}
Put $\mathcal M_{j,k}=\E[\phi_s^{\otimes j}\otimes\phi_R^{\otimes k}]$ and
$K_{j,k}=\mathcal R(\phi_s^{\otimes j},\phi_R^{\otimes k})$ on
$C_s^j\times C_R^k$. The latter kernel vanishes at mixed parity
or if either order is zero. For positive orders of the same parity
take $r=1$ if odd and $r=2$ if even. We claim
\begin{equation}\label{eq:splitmoment}
       \|K_{j,k}\|_2\le C\,4^{j+k}d^r\omega(s/R)\|\mathcal M_{j-r,k-r}\|_2 .
\end{equation}
The inner sites have radius at most $5s$ and the outer ones
radius comparable to $R$. For odd orders use \eqref{eq:oddgroup}
with centre zero. The retained pair costs $C b_s b_R A_R\le C'd$.
For even orders use \eqref{eq:evenlists} and \eqref{eq:pairmiss}.
The two cross pairs cost $C d^2$ and the miss supplies
$\omega(s/R)$, with zero cost for coincident inner marks.
In both cases \eqref{eq:twolistmoment} bounds the remaining
sum moment by the ordinary moment times $2^{j+k-2r}$.
The retained variables range over fixed regions and there
are at most $(jk)^r$ choices. Use $j^r\,2^{j-r}\le4^j$ for
$r=1,2$, and likewise for $k$, to get \eqref{eq:splitmoment}.

Absorb the exponential factor by increasing the precision.
Write $\Lambda'_s,\Lambda'_R$ for the same shift densities at
precision $T'=16T$ on both regions. By the Hermite expansion
of \sect{sec:noisydata},
\begin{align*}
 \|\mathcal R(\Lambda_s,\Lambda_R)\|_2^2
   &=\sum_{j,k\ge1}\frac{t_s^j t_R^k}{j!k!}\|K_{j,k}\|_2^2\\
   &\le C_T d^2\omega(s/R)^2
            \sum_{p,q\ge0}\frac{(T')^{p+q}}{p!q!}\|\mathcal M_{p,q}\|_2^2 .
\end{align*}
Indeed put $p=j-r,q=k-r$ and bound $j!k!$ below by $p!q!$.
The last sum is exactly $\|\E[\Lambda'_s\Lambda'_R]\|_2^2$.
By positivity and \eqref{eq:spinwindows} this joint density is
at most $C\,\E\Lambda'_s\,\E\Lambda'_R$ pointwise. Each marginal
has bounded second norm by \eqref{eq:hermitetail} at $T'$.
\end{proof}

\paragraph{From readings to arbitrary spin tests.}
Take $\E|F|,\E|L|\le1$ and $0<\eta<1$. Predict $F,L$ from
$Y_s,Y_R$ respectively, then average those predictions over
the noises at fixed spins. Call the results $F_*,L_*$. They
have first norms at most one. The precisions can be chosen
bounded in terms of $\eta$ alone so that, with $m=8s$,
$l=\lfloor R/8\rfloor$,
\[
 \|\E[F-F_*\mid\sigma_{\Sigma_m}]\|_\infty\le\eta,\qquad
 \|\E[L-L_*\mid\sigma_{\Sigma_l}]\|_\infty\le\eta .
\]
Indeed pair the errors with arbitrary tests on the indicated
shells. As in \eqref{eq:averagereading}, the pairing equals
the mean posterior covariance. Use \eqref{eq:orderinterval}
and \eqref{eq:allcollar} before binning. This works on sufficiently
fine meshes. For the finitely many smaller $s$, increasing
$t_s$ recovers all observed spins, including $\Sigma_{3s}$.
They separate the two tests. The mean posterior covariance
thus tends to zero uniformly on the two finite-dimensional
unit balls. We take $R/s$ large enough for the outer reading.

By nearest-neighbour separation the first error paired with
$L$ costs at most $C\eta\,d(m,R)$ by \eqref{eq:spinwindows}.
Pair the second with $F_*$ at cost $C\eta\,d(m,l)$.
For the remaining covariance apply \eqref{eq:readingrank}.
Indeed the two predictors before averaging over noises are
bounded by $C_\eta$ by separation from the readings, using
finite energy for bounded $s$. Integrating their product against
$\mathcal R(\Lambda_s,\Lambda_R)$ in the two noise laws gives exactly
$\mathcal R(F_*,L_*)$. Consequently
\begin{equation}\label{eq:fixedrank}
 |\Cov(F,L)-b(F_*)\E[\sigma_0 L_*]|
                  \le d\big(C\eta+C_\eta\omega(s/R)\big).
\end{equation}
The two maps to the averaged predictions are linear. We need
only that the leading term has rank at most one.

\subsection{Multiplication of minors}

For a shell $\Sigma_a$ let $\pi_a$ be its marginal
law. Write $P_{a,b}(i,j)$ for the centred density,
the joint probability of the two assignments divided
by $\pi_a(i)\pi_b(j)$, minus one. Use
$T_{a,b}=P_{a,b}/d(a,b)$. For $a<b<c$, the
nearest-neighbour separation property gives
\begin{equation}\label{eq:composecenter}
     T_{a,c}(i,j)=
          \sum_k T_{a,b}(i,k) T_{b,c}(k,j)\pi_b(k).
\end{equation}
The centring in this formula uses the zero row and
column means of $P$. Let $D_2(a,b)$ be the supremum
of the absolute $2\times2$ minors of $T_{a,b}$.

\paragraph{Two copies of a shell.}\phantomsection\label{cut:shell}
The determinant tests whether a second signal survives at
the scale $d(a,b)$. In the shared index notation of
\cite[Section~2]{atg}, the cut at $b$ now carries the pair
$(k,k')$. Both sides use this pair, with weight
$\pi_b(k)\pi_b(k')$. Antisymmetrizing gives the weighted
Cauchy--Binet identity for two rows $I$ and two columns $J$,
\[
 \det T_{a,c}[I,J]=
 \tfrac12\sum_{k,k'}\pi_b(k)\pi_b(k')
 \det T_{a,b}[I,(k,k')]\,\det T_{b,c}[(k,k'),J].
\]
Indeed the terms with $k=k'$ vanish, and the two orders of
a distinct pair give the same product. Since the weights
sum to one,
\begin{equation}\label{eq:minorcompose}
                 D_2(a,c)\le\tfrac12 D_2(a,b)D_2(b,c).
\end{equation}
The dimension of the space of shell assignments drops out.

For large enough $b/a$ we have $\|T_{a,b}\|_\infty\le C$
by \eqref{eq:spinwindows}. Also $D_2(a,b)\to0$ uniformly as $b/a\to\infty$.
Apply \eqref{eq:fixedrank} to all normalized assignment
indicators on the two shells. With $s=a,R=b$, this
approximates every entry of $T_{a,b}$ by the corresponding
entry of one matrix of rank at most one, to error
$C\eta+o_\eta(1)$ at fixed $\eta$. Its entries are therefore
bounded, so the minors tend uniformly to zero by letting
$\eta$ decrease after the ratio tends to infinity.

Fix an integer $M$ so large that $D_2(a,b)\le1$ for
$b\ge Ma$. Insert successive radii $M^i a$ stopping
to leave the last ratio in $[M,M^2)$. Applying \eqref{eq:minorcompose}
at each intervening shell gives
\begin{equation}\label{eq:rankpower}
               D_2(a,b)\le C(a/b)^c\qquad (b\ge C_0a)
\end{equation}
for some $c>0$, using boundedness on the fixed
remaining range.

For $F_i$ on $Q_s$ and $L_j$ on $O_R$, $i,j=1,2$, put
$\bar F_i=\E[F_i\mid\sigma_{\Sigma_s}]$ and
$\bar L_j=\E[L_j\mid\sigma_{\Sigma_R}]$. We obtain
\begin{equation}\label{eq:testminor}
 |\det[\Cov(F_i,L_j)]_{i,j=1,2}|
       \le C (s/R)^c d(s,R)^2
          \prod_{i=1}^2\|\bar F_i\|_1\prod_{j=1}^2\|\bar L_j\|_1 .
\end{equation}
Indeed separation preserves all four covariances under these
projections. Integrate the minor of $T_{s,R}$ against
$\bar F_1,\bar F_2,\bar L_1,\bar L_2$ on four independent copies
of the respective shells and multiply by $d(s,R)^2$.
The projected norms are at most the original first norms.
The gain from projection matters when a test is a normalized
spin at a receding point.

\begin{proof}[Completion of Theorem~\ref{thm:spinfactor}]
Put $F_1=F$, $L_1=L$ and take the two other tests to be
\[
   F_2=\sigma_0/\sqrt{A_s},\qquad
   L_2=\frac{\sqrt{A_R}}{G(0,z)}\,\sigma_z,\quad |z|\ge2R.
\]
Spin order and \eqref{eq:plusshell}--\eqref{eq:outsideplus}
give $\|\bar F_2\|_\infty+\|\bar L_2\|_\infty\le C$, uniformly
in $z$. Their pairing is
exactly $d(s,R)$. Dividing the determinant by this entry gives
\begin{equation}\label{eq:finitefar}
  \left|\Cov(F,L)-\frac{\E[F\sigma_z]}{G(0,z)}\E[\sigma_0 L]\right|
    \le C(s/R)^c\,d(s,R)\,\E|F|\,\E|L|.
\end{equation}
Let $|z|\to\infty$ to obtain \eqref{eq:spinfactor}.
\end{proof}

\section{Changing the exact observation radius by a thin layer}
\label{sec:thinlayer}

Moment convergence alone would leave open what can be learnt by
observing every boundary spin. We estimate this information
on the lattice, uniformly in the radii. Denote an observed
spin vector by its set of sites and use natural logarithms.
For the exterior $O_R$ above put
\[
    J(s,R)=\mathcal I(Q_s;O_R),\qquad
    P_{s,R}=\frac{d\Pr_{Q_s,O_R}}{d(\Pr_{Q_s}\otimes\Pr_{O_R})}-1 .
\]
Evaluate the kernels on two independent full spin configurations.
By separation this gives the same functions as pulling back the
centred shell kernels of \eqref{eq:composecenter}.

\begin{theorem}[Continuity in both radii]\label{thm:thinlayer}
For every $\lambda>0$ and integers $1\le s\le s'<R'\le R$ with
$R'\ge(1+\lambda)s'$, $s'\le 2s$ and $R\le2R'$,
\begin{align}
 &\|P_{s',R'}-P_{s,R}\|_2^2
                      \asymp_\lambda J(s',R')-J(s,R)\notag\\
 &\qquad\le C_\lambda d(s,R)^2
       \left(\frac{s'-s}{s}+\frac{R-R'}{R}\right).
                                                   \label{eq:thinlayer}
\end{align}
Here $d(s,R)^2=A_R/A_s$ as before, and
$J(s,R)\asymp_\lambda d(s,R)^2$.
\end{theorem}

After any pins, a bound $b$ on absolute log density as in
Corollary~\ref{cor:twoassigned} gives two estimates. Relative
entropy is bounded by squared density difference, so the
information is at most $(e^b-1)^2$. Every channel row contains
a common part of weight $e^{-b}$ with law the second marginal.
For infinite regions use finite partitions and approximation
or add the log densities for the conditional laws.

\subsection{One estimate for faces, edges and corners}

Choose a direction on each coordinate axis and write $e=(1,1,1)$. Let $H$ be an
intersection or a union of half-spaces $\{x_i\le c_i\}$, using
at most one per axis. Put $H_j=H+j e$. For $j\ge0$ this is
the closed $j$-neighbourhood of $H$ in maximum norm. These
choices model a cube or its exterior near a face, edge or corner.
The thresholds may be arbitrary integers.

Fix integers $1\le h\le d$. Suppose the already observed set $A$
satisfies
\[
     H\cap Q_{8d}\subseteq A,\qquad A\cap Q_{8d}\subseteq H_h.
\]
Take a patch $P\subset Q_d\cap(H_h\setminus A)$ and a distant
set $D$ outside $Q_{8d}$. Suppose that for any part of $Q_{6d}$
against $D$ the joint density relative to the product differs from
one by at most $b$ after arbitrary further pins. By
Corollary~\ref{cor:twoassigned} one may always use a constant.
We keep $b$ to exploit greater separation. All information below
is averaged over the conditioning data. Already pinned sites can
be omitted from either set when using the density bounds.

\begin{lemma}[Information in a boundary layer]\label{lem:flatpatch}
Uniformly in the sets above,
\begin{equation}\label{eq:flatpatch}
          \mathcal I(P;D\mid A)\le C b^2 h/d .
\end{equation}
\end{lemma}

\begin{proof}
We induct on $d$ with constant $K$. Fix $0<\alpha<1/32$,
to be chosen independently of $K$. If $h\ge\alpha d/4$,
use $\mathcal I(P;D\mid A)\le b^2$ directly. Otherwise put
$w=\lfloor\alpha d\rfloor$, so $2h\le w\le d/32$.

\paragraph{Completing the observed region.}
Use a lattice box $B=\prod_i[-a_i,a_i]$ with inner boundary
$\partial B$, where $a_i$ is either $3d$ or $4d$. If $c_i$ is
present, choose $a_i$ so that $\big|a_i-|c_i|\big|\ge d/2$.
For $w\le j<2w$ put
\[
     V=(\partial B+j e)\setminus H .
\]
The box $B+j e$ has $Q_d$ in its interior and lies in $Q_{6d}$.
The part of its boundary outside $V$ is already observed.
Thus $P,V,D$ form a Markov chain given $A$.

For each assignment of $A$, write $\pi$ for the law of $V$
and $\pi_i$ for its law given $P=i$ as well. The density of $D$
given $P=i$ relative to its law given just $A$ differs from one by
at most $2b\|\pi_i-\pi\|_{\TV}$. Integrate the centred channel
density against the difference. Its relative entropy is at most
the square of this bound. Since
$2\|\pi_i-\pi\|_{\TV}^2\le\operatorname{Ent}(\pi_i\mid\pi)$,
averaging gives
\begin{equation}\label{eq:remotechannel}
        \mathcal I(P;D\mid A)\le 2b^2\mathcal I(P;V\mid A).
\end{equation}

Put $Z=H\setminus A$, outside $Q_{8d}$. The same Markov chain
holds with $Z$ in place of $D$. By the uniform odds bound the
channel from $V$ to $Z$ given $A$ has a common part of absolute
weight $c>0$. Thus
$\mathcal I(P;Z\mid A)\le(1-c)\mathcal I(P;V\mid A)$.
Indeed reveal the independent Bernoulli choice of the common part
and use data processing on the remaining branch. Expand
$\mathcal I(P;V,Z\mid A)$ in both orders. With
$A_0=(A\cap Q_{8d})\setminus H$ we get
\[
  \mathcal I(P;V\mid A)\le c^{-1}\mathcal I(P;V\mid H,A)
                         \le c^{-1}\mathcal I(P;V\mid H,A_0).
\]
For the second inequality $V$ separates $P$ from the discarded
pins given $H,A_0$, so apply the chain rule again.

\paragraph{A translated part and a narrow strip.}
Split $V$ into
\[
  V_j^+=(\partial B\setminus H)+j e,\qquad
  V_j^-=(\partial B+j e)\cap(H_j\setminus H).
\]
As $P,A_0\subset H_h$, the chain rule gives
\begin{equation}\label{eq:splitcap}
 \mathcal I(P;V\mid H,A_0)
 \le \mathcal I(H_h;V_j^+\mid H)
       +\mathcal I(P;V_j^-\mid H,A_0,V_j^+).
\end{equation}
Write $a(v)=\mathcal I(H;V_v^+)$. Translation invariance gives
$a(j-h)-a(j)$ for the first term. For $v\ge w-h$ up to $2w$
we have $a(v)\le C_\alpha$ by Corollary~\ref{cor:twoassigned},
since $V_v^+$ has diameter at most $8d$ and distance at least
$w/2$ from $H$. Averaging in $j$ leaves at most $h$ positive
terms divided by $w$, at cost $C_\alpha h/d$.

Every site of $V_j^-$ has $c_i<x_i\le c_i+j$ for some $i$.
By the choice of $a_i$ this cannot be the coordinate normal to
a face containing the site. Thus on each face the strip is
covered by $C d/w$ squares of side $O(w)$, even at a corner.
Partition the strip accordingly.

\paragraph{Induction on smaller cubes.}
Partition $P$ into a bounded number of pieces in cubes of radius
$d'=\lfloor d/16\rfloor$ centred in $Q_d$. Here $h\le d'$.
Expand the second term of \eqref{eq:splitcap} first over strip
patches and then over pieces of $P$. For each pair, condition also
on all earlier patches and pieces in these two chain rules.
In the cube of radius $8d'$ about the piece the observed set
still contains $H$ and is contained in $H_h$, since the entire
translated boundary is outside that cube. Moving the origin only changes
the thresholds $c_i$. The strip patch is at distance at least $d$
from the cube. Apply \eqref{eq:conditionalodds} to the strip patch against any
part of the cube of radius $6d'$. By \eqref{eq:patchpowers} we may use
$b'=C(w/d)^{p_-/2}$ in the induction hypothesis, uniformly in
the earlier pins. Take $\alpha$ small enough for this comparison.

Thus the second term costs at most
\[
     C(d/w)\,K(w/d)^{p_-}\,h/d'
                \le C K\alpha^{p_--1} h/d .
\]
The factor $C$ is independent of $\alpha$. Combining with
\eqref{eq:remotechannel} and averaging \eqref{eq:splitcap} gives
\[
       \mathcal I(P;D\mid A)
          \le b^2(h/d)\big(C_\alpha+C K\alpha^{p_--1}\big).
\]
Choose $\alpha$ with $C\alpha^{p_--1}\le1/2$ and then
$K\ge\max(2C_\alpha,4/\alpha)$. This closes the induction.
\end{proof}

\subsection{Moving the boundaries of two cubes}

\begin{proof}[Proof of Theorem~\ref{thm:thinlayer}]
The bounds on log densities in \eqref{eq:conditionalodds}
and its patch version give positive lower and upper bounds
depending only on $\lambda$, with $\|P_{s,R}\|_\infty\le
C_\lambda d(s,R)$. Test this kernel on the spin averages
of $Q_s$ and $Q_R(3Re_1)$. Their covariance is at least
$c A_R$ and their second moments are $O(A_s),O(A_R)$.
Thus $\|P_{s,R}\|_2\ge c d(s,R)$ by Cauchy--Schwarz.
On enlarging the observations the old density is the
conditional mean of the new one under the product law.
Taylor's formula for $x\log x$ about that mean gives the
first comparison of \eqref{eq:thinlayer}. About one it gives
$J(s,R)\asymp_\lambda\|P_{s,R}\|_2^2$.

First enlarge $Q_s$ to $Q_{s'}$ and then $O_R$ to $O_{R'}$.
Use $a=s$ or $R$ for the original radius of the moving boundary,
$h$ for the absolute change and $D$ for the opposite region.
The pair scales are comparable throughout. For $h\ge c_\lambda a$
the size bound for $J$ suffices. Otherwise suppose $h\ge1$ and
put $u=\lfloor c_\lambda a\rfloor\ge h$.

Take $c_\lambda$ small enough that $8u+h<a/2$ and that the cube
of radius $8u$ about any added site misses $D$ by at least
$c'_\lambda R$. Partition the added layer into $O_\lambda(1)$
patches in cubes of radius $u$ centred at added sites. A grid of
side $u$ suffices. For each patch carry out the following two
comparisons.
\begin{enumerate}
\item In each coordinate only the nearer of the two faces can
enter the cube of radius $8u$. For $Q_s$ orient the axes outward
towards those faces. The old region agrees locally with the
intersection $H$ of the three bounding half-spaces. For $O_R$
orient them inward and take their union, with the old boundary
sites included. In both cases the enlarged region agrees with
$H_h$. The observations in the chain rule, including all earlier
patches, therefore satisfy the hypotheses of Lemma~\ref{lem:flatpatch}.
\item For any part of the concentric cube of radius $6u$ against
$D$, even given the earlier pins, use
\begin{equation}\label{eq:facecost}
                   b=C_\lambda d(s,R).
\end{equation}
Indeed at large $R/s$ one set lies in $Q_{Cs}$ and the other
outside $Q_{cR}$, so apply the first line of
\eqref{eq:conditionalodds}. At bounded ratios use the separation
just obtained and $d(s,R)\asymp_\lambda 1$.
\end{enumerate}
By the lemma each contribution is at most
$C_\lambda d(s,R)^2 h/a$. Sum over the patches at both ends.
\end{proof}

\section{The scaling limit of the complete spin kernel}
\label{sec:kernellimit}

Consider a bulk subsequence $X_n\Rightarrow\Phi$ with
law $P$, where $n$ can tend to infinity through real
values. For a bounded or unbounded open set $U$ write
$\mathcal F(U)$ for the completed sigma field generated
by the smooth compact tests there. Put
\[
   \mathcal A_a=\mathcal F(\{|x|<a\}),\qquad
   \mathcal B_b=\mathcal F(\{|x|>b\})
\]
in the maximum norm. Denote the germ $\mathcal G_{\partial Q_a}$
from Theorem~\ref{thm:collarmarkov} by $\mathcal H_a$.
For $0<a<b$ let $P_{a,b}^{\rm lim}$
be the joint density on these sigma fields relative
to the product, minus one. The density exists and is
bounded above and away from zero before centring.
Indeed the lattice estimates at fixed positive separation
pass to bounded continuous tests on each side, then to
the generated sigma fields. We use independent copies
for norms of all kernels.

\begin{theorem}[Strong convergence across a gap]\label{thm:kernellimit}
Suppose $r_n/n\to a$, $R_n/n\to b$, $0<a<b$.
Let $D$ be any finite sum of products of bounded continuous
cylinders in the respective open regions. For two independent
copies,
\begin{equation}\label{eq:kernelapprox}
 \lim_n\|P_{r_n,R_n}-D(X_n,X_n')\|_2
                  =\|P_{a,b}^{\rm lim}-D(\Phi,\Phi')\|_2.
\end{equation}
In particular the squared norms converge. The limiting kernel
is measurable on arbitrarily thin open collars on either side of
each boundary. These assertions hold also for cubes centred at
lattice sites $x_n$ with $x_n/n\to x$ and limiting centre $x$.
\end{theorem}

\begin{proof}
The lower bound on the limiting norm follows by testing
against finite sums of bounded continuous product cylinders,
which are dense in the limiting product space. Each cylinder
uses only its own lattice region for all large $n$.

For the upper bound take small $\delta>0$. Use a finite
reading in each of the collars
\[
             a-2\delta<|x|<a-\delta,\qquad
             b+\delta<|x|<b+2\delta,
\]
at error $\epsilon$ in Lemma~\ref{lem:finitecollar}, with
independent noises. Denote the centred kernel of their
joint law by $P^W_n$. For tests $F,L$ on the smaller regions
with radii $s=\lfloor(a-3\delta)n\rfloor$ and
$R=\lceil(b+3\delta)n\rceil$, respectively, write $F_*,L_*$
for the averaged predictions from their own readings. By
\eqref{eq:averagereading}, first for $F,L$, then for $L,F_*$,
\[
 |\operatorname{Cov}(F,L)-\operatorname{Cov}(F_*,L_*)|
                   \le 2\epsilon\,\E|F|\E|L|.
\]
The last covariance is the integral of $P^W_n$ times
$F L$ on two independent spin and noise copies, using the
first reading on the first copy and the second on the
second copy. Indeed the two conditional means given those
readings pair by their joint law. Thus $P_{s,R}$ is within
$2\epsilon$ in supremum norm of the projection of $P^W_n$
onto the two smaller spin regions in the product space.
Test on rectangles to see this. By \eqref{eq:thinlayer},
\begin{equation}\label{eq:collarHS}
 \|P_{r_n,R_n}\|_2
    \le C_{a,b}\sqrt{\delta}+2\epsilon+\|P^W_n\|_2 .
\end{equation}

The last norm converges. Indeed the joint and marginal bin
probabilities converge by convergence of the box integrals
and Gaussian smoothing, with positive limiting marginals.
Approximating a box by a smooth test costs at most a constant
times its $L^2$ error by the pair row bound. The limit is at
most the norm of the limiting spin kernel projected onto the
two open collars, by independence of the noises. In
\eqref{eq:collarHS} send $\epsilon$ to zero, then $\delta$.
This proves norm convergence. It also forces projection onto
any fixed pair of open collars just inside $a$ and outside
$b$ to preserve the full limiting norm, by choosing $\delta$
so the readings lie in those collars. This gives measurability.

Expansion of the square gives \eqref{eq:kernelapprox} by
joint and independent cylinder convergence. For moving centres
translate the lattice first. The translated tests converge in
the smooth compact topology, hence also in mean square by
the uniform pair bounds.

For nested pairs the squared norm of the kernel difference is
the difference of squared norms. Thus \eqref{eq:thinlayer}
passes to the limit with $d^2$ replaced up to constants by
$k(b)/k(a)$ by \eqref{eq:continuumcomparison}. For the other
side of the boundary at $a$ take $a'\downarrow a$ and an
inner collar at $a'$ strictly between $a,a'$. At $b$ take
$b'\uparrow b$ and an outer collar. Closedness in $L^2$ gives
measurability for all four choices.
\end{proof}

\section{Central and remote spin coefficients on the same field}
\label{sec:spintangent}

Write $\mathcal A_s^0,\mathcal B_s^0$ for the lattice
observations $Q_s,O_s$, respectively. For integer $s\ge1$
put
\begin{equation}\label{eq:twospinvariables}
 W_s=\lim_{|z|\to\infty}\frac{\E[\sigma_z\mid\mathcal A_s^0]}{G(0,z)},
 \qquad
 V_s=\E[\sigma_0\mid\mathcal B_s^0].
\end{equation}
With $b_n=n^3/s_n$ from \eqref{eq:field} and $k$ the radial
pair of $P$, point convergence and \eqref{eq:continuumcomparison}
give $b_n^2 A_{\lfloor an\rfloor}\asymp k(a)$ for each $a>0$,
with absolute constants for large $n$ along the subsequence.

\begin{theorem}[The two factors on the limiting field]\label{thm:spintangent}
On every critical spin subsequence
$X_n\Rightarrow\Phi\sim P$, for $s/n\to a>0$,
\begin{equation}\label{eq:strongspin}
                  W_s/b_n\longrightarrow W_{P,a},
 \qquad           b_n V_s\longrightarrow V_{P,a}
\end{equation}
strongly in every finite $L^p$. Here and below this
means approximation as in \eqref{eq:kernelapprox},
with a single copy and cylinders in the corresponding
open region. Both odd limits are measurable on
$\mathcal H_a$. For $0<a\le b$,
\begin{align}
  \E[W_{P,b}\mid\mathcal A_a]&=W_{P,a},&
  \E[V_{P,a}\mid\mathcal B_b]&=V_{P,b},&
  \E[W_{P,b}V_{P,a}]&=1 .                           \label{eq:spinpairing}
\end{align}
Their second and supremum norms are comparable to
$k(a)^{-1/2}$ and $k(a)^{1/2}$ respectively.
For $b\ge C_0a$ the full kernel satisfies
\begin{equation}\label{eq:spinouter}
 \|P_{a,b}^{\rm lim}-W_{P,a}\otimes V_{P,b}\|_\infty
                  \le C(a/b)^c\sqrt{k(b)/k(a)}.
\end{equation}
The same conclusions hold on the lattice with
$k$ replaced by $A$, and with the unscaled variables
in \eqref{eq:twospinvariables}.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:spinfactor} to normalized assignment
indicators. The inner space is finite, giving existence of
$W_s$, $b(F)=\E[FW_s]$ and $\|W_s\|_\infty\le C/\sqrt{A_s}$.
Duality on the exterior gives \eqref{eq:spinouter} on the
lattice, and \eqref{eq:spinwindows} gives
$\|V_s\|_\infty\le C\sqrt{A_s}$. Both predictions are increasing
by association with fixed spins and live on their own shells
by separation. The two projections in \eqref{eq:spinpairing}
follow by conditioning. For $t\ge s$, $W_t$ lies on $O_s$, so
$\E[W_t V_s]=\E[W_t\sigma_0]=1$. At $t=s$ this gives the lower bounds.

We give intrinsic formulas for the limits. Fix a
smooth nonnegative unit-integral function $f$ in
$2<|x|<4$ and a similar $\rho$ in $|x|<1$.
Use $f_L(x)=L^{-3} f(x/L)$ and
$\rho_\delta(x)=\delta^{-3}\rho(x/\delta)$.
Then
\begin{equation}\label{eq:spinformulas}
 W_{P,a}=\lim_{L\to\infty}
 \frac{\E[\Phi(f_L)\mid\mathcal A_a]}
      {\int k(|x|_2) f_L(x)\,dx},
 \qquad
 V_{P,a}=\lim_{\delta\downarrow0}
          \E[\Phi(\rho_\delta)\mid\mathcal B_a].
\end{equation}
Both limits are in supremum norm and independent
of the stated choices.

For fixed $L\gg a$ divide $\E[X_n(f_L)\mid\mathcal A_s^0]$
by $b_n\E[\sigma_0 X_n(f_L)]$. This denominator tends to that
in \eqref{eq:spinformulas} and is comparable to $k(L)$.
Since $\|X_n(f_L)\|_2\le C_f\sqrt{k(L)}$ for large $n$,
\eqref{eq:spinfactor} puts the ratio within
$C_f(a/L)^c/\sqrt{k(a)}$ of $W_s/b_n$ in supremum.
For $\delta\ll a$ divide $X_n(\rho_\delta)$ by the Riemann
sum $n^{-3}\sum_x\rho_\delta(x/n)$. This has coefficient
$b_n$ by the gradient estimate for $G$, and second norm
$O_\rho(\sqrt{k(\delta)})$. Its exterior projection is within
$C_\rho(\delta/a)^c\sqrt{k(a)}$ of $b_n V_s$ in supremum.

At fixed $L,\delta$ both projections converge strongly in
second mean by Theorem~\ref{thm:kernellimit}. Indeed a finite
product approximation has converging coefficients after
integration over the test copy, by uniform integrability.
Cauchy--Schwarz bounds the projection error by the kernel
error in $L^2$ times the test norm in $L^2$. The limits lie on $\mathcal H_a$
by collar measurability. The supremum error bounds between any
two choices pass in law. Completeness gives \eqref{eq:spinformulas}
and \eqref{eq:strongspin}, using uniform boundedness to interpolate.

Approximate simultaneously on one copy to pass
\eqref{eq:spinpairing}, testing the projections against cylinders
in their open regions. This also gives the identity at equal
radii. On two independent copies pass the lattice supremum
bound in law to obtain \eqref{eq:spinouter}.
\end{proof}

\paragraph{Exterior tests at different radii.}
The two columns of the minor in \eqref{eq:testminor} can have
very different sizes. In a limiting law take $F_1,F_2$ on
$\mathcal A_a$ and $H_j$ on $\mathcal B_{b_j}$, all integrable,
with $b_*=\min(b_1,b_2)\ge C_0a$. Write $M_{ij}=\Cov(F_i,H_j)$
and $d_j=\sqrt{k(b_j)/k(a)}$. Then
\begin{equation}\label{eq:mixedminor}
 |M_{ij}|\le C d_j\|F_i\|_1\|H_j\|_1,\qquad
 |\det M|\le C(a/b_*)^\zeta d_1d_2
                       \prod_{i=1}^2\|F_i\|_1\|H_i\|_1 .
\end{equation}
Indeed by \eqref{eq:spinouter} replacing $M_{ij}$ by
$\E[F_i W_{P,a}]\E[V_{P,b_j}H_j]$ costs at most
$C(a/b_j)^\zeta d_j\|F_i\|_1\|H_j\|_1$ for $0<\zeta<\min(c,1)$.
These leading entries obey the first bound and have determinant
zero. Each surviving product carries both $d_1d_2$ and the gain
$(a/b_*)^\zeta$. In \eqref{eq:smalltrace} and \eqref{eq:gridshellerror}
the second column will come from the reference pair.

%% file: 17-transfer.tex
\chapter{Locality of the transfer matrix logarithm}\label{ch:transfer}
\begin{chapterguide}
Compare the commutator estimate of Theorem~\ref{thm:operator} with the
change of evolution under removal of bonds in \eqref{eq:timecut}.
Lemma~\ref{lem:criticalinterval} puts the critical coupling in the range
for the contraction.
\par\smallskip
\road{sec:generator}{The infinitesimal time translation on the mesh}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:additive}{The interval containing the critical coupling}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:operator}{Locality in operator norm}.
\end{chapterguide}

\section{The infinitesimal time translation on the mesh}
\label{sec:generator}
A unit of lattice time is implemented by the positive
transfer matrix $T$. For evolution in real time we need
locality of $H=-\log T$. We need this twice, to compare the
measurements on different time slices and to construct the
lattice current for an infinitesimal translation.
All norms on matrices in this chapter are operator norms.
Work first on the time cylinder with finite free transverse
square $\Lambda$, and use lattice units. The spatial coordinates
are $y=(y_1,y_2)$. Use a diagonal operator $Z_x$ with entries
$\sigma_x$ for $x\in\Lambda$, and $X_x$ for the spin flip matrix
on that site. With $\tanh\gamma=e^{-2\beta_c}$
we have
\begin{equation}
 T=c_\Lambda\, U V U,\qquad
 U=\exp\left(\tfrac{\beta_c}{2}\sum_{x\sim y}Z_xZ_y\right),
 \qquad V=\exp\left(\gamma\sum_x X_x\right).
 \label{eq:UV}
\end{equation}
The sum counts each transverse bond once. Choose the scalar so
the largest eigenvalue is one. The matrix is positive definite
and its normalized positive top vector is $\Omega$. These facts
follow by multiplying the on-site $2\times 2$ matrices and
summing a cylinder one layer at a time. Denote the vector state
by $\omega$. Width limits below always take $\Lambda\uparrow\Z^2$
first. We use only fixed finite supports in this passage, but
several bounds will be uniform over those supports.

\begin{lemma}[A local input to complex time]\label{lem:oneunit}
Put $\alpha_z(A)=T^{-z}AT^z$. For a matrix $A$
on one site, $\alpha_{\pm k}(A)$ is supported at transverse
graph distance at most $k+1$ from that site, and at most $k$
if $A$ is diagonal, for integer $k\ge1$.
Uniformly in the cylinder,
\begin{equation}
       \sup_{|\operatorname{Re} z|\le k}\|\alpha_z(A)\|
                      \le e^{C k^3}\|A\|.
 \label{eq:strip}
\end{equation}
The same estimate holds for an operator on a fixed finite
patch with a patch-dependent constant and distance from the
patch. In particular $\|[H,A]\|\le C\|A\|$ for a single site.
\end{lemma}
\begin{proof}
In each diagonal conjugation only bonds incident to the current
support enter, by commutativity. There is one initial half step
of this kind, then $k-1$ full ones, then a final half step.
For a general off-diagonal matrix these are $k+1$ possible
expansions of the support, and for a diagonal matrix the first
does nothing. Thus the sharp count $k$ holds for diagonal $A$.
For a general matrix use $k+1$ throughout. Each conjugation
costs at most $\exp(C(k+1)^2)$ by counting gates meeting the
enlarged support. Imaginary powers are unitary. Apply the
three-lines bound to scalar matrix elements and use a Cauchy
circle about zero.
\end{proof}

\section{The interval containing the critical coupling}
\label{sec:additive}

The locality proof will require a contraction with a small
margin. We bound $\beta_c$ by a lattice Green function and
estimate it using a recursion for three-dimensional walks.
\begin{lemma}[A bound from the transfer sum rule]\label{lem:criticalinterval}
For the nearest-neighbour cubic model,
\[
 \frac94\le e^{4\beta_c}\le 1+6 I < \frac{63}{25},
 \qquad I=\int_{[-\pi,\pi]^3}\frac{1}{E(k)}
                 \frac{\dd^3 k}{(2\pi)^3},\qquad
 E(k)=2\sum_{\nu=1}^3(1-\cos k_\nu).
\]
\end{lemma}
\begin{proof}
The lower bound follows from the elementary path bound on
the susceptibility for $5\tanh\beta<1$. Delete a simple
source path in the high-temperature expansion and bound the
remaining even sum by the partition sum. There are at most
$6\cdot5^{n-1}$ choices of a path of length $n\ge1$.
The bound is uniform up to any fixed $5\tanh\beta<1$, so
the divergence of critical susceptibility in \eqref{eq:tracegrowth}
gives the lower endpoint.

Set $\beta=\beta_c$. On the periodic cube of side $N\ge3$
write $S(q)=\sum_x e^{\mathrm i q\cdot x}\langle\sigma_0\sigma_x\rangle_N$
and let $g$ be the nearest-neighbour pair. We claim that
\begin{equation}\label{eq:transfersum}
       E(q)S(q)\le M,\qquad M=2(\coth(2\beta)-g) .
\end{equation}
We use a sum rule in one direction at a time. For time momentum
$k$ and transverse momentum $p$ put
$\ell=2(1-\cos k)$ and $Z(f)=\sum_i f_i Z_i$ with
$f_i=N^{-1}e^{\mathrm i p\cdot i}$ on a transverse slice.
Use \eqref{eq:UV} with periodic transverse bonds, and put
$\omega_N(A)=\operatorname{Tr}(T^N A)/\operatorname{Tr}(T^N)$.
Then
\[
 S(k,p)=\sum_{t=0}^{N-1}e^{\mathrm i kt}
       \frac{\operatorname{Tr}(T^{N-t}Z(f)^* T^t Z(f))}
            {\operatorname{Tr}(T^N)} .
\]
Indeed the trace closes the cylinder and the sum over the
initial site averages its translates.

In a real eigenbasis of $T$ the matrix $Z(f)$ is symmetric.
For each pair of basis vectors with eigenvalues $a>b$ set $h=b/a$.
The two orders give geometric sums with combined numerator
\[
 (a^N-b^N)|Z(f)_{ab}|^2
   \left(\frac1{1-he^{\mathrm i k}}-\frac1{1-h^{-1}e^{\mathrm i k}}\right)
   =(a^N-b^N)|Z(f)_{ab}|^2
           \frac{h^{-1}-h}{\ell+h+h^{-1}-2}.
\]
Equal eigenvalues contribute only at $k=0$, with nonnegative
weight. Thus apart from that term $S(k,p)$ is a sum
$F(\ell)=\sum_\nu m_\nu/(\ell+u_\nu)$ with $u_\nu>0$, $m_\nu\ge0$.
Including the factor $1/\operatorname{Tr}(T^N)$ in $m_\nu$ gives
\[
 \sum_\nu m_\nu
  =\omega_N([T Z(f)^*T^{-1},Z(f)])
  =2(\coth(2\beta)-g)=M .
\]
For the first equality pair the same eigenvalues. For the second,
$[T Z_i T^{-1},Z_j]=0$ for $i\ne j$ since $U$ commutes with
the spins and $V$ is a product. For $i=j$ multiply the commutator
on the right by $T$. In $V_i=\exp(\gamma X_i)$ one has
\[
 V_i Z_i V_i^{-1} Z_i V_i-Z_i V_i Z_i
             =\frac2{\sinh(2\beta)}X_i V_i .
\]
The change $V_i\mapsto X_i V_i$ multiplies a time bond between
successive spins $s_i,t_i$ by $e^{-2\beta s_i t_i}$. Average this
factor and use $\sum_i |f_i|^2=1$.

Cauchy--Schwarz gives $(1/F)'\ge 1/M$. The extra term at
$k=0$ only decreases the initial reciprocal. Thus
$1/S(k,p)\ge 1/S(0,p)+\ell/M$. Apply this in each of the
three directions starting at the origin to get \eqref{eq:transfersum}.
Taking normalized sums of $S$ and $ES$ gives
\[
  1\le \frac{S(0)}{N^3}+\frac{M}{N^3}\sum_{q\ne0}\frac1{E(q)},
       \qquad 6(1-g)\le M.
\]
The second inequality gives $M\le3(\coth(2\beta)-1)=6/(e^{4\beta}-1)$.
In the first, $S(0)/N^3$ is the second moment of the average spin.
Write this average as the mean over translates of the average
on a fixed $Q_L$, and apply Jensen. Each local limit as $N\to\infty$
satisfies the Gibbs equations, hence is the critical state by
\sect{sec:prediction}. Thus $\limsup_N S(0)/N^3\le\chi_{2L}/|Q_L|$,
which vanishes as $L\to\infty$ by \eqref{eq:slide}. The normalized
sum of $1/E$ tends to $I$, since $E(q)\ge c |q|^2$ on the fundamental
cube and the sum within radius $\delta$ costs $O(\delta)$ by shells.
This proves the upper bound by $1+6I$.

\smallskip
\noindent\emph{The return probabilities.}
Write $\phi(k)=\tfrac13\sum_i\cos k_i$. Translating $k$ by
$(\pi,\pi,\pi)$ changes the sign of $\phi$. Symmetrizing
$(1-\phi)^{-1}$ and summing positive terms gives
\begin{equation}\label{eq:walksum}
  6I=\sum_{n\ge0}p_n,\qquad
  p_n=\int\phi^{2n}=\frac{\binom{2n}n}{36^n}u_n,\qquad
  u_n=\sum_{j=0}^n F_n(j),\quad F_n(j)=\binom nj^2\binom{2j}j.
\end{equation}
Indeed $p_n$ is the return probability at time $2n$. Choose
the $n$ positive steps. In each direction the number of
negative steps must equal the positive count, giving a sum
of squared trinomial coefficients. Grouping the first two
positive counts by their sum $j$ gives $u_n$.

For $n\ge2$,
\[
          n^2 u_n=(10n^2-10n+3)u_{n-1}-9(n-1)^2u_{n-2}.
\]
To check this, put $B_n(j)=j^3(3j-4n)F_n(j)$, extending the
binomial coefficients by zero outside their range. The
left minus right summand multiplied by $n^2$ is exactly
$B_n(j+1)-B_n(j)$, by cancellation of factorials. Set
$r_n=(4n+1)/(4n+5)$. Since $(u_0,u_1,u_2)=(1,3,15)$,
$u_2/(9u_1)=r_1$. Induction gives $u_{n+1}/(9u_n)\le r_n$
for $n\ge1$. Indeed for $n\ge2$ the recursion bounds the
ratio by
\[
 \frac{10n^2+10n+3-n^2/r_{n-1}}{9(n+1)^2}
     =r_n-\frac{2}{(n+1)^2(4n+5)(4n-3)}.
\]
Consequently $p_{n+1}/p_n\le r_n(2n+1)/(2n+2)$. With
$t_n=2n+1+1/(6n)$ we have
\[
  t_n-1-r_n\frac{2n+1}{2n+2}t_{n+1}
     =\frac{2+10/n-3/(n+1)}{12(n+1)(4n+5)}>0 .
\]
Sum $p_n\le t_n p_n-t_{n+1}p_{n+1}$ starting at $n=2$.
This gives the required bound
\begin{equation}\label{eq:walkbound}
         6I\le 1+\frac16+\frac{61}{12}\frac5{72}
             =\frac{1313}{864}<\frac{38}{25}.
\end{equation}
\end{proof}

\section{Locality in operator norm}
\label{sec:operator}
Use any finite subset $\Lambda$ of the transverse square
lattice, and allow separate strengths $0\le J_e\le\beta$
on all its nearest-neighbour edges, including zero. Use
$9/4\le e^{4\beta}\le63/25$, $\tanh\gamma=e^{-2\beta}$ and
\begin{align}
 U&=\exp\left(\tfrac12\sum_e J_e W_e\right),&
 W_{\{i,j\}}&=Z_i Z_j,\notag\\
 V&=\exp\left(\gamma\sum_i X_i\right),&
 T&=U V U,\qquad H=-\log T .                              \label{eq:inhom}
\end{align}
We omit the scalar normalization in \eqref{eq:UV}. It adds
only a scalar to $H$. Use ambient graph distance. Write
$\alpha(t)L=\alpha_{-\mathrm i t}(L)=T^{\mathrm i t}L T^{-\mathrm i t}$ for real $t$.
The gate count of Lemma~\ref{lem:oneunit} applies unchanged
to these couplings.

\begin{theorem}[Uniform locality]\label{thm:operator}
For any $B$ of norm at most one supported on $D\subset\Lambda$,
any $L$ of norm one supported on one site or one bond and
$r=\dist(\supp L,D)$, one has
\begin{equation}\label{eq:commHS}
                 \|[\alpha(t)L,B]\|\le C e^{\pi|t|-c r}.
\end{equation}
Here and in \eqref{eq:HSlocal} and \eqref{eq:timecut} we can take
\[
        c=1/8,\qquad\text{or any }0<c<\kappa=\operatorname{arcosh}(125/124).
\]
The constants depend on $c$ and are uniform in the size of $D$ and the layer.
\end{theorem}

\begin{theorem}[An additive logarithm]\label{thm:additive}
Write $D_e(J)=\partial_{J_e}H$. These matrices
are self-adjoint, traceless and uniformly bounded in operator
norm. For a finite set $S\subset\Lambda$ containing all sites
within distance $r$ of $e$, compute $D_e^S$ with just the
interactions and sites in $S$, extending by the identity on
the other factors. Then
\begin{equation}
          \|D_e(J)-D_e^S(J|_S)\|\le C e^{-c r}
 \label{eq:HSlocal}
\end{equation}
with constants independent of both sets and all these
strengths. In particular one has the exact sum
\begin{equation}
 H=-\gamma\sum_i X_i+\sum_e h_e,\qquad
             h_e=J_e\int_0^1 D_e(uJ)\dd u .                 \label{eq:sumH}
\end{equation}
Each term has a limit in operator norm under exhaustion.
For each fixed local matrix the commutator with the sum
converges absolutely in this norm.
\end{theorem}
\subsection{An identity for the off-diagonal part}

Write $\mathcal U,\mathcal V,\mathcal T$ for conjugation by
$U,V,T$ respectively, so that $\mathcal T=\mathcal U
\mathcal V\mathcal U$. At a chosen site $i$ use
$E_i$ for normalized partial trace followed by adjoining
the identity at $i$, and put
\[
   O_i M=(M-Z_i M Z_i)/2,\qquad
   h=\sum_{j\sim i}J_{ij} Z_j.
\]
Thus $O_i$ retains the off-diagonal blocks in the $Z_i$ basis,
and $\|O_i M\|=\|[Z_i,M]\|/2$. Define a map with diagonal
output by
\begin{equation}
    G_i M=\tfrac12
    \begin{pmatrix}
    -\sinh(\operatorname{ad}h) M_{--}&0\\
    0&\sinh(\operatorname{ad}h) M_{++}
    \end{pmatrix}.
 \label{eq:Gi}
\end{equation}
Here $\operatorname{ad}h$ acts on the other sites by
commutation. The sign in the upper block will be useful in
checking the transform.

\begin{lemma}[Two resolvents]\label{lem:twores}
Suppose $B$ has support at distance at least two
from $i$. For $p>0$ put
$\mathcal R_p=(p\mathcal T-1)(p\mathcal T+1)^{-1}$. Then
\begin{equation}
      O_i\mathcal R_p B
          = O_i\mathcal R_p G_i \mathcal R_p B.
 \label{eq:twores}
\end{equation}
\end{lemma}
\begin{proof}
Write $E_\pm=\mathcal U^{\pm1}E_i\mathcal U^{\mp1}$.
Since $E_i$ commutes with $\mathcal V$, we have
$E_+\mathcal T=\mathcal T E_-$. Also $E_\pm B=B$ since
$\mathcal U^{\mp1}B$ omits site $i$. For $F=\mathcal R_p B$
apply $E_+$ to $B+F=p\mathcal T(B-F)$ to obtain
\[
      B+E_+ F=p\mathcal T(B-E_- F).
\]
Subtract and solve for $F$ to get
\[
   F=\tfrac12(E_++E_-)F+\mathcal R_p\,\tfrac12(E_--E_+)F .
\]
Both maps $E_\pm$ have diagonal output. In the upper and
lower blocks, the part of $\mathcal U$ incident to $i$ acts
by $e^{\pm\operatorname{ad}h/2}$ respectively. All other
factors cancel. Thus
\[
 E_+M=\tfrac12\operatorname{diag}
  \big(M_{++}+e^{\operatorname{ad}h}M_{--},
       M_{--}+e^{-\operatorname{ad}h}M_{++}\big)
\]
and $E_-$ changes $h$ to $-h$. Hence $(E_--E_+)/2=G_i$.
Apply $O_i$ to finish.
\end{proof}

To use this formula in operator norm we need the cost of
producing an off-diagonal block from a diagonal one.

\begin{lemma}[Rotation of the spin subspaces]\label{lem:offturn}
For $O_i A=0$ and real $t$,
\[
   \|O_i\alpha(t) A\|
    \le \sin\big(\min(2\gamma |t|,\pi/2)\big)\,\|A\|.
\]
\end{lemma}
\begin{proof}
Conjugation by $Z_i$ changes the sign of $\gamma$ at one
site of $V$ and commutes with $U$. Hence
$e^{-2\gamma}T\le Z_i T Z_i\le e^{2\gamma}T$. Taking logs
gives $\|H-Z_i H Z_i\|\le 2\gamma$. Monotonicity of the
logarithm here follows by integrating the order reversal of
$(T+x)^{-1}$ for $x>0$. In particular
$\|Z_i-\alpha(-t)Z_i\|\le 2\sin(\min(\gamma |t|,\pi/2))$.
Indeed the two unitaries $e^{\mathrm i tH}$ and
$e^{\mathrm i t Z_i H Z_i}$ have relative path speed at most
$2\gamma$. Apply their relative unitary to any unit vector
and bound the chord by the shorter spherical length estimate
in the real Hilbert space.

For $2\gamma |t|\le\pi/2$ put $W=Z_i\alpha(-t) Z_i$.
Its eigenvalues lie on the unit arc of angles at most
$2\gamma |t|$ in absolute value by the preceding chord
bound. Thus
$\|W-\cos(2\gamma t)\1\|\le\sin(2\gamma |t|)$.
Since $A$ commutes with $Z_i$,
$2\|O_i\alpha(t)A\|=\|[W,A]\|$. Subtract the scalar
before estimating this commutator. For later times use the
contractivity of $O_i$.
\end{proof}

\subsection{The contraction}

\begin{proof}[Proof of Theorem~\ref{thm:operator}]
Take a matrix $B$ of norm at most one supported on $D$.
For $\dist(i,D)\ge1$ put
\[
           b_i=\sup_{t\in\R} |w(t)|\,\|O_i\alpha(-t)B\|,
            \qquad w(t)=1/\sinh(\pi t).
\]
These numbers are uniformly bounded by
$\|[H,Z_i]\|\le2\gamma$ and the zero commutator at time
zero, taking continuous limits there. For $\dist(i,D)\ge2$,
Fourier inversion of \eqref{eq:twores} gives
\begin{align}
 \mathrm i w(t) O_i \alpha(-t)B
    &=\int_\R \mathrm i w(u)\,
          O_i \alpha(-u)\big(G_i L(t-u)\big)\dd u,
       &L(v)&=\mathrm i w(v)\alpha(-v)B .
 \label{eq:offconvolution}
\end{align}
Use the Fourier convention $e^{-\mathrm i k t}$. In principal
value,
\[
 \int_\R\frac{\mathrm i e^{-\mathrm i k t}}{\sinh(\pi t)}\,\dd t
  = 4k \sum_{m\ge1,\ m\ {\rm odd}}\frac1{k^2+m^2\pi^2}
  = \tanh(k/2).
\]
For the series expand on $t>0$ after combining the two half-lines.
For the sum subtract the even terms from the full sum, using
the Fourier series of $\cosh(k(t-1/2))$ on $[0,1]$ at zero
with $k$ and $2k$. Consequently the transform of
$\mathrm i w(t)\alpha(-t)$ acts on entry $(a,b)$ of a transfer
eigenbasis by $\tanh((k+\log T_a-\log T_b)/2)$,
that is, by $\mathcal R_{e^k}$. Since $G_i B=0$, $G_i L$ is
smooth and rapidly decreasing in finite volume. Since $G_i$
has diagonal output, Lemma~\ref{lem:offturn} makes the
last integral absolutely convergent. This also justifies
the inversion pointwise, including at zero by continuity.

Set $H_*=4\beta$. By the series for $\sinh$, since
$\|\operatorname{ad}h\|\le 2H_*$,
\[
  \|G_i L(v)\|
   \le \frac{\sinh(2H_*)}{4H_*}
             \sum_{j\sim i} J_{ij}\|[Z_j,L(v)]\|
   \le \frac{\sinh(8\beta)}{2}\,\frac14\sum_{j\sim i} b_j.
\]
The diagonal block norm is the larger of the two individual
norms, so no dimension factor enters. With $a=2\gamma$,
\begin{equation}
     b_i\le q\,\frac14\sum_{j\sim i} b_j,\qquad
     q=\frac{\sinh(8\beta)}2
       \int_\R\frac{\sin(\min(a|t|,\pi/2))}{|\sinh(\pi t)|}\dd t .
 \label{eq:opcontract}
\end{equation}
Missing neighbours contribute zero.

\paragraph{The numerical margin.}
Write $\mathcal I(a)$ for the integral in \eqref{eq:opcontract}. It is
increasing and concave on $a\ge0$, with $\mathcal I(0)=0$. Thus $\mathcal I(a)/a$
increases as $\beta$ increases. So does $a\sinh(8\beta)$, since
$a=2\operatorname{arctanh}(e^{-2\beta})$ gives
\[
     -a'/a\le 2/(1-e^{-4\beta})\le18/5<8 .
\]
We need only bound $q$ at $x=e^{4\beta}=63/25$.

Replacing the clipped sine by $\sin(a|t|)$ gives
$\tanh(a/2)=x^{-1/2}<63/100$ by the transform of $w$.
The correction is
\[
    4\sum_{m\ge1,\ m\ {\rm odd}}
          \frac{a^2 e^{-m\pi^2/(2a)}}{m\pi((m\pi)^2+a^2)} .
\]
Indeed translate $t>\pi/(2a)$ by $\pi/(2a)$ to obtain $1-\cos(at)$
and expand $1/\sinh$ in odd powers of the exponential.
Put $A=3/2$ and $P=25/8<\pi$. We have
$a<\log(163/37)<A$ and $P^2/(2A)>3+1/4$, so
$e^{-\pi^2/(2a)}<1/25$. For these comparisons use the Taylor
sums for $e^{3/2}$ and $e^3$ through degrees five and eight
and $e^{1/4}>5/4$. Bounding the rational factor at $m=1$
and summing over the odd $m$ bounds the correction by
$4A^2\cdot25/(P(P^2+A^2)\cdot624)<1/100$. Hence
\begin{equation}\label{eq:opmargin}
     q<\frac{x^2-x^{-2}}4\left(\frac{63}{100}+\frac1{100}\right)
           <\frac{31}{20}\frac{64}{100}=\frac{124}{125}.
\end{equation}

\paragraph{Decay in space.}
We have $\kappa>1/8$, since $\cosh(1/8)\le128/127$ by the
power series. For $r=\dist(i,D)\ge2$ compare $b_j$
in the diamond $|j-i|_1\le r-1$ with a constant times
\begin{equation}\label{eq:diamond}
        F_j=\sum_{\epsilon\in\{-1,1\}^2}
               e^{\kappa(\epsilon\cdot(j-i)-r+1)} .
\end{equation}
This is at least one on the boundary. Its four-neighbour
average is $\cosh(\kappa) F_j$, so \eqref{eq:opcontract}
precludes a positive interior maximum of $b_j-C F_j$.
Use zero on missing sites. Thus $b_i\le C e^{-\kappa r}$.
Conjugating the commutator back to $Z_i$ gives
\[
              \|[\alpha(t)Z_i,B]\|\le C e^{\pi|t|-\kappa r} .
\]

\paragraph{Passing to a strip.}
For any fixed local matrix of norm one, write
$\alpha(z)L=T^{\mathrm i z}L T^{-\mathrm i z}$. Its norm
is bounded on every fixed horizontal strip by Lemma~\ref{lem:oneunit}.
If a commutator or a difference of two such evolutions has
real-axis bound $C e^{\pi|t|-c_1 r}$, then on $|\operatorname{Im}z|\le m$
it has bound
\begin{equation}\label{eq:localstrip}
                    C_{m,c} e^{\pi|\operatorname{Re}z|-c r}
                          \qquad (0<c<c_1).
\end{equation}
Apply the three-lines theorem with the factor $e^{-(z-t)^2}$ between
the real line and height $\pm k$, where $c_1(1-m/k)>c$.
Evaluate at real part $t$. The same bound holds for any fixed
derivative by a Cauchy circle in a slightly wider strip.

Apply this to $Z_i$ at times $t\pm\mathrm i$. The identity
\[
        T Z_i T^{-1}-T^{-1} Z_i T
                =-2\sinh(2\gamma) Z_i X_i\cosh h
\]
gives the estimate for $X_i$, since $(\cosh h)^{-1}$ is a
polynomial in the at most four neighbouring spins with
uniformly bounded coefficients by expansion on their sign cube.
Products now give \eqref{eq:localstrip} for the commutator with
any single-site or bond matrix, for every $c<\kappa$.
Restriction to the real axis gives \eqref{eq:commHS}.
\end{proof}
\subsection{Changing the bonds}

\begin{proof}[Proof of Theorem~\ref{thm:additive}]
For fixed $e$ differentiating $T$ gives $(W_e T+T W_e)/2$.
In an eigenbasis of $H$, put $x=H_a-H_b$ for the energy
difference at entry $ab$. Differentiating $T=e^{-H}$ by its
power series gives
\[
         (D_e)_{ab}=-f(x)(W_e)_{ab},\qquad
             f(x)=\tfrac x2\coth(x/2),\qquad f(0)=1 .
\]
In particular $D_e$ is self-adjoint and traceless. The scalar
identity we need here and in \sect{sec:modulargap} is
\begin{equation}\label{eq:logkernel}
   \int_\R (1-\cos(ux))\,\frac{\pi\,\dd u}{2\sinh^2(\pi u)}
         =2\sum_{n\ge1}\frac{x^2}{x^2+4\pi^2 n^2}=f(x)-1 .
\end{equation}
Expand $\sinh^{-2}(\pi u)$ in $e^{-2\pi|u|}$ and then evaluate
the Fourier series of $\cosh(x(t-1/2))$ on $[0,1]$ at $t=0$.
Applying the identity entrywise gives
\begin{equation}
 D_e=-W_e-\frac{\pi}{2}\int_\R
     \frac{W_e-(\alpha(u)W_e+\alpha(-u)W_e)/2}
          {\sinh^2(\pi u)}\dd u .                         \label{eq:derH}
\end{equation}
The second difference in \eqref{eq:derH} is bounded by
$C\min(u^2,1)$ in operator norm uniformly by
Lemma~\ref{lem:oneunit}. This proves the operator norm bound.

For a contraction $L$ of \emph{arbitrary} support and $l$ a
bond at distance $a$ from it we have
\begin{equation}
          \|[D_l,\alpha(t)L]\|\le C_c e^{\pi|t|-ca}
                 \qquad (0<c<\kappa).
 \label{eq:dercomm}
\end{equation}
In \eqref{eq:derH} move the time translation to the bond.
For $|u|\le1$ the commutator of the numerator is a second
difference bounded by $C_c u^2 e^{\pi|t|-ca}$ by
\eqref{eq:localstrip} and the second derivative estimate.
For $|u|>1$ use $C_c e^{\pi(|t|+|u|)-ca}$ directly. Both
bounds are integrable against the kernel.

Turn off all bonds from $S$ to its complement by a common
linear interpolation. By differentiation of the real-time
evolution the norm $\|\cdot\|$ of its change on $L=W_e$
is bounded by
\[
    \int_0^1\sum_{l\text{ crossing}} J_l
     \int_0^{|t|}
        \|[D_l,\alpha(\operatorname{sgn}(t)u)L]\|
                                      \dd u\,\dd\lambda,
\]
using the matrices at interpolation parameter $\lambda$.
This follows also by differentiating the evolution equation,
then using unitarity on the time left over. Each such bond
is at distance at least $r$ up to rounding, with at most
$C(1+n)$ at distance $n$. Use \eqref{eq:dercomm} with rate
strictly between $c$ and $\kappa$ and sum to bound the change
by $C_c e^{\pi|t|-cr}$ for any $c<\kappa$.
At the decoupled end the transfer is a tensor product, so the
resulting evolution of $W_e$ uses only $S$. Apply
\eqref{eq:localstrip} to this difference of evolutions, again
allowing any rate below $\kappa$. Taking the second difference
and integrating as for \eqref{eq:dercomm} gives \eqref{eq:HSlocal}.

Integrate the derivatives along $uJ$, starting with
$H(0)=-\gamma\sum_i X_i$, to get \eqref{eq:sumH}. Exhausting
the lattice gives the claimed limits by \eqref{eq:HSlocal}
and completeness. For a fixed local matrix the commutators
are absolutely summable by \eqref{eq:dercomm} at time zero.
\end{proof}

\begin{corollary}[Truncating time evolution]\label{cor:timecut}
On switching off a set $E$ of bonds the change of real-time
evolution of a contraction $A$ in operator norm is at most
\begin{equation}\label{eq:timecut}
         C e^{\pi|t|}\sum_{l\in E}
                    e^{-c\dist(l,\supp A)} .
\end{equation}
This holds with either sign convention for time. In particular
evolution of each fixed local matrix has a norm limit under
exhaustion, locally uniformly in time.
\end{corollary}
\begin{proof}
Use the same interpolation and \eqref{eq:dercomm} with $L=A$.
For exhaustion turn off all crossing bonds of a large square
containing the support and sum the exponential tail.
\end{proof}

\paragraph{Width limits.}
The norm estimate passes to any physical state. A vacuum
matrix element of a fixed local truncation has a width
limit, since inserting a finite matrix between two
transfers is a bounded local change of the classical
weight. For example, replace the middle spin layer in
$T A T$ by two layers constrained to coincide off $\supp A$,
then sum the second one on $\supp A$ relative to the
unmodified weight. The ratio uses only the two adjacent
layers there and the transverse neighbours. The same works
for finitely many such matrices, multiplying first within
a layer and using the intervening ordinary transfers.
The exponential norm tail therefore gives physical limits
of the individual terms, including in reflected norms.

%% file: 18-planes.tex
\chapter{The spin field in real time}\label{ch:planes}
\begin{chapterguide}
The sum of pairs in one time direction gives the energy bound
\eqref{eq:waveband}, just as on the mesh. A second choice of time direction
gives spacelike commutation for spins and for tests of bounded
measurements. The graph in Lemma~\ref{lem:orderedcore} serves twice,
to compare two measurements in Lemma~\ref{lem:oppositewedges}
and to normalize the wedge generator in \eqref{eq:wedgenorm}.
\par\smallskip
\road{sec:flatpreparations}{The Hilbert space on a time slice}\enspace\textcolor{ruleline}{/}\enspace
\road{eq:waveoperatorbound}{An insertion on the plane}\enspace\textcolor{ruleline}{/}\enspace
\road{eq:energybound}{Real time}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:transversecut}{Spacelike separation by a second Euclidean cut}\enspace\textcolor{ruleline}{/}\enspace
\road{lem:planeband}{Removing the cutoff}\enspace\textcolor{ruleline}{/}\enspace
\road{eq:boostgap}{A complex boost}\enspace\textcolor{ruleline}{/}\enspace
\road{lem:oppositewedges}{Opposite wedges}.
\end{chapterguide}

\section{The Hilbert space on a time slice}
\label{sec:flatpreparations}

Fix a limiting law, using $(t,y)\in\R\times\R^2$, and let
$\theta$ reflect in $t=0$. The reflection form
$\E[\overline{\theta F}\,G]$ on functions of the upper
half-space is positive by Corollary~\ref{cor:rotations}. Take
the quotient by its null space and complete. Call the image
of $F$ its preparation on the plane.

For real spin polynomials $F,G$
in smooth smears in a bounded region strictly above this
plane, put
\[
        P_l F=\E[F\mid\mathcal F(\{t<l\})],
        \qquad f=P_0F,\quad g=P_0G .
\]
The projections $f,g$ are bounded by the log
comparison at a fixed gap. They are measurable
in arbitrarily thin open plane strips and invariant
under $\theta$. In particular
\begin{equation}
            \E[fg]=\E[F\,\theta G].
 \label{eq:bendflat}
\end{equation}
Here is the justification for the unbounded cut.
Condition on an open strip $|t|<l$. For bounded observations in fixed compact
regions on opposite sides with positive gaps to the strip one may also add the
remote sides and top of a large box to complete
a separator. The change in each conditional mean
is uniformly small as the box tends to infinity,
by Lemma~\ref{lem:logdep}. Conditional independence
on this open neighbourhood of a compact separator,
Theorem~\ref{thm:collarmarkov}, thus gives independence
given the strip.
Use bounded tests on either side, including the
observed parts of the strip, and pass to the
decreasing limit of strips. Projections onto
$\mathcal F(\{t<b\})$ are strongly continuous
in $b$ since they are translates of one
projection and translations are strongly
continuous on ordinary second mean by cylinder
approximation. Thus the strip germ belongs to
both half-space sigma fields. It follows by the
independence just proved that $f,g$ are the
projections on this germ. Reflection is the
identity there, since its restriction is an
involution with nonnegative quadratic form
by reflection positivity. These arguments use
only spin observations, with no assumption about
generation of the germ by linear plane traces.

The same facts hold at every translated cut.

\section{Real time and spacelike commutation}
\label{sec:waveoperators}

We build operators using separated Euclidean correlations.
The first step is a bound for an insertion between two
energy projections. No value at coincident Euclidean
positions is needed.

Use coordinates $(s,y)$ for wave time and
the two spatial coordinates, metric
$\eta=\operatorname{diag}(-1,1,1)$ and
Euclidean time $t$. Continue $t=-\mathrm i s$.
In ordered products the Euclidean times
increase from left to right. We write $\Phi^{\rm M}$ for the corresponding
spin. Put $\mathcal H_{\rm p}$ for the physical
Hilbert space obtained with the flat cut,
$\Omega$ for its vacuum and $H$ for its
nonnegative time generator.

\begin{theorem}[The spin in real time]\label{thm:waveoperators}
Every limiting law gives a Hermitian tempered field
$\Phi^{\rm M}$ on an invariant dense domain in
$\mathcal H_{\rm p}$. Its vacuum functions continue the
Euclidean correlations and are covariant under the proper
orthochronous Poincar\'e group. The group acts unitarily
with translation spectrum in the forward cone. The vacuum
is unique up to scalars and cyclic for spin polynomials.
The field commutes with itself at spacelike separation.
\end{theorem}

We use no scale covariance. We construct the field and its
symmetries here, then prove locality in \sect{sec:transversecut}.

\subsection{Projections and an insertion between two cuts}

By the flat-cut argument at \eqref{eq:bendflat},
$\mathcal H_{\rm p}$ identifies isometrically
with ordinary $L^2$ of the spin germ of the
plane. The map takes a preparation to its
prediction. It is onto because this germ
belongs to the upper half-space, and
polynomials in compact smooth smears are dense
in its containing half-space by the exponential
moments. In these coordinates $e^{-uH}$,
$u\ge0$, is prediction from the cut at $u$
back to the cut at zero, with the two germs
identified by translation. The Markov property
gives composition, reflection gives symmetry
and translation continuity gives strong
continuity. Its fixed space consists of constants. Indeed by the
spin windows the correlations
of any two bounded compact observations factor
at large separation. Approximation in ordinary
second norm gives the same mixing for arbitrary
translated germ vectors.

\paragraph{One spin with a time interval on either side.}
Write $k_P$ for the radial covariance and
$\lambda(b)=\sqrt{k_P(b)}$. For a finite list $Y$ of distinct
points at strictly positive times, let $[Y]$ be its preparation.
Approximate each point by smooth unit masses. Inner products
converge by continuity off coincidences, including for two
approximations of the same list since one is reflected.
These vectors span a dense subspace. In a smeared polynomial we
may omit tuples with nearly equal time coordinates, by absolute
continuity of the reflected moment integrals and \eqref{eq:contact}.
On separated tuples use Riemann sums in the reflection norm.

For $b>0$ and $y\in\R^2$ first act on formal lists by
\begin{equation}\label{eq:wavecut}
    C_b(y)[Y]=\big[(b,y),\,Y+2b e_t\big],
\end{equation}
where $e_t$ is the time unit vector. Reflection and translation
give symmetry in the reflection form. We claim
\begin{equation}\label{eq:waveoperatorbound}
    \|C_b(y)\|^2\le L(b):=\sum_{j\ge1} k_P(2jb)
                        \le C\lambda(b)^2 .
\end{equation}
The sum converges by \eqref{eq:continuumcomparison}. Use
\eqref{eq:spinmoment} with $W=C_b(y)$ on a finite linear
combination $v$ of lists of length at most $d$. This inequality
uses only symmetry and positivity of the form. In $q_m$ there
are $2m$ new spins spaced $2b$ apart between two end lists.
All pairs involving an end label are bounded uniformly in $m$
since the finitely many original lists are separated and $b>0$.
By Wick domination the end labels cost at most
$C_{v,b}(2m+2d)^{2d}$, just as in \eqref{eq:powerrow}.
Pairing the remaining spins in time order costs at most $L(b)$
per pair, with $m-d$ to $m$ pairs. Hence
$\limsup q_m^{1/m}\le L(b)$. This proves \eqref{eq:waveoperatorbound}
and shows that the insertion respects null vectors. It extends
to a bounded self-adjoint operator.

Euclidean time translation appends a gap, so \eqref{eq:wavecut}
gives
\[
        C_{b+d}(y)=e^{-dH}C_b(y)e^{-dH},\qquad d\ge0 .
\]
For several disjoint time intervals use one insertion at the
centre of each, ordinary semigroups for the remaining gaps and
$\Omega$ at the ends. On lists this recovers the separated
correlations exactly. Strong continuity in $y$ follows by
spatial translation.

We record the corresponding formula for cylinders. Let $F$ be
a bounded cylinder at times above $a>0$, with preparation $v$
on the cut at $a$. For a smooth unit mass $\rho_\epsilon$ shrinking to
$(t,y)$ and $0<b<\min(t,a-t)$,
\begin{equation}\label{eq:onesmear}
 \lim_{\epsilon\downarrow0}[\Phi(\rho_\epsilon) F]
       =e^{-(t-b)H} C_b(y)e^{-(a-t-b)H}v .
\end{equation}
First integrate the right side against any smooth test in the
open slab $b<t<a-b$. The identity for that smear follows by
integrating the list formula for polynomials in the readings defining $F$.
Approximate $F$ by such polynomials in $L^4$, using the exponential
moments. For a fixed smear the product then converges in $L^2$
by H\"older. Now shrink the smear, using strong continuity on
the right. The reflected formula holds on the other side.

For $E_L=\1_{[0,L]}(H)$ remove the padding
by multiplying on both sides by $E_L e^{bH}$.
The result is consistent under energy
restriction, independently of $b$. Denote
the resulting point form by $\Phi^{\rm M}(0,y)$.
Using $b=(1+L)^{-1}$,
\begin{equation}
 \|E_L \Phi^{\rm M}(0,y)E_L\|\le C(1+L)^{d_\Phi},
 \qquad
 d_\Phi=p_+/2<3/4,
 \label{eq:waveband}
\end{equation}
where $p_+$ is the upper spin power in
\eqref{eq:continuumcomparison}. Spatial translations
act by translation of $y$. Define wave time
on the forms by conjugation with $e^{\mathrm i s H}$
on the left and its adjoint on the right.

\subsection{Fields and continuation}

Set $\mathcal D_{\infty}=\bigcap_{j\ge1}\operatorname{Dom}
(1+H)^j$ and $\pi_m=\1_{[m,m+1)}(H)$ for
nonnegative integers $m$. For a Schwartz
test $a(s,y)$ we have for every $N$
\begin{equation}
 \|\pi_m \Phi^{\rm M}(a)\pi_n\|
       \le C_N(a)(1+m+n)^{d_\Phi}(1+|m-n|)^{-N} ,
 \label{eq:wavebands}
\end{equation}
where $C_N$ is a continuous seminorm. Indeed
pull out $e^{\mathrm i(m-n)s}$ and integrate
by parts. Each time derivative falling on
the remaining unitaries costs at most one
since their spectral widths above the left
endpoints are at most one. For $j\ge0$ we obtain
\begin{equation}\label{eq:energybound}
             \|(1+H)^j \Phi^{\rm M}(a)(1+H)^{-j-d_\Phi}\|\le C_j(a) .
\end{equation}
On the diagonal $m-n=k$ the norm is the supremum of the block
norms by orthogonality. It costs $C_N(a)(1+|k|)^{j+d_\Phi-N}$
after applying the weights. Sum in $k$ with $N>j+d_\Phi+1$.
Thus the forms give operators preserving $\mathcal D_\infty$,
with adjoints there given by conjugating the test. In particular
they are closable.

The vacuum distributions are boundary values
in ordered times. More explicitly, insert
$e^{-z_j H}$ between marks for complex
Euclidean gaps with $\operatorname{Re}z_j>0$.
Use unit energy bands on every link and
the forms at height zero. This gives the Euclidean answer
at positive real gaps, by \eqref{eq:wavecut}.
The series converges normally on compact
subsets by \eqref{eq:waveband}. It has
tempered boundary values as the real gaps
decrease to zero, also when only some tend
to zero. To see this take the imaginary parts
of the gaps as independent real variables.
Write $z=t-\mathrm i s$ for the gap on one link. The identity
\begin{equation}\label{eq:gaptime}
 (1-\mathrm i\partial_s)e^{-zH}=(1+H)e^{-zH}
\end{equation}
lets us transfer any power of $1+H$ to derivatives of the
Schwartz test by integration by parts. This gives arbitrary
inverse-power decay on every link band, uniformly in $t\ge0$.
This argument works also for joint tests of
all points, using one common base point in
addition to the gaps. The result agrees on
product tests with the operator products just
constructed, hence on joint tests by density.
It also shows that on positive real gaps the
answer is recovered from the boundary by
multiplying its frequency distribution by
the corresponding decaying exponentials on
nonnegative link energies. These multipliers
may be extended smoothly below zero, since
the signs of the supported energies are fixed.
One can see the assertion first on finite
bands by the spectral theorem, then by the
same estimates.

For spin lists applied to $\Omega$ the
vector version includes the initial gap from
the preparation plane to the first point.
If a vector is orthogonal to the span of
wave spin products on the vacuum, the last
multiplier argument makes it orthogonal
to all strictly time-ordered Euclidean
preparations with positive first height. Their density,
proved before \eqref{eq:wavecut}, gives cyclicity.

In the ordered region each Euclidean rotation mixing time with
one coordinate $y$ gives the equation with generator
$\sum_j(t_j\partial_{y_j}-y_j\partial_{t_j})$. Test the spatial
variables and continue in the gaps. At $t_j=\epsilon_j-\mathrm i s_j$
the generator becomes
\[
   -\mathrm i\sum_j(s_j\partial_{y_j}+y_j\partial_{s_j})
                       +\sum_j\epsilon_j\partial_{y_j}.
\]
Let $\epsilon_1<\cdots<\epsilon_m$ tend to zero. The last sum
vanishes by distributional convergence. Thus the boundary
values satisfy the boost equations. Integrate each equation
by differentiating against the transported test. Together with
translations and spatial rotations this gives Poincar\'e covariance.

By invariance of the vacuum pairings, moving
all tests in a polynomial on
$\Omega$ defines a unitary representation,
strongly continuous by the distribution
bounds. Its time translations and spatial
translations agree on this dense space with
the original unitaries. Thus their joint
spectrum, invariant under boosts and
contained in nonnegative energies, lies in
the forward cone. In particular on every
unit link band the spatial translation
generators have norm at most the upper edge
of the band in every unit direction. The
wave vacuum is unique by the fixed-space
assertion above.

Covariance extends from polynomial vectors to
$\mathcal D_\infty$. Each fixed Lorentz transformation preserves
the energy domains by comparison of energies on the forward cone.
For density in the energy seminorms first apply a smooth compact
spectral cutoff to the desired vector, letting the cutoff tend to
one. At fixed cutoff approximate the input in Hilbert norm by
polynomial vectors. The cutoff maps this norm to every energy
seminorm and is a Schwartz convolution in time. Its action on a
polynomial vector can therefore be approximated in all these
seminorms by finite sums of translates. Use \eqref{eq:wavebands}
to pass the field identities to the limit.

\section{Spacelike separation by a second Euclidean cut}
\label{sec:transversecut}

We prove the commutation in Theorem~\ref{thm:waveoperators}
by first testing a spin against a bounded measurement. The
original time becomes a spatial coordinate for the second cut.

\subsection{A bounded operator and one spin}

Write $[F_+]_+$ for the preparation of a spin cylinder at strictly
positive Euclidean times and $[F_-]_-$ for that of
$\theta\overline{F_-}$ from strictly negative times.
For a compact plane set $K$, a \emph{representative} of a bounded
operator $A$ in a bounded open neighbourhood $U$ of $\{0\}\times K$
is a bounded function $Z_A$ of the spins in $U$ such that
\begin{equation}\label{eq:planerep}
     \langle [F_-]_-, A [F_+]_+\rangle=\E[F_- Z_A F_+]
\end{equation}
for bounded continuous cylinders off $\overline U$. Its bound may
depend on $U$. Two representatives of $A$ agree in expectation
against every bounded spin test in their common open exterior.
Indeed one can omit a shrinking time strip from the test smears
at vanishing second-mean cost by integrability of the covariance.
Products of continuous cylinders on the two sides are then dense
by ordinary finite-dimensional approximation.

\begin{lemma}[A transverse cut]\label{lem:transversecut}
If $A$ has such a representative in every neighbourhood of a
closed ball $K$ in the time-zero plane, then in forms on
$\mathcal D_\infty$,
\begin{equation}\label{eq:planespacelike}
       [A,\Phi^{\rm M}(s,x)]=0\qquad (|s|<\dist(x,K)).
\end{equation}
\end{lemma}

\begin{proof}
Smear the spin in the stated open set. In $A\Phi^{\rm M}$ it
acts on the right vector, in $\Phi^{\rm M} A$ its adjoint acts
on the left. Fix $0<d<\dist(x,K)$. A line normal to the
segment from $x$ to its nearest point of $K$ separates them,
with $x$ at distance greater than $d$ from the line. Use signed
distance to the line, positive at $x$, as a second Euclidean time.

Take the cylinders $F_\pm$ on the side of $K$, at original
times above $a$ and below $-a$, respectively, for some $a>0$.
Their preparations are dense even in the energy seminorms.
Indeed strictly ordered Euclidean point preparations in any
open box above $a$ are total. Pairings with any vector are
real analytic on the ordered region by positive time gaps and
the spectrum condition. Hence vanishing in the box implies
vanishing everywhere in that region. Smearing within the box
and truncating gives bounded cylinder approximants. To get
density in the seminorms use a smaller box and apply a common
small time padding to the norm approximants. Then take the
padding to zero on the desired vector. Reflect for the left tests.

Write the two preparations as $e^{-aH}u,e^{-aH}v$ and put
$\phi_x=\Phi^{\rm M}(0,x)$. Fix $Z_A$ on the side of $K$ with
time thickness less than $a$. For $0<|t|<a$,
\begin{equation}\label{eq:spinorders}
 \E[F_- Z_A\,\Phi(t,x) F_+]=
 \begin{cases}
  \langle u,e^{-aH} A e^{-tH}\phi_x e^{-(a-t)H}v\rangle,& t>0,\\
  \langle u,e^{-(a+t)H}\phi_x e^{tH} A e^{-aH}v\rangle,& t<0 .
 \end{cases}
\end{equation}
First take a representative of time thickness less than $|t|/2$.
Use \eqref{eq:planerep} with a smooth approximate identity at
$(t,x)$ on the indicated side, truncating its smear and then
removing the truncation in second mean. The positive gaps give
the point form by \eqref{eq:onesmear}. We can return to $Z_A$
before taking the point limit since the entire test lies in
the common exterior.

In the second direction the left side is the pairing of a
bounded preparation with one spin on the vacuum across a gap
greater than $d$. It extends holomorphically to
$|\operatorname{Im}t|<d$. Indeed the spectrum condition allows
$d$ units of the gap to absorb the complex spatial translation,
leaving a positive gap for \eqref{eq:waveoperatorbound}.

In the original direction the right sides are holomorphic on
$0<\pm\operatorname{Re}t<a$ respectively by \eqref{eq:waveband}.
Each equals this same function on the common rectangle.
At $t=-\mathrm i s$ the two boundary values therefore agree for
$|s|<d$. They are precisely the two orders in
\eqref{eq:planespacelike}. To take these distributional limits
use the bands of \eqref{eq:wavebands}. The link next to $A$
needs only its norm bound. Integration in $s$ gives rapid decay
when that energy is high compared to the other one, which has
a fixed positive padding. All margins persist on a neighbourhood
of $x$. Now use density and let $d\uparrow\dist(x,K)$.
\end{proof}

\subsection{From bounded measurements to the spin}

Take a real smooth $g$ supported in the unit disk,
$g_r(y)=r^{-2}g(y/r)$, and allow arbitrary translates.
Let $X=\Phi(0,g_r)$ denote the plane smear and its multiplication
operator in the germ model. It exists as a limit from thin
layers in every finite probability norm. Indeed
$k_P(u)\le C\lambda(r)^2(u/r)^{-p_+}$ for $0<u\le 2r$ by
\eqref{eq:continuumcomparison}. Since $p_+<2$ this is integrable
in the two spatial variables. Dominated convergence gives
the second-mean limit and Wick domination the higher moments.
The same argument allows restriction to a square, by smoothing
its indicator. Each variable is measurable in every neighbourhood
of its closed support.

Clip $X$ at $\pm M\lambda(r)$ to obtain $X_M$. This bounded
multiplier is its own representative by conditional independence
at the cut. Put $q=4/p_+$ and $\nu=2/(3q)=p_+/6<1/4$.

\begin{lemma}[A plane smear on an energy band]\label{lem:planeband}
Uniformly for $L\ge0$, $r>0$, $M\ge1$,
\begin{align}
 \|(X-X_M)E_L\|&\le C\lambda(r)
             \exp\!\big(C(1+rL)^{2/3}-cM^q\big),\notag\\
 \|X_M E_L\|&\le\|X E_L\|\le C\lambda(r)(1+rL)^\nu .
                                             \label{eq:planeband}
\end{align}
On finite energy bands, the form of $X$ equals that of the
wave spin at time zero integrated against $g_r$.
\end{lemma}

\begin{proof}
For the $j$th moment divide the plane into squares $D$ of
side $r/m$ with $m=\lceil\sqrt j\rceil$. For the part $X_D$
of the smear on one square the integrated pair with the absolute
test is at most $C m^{-4}\lambda(r/m)^2$. Wick domination gives
$\|X_D\|_k\le C\sqrt k\, m^{-2}\lambda(r/m)$ by rounding $k$
up to an even integer. Colour by both grid indices modulo two.
The disk meets $O(j)$ squares. Within a colour each square has
distance at least $r/m$ from the rest. Apply Lemma~\ref{lem:logdep}
successively in thin open neighbourhoods. The joint law within
each colour is bounded by $e^{Cj}$ times the product.
Thus \eqref{eq:patchmoment} gives
\[
   \|X\|_j\le C j m^{-2}\lambda(r/m)
             \le C j^{p_+/4}\lambda(r).
\]
For large $M$, Markov's inequality with $j=\lfloor c_0 M^q\rfloor$
and $c_0$ small yields
\begin{equation}\label{eq:planetail}
       \Pr(|X|>M\lambda(r))\le C e^{-cM^q}.
\end{equation}

For $0<h\le r$ and any square-integrable function $Y$ of $X$,
\[
      \|Y e^{-hH}\|^2
       \le\big\|\E[|Y|^2\mid\text{germ at }h]\big\|_\infty
       \le e^{C(r/h)^2}\E|Y|^2 .
\]
The first bound is conditional Jensen for prediction from the
cut at $h$. For the second cover the disk in a thin open strip
by $C(r/h)^2$ patches of diameter at most $h/4$, and apply
Lemma~\ref{lem:logdep} and \eqref{eq:logchain} against a thin
strip at $h$. Use truncation for unbounded variables.
Take $Y=X-X_M$ and $h=r(1+rL)^{-1/3}$. Multiplication by
$e^{hH}E_L$ costs $e^{hL}$. Integrating \eqref{eq:planetail}
now gives the first bound. Since $q\nu=2/3$, taking
$M=C_0(1+rL)^\nu$ with $C_0$ large gives the second by the
triangle inequality. Every clipping is smaller on each vector.

For the identification, pair between cuts at $-h,h$.
Conditioning on the middle germ gives
\[
       e^{-hH}X e^{-hH}=\int g_r(y) C_h(y)\,\dd y .
\]
Take preparations of bounded cylinders on each outer cut.
The left side in their pairing inserts $X$ between the cylinders
by conditional independence at zero. Approximate $X$ in second
mean from a thin layer. For fixed thickness use the integrated
identity in \eqref{eq:onesmear} with padding $h/2$. Let the
thickness go to zero by strong continuity and restore the
padding $h$ by the semigroup identity. Use density and the norm
bounds, then remove the padding on each finite band.
\end{proof}

For $f\in C_c^\infty(\R)$ let
\[
             X_M(f)=\int f(s)e^{\mathrm i sH}X_M e^{-\mathrm i sH}\,\dd s .
\]
For fixed $f,g,r$, every $j\ge0$ and $\delta>\nu$,
\begin{equation}\label{eq:cliplimit}
 \left\|(1+H)^j\big(X_M(f)-\Phi^{\rm M}(f\otimes g_r)\big)
                        (1+H)^{-j-\delta}\right\|\le C M^{1-\delta/\nu} .
\end{equation}
Indeed use integration by parts as in \eqref{eq:wavebands}.
On bands $\pi_m,\pi_n$ the weighted blocks cost at most
$C_N(1+n)^{\nu-\delta}(1+|m-n|)^{j-N}$ by \eqref{eq:planeband}.
For $1+n\ge c_0 M^{1/\nu}$ this gives the desired power. Below this
threshold the first line of \eqref{eq:planeband} gives instead
$C_N e^{-c M^q}(1+|m-n|)^{j-N}$ for $c_0$ sufficiently small.
Sum by diagonals as in \eqref{eq:energybound} with $N>j+1$.
The same holds for adjoints. In particular products converge
on $\mathcal D_\infty$ in every energy seminorm.

Apply Lemma~\ref{lem:transversecut} to each time translate
of $X_M$ in a box spacelike to a second spin smear. This gives
the commutation in forms after time integration. Pass to the
limit by \eqref{eq:cliplimit} on both test vectors. Partitioning
into smaller boxes and using smooth product tests there gives
the assertion on the whole spacelike open set. Indeed after
cutoffs a Fourier series gives the required smooth approximation
on each box. Both fields preserve $\mathcal D_\infty$, so the
form equality gives operator commutation there. This finishes
Theorem~\ref{thm:waveoperators}.

\section{A test using opposite wedges}
\label{sec:wavecore}

We will need commutation of \emph{bounded} measurements
on two different time slices. We can already reduce this
to a test against single spins in an opposite wedge.
For now we work on the common domain $\mathcal D_\infty$
of smooth energy vectors. Later we will smooth bounded
measurements by small translations to preserve this domain.

\subsection{Density in open boxes}
\begin{lemma}[Spin products in prescribed boxes]\label{lem:openboxes}
For each length $m$ prescribe a nonempty open spacetime box
for each of its $m$ smears. The span of the resulting products
on $\Omega$, with all lengths allowed, is dense in Hilbert norm.
\end{lemma}

\begin{proof}
Take a Hilbert vector orthogonal to all these products.
Fix one product with compact
supports in the boxes. Translate the $j$th and all subsequent
tests together by $b v$, where $v$ is future timelike.
This inserts one unitary $e^{\mathrm i b P_v}$ before the
$j$th factor, since the vacuum is invariant. The generator
$P_v$ is nonnegative by the spectrum condition. Thus the
pairing is continuous for $\operatorname{Im}b\ge0$ and
holomorphic in the interior. Indeed the exponential acts
there on the space $\mathcal D_\infty$ since $P_v$ commutes
with $H$, and all preceding factors are continuous on it.
The pairing vanishes on a real interval, hence everywhere by
reflection.

Repeat for a basis of future timelike vectors and each $j$.
At each step the previous vanishing holds for all tests in
the original boxes, so there is again a real interval for the
new shift. These translations move the individual boxes
independently. Partition arbitrary compact tests into smaller
ones fitting the translated boxes and use cyclicity from
\sect{sec:waveoperators}.
\end{proof}

\subsection{The graph of an imaginary boost}

Write $t$ for wave time and use
$v=t+x_1,\ w=t-x_1$ in this section. Put
$W=\{v>0,\ w<0\}$ and let $B$ be the generator
of the boosts multiplying $v,w$ by $e^s,e^{-s}$,
respectively. Write $W'$ for the opposite wedge.
Let $J_*$ be the antiunitary reversing
$t,x_1$ and fixing the other coordinate.
It acts on spin products by transforming
the points and conjugating the coefficients,
by reflection and the continuation of the
real Euclidean functions. Indeed complex
conjugation on the plane model reverses
wave time and fixes real plane spins, and
one can then use spatial reflection.
It commutes with the boost unitaries and
reverses the generator.

For an operator $A$ preserving $\mathcal D_\infty$ write
$A^\dagger$ for its adjoint there when it exists and
also preserves the domain. In particular a product of
smeared spins has this adjoint by reversing the factors
and conjugating the tests.

\begin{lemma}[An ordered core]\label{lem:orderedcore}
Define the closed antilinear involutions
\[
        S_+=J_* e^{-\pi B},\qquad S_-=J_* e^{\pi B}.
\]
Their graphs are respectively the closures of the real
spans of $(A\Omega,A^\dagger\Omega)$ for ordered products
in $W,W'$. For $W$ this means products of smooth compact
spin smears in boxes such that the points $z_j$, from
left to right, satisfy
\[
           z_1,\ z_2-z_1,\ \ldots,\ z_m-z_{m-1}\in W.
\]
Use $W'$ in every slot for the opposite case. Allow the
empty product. Complex coefficients on products are
conjugated in the second entry.
\end{lemma}
\begin{proof}
Use ordered products for $W$, and write $\Lambda_s$ for the
boost. The vector $e^{\mathrm i s B}A\Omega$ for real $s$ is an
integral over the successive displacements
$u_j=z_j-z_{j-1}$, with $z_0=0$. The integrand alternates
translations $U(\Lambda_s u_j)$ with point spins at the origin,
starting with a translation and ending at $\Omega$.
Use the original compact smooth test in the $u_j$ variables.
This formula holds in unit energy bands by translation covariance.

\paragraph{One bound on the closed strip.}
For $0<b=\operatorname{Im}s<\pi$ the imaginary part of each
boosted gap is future timelike. At $s=\mathrm i b$ it is
$\sin b\,(x_1,t,0)$ for a gap $(t,x_1,x_2)\in W$, and the real
part of $s$ applies a real boost. Each translation is thus
contractive by the spectrum condition, also at the edges.
On a fixed energy band all momentum components are bounded.
The translation there is entire in the displacement, with
$U(t,0)=e^{\mathrm i t H}$. For any gap $u$ put
$D_s=(\Lambda_{-s}e_t)\cdot\nabla_u$, a complex linear combination
of real derivatives. The chain rule gives the boosted version of \eqref{eq:gaptime},
\begin{equation}\label{eq:boostgap}
    (1-\mathrm i D_s)U(\Lambda_s u)=(1+H)U(\Lambda_s u).
\end{equation}

Insert bands $\pi_{l_j}$ on the $m$ translations and put
$L=\max_j l_j$. On a gap attaining this maximum apply
\eqref{eq:boostgap} $N$ times, moving the derivatives onto the
test. The coefficients of $D_s$ stay bounded for bounded
$\operatorname{Re}s$ throughout the closed strip. The inverse
$(1+H)^{-N}$ on that band costs at most $(1+L)^{-N}$. By
\eqref{eq:waveband} the term has norm at most
$C_N(1+L)^{m d_\Phi-N}$. There are at most $C_m(1+L)^{m-1}$
terms with this maximum. Taking $N>m(1+d_\Phi)$ gives a continuous
vector $F(s)$ on the closed strip, holomorphic inside. At
$s=\mathrm i\pi$ it is the product at the reflected points with
the original coefficients.

\paragraph{The graph domain.}
For $P_M=\1_{[-M,M]}(B)$ the identity
$P_M F(s)=e^{\mathrm i sB}P_M A\Omega$ extends from the real
boundary by reflection and uniqueness. Thus
$e^{-\pi B}P_M A\Omega=P_M F(\mathrm i\pi)$. Let $M\to\infty$
and use closedness. Applying $J_*$ and reversing the order of
the pairwise spacelike points gives
\[
              J_* e^{-\pi B} A\Omega=A^\dagger\Omega .
\]

The indicated products are a core for
$e^{-\pi B}$. Their span is total by Lemma~\ref{lem:openboxes}. It is
invariant under real boosts since $W$ is invariant. One may
partition the transformed tests in smaller boxes to retain
the strict margins. For the core assertion smooth in
the boost parameter with a Gaussian, first
approximating any input in Hilbert norm.
On the given span these smoothings are graph
limits of finite sums of translates. Finally
use Gaussians tending to the identity on
the graph domain.
This proves the assertion for $S_+$. Reflect $x_1$
to get the opposite case. Since $J_* B J_*=-B$, the two
operators are involutions and adjoints of one another
for the real Hilbert space scalar product
$\operatorname{Re}\langle\,\cdot\,,\,\cdot\,\rangle$.
\end{proof}

\begin{lemma}[Opposite wedges]\label{lem:oppositewedges}
Let $A,B_0$ be bounded operators preserving $\mathcal D_\infty$
together with their adjoints. Suppose on this domain that
$A$ and its adjoint commute with all wave spins smeared in
$W'$, and $B_0$ and its adjoint with all those smeared in $W$.
Then $A B_0=B_0 A$. The same holds for every common
Poincar\'e transform of the wedges.
\end{lemma}
\begin{proof}
The orthogonal complement of the graph of $S_+$ for the
real scalar product consists of $(x,-S_-x)$. Indeed
$S_+^*=S_-$ there and $S_-$ is its own inverse.

Allow $Y$ and $Y^\dagger$ to have the commutations of $A$
even if unbounded on the common domain. For an ordered product
$X$ in $W'$,
\[
       \langle Y\Omega,X\Omega\rangle
                 =\langle X^\dagger\Omega,Y^\dagger\Omega\rangle
\]
by moving the factors. Taking real parts and using
Lemma~\ref{lem:orderedcore} gives $S_+Y\Omega=Y^\dagger\Omega$.
The reverse argument gives $S_-B_0\Omega=B_0^*\Omega$.
Graph orthogonality, also with $\mathrm iY$, therefore gives
\[
             \langle\Omega,Y B_0\Omega\rangle
                        =\langle\Omega,B_0 Y\Omega\rangle .
\]
Take $Y=C^\dagger A D$ for arbitrary spin polynomials $C,D$
in $W$. These satisfy the required commutations by
Theorem~\ref{thm:waveoperators}. Move $B_0$ past $C^\dagger$
or $D$ in the last equality to get equality of the two orders
between $C\Omega$ and $D\Omega$. These vectors are dense by
Lemma~\ref{lem:openboxes}. Covariance gives the last assertion.
\end{proof}

%% file: 19-information.tex
\chapter{Information in finite measurements}\label{ch:information}
\begin{chapterguide}
Use the relative spin bound and the transfer matrix. First estimate
ordinary and conditional information in finite dimensions. To pass to the
limit, compare bounded observations with all those recoverable in a
slightly enlarged plane patch in Theorem~\ref{thm:planealgebra}.
\par\smallskip
\road{sec:planeentropy}{Quantum information across a gap in the transfer plane}\enspace\textcolor{ruleline}{/}\enspace
\road{lem:pinnedreading}{One spin reading}\enspace\textcolor{ruleline}{/}\enspace
\road{eq:tworeadings}{Two readings}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:tapered}{The cost of a thin set of sites}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:planealgebra}{All bounded observations in a plane patch}.
\end{chapterguide}

\section{Quantum information across a gap in the transfer plane}
\label{sec:planeentropy}
To find a monotone function of a continuum law we will compare
regions on a common light cone. The idea of using mutual
information in this problem occurs in \cite[Section~4]{chmy}.
We first compare the quantum state of separated plane
regions to the classical law of spins on two intervening
surfaces. The gap bound below allows arbitrary pins.

\subsection{The transfer state}

Write $(t,x)$ for a lattice point, $x\in\Z^2$. In
a finite free box symmetric under reversal of $t$
take the ferromagnetic Ising model at $\beta_c$.
Let $\Pi$ be its middle plane and $p$ the classical
marginal on that plane. In the tensor product of
two-dimensional spaces of the sites of $\Pi$ use
the unit vector
\[
               \Omega=\sum_z \sqrt{p(z)}\,|z\rangle,
\]
where $z$ runs through the spin assignments in
the standard basis. Its entries are the upper
half partition sums, using half the interaction
on the plane, divided by a common constant.
Indeed the two halves contribute identical sums
given $z$. Thus this is the usual transfer
preparation. Increasing the time depth at fixed
base gives the normalized Perron vector in
\eqref{eq:UV}, by the positive transfer matrix.
For any finite set $A$ in the plane let $\rho_A$
denote the reduced state, with entropy
$S(A)=-\operatorname{Tr}\rho_A\log\rho_A$.
For disjoint $A,B$ put
\[
            I_{\rm q}(A:B)=S(A)+S(B)-S(A\cup B).
\]
In infinite volume we will use the limiting local
states and take the supremum over finite subsets
for an infinite exterior. For a finite complement this agrees
with the \road{cut:cofinite}{Schmidt formula}. All logarithms are natural.

\begin{theorem}[Information at positive separation]\label{thm:planeentropy}
Suppose $A$ lies in a plane disk of radius $4R$, $R\ge1$,
and $B$ is any set at distance at least $uR$ from $A$. In
the infinite transfer state and in finite symmetric free boxes,
\begin{equation}\label{eq:arcclear}
     I_{\rm q}(A:B)\le C
        \begin{cases}
            u^{-2},&0<u\le1,\\
            u^{-p_-/2},&u\ge1 .
        \end{cases}
\end{equation}
The bound holds also with arbitrary further plane spins
measured in the spin basis and their outcomes fixed. Use
the remaining sites of $A,B$.
\end{theorem}

At small gaps we open the transfer plane on $A$ and $B$.
This gives a representation by matrices of trace one, which
need not be positive. At large gaps we measure the spins
between the regions. The same two measurements will then
handle a strip of varying clearance.

\subsection{Finite-dimensional entropy estimates}

For states $\rho,\sigma$ put $D(\rho\mid\sigma)=
\operatorname{Tr}\rho(\log\rho-\log\sigma)$, with value $+\infty$
unless $\supp\rho\subset\supp\sigma$. One quadratic maximum will
give the entropy inequalities here, control the limiting trials
in \chap{motion} and compare four modular groups in \chap{graphs}.

For a state $\rho$ and any positive semidefinite $S$ write
$\rho(X)=\operatorname{Tr}\rho X$ and similarly for $S$. Put
\begin{equation}\label{eq:relativequadratic}
 Q_t(\rho,S)=\max_X
   \big\{2\Re\rho(X)-S(XX^*)-t\rho(X^*X)\big\},\qquad t>0 .
\end{equation}
In eigenbases $a_i,b_j$ of $\rho,S$, with eigenvalues
$\lambda_i,\mu_j$, complete squares in the entries
$\langle b_j,Xa_i\rangle$. This gives
\begin{equation}\label{eq:planeinfospec}
 Q_t(\rho,S)=\sum_{i,j}
       \frac{\lambda_i^2|\langle b_j,a_i\rangle|^2}{\mu_j+t\lambda_i},
 \qquad SX+tX\rho=\rho\quad\text{at a maximum}.
\end{equation}
Use zero for $0/0$ and for the corresponding free entries of $X$.
Subtract the scalar term and integrate to obtain
\begin{equation}\label{eq:relativeintegral}
  \operatorname{Tr}\rho(\log\rho-\log S)
    =\int_0^\infty\big(Q_t(\rho,S)-(1+t)^{-1}\big)\dd t .
\end{equation}
Indeed each $\lambda_i>0$ gives the log integral with ratio
$\mu_j/\lambda_i$, weighted by $\lambda_i|\langle b_j,a_i\rangle|^2$.
If a positive weight has $\mu_j=0$ the integral is infinite.
No normalization of $S$ is required.

For $S=\sigma$ the scalar trial $\1/(1+t)$ shows $D\ge0$.
If $\rho\le c\sigma$, replace $\sigma$ by $\rho/c$ in
\eqref{eq:relativequadratic}. This can only increase the maximum,
hence $D(\rho\mid\sigma)\le\log c$ by \eqref{eq:relativeintegral}.
For a state $\rho$ on two systems,
\begin{equation}
    D(\rho\mid\sigma_A\otimes\sigma_B)
      = I_{\rm q}(A:B)_\rho+
        D(\rho_A\mid\sigma_A)+D(\rho_B\mid\sigma_B).
 \label{eq:quantumproduct}
\end{equation}
This follows by expansion, including by a limit for
singular supports. In particular mutual information
is nonnegative and is bounded by the log of any
operator bound relative to a product of states.
Entropy is subadditive. Also $|S(A)-S(B)|\le
S(AB)$, by purifying the state on a third system
and using subadditivity and equality of entropies
of complementary systems in a pure state. The
latter is the equality of the nonzero squared
singular values of a matrix and its transpose.

The maximum of linear functions in \eqref{eq:relativequadratic}
is convex in the pair. Hence $D$ is jointly convex.
Averaging simultaneous unitary conjugations can only decrease
it. Average over diagonal signs to measure in a basis. On a
discarded system average also over basis permutations. The
output is the marginal tensored with a normalized identity,
which leaves the marginal relative entropy unchanged. Apply this
to a state and the product of its marginals in \eqref{eq:quantumproduct}
to see that both operations decrease mutual information.

\subsection{Opening the plane on a set of sites}
\phantomsection\label{cut:transfer}

The partial trace identifies the unobserved spins on the two
halves of the plane. On the observed set the two assignments
remain free. To bound the resulting matrix in trace norm we
will keep the unobserved assignment fixed while comparing
the two half sums.

A separator will be a set $S$ of lattice sites,
symmetric about $\Pi$. Let $U$ be a symmetric
region separated by $S$ from the remaining
sites, and $A\subset U\cap\Pi$. Fix the spins
$s$ on $S$. Pins on other plane sites are allowed.
Let $\eta$ be an assignment of the free sites of
$(U\cap\Pi)\setminus A$. Split the conditional
partition function of $U$ into its upper and lower sums
$\alpha_s(z,\eta),\beta_s(z,\eta)$ respectively, with spins
$z$ on $A$, half of each plane interaction and
all interactions with $S$ incident to $U$
assigned to the appropriate half. They are
positive. Define
\begin{equation}
    R_A(s)=
       \frac{\sum_\eta \alpha_s(\cdot,\eta)
                              \beta_s(\cdot,\eta)^{\mathsf T}}
                 {\sum_{\eta,z}\alpha_s(z,\eta)\beta_s(z,\eta)} .
 \label{eq:openedplane}
\end{equation}
Both vectors in the numerator are columns.
This matrix has trace one. Reflection of $s$
transposes it.

Suppose the absolute log cross ratios between assignments on
$A$ and $S$ are at most $b_A$ with arbitrary other pins. Then
\begin{equation}\label{eq:openednorm}
                    \|R_A(s)\|_1\le\cosh(b_A/2)
\end{equation}
in trace norm. To see this, fix $\eta$ and abbreviate the two
positive columns by $\alpha,\beta$. Replace the positive-time
part of $s$ by the reflection of its negative-time part. This
changes $\alpha$ to $\beta$ and leaves $\beta$ fixed, up to
constants independent of $z$. The ratio of the two conditional
weights of $z$ is therefore proportional to $\alpha(z)/\beta(z)$.
Thus the maximum $M$ and minimum $m$ of $\alpha/\beta$ satisfy
$M/m\le e^{b_A}$ by the cross ratio bound with $\eta$ pinned.

The trace norm of the rank-one summand is $\|\alpha\|_2\|\beta\|_2$.
Sum $(M\beta-\alpha)(\alpha-m\beta)\ge0$ entrywise to get
\[
 2\sqrt{mM}\,\|\alpha\|_2\|\beta\|_2
      \le\|\alpha\|_2^2+mM\|\beta\|_2^2
      \le (m+M)\alpha^{\mathsf T}\beta .
\]
Since $(m+M)/(2\sqrt{mM})=\cosh(\tfrac12\log(M/m))$, summing
over $\eta$ and dividing by the denominator in
\eqref{eq:openedplane} proves \eqref{eq:openednorm}.

Now let $S,T$ be disjoint such separators for
the regions of $A,B$, respectively, with a
third region between the two, and let $p(s,t)$
be the classical joint law of the assignments
on them. A region may be the outside of a
closed surface. Then
\begin{equation}
                \rho_{AB}=\sum_{s,t}p(s,t)
                                  R_A(s)\otimes R_B(t).
 \label{eq:openedpair}
\end{equation}
To check the formula, expand the matrix element
of the reduced state in the two plane assignments,
summing all remaining plane spins with the same
values on both halves. This is exactly the upper
and lower partition sum with the plane opened
only on $A,B$. Once $s,t$ are fixed, the middle
region is unchanged and each opened region
contributes the numerator of \eqref{eq:openedplane}
in place of its denominator. This proves the
identity, also after further plane measurements
since these are just common pins in the two sums.

Use $b_B$ for the analogous cost for $B,T$,
and $b_{ST}$ for a bound on the absolute log
density of $p(s,t)$ relative to its marginals.
For $|Z|=(Z^*Z)^{1/2}$ put
\[
   H_A=\sum_s p(s)|R_A(s)|=\sum_s p(s)|R_A(s)^*|
\]
and similarly for $H_B$. The equality uses reflection of the
separator, which preserves its marginal even with arbitrary
plane pins. By \eqref{eq:openedpair},
\begin{equation}\label{eq:openedorder}
               \rho_{AB}\le e^{b_{ST}} H_A\otimes H_B .
\end{equation}
Indeed $\pm\Re Z\le(|Z|+|Z^*|)/2$ for $\Re Z=(Z+Z^*)/2$
by polar decomposition and Cauchy--Schwarz. Take the Hermitian
part in \eqref{eq:openedpair} and apply this to each summand,
using $|Z_1\otimes Z_2|=|Z_1|\otimes|Z_2|$. Bound $p(s,t)$
by $e^{b_{ST}}p(s)p(t)$. The two product majorants then
have the same sum by reflection.
Normalize both factors to trace one. By \eqref{eq:openednorm}
and \eqref{eq:quantumproduct},
\begin{equation}\label{eq:openedinformation}
 I_{\rm q}(A:B)\le b_{ST}+
        \log\cosh(b_A/2)+\log\cosh(b_B/2).
\end{equation}

\paragraph{Passage to the whole plane.}
For finite $A$ choose a fixed symmetric separator $S$ around
it. By \eqref{eq:openedpair} with a trivial second factor,
$\rho_A=\sum_s p(s)R_A(s)$. Only $p(s)$ varies with the box.
It converges by Gibbs uniqueness in \sect{sec:prediction} and
finite energy, also with any fixed finite pins. This includes the limit with time depth
sent to infinity first, since every accumulation measure solves
the bulk Gibbs condition. Thus the full local matrices converge
in trace norm and are consistent under restriction.

For arbitrary plane pins use the following uniform truncation,
which we will also need for cylinder preparations.
For any fixed set $D\subset\Pi$ and local $F$ in spacetime,
Corollary~\ref{cor:twoassigned} gives
\begin{equation}\label{eq:planetruncate}
 \big\|\E[F\mid\sigma_D]-\E[F\mid\sigma_{D\cap Q_L}]\big\|_\infty
       \le C_{\supp F}\|F\|_\infty L^{-p_-/2}.
\end{equation}
Indeed pin $D\cap Q_L$ first. The remaining sites in the support
of $F$ lie in a fixed cube, so conditioning on $D\setminus Q_L$
changes their probabilities by this relative error. The bound
is uniform in the box, intersecting all sets with it. For fixed
$L$ the truncated functions converge on every assignment by
Gibbs uniqueness and finite energy. Thus
the same mixture on $S$ has a limit for every plane assignment,
by taking $F$ to be a separator indicator. The estimates pass
by continuity at fixed matrix size.

\subsection{Two separating surfaces}

\begin{proof}[Theorem~\ref{thm:planeentropy} for $0<u\le1$]
Use Corollary~\ref{cor:twoassigned} on the classical spins
in the finite free box, including the pins. For a patch of
diameter $s\ge1$ compared with a set at distance $d$, the log
cross ratio costs $C(s/d)^{p_-/2}$ for $s\le c d$, and a
constant at any bounded ratio by subdivision.

Suppose $0<u\le1$. For bounded $uR$ use
$2S(A)\le C R^2\le C' u^{-2}$. Otherwise take separators
at spacetime distances $uR/5$ and $2uR/5$ from $A$, thickened
by two lattice units and intersected with the box. Both lie
above a disk of radius $5R$ in the slab $|t|\le uR$.
Each thus has a cover by $C u^{-2}$ patches of diameter a
small multiple of $uR$, even if $A$ has many components.
Partition overlaps. With all previous patches pinned, each
new one costs a bounded log cross ratio against the observed
region on its side and against the other separator. Sum
by changing one patch at a time. This bounds all three costs
in \eqref{eq:openedinformation}, since $\log\cosh x\le x$
for $x\ge0$. The size of the exterior does not enter.

This gives a constant bound for $u\ge1$ by taking $u=1$.
For these gaps we also have
$\rho_{AB}\le C\tau_A\otimes\tau_B$ for some states
$\tau_A,\tau_B$, by \eqref{eq:openedorder} and normalization.
For bounded $R$, where the separators may not fit,
use the elementary inequality
\begin{equation}\label{eq:stateorder}
       \rho_{AB}\le d_A\,\1_A\otimes\rho_B,\qquad
                            d_A=\dim\mathcal H_A .
\end{equation}
Indeed on a vector with components $v_i$ in a basis of $A$,
the quadratic form is bounded by $d_A$ times the sum of the
diagonal block forms by positivity and Cauchy--Schwarz. Each
diagonal block is bounded by $\rho_B$. Thus $d_A^2$ suffices
as the constant against the product with $\1_A/d_A$.
\end{proof}

It remains to obtain decay as $u$ increases. We first allow
a classical reading on one side. Throughout this argument we
can pin any further plane spins in advance.

\subsection{Distance between purifications}

For finite states $\rho,\sigma$ write $d(\rho,\sigma)$ for the
least norm distance between purifying unit vectors on a common
extension. Regard the vectors as Hilbert--Schmidt matrices $X,Y$
with $XX^*=\rho$ and $YY^*=\sigma$. By polar decomposition
the largest real overlap under a unitary on the auxiliary space is
$\|X^*Y\|_1=\|\sqrt\rho\sqrt\sigma\|_1$. Thus we may fix the first
vector and work in any auxiliary space fitting both purifications.
In particular $d$ satisfies the triangle inequality. We have
\begin{equation}\label{eq:purifiedgap}
 \tfrac14\|\rho-\sigma\|_1^2
 \le d(\rho,\sigma)^2
 =2-2\|\sqrt\rho\sqrt\sigma\|_1
 \le\|\sqrt\rho-\sqrt\sigma\|_{\rm HS}^2
 \le\min\{\|\rho-\sigma\|_1,D(\rho\mid\sigma)\}.
\end{equation}
For the first inequality subtract the two rank-one projections
and trace out the auxiliary space. For the next use
$\|\sqrt\rho\sqrt\sigma\|_1\ge\operatorname{Tr}\sqrt\rho\sqrt\sigma$.
For the trace bound test $\rho-\sigma=\sqrt\rho Z+Z\sqrt\sigma$
against the sign of $Z=\sqrt\rho-\sqrt\sigma$. The trace is
$\operatorname{Tr}|Z|(\sqrt\rho+\sqrt\sigma)\ge\operatorname{Tr}Z^2$
by evaluating in an eigenbasis of $Z$. For relative entropy apply
$-\log u\ge1-u$ at the square root of the ratio of the
second law to the first, using the weights in \eqref{eq:planeinfospec}. The distance decreases under channels
by applying the same isometry and tracing out. Its square is convex
under simultaneous mixtures by putting the square roots of the
weights on purifications with orthogonal labels.

\subsection{Comparison with a product state}

Suppose a bipartite state $\rho$ satisfies
$\rho\le M_*\tau_1\otimes\tau_2$ for states $\tau_i$, $M_*\ge1$.
We compare with any product $\gamma=\gamma_1\otimes\gamma_2$.
For $\delta>0$ put
\begin{equation}\label{eq:productlift}
 S_\delta=(\gamma_1+\delta\tau_1)\otimes(\gamma_2+\delta\tau_2),
 \qquad S_\delta\ge\gamma,\quad \rho\le M_*\delta^{-2} S_\delta .
\end{equation}
Apply \eqref{eq:quantumproduct} with $S_\delta/(1+\delta)^2$ and
use \eqref{eq:relativeintegral}. This gives
\begin{equation}\label{eq:planeinfolog}
 I_{\rm q}(A:B)_\rho\le 2\log(1+\delta)
     +\int_0^\infty\big(Q_t(\rho,S_\delta)-(1+t)^{-1}\big)\dd t .
\end{equation}
The product bound will control the small $t$ part here and the
norm of the maximizing matrix in Lemma~\ref{lem:entropytrials}.

Suppose $\rho,\gamma$ have purifications $\psi,\phi$ with
$\|\psi-\phi\|^2\le\delta\le1$. Then
\begin{equation}\label{eq:closeproduct}
 I_{\rm q}(A:B)_\rho
     \le\delta\big(3+\log(1+M_*/\delta^3)\big).
\end{equation}
To see this, first use $S_\delta\ge\gamma$ and expand the trial
$X=(1+t)^{-1}\1+Y$ in \eqref{eq:relativequadratic}. With
$\xi=\psi-\phi$, the integrand in \eqref{eq:planeinfolog} is at most
\begin{align}
 Q_t(\rho,\gamma)-\frac1{1+t}
   &=\max_Y\left\{\frac{2\Re\big(\langle\xi,Y\psi\rangle+
                          \langle Y^*\phi,\xi\rangle\big)}{1+t}
                   -t\|Y\psi\|^2-\|Y^*\phi\|^2\right\}\notag\\
   &\le\frac{\|\xi\|^2}{t(1+t)} .\label{eq:purifiedtrial}
\end{align}
The last bound completes two squares separately. For small $t$
use $|\rho(X)|^2\le\rho(XX^*)\le M_*\delta^{-2} S_\delta(XX^*)$
in \eqref{eq:relativequadratic}, giving $Q_t(\rho,S_\delta)\le M_*/\delta^2$.
Use this up to $t=\delta^3/M_*$ and \eqref{eq:purifiedtrial} above it.
Together with $2\log(1+\delta)\le2\delta$ this gives \eqref{eq:closeproduct}.

\subsection{A spin reading and a distant quantum state}

We keep \emph{all} matrices on the distant sites. Write $p=p_-$.
As arranged in \chap{power}, \eqref{eq:patchpowers} still holds
for some $p_*>p$ in place of $p$.

\begin{lemma}\label{lem:pinnedreading}
Let $E$ have diameter at most $a$, $1\le a\le R$, and let
$\dist(E,B)\ge R$. Measure the spins on $E$, with output $x$.
Then, uniformly under further common plane pins,
\begin{equation}\label{eq:pinnedreading}
 I_{\rm q}(x:B)=\E_x D(\rho_{B|x}\mid\rho_B)\le C(a/R)^p .
\end{equation}
Here $x$ denotes a classical register and $\rho_{B|x}$ the state
on $B$ with those spins fixed. The equality follows by taking
the relative entropy on the diagonal blocks.
\end{lemma}

\begin{proof}
We first compare two outcomes $x,x'$ in purification distance.
Write $y$ for the remaining plane spins outside $B,E$. Given
$x,y$, let $b_{x,y}$ be the vector of square roots of the
conditional probabilities on $B$. Thus
\[
  \rho_{B|x}=\sum_y P(y\mid x)\,|b_{x,y}\rangle\langle b_{x,y}|.
\]
Changing all $b_{x,y}$ to $b_{x',y}$
costs at most $C(a/R)^{p_*/2}$ in distance. Indeed
Corollary~\ref{cor:twoassigned} bounds the absolute log ratio
on $B$ by this quantity, by symmetry of the cross ratio.
Take square roots and use the same bound on their ratio.
It remains to change the weights.

\paragraph{Rotating the labels.}
Consider two mixtures of the same unit vectors $b_y$, with
weights $v_y^2$ and $w_y^2$ for nonnegative unit vectors $v,w$.
If $\|b_y-b_*\|\le e$ for one vector $b_*$, the distance of
the mixtures is at most
\begin{equation}\label{eq:shellrotation}
                          2e\|v-w\| .
\end{equation}
Indeed let $T|y\rangle=|y\rangle\otimes b_y$ and define
$T_*$ with constant $b_*$. Rotate $v$ to $w$ in their plane
by $U$, so $\|U-1\|=\|v-w\|$. Take $U=1$ if $v=w$.
The two purifications differ by
\[
 (U\otimes1)Tv-Tw
   =((U-1)\otimes1)(T-T_*)v+(T-T_*)(v-w).
\]
Use $\|T-T_*\|\le e$. The rotation acts only on the labels
which are traced out.

\paragraph{Changing the weights from outside in.}
Group $y$ by distance from $E$. Take the outer group beyond
$R$, then shells $(t/2,t]$ from $t=R$ down by factors of two
while $t>2a$, then the remaining sites. Replace one conditional
law at a time in this order, keeping the inner laws given the
outer spins unchanged for that step.
At a shell fix the spins already exposed. Compare the two laws just before and just after this replacement.
On the shell together with all inner spins their square-root distance is
at most $C(a/t)^{p_*/2}$. Indeed only the shell law differs,
and we use the conditional odds for the change $x\to x'$.
The vectors $b_{x',y}$ now vary by at most $C(t/R)^{p_*/2}$
since all unexposed spins lie within distance $t$ of $E$.
Use the trivial bound two if $t>R/2$.

Thus \eqref{eq:shellrotation} costs at most $C(a/R)^{p_*/2}$
per shell. For the outer group bound the vector variation
by two, for the innermost group the weight distance by two.
They give the same cost. Mix over the fixed spins by convexity
of $d^2$ and sum distances to get
\begin{equation}\label{eq:pinrotation}
       d(\rho_{B|x},\rho_{B|x'})
           \le C(a/R)^{p_*/2}\log(2R/a).
\end{equation}

By mixing first in $x'$ and then with labels $x$, the same
bound holds between the joint state of $x,B$ and the product
of its marginals. Taking $u=1$ and disk scale $a$ gives a product bound
$M_*\le C$ even after the measurement on $E$. Hence \eqref{eq:closeproduct}
gives $C(a/R)^{p_*}\log^3(2R/a)$ for small $a/R$, at most
$C'(a/R)^p$. For bounded ratios use \eqref{eq:arcclear} at $u=1$.
\end{proof}

\subsection{Two spin measurements}
\label{sec:tworeadings}

To apply Lemma~\ref{lem:pinnedreading} to a pair of quantum systems,
first measure some sites outside both. A second measurement
then accounts for all the entropy of the first system.

\begin{lemma}[Two readings suffice]\label{lem:tworeadings}
Partition a finite pure system into $A,X,Y,B$. Denote rank-one
basis measurements of $X,A$ by their classical outputs $x,a$.
Then
\begin{equation}\label{eq:tworeadings}
       I_{\rm q}(A:B)
           \le I_{\rm q}(x:B)+2\E_x I_{\rm q}(a:Y B)_{x}.
\end{equation}
The subscript $x$ indicates the state after the first measurement
at the specified outcome.
\end{lemma}
\begin{proof}
Measuring $X$ and forgetting $x$ leaves the $A B$ marginal
unchanged. Keeping $x$ on the first side can only increase the
information. By the chain rule for a classical register,
\[
 I_{\rm q}(A:B)\le I_{\rm q}(x A:B)
         = I_{\rm q}(x:B)+\E_x I_{\rm q}(A:B)_x .
\]
At fixed $x$ the state on $A Y B$ is pure. Hence
$I_{\rm q}(A:B)_x\le 2S(A)_x=2S(Y B)_x$. Measuring $A$
leaves $Y B$ pure at each outcome $a$, so
\[
 I_{\rm q}(a:Y B)_x=S(Y B)_x-\E_{a\mid x} S(Y B)_{x,a}=S(Y B)_x .
\]
Both classical register identities follow by taking entropies
on the diagonal blocks.
\end{proof}

For the transfer state use spin measurements. In each term of
\eqref{eq:tworeadings} we may read the indicated spins in pieces
and sum the conditional informations. At every step the previous
outcomes are just further plane pins. The second quantum system
in the term stays fixed, even if it comprises all remaining
sites outside the reading.

\begin{proof}[Completion of Theorem~\ref{thm:planeentropy}]
It remains to treat large $u$. Put $\ell=R\sqrt u$ and for $X$
take all remaining free sites within $\ell$ of $A$, excluding $A$.
This region has diameter at most $C\ell$ and clearance at least
$uR/2$ from $B$. After pinning $X$, the sites $Y B$ have
clearance at least $\ell$ from $A$. Thus \eqref{eq:tworeadings}
and Lemma~\ref{lem:pinnedreading}, with $p=p_-$, give
\[
       I_{\rm q}(A:B)\le C\big((\ell/(uR))^p+(R/\ell)^p\big)
                         \le C' u^{-p/2}.
\]
All estimates pass from finite boxes to the infinite state on
finite sets, then to the supremum over finite subsets of $B$.
\end{proof}

\section{The cost of a thin set of sites}
\label{sec:tapered}

A thin strip carries little information about distant sites,
even if the gap narrows towards the ends. We use two coverings
at different scales for the two readings of \eqref{eq:tworeadings}.
Allow arbitrary further plane pins as in
Theorem~\ref{thm:planeentropy}. Write
\[
       p=p_-,\qquad \lambda=\frac{(p-1)^2}{2p-1}>0 .
\]

\begin{theorem}[A strip with varying clearance]\label{thm:tapered}
Let $A,B$ be disjoint sets of free plane sites. Use the
maximum norm and lattice units. Fix $c,M>0$.
For $L\ge1$ take $L^{-1}\le h\le c' b$, $0<b\le1$.
Partition $A$ into sets $A_u$ indexed by dyadic lengths
$u=2^{-j}L$ in $[bL,L]$, $j\ge0$. Suppose
$\dist(A_u,B)\ge c u$ and each $A_u$
can be covered by $M u/v$ squares of radius $v$ whenever
$hL\le v\le u$. Then
\begin{equation}
             I_{\rm q}(A:B)\le C(h/b)^\lambda .
 \label{eq:tapered}
\end{equation}
The constants, including sufficiently small $c'>0$, depend
only on $c,M$. This holds in finite symmetric free boxes
and in the infinite transfer state.
\end{theorem}

One band $u=L$ gives the fixed gap bound. For a strip of
width $O(hL)$ about a line segment of length $L$, let $l(x)$
be the distance to the nearer end, truncated below by $bL$
and above by $L$. If $\dist(x,B)\ge c\,l(x)$, group the sites
by $u/2<l(x)\le u$. Each group is within $O(hL)$ of two
intervals of length $O(u)$. Subdivision gives the covering,
and the gap is at least $cu/2$.

\begin{proof}[Proof of Theorem~\ref{thm:tapered}]
Work first in a finite box. Put $w=hL$ and
\[
     \theta=\frac{p-1}{2p-1},\qquad r_u=u(w/u)^\theta .
\]
Take $A X$ to be the union of the $r_u$ neighbourhoods of
$A_u$ on the free plane. By choosing $c'$ small we have
$w\le r_u\le c u/8$, so $A X$ misses $B$. Let $Y$ comprise
the remaining sites outside $A X B$.

Apply \eqref{eq:tworeadings}. For the first reading cover the
contribution of each band to $X$ by $C u/r_u$ squares of radius
$2r_u$, using the hypothesis at $v=r_u$. The sites have clearance
at least $cu/2$ from $B$. Assign overlaps once. The chain rule
and Lemma~\ref{lem:pinnedreading} give
\begin{equation}\label{eq:stripfirst}
        I_{\rm q}(x:B)\le C\sum_u \frac{u}{r_u}(r_u/u)^p .
\end{equation}
For the second reading, cover $A_u$ by $C u/w$ squares of radius
$w$. After fixing $x$, each such piece has clearance at least
$r_u$ from $Y B$. Thus uniformly in $x$,
\begin{equation}\label{eq:stripsecond}
       I_{\rm q}(a:Y B)_x\le C\sum_u \frac{u}{w}(w/r_u)^p .
\end{equation}
In both uses the ratio of diameter to clearance can be made
small by the choice of $c'$.

Now $p-1-p\theta=\theta(p-1)=\lambda$. Both sums cost at most
\[
               C\sum_u(w/u)^\lambda\le C'(h/b)^\lambda .
\]
Pass to infinite volume as in Theorem~\ref{thm:planeentropy}.
\end{proof}

\section{All bounded observations in a plane patch}
\label{sec:planealgebra}

Locality of a weak operator limit will depend only on the spin
law. To see this we pass from a matrix on a plane patch to a
spin function near it, then use commutation with the exterior
to recover the matrix on any approximating sequence.

\subsection{The spaces and the notion of convergence}

Use the infinite transfer state as in
\sect{sec:planeentropy}. We record
its Hilbert space description. Write $\pi$
for the full plane spin marginal and use
$L^2(\pi)$ with the vector $1$. On a finite
set $A$ take the matrix action in spin
coordinates, identifying a function with
its values times the square root of the
conditional probabilities on $A$ given the
rest of the plane. These probabilities are
strictly positive, with a lower bound for
each fixed $A$ by finite energy. This gives
a decomposition into the ordinary finite
tensor factor for $A$ and the second-norm
space of the remaining coordinates. The
actions are consistent for nested sets by
the conditional probability product rule.

\begin{lemma}[Conditioning on the infinite plane]\label{lem:planeconditioning}
The two time halves are conditionally independent given $\Pi$.
In the reflection space a preparation by a positive-time
cylinder $F$ is the function $\E[F\mid\sigma_\Pi]$ in $L^2(\pi)$.
Matrix elements between cylinder preparations with any fixed
finite plane matrix inserted converge from free symmetric boxes,
also on taking the time depth to infinity first.
\end{lemma}
\begin{proof}
Apply \eqref{eq:planetruncate} with $D=\Pi$ to $F_-,F_+$
on opposite sides and to their product. The conditional factorization in the box
passes to the limit, then extends by bounded approximation.
Reflection now identifies the scalar product with that of the
predictions. Diagonal plane cylinders on $1$ are dense.

For a matrix $M$ on $A$ write $\eta=\sigma_{\Pi\setminus A}$,
$q_z=\Pr(\sigma_A=z\mid\eta)$ and
$u_\pm(z,\eta)=\E[F_\pm\mid\sigma_\Pi=(z,\eta)]$.
The insertion between the two half sums is
\begin{equation}\label{eq:planeinsertion}
 \E\sum_{z,z'} u_-(z,\eta)\sqrt{q_z}\,M_{zz'}\,
                         \sqrt{q_{z'}}u_+(z',\eta).
\end{equation}
Here the lower test already includes conjugation.
Use \eqref{eq:planetruncate} also with $D=\Pi\setminus A$
for the $q_z$. All factors have uniform cylinder approximations,
so this formula passes to the limit. For $F_\pm=1$ it gives
the state of \eqref{eq:openedplane}.
\end{proof}

\paragraph{Insertion at a separator.}
Write $\mathcal I_M(F_-F_+)$ for \eqref{eq:planeinsertion} with
the two indices on $A$ contracted against $M$. This defines a linear functional
on all spin cylinders off $A$. Expand in assignment indicators,
placing each remaining plane spin on either side, since the two
assignments agree there.

Let $S$ be a finite symmetric separator as in \eqref{eq:openedplane}.
Put $F_\pm$ on the side of $A$, at strictly negative and positive
times respectively. For any spin cylinder $L$ on $S$ and the
opposite side,
\begin{align}
 \mathcal I_M(F_- F_+ L)
    &=\E\!\left[L\,\operatorname{Tr}(M R_A^F(\sigma_S))\right],
             \label{eq:planeweights}\\
 \|R_A^F(s)\|_1&\le \|F_-\|_\infty\|F_+\|_\infty\cosh(b_A/2).
             \notag
\end{align}
In a box insert $F_\pm$ in the corresponding half sums in the
numerator of \eqref{eq:openedplane}, keeping the denominator.
Each vector is bounded in modulus entrywise by its positive
counterpart times the test norm. The rank-one norm argument
of \eqref{eq:openednorm} gives the bound. To pass to the
limit first take $L=\one_{\{\sigma_S=s\}}$. By
Lemma~\ref{lem:planeconditioning} the left side converges for each
matrix unit and $\Pr(\sigma_S=s)$ has positive limit. This
determines the limiting matrix even when $A$ is on the
\emph{exterior} side. Now pass to the limit for general $L$.
In particular $R_A^1=R_A$ and \eqref{eq:openedpair} holds on
both sides in infinite volume for finite measured sets.

\begin{lemma}[Bounded approximation]\label{lem:boundedapproximants}
Let $\mathfrak A$ be a unital adjoint algebra of bounded
operators. Its weak closure is $\mathfrak A''$, its double
commutant. Every contraction there is a strong limit of
contractions in $\mathfrak A$ with simultaneous strong convergence
of adjoints. This holds at every finite matrix level.
\end{lemma}
\begin{proof}
On a finite list $\xi=(\xi_1,\ldots,\xi_k)$ project onto the
closed span of $(A\xi_i)_i$, $A\in\mathfrak A$. The entries of
the projection commute with $\mathfrak A$. Thus the projection
fixes $(T\xi_i)_i$ for $T\in\mathfrak A''$, since it fixes
$\xi$. This gives strong approximation and identifies both
closures. For self-adjoint $T$ one has weak approximation by
self-adjoint elements by taking real parts. Separating on each
finite list of vectors gives strong approximation by convexity.
The same reasoning works for matrices.

For self-adjoint $\|T\|<1$ first take a bounded self-adjoint
preimage under $f(x)=2x/(1+x^2)$ by functional calculus.
Approximate this preimage strongly as above. Resolvents at
$\pm\mathrm i$ converge strongly by the resolvent identity
and the common norm bound on the resolvents. Their sum gives
$f$, hence contractions in the norm closure converging
strongly to $T$. Scale and approximate in norm to obtain
contractions in the algebra even when $\|T\|=1$. Use this
argument on the self-adjoint matrix with $T,T^*$ off the
diagonal to get both approximations for a general contraction.
\end{proof}

On a fixed lattice the local matrices have scalar commutant.
Commutation with diagonal cylinders forces multiplication by a
bounded function, by testing on $1$. Each finite matrix algebra
then forces dependence on the complementary coordinates alone,
by finite energy. A plane tail event is a bulk tail event.
Conditioning on it preserves each Gibbs equation, also for the
completed tail. Thus uniqueness in \sect{sec:prediction} gives triviality.
Lemma~\ref{lem:boundedapproximants} applies to the whole operator
ball, also on finitely many copies by taking partial matrix
elements. To approximate any exterior contraction $B$ for a
finite interior, approximate $1\otimes B$ and take a matrix
element on a fixed interior unit vector. This gives local
exterior approximants with their adjoints.

\paragraph{Time translations.}
By Corollary~\ref{cor:timecut} real time acts on local matrices
in the norm limit, locally uniformly in time. The automorphisms
preserve the state by finite-volume convergence and so act
unitarily and strongly continuously on $L^2(\pi)$, fixing $1$.
Use $e^{-\mathrm i tH_{\rm lat}}$ for the convention of
\chap{transfer}. Then $H_{\rm lat}\ge0$. Test between
local preparations against a Schwartz function selecting negative
energies and pass from finite volume. For an integer $m>0$
extend $e^{-m x}$ from $x\ge0$ to a Schwartz function. Fourier
inversion now gives, on diagonal cylinders,
\[
 \langle f,e^{-mH_{\rm lat}}g\rangle
       =\E[\overline{f(\sigma_0)}g(\sigma_m)],
\]
where $\sigma_m$ denotes the plane at time $m$. Thus the transfer
is prediction, with composition by Lemma~\ref{lem:planeconditioning}.

\paragraph{Comparing different meshes.}
Along a spin subsequence at scales $R\to\infty$ put
$H_R=R H_{\rm lat}$. Compare with Theorem~\ref{thm:waveoperators}
by preparing bounded continuous cylinders in smooth tests compactly
supported at positive times, evaluated on both the lattice fields
and the limiting field. These comparisons are total in the limit.
Their scalar products converge by reflection. The same holds after
integer shifts forward divided by $R$ tending to any fixed
nonnegative time, by the uniform second moment bounds.

Strong vector convergence means convergence against all comparisons
and convergence of norms. Expanding a square, this is equivalent to
simultaneous approximation of vectors and limit by comparisons in
norm, to arbitrary accuracy in the upper limit. For uniformly
bounded operators test weak convergence between comparisons and
strong convergence on comparisons. Both extend by density to all
strongly converging test vectors. We specify convergence of adjoints
separately. A countable dense family gives weak subsequential
compactness on each operator ball. For finitely many independent
copies take products of comparisons and the sum of time generators.

For $s>0$, $e^{-sH_R}\to e^{-sH}$ strongly by rounding $sR$ to
an integer, with uniform error on the positive spectrum tending
to zero. Polynomial approximation in $e^{-H_R}$ gives the same
for continuous functions vanishing at infinity. Smooth cutoffs
then make the high energy tails of strongly converging vectors
uniformly small in the upper limit. This allows uniformly bounded
continuous multipliers converging on compact intervals uniformly,
in particular real time translations. For comparisons with a fixed
positive time margin, all energy powers converge strongly too.
Remove part of the margin as positive padding.

\subsection{Recovery on one tensor factor}

\begin{lemma}[Recovery from the complementary factor]\label{lem:factorrecovery}
Suppose the approximating spaces are $\mathcal L_n\otimes\mathcal R_n$,
with strong and weak convergence to a separable space as above. A
contraction $A$ on the limit space can be realized by contractions on
$\mathcal L_n$ converging strongly with adjoints if and only if $A$
commutes with every subsequential weak limit of contractions on
$\mathcal R_n$. For unitary $A$ the realizing operators can be unitary.
\end{lemma}

\begin{proof}
Necessity follows by passing to the limit in the two orders of
multiplication. For sufficiency take a unitary $U$ first. For
a finite list of vectors $\xi_i$ choose strongly converging
representatives $\xi_{i,n},\eta_{i,n}$ of $\xi_i,U\xi_i$. Then
\begin{equation}\label{eq:planerecover}
 \sup_{\|B_n\|\le1}
 \big|\langle\xi_{i,n},B_n\xi_{j,n}\rangle-
             \langle\eta_{i,n},B_n\eta_{j,n}\rangle\big|
                      \longrightarrow0
                \qquad(B_n\text{ on }\mathcal R_n).
\end{equation}
Otherwise take a violating sequence and then a weak limit. Its
commutation with $U$ contradicts the violation.

Put an orthonormal label $e_i$ for the list on the right. The right
reductions $D,E$ of $\sum_i\xi_{i,n}\otimes e_i$ and
$\sum_i\eta_{i,n}\otimes e_i$ have trace norm difference tending to
zero, by \eqref{eq:planerecover} on every block. As in
\eqref{eq:purifiedgap},
\begin{equation}\label{eq:listalignment}
 \inf_{V\text{ unitary on }\mathcal L_n}
    \sum_i\|V\xi_{i,n}-\eta_{i,n}\|^2
       \le\|\sqrt D-\sqrt E\|_{\rm HS}^2\le\|D-E\|_1 .
\end{equation}
This holds at arbitrary norms on separable spaces. For the
supremum of overlaps match finitely many singular vectors
of the trace class product and pass to the limit.

Use an increasing finite list from a countable dense set and
diagonal choice. The unitaries converge strongly to $U$. So do
their adjoints to $U^*$ by testing on the range of $U$.
For a contraction, add a two-dimensional label on the left and use
\[
        \begin{pmatrix}
        A & (1-AA^*)^{1/2}\\
        (1-A^*A)^{1/2} & -A^*
        \end{pmatrix}.
\]
This matrix is unitary by polynomial approximation of the square
roots. The same right tests, acting trivially on the label, have
weak limits commuting with every entry since the family of limits
is closed under adjoints. Take the first corner after recovery.
\end{proof}

\subsection{Three tests for locality}

Fix a compact set $K$ in the time-zero plane. Allow an $o(1)$
enlargement in rescaled lattice supports. An exterior test is a
contraction on the sites at distance at least $\delta>0$ from $K$.
Use \eqref{eq:planerep} for representatives in bounded open
neighbourhoods $U$ of $\{0\}\times K$.

\begin{theorem}[Plane measurements]\label{thm:planealgebra}
Fix the limiting spin law. For a contraction $A$ these tests
are equivalent.
\begin{enumerate}
\item $A$ is a weak limit of contractions supported in $K$ on
some sequence giving the law.
\item $A$ has a representative in every $U$ as above.
\item $A$ commutes with every weak limit of exterior tests at
each fixed positive gap, on any sequence giving the law.
\end{enumerate}
Each test gives realizations by contractions at $K$ converging
strongly with adjoints on \emph{every} such sequence. They can
be taken unitary if $A$ is unitary.
The class transforms geometrically under all plane isometries.
\end{theorem}

The third test gives the strong realizations by
Lemma~\ref{lem:factorrecovery}, first with an enlargement of
radius $\delta$, then by diagonal choice as $\delta\downarrow0$.
This implies the first test. Plane isometries preserve the
second test by invariance of the spin law. We prove the two
remaining implications.

\paragraph{From a matrix to a spin function.}
Surround $K$ by a symmetric finite union of spacetime boxes
with closure in $U$, leaving positive clearance on both sides
of its boundary. Use the boundary as separator on the lattice.
With $M=A_R$, $F_\pm=1$ in \eqref{eq:planeweights}, its insertion
against all exterior tests is integration against a function of
the separator spins. The uniform bound follows by covering the
support at this gap in Corollary~\ref{cor:twoassigned}.

Apply \eqref{eq:planecompact} in an outer collar still inside $U$.
For each $\epsilon>0$ one of finitely many bounded continuous
cylinders there replaces the separator function against all
exterior tests to error $\epsilon$ times their first norm.
Take a subsequence with one choice. Weak operator convergence
and convergence of the spin laws give \eqref{eq:planerep} to this
accuracy. The cylinders are uniformly bounded in $\epsilon$, so
a weak $L^2$ limit as $\epsilon\downarrow0$ gives an exact
bounded representative in the collar.

\paragraph{An exterior insertion.}
Suppose $A$ passes the second test. Let $B$ be any weak limit
in the third. Fix $F_\pm$ with a strict time margin at zero.
Take symmetric box neighbourhoods $U_0,U_1$, $\overline U_0\subset U_1$, of
$\{0\}\times K$ missing the two supports and the exterior sites,
with positive clearances. The boxes may again be finite unions.

There is a bounded spin function $Z_B$ in $U_1\setminus\overline U_0$
which represents $B$ \emph{including} the two external cylinders.
For all bounded spin tests $G_\pm$ inside $U_0$ supported
strictly on the respective time sides,
\begin{equation}\label{eq:planeouterrep}
 \langle [F_-G_-]_-,B[F_+G_+]_+\rangle=\E[G_- Z_B G_+] .
\end{equation}
To prove this take exterior matrices with finite, arbitrarily
large support, using Lemma~\ref{lem:boundedapproximants} and
the exterior slice after it on increasing lists of comparisons.
Choose a symmetric separator strictly between $U_0$ and $U_1$.
For the exterior matrix $M$ and the two external cylinders
use \eqref{eq:planeweights} with $L=G_-G_+$. Cover the
\emph{bounded separator} in Corollary~\ref{cor:twoassigned}.
This bounds the function $\operatorname{Tr}(M R_A^F)$
independently of the extent of the exterior matrix.
Apply \eqref{eq:planecompact} with the exterior as the first
end and the reading between $U_0$ and the separator,
then the same finite list argument. This proves
\eqref{eq:planeouterrep} first for continuous cylinders, then
by second-mean approximation.

\paragraph{Approaching time zero from either side.}
Fix $Z_A$ in a smaller neighbourhood with closure in $U_0$.
For small $t\ne0$ translate it by Euclidean time $t$, keeping
its support in $U_0$. We claim
\begin{equation}\label{eq:planepair}
 \E[(\tau_t Z_A)Z_B]=
 \begin{cases}
  \langle [F_-]_-, B e^{-tH} A [\tau_{-t}F_+]_+\rangle,& t>0,\\
  \langle [\tau_{-t}F_-]_-, A e^{tH} B [F_+]_+\rangle,& t<0 .
 \end{cases}
\end{equation}
For $t>0$ take a temporary representative $Z$ of $A$ of
time thickness less than $t/2$. By \eqref{eq:planerep},
\[
    e^{-tH} A [\tau_{-t}F_+]_+
                         =[(\tau_t Z)F_+]_+ .
\]
Indeed testing against a negative-time cylinder translates
that cylinder by $-t$ at the insertion, so it misses the thin
neighbourhood. Now use \eqref{eq:planeouterrep} with
$G_+=\tau_t Z$ and $G_-=1$. For $t<0$ do the same on the
negative side. In both cases one can return to the fixed
$Z_A$ by the comparison following \eqref{eq:planerep},
since $\tau_{-t} Z_B$ lies in the common open exterior.

Translation continuity in $L^2$ gives the same limit on the
left from both sides. By strong continuity on the right, $BA$
and $AB$ agree in pairings on a dense family. This proves the
third test and Theorem~\ref{thm:planealgebra}.

\subsection{Recovery on an exterior}
\label{sec:planeoutside}
For a closed $L$ with bounded complement the first and third
tests are again equivalent. Apply Theorem~\ref{thm:planealgebra}
to the compact interior at each fixed gap, exchanging the roles.
This gives commutation. Lemma~\ref{lem:factorrecovery} then gives
strong realizations with adjoints, on finite sets by slicing as
after Lemma~\ref{lem:boundedapproximants}. This includes the full
plane. For $K=\varnothing$ only scalars occur.

%% file: 20-motion.tex
\chapter{Locality on balls and measurements on two copies}\label{ch:motion}
\begin{chapterguide}
Apply the transverse cut of Lemma~\ref{lem:transversecut} to
two balls in opposite wedges. The preliminary speed in
\eqref{eq:coarseball} gives cyclicity. The entropy bound
\eqref{eq:splitrare} gives a representation on independent copies.
The collar estimate \eqref{eq:planeinfomixture} recovers the
correlated expectation even on varying matrices.
\par\smallskip
\road{sec:planeobservations}{An observation on a ball}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:cyclicball}{Cyclicity on a ball}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:tiltinformation}{Finite readings and information}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:graphsplit}{Representing two algebras on independent copies}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:planeinformation}{Joint tests on independent copies}.
\end{chapterguide}

\section{An observation on a ball}
\label{sec:planeobservations}

For a compact plane set $K$ or a closed set with bounded
complement let $\mathcal M(K)$ consist of the bounded operators
commuting with every weak limit of exterior tests at positive
distance. This is a von Neumann algebra, that is, a weakly closed
unital adjoint algebra, since the tests are closed under adjoints.
By Theorem~\ref{thm:planealgebra} and \sect{sec:planeoutside}
its contractions are exactly the weak limits on $K$, also
realizable strongly with adjoints on every sequence giving the
law. We may always use finite site sets.

Let $\alpha_\Gamma$ be the Poincar\'e action
on operators by conjugation, extending to
spatial reflections by the spin law.

\begin{lemma}[Separated balls in two frames]\label{lem:twowedges}
Let $K_1,K_2$ be closed balls in the spatial plane. Suppose
the images $\Gamma_1 K_1,\Gamma_2 K_2$ under time-orientation
preserving Poincar\'e motions are contained in two opposite
open wedges. Then
\[
              [\alpha_{\Gamma_1}\mathcal M(K_1),
               \alpha_{\Gamma_2}\mathcal M(K_2)]=0 .
\]
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:planealgebra} each ball measurement has
the representatives required by Lemma~\ref{lem:transversecut}.
By covariance, \eqref{eq:planespacelike} for the first ball
gives commutation in forms with the wave spin anywhere in the
second wedge, since every such point is spacelike to the first
wedge. We have the reverse assertion as well. We must still
justify multiplying these operators with the spin field.

For a bounded measurement $A$ after transport, take
$\int g(s)e^{\mathrm i sH}A e^{-\mathrm i sH}\dd s$
with $g$ smooth and supported so near zero that the whole
translated ball stays in its wedge. The integral is taken
on vectors. It is norm smooth under time translations by
differentiating $g$, so it and its adjoint preserve
$\mathcal D_\infty$ by differentiation on vectors. They
retain the form commutations with the opposite spin by the
same argument for each translate. On this domain the
commutations are now operator identities. Apply
Lemma~\ref{lem:oppositewedges} to the two smoothed measurements
and shrink the two time kernels as approximate identities.
Both operators converge strongly with a common norm bound.
\end{proof}

\section{Cyclicity on a ball}
\label{sec:cyclicball}

For every closed ball $B$ of positive radius,
$\mathcal M(B)\Omega$ is dense in $\mathcal H_{\rm p}$.
We prove this before identifying the exact propagation speed.

\paragraph{Averaging over sites.}
In a finite box let $P_D$ average over independent conjugations by
the four Pauli matrices (including the identity) at every site
outside $D$. This takes the normalized partial trace there and
tensors with identities. Put $d_x(T)=\sup_u\|[T,u]\|$ over
unitaries at $x$. We will repeatedly use
\begin{equation}\label{eq:siteaverage}
 \|T-P_D T\|\le\sum_{x\notin D}d_x(T),\qquad
 \|[T,A_D]\|\le 2\|A_D\|\sum_{x\in D}d_x(T)
\end{equation}
for $A_D$ supported on $D$. Telescope commuting contractive
averages for the first bound. Apply it with $D^c$ for the
second, since $P_{D^c}T$ commutes with $A_D$.

\paragraph{A preliminary speed bound.}
For a compact $K$ and its closed $b$ neighbourhood $K^b$ we have,
with $v_0=8\pi$,
\begin{equation}\label{eq:coarseball}
 e^{\mathrm i sH}\mathcal M(K)e^{-\mathrm i sH}
          \subset\mathcal M(K^{v_0|s|}).
\end{equation}
Recover a contraction on the lattice and conjugate it for time
$R s$. At graph distance $l$ from the support in lattice units,
$d_x$ of the result is at most $C e^{\pi R|s|-l/8}$ by
Theorem~\ref{thm:operator} with time reversed. There are only
$O_K((R+l)^2)$ sites at that distance. Outside the enlarged set
with any further clearance $\delta>0$ one has
$l\ge R(v_0|s|+\delta/2)$ for large $R$, so the sum in
\eqref{eq:siteaverage} is $o(1)$. Work first in finite cylinders
and pass to the norm limit of \sect{sec:planealgebra}. Strong
convergence of the time unitaries and then vanishing $\delta$
give \eqref{eq:coarseball}.

\paragraph{Bounded approximations of spin products.}
The bounded plane multipliers in \sect{sec:transversecut}
belong to $\mathcal M(K)$ for the corresponding closed disk $K$,
by their representatives and Theorem~\ref{thm:planealgebra}.
Consequently products of compact smooth spacetime spin smears
on $\mathcal D_\infty$ are limits, in every energy seminorm,
of products of bounded operators. One can prescribe an open
neighbourhood of each smear and use only time translates of
ball measurements lying there with positive clearance. Indeed
apply \eqref{eq:cliplimit} on product tests and the smooth
approximation following it, first partitioning into small
rectangles. The adjoints converge in reversed order.

\paragraph{Cyclicity.}
Choose spacetime boxes about time zero so small that all
the bounded factors above, even after motion at speed $v_0$
from the indicated times, belong to $\mathcal M(B)$ by
\eqref{eq:coarseball}. Real time integrals here are strong
limits of Riemann sums at fixed clipping. The wave products
in such boxes are total on the vacuum by Lemma~\ref{lem:openboxes}.
This proves cyclicity.

\section{Finite readings and information}
\label{sec:tiltinformation}

For commuting algebras on two patches
take any pair of unital completely positive
maps $j,h$ from finite full matrix algebras
into the respective algebras. We call these
maps readings. The vacuum defines a state
on the two finite systems by
\[
            \omega(z\otimes w)
                 =\langle\Omega,j(z)h(w)\Omega\rangle.
\]
Indeed the product map on the finite tensor
algebra is unital completely positive.
For a direct verification, the two block
matrices of images of matrix units are
positive, by complete positivity. Put them
on the joint index space using identities
on the unused indices. They commute, so
their product, the block matrix for the
product map, is positive. This implies
complete positivity by expanding a positive
input as a sum of rank-one matrices and
contracting their indices against this
block matrix. Similarly on independent
copies take the ordinary tensor of the
maps. Denote the finite mutual information
of the state by $I(j,h)$.

\paragraph{Approximating a reading.}
If we can approximate operators in an algebra strongly with
adjoints by uniformly bounded matrices on another system,
then we can approximate all entries of a reading there by a
reading. Approximate the entries of the positive square root
of $[j(e_{ab})]$ to get a block $W$. Write $M=W^*W$,
$S=\sum_a M_{aa}$ and $Q=\max(1,S)^{-1/2}$. Take
\begin{equation}\label{eq:readingunits}
      e_{ab}\longmapsto Q M_{ab} Q
                          +\mathbf1_{a=b=1}(1-Q S Q).
\end{equation}
The block is positive and its diagonal sum is one. Since
$S$ tends strongly to one, polynomial approximation on
bounded intervals gives convergence with adjoints on each
entry. This works on comparison spaces as well, with strong
convergence tested just on the embedded vectors.

\paragraph{Processing both systems.}
For a finite pair $A_1,B_1$, apply a channel to each to obtain
$A_0,B_0$. Write $J_{ij}=I_{\rm q}(A_i:B_j)$. Then
\begin{equation}
               J_{11}+J_{00}\ \ge\ J_{01}+J_{10}.
 \label{eq:tiltsuper}
\end{equation}
For partial traces write $A_1=A_0 A'$ and $B_1=B_0 B'$.
Subtracting the right side from the left gives
$I_{\rm q}(A':A_0 B_1)-I_{\rm q}(A':A_0 B_0)\ge0$
by monotonicity under discarding. For any channel with dual reading $j$,
factor the positive block $[j(e_{ab})]$ as a Gram matrix
$[U_a^*U_b]$. The column $U$ of the $U_a$ is an isometry
since $\sum U_a^*U_a=1$. Thus $j(z)=U^*(z\otimes1)U$.
On states we apply the isometry and discard the extra factor. The isometries preserve all the
entropies before those traces, proving \eqref{eq:tiltsuper}
and monotonicity under either channel.

Complex conjugation in spin coordinates implements time reversal.
Conjugate the input matrices as well to keep the readings linear.
The spectra of the joint state and both marginals are unchanged.

\paragraph{Compression and extension.}
For a nonzero finite-dimensional subspace $E$ use the compression
$k_E$ to $E$ and the reading
\[
             i_E(z)=z\oplus\ell_E(z)\1_{E^\perp}
\]
with any state $\ell_E$ on the matrices on $E$. Both maps are
unital completely positive and $k_E i_E$ is the identity.

\paragraph{An exterior at fixed mesh.}\phantomsection\label{cut:cofinite}
Let $A,C$ be disjoint finite sets of sites and $B$ the rest of
the plane. For any unit vector in the lattice space,
\[
  \sup_{B_0\subset B,\ |B_0|<\infty} I_{\rm q}(A:B_0)
     = I_{\rm q}(A:E)= S(A)+S(AC)-S(C),
\]
where $E$ is the span of the Schmidt vectors on $B$ for the
split $AC:B$. The second equality follows by purity.
Restricting $k_E$ to the matrices on $B_0$ gives a reading,
so $I_{\rm q}(A:B_0)\le I_{\rm q}(A:E)$. Conversely
approximate $i_E$ by readings on finite subsets of $B$
using the exterior approximation after
Lemma~\ref{lem:boundedapproximants} and \eqref{eq:readingunits}.
The output states converge on the fixed pair $A,E$. Continuity
of finite entropy and monotonicity give the reverse inequality.

\section{Representing two algebras on independent copies}
\label{sec:graphsplit}

We will pass from separate realizations of operators to
one channel approximating all measurements in a region.
It suffices to bound the cost of separating two systems
in the approximating states. We use this first on the plane,
and again when the two regions lie on a graph with no
common gap between their shadows.

\begin{theorem}[Separation by finite information]\label{thm:graphsplit}
Let $\mathfrak A,\mathfrak B$ be commuting weakly closed
unital adjoint algebras on a separable Hilbert space
$\mathcal H$ with a unit vector $\Omega$ cyclic for their
join. Suppose every finite list in these algebras admits
uniformly bounded realizations converging strongly with
adjoints, in the sense of \sect{sec:planealgebra}, on two
disjoint finite factors with vacuum information at most
$C$. Use the same pair of factors throughout a list,
with $C$ independent of the list and of the approximation.

There are a separable space $\mathcal L$ and an isometry
$V:\mathcal H\to\mathcal H\otimes\mathcal H\otimes\mathcal L$
such that
\begin{equation}\label{eq:graphisometry}
          (A\otimes B\otimes1)V=V A B
                \qquad(A\in\mathfrak A,\ B\in\mathfrak B).
\end{equation}
In particular
\begin{equation}\label{eq:tiltchannel}
 F(Z)=V^*(Z\otimes1\otimes1)V\in\mathfrak B',
       \qquad F(A)=A\quad(A\in\mathfrak A).
\end{equation}
\end{theorem}

\begin{proof}
Write $X=\sum_i A_i\otimes B_i$ and
$\pi(X)=\sum_i A_i B_i$ on the algebraic tensor product.
The latter is an adjoint representation by commutation.
On the two finite factors write $\rho_n$ for the joint state
and $\sigma_n$ for the product of its marginals. The key is the
following estimate on \emph{one} matrix $X_n$ in both states.
Let $X_n$ be the sum formed from the simultaneous realizations of
the two lists, and put $T_n=X_n^*X_n$. For every $s>0$,
\[
    s\operatorname{Tr}\rho_n T_n
           \le C+\log\operatorname{Tr}\sigma_n e^{sT_n}.
\]
Indeed measure in an eigenbasis of $T_n$. By
\sect{sec:planeentropy} the resulting probability lists $p,q$
satisfy $D(p\mid q)\le C$. Apply nonnegativity of relative
entropy to $p$ and the normalized list $q_i e^{s t_i}$, where
$t_i$ are the eigenvalues.

For this fixed sum $\|T_n\|$ is bounded, possibly depending on
the list. Every polynomial in $T_n$ is a sum of products on
the two factors. Its expectations converge by strong convergence
with adjoints, using the same vacuum on the two sides for
$\rho_n$ and independent vacua for $\sigma_n$. Approximate the
exponential by polynomials. For $\|X\|\le1$ on independent copies,
write $\Omega_2=\Omega^{\otimes2}$. We obtain
\begin{align}
   s\|\pi(X)\Omega\|^2
      &\le C+\log\langle\Omega_2,e^{s X^*X}\Omega_2\rangle\notag\\
      &\le C+\log\big(1+(e^s-1)\|X\Omega_2\|^2\big).
                                                  \label{eq:splitrare}
\end{align}
The last inequality uses the chord of $e^{s t}$ on $[0,1]$.
Only the limiting $X$ needs to be a contraction on the two copies.

\paragraph{Lifting the vacuum functional.}
Let $\omega(X)=\langle\Omega,\pi(X)\Omega\rangle$. We claim
that on the independent copies there is a trace class $J$ with
\begin{equation}\label{eq:tilttrace}
                     \omega(X)=\operatorname{Tr} J X .
\end{equation}
In fact by $\log(1+u)\le u$, rescaling \eqref{eq:splitrare}
gives for arbitrary $X$ and $s>0$
\[
 |\omega(X)|\le\sqrt{C/s}\,\|X\|
                  +\sqrt{(e^s-1)/s}\,\|X\Omega_2\|.
\]
Choose $s$ so that this is at most
$\epsilon\|X\|+C_\epsilon\|X\Omega_2\|$.
Apply Hahn--Banach to the subspace of pairs
$(X,X\Omega_2)$ with this weighted sum norm.
Restrict the extension to the second coordinate.
Thus a vector pairing approximates $\omega$ on the
algebraic unit ball within $\epsilon$.

On a weakly closed adjoint algebra the quotient of trace
class by its annihilator has the algebra as dual, by
trace duality and separation by vector pairings. The
quotient norm of a restricted pairing is therefore its
supremum on the algebra unit ball. For the weak closure
of our tensor product this is also its supremum on the
algebraic ball by Lemma~\ref{lem:boundedapproximants}. Indeed
a trace class pairing is strongly continuous on bounded sets by
finite rank approximation.

By completeness of the quotient the uniform approximation
therefore gives \eqref{eq:tilttrace}.

\paragraph{Constructing the isometry.}
Take the Hermitian part of $J$, which still represents $\omega$. For a vector $\zeta$ purifying $|J|$ on
independent copies with a separable auxiliary space,
\[
   \|\pi(X)\Omega\|^2
      =\operatorname{Tr}J X^*X
      \le\operatorname{Tr}|J| X^*X=\|(X\otimes1)\zeta\|^2 .
\]
Hence $(X\otimes1)\zeta\mapsto\pi(X)\Omega$ extends to a
contraction $W$ with dense range by cyclicity. Take it
zero on the orthogonal complement of the closed span of
the inputs. That span reduces the action by closure
under adjoints, so $W$ intertwines the two actions.
Since $WW^*$ commutes with both algebras, the isometry
in the polar decomposition of $W^*$ satisfies
\eqref{eq:graphisometry}, first on the dense range of
$(WW^*)^{1/2}$ and then everywhere. Setting $A$ or $B$
equal to one gives \eqref{eq:tiltchannel}.
\end{proof}

\subsection{Finite compressions}

The map $F$ also fixes a joint matrix on two copies
when applied to its first factor whenever all first
slices are in $\mathfrak A$. Indeed for second-copy
vectors $u,v$ the slice $X_{uv}$ is defined by
\[
     \langle l,X_{uv}r\rangle
         =\langle l\otimes u,X(r\otimes v)\rangle,
\]
and taking slices commutes with the isometry formula.
Take finite-dimensional $E_n$ increasing to a dense subspace,
with projections $P_n$. Set $k_n=k_{E_n}$ and $j_n=F i_{E_n}$.
These unital completely positive maps satisfy
\begin{equation}
           j_n k_n(A)\longrightarrow A
                   \quad\hbox{strongly with adjoints}
                       \qquad (A\in\mathfrak A).
 \label{eq:tiltfinite}
\end{equation}
Indeed $P_n A P_n\to A$ strongly with adjoints, while the
bounded term on $1-P_n$ tends to zero in the same sense.
Apply the isometry formula \eqref{eq:tiltchannel}. The same
proof works on the first factor of any bounded joint operator
whose first slices lie in $\mathfrak A$. For two such
compressions on separate factors, the term with both projections
converges with adjoint and the other three terms tend to zero,
each supported on $1-P_n$ in at least one factor before applying
the isometries.

\paragraph{Application on a plane.}
Use $\mathcal M(K)$ also on a spacelike plane by transport
from the time-zero plane. This is well-defined by invariance
under plane isometries. Start in the time-zero frame with
$K$ compact or a closed exterior, $\delta>0$ and
$D=\{x:\dist(x,K)\ge\delta/2\}$. If $D$ is empty use
the identity. Otherwise take
$\mathfrak A=\mathcal M(K^{\delta/4})$ and
$\mathfrak B=\mathcal M(D)$. The vacuum is cyclic by
\sect{sec:cyclicball} for nonempty $K$. The two lists
can be realized on separated finite sets by plane recovery
and exterior approximation. Their information is bounded
by Theorem~\ref{thm:planeentropy} at that fixed gap,
enlarging the sets slightly. All weak limits used in
testing recovery on $K^\delta$ belong to $\mathfrak B$.
Thus $\mathfrak B'\subset\mathcal M(K^\delta)$ and
\eqref{eq:tiltfinite} approximates every operator of
$\mathcal M(K)$ by readings in this larger patch.
For empty $K$ take scalar readings.

\section{Joint tests on independent copies}
\label{sec:planeinformation}

Let $K,L$ be disjoint closed plane sets with $K$ compact
and $L$ compact or a closed exterior. A joint matrix on
disjoint sites has two interpretations. One can act on a
single plane, or let the second set act on an independent
copy. With a fixed gap we show how to recover the correlated
expectation from a weak limit on independent copies.

\begin{proposition}[Locality on two copies]\label{prop:planeoutside}
A contraction $X$ on two copies admits lattice realizations
on $K,L$ with vanishing enlargement, converging strongly
with adjoints on every spin sequence giving the law, if
and only if all its slices belong to the corresponding
$\mathcal M(K),\mathcal M(L)$. A weak limit of joint
contractions already has this property. The realizations
can be contractions on finite sets.
\end{proposition}

\begin{proof}
For a weak limit take slices on the lattices against
strongly converging vectors. This gives the necessary
condition by one-copy recovery. Conversely apply
\eqref{eq:tiltfinite} to both legs with an arbitrarily
small enlargement. Compress $X$ on both copies and apply
the two finite readings to this compression. Their tensor product
is unital completely positive, so the resulting approximants
are contractions and converge strongly with adjoints. For each
fixed compression, realize both readings on the corresponding
lattice sets by \eqref{eq:readingunits}. Their tensor product
still preserves the unit ball. A diagonal choice removes the
finite compression and the enlargement.
\end{proof}

Denote the algebra described by the slice condition by
$\mathcal M(K,L)$. Closure under products follows by
multiplying the bounded realizations, and weak closure
follows by slices. Use $\mathbb P$ for the limiting spin law.
There are two expectations on each matrix
$X_R$ of this kind. Write $\omega_{0,R}$ for
the product state, the vacuum of the two
copies. Write $\omega_{1,R}$ for the expectation
of the same matrix on the two disjoint sets
of sites in a single copy. Under weak
convergence to $X$ the first expectation
converges to the product vacuum expectation
$\omega_0(X)$. We claim the second also
has a limit
\begin{equation}
                  \omega_{1,R}(X_R)
                         \longrightarrow \omega_1(X)
 \label{eq:planeinfostate}
\end{equation}
uniquely determined by $X,\mathbb P,K,L$,
even on arbitrary further spin subsequences.
We prove a uniform approximation by vector
pairings for this claim.

In a single copy use symmetric disjoint
separators $S,T$ at a fixed clearance
from $K,L$ respectively, with a further
fixed space between. When $L$ is unbounded
use the outside of a bounded separator
for its opening. The separator surrounds
the compact complement of an open
neighbourhood of $L$, and the observed
sites near $L$ are on its exterior side.
Notation for a set
of spins also denotes their assignment.
Choose the neighbourhoods as finite unions
of boxes with fixed margins. Write $R_K(S)$,
$R_L(T)$ for the conditional matrices in
the opening formula \eqref{eq:openedpair}, on the
actual site sets. Their trace norms are
bounded by a fixed constant. The correlated
matrix is
\[
            \rho=\E R_K(S)\otimes R_L(T).
\]
Use a \emph{single} reading $W_0$ of a collar separating
$S,T$ in the intervening region, with fixed clearances.
Write $\E_w$ for conditioning on $W_0=w$. If $\delta_w$
is the supremum in \eqref{eq:planeinforead} in this bin,
the error in factoring the conditional probability of $s,t$
is at most $\delta_w\Pr(S=s)\Pr(T=t)$. Indeed use the two
assignment indicators divided by their original probabilities.
Multiply by the trace norms of $R_K(s),R_L(t)$ and sum. This gives
\[
  \big\|\E_w[R_K(S)\otimes R_L(T)]
            -\E_w[R_K(S)]\otimes\E_w[R_L(T)]\big\|_1
                                   \le C\delta_w .
\]
The matrices need only have bounded trace norms. Averaging
and using $\E\delta_{W_0}\le\epsilon$ from
Lemma~\ref{lem:finitecollar} yields
\begin{equation}\label{eq:planeinfomixture}
 \left\|\rho-\sum_w\Pr(W_0=w)
       \E_w[R_K(S)]\otimes\E_w[R_L(T)]\right\|_1
                                                \le C\epsilon .
\end{equation}

Let $g_{w,R}$ be the bin probability at the signal on the collar.
For either factor, say $K$, the unnormalized matrix is characterized
by \eqref{eq:planeweights} with $F_\pm=1$ and $L=g_{w,R}$,
\begin{equation}\label{eq:binpairing}
 \Pr(W_0=w)\operatorname{Tr}\big(M\E_w[R_K(S)]\big)
                  =\mathcal I_M(g_{w,R}).
\end{equation}
The probabilities have common positive limits on all sequences
giving $\mathbb P$. Indeed $g_{w,R}$ is a fixed bounded Lipschitz
function of finitely many box integrals, positive by Gaussian
translation in finite dimension.

Approximate $g_{w,R}$ in first mean by finite sums of products
$G_-G_+$ of bounded continuous spin cylinders strictly below
and above the plane in the collar. Use smooth box approximations
omitting a narrow strip about the plane. The pair bound controls
the resulting second-mean error uniformly on fine meshes.
Approximate the resulting function on compact rectangles by
tensor interpolation and clip the arguments to that rectangle,
so the same uniform bound controls the tails. By
\eqref{eq:planeweights} the error in \eqref{eq:binpairing} is
at most a constant times the first-mean error on the entire
matrix unit ball. Each product gives the pairing
$\langle [G_-]_-,M[G_+]_+\rangle$.

Thus in \eqref{eq:planeinfomixture} we may approximate both
unnormalized factors in trace norm by vector pairings, dividing
by the bin probability just once per summand. There are only
finitely many bins at this stage. We have approximated
$\omega_{1,R}$ uniformly on contractions by a fixed finite
sum of pairings on the independent copies with coefficients
having specified limits. This proves \eqref{eq:planeinfostate}.
By Proposition~\ref{prop:planeoutside} the same
finite sums approximate $\omega_1$ uniformly on the
limiting unit ball. In particular $\omega_1$ is weakly
continuous there. The definitions on nested supports
agree by using the same realizing sequence. The functional is a state since
one can realize $X$ strongly with its adjoint
and use positivity on the products.
On simple tensors
\begin{equation}\label{eq:jointtensor}
             \omega_1(A\otimes B)=\langle\Omega,AB\Omega\rangle .
\end{equation}
Indeed choose separate realizations converging strongly with
adjoints on a common sequence. Their product on one copy
converges to $AB$ and their tensor on independent copies to
$A\otimes B$. Thus the two states on images of a pair of
finite readings give precisely its joint law and the product
of its marginals.

For later use, if $X_R\to X$ weakly on the two copies,
with uniformly bounded norms and support as above, then
\begin{equation}\label{eq:planeinfoout}
 \liminf_R\omega_{1,R}(X_R^*X_R)\ge\omega_1(X^*X),
 \qquad
 \liminf_R\omega_{0,R}(X_RX_R^*)\ge\omega_0(XX^*).
\end{equation}
Indeed any further weak limit of $X_R^*X_R$ dominates
$X^*X$ by weak lower semicontinuity on converging
vectors. Apply \eqref{eq:planeinfostate} and positivity.
For the second assertion use the product vacuum vector.

\subsection{Uniform control of the entropy integral}

For the product and joint states on the two copies put
\begin{equation}\label{eq:planeinfoq}
 q_t=\sup_X\big(2\Re\omega_1(X)-\omega_0(XX^*)-
              t\,\omega_1(X^*X)\big)-\frac1{1+t},\qquad t>0 .
\end{equation}
Use the limiting states on $\mathcal M(K,L)$ for $q_t$ and
the finite states on all joint matrices for $q_{t,R}$. Both
lie in $[0,1/(t(1+t))]$ by scalar trials and Cauchy--Schwarz.
In a finite system with joint state $\rho$ and product of
marginals $\sigma$, this is $Q_t(\rho,\sigma)-(1+t)^{-1}$.
Its integral is the information by \eqref{eq:relativeintegral}.

For $M\ge1$ let $q_t^{M}$ denote the same expression, including
the scalar subtraction, with $\|\sqrt t X\|\le M$. The trial
$X=1/(1+t)$ is still allowed. Hence in every system
\begin{equation}\label{eq:trialbound}
     0\le q_t^{M}\le\min\left\{\frac{2M}{\sqrt t},
                                   \frac1{t(1+t)}\right\}.
\end{equation}
This is integrable at both ends. The following bound permits
us to fix $M$ before passing to weak limits.

\begin{lemma}[Bounded trials for information]\label{lem:entropytrials}
Suppose a finite joint state $\rho$ satisfies
$\rho\le C\tau_1\otimes\tau_2$ for some states $\tau_i$.
Use $q_t$ for its integrand in \eqref{eq:planeinfoq}. Then
\begin{equation}\label{eq:smallentropy}
        0\le I-\int_0^\infty q_t^M\,\dd t
         \le 2\log\left(1+\frac{\sqrt C}{2M}\right)
         \le\frac{\sqrt C}{M}.
\end{equation}
The bound is independent of both dimensions.
\end{lemma}

\begin{proof}
Use \eqref{eq:productlift} with $\gamma_i=\rho_i$, $M_*=C$
and $\delta=\sqrt C/(2M)$. Then
$S_\delta\ge\sigma=\rho_1\otimes\rho_2$ and $\rho\le4M^2 S_\delta$.

Take the maximizer $X$ in \eqref{eq:planeinfospec} for $S_\delta$,
vanishing on $\ker\rho$. Let $u,v$ be unit singular vectors with
$Xv=z u$, $X^*u=z v$ and $z=\|X\|>0$. Put
$a=\langle u,S_\delta u\rangle$, $b=\langle v,\rho v\rangle>0$.
Testing $S_\delta X+tX\rho=\rho$ between $u,v$ gives
\[
     z(a+tb)=|\langle u,\rho v\rangle|
                  \le2M\sqrt{ab}\le\frac M{\sqrt t}(a+tb).
\]
Thus $X$ is allowed in the restricted supremum. Its value
can only increase on replacing $S_\delta$ by $\sigma$. Hence
the integrand in \eqref{eq:planeinfolog} is at most $q_t^M$.
That inequality gives \eqref{eq:smallentropy}.
\end{proof}

For fixed separated plane sets the opening estimate before
\eqref{eq:openedinformation} supplies $C$ depending only on
the gap geometry. The same constant works after separate finite
readings, by positivity and preservation of product states.
This includes readings in a closed exterior. Approximate them
strongly with adjoints on finite subsets by
Lemma~\ref{lem:boundedapproximants} and \eqref{eq:readingunits},
using the same separator. Pass the domination to the limit by
compactness of the two finite state spaces. At fixed mesh the
joint expectation in \eqref{eq:planeinfostate} on the exterior
factor is also obtained by bounded strong approximation.

%% file: 21-arcs.tex
\chapter{From a plane to a time graph}\label{ch:arcs}
\begin{chapterguide}
Two information bounds \eqref{eq:striptwo} pay for the two steps of
\road{eq:striprecovery}{recovery}. Attach the far part of the strip
independently, then restore the near part by an isometry. Together
with \eqref{eq:exhaustplane} this gives additivity for the propagation
theorem. For motion on the lattice check \eqref{eq:unitstep} and the
exterior in \eqref{eq:affinegap}.
\par\smallskip
\road{sec:arcconditional}{Information for arbitrary factors}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:stripchannel}{A channel for a thin strip}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:planeadditivity}{Removing slits from plane measurements}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:planeflight}{Propagation at speed one}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:graphtime}{One lattice prescription for a time graph}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:graphstrip}{Simultaneous inclusions of matrix factors}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:graphholes}{Information on a graph at positive separation}.
\end{chapterguide}

\section{Information for arbitrary factors}
\label{sec:arcconditional}

Work first in a finite symmetric free box, on
the transfer plane in the pure state used in
Section~\ref{sec:tapered}. Common pins in that
plane are allowed. We use juxtaposition for
disjoint unions of free sites. Write
\[
 F(P,Q\mid D)=I(P:Q\mid D)
      =S(PD)+S(QD)-S(D)-S(PQD)
\]
for the quantum conditional mutual information.
We recall the elementary rules used below.
It is the increment $I(P:QD)-I(P:D)$, hence
nonnegative, and increments telescope. For the
remaining region $X$ in the pure state,
$F(P,Q\mid D)=F(P,Q\mid X)$ by complementing
each entropy. A channel on either of the first
two systems cannot increase $F$. Indeed for
discarding a factor this is the increment
rule again, and one may use an isometry first
as in Section~\ref{sec:tiltinformation}.

A unital full matrix factor $R$ on $P$ acts on one tensor
factor after a change of basis. Use its matrix units to identify
the ranges of the diagonal units. We include the trivial factor.
Changing a choice inside $P$ may also change the basis.

\paragraph{A common interval for all factors.}
Take disjoint systems $P,W,C$, any factor $R$ in $P$ and
any factors $Z_0,Z_1$ in $W$. With $q_Z(R)=I(R:Z\mid C)$ we have
\begin{equation}\label{eq:factorinterval}
 -q_{Z_0}(P)\le q_{Z_1}(R)-q_{Z_0}(R)
                   \le q_W(P)-q_{Z_0}(P).
\end{equation}
Indeed $q_{Z_0}(R)$ and $q_W(R)-q_{Z_0}(R)$ both increase
when $R$ is enlarged to $P$. For the second quantity write
$W=Z_0Z_0'$ and use $I(R:Z_0'\mid C Z_0)$. The interval in
\eqref{eq:factorinterval} has length $q_W(P)$ regardless of $R$.
In particular for any two choices $R_i$ in $P$,
\begin{equation}\label{eq:factoralternating}
 \left|\sum_{i,j=0}^1(-1)^{i+j} S(C R_i Z_j)\right|
   =\left|\sum_{i,j=0}^1(-1)^{i+j}q_{Z_j}(R_i)\right|
   \le I(P:W\mid C).
\end{equation}
The single-index terms cancel. Equality holds for trivial
$R_0,Z_0$ and $R_1=P$, $Z_1=W$.

In \sect{sec:graphends} the second system changes when we
open a slit. We will bracket its information for all $R$ by
comparing on two fixed, nested exteriors. In
Lemma~\ref{lem:wholeband} the two choices on each side act
on a single graph, so \eqref{eq:factoralternating} applies
directly.

\section{A channel for a thin strip}
\label{sec:stripchannel}

We will recover a strip $W$ from a system $A$ and spin readings
near the places where $W$ approaches $A$. Split $W$ once into
a near part $B$ and a far part $T$. At each outcome use the
following pure state calculation. Write $d$ for the distance
between purifications in \eqref{eq:purifiedgap}.

\subsection{The two costs of recovery}

\begin{theorem}\label{thm:stripchannel}
Let the state on $A W Z$ be pure, with $W=B T$, $Z=K X$.
Put
\begin{equation}\label{eq:striptwo}
          \eta_1=I(B:Z),\qquad \eta_2=I(T:A K).
\end{equation}
Then
\begin{equation}\label{eq:stripchannel}
                  I(K:W\mid A)\le\eta_1+\eta_2 .
\end{equation}
There is a channel from $A$ to $A W$ which reproduces the joint
state with $K$ within $\sqrt{\eta_1}+\sqrt{\eta_2}$ in $d$.
\end{theorem}

\begin{proof}
Add $T$ first. Complement the conditioning in the second term,
giving
\[
  I(K:W\mid A)
      = I(K:T\mid A)+I(K:B\mid A T)
      = I(K:T\mid A)+I(K:B\mid X)\le\eta_2+\eta_1 .
\]
The last step uses the chain rule.

The channel makes these same two additions. First attach
$\rho_T$ independently, at cost
$d(\rho_{A K}\otimes\rho_T,\rho_{A K T})\le\sqrt{\eta_2}$.
To restore $B$, let $\psi$ be the full vector and $\beta_{BB'}$
a purification of $\rho_B$. Compare two states on $B Z$,
\[
    \rho_{BZ}\ \text{purified by }\psi_{A B T Z},\qquad
    \rho_B\otimes\rho_Z\ \text{purified by }
      \beta_{BB'}\otimes\psi_{\widehat A\widehat B\widehat T Z}.
\]
The hats denote fresh copies. By \eqref{eq:purifiedgap} an isometry
$V:A T\to B'\widehat A\widehat B\widehat T$ takes the first vector
within $\sqrt{\eta_1}$ of the second, acting trivially on $B Z$.
Trace out $B B'$ and drop the hats. Thus, with
$\mathcal R(\cdot)=\operatorname{Tr}_{B'} V(\cdot)V^*$,
\begin{equation}\label{eq:striprecovery}
       d\big(\mathcal R(\rho_{A T Z}),\rho_{A B T Z}\big)
                  \le\sqrt{\eta_1}.
\end{equation}
Apply $\mathcal R$ on $A T$ after the first addition.
Restriction to $K\subset Z$, contraction under $\mathcal R$
and the triangle inequality give the result.
\end{proof}

\subsection{A buffer which may itself be slit}

In a finite symmetric free box with arbitrary common plane pins,
let $K,S^+$ be disjoint sets of free sites and $S\subset S^+$.
Remove $W\subset S^+$ from the available measurements, writing
\[
      Y=S^+\setminus W,\qquad A=S\setminus W .
\]
For $R\ge1$, $1/R\le h\le1$, suppose $W$ has diameter at most $M_0 R$
and can be covered by $M_0 R/s$ squares of radius $s$ at every $hR\le s\le R$.
Require that for every $x\in W$,
\begin{equation}\label{eq:stripgeometry}
    \dist(x,K)\ge cR,\qquad
    \max\{\dist(x,A),\dist(x,(S^+)^c)\}\ge cR .
\end{equation}
Complements are in the free sites. In particular it suffices that
\begin{equation}\label{eq:erasebuffer}
  \dist(K,W)\ge cR,\qquad
  \dist(S,(K S^+)^c)\ge 2cR .
\end{equation}
Indeed if $x$ is within $cR$ of $S$, the triangle inequality
gives the clearance from $(K S^+)^c$. The strip may cross both
boundaries of the buffer, and $K$ may touch $S$ away from $W$.

\begin{proposition}\label{prop:planeerase}
Under \eqref{eq:stripgeometry}, uniformly for all matrix factors
$R_0$ of $K$,
\begin{equation}\label{eq:planeerase}
              I(R_0:S)\le I(R_0:Y)+C h^\lambda .
\end{equation}
There is a channel on $Y$ with output $S$ reproducing its joint
state with $K$ to trace norm error at most $C h^{\lambda/2}$.
Here $\lambda$ is as in Theorem~\ref{thm:tapered} and $C$ depends
only on $c,M_0$. Both conclusions hold for finite sets in the
infinite transfer state.
\end{proposition}

\begin{proof}
Split $W=B T$ at distance $cR$ from $A$, taking the ties
in $T$. Measure the spins within distance $cR$ of $B$ in
$Y\setminus A$, with classical output $y$. At each outcome the
state on $A W Z$ is pure, where $Z$ consists of all remaining
unmeasured sites outside $A W$, including $K$. By construction
\[
               \dist(B,Z)\ge cR,\qquad
               \dist(T,A K)\ge cR .
\]
Thus $\eta_1,\eta_2$ in \eqref{eq:striptwo} are at most $C h^\lambda$
by Theorem~\ref{thm:tapered} with the pins $y$ and one band.
For widths outside its range use \eqref{eq:arcclear} with the
fixed ratio of clearance to diameter.

Enlarge $S$ to $A W$ and include the outcome $y$. On $Y$ retain
just $A$ and the same outcome. Its information cancels, giving
\begin{equation}\label{eq:stripincrement}
  I(R_0:S)-I(R_0:Y)
       \le \E_y I(R_0:W\mid A)_y\le \E_y I(K:W\mid A)_y .
\end{equation}
Only the last step enlarges the factor. This makes the bound
uniform even if the choices of $R_0$ do not commute.
Theorem~\ref{thm:stripchannel} gives \eqref{eq:planeerase}
and a channel on $A$ for each $y$. Discard the output outside
$S$ and forget $y$. The targets mix to the original state on $K S$,
since the measured sites miss $K S$. Use \eqref{eq:purifiedgap}
and convexity of the trace norm.

Both comparisons are local. The ordinary site factors are needed
only within $5cR$ of $W$. Farther away we can make an arbitrary
unitary change of basis before forming the systems. Indeed all
measured spins are physical. In either information in
\eqref{eq:striptwo} enlarge the remote factors to all physical
sites beyond the clearance and discard afterwards.

For the infinite transfer state take the finite-volume limit
on the fixed sets. Take a convergent subsequence of the channels,
since their dimensions are fixed and complete positivity and
trace preservation pass to the limit. For finite $S^+$ an
infinite $K$ is also allowed. Exhaust it by finite subsets,
preserving \eqref{eq:stripgeometry}, and take another limit of
channels. The bound for joint expectations applies on the whole
exterior factor when $K$ is cofinite by bounded strong approximation
as in \sect{sec:planeoutside}.
\end{proof}

\section{Removing slits from plane measurements}
\label{sec:planeadditivity}

Throughout, a closed patch means a compact set or a closed set
with bounded complement. At positive distance the distinction
between open and closed neighbourhoods in support bounds can be
made by reducing the margins.

\subsection{Truncating an entire exterior}

Let $L$ be closed with bounded nonempty open complement.
On the limiting plane,
\begin{equation}\label{eq:exhaustplane}
              \mathcal M(L)=
                   \bigvee_{l\ge 1}\mathcal M(L\cap Q_l).
\end{equation}
Use plane squares for $Q_l$. The join is the weakly closed
algebra generated by the indicated algebras.

\begin{proof}
Fix a contraction $D\in\mathcal M(L)$ and its finite lattice
realizations $D_R$ with vanishing enlargement. In a large
finite transfer box let $S$ comprise all plane sites of this
enlargement, $W=S\setminus Q_{lR}$ and $Y=S\setminus W$.
Choose $l$ large enough that the complement $S^c$ lies inside
a fixed square of rescaled radius less than $l/2$. Uniformly
in the box,
\[
                I(S^c:W)\le C_L l^{-p_-/2}
\]
by Theorem~\ref{thm:planeentropy}. Thus the marginal on
$S^c W$ is within $C_L l^{-p_-/4}$ of the product of its
marginals in the distance \eqref{eq:purifiedgap}.

Use \eqref{eq:striprecovery} with $A=Y$, $T$ empty, $B=W$
and $Z=S^c$. The resulting channel from $Y$ to $S$ has trace
error at most $2 C_L l^{-p_-/4}$ on the joint state with $S^c$.
Pull $D_R$ back through this channel. The resulting contraction
on $Y$ has that error in vacuum pairings with \emph{every}
contraction on $S^c$.

Pass first to the infinite transfer state at fixed $R,l$.
Take the boxes to contain the support of $D_R$ and use
compactness on the fixed finite $Y$. Next take a weak limit
as $R\to\infty$ at fixed $l$. By Theorem~\ref{thm:planealgebra}
this gives $D_l\in\mathcal M(L\cap Q_l)$, since any accumulation
point of the rescaled supports lies in this compact intersection.
For contractions $C,E$ in a fixed closed ball strictly in
$L^c$, strong recovery with adjoints on $S^c$ gives
\[
            |\langle C\Omega,(D-D_l)E\Omega\rangle|
                               \le 2 C_L l^{-p_-/4}.
\]
Here we use commutation on the lattice to put the two ball
measurements together. Cyclicity on the ball and the common
norm bound give weak convergence $D_l\to D$, proving
\eqref{eq:exhaustplane}.
\end{proof}

\subsection{Two separated parts of one plane}

We give the version needed also for time graphs. Let $L_1,L_2$
be disjoint closed sets as in \sect{sec:planeinformation},
with $L_1$ compact. In the second set allow only a matrix
subfactor at each mesh, and let $\mathfrak B$ be the weakly
closed adjoint algebra generated by \emph{all} subsequential
weak limits of contractions on those subfactors. Allow
vanishing enlargements on both sides. Then every weak
limit of joint contractions on one plane belongs to
\begin{equation}
              \mathcal M(L_1^\delta)\vee\mathfrak B
       \ \subset\ \mathcal M(L_1^\delta)\vee\mathcal M(L_2)
                                      \qquad(\delta>0).
 \label{eq:planeseparatedjoin}
\end{equation}
In particular one may use the full site matrices. For an
exterior, arbitrary finite subfactors of the whole exterior
factor are allowed, since \eqref{eq:planeinfostate} holds
on that factor by bounded strong approximation at each mesh.
For an empty set use the scalar algebra.

\begin{proof}
Assume both sets nonempty. Choose a closed ball $B$ with
interior and clearance from both sets and decrease $\delta$
to preserve all gaps. Pass to a weak limit $X$ of the
same contractions on two independent copies. Every slice
acting on the second copy belongs to $\mathfrak B$. Indeed
take the slice before passing to the limit, against strongly
converging vectors on the first copy. Similarly the first
slices belong to $\mathcal M(L_1)$.

For contractions $D,E\in\mathcal M(B)$ the matrix element
of the original one-copy limit between $D\Omega,E\Omega$ is
\[
                    \omega_1\big((D^*E\otimes1)X\big)
\]
on the patches $B\cup L_1^\delta,L_2$. Recover the ball
operators strongly with adjoints and use \eqref{eq:planeinfostate}.
This also computes the pairings of products of operators on
the separated sets, by recovering their factors separately.

Apply \eqref{eq:tiltfinite} to $X$ on the first copy alone.
We get contractions converging strongly with adjoints,
each a finite sum in $\mathcal M(L_1^\delta)\otimes\mathfrak B$.
Indeed on the second copy only slices of $X$ occur.
On replacing tensors by products on one copy the sums
remain contractions by the isometry \eqref{eq:graphisometry}
for these separated plane patches, enlarged slightly to
ensure cyclicity. Their pairings converge to the displayed
one by bounded weak continuity of $\omega_1$. Cyclicity on
$B$ now gives the first inclusion in \eqref{eq:planeseparatedjoin}.
The second is one-copy recovery.
\end{proof}

\subsection{An open cover}

Use $\mathcal M^\circ(O)$ for the weakly
closed algebra generated by all
$\mathcal M(L)$ with $L$ a closed patch
in $O$ at positive distance from $O^c$.

\begin{theorem}[An open cover with segments removed]\label{thm:planeadditivity}
On any spacelike plane let $S$ be compact or a closed exterior
with nonempty complement. If open sets $O_1,\ldots,O_n$ cover $S$
and $Z$ is a finite union of closed line segments and points,
possibly empty, then
\begin{equation}
        \mathcal M(S)\subset\bigvee_i \mathcal M^\circ(O_i\setminus Z).
 \label{eq:planecover}
\end{equation}
In particular for a closed ball $B$ in a larger open ball $D$,
\begin{equation}\label{eq:planetorn}
               \mathcal M(B)\subset\mathcal M^\circ(D\setminus Z).
\end{equation}
\end{theorem}

\begin{proof}
Use the rest frame. By \eqref{eq:exhaustplane} it suffices
to prove the compact case. Start with two open sets, allowing
the same one twice. Keep a closed ball $B$ of
positive radius at a gap from $S$ and a small fixed neighbourhood
of $S$ still covered by the two sets and still away from $B$.
Choose a square grid so fine that each closed cell meeting
this neighbourhood lies with a positive margin inside one
of the open sets. Assign each such cell to one of them.

Let $X$ be a contraction in $\mathcal M(S)$,
and realize it by lattice contractions $X_R$
on finite sets in vanishing neighbourhoods.
Use Proposition~\ref{prop:planeerase} with
$K$ the lattice sites of $B$ and with its
$S$ the actual finite supports. Enlarge
these supports by a small fixed distance
in rescaled units, inside the chosen
neighbourhood, for $S^+$. Remove from $S^+$
all sites $W$ within distance $h$ in rescaled units of
$Z$ or the finitely many grid edges in use. The covering
bound holds with a constant depending only on the fixed
segments, points and grid. Take $h$ small
and fixed and then $R$ large. Apply the dual
channel of the proposition to $X_R$. We
obtain contractions on the remaining sites
whose vacuum pairings against \emph{all}
contractions on $K$ differ from the original
ones by at most $C h^{\lambda/2}$. This also
bounds the errors between two preparations
by contractions on $K$, by taking the product
there. Both the old and new supports miss $K$.

The remaining sites lie in two closed patches
with positive separation at fixed $h$,
each with a margin in its assigned $O_i\setminus Z$.
Indeed take the closed cells with the same strips and
point neighbourhoods of half the width removed. Hence a weak
limit of the new contractions belongs to
the right hand side of \eqref{eq:planecover}
by \eqref{eq:planeseparatedjoin}, allowing
sufficiently small enlargement. For the
pairings use strong recovery on a slightly
smaller ball inside $B$. As $h$ decreases
to zero these limits converge weakly to $X$
by the density on that ball and uniform
boundedness. This proves \eqref{eq:planecover}
for two sets. Empty pieces can be omitted.

For more sets group all but one, working within a bounded
neighbourhood of $S$. Apply the assertion again to the closed
supports in the grouped open set.
\end{proof}

\section{Propagation at speed one}
\label{sec:planeflight}

The preliminary bound \eqref{eq:coarseball} used lattice locality
to obtain speed $8\pi$. We now identify the exact
geometric inclusion. The two further inputs are the
test on opposite wedges (Lemma~\ref{lem:twowedges}) and
the open cover just proved.

For a spacetime set $D$ put
\[
     \operatorname{Sh}(D)=
       \bigcup_{(s,x)\in D}\{y: |y-x|\le |s|\}.
\]
This is the set it reaches on the time-zero plane at speed one,
called its shadow. We also write $K$ for $\{0\}\times K$
in a spacetime argument.

\begin{theorem}\label{thm:planeflight}
For every compact plane set
$K$ and time-orientation preserving Poincar\'e
motion $\Gamma$,
\begin{equation}
       \alpha_\Gamma \mathcal M(K)
                      \ \subset\ \mathcal M(
                          \operatorname{Sh}(\Gamma K)).
 \label{eq:planeflight}
\end{equation}
In particular a time translation by $s$
needs only the $|s|$ neighbourhood. The
statement applies to all the bounded
measurements of the scaling limit. No
equality between the speed in the lattice
operator estimate and the physical speed
is assumed.
\end{theorem}

\begin{proof}
First take any two compact plane patches whose images
in spacetime are pairwise spacelike separated. We claim
their transported algebras commute. For each pair of points
choose opposite open wedges containing them. Indeed take
the two points to equal times and put the edge through
their midpoint perpendicular to their difference in that
plane. This works throughout a product of neighbourhoods.
By compactness cover the two patches by sufficiently
small open balls so that every pair of closed balls used,
one on each side, is carried into some such pair of
opposite wedges. One can take a Lebesgue number for the
product cover before choosing the radii. The assertion
now follows from Lemma~\ref{lem:twowedges} on the closed
balls and Theorem~\ref{thm:planeadditivity}. By
\eqref{eq:exhaustplane} we may also take one patch to
be a closed exterior with nonempty complement.

Set $F=\operatorname{Sh}(\Gamma K)$. This is compact.
All points on the time-zero plane at distance at least
$\delta>0$ from $F$ are spacelike to $\Gamma K$. Any
weak limit of testing contractions there belongs to the
algebra of that exterior by \sect{sec:planeoutside}.
The commutation just proved applies for each $\delta$,
so recovery in \sect{sec:planealgebra} gives
\eqref{eq:planeflight}. The empty patch has only scalars.
\end{proof}

\begin{corollary}\label{cor:planeoutsideflight}
The same support rule holds
for a closed plane set $L$ with bounded
complement. A bounded measurement in a
transformed patch and one in a second
patch commute if the patches are spacelike
separated with one compact, also when the
two planes differ. In particular a measurement
in a tilted disk can be made inside any
plane disk whose open causal diamond contains
the tilted disk.
\end{corollary}
\begin{proof}
For $L$ as stated, $F=\operatorname{Sh}(\Gamma L)$
is closed with bounded complement. Under a boost with
rapidity $\beta$ the shadows of points going to infinity
go to infinity since $\cosh\beta>|\sinh\beta|$, and the
projected centres cover the plane except for a bounded set.
If $L$ has nonempty complement apply the theorem to its
compact truncations and use \eqref{eq:exhaustplane}.
For the full plane the inclusion is automatic. Commutation
was proved above. The open causal diamond of a disk $B(x,r)$
is $|s|+|y-x|<r$, which gives the last assertion.
\end{proof}

\paragraph{Smooth preparations in a ball.}\phantomsection\label{sec:smoothball}
The shadow of a smaller closed
ball under every sufficiently small Poincar\'e motion is
in the given ball. Smear bounded operators on the smaller
ball by smooth compact group kernels near the identity.
The smeared operators belong to the larger ball algebra,
by \eqref{eq:planeflight} and weak closure. They are norm
smooth under the group and preserve every energy domain.
Their vacuum vectors are dense in the smooth topology.
Indeed convolutions with an approximate identity converge in
every smooth seminorm on smooth vectors. For a fixed kernel
each such seminorm after convolution is bounded by a constant
times the Hilbert norm before convolution, by differentiating
the kernel. Use cyclicity on the smaller ball
(\sect{sec:cyclicball}) before convolution.

\section{One lattice prescription for a time graph}
\label{sec:graphtime}

We use the same lattice motion both for convergence of
local algebras and for averages over scales. Work first in
a finite free spatial box. Take the pure spin state on its
transfer plane by sending the two time boundaries to
infinity. The estimates with plane pins hold by this limit,
at each fixed spatial box. Here lengths and wave times are
in lattice units. $H$ denotes the time generator on this
box and $H_E$ the free generator on $E$, acting trivially
on the other sites. Full time translations preserve the state.

For a real function $f$ with small Lipschitz constant and
$0\le q<1$ choose an integer $m\le\min(f+q)$ and set
\begin{align}
        E_j&=\{f+q\ge j\},\qquad
        V_q(f)= e^{\mathrm i m H}
               \prod_{j>m}^{\longrightarrow}
                                    e^{\mathrm i H_{E_j}} .
 \label{eq:affineup}
\end{align}
Indices increase to the right, so only
finitely many factors need be used. Extra
initial steps are full steps and cancel,
giving independence of $m$. Denote by
$S_{q,f},I_{q,f}$ the entropy and information
of factors conjugated by $V_q(f)$, and use
the same notation after taking infinite
volume for finite sets. Adding a constant
$b$ to $f$ is equivalent to changing $q$
to the fractional part of $q+b$ and
postcomposing the action by full translation
through the integer part. Thus the mean in
uniform $q$ is unchanged, including for
joint calculations at the same placement.

\begin{theorem}[Locality of the graph motion]\label{thm:graphtime}
For an absolute sufficiently small slope bound write
$W_f(t)=e^{-\mathrm i t H}V_q(f)$. On a contraction at
site $z$, each of the following conjugations has a
contraction approximant on the ball of the stated radius,
with error $C e^{-c L}$ in norm for $L\ge1$,
\begin{align}
 W_f(t),\, W_f(t)^* &:\qquad C(|t-f(z)|+L),\notag\\
              V_{q'}(g)^* V_q(f)&:\qquad C(|g(z)-f(z)|+L).
 \label{eq:unitstep}
\end{align}
For $q'=q$ the actions of $V_q(f)$ and $V_q(g)$ agree at
$z$ to the same accuracy if $f=g$ on the $C L$ ball there.
In particular on a constant part of $f$ use the full time
translation by $\lfloor f(z)+q\rfloor$. All bounds are
independent of the range of times and the size of the box.
\end{theorem}

\begin{proof}
We first allow arbitrary free sets in successive steps.
For a step $\alpha$ of either sign and length at most one, the
site variations of \eqref{eq:siteaverage} satisfy
\begin{equation}\label{eq:steplocal}
                  d_x(\alpha T)\le C\sum_y e^{-c|x-y|}d_y(T).
\end{equation}
Indeed expand $\alpha^{-1}(u_x)$ for a site unitary into
successive differences of its averages $P_{B_j(x)}$ over
the exteriors of balls, starting with radius zero. The term
at integer radius $j$ has norm at most $C e^{-c j}$ by
Theorem~\ref{thm:operator} against every exterior unitary.
One may set the couplings to unused sites to zero and cancel
their on-site rotations. Commuting the expansion with $T$
costs at most
$C\sum_{j\ge0}e^{-c j}\sum_{|y-x|\le j}d_y(T)$ by
\eqref{eq:siteaverage}. Summing first in $j$ proves the claim.

For $0<c_0<c$ each step thus multiplies
$\sum_x e^{c_0|x-z|}d_x(T)$ by at most a constant.
After $n$ steps on arbitrary free sets a contraction initially
in $B_a(z)$ can be localized to $B_s(z)$ with error at most
\begin{equation}\label{eq:stringlocal}
                  C(1+a)^2 e^{C_0 n-c_0(s-a)}
\end{equation}
by \eqref{eq:siteaverage}. Also if two free sets agree on
$B_{a+b}(z)$ the one-step actions on $B_a(z)$ differ by
at most $C(1+a+b)^2 e^{-c b}$ on contractions. For this use
\eqref{eq:timecut} to cut the crossing bonds in each set.

\paragraph{Descending steps.}
In the prescribed motion start at $m$ in \eqref{eq:affineup},
so it suffices to treat nonnegative $s=f(z)+q-m$
and time $t'=t-m$. Number the steps above $m$ from one.
In the forward action only indices up to $\lfloor s\rfloor$ matter,
in decreasing order. Keep the first $\lceil L\rceil$
of these or all if fewer. The result is
localized within $v L$ with the asserted
error for fixed sufficiently large $v$ by \eqref{eq:stringlocal}.
In this part of the string one may truncate
all steps to the same ball of radius $3v L$
by the preceding bounds and telescoping.
For each remaining step $j$ replace it by
full evolution. In the comparison, earlier
actions in the decreasing order can be
localized within $v(s-j+1)$ by the string
bound. The region at $j$ contains a ball
of radius $(s-j)/\operatorname{Lip} f$,
so the errors are summable with total at
most $C e^{-c L}$ on decreasing the slope
bound. After recentering, the full time
left over is at most $|t'-s|+L+2$ in modulus.
These estimates prove the forward bound
and local agreement, since the truncated part uses
only the values in a ball of radius $C L$, and the full
evolution before it is the same for both choices made
with a common $m$. Compare with a constant graph to
obtain the plateau assertion.

\paragraph{Ascending steps.}
For the inverse, start with the full time $t'$ and cancel
steps in increasing order while $j\le s-(|t'-s|+L)$.
Before each cancellation the remaining full time is
$t'-j+1$, of modulus at most $2(s-j)+1$. The preceding
clearance again gives a summable error. On stopping, the
time left has modulus at most $2(|t'-s|+L)+1$. Use the
string bound through step $\lceil s+|t'-s|+L\rceil$.
The radius now costs $C(|t'-s|+L)$. All later steps miss
that ball for small slope. Since $|t'-s|\le |t-f(z)|+1$,
this proves the first line of \eqref{eq:unitstep}.
For the second line recenter both actions at $f(z)$.
The intermediate ball has radius $O(L)$, so the cost of
using the inverse estimate on that ball is polynomial
in $L$, absorbed in the exponential. Indeed the pullback
of any unitary outside the final ball has $d_x\le C e^{-cL}$
at each intermediate site $x$. Use \eqref{eq:siteaverage}
to commute it past the entire intermediate contraction and
average over exterior unitaries.
\end{proof}

\section{Simultaneous inclusions of matrix factors}
\label{sec:graphstrip}

We use \eqref{eq:unitstep} on groups of sites. For patches
of diameter $O(R)$ take $L=\log^2(2+R)$ and call a norm
error $O(e^{-c L})$ negligible. We can decrease $c>0$ to
absorb a polynomial in $R$. For a large fixed multiple
of $L$ the estimates hold at that multiple as well.

\paragraph{From sites to factors.}
If two actions agree up to errors $\eta_i$ on each site
$i$ in a list, average the relative unitary by conjugation
successively over these site factors. The result commutes
with the whole list and differs in norm by at most
$\sum_i\eta_i$. Indeed the averages are commuting
contractions. Taking the polar unitary gives an exactly
commuting unitary with error at most twice the sum for
small errors. In particular a constant part, after
recentering in time, gives exactly the physical sites
inside its margin up to negligible unitary correction.
If two graphs with a common step origin differ only on
a patch of diameter $O(R)$, their relative unitary can be
localized to its $C L$ neighbourhood up to negligible
error. Use the agreement bound outside this neighbourhood
with exponentially decreasing errors in the distance to
the patch. Their sum beyond distance $b\ge C L$ is at
most $C(1+R+b)^2 e^{-c b}$ regardless of the size of the box.

If individual site actions are within $\eta_i$ of a target
factor, the whole input unit ball is within $4\sum_i\eta_i$
of the target unit ball. A unitary in the target commutant
pulls back to an operator with $d_i\le 2\eta_i$. Use
\eqref{eq:siteaverage} on the input and average over the
target commutant. For an infinite exterior we can take weak limits
of finite averages since the finite matrices generate it.

\begin{lemma}[Simultaneous correction]\label{lem:graphrep}
Let $\pi_i$ be commuting unital representations of one or two
finite full matrix algebras on a tensor product, with disjoint
target tensor factors. Suppose the unit ball of each image is within
$\eta$ in norm of the unit ball of its target. For small $\eta$
there is a single unitary $U$ with
\begin{equation}
       \|U-1\|\le C\eta,\qquad
       U\pi_i(a)U^*=\rho_i(a)\otimes 1
 \label{eq:graphrep}
\end{equation}
for representations $\rho_i$ on the respective factors,
with identities on their complements. One image already in
place can be kept fixed.
\end{lemma}

\begin{proof}
For one algebra write $Qx=x\otimes v$ with $v$ a unit
vector on the complementary system. The projection $P=QQ^*$
commutes with the target. Thus $\|[P,\pi(u)]\|\le2\eta$
for source unitaries. Average $P$ under their images to
get a positive contraction in the commutant within $2\eta$
of $P$. One may average over the finite spanning group
generated by a cyclic shift and the diagonal matrix of
successive roots of unity. The spectrum of the average
lies within $2\eta$ of $\{0,1\}$, so its spectral projection
$P'$ above $1/2$ is within $4\eta$ of $P$.

The isometry $Q'=P'Q(Q^*P'Q)^{-1/2}$ differs from $Q$ by
$O(\eta)$ and has range $P'$ since $\|P'-P\|<1$. Hence
$\rho(a)=Q'^*\pi(a)Q'$ is a representation. If $\pi(a)$
is within $\eta$ of $b\otimes1$ for a contraction $b$,
then $Q^*\pi(a)Q$ is within $\eta$ of $b$. It follows that
$\|\pi(a)-\rho(a)\otimes1\|\le C\eta$ on the source unit
ball. If the given image lies in the target, take it unchanged.

For the joint representations $\pi,\rho$ the same bound
holds on products of group elements. Average $\rho(u)\pi(u)^*$
over the product group. This gives an intertwiner within
$C\eta$ of one on the ambient space. Its polar unitary
still intertwines, since the absolute value commutes with
$\pi$. This proves \eqref{eq:graphrep} and gives norm
control on the \emph{whole} joint unit ball.
\end{proof}

\paragraph{Entropy errors.}
We need continuity uniform in the size of an unobserved system.
For states on finite factors $K,L$ let $m=\dim K$ and
$S(K\mid L)=S(KL)-S(L)$. In the distance \eqref{eq:purifiedgap},
\begin{equation}\label{eq:graphcontinuity}
   \big|S(K\mid L)_\rho-S(K\mid L)_{\rho'}\big|
       \le 2\operatorname{arcosh}(m)\,d(\rho,\rho').
\end{equation}
Take $L$ trivial for entropy alone. For $I(K:L)$ double the
bound, since the distance decreases under restriction.

Join minimizing purifications by the straight segment $\psi$.
Its marginal $\omega$ on $KL$ has mass at most one. Put
$\sigma=\1_K\otimes\omega_L$. By \eqref{eq:stateorder},
$\omega\le m\sigma$. Write $(a_i,u_i)$ and $(b_j,v_j)$ for
eigenvalues and orthonormal eigenvectors of $\omega,\sigma$.
Give $Z=\log(a_i/b_j)$ weight $p_{ij}=a_i|\langle u_i,v_j\rangle|^2$
on each pair of positive weight. The order bound ensures $b_j>0$
there. Put the missing mass at zero. Then
\[
  \sum_{p_{ij}>0}p_{ij}\frac{a_i}{b_j}
     =\operatorname{Tr}\omega\sigma^{-1}\omega
     \le m\operatorname{Tr}\omega,\qquad
  \sum_{p_{ij}>0}p_{ij}\frac{b_j}{a_i}
     \le\operatorname{Tr}\sigma=m\operatorname{Tr}\omega .
\]
Indeed $\|\sigma^{-1/2}\omega^{1/2}\|^2\le m$ on the support
of $\sigma$. Thus $\mathbb E\cosh Z\le m$. Convexity of
$x\mapsto\cosh\sqrt x$ on $[0,\infty)$ by its series gives
$\mathbb E Z^2\le\operatorname{arcosh}^2(m)$.

For $\epsilon>0$ put $S_\epsilon(D)=-\operatorname{Tr}
(D+\epsilon\1)\log(D+\epsilon\1)$. Differentiate
$S_\epsilon(\omega)-S_\epsilon(\omega_L)$ along the segment.
The two terms from the $1$ in $(x\log x)'=1+\log x$ cancel, leaving
$-2\operatorname{Re}\langle\dot\psi,H_\epsilon\psi\rangle$ with
$H_\epsilon=\log(\omega+\epsilon\1)-\log(\sigma+\epsilon\1)$
acting on $KL$. The trace differentiation rule follows by
polynomial approximation of the scalar derivative. Expanding in
the two bases,
\begin{equation}\label{eq:entropygradient}
  \|H_\epsilon\psi\|^2
    =\sum_{i,j}p_{ij}
      \big|\log(a_i+\epsilon)-\log(b_j+\epsilon)\big|^2
    \le\mathbb E Z^2 .
\end{equation}
Integrate along the segment of length $d(\rho,\rho')$ and let
$\epsilon\downarrow0$. This proves \eqref{eq:graphcontinuity}
also for singular states.

A unitary supported on a set $D$ of sites at norm distance $e$
from the identity changes the entropy of \emph{any} set $X$ by
at most
\begin{equation}\label{eq:localshell}
       2\operatorname{arcosh}(2^{|D\cap X|})\,e\le C e |D\cap X|.
\end{equation}
Indeed the marginal on $X\setminus D$ is unchanged and a
purifying vector moves by at most $e$. Use \eqref{eq:graphcontinuity}
on $X\cap D$ given $X\setminus D$. Three such costs suffice for
mutual information. Also, when one region has $O(R^2)$ sites,
a negligible error in trace norm costs negligible information
by \eqref{eq:purifiedgap} and \eqref{eq:graphcontinuity},
uniformly in the other region.

In particular suppose a unitary $U$ admits unitaries $U_j$
on concentric disks of radii $C j$ with $\|U-U_j\|\le C e^{-c j}$ for
integers $j\ge m$. In a fixed state replacing conjugation by
$U$ with conjugation by $U_m$ changes any such information by
$O(e^{-c' m})$. Apply \eqref{eq:localshell} to
$U_{j+1}^*U_j$ in the site coordinates and sum
$C(1+j)^2 e^{-c j}$. We work first in finite boxes,
so continuity suffices at the end of this sum.

\subsection{Infinite volume}

For fixed bounded observations and times
on bounded sets, the finite-box states on
the observations have a limit. First cut
the times to a bounded interval and give
them bounded support, retaining the same
values on a large ball and the same small
slope bound up to a fixed factor. This is
possible for an affine time by clipping
and a cutoff with a sufficiently wide
transition. More generally one can use
a Lipschitz extension with zero prescribed
outside a sufficiently large ball.
The agreement estimate bounds the change
of any one site action exponentially in
the ball margin. The error on the state
of the observations tends to zero as well,
by averaging over their sites as above. With fixed
cutoff there are boundedly many steps.
Truncation to large balls in the string
bound of Theorem~\ref{thm:graphtime} and
in the one-step comparison there gives
local approximants independent of the
box, with arbitrarily small errors.
Use ordinary local convergence on these,
then remove the cutoff. This proves the
assertion also on exhaustion by translated
boxes. In particular for affine $f$ the
mean in $q$ is invariant under simultaneous
lattice translations of all sets, by the
constant shift rule.

For a fixed compactly supported $f$ the action is implemented
even in infinite volume by a unitary in the norm closure
of local matrices. Indeed compare with the zero function.
The finite-box unitaries are uniformly approximable by
unitaries in any sufficiently large fixed neighbourhood
of the support, with norm error tending to zero as the
neighbourhood grows. Compactness in finite dimension gives
a norm convergent subsequence after extension by identities.
All choices induce the same action on every site by the
truncation argument. They differ at most by a scalar phase,
since a norm limit of local matrices commuting with all
sites is scalar by site averaging. The same estimates thus
hold in the lattice representation used for plane recovery.

\section{Information on a graph at positive separation}
\label{sec:graphholes}

We prove the bounds on gap and angle used throughout the
polygon argument. Use the pure boxes of \sect{sec:graphtime}
and the motion \eqref{eq:affineup} with a fixed common
step origin. Write $I_f$ for $I_{q,f}$, with either
horizontal or tilted measurements allowed. The graph
need only have small slope. All lengths and times here
are in lattice units.

We record two uniform bounds needed in
the proof. For $r\ge1$ and fixed $u>0$,
\begin{align}
   I_{q,f}(K:L)&\le C_u
      &&(\operatorname{diam} K\le r,\quad
                          \dist(K,L)\ge u r),       \label{eq:affinegap}\\
   I_{q,f}(K:L)&\le C_u(1+\log r)
      &&\left(\begin{array}{l}
              K\subset B_r(z),\\
              |x-y|\ge u\max(|x-z|,|y-z|)\\
              \text{for }x\in K,\ y\in L
               \end{array}\right).                 \label{eq:affineangle}
\end{align}
The bounds hold in the finite boxes, including
when $L$ is a whole remaining exterior.
The slope restriction is absolute for both.

We will also use \eqref{eq:affineangle} for two or a
fixed finite number of well separated endpoints, with
distance measured to the nearest endpoint. The constants
can depend on their relative separation.

\subsection{Removing one disk}

Write $B_s$ for a disk of radius $s$ about $z$ and $A^b$ for
the closed $b$-neighbourhood in ordinary Euclidean distance,
taking sites when measuring. Fix a small constant $\nu>0$.

\begin{lemma}\label{lem:graphhole}
For slope sufficiently small depending on $\nu$, all $s>0$
and disjoint systems $A,B$ with $B$ missing $B_{10s}$,
\begin{equation}
 I_f(A:B)\le I_f\big(
       (A\cup(A^{\nu s}\cap B_{6s}))\setminus B_s:B\big)+C_\nu .
 \label{eq:graphhole}
\end{equation}
There is no size restriction on either system.
\end{lemma}

\begin{proof}
For bounded $s$ discard the sites in $B_s$ at a cost of twice
their log dimension. Otherwise put $b=\nu s/10$, take an integer
$t$ nearest $f(z)$ and set $g=t$ on $B_{4s}$. Interpolate back
to $f$ with a linear radial cutoff between $4s$ and $5s$. The
new slope is at most $C(\operatorname{Lip} f+1/s)$.

\paragraph{Changing the graph.}
For any $X$ disjoint from $B$ we may replace $f$ by $g$ or
conversely, at cost $O(e^{-c_\nu s})$ in an upper bound for
$I(X:B)$, provided we enlarge $X$ to
\[
                    X\cup(X^b\cap B_{5s+2b}).
\]
Indeed take $U=V_q(g)^*V_q(f)$. For $m=\lceil s\rceil$ and
$j\ge m$ localize it to $B_{5s+b j/m}$ by site averaging and
polar decomposition as in \sect{sec:graphstrip}. The error
is $O(e^{-c_\nu j})$. Thus we can work with $U_m$ by
\eqref{eq:localshell}. It fixes the exterior of $D=B_{5s+b}$.
Inside $D$ the images of the sites in $X\cap D$ are within
$O(e^{-c_\nu s})$ of the factor of $X^b\cap D$ by \eqref{eq:unitstep},
since $C\|f-g\|_\infty<b/2$. Average over the exterior of $D$
if needed. Apply Lemma~\ref{lem:graphrep} within $D$ to the
whole factor, absorbing the site count in the exponential.
The correcting unitary costs the same order by \eqref{eq:localshell}.
Use monotonicity. The inverse uses the same bounds.

\paragraph{Exact physical sites.}
Write $V=W_g(t)$, so the common time shift preserves the state.
Correct $V$ on the right by a unitary $T$ so that $VT$ fixes
$B_{3s}$ pointwise. For this take the polar unitary of
\[
            Z=\operatorname{avg}_u V^*u V u^*
\]
over the unitaries of $B_{3s}$. Then $VZ$ commutes with them
and $\|Z-1\|\le C e^{-c s}$ by plateau agreement and site
averaging. Also $V^*uV$ is approximable within $C e^{-c j}$
on $B_{3s+j}$ for $j\ge m$, by the inverse in \eqref{eq:unitstep}
on all the sites of $B_{3s}$. Thus $T$ has unitary approximants
there with the same errors, by averaging $Z$ onto that factor
and taking its polar unitary. Here polar decomposition is
Lipschitz near the identity by the inverse square root series.
Since $T$ itself is within $C e^{-c s}$ of one, we may take
$T_m=1$. Equation~\eqref{eq:localshell} bounds the information
error uniformly by $C e^{-c' s}$.

\paragraph{Erasure.}
After the first change let $A_0=A\cup(A^b\cap B_{5s+2b})$,
$A_1=A_0\cup(A_0^b\cap B_{5s/2})$ and $Y=A_1\setminus B_{2s}$.
In the corrected factors apply the local form of
\eqref{eq:planeerase} with $K=B$, $S=A_0$, $S^+=A_1$,
$W=A_1\cap B_{2s}$ at scale $s$ and relative width one.
Every point of this $W$ within $b/4$ of $A_0$ has its
$b/2$ ball inside $A_1$. The buffer for $c=b/(10s)$ lies
in $B_{3s}$. Thus $I_g(A_0:B)\le I_g(Y:B)+C_\nu$ including
the two correction errors. Returning to $f$ cannot reach
$B_s$ from $Y$. The total enlargement is at most $3b$ and
lies inside $B_{6s}$. This proves \eqref{eq:graphhole}.
\end{proof}

\subsection{A covering estimate at all scales}

For compact $E$ at distance at least $12s$ from $B$ let $n_s(E)$
be the least number of disks of radius $s$ covering $E$. Then
\begin{equation}
   I_f(A:B)\le
     I_f\big((A\cup(A^s\cap E^{7s}))\setminus E:B\big)+C n_s(E).
 \label{eq:graphcover}
\end{equation}
Take a maximal $s/2$-separated list in $E$, of size at most
$C n_s(E)$. Apply Lemma~\ref{lem:graphhole} at these centres in
any order. Trace any surviving site backwards through additions
to its original site, moving by at most $\nu s$ per addition.
Before travelling $s/4$ all centres of moves lie within $7s$
of the starting point, hence there are at most an absolute
number by packing. Choose $\nu$ so small that this distance
is never reached. This gives the enlargement in \eqref{eq:graphcover}.
A survivor in $E$ would have stayed inside one of the erased
disks at the step when it was erased, which is impossible.

For $\operatorname{diam} K\le r$, $\dist(K,L)\ge d>0$, applying
\eqref{eq:graphcover} to $E=K^s$ with $s=d/20$ erases all of
$K$ at cost $C(1+r/d)^2$. This proves \eqref{eq:affinegap}.
A more precise bound is
\begin{equation}\label{eq:nearcover}
    I_f(K:L)\le C+C\!\!\sum_{\substack{t=2^j d<r\\j\ge0}}
                                    n_t(K\cap L^{3t}) .
\end{equation}
Indeed start with $A=K$. At each $t$ we have $\dist(A,L)\ge t$
and $A\subset K^{t/32}$ by summing the earlier enlargements.
Take $s=t/32$ and $E=A^s\cap L^{2t}$. Its gap from $L$ exceeds
$12s$ and each point lies within $2s$ of $K\cap L^{3t}$, so
$n_s(E)\le C n_t(K\cap L^{3t})$. All additions are in $A^s$,
hence \eqref{eq:graphcover} gives the new gap $2t$. At the last
scale use \eqref{eq:affinegap}, since the accumulated enlargement
is $O(r)$.

For \eqref{eq:affineangle} take $d=1$ and use diameter $2r$.
Each $K\cap L^{3t}$ lies in the disk of radius $3t/u$ about
the vertex, hence costs $C_u$ per scale. With several vertices
use one such disk per vertex. The same proof allows a larger
initial gap $d$, giving $C_u(1+\log(1+r/d))$.

\begin{corollary}\label{cor:graphboundary}
In units of $N$ lattice steps let $K$ lie in a fixed bounded disk
at distance at least $d\in(0,1)$ from a closed region $L$.
Suppose $\partial L$ can be covered by $C_0/t$ disks of radius
$t$ for every $0<t\le1$. For sites $A\subset K$, $B\subset L^{d/4}$,
\begin{equation}\label{eq:graphboundary}
                    I_f(A:B)\le C/d .
\end{equation}
The bound is uniform in $N,d$ and the graph. The covering condition
holds for a bounded number of rectifiable arcs of bounded total length.
\end{corollary}

\begin{proof}
Use \eqref{eq:nearcover} starting at $t=d/2$ in these units.
For $t\le1$ the set $A\cap B^{3t}$ lies outside $L$ within $4t$
of $\partial L$, so costs $C/t$. Sum the geometric series.
The boundedly many remaining scales cost a constant.
\end{proof}

%% file: 22-graphs.tex
\chapter{Local algebras and modular operators}\label{ch:graphs}
\begin{chapterguide}
Lemma~\ref{lem:levelcut} opens a gap for operators and for information.
For several regions use Proposition~\ref{prop:nestedreadings}.
Theorem~\ref{thm:timebands} compares the lattice and the limit even with
overlapping shadows. For the modular bound start at
Theorem~\ref{thm:gapforms}, then check the finite estimate
\eqref{eq:modulargap} and Lemma~\ref{lem:modularconvergence}.
\par\smallskip
\road{sec:graphalgebra}{Measurements local to a time graph}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:graphinformation}{Information between two patches of time graphs}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:timebands}{Lattice approximation of information on a time graph}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:modulargap}{A lower bound by four modular evolutions}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:graphmodular}{Closed graph patches and monotone limits}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:gapforms}{The modular inequality at positive separation}.
\end{chapterguide}

\section{Measurements local to a time graph}
\label{sec:graphalgebra}

We show that all the weak limits from a
graph factor can be generated in arbitrarily
small spacetime neighbourhoods of that part
of the graph. We need this localization to compare measurements on
different graphs. Use $N$ lattice steps per length unit on
a spin subsequence, $H_N=N H_{\rm lat}$ and put
\[
  \Gamma_f S=\{(f(x),x):x\in S\},\qquad
  S_f(S)=\operatorname{Sh}(\Gamma_f S)
         =\bigcup_{x\in S}\overline B(x,|f(x)|).
\]
For compactly supported Lipschitz $f$ let $V_N(f)$ denote
\eqref{eq:affineup} with lattice time $N f(\cdot/N)$ and
arbitrary step origin $q$. We allow $f_N$ converging
uniformly to $f$ with a common slope bound and support in
a fixed compact set. Use the actual $f_N$ in $V_N$.

For an open spacetime set $O$ let $\mathcal N(O)$
be the weakly closed algebra generated by
$\alpha_t\mathcal M(L)$ for horizontal patches $L$
which are compact or closed with bounded complement
and for which $\{t\}\times L$ has positive clearance
inside $O$. Use ordinary Euclidean
distance on spacetime when taking neighbourhoods.
We use the convention $\mathcal M(\R^2)=
\mathcal B(\mathcal H_{\rm p})$.

\begin{theorem}\label{thm:graphalgebra}
For some $\kappa_1>0$, assume
$\operatorname{Lip} f,\operatorname{Lip} f_N\le\kappa_1$. Let $S$
be a compact plane set or a closed exterior.
For contractions $X_N$ supported on $S$
up to vanishing enlargement, every weak
limit of $V_N(f)X_N V_N(f)^*$ belongs to
\begin{equation}
           \bigcap_{\epsilon>0}
                    \mathcal N\big((\Gamma_f S)^{<\epsilon}\big)
 \label{eq:graphalgebra}
\end{equation}
where the neighbourhoods are open. The
assertion includes contractions on the
entire exterior tensor factor.
\end{theorem}

Cut a graph along one level at a time. We work near
this level in the frame where the cut is at time zero.
The strip channel will have two uses. Its action on
observables opens the gap in Theorem~\ref{thm:graphalgebra}.
Its information bound will open the same gap in the later
comparison of entropies.

\subsection{Recentring the lattice motion}

Write $W_N(t)=e^{-\mathrm i tH_N}V_N(f)$.
For $x$ in a fixed bounded set, $t$ bounded,
$d=N^{-1/2}$, both $W_N(t)$ and $W_N(t)^*$ conjugate a
site contraction at $x$ to within $C\exp(-c\sqrt N)$ of a
contraction on the ball
\begin{equation}
             \overline B(x,A(|f_N(x)-t|+d)).
 \label{eq:graphboth}
\end{equation}
This is \eqref{eq:unitstep} with $L=\sqrt N$. We take
$A\ge2$ fixed and $1000 A\kappa_1\le1$. In tests with
fixed positive margins use $f$ in the radius with an
extra $o(1)$. In particular all level sets below are taken
for $f$ before sending the widths to zero.

For a closed patch $D$ as in the theorem, all its lattice
contractions, up to vanishing enlargement, are thus carried
by $W_N(t)$ into any fixed neighbourhood of
\begin{equation}
        C_t(D)=\bigcup_{z\in D}
                     \overline B(z,2 A|f(z)-t|)
 \label{eq:graphcoarse}
\end{equation}
up to negligible norm error in the sense of \sect{sec:graphstrip}.
For compact $D$ sum the site errors there. For an exterior
test the inverse at each site $x$ outside the neighbourhood,
only $O(N^2)$ sites. Indeed if $z\in D$ is within
$A|f(x)-t|+o(1)$ of $x$ it is within $2A|f(z)-t|+o(1)$
by the slope bound. Thus the inverse balls miss the input.
Average conjugations over the individual missing site factors,
using \sect{sec:graphstrip} again. For two patches with
disjoint $C_t$ sets, Lemma~\ref{lem:graphrep} makes
the resulting inclusions simultaneous and exact on any
two finite matrix subfactors by a negligible unitary correction.

\subsection{Opening a gap on the graph}

Choose a nonzero level $t$ and write
$Z=\{f=t\}$. We use levels where $Z$ can be
covered by $M_t/s$ squares of radius $s$
for $0<s\le1$. Almost every nonzero level
has this property. In a large bounded box
containing the unit neighbourhood of the
support, let $\mu$ be the image of area
by $f$. For almost every $t$ there is a
finite bound
$\mu([t-u,t+u])\le M_t u$ for all $u>0$.
Indeed for ratios above $M$ use a slightly
larger open interval with ratio above
$M/2$. On any compact subset of the set
of such centres use a finite cover, select
disjoint intervals in order of decreasing
length discarding intersections, and use
their triples to cover the subset. This
gives measure at most $C\mu(\R)/M$ for
the set of centres, by open approximation
or inner regularity. Now a packing by
disjoint balls of radius $s/4$ centred
on $Z$ lies in the box and in
$|f-t|\le s$. Its size is at most $M'_t/s$.
Maximality gives the covering.

Write $I_N(S_N:F_N)$ for the information of spatial site
sets on the graph after the common conjugation by $V_N(f)$.
For an unbounded set take the supremum over finite subsets.
For a cofinite set this is the \road{cut:cofinite}{Schmidt formula}
applied to the conjugated vector.

\begin{lemma}[Cut at a level]\label{lem:levelcut}
Fix such a level, a patch $S$ as in the theorem and a
small spatial allowance $\delta>0$. Use sites $S_N$ in a
vanishing enlargement of $S$. Set
\begin{equation}\label{eq:graphsplit}
   D_h=S^\delta\cap\{x:\dist(x,Z)\ge h\}.
\end{equation}
\begin{enumerate}
\item Every weak limit from the graph factors on $S_N$
is a weak limit, as $h\downarrow0$, of weak limits from
the graph factors on $D_h$, with the same unit bound.
\item If $F_N$ stays outside $S^{2\delta}$, with at least
one of the two patches bounded in rescaled coordinates, then
with $\lambda$ as in Proposition~\ref{prop:planeerase}
\begin{equation}
   I_N(S_N:F_N)\le I_N(D_h:F_N)
                           +C_{\delta,t}h^\lambda+o(1).
 \label{eq:banderase}
\end{equation}
\end{enumerate}
The width $h>0$ is sufficiently small and fixed before taking
$N\to\infty$. Use the same step origin throughout a comparison.
\end{lemma}

\begin{proof}
There is nothing to show if $Z$ is empty. Take $w$ a
sufficiently small fixed multiple of $\delta$. Flatten
$f_N$ near $Z$ at $t_N$ with $m=N t_N+q$ integral and
$|t_N-t|\le1/N$. More precisely take $g_N=t_N$ on
$Z^w$, interpolating back to $f_N$ outside $Z^{2w}$
by a linear cutoff in distance. In part two multiply
the cutoff by one equal to one on $S^{3\delta/4}$ and
zero outside $S^\delta$, with linear transition.
The final slope is at most $C\kappa_1+o(1)$
since at all changed sites
\[
          |f_N(x)-g_N(x)|\le
                    \kappa_1\dist(x,Z)+o(1).
\]
Choose $\kappa_1$ sufficiently small to allow this fixed
increase of the slope.

Recenter both motions at lattice time $m$. On the flattened
graph a negligible unitary correction makes all sites in
$Z^{w/2}$ physical, restricting also to $S^{2\delta/3}$ in
part two. This uses the constant region assertion in
Theorem~\ref{thm:graphtime}. The relative motion in
\eqref{eq:unitstep} in either direction allows
displacement at most
\[
             \min(\delta/8,\dist(x,Z)/4)+o(1)
\]
at each site, with negligible error. Hence contractions
on $S_N$ on the original graph can be placed on
$S^{\delta/4}$ on the flattened graph. Conversely
contractions on $S^{\delta/2}\setminus Z^{2h}$ there can
be placed on $D_h$ on the original graph. Both comparisons
cost negligible norm error on the whole unit ball.
All changes are in a bounded region. For an exterior first
truncate the relative unitary by \sect{sec:graphstrip}
with its summable error. Thus only $O(N^2)$ site estimates
are needed. In part two the relative action on $F_N$
is trivial to the same accuracy, by local agreement.

For part one let $K$ be the sites outside $Z^{w/8}$.
This whole exterior factor in the flattened frame is the
physical one, since all sites of its complement are fixed.
Use Proposition~\ref{prop:planeerase} on the physical plane
with
\[
     P=S^{\delta/4}\setminus K,\qquad
     P^+=S^{\delta/2}\setminus K,\qquad
     W=P^+\cap Z^{2h}
\]
in place of $S,S^+,W$. Indeed $W$ has clearance at least
$w/16$ from $K$, and $P$ has clearance at least $\delta/4$
from $(K P^+)^c$. The covering condition at relative width
$C h$ follows by enlarging the squares covering $Z$ by a
fixed factor.

Apply the dual channel on $P$ with identity on $K$. It
keeps the original support within the factor on
$S^{\delta/4}\cap K$ on the $K$ side, in flattened graph
coordinates. It replaces $P$ by $P^+\setminus W$.
The whole output thus lies on $S^{\delta/2}\setminus Z^{2h}$
on the flattened graph. Write $\widehat X_N,\widehat Y_N$
for the initial and final contractions in the recentered
frame after the two norm comparisons. For contractions
$D,E$ on $K$ the total error satisfies
\begin{equation}\label{eq:graphgaperror}
 \left|\langle\Omega_N,D^*(\widehat X_N-\widehat Y_N)
                              E\Omega_N\rangle\right|
                      \le C_{\delta,t}h^{\lambda/2}+o(1).
\end{equation}
Indeed we can multiply by $D^*,E$ before applying the
channel. This is why the tests may meet the original support.
Use strong recovery on a fixed closed ball inside $K$ and
pass to a weak limit with $h$ fixed. The preparatory vectors
there span a dense space by \sect{sec:cyclicball}.
Time translation by $m/N\to t$ converges strongly.
Thus after undoing the recentering and sending $h$ to
zero we obtain the claimed weak approximation.

For part two take finite subsets first, working in pure
boxes. Apply the information bound \eqref{eq:planeerase}
on the flattened graph with $K=F_N$, $S^{\delta/4}$
inside $S^{\delta/2}$ and $W=S^{\delta/2}\cap Z^{2h}$.
The local version applies, since a fixed neighbourhood of
$W$ consists of physical sites. For the two relative
comparisons above use Lemma~\ref{lem:graphrep}, including
$F_N$ each time. The entropy errors involve only the size
of the bounded member. If $S$ is an exterior one can
intersect both enlargements of $S$ with the same large
square containing the initial finite support with a margin
and containing the entire region of change. The local
clearances near $W$ are unaffected. Pass to infinite
volume on the finite systems and take suprema. This gives
\eqref{eq:banderase}.
\end{proof}

\subsection{Using one narrow range of times at a time}

Divide \eqref{eq:graphsplit} into the
closed pieces with $f\ge t$ and $f\le t$.
They are disjoint since they miss $Z$.
Denote the pieces by $D_1,D_2$, taking as
$D_1$ the compact one on the high side
for $t>0$, the low side for $t<0$.
If $S$ is an exterior, $D_2$ is an
exterior. In the time frame of $t$ the
two sets $C_t(D_i)$ are separated. Indeed
each radius in \eqref{eq:graphcoarse}
is at most $2A\kappa_1\dist(z,Z)$ at the
contributing centre $z$, and segments
between opposite sides meet $Z$. Thus
the clearance is at least $h/2$ whenever
both pieces are nonempty. Use fixed small
closed enlargements $L_i$ of these two
sets retaining positive clearance.

In the frame of $t$ a weak limit of joint contractions
on $D_1 D_2$ therefore lies in
\[
              \mathcal M(L_1^{\delta'})\vee\mathfrak B_2
\]
for any $\delta'>0$, where $\mathfrak B_2$ is generated
by the subsequential weak limits from $D_2$ in that
frame. Indeed, we may take finite site matrices on an
exterior by bounded strong approximation on the vectors
pulled back by the graph unitary. Apply the simultaneous
correction after \eqref{eq:graphcoarse} and then
\eqref{eq:planeseparatedjoin}. The second subfactor
limits are unchanged by the correction. Returning by
$\alpha_t$, we have reduced the problem to a horizontal
patch at time $t$ and the remaining part of the graph.
For either empty piece use \eqref{eq:graphcoarse} alone
or keep the other piece.

Fix $0<\epsilon<1$ and take $(10A+10)\Delta<\epsilon/2$.
From the top of the range of $f$ take positive good levels
in decreasing order to within $\Delta$ of zero. From the
bottom take negative good levels in increasing order to
within $\Delta$ of zero. Use gaps at most $\Delta$ including
the first gap, omitting either list when unnecessary. If
there are $m$ levels, choose $\delta$ so that
\[
   (m+1)\delta<\epsilon/8,\qquad (m+1)\kappa_1\delta<\Delta.
\]
Apply Lemma~\ref{lem:levelcut} and the separation just
proved, retaining $D_2$ for the next level. At each step
$|f-t|\le 2\Delta$ on $D_1$ since prior enlargements
change the level bound by at most $m\kappa_1\delta$ in total.
All pieces lie within $m\delta$ of $S$. Thus $\{t\}\times
L_1^{\delta'}$ remains strictly inside the prescribed
$\epsilon$ neighbourhood of $\Gamma_f S$ by
\eqref{eq:graphcoarse}, for sufficiently small auxiliary
enlargements. After both lists the remaining piece satisfies
$|f|\le2\Delta$. Apply \eqref{eq:graphcoarse} at time zero. Its
fixed small enlargement remains in the prescribed
neighbourhood since $|f|\le2\Delta$. Weak limits on
this plane set belong to its plane algebra by
Theorem~\ref{thm:planealgebra} and the exterior
characterization of \sect{sec:planeoutside}.

Induct back through the finite list. At
each fixed step, \eqref{eq:graphsplit}
approximates the limit in question weakly
by limits with a positive gap. The join
argument just proved puts all these limits
in the desired weakly closed algebra, using
the next step for the remaining side. No
uniformity in the gap of the later steps
is needed. This proves
Theorem~\ref{thm:graphalgebra}.

\section{Information between two patches of time graphs}
\label{sec:graphinformation}

For compact spacelike separated spacetime sets
$G,H'$ define
\begin{equation}
     \mathcal I_{\mathbb P}(G:H')
       =\lim_{\epsilon\downarrow0}
            \sup_{j,k} I(j,k)
 \label{eq:graphinformation}
\end{equation}
using all finite readings as in
Section~\ref{sec:tiltinformation}, with values
in $\mathcal N(G^{<\epsilon})$ and
$\mathcal N((H')^{<\epsilon})$, respectively.
Use the same formula on finite unions, allowing one graph
over a closed exterior. We require a positive spacelike margin.
For small $\epsilon$ apply Corollary~\ref{cor:planeoutsideflight}
to every pair of generating patches. At least one is compact,
so the two algebras commute. Empty sets give zero. We allow
the value $+\infty$ until a bound is given.

Spatial translations preserve the definition also for an exterior,
since they take each horizontal generator to its translate.
For compact sets the definition is Poincar\'e invariant.
Indeed on bounded open sets the algebra
$\mathcal N$ is covariant. For a horizontal
compact generating patch, cover it by small
balls in its plane. Their algebras generate
the required measurements by
Theorem~\ref{thm:planeadditivity}.
After the motion each ball is in a tilted
plane. Its shadow on a horizontal plane
through the new centre has radius at most
a fixed multiple of the original radius.
By Theorem~\ref{thm:planeflight} this gives
inclusion inside the transformed open set.
Use the inverse for equality. Time reversal
works as in Section~\ref{sec:tiltinformation}.
The linear part of a fixed transformation and
its inverse have bounded norms, so the open
neighbourhoods in \eqref{eq:graphinformation}
suffice in both frames.

For compact $K$ or a closed exterior write $G=\Gamma_f K$,
$G^{\rm out}=\Gamma_f\overline{K^c}$.
In what follows time functions have the
slope bound and compact support of
Theorem~\ref{thm:graphalgebra}.
We write $G_0\ll G_1$ if $G_0$ is spacelike
separated from $G_1^{\rm out}$ with positive
margin. Here the margin means a positive
lower bound on spatial distance minus
absolute time difference. The convention
extends to a compact $G_0$ independent
of its presentation.

\begin{lemma}\label{lem:graphembed}
The following assertions hold.
\begin{enumerate}
\item If $G_0\ll G_1$, for all sufficiently
small $\epsilon>0$, every contraction of
$\mathcal N(G_0^{<\epsilon})$ has realizations
converging strongly with adjoints on the
graph factors for $G_1$. It suffices that
the complementary lattice sites before
conjugation lie in $\overline{K_1^c}$ up
to vanishing enlargement. In particular
$\mathcal N(G_0^{<\epsilon})$ is contained
in every $\mathcal N(G_1^{<b})$, $b>0$.
\item For either type of graph patch $G$ and $\eta>0$
there are, for small $\epsilon>0$, maps as
in \eqref{eq:tiltchannel} and
\eqref{eq:tiltfinite} fixing the algebra
$\mathcal N(G^{<\epsilon})$ in the isometry
formula with range inside
$\mathcal N(G^{<\eta})$.
\end{enumerate}
\end{lemma}

\begin{proof}
All weak limits from the transformed
complementary lattice factors in part one
belong to the algebra in any neighbourhood
of $G_1^{\rm out}$ by
Theorem~\ref{thm:graphalgebra}. By the strict margin and
Corollary~\ref{cor:planeoutsideflight} they commute with
the proposed smaller algebra.
Use Lemma~\ref{lem:factorrecovery} on this tensor
decomposition. For the last inclusion in
part one take the sites of the closed patch
itself and apply Theorem~\ref{thm:graphalgebra}
also to the realizations.

For part two choose $\delta>0$ so small that the graph over
$K^{3\delta}$ has clearance inside $G^{<\eta}$. Take
$\mathfrak A,\mathfrak B$ generated in sufficiently small
open neighbourhoods of the graph over $K$ and the graph
over $\overline{(K^{3\delta})^c}$, respectively. They
commute by the slope bound and Corollary~\ref{cor:planeoutsideflight}.
By part one their finite lists
can be realized on the graph over $K^\delta$ and over
$\overline{(K^{2\delta})^c}$, respectively. Indeed the
argument with one unbounded member uses exactly the same
recovery in the other order. Take finite subsets by
\sect{sec:planeoutside}, applied before the graph
conjugation, on the vectors pulled back by that unitary.
These two site systems have uniformly bounded information by
\eqref{eq:affinegap}, and the vacuum is cyclic since an
open neighbourhood contains a ball at a fixed time.
Theorem~\ref{thm:graphsplit} therefore applies.

The whole commutant $\mathfrak B'$ lies in
$\mathcal N(G^{<\eta})$. Indeed the weak limits on the
complementary sites for the graph over $K^{3\delta}$
belong to $\mathfrak B$. Recover as in part one and use
Theorem~\ref{thm:graphalgebra} on the recovered operators.
This proves part two. If the exterior after enlargement
is empty the recovery gives all operators and the identity
map suffices.
\end{proof}

\subsection{One family of finite measurements}

We need simultaneous limits for several regions. For example,
to take a chain rule to the limit we must evaluate all terms on
the same finite systems. For the modular operators we also
need the corresponding matrix factors to approximate the
observables. We prove both statements together.

Put
\begin{equation}\label{eq:closedgraph}
       \mathfrak M(G)=\bigcap_{\eta>0}\mathcal N(G^{<\eta})
\end{equation}
also for a finite union of patches. Write $G_0\preccurlyeq G_1$
if $G_0\ll G_1$ holds after every sufficiently small positive
spatial enlargement of $G_1$ on its graph. This includes
equality. By Lemma~\ref{lem:graphembed}, every tube algebra
$\mathcal N(G_1^{<b})$ contains a tube algebra of $G_0$,
so both $\mathfrak M$ and the information increase under
$\preccurlyeq$.

\begin{proposition}[Nested finite measurements]\label{prop:nestedreadings}
Take finitely many pairs of graph patches $G_i^0\preccurlyeq
G_i^1$. Assume strict spacelike gaps across distinct $i$ for
all choices, and allow a closed exterior at one index only.
There is a sequence of isometries
\[
       J:\mathcal H_{\rm p}\longrightarrow
          \bigotimes_i (P_i\otimes Q_i)\otimes\mathcal L
\]
with $P_i,Q_i$ finite dimensional. For a sublist choosing
at most one patch at each index, use $P_i$ at choice zero
and $P_i\otimes Q_i$ at choice one. If $G$ is its union, then
\begin{enumerate}
\item every weak limit of compressions $J^*XJ$ of contractions
on the indicated factors belongs to $\mathfrak M(G)$,
\item each contraction $A$ there has such realizations
with $XJv-JAv\to0$ in norm for every $v$, also for adjoints,
\item the information between these factors and those of any
sublist on disjoint indices with union $H$ converges in
$J\Omega$ to $\mathcal I_{\mathbb P}(G:H)$.
\end{enumerate}
\end{proposition}

\begin{proof}
First construct the measurements in a fixed neighbourhood.
We will let the two sizes grow in a prescribed order.

\paragraph{Choice of factors.}
Use small open tubes at all patches, preserving the gaps.
On either level use the maps $j_r,k_r$ of \eqref{eq:tiltfinite},
suppressing the index $i$ and writing $r=0,1$. The ranges
of $j_r$ lie in the corresponding tube algebras and
$j_r k_r(A)\to A$ strongly with adjoints on smaller
tube algebras.
Choose the tubes at level zero so that the entire range of
$j_0$ lies in this smaller algebra at level one. Indeed
apply part two of Lemma~\ref{lem:graphembed} at a slight
spatial enlargement of the level-one patch inside its tube.
Part one then gives room for the level-zero tube.

Denote the approximation indices at levels zero and one
by $m,n$, respectively. Take $n$ large at fixed $m$, then
$m$ large, and finally shrink the tubes. Represent the joint
reading of the $j_1$ by an isometry into their finite systems
and an auxiliary space, as in \sect{sec:tiltinformation}.
On each system implement the further reading $k_1j_0$ by
an isometry to $P_i\otimes Q_i$, where $P_i$ carries the
input matrices of $j_0$. The composition is $J$. Thus the
readings on the original Hilbert space at choices zero and
one are, respectively,
\begin{equation}\label{eq:choices}
                       j_1 k_1 j_0,\qquad j_1 .
\end{equation}
For a full output at choice one we identify its supporting
subspace with the system before the last isometry. This
leaves information unchanged. On operators it means first
compressing to that subspace.

\paragraph{Upper comparison.}
At fixed $m$, replace each $j_1 k_1 j_0$ in \eqref{eq:choices}
by $j_0$. The change tends to zero in any fixed vector
pairing, uniformly on the \emph{entire} joint unit ball
as $n\to\infty$. Expand in matrix units on all level-zero
factors, of fixed dimensions. The coefficients on the other
factors stay contractions under their joint reading. In
each term use convergence with adjoints of the level-zero
entries against the left vector, since the two groups
commute. The replacement itself acts contractively on the
joint ball by the commuting ranges argument. Its values
are in the tube algebra of the union. Taking the errors small
on increasing finite lists of dense vectors gives part one.

In particular the two finite states before and after replacement
have trace distance tending to zero at fixed $m$. Their
marginals on the level-one factors agree. Each of the three
entropies in the information is the entropy of its level-one
marginal plus a conditional entropy of its level-zero factors.
If $d_m$ is the product of the level-zero dimensions,
the three changes together cost at most
\[
          6\operatorname{arcosh}(d_m)\sqrt{2e},
\]
where $e$ is half the trace norm of the difference. Use
\eqref{eq:graphcontinuity} and \eqref{eq:purifiedgap} on the
three restrictions. This tends to zero with $m$ fixed,
independently of the level-one
dimensions. After replacement the information is bounded
above by the supremum in the given tubes. This gives the upper limit in
part three.

\paragraph{Recovery.}
On one leg realize a contraction $A$ of the smaller tube
algebra by $k_r(A)$, extended by zero off the supporting
subspace for a full output. Write $X$ for the result.
The compressions $J^*XJ$ converge strongly to $A$ in the
indicated order. Also $X^*X$ is bounded above by the same
construction for $A^*A$, by the compression formula for
$k_r$. Hence
\[
  \|XJv-JAv\|^2=
     \langle v,J^*X^*XJv\rangle-
     2\operatorname{Re}\langle Av,J^*XJv\rangle+\|Av\|^2
                  \longrightarrow0 .
\]
Use $A^*$ for the adjoint. Products and finite sums thus
work as well, with bounds depending on the fixed expression.
To recover a contraction obtained as a bounded strong limit
with adjoints of such sums, replace each realizing sum $Z$
by $Z\max(1,Z^*Z)^{-1/2}$. Polynomial approximation gives
convergence to the corresponding expression on the original
space. In the limit this correction fixes the contraction.

The join of the smaller tube algebras contains the algebra
in a sufficiently small tube about the union. Indeed split each horizontal generating patch
by plane additivity, Theorem~\ref{thm:planeadditivity}.
For an exterior only its bounded part can meet any of the
bounded tubes. A horizontal patch equal to the entire plane
lies in just one of the disjoint tubes by connectedness.
Lemma~\ref{lem:boundedapproximants} now gives part two.

For the lower comparison in part three choose finite readings
in these smaller tubes with information at least the desired
closed value less an arbitrarily small error, or above any
prescribed bound for an infinite value. Recover these fixed
readings by \eqref{eq:readingunits} and the preceding argument.
Their joint states converge entrywise, hence in information.
Processing the larger finite systems in this way can only
decrease information. This proves the lower comparison.
There are only finitely many sublists. At each tube size first
choose all readings, then the approximating expressions to
the required accuracy, then $m$ and then $n$. For parts one
and two take increasing finite lists from countable dense
sets of vectors and of the unit balls with the strong topology
with adjoints. This gives one sequence for all assertions.
\end{proof}

In particular for $G_0\preccurlyeq G_1$, $H_0\preccurlyeq H_1$
under the stated gaps, \eqref{eq:tiltsuper} gives
\begin{equation}\label{eq:graphsuper}
 \mathcal I_{\mathbb P}(G_1:H_1)+\mathcal I_{\mathbb P}(G_0:H_0)
 \ \ge\
 \mathcal I_{\mathbb P}(G_0:H_1)+\mathcal I_{\mathbb P}(G_1:H_0).
\end{equation}

\section{Lattice approximation of information on a time graph}
\label{sec:timebands}

We take the scaling limit for measurements on two
separated parts of one small-slope spacelike graph.
Their shadows may overlap on the original
plane. Cut the graph into narrow bands of
time. In the entropy chain rule we order
the bands by time, so that we need a shadow
gap only between one band and the preceding
ones, at the level where that band starts.

Keep the hypotheses on $f_N,f$ and the notation
$I_N$ of \sect{sec:graphalgebra}. Write $G(K)=\Gamma_f K$.
The step origin is arbitrary. Sets of sites always refer
to spatial sets before graph motion.

\begin{theorem}\label{thm:timebands}
Let $K$ be compact and $L$ be compact or a closed
exterior, disjoint from $K$. The number $\mathcal I_{\mathbb P}(G(K):G(L))$ of
\eqref{eq:graphinformation} is finite. For
arbitrary sets of sites $K_N,L_N$ inside
vanishing enlargements of $K,L$,
\begin{equation}
          \limsup_N I_N(K_N:L_N)
                   \le\mathcal I_{\mathbb P}(G(K):G(L)).
 \label{eq:bandupper}
\end{equation}
If instead the complementary sites are within
vanishing enlargements of $\overline{K^c}$
and $\overline{L^c}$ respectively and the
systems are disjoint, then
\begin{equation}
        \mathcal I_{\mathbb P}(G_0:H_0)
                   \le\liminf_N I_N(K_N:L_N)
 \label{eq:bandlower}
\end{equation}
for spacelike separated
$G_0\ll G(K)$, $H_0\ll G(L)$ as in
Lemma~\ref{lem:graphembed}. The bounds
are uniform in the step origin.
\end{theorem}

\subsection{Exteriors and the lower bound}

Use all site factors on the mesh with one possibly
unbounded member. As in \eqref{eq:graphinformation},
open neighbourhoods of an exterior allow horizontal
generating patches with bounded complement and positive
clearance.
For \eqref{eq:bandupper} we may work with finite subsets throughout.
For \eqref{eq:bandlower} intersect $K_N$
with the sites in $K$ and do the same for $L_N$ if $L$ is
compact. This preserves the hypothesis on the complementary
sites and can only decrease information. For an exterior $L$,
$L_N$ is already cofinite since $\overline{L^c}$ is compact.

Take any two finite readings in sufficiently small
neighbourhoods of $G_0,H_0$. The strict margins allow
part one of Lemma~\ref{lem:graphembed} on the two
remaining factors. Apply \eqref{eq:readingunits} to the
strongly recovered entries of the two positive square roots.
Their joint expectations converge by strong convergence
with adjoints. Finite information is continuous and bounded
above by the input information on the graph. Take suprema
to obtain \eqref{eq:bandlower}.

In particular applying this to
fixed small spatial enlargements of both
patches on the same graph gives finiteness
by \eqref{eq:affinegap}. Here and below
$G(K)\ll G(K^\eta)$ for every $\eta>0$,
since the graph has slope strictly below
one. The corresponding upper values on
shrinking spatial enlargements tend to
the original value by definition
\eqref{eq:graphinformation} and continuity
of $f$.

\subsection{The upper bound at one time}

Suppose that at some time $t$ the sets $C_t(K),C_t(L)$ in
\eqref{eq:graphcoarse} have a positive gap. Recenter there and
use the simultaneous inclusions following that formula. By
\sect{sec:graphstrip} the correction costs $o(1)$ in information
even on arbitrary finite subsets of an exterior, since the
other system is bounded. Weak limits on the corrected factors
are the original ones translated by $-t$, by strong convergence
of time translations and the norm bound on the correction.

Write $C,D$ for the enlarged plane supports and $G,H'$ for the
two patches in this frame. Their shadows lie in $C,D$. Fix
$\eta>0$ small. The open $\eta$ neighbourhoods in
\eqref{eq:graphinformation} have algebras inside
$\mathcal M(C^{2\eta}),\mathcal M(D^{2\eta})$ by
Theorem~\ref{thm:planeflight} on compact generators and
Corollary~\ref{cor:planeoutsideflight} on exteriors. Indeed a
displacement of less than $\eta$ in spacetime enlarges the
shadow by at most $2\eta$. Use the two plane states
$\omega_0,\omega_1$ on these larger separated supports.
Time translation preserves the defining open algebras and
the continuum information also for exteriors.

Use part two of Lemma~\ref{lem:graphembed} to choose one sequence
of pairs of finite readings with ranges in these open $\eta$
neighbourhoods. They approximate the algebras of sufficiently
small neighbourhoods on each side as in \eqref{eq:tiltfinite}.
Write $j_a,h_a$ for these two readings at index $a$. For
$s>0$, $M\ge1$, let $q^M_{s,N}$ be the restricted integrand
of the corrected lattice factors and $\widetilde q^M_{s,a}$
that of $j_a,h_a$. We claim
\begin{equation}\label{eq:trialcomparison}
            \limsup_N q^M_{s,N}
                           \le\liminf_a \widetilde q^M_{s,a}.
\end{equation}

\paragraph{From the lattice to a weak limit.}
On a subsequence giving the upper limit take maximizing trials.
On independent copies they have a further weak limit $X$ with
$\|X\|\le M/\sqrt s$. Every slice belongs to the respective
algebra of \eqref{eq:graphalgebra}, translated by $-t$. Indeed,
slice first against strongly converging vectors in the other
copy. Thus $X$ belongs to the joint plane algebra by
Proposition~\ref{prop:planeoutside}. The linear term converges
by \eqref{eq:planeinfostate}. Both quadratic costs are lower
semicontinuous by \eqref{eq:planeinfoout}. Hence the value at
$X$ bounds the left side of \eqref{eq:trialcomparison} from above.

\paragraph{From the weak limit to finite readings.}
Compress $X$ on the two independent copies to obtain trials
$X_a$ with the same norm bound. Their images under the two
readings converge strongly with adjoints to $X$. The images
of $X_a^*X_a,X_a X_a^*$ converge likewise to $X^*X,XX^*$.
Indeed compression tends strongly to the identity and the
isometries in \eqref{eq:tiltfinite} fix all three limits by
their slice conditions. For the products insert an orthonormal
basis in the intermediate copy and take the weak sum. Bounded
weak continuity of the two plane states and \eqref{eq:jointtensor} give convergence of
these trial values to the value at $X$. This proves
\eqref{eq:trialcomparison}.

The integrands are measurable as suprema of continuous
functions after writing the trial as $s^{-1/2}Y$ with
$\|Y\|\le M$. Use \eqref{eq:trialbound} and Fatou on both
sides of \eqref{eq:trialcomparison}. The lattice factors
are separate readings on the enlarged plane supports, so
Lemma~\ref{lem:entropytrials} applies with a common constant
$C_\eta$. Thus
\[
        \limsup_N I_N(K_N:L_N)\le
          \frac{\sqrt{C_\eta}}{M}
                +\liminf_a I(j_a,h_a).
\]
Let $M\to\infty$, bound by the supremum in
\eqref{eq:graphinformation} and send $\eta$ to zero. This
gives \eqref{eq:bandupper} in the stated case.

\subsection{A chain rule for closed graph patches}

Take any finite list of closed patches on this graph at
pairwise positive spatial distances, all compact except
possibly one exterior. By Proposition~\ref{prop:nestedreadings}
with the two choices equal, one simultaneous sequence gives
the limiting informations between all unions over disjoint
sublists. They are finite by \eqref{eq:affinegap} and the
lower comparison.

Group the patches in an arbitrary order into two colours.
For the $i$-th patch denote the whole preceding
list by $P_i$ and the preceding list of
its own colour by $Q_i$. Write $G(P_i)$
here for the union of the graphs of a
list, and $U,V$ for the two colour unions
in spacetime. Then
\begin{equation}
   \mathcal I_{\mathbb P}(U:V)
     =\sum_i\big(
        \mathcal I_{\mathbb P}(G_i:G(P_i))
        -\mathcal I_{\mathbb P}(G_i:G(Q_i))\big).
 \label{eq:bandchain}
\end{equation}
Indeed at the finite level the summand is
the increase in the information of the two
colours when the next system is included.
Use the simultaneous sequence. Empty
lists give zero information throughout.

\subsection{Ordering the pieces}

\begin{proof}[Proof of the upper bound of
Theorem~\ref{thm:timebands}]
Fix a small common enlargement allowance
$\eta>0$ for $K,L$, leaving distance at
least $d>0$ between the enlarged patches.
Choose a finite mesh of good levels through
the range of $f$, starting strictly below
and ending strictly above. Take the maximum
spacing $\Delta$ so small that
$20A\Delta<d$, and decrease the absolute
slope bound to have $10A\operatorname{Lip} f<1$.
Apply Lemma~\ref{lem:levelcut}, \eqref{eq:banderase}, to both sides
at each interior level. For any prescribed
total error $\epsilon>0$ first take the
buffer at a step small compared with
$\eta$ divided by the number of steps,
then the deleted width small enough for
the error at that step. Make all later
buffers together smaller than a quarter
of each preceding deleted width. In using
a new bound one may first take the closure
of the current spatial set and all sites
there. Only sites at fixed positive
distance from the preceding levels are
then involved. Empty levels require no
deletion. At the end take the two closed
sets thus obtained and intersect each with
the successive closed time bands of $f$.
They lie strictly inside the bands, up to
omitting empty pieces. The resulting pieces have positive pairwise
spatial gaps by closedness and compactness, since
only the band containing zero can have an unbounded
piece. The information on the
original sets is bounded by the information
between the two unions of pieces on the
lattice plus $\epsilon+o(1)$.

Order the pieces by increasing band,
taking the two colours in either order
within one band. For the next piece $B$
in a band starting at $t$, the preceding
pieces of lower bands have $f<t$ on
their entire supports and $f>t$ on $B$.
For $x\in B$, $y$ in such an earlier band,
\[
      2A|f(x)-t|+2A|f(y)-t|
                    \le 2A(\operatorname{Lip} f)|x-y| .
\]
If $y$ belongs to the other colour in
the same band, the sum is at most
$4A\Delta$ and $|x-y|\ge d$. Thus
$C_t(B)$ has positive clearance from the
corresponding set for \emph{all} preceding
pieces at once. This remains true on
sufficiently small spatial enlargements
of every piece.

Take all pieces with a further common small
positive spatial enlargement, keeping all
these properties and the total allowance
$\eta$ by using strict margins above.
There is a choice for which all informations
of the next piece against the preceding
list and its own preceding colour are
continuous in the enlargement parameter.
Indeed these finitely many functions are
bounded and increasing. At this choice
the one-level comparison and
\eqref{eq:bandlower} give convergence of
each such lattice information. For the
lower bound take slightly smaller enlargements
on the same graph, which give the required
strict comparisons. The finite chain rule
and \eqref{eq:bandchain} now identify the
limit for the two enlarged unions. It is at
most $\mathcal I_{\mathbb P}(G(K^\eta):
G(L^\eta))$ by inclusion. Let $\epsilon$
and $\eta$ go to zero to prove
\eqref{eq:bandupper}.
\end{proof}

\subsection{Two consequences for separated patches}

First, the estimate \eqref{eq:graphboundary} passes to the
closed information on the same graph. Under the hypotheses
of Corollary~\ref{cor:graphboundary}, apply \eqref{eq:bandlower}
to the sites in the $d/8$ enlargements of $K,L$. Use the
original region $L$ in the covering argument with gap $d/2$.
Thus $\mathcal I_{\mathbb P}(G(K):G(L))\le C/d$.

Second, for $K$ compact and $L$ a closed exterior, with $Q_R$
the square of radius $R$,
\begin{equation}\label{eq:graphtruncate}
 \mathcal I_{\mathbb P}(G(K):G(L))
    =\lim_{\eta\downarrow0}\ \sup_{R<\infty}
       \mathcal I_{\mathbb P}\big(G(K^\eta):G(L^\eta\cap Q_R)\big).
\end{equation}
Monotonicity and the definition by open neighbourhoods give
the upper bound on the right side. For the reverse bound fix
$\eta$ much smaller than the gap and choose finite readings in
sufficiently narrow tubes about the original pair. On the exterior
side the tube algebra is generated by compact horizontal patches
by \eqref{eq:exhaustplane}. No entire horizontal plane is in this
tube. Thus we may approximate the reading to any precision using
a finite list of these patches, by Lemma~\ref{lem:boundedapproximants}
and \eqref{eq:readingunits}. For this list take $R$ sufficiently
large. Each patch lies strictly inside $G(L^\eta\cap Q_R)$ in the
sense of $\ll$. Indeed the margin at the spatial boundary of
$L^\eta$ follows from the slope bound and the small tube width,
and at $\partial Q_R$ from compactness. The same comparison with
$G(K^\eta)$ holds for the whole first tube. By
Lemma~\ref{lem:graphembed} the readings so obtained count in
every neighbourhood of the enlarged compact pair. Finite
information is continuous in their joint state. Taking the
supremum proves \eqref{eq:graphtruncate}.

\section{A lower bound by four modular evolutions}
\label{sec:modulargap}

We bound a conditional mutual information below by an
integral of squared matrix elements. The test vectors lie
on the common interior and the far exterior. These vectors
will remain available as the regions approach one another.
We give the convergence argument for the modular operators
here and apply it at positive separation in
Theorem~\ref{thm:gapforms}.

\subsection{The finite matrix inequality}

Let $A,B,D$ be three finite systems with
a joint state and purify it by $X$. Use
$\Omega$ for the pure vector and write
$\rho_E$ for each reduced state. On each
kernel define the imaginary powers to be
the identity. On the joint Hilbert space
write
\[
        U_E(t)=\rho_E^{\mathrm i t}
                          \rho_{E^c}^{-\mathrm i t},
  \qquad d\nu(t)=\frac{\pi}{2\sinh^2(\pi t)}\dd t .
\]
The complement is in the pure system.
The two factors fix the vector jointly
by the expansion in Schmidt bases. Use
$E_{00}=D$, $E_{10}=D A$, $E_{01}=D B$,
$E_{11}=D A B$ and $U_{ij}=U_{E_{ij}}$.

\begin{theorem}\label{thm:modulargap}
For contractions $L$ on $D$
and $M$ on $X$,
\begin{align}
 4 I(A:B\mid D)
   \ \ge\ \int_\R
   \left|\laa{L\Omega,\left(
       U_{01}(t) U_{11}(-t)
        -U_{00}(t) U_{10}(-t)\right) M\Omega}\right|^2
                                                   d\nu(t).
 \label{eq:modulargap}
\end{align}
The purifying space can have any dimension.
\end{theorem}

\begin{proof}
Use the matrix optimization of \eqref{eq:planeinfospec} twice.
For $i=1,0$ respectively put
\[
 (r_1,s_1)=(\rho_{A D B},1_A\otimes\rho_{D B}),\qquad
 (r_0,s_0)=(\rho_{A D},1_A\otimes\rho_D).
\]
Both matrices in the second pair are partial traces of the first
pair. Also $\supp r_i\subset\supp s_i$, since the projection on
$\ker s_i$ has zero expectation. The comparison matrices $s_i$
need no normalization.

\paragraph{An exact sum of squares.}
For $b>0$ let $Z_i$ attain $Q_b(r_i,s_i)$ in
\eqref{eq:relativequadratic}.
Write $P_{i,\mu},Q_{i,\lambda}$ for the spectral projections
of $s_i,r_i$ at $\mu,\lambda$. By \eqref{eq:planeinfospec} take
\[
           Z_i=\sum_{\mu,\lambda>0}
                  \frac{\lambda}{\mu+b\lambda}P_{i,\mu}Q_{i,\lambda}.
\]
The support inclusion removes terms with $\mu=0$.
Testing the larger problem at $Z_0\otimes1_B$ gives exactly
the smaller maximum. Thus with $Y_b=Z_1-Z_0\otimes1_B$,
\begin{equation}\label{eq:conditionaldefect}
 I(A:B\mid D)=\int_0^\infty
      \left(\|\sqrt{s_1}Y_b\|_{\rm HS}^2+b\|Y_b\Omega\|^2\right)\dd b .
\end{equation}
Indeed the integrand is the difference of maxima by completion
of the square, since $\|Y_b\Omega\|^2=\operatorname{Tr}(r_1Y_b^*Y_b)$.
Subtract $1/(1+b)$ from each maximum and integrate. By
\eqref{eq:relativeintegral} this gives
$\operatorname{Tr}r_i(\log r_i-\log s_i)$, respectively
$S(DB)-S(ADB)$ and $S(D)-S(AD)$.

\paragraph{From resolvents to imaginary powers.}
For $a,c>0$ and $h=\log(a/c)$,
\begin{equation}\label{eq:modularmellin}
 \int_0^\infty\left|\frac b{b+a}-\frac b{b+c}\right|^2
                    \frac{\dd b}{b}
       = 2(f(h)-1)
       =\int_\R |a^{\mathrm i t}-c^{\mathrm i t}|^2\,d\nu(t),
\end{equation}
with the same $f$ as in \eqref{eq:logkernel}. For $a\ne c$ the
left integrand against $\dd b$ is
\[
  \frac{a+c}{a-c}\left(\frac1{b+c}-\frac1{b+a}\right)
                  -\frac a{(b+a)^2}-\frac c{(b+c)^2}.
\]
Integrating gives $h\coth(h/2)-2$. The other equality is
\eqref{eq:logkernel}. For any finite vector list $v_a$ with
$\sum_a v_a=0$ we may therefore replace $b/(b+a)$ by
$a^{\mathrm i t}$ in the squared integral of their linear
combination, changing $\dd b/b$ to $d\nu(t)$. Indeed subtract
one common term in each list of scalar functions. Their
distances determine the Gram matrices by polarization, since
the second matrix is real by symmetry in $t$.

Apply this to $bY_b\Omega$. The coefficients are
$P_{i,\mu}Q_{i,\lambda}\Omega$ with signs $+$ for $i=1$ and
$-$ for $i=0$, indexed by $a=\mu/\lambda$. They sum to zero.
Thus the second term of \eqref{eq:conditionaldefect} integrates to
\[
    \int_\R\|(s_1^{\mathrm i t}r_1^{-\mathrm i t}
                   -s_0^{\mathrm i t}r_0^{-\mathrm i t})\Omega\|^2
                                                        d\nu(t).
\]
All powers act on the indicated supports. Move the rightmost
power of each product to its complement on the vacuum by the
Schmidt expansion. We obtain $\int\|(W_1-W_0)\Omega\|^2\,d\nu$
where
\[
       W_1=\rho_{D B}^{\mathrm i t}\rho_X^{-\mathrm i t},
       \qquad
       W_0=\rho_D^{\mathrm i t}\rho_{B X}^{-\mathrm i t}.
\]

\paragraph{The four evolutions.}
Test $L^*M$ in $W_1\Omega,W_0\Omega$. The difference of the
expectations costs at most $2\|(W_1-W_0)\Omega\|$. Conjugation
by $W_1^*$ acts on $L$ as $U_{01}(-t)$ and on $M$ as
$U_{11}(-t)$. Since both modular unitaries fix the vacuum,
\[
        \langle W_1\Omega,L^*M W_1\Omega\rangle
            =\langle L\Omega,U_{01}(t)U_{11}(-t)M\Omega\rangle .
\]
For $W_0$ use $U_{00},U_{10}$. Square and integrate to get
\eqref{eq:modulargap}.
\end{proof}

\subsection{Modular operators under approximation}

We give the needed convergence argument.
On a separable space with cyclic and
separating unit vector $\Omega$ for a
weakly closed unital adjoint algebra
$\mathfrak M$, use the closed antilinear
operator
\[
           S=\overline{(A\Omega\mapsto A^*\Omega)},
                 \qquad \Delta=S^*S .
\]
The adjoint is the antilinear adjoint,
equivalently the adjoint in the real
Hilbert space with scalar product given
by the real part. We use $U(t)=\Delta^{\mathrm i t}$.
Here are basic facts and their verification
to specify exactly the input concerning
these operators.

The vector $\Omega$ is cyclic for $\mathfrak M'$. The
projection onto the closure of $\mathfrak M'\Omega$ lies in
$\mathfrak M''=\mathfrak M$ by Lemma~\ref{lem:boundedapproximants}
and fixes the separating vector.

The two real subspaces
\begin{equation}
 \begin{split}
   \mathcal G&=\overline{\{(A\Omega,A^*\Omega):
                                            A\in\mathfrak M\}},\\
   \mathcal J&=\overline{\{(B\Omega,-B^*\Omega):
                                            B\in\mathfrak M'\}}
 \end{split}
 \label{eq:modulargraphs}
\end{equation}
are orthogonal and complementary. Orthogonality
follows from commutation. It also shows
closability of $S$ on the initial vectors
by density of $\mathfrak M'\Omega$. To see
complementarity let $(\xi,-\eta)$ be real
orthogonal to $\mathcal G$. Testing also with
$\mathrm i A$ gives
\[
              \laa{A\Omega,\xi}=\laa{\eta,A^*\Omega}.
\]
Define $B_0(A\Omega)=A\xi$. Its ordinary
adjoint is defined on all $A\Omega$ with
value $A\eta$, by the displayed relation
on products. Thus its closure $B$ commutes
with every unitary of $\mathfrak M$ including
domain invariance, by the core definition.
The bounded operators $B\1_{[0,n]}(|B|)$
belong to $\mathfrak M'$ by spectral
calculus, since unitaries span a unital
weakly closed adjoint algebra by applying
the functional calculus to self-adjoint
contractions. On $\Omega$ these operators
and their adjoints converge to $\xi,\eta$,
respectively. This proves complementarity.

The closed graph of $S$ is symmetric under
exchange of its two coordinates, so $S$ is
injective with dense range. In particular
$\Delta$ is positive with no kernel. The
first coordinate of the orthogonal projection
of $(v,0)$ on $\mathcal G$ is
$(1+\Delta)^{-1}v$, by minimizing
$\|u-v\|^2+\|Su\|^2$ on the form domain.
Furthermore $S\Omega=S^*\Omega=\Omega$ by
the defining pairings, so $U(t)\Omega=\Omega$.

Take isometries $J_n:\mathcal H_{\rm p}\to\mathcal H_n$
with $J_n\Omega=\Omega_n$. Let $\mathfrak M_n$ have cyclic
separating vector $\Omega_n$, or be a full matrix factor with
pure vector on the joint system. In the latter case use the two
imaginary powers in \eqref{eq:modulargap} at any Schmidt rank.

\begin{lemma}[Convergence on the two graphs]\label{lem:modularconvergence}
Suppose each of the graphs \eqref{eq:modulargraphs} has a dense
set of pairs whose images under $J_n\oplus J_n$ have distance
$o(1)$ from the corresponding graph for $\mathfrak M_n$.
Then for every vector $v$ and $T<\infty$,
\begin{equation}
   \sup_{|t|\le T}\|U_n(t)J_n v-J_n U(t)v\|\longrightarrow0 .
 \label{eq:modularconvergence}
\end{equation}
For full matrix factors the second approximation follows if
every weak subsequential limit of $J_n^* A_n J_n$ for contractions
$A_n\in\mathfrak M_n$ belongs to $\mathfrak M$.
\end{lemma}

\begin{proof}
Let $R_n v$ be the first coordinate of the real projection of
$(v,0)$ onto the first graph for $\mathfrak M_n$. Then
$R_n J_n v-J_n R v\to0$ with $R=(1+\Delta)^{-1}$. Indeed
split $(v,0)$ by \eqref{eq:modulargraphs}, approximate both
parts as assumed and use orthogonality also at finite $n$.

In the matrix case write the Schmidt vector as
$\sum_a\sqrt{p_a}\,e_a\otimes f_a$. On a basis vector
$e_a\otimes f_b$ in the product of the two supports, $R_n$
acts by $p_b/(p_a+p_b)$. Indeed the matrix unit $zE_{ab}$
gives the graph pair
$(z\sqrt{p_b}\,e_a\otimes f_b,\bar z\sqrt{p_a}\,e_b\otimes f_a)$.
Off this product the first coordinate projection is either
zero or one on each basis vector. Thus in both cases $R_n$
is a positive contraction and on $0<r<1$ the unitaries are
the functions $((1-r)/r)^{\mathrm i t}$ of $R_n$.

Polynomials give convergence on embedded vectors for every
continuous function on $[0,1]$, uniformly on compact families
by finite nets. Use this for the indicated powers times a
continuous cutoff inside $(0,1)$, with $|t|\le T$. The lost
norm tends uniformly to zero as the cutoff tends to one,
since $R$ has no spectral mass at either endpoint. This proves
\eqref{eq:modularconvergence} even with kernels at finite $n$.

Finally apply Lemma~\ref{lem:factorrecovery} to the complementary
tensor factor, with $J_n v$ as comparison vectors. The weak limits
of tests on the first factor are the weak limits of their compressions.
By hypothesis they belong to $\mathfrak M$, so they commute with
$\mathfrak M'$. Every contraction of $\mathfrak M'$ thus has
contraction realizations converging strongly with adjoints.
This gives the second graph approximation.
\end{proof}

\section{Closed graph patches and monotone limits}
\label{sec:graphmodular}

For a compact graph patch $G$ with nonempty spatial interior,
$\Omega$ is cyclic and separating for $\mathfrak M(G)$ of
\eqref{eq:closedgraph}, also for finite unions at positive
spacelike gaps. A small horizontal ball centred over an
interior point has its algebra inside by Lemma~\ref{lem:graphembed}.
A distant ball has its algebra in the commutant. Use cyclicity
on both balls.

\begin{lemma}[Order from boundary times]\leavevmode\label{lem:edgeorder}
Let $G=\Gamma_f K$ and $G'=\Gamma_{f'}K'$ be patches over
compact sets or closed exteriors, with the slope and support
bounds of Theorem~\ref{thm:graphalgebra}. Suppose
$K\subset K'$ and for some $b\ge0$,
\begin{equation}\label{eq:chordorder}
 |f(x)-f'(y)|+b\le |x-y|\quad(x\in\partial K,\ y\in\partial K').
\end{equation}
Then $G\preccurlyeq G'$ and hence
$\mathfrak M(G)\subset\mathfrak M(G')$. For $b>0$ we have
$G\ll G'$ with margin at least $b$. In particular the times on
the boundary determine the closed algebra.

For the following convergence assertion take $G,G_n$ compact
and assume
$\mathfrak M(G)\subset\mathfrak M(G_n)$ and
$\sup_{z\in G_n}\dist(z,G)\to0$. If $K$ has interior, the
modular groups converge strongly to that of $G$, locally
uniformly in time.
\end{lemma}
\begin{proof}
Join $p\in K$ by a segment to $q$ outside the spatial
$\delta$-enlargement of $K'$. Take the first exit $x$ from
$K$ and the last exit $y$ from $K'$. Use the two slope bounds
on the end pieces and \eqref{eq:chordorder} between the exits.
The margin is at least
\[
 |p-q|-|f(p)-f'(q)|\ge b+(1-\kappa_1)(|p-x|+|y-q|).
\]
Here $|y-q|\ge\delta$. This gives the order of
\sect{sec:graphinformation}, and for $b>0$ one can let
$\delta\downarrow0$. For two extensions with the same boundary
times use a single boundary crossing in both directions.

For the limit, at each $\eta>0$ we eventually have
\begin{equation}\label{eq:outertube}
 \mathfrak M(G)\subset\mathfrak M(G_n)\subset\mathcal N(G^{<\eta}).
\end{equation}
The last algebra has cyclic separating vacuum for small $\eta$ by
the same ball argument. Its commutants increase to generate
$\mathfrak M(G)'$ by \eqref{eq:closedgraph} and the double
commutant theorem. Thus in Lemma~\ref{lem:modularconvergence}
the first graph is approximated by inclusion and the second
by Lemma~\ref{lem:boundedapproximants} on these commutants.
\end{proof}

\paragraph{Monotone limits.}
Along an increasing one-parameter family of algebras the earlier
unit balls are strongly dense with adjoints in the current unit
ball except at countably many parameters. Indeed this topology
on the unit ball has a countable base by evaluation on a dense
list. Each basic open set can first meet the family only once.

For monotone limits assume $\Omega$ cyclic and separating
throughout, including at the join or intersection. The same
argument as for \eqref{eq:outertube} gives strong convergence
of the modular groups, locally uniformly in time. For increasing
families interchange the two graphs.

\paragraph{Invariance under modular evolution.}
For $G$ as above use one index per patch in
Proposition~\ref{prop:nestedreadings}, with the two choices
equal. The modular unitaries preserve the full matrix factor
on the selected outputs, even with kernels. Realize a
contraction of $\mathfrak M(G)$ by part two, conjugate and
compress. By Lemma~\ref{lem:modularconvergence} the weak limit
is its conjugate by the limiting modular unitary. By part one
this belongs to $\mathfrak M(G)$. Both signs of time give
equality.

\section{The modular inequality at positive separation}
\label{sec:gapforms}

\begin{theorem}\label{thm:gapforms}
Let $G_0\preccurlyeq G_1$ and $H_0\preccurlyeq H_1$ be compact
graph patches with nonempty spatial interiors. Require a strict
spacelike gap and $I_{ij}=\mathcal I_{\mathbb P}(G_i:H_j)<\infty$
for each $i,j$. Write $U_{ij}$ for the modular group of
$\mathfrak C_{ij}=\mathfrak M(G_i\cup H_j)$.
Then for contractions $L\in\mathfrak C_{00}$
and $M\in\mathfrak C_{11}'$,
\begin{equation}
 4\sum_{i,j}(-1)^{i+j}I_{ij}
 \ \ge\ \int_\R\left|
       \laa{L\Omega,(U_{01}(t)U_{11}(-t)
                      -U_{00}(t)U_{10}(-t))M\Omega}
                   \right|^2 d\nu(t).
 \label{eq:gapforms}
\end{equation}
\end{theorem}

Each pair may lie on its own admissible graph, in which case
Theorem~\ref{thm:timebands} gives finiteness.

\begin{proof}
Use Proposition~\ref{prop:nestedreadings} at the two indices $G,H$.
Its first two parts give simultaneous modular convergence by
Lemma~\ref{lem:modularconvergence} and \sect{sec:graphmodular}.
Part two realizes $L$ on the two smaller factors. The lemma's
proof realizes $M$ on the joint complement of the larger ones.
In Theorem~\ref{thm:modulargap} take $D=P_G P_H$, $A=Q_G$,
$B=Q_H$. The conditional information is the alternating sum of
the four pair informations. These converge by part three of the
proposition. Apply Fatou's lemma on the right.
\end{proof}

%% file: 23-generators.tex
\chapter{The modular identity and the conformal generators}\label{ch:generators}
\begin{chapterguide}
We state the modular identity in \eqref{eq:conemarkov} and prove it at a
maximum in \chap{maximum}. To see how it acts on spins, start with the
two-tip formula \eqref{eq:diskcharge}. The circle mean
\eqref{eq:chargecircle} fixes the spatial dependence with the wedge
normalization. Lemma~\ref{lem:spinmodular} uses small disks.
\par\smallskip
\road{sec:coneequality}{The equality required on a light cone}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:wedgeforms}{A wedge and a truncated cone}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:conewave}{A wave equation in the inverted tip}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:tipinversion}{Comparison of the two tip formulas}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:diskcharge}{The disk form at a general centre}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:spinmodular}{Action of the two forms on one spin}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:diskspin}{Products and Euclidean conformal covariance}.
\end{chapterguide}

\section{The equality required on a light cone}
\label{sec:coneequality}

Fix one limiting law. For a closed patch $G$ use the
algebra $\mathfrak M(G)$ of \sect{sec:graphmodular},
its modular operator $\Delta_G$ and $U_G(t)=\Delta_G^{\mathrm i t}$.
The choice of a maximum in \chap{maximum} will give the
following identity for that law.

\noindent\textbf{Hypothesis M for one law.}
Fix a tip $x$ and a round cut of radius $R>0$ on its future
cone. On two closed arcs of $S^1$ separated by positive gaps
choose respective pairs of functions $f_0\le f_1$, $g_0\le g_1$,
each supported inside its arc. In the rest frame of the cut use
\[
    \rho_{ij}(n)=R(1+f_i(n)+g_j(n)),\qquad
    x+\rho_{ij}(n)(1,n),\qquad i,j\in\{0,1\}.
\]
The second expression parametrizes the edge. Thus each ray's
time displacement equals its own radial displacement. Neither
pair need start at zero. Let $U_{ij}$ be the modular group for
the closed disk lifted from this edge using any admissible
extension of its time, as in \sect{sec:graphmodular}.
We require a common $\epsilon_0>0$, independent of the tip,
radius and arcs, such that whenever the four Lipschitz norms
are at most $\epsilon_0$,
\begin{equation}
       U_{01}(s)U_{11}(-s)=U_{00}(s)U_{10}(-s)
                           \qquad (s\in\R).
 \label{eq:conemarkov}
\end{equation}
Bounded open algebras are covariant by \sect{sec:graphinformation},
so the identity transfers to other frames. The antiunitary
time reversal of \sect{sec:tiltinformation} gives the past-cone
version, replacing $s$ by $-s$. Only the derivative at zero in
interior vectors will be used.

\begin{theorem}\label{thm:diskspin}
Under Hypothesis M the Euclidean spin law satisfies
\eqref{eq:maincovariance} for some $1/2<\Delta<3/4$.
\end{theorem}

We first compute the modular form of a round disk on interior
tests. Its dependence on the two tips leaves just two forms
$D,C$ to identify. To test $D$ on the spin at zero, take a
distant measurement that annihilates this spin. It cancels the
leading term of \eqref{eq:spinouter} throughout the modular
motion of a small disk. Thus $D$ acts by a scalar on the spin at
zero. The upper power in \eqref{eq:continuumcomparison} makes
the action of $C$ there vanish. A product rule will follow by
differentiating a bounded-region matrix element.

\section{A wedge and a truncated cone}
\label{sec:wedgeforms}

Here and in the next sections the space is the
wave space of one limiting law. We use the open
region algebras $\mathcal N$ from
\sect{sec:graphalgebra}. In the unbounded regions used below
this is the join over relatively compact open subsets. Indeed
no full time plane fits, and \eqref{eq:exhaustplane} recovers
each exterior from compact pieces. Use positive time as in
Section~\ref{sec:waveoperators}. We set
\[
             K_O=-\frac{\log\Delta_O}{2\pi},
       \qquad V_O(s)=\exp(\mathrm i s K_O).
\]
The factor and the sign are important in this argument.
We derive the normalization on wedges, including all the
bounded measurements, and compare a wedge to a cone
truncated by a null plane. For background
on the wedge and positive translations see
\cite[Section~3]{guido}.
For the real space method for half-sided inclusions
see \cite[Sections~3--6]{longo}, an unrefereed preprint. Below we
use the wedge translated along one of its sides
as comparison, and give the details including the
first moment domain. We do not assume the
local modular covariance of double cones used
in \cite{gl}, Section 3.3.

\subsection{Conventions for the forms}

Take the real space $E_O$ of vectors in the closed
real span of $A\Omega$ for $A=A^*$ in the algebra.
When $\Omega$ is cyclic and separating,
$E_O\cap\mathrm i E_O=0$ and
$E_O+\mathrm i E_O$ is dense. Indeed the Tomita
operator of \eqref{eq:modulargraphs} is precisely
$S(h+\mathrm i k)=h-\mathrm i k$ on that sum.
The same formula defines $S$ for any closed real
space with these two properties, called standard.
It is a closed antilinear involution. Its polar
decomposition $J\Delta^{1/2}$ has $J$ an antiunitary
involution and $J\Delta J=\Delta^{-1}$, by taking
the inverse polar decomposition. Hence $\Delta^{\mathrm i t}$
preserves the real space. The graph calculation
in Section~\ref{sec:modulargap} gives $S^*$ for
the commutant.

We write $K[\psi]$ for a quadratic form on vectors
with finite absolute first spectral moment and use
inner products linear on the right. For an inclusion
$E_1\subset E_2$ of standard spaces one has
\begin{equation}
 \Delta_1\ge\Delta_2,\quad
 \log(1+\Delta_1^{-1})\le\log(1+\Delta_2^{-1}),
 \quad \log(1+\Delta_1)\ge\log(1+\Delta_2).
 \label{eq:wedgeorder}
\end{equation}
The first comparison is by restriction of the
closed form $\|S\psi\|^2$. Take positive resolvents
by minimizing the quadratic with a linear source.
This reverses order and taking the parameter to
zero gives the inverse comparison. Integrate
resolvents to obtain the logarithms. For example
$\log(1+1/x)=\int_0^1(x+t)^{-1}\dd t$.
Subtract the last two expressions and divide by
$2\pi$ to obtain $K_1\le K_2$ where defined.
If $\psi=A\Omega$ on the smaller side then
$\laa{\psi,\log(1+\Delta_1)\psi}\le\|A^*\Omega\|^2$.
A finite moment on the larger side is therefore
enough. This also applies to graph limits of
such pairs.

For increasing spaces with standard closed union,
the two logarithm forms converge on these vectors
to the forms of the union, whenever the stated
bounds are finite. Indeed the resolvents converge
strongly by projection onto the increasing graphs,
using the norm with arbitrary positive relative
weight on the two entries. Use monotone convergence
for the inverse logarithm and domination by the
initial form for the other one, integrating
$(1+t)^{-1}-(\Delta+t+1)^{-1}$ on $t>0$ for the
latter. A decreasing intersection has the same
conclusion with the monotonicities exchanged,
using convergence of projections onto decreasing
graphs. For decreasing algebras with standard
intersection the real space intersection is
the one for the algebra by the commutant
argument of Section~\ref{sec:graphmodular}.
For an increasing join, graph density follows
from weak density by taking convex combinations
on the pair of vectors.

One useful domain observation is as follows.
If $e^{\mathrm i s L'}=e^{\mathrm i h(s)P}
e^{\mathrm i s L}$ with $h$ smooth, $h(0)=0$,
then on vectors of finite first absolute moment
for $P,L$ the same moment is finite for $L'$ and
\begin{equation}
                 L'[\psi]=L[\psi]+h'(0)P[\psi].
 \label{eq:wedgefirst}
\end{equation}
Here we use $h(s)$ linear to first order with
$h'(0)\ne0$, or identically zero. Indeed the
moment condition for $L$ is equivalent to
integrability near zero of
$\|(e^{\mathrm i sL}-1)\psi\|^2/s^2$, by scaling
in the spectral integral. Apply the triangle
inequality and change variables. Each squared
increment is $o(|s|)$ by dominated convergence,
so differentiation of the expectation gives the
formula. Conversely, the two moments for $L,L'$
give the one for $P$ when $h'(0)\ne0$, by the
same argument with the product and the inverse.

We will apply this calculus to compactly supported
products of smooth wave spin smears. If their supports
lie in an open set $O$, the bounded approximations of
\sect{sec:cyclicball} belong to $\mathcal N(O)$. In
particular such a product $A$ gives a graph pair
$(A\Omega,A^*\Omega)$ in \eqref{eq:modulargraphs}.

\subsection{The wedge normalization}

For the right wedge $W=\{t+x_1>0,\ t-x_1<0\}$ use the
boost generator $B$ of \sect{sec:wavecore}. Thus $e^{\mathrm i sB}$
multiplies $v=t+x_1,w=t-x_1$ by $e^s,e^{-s}$, respectively.
Then
\begin{equation}
                        K_W=B.
 \label{eq:wedgenorm}
\end{equation}
Indeed the Tomita operator for $\mathcal N(W)$ contains the
pairs of Lemma~\ref{lem:orderedcore}, by the bounded
approximations above. Hence it extends $S_+=J_*e^{-\pi B}$.
Locality puts the opposite pairs in the graph of the Tomita
operator for the commutant. By \eqref{eq:modulargraphs} this
is the adjoint, so it extends $S_-=S_+^*$. This forces equality
on both sides and proves \eqref{eq:wedgenorm}, also on moving
the whole configuration to another frame.

\subsection{Two single-sided comparisons}

We need the change of the generator when the vertex of a cone
moves along a null ray. The first relation fixes the translation
term. The second fixes the dependence on the distance to the
truncating plane in Proposition~\ref{prop:wedgepara}.

\begin{lemma}\label{lem:wedgeaffine}
Let $E$ be a standard real subspace of a separable complex
Hilbert space, $K$ its normalized logarithm and $V(s)=e^{\mathrm i sK}$.
\begin{enumerate}
\item If $T(a)=e^{\mathrm i aP}$ with $P\ge0$
takes $E$ into itself for $a\ge0$, then
\begin{equation}
             V(s)T(a)V(-s)=T(e^s a).
 \label{eq:wedgedilate}
\end{equation}
\item If $F\subset E$ is standard real with
$V(s)F\subset F$ for $s\ge0$, write
$F_s=V(s)F$. Then for vectors with finite
absolute first moments at $E,F$ the moments
at all $F_s$ are finite and
\begin{equation}
            (K-K_{F_s})[\psi]
                    =e^s(K-K_F)[\psi] .
 \label{eq:wedgeinclude}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For part one let $S=J\Delta^{1/2}$ be the involution for $E$.
For $b\ge0$ the inclusion gives $ST(b)=T(b)S$ on
$\operatorname{Dom}S=E+\mathrm i E$. Hence
$\Delta^{1/2}T(b)\Delta^{-1/2}=JT(b)J$ on
$\operatorname{Ran}\Delta^{1/2}$. Fix $a>0$ and consider
\[
 X(z)=V(z)T(-a e^{-z})V(-z),\qquad 0\le\operatorname{Im}z\le\pi .
\]
Define the entries first on vectors of compact $K$ spectrum,
applying $V(-\bar z)$ to the left test and $V(-z)$ to the right.
Both vectors stay bounded on the strip. The middle operator
is contractive by $P\ge0$ since $-a e^{-z}$ lies in the closed
upper half-plane. At $z=s+\mathrm i\pi$ the right test before
applying $\Delta^{-1/2}$ still has compact spectrum and lies in
$\operatorname{Ran}\Delta^{1/2}$. Thus, since
$V(\mathrm i\pi)=\Delta^{1/2}$ and $J$ commutes with $V(s)$,
\[
 X(s+\mathrm i\pi)=V(s)JT(a e^{-s})JV(-s)=JX(s)^*J .
\]
Both edges are unitary, so the three-lines theorem gives
contractions throughout the strip. The map $X\mapsto JX^*J$
is a complex linear involutive isometry. Apply it on alternate
translates of the strip by $\mathrm i\pi$. The entries agree at
every join, so Morera's theorem gives bounded entire functions.
Thus $X(s)=X(0)$,
giving \eqref{eq:wedgedilate} first for negative translations,
then for all translations by taking adjoints.

\paragraph{Lifting a real equivalence.}
For part two, a real orthogonal equivalence
of two $E$'s intertwining their $V$'s lifts
to a complex unitary. In fact on $h,k\in E$
the imaginary scalar product is determined by
the real product and $V$. To see this put
$L=\log\Delta$ and take the spectral measure
$\mu_{hk}$ of $L$ between $h,k$. From
$S h=h,S k=k$ one has
$\overline{\mu_{hk}(-\dd l)}=e^l\mu_{hk}(\dd l)$,
where the left side denotes the reflected
conjugate measure. Hence
$\operatorname{Re}\laa{h,e^{\mathrm i t L}k}$
determines $(1+e^l)\mu_{hk}/2$ by Fourier
uniqueness. The lift follows by complex
linearity and density. The same statement
for a real orthogonal projection commuting
with $V$ follows by lifting its reflection.
The lift is an orthogonal projection preserving
$E$ and commuting with $S$ on its domain.

\paragraph{The moving spaces.}
The real orthogonal projections $Q_s$ in $E$ onto $F_s=V(s)F$
decrease with $s$ and satisfy $Q_s=V(s)Q_0V(-s)$.
The closed union and the intersection are invariant under $V$,
so their projections lift as above. The closed union is $E$
since its lift fixes the dense $F+\mathrm i F$. The projection
on the intersection preserves every $F_s$. Split off its
complex range, on which all the real spaces coincide. On
what remains $Q_s$ decreases from one to zero.

We identify this part of $E$ with a real $L^2$ space on the
line. Only scalar norms need to be differentiated. On smooth
vectors $h$ for $V$, dense by convolution, set
\begin{equation}\label{eq:wedgefiber}
 \|j h\|^2=\left.\frac{\dd}{\dd a}\|Q_0 V(a)h\|^2\right|_{a=0},
 \qquad (\mathcal W h)(u)=j V(-u)h .
\end{equation}
The derivative is a nonnegative quadratic form since
$\|Q_0 V(a)h\|=\|Q_{-a}h\|$. Take $j$ to be the map to the
real Hilbert completion of the quotient by its null space.
The derivative is bounded by $2\|h\|\,\|Kh\|$, so $\mathcal W h$ is
continuous. Integration gives
\[
    \int_s^\infty\|(\mathcal W h)(u)\|^2\dd u
      =-\int_s^\infty \frac{\dd}{\dd u}\|Q_u h\|^2\dd u=\|Q_s h\|^2 .
\]
Thus $\mathcal W$ extends to an isometry carrying $V(a)$ to translation
by $a$. For $P_s$ multiplication by $\1_{(s,\infty)}$ we have
$\mathcal W^*P_s\mathcal W=Q_s$ by polarization, hence $P_s\mathcal W=\mathcal W Q_s$ by equality
of norms. In particular the range contains interval restrictions
of all translates of $\mathcal W h$. On any bounded interval approximate
the constant $jh$ by such translates, using on each short piece
the translate centred at its midpoint. Interval indicators times
$jh$ are total, so $\mathcal W$ is onto. Thus $F$ corresponds to support
on the positive half-line.

\paragraph{Comparison with a translated wedge.}
Use the real space for the right wedge $W$
and its subspace for $W$ translated by
one in $v$. They satisfy the hypotheses
by \eqref{eq:wedgenorm}. The moving summand
is nonzero. Indeed the two generators are
$B$ and $B-P_v$ on smooth vectors by the
Poincar\'e relations, and $P_v$ is nonzero
by rotations and the nonconstant spin pair.
The assertion \eqref{eq:wedgeinclude} there
follows from \eqref{eq:wedgefirst}, since
the wedge translated by $c$ has modular
group
\[
            T(c)V(s)T(-c)=T(c(1-e^s))V(s)
\]
with $T$ the $v$ translations. In particular finite moments
at $c=0,1$ give a finite moment for $P_v$ by the converse in
\eqref{eq:wedgefirst}. Thus the form difference at $c=e^r$
is $e^r P_v[\psi]$. This holds on the moving summand since
the splitting reduces both modular groups and hence the
translations given by their products.

If the original moving summand is nonzero, take countably
many orthogonal copies of each moving summand. The two real
spaces of values in \eqref{eq:wedgefiber} now have the same
countably infinite dimension by separability. Identifying them
gives a real equivalence intertwining $V$ and carrying every
$F_s$ across. Its complex lift intertwines the modular groups.
Apply the comparison on these sums and restrict back to one
copy. On the common summand both differences vanish.
\end{proof}

\subsection{The null boundary value}

Let $\psi=A\Omega$ with $A$ supported in the
open double cone $|t|+|\mathbf x|<R$.
Assume $\psi$ smooth for the Poincar\'e group.
We also permit graph limits with a common
adjoint vector, for example the wave tests
above. Write $\mathcal E=\laa{\psi,H\psi}$.
For $a,Y>R$ and a spatial unit vector $n$
write $O_n(a,Y)$ for the intersection of
the open future cone of $(-a,0)$ with
$t-n\cdot\mathbf x<Y$. Use angular probability
measure $\dd n$.

\begin{proposition}\label{prop:wedgepara}
For a nonnegative locally
bounded measurable function $C_+(Y)$,
independent of $a$, one has
\begin{equation}
 \int K_{O_n(a,Y)}[\psi]\dd n
        =\tfrac12(a+Y)\mathcal E-\frac{C_+(Y)}{a+Y}.
 \label{eq:wedgepara}
\end{equation}
The time-reversed construction gives the
same formula with $C_-$, with the future
tip at time $a$ and the other plane to
the past. Both averages are bounded below
by $-\|A^*\Omega\|^2/(2\pi)$.
\end{proposition}

\begin{proof}
In the $n$ frame put $v=t+n\cdot\mathbf x$,
$w=t-n\cdot\mathbf x$. Use the containing
wedge $v>c,\ w<Y$ and the smaller region
given by $w<Y$ and the future cone from
$v=c,\ w=Y-d$, at transverse coordinate
zero. Its open algebra is standard by the
interior and the opposite wedge. For fixed $c,Y$ the wedge boost multiplies
$d$ by $e^{-s}$ and the difference of forms by $e^s$,
by \eqref{eq:wedgeinclude}. Thus the difference is a
nonnegative coefficient divided by $d$. For fixed $Y,d$,
increasing $c$ translates both regions inside themselves
in the positive $v$ direction. By
\eqref{eq:wedgedilate} and \eqref{eq:wedgefirst}
their generators change by the same linear
translation term on the given vector.
Thus the coefficient is independent of $c$
as well. These comparisons require just one
starting pair of finite moments. For example
take $c=-a,\ d=a+Y$ with $a>R$. Both moments
are finite by \eqref{eq:wedgeorder} and
\eqref{eq:wedgenorm}, which also give the
lower bound. The bounds are uniform in $n$ and locally
uniform in $Y$ at this fixed $a$.

For $c=-a,\ d=a+Y$ the smaller region is $O_n(a,Y)$.
At fixed $a,Y$ its form is measurable in $n$. Apply bounded
continuous truncations to the normalized logarithm for one
direction and rotate the vector. Each truncation gives a continuous
function and the first moments give pointwise convergence.
The wedge generator is $B_n+a P_v+Y P_w$, where $B_n$ is
the boost through the origin. The boost averages to zero and
$P_v,P_w$ average to $H/2$. Angular integration now gives
\eqref{eq:wedgepara}, with $C_+(Y)$ the mean of the nonnegative
coefficients. It is measurable since the left side increases in
$Y$ by inclusion at fixed $a$. Apply time reflection to both
regions and the vector for the other formula.
\end{proof}

\section{A wave equation in the inverted tip}
\label{sec:conewave}

We first deduce a differential equation for round disks.
The input \eqref{eq:conemarkov} concerns small changes on
separated arcs. It implies additivity under sorting profiles
that meet. The point is to approximate a crossing by two
profiles agreeing on a short interval on each side, always
from the larger regions.

Use $z^2=(z^0)^2-|\mathbf z|^2$ for the
timelike square in this argument. For a fixed
past tip $x$, a second tip $y$ in its open
future cuts the cone along
\[
          x+\rho(n)(1,n),\qquad
       \frac{1}{2\rho(n)}=q^0-\mathbf q\cdot n,
       \qquad q=\frac{y-x}{(y-x)^2}.
\]
The disk algebra is that of the closed disk
in the rest frame of $y-x$. It contains
$\mathcal N$ of the open double cone and is
contained in that of every double cone with
strictly enlarged tips. Indeed in the rest
frame a small neighbourhood of each interior
point has shadow inside the disk, by
Theorem~\ref{thm:planeflight}. Conversely
use the neighbourhood definition on the disk.
In the same frame it is the intersection of
the algebras for the slightly enlarged open
double cones. Disk algebras thus increase
under double cone inclusion, including contact,
by first enlarging the target, and decrease
to the limiting algebra under convergence
from outside.

\begin{proposition}\label{prop:conewave}
Assume \eqref{eq:conemarkov}.
Let $\psi$ be an interior test as in
Proposition~\ref{prop:wedgepara}. With $x$
fixed write $F_x(q)$ for the normalized
modular form on $\psi$ of the indicated
disk. In the open set of $q$ where the
localization of the test has a strict interior
margin one has, in distributions,
\begin{equation}
          (\partial_0^2-\partial_1^2-\partial_2^2)
                                 F_x=0 .
 \label{eq:conewave}
\end{equation}
\end{proposition}

\subsection{Order and interchange of two portions}

Work first close to a round cut of radius
$\rho_*$ in one fixed frame. Use the inverse
profile $l=1/(2\rho)$ with
$\|2\rho_* l-1\|_{\rm Lip}$ sufficiently
small. Use any admissible extension of the time into the disk.
Order of radii gives inclusion by Lemma~\ref{lem:edgeorder},
since the time difference of any two points of this cone is
at most their spatial distance. For uniformly converging
profiles take uniformly converging extensions. Indeed after a
common time shift multiply the angular time by a smooth radial
cutoff equal to one on an annulus containing all the edges and
zero near the origin and at infinity. Its derivative is bounded
by $C/\rho_*$. Thus the slope stays small, and uniform approach
from outside gives \eqref{eq:outertube}.
Small boosts give the same algebras in
the new frame by covariance of $\mathcal N$
and the graph definition. Indeed the boosted
graph remains of small slope for the small
changes of frame used here, and its spatial
projection fills the patch bounded by the
new edge. This follows also by applying the
boost to a global small-slope extension.
The spatial map is an invertible linear map
plus a perturbation of small Lipschitz norm.

For all such profiles in a sufficiently small
neighbourhood of the constant keep the test
strictly inside and choose a common containing
wedge. Put $k(l)=K[\psi]$ on the patch.
The forms are bounded by \eqref{eq:wedgeorder}
and the test adjoint, decreasing in $l$,
and continuous under uniform approach from
below. For continuity squeeze the forms in
\eqref{eq:outertube} between the closed patch and the
decreasing neighbourhoods. The latter lie in a common
wedge for small $\eta$, so \sect{sec:wedgeforms} applies.
These properties hold near any fixed
disk in the domain of the proposition after
working in its own rest frame. In particular $k$ is upper semicontinuous under uniform
convergence here. If $l_j\to l$ then $k(l_j)\le k(l-\delta)$
eventually for each small $\delta>0$. Let $\delta$ decrease
to zero. This applies to the sorted profiles below.
The same comparison using small outward shifts of both tips
gives measurability in the two tips of a round disk.
Differentiating the expectation in
\eqref{eq:conemarkov} at zero shows that
$k_{00}+k_{11}=k_{01}+k_{10}$. All four
absolute first moments are finite, and the
product error is $o(|s|)$ by the increment
estimate at \eqref{eq:wedgefirst}.

Now let $l_1,l_2$ be close to the constant
as above and coincide at two distinct
directions. Suppose first that they are
ordered on each of the two intervening
intervals, possibly in opposite ways. We
can exchange the two values on one of the
intervals without changing $k(l_1)+k(l_2)$.
Here and below we can use any common portion
of the profiles outside the changes.
To prove this choose an affine function
$\ell(n)=b-\mathbf c\cdot n$ agreeing with
the two endpoint values, taking $\mathbf c$
parallel to the chord. Its coefficients
after subtracting the constant are bounded
by $C\max_i\|l_i-1/(2\rho_*)\|_{\rm Lip}$
since the shorter angular distance is at
most a fixed multiple of chord length.
For small disjoint windows of radius $\eta$
around the endpoints replace each profile
in those windows by a common interpolation
toward $\ell-C_1\eta$, equal to the latter
in the middle halves. Use the same cutoff
for both, with derivative $O(1/\eta)$.
Take $C_1$ a fixed multiple of the same
small norm, so the approach is from below.
The modified profiles and their exchanges
remain within a fixed multiple of the
original smallness bound. The common new
baseline is round after a small boost, since
its inverse profile is affine with timelike
coefficients. In this frame the two changes
on either side are supported away from the
two endpoints. They satisfy the hypothesis
for sufficiently small original norm,
uniformly in the endpoints and $\eta$.
Indeed the angular map and the ray length
factor of a small boost have bounded first
derivatives and the inverse profiles stay
away from zero in normalized units.
Apply the additive identity and let $\eta$
decrease to zero.

For profiles with finitely many pieces of
ordering the same argument permits
\begin{equation}
           k(l_1)+k(l_2)
       = k(\min(l_1,l_2))+k(\max(l_1,l_2)).
 \label{eq:conevaluation}
\end{equation}
To spell out this extension, start with the
minimum and add the differences on the
individual open intervals of strict ordering.
The increment for one interval is unchanged
by adding differences on any collection of
the other intervals. Use the preceding
two-interval assertion with the endpoints
of the chosen interval and the collection
as the single other change, starting at
the minimum. If there is only one interval
of strict ordering the formula is immediate.
This proves \eqref{eq:conevaluation} by
telescoping. Minima, maxima and these pasted
profiles preserve the common Lipschitz
bound. We only need piecewise affine functions
of $n$ with finitely many pieces.

\subsection{Sorting inverse radii}

Take $q$ near the rest value of the chosen
disk and $h>0$ small. In \eqref{eq:conevaluation}
sort the $m$ affine inverse profiles
\[
          q^0-\mathbf q\cdot n+h\,n_j\cdot n,
\]
with the $n_j$ at equally spaced angles and
an arbitrary common rotation. A fixed sorting
network of adjacent comparisons uses only
minima and maxima, so it preserves the sum
of the $k$ values. The $j$-th largest profile,
$1\le j\le m$, is between the original affine
profile plus $h\cos(\pi j/m)$ and the same
with $h\cos(\pi(j-1)/m)$, up to an additional
$C h/m$ on either side. Indeed the count of
the equally spaced points in an arc differs
from $m$ times its angular fraction by at
most two. The bounds are uniform in $n$.
By monotonicity the average on the sorted
side tends to the integral of the form
for constant offsets. This holds also at
jumps of the monotone function of the offset,
since $h\cos\theta$ has no atoms. Average
first over the common rotation. The result is
\begin{equation}
  \int F_x(q^0,\mathbf q+h n)\dd n
       =\frac1\pi\int_0^\pi
           F_x(q^0+h\cos\theta,\mathbf q)\dd\theta .
 \label{eq:conelocalmean}
\end{equation}
Test in $q$ with a compact smooth function,
subtract the value at zero displacement
and divide by $h^2/4$. Passing to the limit
gives \eqref{eq:conewave}. Every other
timelike $q$ in the domain has such a
neighbourhood in a rest frame. With the
origin at $x$ the change of coordinates
on $q$ is linear Lorentz, so the equation is
the same. This proves Proposition~\ref{prop:conewave}.

\subsection{The full angular average}

Return to $x=(-a,0)$ and $a>R$.
Write $F(a,b)$ for the disk measurement
with future tip $(b,0)$, $b>R$. For
$t>r\ge0,\ t+r<1/(a+R)$, the angular mean
obeys
\begin{equation}
 \int F_x(t,r n)\dd n
       =\frac1\pi\int_0^\pi
         F\left(a,\frac1{t+r\cos\theta}-a\right)
                                                  \dd\theta .
 \label{eq:coneglobal}
\end{equation}
In fact the indicated domain in $(t,\mathbf q)$
describes tips with $y^0-|\mathbf y|>R$.
For smooth solutions the angular mean $u$
satisfies $u_{rr}+r^{-1}u_r=u_{tt}$, with
$u_r(t,0)=0$. The right side using the axis
data satisfies the same equation by angular
integration by parts. For uniqueness use
the difference and integrate $u_r^2+u_t^2$
in $t$ on the intervals
$[t_0-r_0+r,t_0+r_0-r]$ for $0<r<r_0$.
The derivative is nonpositive by the boundary
squares and the damping term. The energy
starts at zero. This proves the identity
by comparison up to any $(t_0,r_0)$ in
the domain. For a distributional solution
smooth by convolving in the three variables
with smooth probability densities supported
in a small future timelike ball tending to
zero. This uses values at arguments shifted
to the past. They converge from the outside
of the original disks by order reversal of
the inverse coordinate, the intersection
rule and squeezing. For order reversal note
that shifting $q$ to the past decreases
$q^0-\mathbf q\cdot n$ on every ray. Use the local bounds and
dominated convergence. This proves
\eqref{eq:coneglobal} pointwise.

Let $t$ decrease to $r=1/(2(a+Y))$,
$Y>R$. The future tip tends to null infinity
in direction $n$ with $y^0-|\mathbf y|$
increasing to $Y$. The increasing disks
generate the algebra of $O_n(a,Y)$.
For the lower inclusion every compact
subset of this open region is eventually
inside the open double cones, by the two
cone inequalities. For the upper inclusion
each disk algebra lies inside the open
region algebra with both $a,Y$ increased by
$\eta>0$. These enlarged regions are
Poincar\'e images of $O_n(a,Y)$ by transformations
tending to the identity. Indeed translate the
tip and adjust the distance to the plane by
a boost along $n$. The intersection of the
enlarged algebras therefore coincides with
the original one by strong continuity of the
unitaries and weak closure. The monotone
convergence of forms in
Section~\ref{sec:wedgeforms} now applies.
The common lower bound and the finite wedge
upper bound permit integration. On the right
of \eqref{eq:coneglobal} the integrand
increases as well. The limit for a fixed
positive axis argument could involve a
one-sided value, which has no effect in the
integral by monotonicity and the absence
of atoms.

With $L=a+Y$, $E=\mathcal E$ and $z=1/L$
we have proved
\begin{equation}
       \frac{L E}{2}-\frac{C_+(Y)}{L}
          =\frac1\pi\int_0^z
                \frac{ F(a,1/v-a)}{\sqrt{v(z-v)}}\dd v .
 \label{eq:conetransform}
\end{equation}
There is the same identity for $F(1/v-a,a)$
with $C_-$, by reversing time. These two
relations use the same interior vector,
with the reflected vector used to compute
the second coefficient. In particular the
weighted integrals are finite without
assuming convergence of a modular generator
for a complete future cone.

\section{Comparison of the two tip formulas}
\label{sec:tipinversion}

The two equations \eqref{eq:conetransform}
determine a disk measurement up to two real
numbers per vector.

\begin{theorem}[Two Abel transforms]\label{thm:tipinversion}
Let $E\ge0$, $R>0$ and let $F$ on $(R,\infty)^2$ be real,
measurable, nondecreasing in each variable and bounded
below. Suppose \eqref{eq:conetransform} and its version
with the arguments interchanged hold for all $a,Y>R$
with finite integrals and $C_\pm\ge0$ independent of $a$.
Then there are real $d,c$ such that
\begin{equation}
          F(a,b)=\frac{abE+(a-b)d-2c}{a+b}\qquad(a,b>R).
 \label{eq:tipresult}
\end{equation}
\end{theorem}

\begin{proof}
The two integrals can be compared directly after one
finite difference in each variable. Put
\[
  G(a,b)=F(a,b)-\frac{abE}{a+b},\qquad
  G_1(a,b)=\frac{G(a,b)}{a+b},\qquad
  D_\pm(Y)=C_\pm(Y)-Y^2 E/2 .
\]
First $G_1$ is bounded. Indeed the integral in
\eqref{eq:conetransform} is a probability average over
second arguments at least $Y$. Hence
$F(a,Y)\le (a+Y)E/2$ by the order and $C_+\ge0$.
Use also the assumed lower bound and $R>0$.

The term subtracted from $F$ is $aE-a^2Ev$ inside the
integral. The mean of $v$ is $z/2$. Thus the average of
$G$ is $-zD_+(Y)$, and similarly for the reversed variables.
Changing back to distances by $v=1/(a+b)$ gives
\begin{equation}\label{eq:tipidentity}
 \begin{aligned}
   \int G_1(a,b)k_Y(b)\dd b&=-\pi D_+(Y)(a+Y)^{-3/2},\\
   \int G_1(a,b)k_X(a)\dd a&=-\pi D_-(X)(X+b)^{-3/2},
 \end{aligned}
 \qquad k_X(a)=(a-X)_+^{-1/2}.
\end{equation}
The kernels are zero below their thresholds. The integrals
are absolutely convergent by the original finite averages
and the lower bound at each fixed first argument.

Take any $X,X',Y,Y'>R$ and integrate
\[
       G_1(a,b)(k_{X'}-k_X)(a)(k_{Y'}-k_Y)(b)
\]
in both orders. This is legitimate since the kernel
differences have integrable square root singularities
and decay as the inverse power $3/2$ at infinity. Use
\eqref{eq:tipidentity} and
\[
 \int_X^\infty\frac{\dd a}{\sqrt{a-X}\,(a+Y)^{3/2}}
                =\frac2{X+Y},
\]
by the substitution $u=\sqrt{(a-X)/(a+Y)}$. Thus
\begin{equation}\label{eq:tiprectangle}
            \frac{D_+(Y)-D_-(X)}{X+Y}
\end{equation}
has zero mixed difference on every rectangle. It equals
$A(X)+B(Y)$, by fixing one corner. Multiply by $X+Y$
and take mixed differences again. Every divided difference
of $A$ is the negative of every divided difference of $B$.
Hence the functions are affine with opposite slopes, and
\[
         D_\pm(Y)=\lambda Y^2\pm dY+c
\]
for some real $\lambda,d,c$.

Finally fix $a$ and put $g(v)=G(a,1/v-a)/\sqrt v$.
It is integrable up to zero on each interval
$(0,z_0)$ with $z_0<1/(a+R)$ by the finite integral in
\eqref{eq:conetransform}. Thus
\[
       \frac1\pi\int_0^z\frac{g(v)}{\sqrt{z-v}}\dd v
                       =-zD_+(1/z-a)
\]
is integrable at zero. This excludes the term $-\lambda/z$.
The remaining right side is $-d+(ad-c)z$, the average of
$-d+2(ad-c)v$ in the original kernel. This average determines
$G$ almost everywhere, since convolving twice with
$\mathbf1_{\{s>0\}}/\sqrt s$ gives $\pi$ times integration
from zero, by $\int_0^1[u(1-u)]^{-1/2}\dd u=\pi$.
Substituting $v=1/(a+b)$ gives \eqref{eq:tipresult}
for almost every $b$ at each $a$. Monotonicity in $b$ and
continuity of the formula give it everywhere.
\end{proof}

Under Hypothesis M the theorem applies to every test of
Proposition~\ref{prop:wedgepara}. Order and the common lower
bound follow from \sect{sec:wedgeforms}. In particular the
value stays bounded when one tip recedes with the other fixed.

\subsection{The dilation form from bounded disks}

Write $T(z)$ for translations, with $T(tz)=e^{\mathrm i tP(z)}$.
Change the origin and the time axis in \eqref{eq:tipresult}
to $x$ and a future unit timelike vector $n$. Thus $E$ is now
the form of $P(n)$ and the two coefficients may depend on $x,n$.
The term linear in the tip distances has a simple transformation
law.

\begin{corollary}\label{cor:tipdilation}
Under Hypothesis M, on the localized vectors of Proposition~\ref{prop:wedgepara}
there is a Hermitian form $D$ such that
\begin{equation}\label{eq:tipdilation}
           T(x)D T(-x)=D-P(x),\qquad -d_{x,n}=D-P(x).
\end{equation}
In particular with the original axis, $a,b>R$ and $a\ne b$,
\begin{equation}\label{eq:tipdifference}
         D[\psi]=\frac{a+b}{2(b-a)}
                      \big(F(a,b)-F(b,a)\big).
\end{equation}
\end{corollary}

\begin{proof}
Fix a localized vector $\psi$ and regard each form as
evaluated on it. For a point $p$ strictly in the timelike past
of the whole closed localization take disks with tips $p$ and $p+Ln$.
They eventually contain the localization with margin.
By order and \eqref{eq:tipresult} the forms increase to
a finite limit $G(p)$. Indeed for $x=p+an$ with $a$
fixed sufficiently large, the localization lies in the
open diamond with tips $p,p+2an$, and letting $b=L-a$
increase gives
\[
                        G(p)=aP(n)-d_{x,n}.
\]
The limit is independent of $n$. Any one disk in the first
family is contained in a sufficiently large disk in the
second family, since their past tips agree and the second
future tip eventually lies strictly beyond the first.
This uses inclusion even at contact as proved in
\sect{sec:conewave}.

If $p'=p+tn$ is also strictly to the past, choose the same
$x$ for both calculations by taking $a$ large enough. Thus
$G(p')=G(p)-tP(n)$. Any two allowed points have a common
timelike predecessor. Hence $D=G(p)+P(p)$ is independent
of $p$. Given any $x,n$ take $p=x-an$ with $a$ sufficiently
large. This gives $-d_{x,n}=D-P(x)$.
For any finite list of vectors use a common localization
and sufficiently large disks. Polarization gives the
Hermitian form, with \eqref{eq:tipdifference} obtained
by subtraction. Translation covariance of the disks gives the first
identity in \eqref{eq:tipdilation}. In particular $D\Omega=0$
in these pairings. We never require a modular operator
for an unbounded light cone.
\end{proof}

\section{The disk form at a general centre}
\label{sec:diskcharge}

The constant term of \eqref{eq:tipresult} still depends on
the spatial centre. Averaging before taking the past tip to
infinity gives the circle mean \eqref{eq:chargecircle}. The
wedge normalization then fixes the slope.

Use wave time $s$, spatial coordinates
$y\in\R^2$, and the convention $x^2=s^2-|y|^2$
for $x=(s,y)$ in the inverted-tip calculation.
Put $e_0=(1,0,0)$. Let $H=P(e_0)$ and write
$B_y$ for the boost with infinitesimal action
$(u,z)\mapsto(y\cdot z,uy)$, linear in $y$.
Translations act by $T(x)$ and $T(tx)=\exp(\mathrm i tP(x))$.
Use the form $D$ of
Corollary~\ref{cor:tipdilation}. Initially all formulas
are quadratic forms on the localized smooth vectors
of Proposition~\ref{prop:wedgepara}. These include
finite sums of compact smooth wave spin products
on the vacuum. Take a common localization of the
whole sum. Use polarization for pairings.

\begin{theorem}\label{thm:diskcharge}
Under Hypothesis M there is a Hermitian form $C$ on these
vectors such that the disk with centre $x=(s,y)$,
time axis $e_0$ and tips $x-a e_0,x+b e_0$ has
normalized modular form
\begin{equation}
  K_{x,e_0}(a,b)
    =\frac{abH+(b-a)(D-P(x))-C(x,e_0)}{a+b}
                                        \label{eq:diskcharge}
\end{equation}
when the localization in this frame is in
$|u-s|+|z-y|<\min(a,b)$. Here
\begin{align}
 C(x,e_0)&=T(x)C T(-x) \notag\\
         &= C-2sD-2B_y+(s^2+|y|^2)H+2sP(0,y).
                                        \label{eq:chargetranslate}
\end{align}
In particular the coefficient of the boost is fixed,
including its sign, by the normalization of a wedge.
\end{theorem}

\begin{proof}
Fix a test vector and suppress it from the notation.
For future unit timelike $n$ work first in its rest
frame centred at $x$. Theorem~\ref{thm:tipinversion}
and Corollary~\ref{cor:tipdilation} give
\begin{equation}
 (a+b)K_{x,n}(a,b)=abP(n)+(b-a)D_x-C(x,n),
 \qquad D_x=D-P(x),
                                        \label{eq:diskrest}
\end{equation}
for both tip distances larger than the localization
radius in that frame. Here $C(x,n)$ is twice the
constant $c$ of \eqref{eq:tipresult} in this frame.
The constant term is a form by recovery using one
common large disk on any finite list. It is defined
for all $x,n$, since we can increase both distances.
In particular $C(x,e_0)=T(x)C(0,e_0)T(-x)$.

Extend by degree one,
$C(x,q)=\rho C(x,q/\rho)$ with $\rho=\sqrt{q^2}$
for future timelike $q$. Comparing the same tips
about $x$ and $x+tq$, with distances $a,b$ and
$a+t\rho,b-t\rho$, gives
\begin{equation}
 C(x+tq,q)=C(x,q)-2tq^2D_x+t^2q^2P(q).
                                        \label{eq:chargeaxis}
\end{equation}
Here $t$ has either sign. Take $a,b$ large in
both frames for each comparison.

To see continuity, fix $x,n$ and choose $a=b=L$ with a strict
margin around the test. For each small $\delta>0$, the double
cone with tips $x'\pm L n'$ lies between those with tips
$x\pm(L-\delta)n$ and $x\pm(L+\delta)n$ when $(x',n')$ is close
enough. Indeed at $(x,n)$ the corresponding tips are strictly
timelike ordered. By disk inclusion and \eqref{eq:wedgeorder},
$K_{x',n'}(L,L)$ lies between
\[
         \tfrac12\big((L\pm\delta)P(n)-C(x,n)/(L\pm\delta)\big).
\]
Let $\delta$ decrease to zero. Since $P(n')$ is linear in $n'$,
\eqref{eq:diskrest} gives continuity of $C(x',n')$, hence of the
homogeneous extension on the timelike cone.

\paragraph{A circle mean from a receding past tip.}
Take $x=(0,y)$, fix $r>0$ and put
\[
  p=x-L e_0,\qquad z=\frac1{2L},\qquad
                 q_n=e_0+(0,rn)/L\quad(|n|=1).
\]
In the notation of \eqref{eq:conewave} we have for a disk
containing the localization with a strict margin
\[
                 F_p(zq)= D_p-z C(p,q).
\]
Indeed evaluate \eqref{eq:diskrest} at its midpoint
$p+q/(2zq^2)$ with both distances $1/(2z\sqrt{q^2})$,
then use \eqref{eq:chargeaxis}. The two terms
$P(q)/(4zq^2)$ cancel.

Apply \eqref{eq:coneglobal} in coordinates centred at $x$
with inverted time $z$ and spatial radius $zr/L$. If the
localization has radius $R_0$ about $x$, the required
inequalities $r<L$ and $z(1+r/L)<1/(L+R_0)$ hold for all
large $L$. The axis argument is $z(1+(r/L)\cos\theta)e_0$.
By homogeneity its mean gives
\[
                  \int C(p,q_n)\dd n=C(p,e_0).
\]
Now $p+Lq_n=x+(0,rn)$. Shift by $Lq_n$ and by $L e_0$ in
\eqref{eq:chargeaxis} and subtract. Since $q_n^2=1-r^2/L^2$
and $\int P(q_n)\dd n=H$, this gives
\begin{equation}\label{eq:chargeshift}
 \int C(x+(0,rn),q_n)\dd n-C(x,e_0)
     =\frac{2r^2}{L}D_p-r^2H
     =r^2H+\frac{2r^2}{L}D_x .
\end{equation}
Let $L\to\infty$ by continuity on compact sets. Subtracting
the same mean identity for $|y|^2H$ gives
\begin{equation}\label{eq:chargecircle}
   u(y)=C((0,y),e_0)-|y|^2H,\qquad
                       \int u(y+rn)\dd n=u(y).
\end{equation}

\paragraph{The slope from a wedge.}
For $|e|=1$ take centres $(0,Re)$ and common
tip distance $R+a$, with $a$ greater than the
localization radius at zero. These diamonds increase
to $W_{e,a}=\{(u,z):e\cdot z+a>|u|\}$.
Their closed disk algebras lie in the wedge algebra,
by first enlarging the wedge and taking the decreasing
intersection using translation continuity. The join
contains the open wedge algebra by compact exhaustion.
The modular forms therefore increase to $B_e+aH$
by \eqref{eq:wedgeorder} and \eqref{eq:wedgenorm}.
They lie between the form for the fixed disk of
radius $a$ and this last value, uniformly in $e$.
In particular \eqref{eq:diskrest} gives
\begin{align*}
 C((0,Re),e_0)-R^2H
      &= (2aR+a^2)H
           -2(R+a)K_{(0,Re),e_0}(R+a,R+a)\\
      &= -2R B_e+o_e(R).
\end{align*}
Thus $|u(y)|\le C_\psi(1+|y|)$ and $u(Rz)/R\to-2B_z$
on every ray. Average \eqref{eq:chargecircle} in radius with
a smooth radial probability density $\eta$ of compact support
on the plane. Subtracting the averages at $y$ and zero gives
\[
 \begin{aligned}
  u(y)-u(0)&=\int u(Rz)\big(\eta(z-y/R)-\eta(z)\big)\dd z\\
     &\longrightarrow 2\int B_z\,y\cdot\nabla\eta(z)\dd z=-2B_y .
 \end{aligned}
\]
The growth bound gives domination and $B_z$ is linear in $z$.
Use \eqref{eq:chargeaxis} for the time shift to obtain
\eqref{eq:chargetranslate}.
\end{proof}

\section{Action of the two forms on one spin}
\label{sec:spinmodular}

Assume \eqref{eq:conemarkov}. Write $\Phi$ in this section
for the wave spin and use $D,C$ for the forms in
\eqref{eq:diskcharge}. We will compute them against a
distant observation. For a number $\gamma$ put
\[
 \mathcal D_z=s\partial_s+y\cdot\nabla_y+\gamma,\qquad
 \mathcal C_z=(s^2+|y|^2)\partial_s
                   +2s(y\cdot\nabla_y+\gamma),\qquad z=(s,y).
\]
\begin{lemma}\label{lem:spinmodular}
There is a real $\gamma$ for which
\begin{equation}\label{eq:vacactions}
   \mathrm iD\Phi(z)\Omega=\mathcal D_z\Phi(z)\Omega,\qquad
   \mathrm iC\Phi(z)\Omega=\mathcal C_z\Phi(z)\Omega
\end{equation}
as distributions tested against smooth vectors.
\end{lemma}

\subsection{Disk forms on smooth vectors}

Let $\mathcal V$ be the space of smooth
vectors of the Poincar\'e representation,
with seminorms given by the norms after each
finite list of group generators. All compact
wave spin product vectors belong to $\mathcal V$,
and a smooth spacetime spin smear acts
continuously there. This follows by differentiating
the tests using covariance and the energy bounds
of \eqref{eq:wavebands}. The differentiations
on the input vector hold in every energy norm,
since the conjugated time generator is a linear
combination of the translations.

A closed horizontal disk algebra in its own
frame is $\mathcal M(K)$ for the corresponding
closed plane disk $K$. Indeed all small
spacetime neighbourhood algebras are confined
to arbitrarily small plane enlargements by
Theorem~\ref{thm:planeflight} and
Corollary~\ref{cor:planeoutsideflight}. The intersection on the plane follows from the
vanishing enlargement definition. The reverse
inclusion is immediate. The modular group preserves this
algebra under conjugation by \sect{sec:graphmodular}.
Covariance gives the same assertion in every disk frame.

Write $K_{a,b}$ for the normalized generator
of the closed disk with tips $(-a,0),(b,0)$.
If $\xi=A\Omega\in\mathcal V$ has its pair
$(\xi,A^*\Omega)$ in the disk graph, set
\begin{equation}
 \begin{split}
 \laa{\zeta,K_{a,b}\xi}
  &=\laa{(K_{a,b})_+^{1/2}\zeta,
                         (K_{a,b})_+^{1/2}\xi}\\
  &\quad-\laa{\zeta,(K_{a,b})_-\xi},
                         \qquad \zeta\in\mathcal V .
 \end{split}
 \label{eq:spindiskpair}
\end{equation}
The positive part as a form is bounded by
$\log(1+\Delta_W^{-1})/(2\pi)$ for any
containing wedge by \eqref{eq:wedgeorder}.
The wedge normalization bounds its form
norm by a continuous seminorm on $\mathcal V$.
The negative part applied to $\xi$ has norm
at most $C\|A^*\Omega\|$, by the exponential
moment of the graph. This gives the announced
continuous extension, agreeing with the
ordinary form whenever the other moment is
finite. In particular if $\xi$ is an interior
test, the expression
\begin{equation}
    \laa{\zeta,D\xi}
      =\frac{a+b}{2(b-a)}
        \big(\laa{\zeta,K_{a,b}\xi}
                    -\laa{\zeta,K_{b,a}\xi}\big)
 \label{eq:spinDpair}
\end{equation}
is well defined for $a,b>R,\ a\ne b$ when $\xi$ is
localized in $|t|+|\mathbf x|<R$. Also use
\begin{equation}\label{eq:diskCpair}
 \laa{\zeta,C\xi}
          =R^2\laa{\zeta,H\xi}-2R\laa{\zeta,K_{R,R}\xi}.
\end{equation}
For any two choices compare first on $\zeta$ coming from
a common smaller ball by polarization of \eqref{eq:diskcharge}.
Such $\zeta$ are dense in $\mathcal V$ by the smooth preparations
at the end of \sect{sec:planeflight},
so the continuous extensions agree. For two local vectors use
large enough disks for both slots to obtain the original forms.
The translation formulas \eqref{eq:tipdilation} and
\eqref{eq:chargetranslate} therefore hold also on the extensions,
by continuity in the first vector. Both prescriptions are
continuous in $\xi$ with fixed localization, using its smooth
norms and the norm of the adjoint vector. These arguments
require no operator domain for $D$ or $C$.

\subsection{The spin at the origin}

Use distributions with values in the
continuous antidual of $\mathcal V$.
By \eqref{eq:spinDpair} we can form
\[
         Z(z)=\mathrm iD\Phi(z)\Omega
                       -z\cdot\partial_z\Phi(z)\Omega,
\]
where $\Phi$ denotes the wave spin.
The distribution is translation covariant,
$Z(z+h)=T(h)Z(z)$. Indeed moving $T(h)$ past $\mathrm iD$ in
\eqref{eq:tipdilation} introduces $\mathrm iP(h)$ on
the translated vector. This cancels the change in
$z\cdot\partial_z$.

After pairing with any $\zeta\in\mathcal V$
this distribution is smooth, as is the
original spin on the vacuum. For clarity,
each spatial or time derivative can be
transferred to the translated test vector.
Thus all derivatives have the same finite
distributional order on each compact set,
with constants controlled by successively
higher smooth seminorms of $\zeta$.
Multiply by a cutoff and Fourier transform.
Arbitrarily many derivatives with that
fixed order give rapid decay and continuous
point evaluation. Consequently $Z(0)$
is a continuous functional on $\mathcal V$
and $Z(z)=T(z)Z(0)$. We will prove
\begin{equation}
                    Z(0)=\gamma\Phi(0)\Omega
                       \qquad\text{with }\gamma\in\R .
 \label{eq:spinDpoint}
\end{equation}

\paragraph{Testing the point spin from a distant disk.}\phantomsection\label{cut:modular}
Fix a small time-zero disk centred at a unit vector. Take $B$ in
its algebra, smooth in norm under the Poincar\'e group. The vectors
$B\Omega$ are dense in $\mathcal V$ by the
\road{sec:smoothball}{local preparation argument}. Put
\[
       b(B)=\langle B\Omega,\Phi(0)\Omega\rangle,\qquad
       \lambda(r)=\sqrt{k(r)}
\]
for the radial pair $k$ of the spin law $P$. For a bounded centred
operator $L$ on the time-zero disk of radius $3r$ about zero, we claim
that for some $\alpha>0$ and all small $r$,
\begin{equation}\label{eq:spinDodd}
 b(B)=0\quad\Longrightarrow\quad
 |\langle B\Omega,L\Omega\rangle|
       \le \frac{Cr^\alpha}{\lambda(r)}\,\|L\|\|B\|.
\end{equation}

Take representatives $Z_L,Z_{B^*}$ in bounded Euclidean
neighbourhoods inside $Q_a^\circ$ and outside $Q_d$, respectively,
where $a=8r$, $d=1/4$. Their supremum norms are at most
$C$ times the operator norms. Indeed in the proof of
Theorem~\ref{thm:planealgebra} leave clearance comparable to the
respective disk radii at the two separators. Corollary~\ref{cor:twoassigned}
and \eqref{eq:openednorm} then give this bound before
\eqref{eq:planecompact}, which preserves it.
By \eqref{eq:planepair} at $t\to0$,
\[
       \langle B\Omega,L\Omega\rangle=\E[Z_L Z_{B^*}] .
\]
Here take $F_\pm=1$. The distant representative itself works in
\eqref{eq:planeouterrep} since all inner tests miss its neighbourhood.

The kernel bound \eqref{eq:spinouter} comes from the
\road{cut:shell}{two copies of a shell}. Since $\E Z_L=0$,
integration against that kernel gives
\[
 \langle B\Omega,L\Omega\rangle=
    \E[Z_L W_{P,a}]\,\E[V_{P,d} Z_{B^*}]
    + O\!\left(\frac{r^\alpha}{\lambda(r)}\|L\|\|B\|\right)
\]
by \eqref{eq:continuumcomparison}. We identify the second factor
with $b(B)$. In \eqref{eq:spinformulas} use a nonnegative product
test $f_\delta\otimes g_\delta$ supported in the positive-time
half of the ball of radius $\delta$. Rescale each factor from
a fixed smooth test of mass one. By \eqref{eq:planerep} the
pairing before taking the limit is
\[
        \int f_\delta(t)
         \langle e^{-tH} B\Omega,\Phi(0,g_\delta)\Omega\rangle\,\dd t .
\]
To see this, use truncation and approximate the plane smear by
thin layers as in Lemma~\ref{lem:planeband}. Removing $e^{-tH}$
costs at most $C\delta\|HB\Omega\|\lambda(\delta)=o(1)$ since
$p_+<2$. The plane vector is also the wave value at time zero,
by \eqref{eq:cliplimit} on the vacuum and strong continuity of
time translations. Smooth point evaluation now gives $b(B)$,
proving \eqref{eq:spinDodd}.

\paragraph{Moving a spin smear.}
In wave time take a nonnegative smooth product test supported in
$|t|+|\mathbf x|<1$, rescaled to width $r$, again with each factor
of mass one. Let $\Psi_r$ be the spin smear and $\xi_r=\Psi_r\Omega$.
Clip its plane smear at $\pm M\lambda(r)$
before integrating in time, as in \eqref{eq:cliplimit}.
By \sect{sec:cyclicball} this gives a bounded self-adjoint odd
$\Psi_{r,M}$ in the double cone algebra. Lemma~\ref{lem:planeband}
at $L=0$ and unitarity give $\|\xi_r\|\le C\lambda(r)$ and,
with $q=4/p_+$,
\begin{equation}\label{eq:spinDclip}
  \|\Psi_{r,M}\|\le M\lambda(r),\qquad
    \|(\Psi_{r,M}-\Psi_r)\Omega\|\le C e^{-cM^q}\lambda(r)
                                                \qquad(M\ge1).
\end{equation}

Suppose $b(B)=0$. Use either disk with parameters $(2r,3r)$ or $(3r,2r)$.
Write $K$ for its generator and $V(t)=e^{\mathrm i t K}$.
Both disks have shadow inside the time-zero disk of radius $3r$.
Their algebras commute with the distant algebra and contain the
clipped operators in \eqref{eq:spinDclip}. Their graphs contain
$(\xi_r,\xi_r)$. For real $t$ use
$L=V(t)\Psi_{r,M}V(-t)$ in \eqref{eq:spinDodd}. This operator
is centred and remains in the disk by modular invariance. Hence
\[
 g(t)=\langle B\Omega,V(t)\xi_r\rangle,\qquad
 |g(t)|\le C_B\big(r^\alpha M+e^{-cM^q}\lambda(r)\big)
                \le C'_B r^\alpha\log^{1/q}(2/r)
\]
by taking $M^q$ a sufficiently large multiple of $\log(2/r)$,
since $\lambda(r)\le Cr^{-p_+/2}$.

\paragraph{Differentiating the modular action.}
The two graphs \eqref{eq:modulargraphs} give
\[
 \|e^{-\pi K}\xi_r\|=\|\xi_r\|,\qquad
 \|e^{\pi K} B\Omega\|=\|B^*\Omega\|.
\]
Place the exponential on $\xi_r$ on the negative spectrum and on
$B\Omega$ on the positive spectrum. Thus $g$ is holomorphic on
$|\operatorname{Im}t|<\pi$ and continuous with bound $C_B\lambda(r)$
on the closed strip. By the three lines inequality on either half,
the bound on the real line costs at most an extra factor
$C_B(2/r)^{(\alpha+p_+/2)|\operatorname{Im}t|/\pi}$.
This stays bounded on the circle of radius $1/\log(2/r)$. Hence
\begin{equation}\label{eq:spinDderiv}
 |\langle B\Omega,\mathrm i K\xi_r\rangle|=|g'(0)|
      \le C_B r^\alpha\log^{1+1/q}(2/r)\longrightarrow0
\end{equation}
by Cauchy's estimate, with the pairing of \eqref{eq:spindiskpair}.

Use the two disks in \eqref{eq:spinDpair}. Their coefficients
are fixed. As $r\downarrow0$ we get $\langle B\Omega,Z(0)\rangle=0$
by smooth point evaluation, since $z\cdot\partial_z\Phi(z)\Omega$
vanishes at zero in this pairing. The functional $b$ is nonzero
by density, translation and the nonzero spin pair. We have shown
that its kernel is contained in the kernel of the pairing with
$Z(0)$. Thus the two functionals in
\eqref{eq:spinDpoint} are proportional on the dense subspace of
smooth preparations and hence on $\mathcal V$. The scalar is
real. Indeed for self-adjoint $B$, even when $b(B)\ne0$, the
function $g$ is real on the real line. Use commutation with the
self-adjoint modular translates of the clipped smear and pass to
the limit in \eqref{eq:spinDclip}.
Its value and derivative at zero therefore give real pairings for
both functionals. Translation now proves the first identity in
\eqref{eq:vacactions}.

\subsection{The constant term at the origin}

Consider the distribution with values in the
continuous antidual of $\mathcal V$ given by
\[
              Z_C(z)=\mathrm i C\Phi(z)\Omega
                                    -\mathcal C_z\Phi(z)\Omega.
\]
It satisfies $Z_C(z+h)=T(h)Z_C(z)$. Indeed moving
$T(h)$ past $C$ introduces $C(-h,e_0)-C$.
For $h=(u,v)$, use $\mathrm iD\Phi(z)\Omega
=\mathcal D_z\Phi(z)\Omega$ and the scalar boost action
\[
        \mathrm i B_v\Phi(z)\Omega
          =\big((v\cdot y)\partial_s+s v\cdot\nabla_y\big)
                                                 \Phi(z)\Omega .
\]
The extra terms in \eqref{eq:chargetranslate}
give precisely $\mathcal C_{z+h}-\mathcal C_z$,
including $2u\gamma$. Translation covariance gives
smooth point evaluation on each $\zeta\in\mathcal V$,
by transferring arbitrary derivatives to that vector
as in the proof of \eqref{eq:spinDpoint}. This
also gives continuity of the point value in the
smooth seminorms of $\zeta$.

Take the same real spin smear vector $\xi_r=\Psi_r\Omega$. Both it and the
adjoint vector have norm at most $C r^{-p_+/2}$. Let $\zeta=B\Omega$ for a
smooth bounded operator in the distant disk. Use the
same spectral bounds for the disk of radius $2r$,
placing the positive part of $K_{2r,2r}$ on $\zeta$ and
the negative on $\xi_r$. By \eqref{eq:diskCpair},
\begin{equation}
 |\langle\zeta,C\xi_r\rangle|
 \le 4r^2\|H\zeta\|\|\xi_r\|
     +C_B r^{1-p_+/2}\longrightarrow0 .
                                         \label{eq:diskorigin}
\end{equation}
The other term in $Z_C$ has zero point value by
its coefficients and smoothness of the ordinary
spin pairing. Such $\zeta$ span a dense subspace of
$\mathcal V$ by the smooth preparations on a distant ball
in \sect{sec:planeflight}. Hence $Z_C(0)=0$.
Translation proves the second equation of
\eqref{eq:vacactions} and completes Lemma~\ref{lem:spinmodular}.

\section{Products and Euclidean conformal covariance}
\label{sec:diskspin}

\begin{proof}[Proof of Theorem~\ref{thm:diskspin}]
Take either $(L,\mathcal L)=(D,\mathcal D)$ or
$(C,\mathcal C)$ in \eqref{eq:vacactions}. For every
finite product of smooth compact wave smears we claim
\begin{equation}\label{eq:diskspin}
 \mathrm i L\,\Phi(z_1)\cdots\Phi(z_m)\Omega
       =\sum_{j=1}^m\mathcal L_{z_j}
                         \Phi(z_1)\cdots\Phi(z_m)\Omega
\end{equation}
in pairings with $\mathcal V$. We prove a product rule.

For a compact wave spin smear $A$ let
$\dot A$ denote smearing the distribution
$\mathcal L_z\Phi(z)$ by
the same test. We have proved
$\mathrm i L A\Omega=\dot A\Omega$ by
Lemma~\ref{lem:spinmodular}.
In particular $\dot{(A^*)}=(\dot A)^*$.
We show that for any compact wave spin
product $B$ one has, in the same pairings,
\begin{equation}
      \mathrm iL AB\Omega
            =\dot A B\Omega+A(\mathrm iL B\Omega).
 \label{eq:spinDproduct}
\end{equation}
Multiplication on the last functional is
by testing against $A^*\zeta$.

Take $R$ large with strict margin for all individual
supports and $a,b>R$ distinct. Use the disks in
\eqref{eq:spinDpair} and \eqref{eq:diskCpair}. For an
operator $Q$ smooth in norm in the algebra of a distant
ball spacelike to all three disks, and any of their
modular groups $V(s)$, we
have
\begin{equation}
       \laa{Q\Omega,V(s)AB\Omega}
          =\laa{V(s) A^*\Omega,Q^* V(s)B\Omega}.
 \label{eq:spinDmultiply}
\end{equation}
For bounded $A,B$ in that disk this follows
by modular invariance and commutation with
$Q$. Pass to the wave products by the
bounded approximations of
\sect{sec:cyclicball} on the three
vectors $AB\Omega,A^*\Omega,B\Omega$.
Differentiate at zero. For each ket to
which the modular group is applied the
absolute first moment is finite. The
quadratic increment on the right is
$o(|s|)$ by the squared increment estimate
of \eqref{eq:wedgefirst}. All linear terms
give the extensions of
\eqref{eq:spindiskpair}, using the smooth
vectors $Q\Omega,Q^*B\Omega,Q A^*\Omega$.
For example the positive spectral integral
can be differentiated by Cauchy--Schwarz
on the two half powers. Also
$Q A^*\Omega=A^* Q\Omega$, since the
approximations commute with $Q$ and
$Q\Omega$ is energy smooth.

Use the same calculation with ordinary time translation.
For small times the translated supports stay inside the
disk and the bounded approximations still commute with
$Q$. Take the linear combination of the differentiated
identities in \eqref{eq:spinDpair} or \eqref{eq:diskCpair}.
This gives
\[
 \laa{Q\Omega,\mathrm iL AB\Omega}
   =\laa{\mathrm iL A^*\Omega,Q^* B\Omega}
        +\laa{A^* Q\Omega,\mathrm iL B\Omega}.
\]
The first term on the right equals
$\laa{Q\Omega,\dot A B\Omega}$ by the
already proved vacuum action and commutation
of $(\dot A)^*$ with $Q$ on the vacuum.
Since $Q\Omega$ runs through a dense subset
of $\mathcal V$ and $A^*$ acts continuously
there, this proves \eqref{eq:spinDproduct}.
No differentiability in operator norm of
the modular motion of a field is required.

Iteration gives \eqref{eq:diskspin} since $L\Omega=0$.
Pairing with the vacuum gives the Ward identities in
every wave order.

\paragraph{Continuation.}
Use one base time and successive wave time differences
as independent variables. The frequency distribution
in the differences is supported on nonnegative link
energies in the convention of Section~\ref{sec:waveoperators}.
For positive Euclidean gaps $v_j$, continuation in the
differences $u_j$ is given by the factor
$\exp(-\sum v_j E_j)$ on that support. It commutes
with differentiation in $u_j$ and takes multiplication
by $u_j$ to multiplication by $u_j+\mathrm i v_j$,
by differentiating the multiplier in frequency.
Use a smooth extension agreeing on a neighbourhood
of the support. This applies also to derivatives of
the frequency distribution at zero. Polynomials in
the base time have their ordinary continuation.
Thus the zero identity continues with $s_j=\mathrm i t_j$
in any strictly increasing Euclidean time order.
The equation for $\mathcal D$ is then homogeneity
of degree $-m\gamma$. For the pair it gives a power
with $\Delta=\gamma$, and \eqref{eq:continuumcomparison}
gives $1/2<\Delta<3/4$. There are no diagonal terms, so homogeneity holds on
all test moments and gives similarity covariance in law.

In these variables $\mathcal C$ is $-\mathrm i$ times
\[
      |x|^2\partial_t-2t(x\cdot\nabla+\Delta),
                      \qquad x=(t,y).
\]
Use rotations and continuity at distinct points
to get, for the separated moment density $F_m$,
\begin{equation}
  \sum_{j=1}^m \big(
      |x_j|^2\partial_{j\mu}
        -2x_{j\mu}(x_j\cdot\nabla_j+\Delta)\big)F_m=0 .
                                           \label{eq:diskward}
\end{equation}

For a unit vector $e$ the finite motion is
\[
     g_v(x)=\frac{x+v|x|^2 e}{1+2v\,e\cdot x+v^2|x|^2},
              \qquad
     \lambda_v(x)=(1+2v\,e\cdot x+v^2|x|^2)^{-1}.
\]
For points off the axis differentiate
$\prod_j\lambda_v(x_j)^\Delta F_m(g_v x_1,\ldots,g_v x_m)$
by the group law and \eqref{eq:diskward}. This is
constant. At any fixed $v$ use continuity off the
pole. At $v=1$, subtracting $e$ from the image gives
the reflection of $(x+e)/|x+e|^2$ across $e^\perp$.
This gives inversion and hence M\"obius covariance
by the already known similarities. The moment densities are locally integrable with
no diagonal terms by \eqref{eq:contact}.
Thus the identities hold on compact smears off the pole,
and the moment bounds of Lemma~\ref{lem:contacts} determine
the law.
\end{proof}

%% file: 24-corners.tex
\chapter{Entropy on cells and the cost at a corner}\label{ch:corners}
\begin{chapterguide}
Theorem~\ref{thm:hexentropy} removes the common edge contribution while
preserving the information between nonadjacent changes. At a corner
the crucial error is logarithmic, even as the corner straightens.
In the \road{sec:kite}{subdivision of a kite} the long interfaces cancel.
The \road{eq:straightangle}{angular sweep} controls the two ends of
a segment and \eqref{eq:kiteexcess} bounds the cost of a distant cut.
\par\smallskip
\road{sec:hexagons}{Subtracting the common entropy of two neighbouring cells}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:cellbands}{Information between separated sets of cells}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:straightside}{The entropy increment on a straight side}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:cornerturn}{The cost of truncating a convex corner}.
\end{chapterguide}

\section{Subtracting the common entropy of two neighbouring cells}
\label{sec:hexagons}

We want to start the logarithmic scale interval at an arbitrary
large length $W$. Using the original entropy all the way down to
one lattice step in the vertex calculation would also count the
interval below $W$. We construct a symmetric submodular function
on cells of size $W$. It has bounded cost per cell and retains
the actual quantum conditional informations of nonadjacent changes.
The construction applies on all the small-slope time graphs at
once. It uses an average over short pieces of the cell interfaces.

\subsection{The cells}

Take the regular hexagonal tiling of area one per cell in the
plane. Write $\Lambda$ for the triangular lattice of centres,
$c$ for the circumradius, so $3\sqrt 3 c^2=2$. Dilate by
$W\ge1$ in lattice units with an arbitrary placement. We call
the original units of the tiling cell units. The following
modifications are made in units of $c W$ lattice steps.

Fix a centre $i$ temporarily, placing it at zero. Each of
the six rays through its vertices runs along an interface of
two neighbours between radii 1 and 2. In coordinates $x,y$
along and perpendicular to that ray replace the line $y=0$
on a small part of it by
\begin{equation}
 y=\sum_{k\ge0} t_k a_k\chi((x-d_k)/l_k),\qquad
 l_k=2^{-k-4},\quad d_k=5/4+l_k,\quad a_k=l_k^2/64 .
 \label{eq:hexbumps}
\end{equation}
Use $0\le\chi\le1$ equal to one on $[-1/8,1/8]$ and
zero outside $(-1/4,1/4)$, Lipschitz with constant at most 10.
The $t_k$ are independent and uniform on $[-1,1]$, also
independently for different rays and centres. Perform this
construction for all centres. Each edge thus has two families
on disjoint intervals, one from each end. The deformations
preserve the incidence pattern even for $|t_k|\le2$.
In fact the supports on each half are disjoint and stay
in $1+ [1/4,\, 1/4+5/64]$ measured from the corresponding
centre. Their normal displacements are at most $2a_k$.
They leave the vertices unchanged and the resulting graphs
have a common Lipschitz bound.

Use all microscopic sites in a cell as one system, breaking
ties consistently. With a continuous translation of the grid
there are almost surely no ties. In estimates at fixed placements
use a fixed priority between two cells at a tie, also when a
parameter varies through a tie. The centres, adjacency and
choice of cells in a region are always those of the unmodified
grid. Two cells are called adjacent when their centres are
nearest neighbours. Nonadjacent distinct cells have a gap of
at least a fixed positive multiple of $W$ in the microscopic
plane. A cell about $i$ lies within radius $1+1/100$ and its
nonneighbours lie outside radius $2-1/100$ in the coordinates
of \eqref{eq:hexbumps}.

Use the state at any origin $q$ on a graph $f$ of
\eqref{eq:affineup}. The times are fixed independently of the
bumps. Unless indicated otherwise a bar denotes only the mean
over the bumps. We use $\bar S,\bar I,\bar F$ for the resulting
entropy, information and conditional information on unions of
cells, with $F(U,V\mid D)=I(U:V\mid D)$. For the plane use the
algebra of finite and cofinite cell sets, defining the entropy
of a cofinite set by its finite complement. The pure box
inequalities hold there by taking box limits. In a box use
the remaining sites as needed on the exterior, so complements
are exact.

\begin{lemma}\label{lem:hexgap}
If $V$ consists of any collection of nonneighbours
of $i$ excluding $i$ itself and $D$ is any disjoint collection
of the other cells, then
\begin{equation}
                   \bar F(i,V\mid D)\le C_0 .
 \label{eq:hexgap}
\end{equation}
The constant is independent of the collections, $W$, the
placement, $q$ and $f$ with the absolute small slope bound.
It suffices in a finite box that the disk of radius 4 about
$i$ in the coordinates above lies in the box.
\end{lemma}

\begin{proof}
Work in units of $cW$. For $5/4\le d\le3/2$ and $0<s<1/100$
let $E=\{z:\big||z|-d\big|\le 2s\}$. For $Y$ disjoint from $i$,
\begin{equation}
 I(i:Y)\le I\big(i:(Y\cup(Y^s\cap E^{7s}))\setminus E\big)
                                      + C/s .
 \label{eq:hexerase}
\end{equation}
Indeed the annulus has clearance $12s$ from $i$ and a cover
by $C/s$ disks of radius $s$, so apply \eqref{eq:graphcover}.
The information across the empty annulus also costs $C/s$.
Apply \eqref{eq:graphboundary} to the disk of radius $d-2s$
and the exterior of the disk of radius $d+2s$.

We prove \eqref{eq:hexgap} by working inwards through the rings
of \eqref{eq:hexbumps}. Call a ray active when just one of the
two neighbours there is in $D$. Orient the normal so that
increasing $t_k$ enlarges $D$ at an active ray. By symmetry
this does not change the parameter law. At stage $k$ use the
original pattern of selected neighbours in
\[
               |z|<5/4+3l_k/2
\]
with the bumps on their interfaces. The cell $i$ is unchanged.
Outside this radius take arbitrary disjoint sets of microscopic
sites for the rest of $D$ and for $V$. They may include parts of
neighbouring cells. These choices and the placements must be
independent of the unused active parameters of indices at
least $k$. Fix all other parameters. This is the induction class
at $k$. At $k=0$ it includes the cell collections of the lemma.

Put $s=\gamma b a_k$ with $\gamma>0$ a sufficiently small
absolute constant and $0<b<1$. Apply \eqref{eq:hexerase} to
$Y=DV$ with $d=d_k$. In particular the remaining system
has a gap across this annulus. Every added site is in
$D^+\setminus D$, where $D^+$ increases the active $t_k$
by $b$ simultaneously. To check this, additions are within
$9s$ in radius of $d_k$ and within $s$ of $Y$. The only
interfaces between $Y$ and its complement there are the
active seams. A point near one of them has $|y|\le 2a_k+2s$
and $|x-d_k|\le 11s+C a_k^2<l_k/8$. The seam is therefore
on its plateau and the available normal displacement $b a_k$
covers the enlargement. The same description works with
lattice sites, whether or not the enlargement contains a
new site. The cell $i$ and the current $V$ have the required
clearances.

Write $K,L$ for the inner and outer remaining systems. Then
$K\subset D^+$ and $i K,L$ lie on opposite sides of the
empty annulus. Hence
\[
       I(i:K L)\le I(i:K)+I(i K:L)
                       \le I(i:D^+)+C/s.
\]
Subtract $I(i:D)$ in \eqref{eq:hexerase}. This gives
\begin{equation}
        F(i,V\mid D)\le C/(\gamma b a_k)
                                  +I(i:D^+)-I(i:D).
 \label{eq:hexstep}
\end{equation}
In particular the conditioning away from the ring did not
have to be discarded.

Telescope the last increment through the at most six active
rays. Holding all other parameters fixed, write $g(t)=I(i:D_t)$
for the current ray with the previously increased parameters
in place. It is increasing. The mean of $g(t+b)-g(t)$ on
$[-1,1]$ is at most
\[
       (b/2)\big(g(1+b)-g(-1)\big)
        =(b/2)F(i,D_{1+b}\setminus D_{-1}\mid D_{-1}).
\]
The new second system and the modifications at this step are
outside $5/4+3l_{k+1}/2$ since the support begins at
$d_k-l_k/4$. They are independent of the unused parameters.
In particular the entire right hand conditional information is
a new instance with index $k+1$. If $M_k$ is the supremum of
the means at fixed box and $W$ over admissible data,
\[
            M_k\le C/(\gamma b a_k)+3b M_{k+1}.
\]
Choose $3b\,2^2<1$ and iterate using the crude bound
$M_j\le C(1+W)^2$ at all depths. This proves the uniform
bound. The initial finite and cofinite comparisons pass
to the plane by the finite complement convention.
\end{proof}

\subsection{The two ends of an edge}

\begin{theorem}\label{thm:hexentropy}
There exist nonnegative numbers $w_{ij}=w_{ji}$
on the unoriented edges of $\Lambda$, determined by the
two-cell marginals at the given placement and graph, such
that the set function
\begin{equation}
          S^\circ(A)=\bar S(A)-
                   \sum_{ij\ {\rm cut\ by}\ A} w_{ij}
 \label{eq:hexentropy}
\end{equation}
is nonnegative, symmetric under complement and submodular,
with $S^\circ(\varnothing)=0$. Every one-cell increment
has absolute value at most an absolute constant. For disjoint
$U,V,D$ the information and conditional information defined
from $S^\circ$ satisfy
\begin{align}
 I^\circ(U:V)&=\bar I(U:V)-2\sum_{i\in U,j\in V} w_{ij},
                                             \notag\\
 F^\circ(U,V\mid D)&=\bar F(U,V\mid D)-2\sum_{i\in U,j\in V} w_{ij},
 \label{eq:hexretain}
\end{align}
using zero weights for nonedges. In particular they retain
the original means exactly when there is no edge from $U$
to $V$.
\end{theorem}

\begin{proof}
For two neighbours $i,j$ put
\[
            H(D)=\bar F(i,j\mid D),\qquad
            H(\varnothing)=\bar I(i:j).
\]
First, changing $D$ by adding a set $L$ of nonneighbours
of $i$ costs at most $C_0$ in $H$. In fact by the chain rule
\begin{equation}
       H(DL)-H(D)=\bar F(i,L\mid D j)-\bar F(i,L\mid D).
 \label{eq:hexthird}
\end{equation}
Both terms lie in $[0,C_0]$ by Lemma~\ref{lem:hexgap}.
One may also use the nonneighbours of $j$. There are just
two common neighbours $p,p'$ of $i,j$. Partitioning the
remaining sites in $D$ into these two types of nonneighbours
gives
\[
         |H(D)-H(D\cap\{p,p'\})|\le 2C_0 .
\]
Apply this also to the complement of $D$ within the rest
of the plane, which has the same $H$ by purity. Thus if $D$
contains both common neighbours or neither, then
$|H(D)-H(\varnothing)|\le 2C_0$. If $D$ contains just one,
then $H(D)$ lies within $2C_0$ of $(H(p)+H(p'))/2$.

The mixed difference of $H$ in $p,p'$ at the empty set is
also the mixed difference in $i,j$ of $\bar F(p,p'\mid\cdot)$.
Both are the negative fourth difference of $\bar S$. Since
$p,p'$ are nonneighbours, each of the latter four terms is
in $[0,C_0]$. Hence
\[
  |H(p)+H(p')-H(\varnothing)-H(pp')|\le 2C_0 .
\]
Together with $|H(pp')-H(\varnothing)|\le 2C_0$ this gives
\begin{equation}
              |H(D)-\bar I(i:j)|\le 4C_0 .
 \label{eq:hexcommon}
\end{equation}
This is where the absence of a fourth cell at a vertex and the
separation of the two opposite cells enter.

Use
\[
         2w_{ij}=\big(\bar I(i:j)-4C_0\big)_+ .
\]
Counting cut edges gives \eqref{eq:hexretain} exactly.
For individual cells its second line is nonnegative by
\eqref{eq:hexcommon} and ordinary submodularity. It is also
at most $8 C_0$ for individual neighbours. Telescoping proves
submodularity for all finite changes. This covers the full
algebra of sets in the theorem since for two finite or cofinite
sets at least one of their two differences is finite.
For clarity, if the other difference is cofinite one needs
nonnegativity of $F^\circ(i,V\mid D)$ also for cofinite $V$.
Separate the at most six neighbours in $V$ by the chain rule.
The remaining term is the original nonnegative mean by
\eqref{eq:hexretain}. This proves the assertion for cofinite
changes as well.

Complement symmetry and the value on the empty set follow
directly from \eqref{eq:hexentropy}. Submodularity applied
to complementary sets gives nonnegativity. For one cell use
\[
        2 S^\circ(i)=I^\circ(i:i^c)
            \le 6\cdot8C_0+C_0,
\]
by the same splitting, using Lemma~\ref{lem:hexgap} on the
last term. By submodularity the cost of adding $i$ is at most
$S^\circ(i)$ and by symmetry at least $-S^\circ(i)$.
This proves the theorem.
\end{proof}

The identities for chains, the upper bound $2 S^\circ(A)$
for $I^\circ(A:B)$, monotonicity of information in each member,
duality of complementary conditioning systems and weak
monotonicity all follow from the stated properties by the
same set calculations as for a pure state. For instance the
two complementary conditionings give the same four terms by
symmetry, and the lower bound on an increment follows by
applying submodularity after taking complements. We will
use these rules only on sets of cells. For observations in
proper matrix factors inside a collection of cells we first
use the original quantum state, typically increasing the
two tested systems of a conditional information to whole
collections without a common edge. Only then do we invoke
\eqref{eq:hexretain}. There is no assertion that
\eqref{eq:hexentropy} is the entropy of some other state.

\subsection{Placement and locality}

Use two translation averages. With the shape fixed relative to
the triangular grid, translate the entire picture, graph and
grid together in a microscopic lattice cell. Independently
translate the shape and graph relative to the triangular grid
in a fundamental cell of $\Lambda$ in cell units. These
choices make the placement means invariant under arbitrary
spatial translations of the shape and graph. Indeed a shift
by a lattice vector of $\Lambda$ in the second average is
absorbed by a translation in the first and reindexing the cells.
An arbitrary constant shift of time is absorbed by $q$,
as in \eqref{eq:affineup}. Use an independent uniform spatial
rotation of the shape when required. The triangular grid can
have a fixed axis along a lattice axis. For an affine graph average over the four independent
sign choices of the two lattice slope coordinates, using the same
choice in each term. Reflection in either coordinate axis and
inversion about a grid centre preserve both the grid and the
bump law. They permute these slopes and preserve the uniform law
of the rotation. For comparisons requiring central spacetime
inversion, rotate the picture by $\pi$ and choose either sign
of its time with equal probability. Choose the sign once for
the whole comparison, before forming $V_q(f)$. The order of
the steps in \sect{sec:graphtime} is unchanged.

The subtraction is local in the following sense. At a cell
edge where two graphs agree in a neighbourhood of radius $m$
in microscopic units about both cells, the difference between
their weights is at most
\begin{equation}
                    C(1+W)^C e^{-c' m} .
 \label{eq:hexlocal}
\end{equation}
Use \eqref{eq:unitstep} with the common origin $q$, summing
over the $O((1+W)^2)$ sites in the two cells, and the entropy
continuity bound with log dimension of this order. A smaller
exponent absorbs the entropy of the error probability.
Averaging and the Lipschitz bound for the positive part give
\eqref{eq:hexlocal}. Thus if two changes to a region and its
graph are supported in windows separated by $a r$ in cell
units with $a>0$ fixed, the mixed difference of their cut
subtractions tends to zero as $r\to\infty$, uniformly in
$W\ge1$, for regions or complements in a disk of radius
$O(r)$. Indeed on each edge at least one change is remote
by a positive multiple of $r$ and preserves its cut status,
and the number of edges in use is $O((1+r)^2)$. The same
holds for changes with a common margin in one bounded
window and the other window extending to the exterior, using
the bounded side. All locality comparisons here can first
be made in boxes and then on the plane.

\section{Information between separated sets of cells}
\label{sec:cellbands}

Use $\Lambda$ and $S^\circ$ of Section~\ref{sec:hexagons}.
All lengths for choosing the sets of centres will be in cell
units. A shape at radius $r$ therefore tests spin data at
microscopic length
\[
                              N=W r .
\]
Use its specified times in units of $N$ on the underlying sites,
including inside the cells intersected by its boundary. Site
observations selected by centres in a patch lie in an
$O(1/r)$ enlargement in the coordinates of the shape and include
all sites of the corresponding contraction. All graphs are
defined independently of the interface variables, with the same
small Lipschitz bounds as before.

\begin{lemma}\label{lem:cellgap}
The bounds \eqref{eq:affinegap} and
\eqref{eq:affineangle} hold for $I^\circ$ with the distances
of the centres in cell units, with constants independent of
$W$. The angular bound allows finitely many vertices as there.
\end{lemma}

\begin{proof}
For the fixed gap use \eqref{eq:hexretain} and the microscopic
gap estimate at $Wr$ when $r$ is large. On a bounded cell range
use $I^\circ(K:L)\le2S^\circ(K)$ and Theorem~\ref{thm:hexentropy}.
For the angular estimate discard the cells within a sufficiently
large fixed distance $D_u$ of any vertex at cost $O_u(1)$ by
the same bound and the chain rule. The remaining systems share
no cell edge, so their information is exactly the original mean.
Their sites have gap at least $c W$ and the angular separation
with constant $u/2$, absorbing shifts of order $W$ from the
centres. Apply \eqref{eq:nearcover} starting at $c W$ with
diameter $O(Wr)$. The $O(1+\log r)$ scales cost $O_u(1)$ each.
\end{proof}

\section{The entropy increment on a straight side}
\label{sec:straightside}

We now prove a geometric estimate for the cell entropy.
Throughout this argument and the straight band calculation
in \chap{slits}, the lattice is $\Lambda$ in cell units.
A site means a centre and selects a whole cell. Write $S$
for $S^\circ$ averaged as specified below, $I$ for its
information and $I(\cdot:\cdot\mid\cdot)$ for the corresponding
conditional information. We use only the set inequalities
following Theorem~\ref{thm:hexentropy}, the bounded cost of
one cell, and Lemma~\ref{lem:cellgap}.

Fix a small slope $v$ in microscopic lattice coordinates and
use the affine time $v\cdot z$ at each microscopic site $z$.
Take the $q$, microscopic cell and finite reflection means first.
For fixed lattice slope these give a translation invariant set
function on $\Lambda$ after the sign mixture, invariant under
inversion at each centre and reflection in a coordinate axis.
Indeed translating the affine graph by a grid vector changes
the constant time and the microscopic phase, absorbed in the
two uniform means. Use the four sign choices of $v$ in this mean. In any
comparison take the same choices throughout. An upper bound
on the mean of a nonnegative quantity therefore bounds the
mean at the original slope alone, at cost at most four.

At a site taken as origin, let
\[
           h(A)=S(A\cup\{0\})-S(A),
                 \qquad 0\notin A .
\]
This is bounded by an absolute constant in modulus and
decreases under enlargement of $A$. For infinite conditioning
sets other than the cofinite ones used with explicit complements
take the infimum over finite subsets. In the angular calculations
all full wedges use this convention. On subsets of an open
half-plane with edge through zero the increment is nonnegative.
Indeed the set and its image by inversion about zero are disjoint
with equal increments. The sum is nonnegative by weak monotonicity.

In this section the brackets denote normalized
averaging over all rotations of the coordinates
$x,y$ about zero. We may include reflection
by the reflection symmetry of $S$.
Set
\[
  b(s)=\left\langle h\big(\{y<0,\ x^2+y^2<s^2\}\big)\right\rangle .
\]
This is nonnegative and nonincreasing.
For a bounded polygon $P$ let $S_*(P)$ include both the rotation
mean and a uniform translation of $P$ over a cell of $\Lambda$.
Cell area is one. Thus the mean count of sites entering a region
is the swept area, with multiplicity. The same convention applies
to any list of polygons, with one common placement.

\subsection{Integrating along the boundary}

For a simple polygon $P$ denote by $h_P(x)$ the rotation mean
of the increment
with conditioning on the open polygon and with the boundary
point $x$ placed at the tested site. For side $j$ use the
outward unit normal $n_j$ and $H_j(P)=\int_j h_P(x)\dd\ell(x)$.
For continuous piecewise smooth motions of the vertices,
\begin{equation}\label{eq:sidesweep}
       \frac{\dd}{\dd u} S_*(P_u)=
          \int_{\partial P_u} v_n(x) h_{P_u}(x)\dd\ell(x),
\end{equation}
where $v_n$ is the outward normal velocity, interpolating
between the velocities of the endpoints. The formula is
in integrated form and the derivative holds almost everywhere.

Indeed a crossing gives a jump by the signed one-site
increment. At fixed rotation unfold over translations.
The map from motion parameter and fractional distance along
the side to the crossing point has absolute Jacobian equal
to the side length times $|v_n|$. Integrate with multiplicity
by ordinary change of variables on countably many patches of
invertibility. The critical image has zero area. On a compact
smooth portion cover the parameter rectangle by squares of
size $\delta$. At a critical point the linear map has rank
at most one, so the images of all squares meeting such points
have total area bounded by a constant times the modulus of
continuity of the derivative at $2\delta$. Moving vertices
also have null images. At each parameter two segments differing
by a nonzero lattice translation intersect in zero length
for almost every rotation. The same integration therefore
excludes simultaneous crossings. The absolute jumps are
integrable by the one-cell bound. This proves \eqref{eq:sidesweep}.

For a dilation about $x_0$ put $d_j=(x-x_0)\cdot n_j$
for any $x$ on side $j$ of $P$. Then
\begin{equation}\label{eq:cornerbalance}
         \frac{\dd}{\dd r} S_*(rP)=\sum_j d_j H_j(rP).
\end{equation}

\subsection{Subdivision into similar pieces}\label{sec:kite}

We will need a linear asymptotic with at most a logarithmic
error, uniformly as one angle tends to $\pi$. For
$\pi/3\le\beta\le\pi$ form the kite $K$ with vertices
\[
 O=(0,0),\qquad Z_\pm=\tfrac12(\cos(\beta/2),\pm\sin(\beta/2)),
 \qquad X=(1/2,0).
\]
Its angle at $O$ is $\beta$. For $\beta=\pi$ mark $O$ on
the straight side. Both triangles stay nondegenerate.
All angles in $O X Z_\pm$ are at least
$\pi/6$. Write $E(r)=S_*(rK)$. For $r\ge1$ we claim
\begin{equation}\label{eq:kitelog}
                     |E(2r)-2E(r)|\le C\log(2r).
\end{equation}

\noindent\begin{minipage}[c]{.37\linewidth}
\centering
\begin{tikzpicture}[x=6.6mm,y=6.6mm,font=\small]
  \fill[link!17] (1.5,2)--(2.5,0)--(4,2)--cycle
                   (1.5,-2)--(2.5,0)--(4,-2)--cycle;
  \draw[ink,semithick] (0,0) node[left] {$O$} --
     (3,4) node[above] {$Z_+$} -- (5,0) node[right] {$X$} --
     (3,-4) node[below] {$Z_-$} -- cycle;
  \draw[ruleline,densely dashed] (0,0)--(5,0);
  \foreach \s in {1,-1}{
    \draw[ink] (1.5,2*\s)--(2.5,0)--(4,2*\s)--cycle;
    \fill[ink] (1.5,2*\s) circle (1.3pt) (4,2*\s) circle (1.3pt);
  }
  \fill[ink] (2.5,0) circle (1.3pt);
  \node[fill=white,inner sep=1pt] at (1.4,0) {$L$};
  \node[fill=white,inner sep=1pt] at (3.9,0) {$R$};
  \node at (2.62,1.28) {$C_+$}; \node at (2.62,-1.28) {$C_-$};
  \node at (2.89,2.68) {$U_+$}; \node at (2.89,-2.68) {$U_-$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.6\linewidth}
In each half of $2rK$ join the side midpoints.
The two end pieces $L,R$ are copies of $rK$.
The shaded middle triangles $C_+,C_-$ are congruent
to the two caps $U_+,U_-$ respectively.
Put
\[
     A=C_+ C_-,\qquad B=L R U_+ U_-,\qquad Z=(AB)^c.
\]
By complement symmetry, $S(AZ)=S(B)$ and
$S(Z)=S(AB)$. Thus at each placement off the sides
\[
             S(AB)=S(B)-S(A)+I(A:Z).
\]
\end{minipage}

\medskip
The shaded set meets the exterior only at the four outer
midpoints. The pieces of $B$ touch one another only at vertices.
The two pieces of $A$ meet only at the fifth midpoint.
In each comparison the angular gaps at the contacts are at
least $\pi/6$ by the subdivision. Away from fixed relative
neighbourhoods of these midpoints the gaps are of order $r$,
uniformly by compactness including $\beta=\pi$.
Lemma~\ref{lem:cellgap} therefore bounds $I(A:Z)$ by
$C\log(2r)$. By the same lemma, replacing $S(A)$ and $S(B)$
by sums over their pieces costs $O(\log(2r))$. Indeed each
successive piece pays just its information with the earlier ones.
After averaging, the caps cancel the middle triangles and the
two copies of $rK$ give \eqref{eq:kitelog}.

Iterating down to $1\le r<2$ gives $E(r)=O(r)$ since
$\sum_{j\ge0}(1+j)2^{-j}<\infty$. As $K$ has diameter
at most one, each increment for a dilation of $rK$ is at
least $b(r)$ in mean. Dilate about an interior point. By
\eqref{eq:cornerbalance},
$E'(r)\ge 2r\,\mathrm{area}(K)b(r)$ almost everywhere.
Integrating from $r/2$ to $r$ gives $b(r)\to0$.

Conversely, as soon as we know that $E(r)/r\to a_K$,
iteration \emph{upwards} from $r$ gives
\begin{equation}\label{eq:kiteremainder}
          |E(r)-a_K r|\le C\log(2r)
\end{equation}
by summing $2^{-j-1}|E(2^{j+1}r)-2E(2^jr)|$.
The constant is uniform even if the rate of convergence
to $a_K$ is unknown.

\section{The cost of truncating a convex corner}
\label{sec:cornerturn}

For $0<\beta\le\pi$ let $p_\beta(t;R)$ denote the rotation mean
of the increment at distance $t$ along an edge of an open wedge of
angle $\beta$. Keep only sites at distance less than $R$ from
the vertex. Write $p_\beta(t)=p_\beta(t;\infty)$.
For $\beta\ge\pi/8$ an inner half-disk
at the site gives $0\le p_\beta(t)\le b(c t)$ with fixed $c>0$.

\begin{theorem}[A side and its ends]\label{thm:cornerturn}
For $s\ge1$ and $M\ge2$,
\begin{equation}\label{eq:straightside}
          b(s)\le C\frac{\log(2s)}{s^2},\qquad
          \int_0^M s b(s)\dd s\le C\log M .
\end{equation}
For angles $\pi/3\le\beta\le \pi$ we also have, with fixed
$c_0>0$,
\begin{equation}\label{eq:cornerfar}
   0\le\int_1^M\!\int_0^{c_0 R}
       \big(p_\beta(t;R)-p_\beta(t)\big)\dd t\dd R\le C\log M .
\end{equation}
All bounds are uniform in the microscopic cell size and the
admissible affine slope.
\end{theorem}

The pointwise estimate alone would give two logarithms in
the integral of $s b(s)$. To save one, we first bound the
corresponding integral for wedges by an angular sweep. We then
measure the entire excess over infinite wedges on the boundary
of the kite using \eqref{eq:kiteremainder}.

\subsection{One angular sweep at two sizes}

Take $\gamma=\pi/16$, $\eta=\pi/32$ and $L\ge1$.
The diagram enlarges the angles and shows only part of $P$.
\par\smallskip
\noindent\begin{minipage}[c]{.42\linewidth}
\centering
\begin{tikzpicture}[x=10mm,y=14mm,font=\small]
  \fill[ink!14] (-.65,0)--(0,0)--(5,-.75)--(5,-.98)--(-.65,-.98)--cycle;
  \fill[link!10] (0,0)--(5,.87)--(5,0)--cycle;
  \fill[link!26] (0,0)--(5,.37)--(5,0)--cycle;
  \draw[ink] (-.65,0)--(5,0) (0,0)--(5,.87)--(5,-.98)
       (0,0)--(5,-.75);
  \draw[link,thick] (0,0)--(2,.148) node[midway,above=2pt] {$t$}
       --(5,.37) node[pos=.66,below=-1pt] {$u$} node[right] {$z$};
  \fill[ink] (0,0) circle (1pt) node[above left] {$0$}
       (2,.148) circle (1.6pt) (5,.37) circle (1pt);
  \node at (4.2,.52) {$Q$};
  \node at (4,-.3) {$D$};
  \node at (1.6,-.64) {$P$};
  \node[right] at (5,-.36) {$x=L$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.57\linewidth}
\begin{align*}
  D&=\{0<x<L,\ -x\tan\gamma<y<0\},\\
  Q&=\{0<x<L,\ 0<y<x\tan\eta\},\\
  P&=\big((-16L,L)\times(-16L,0)\big)\setminus D .
\end{align*}
\end{minipage}

\smallskip
Boundary choices at a random translation are immaterial.
We use
\begin{equation}\label{eq:straightsector}
                     I(P:Q\mid D)\le C\log(2L).
\end{equation}
Indeed split $D$ along the bisector of its angle at the origin.
Use a strip $W$ about this segment of width a small multiple
of the distance to the nearer endpoint, with the two remaining
parts $K,K'$ on the sides of $P,Q$ respectively. Then
\begin{equation}\label{eq:sectorstrip}
             I(P:Q\mid D)\le I(PK:QK')+I(W:D^c).
\end{equation}
To drop $W$ from the conditioning costs at most
$I(W:Q\mid PKK')$ by the chain rule. Complement the
conditioning and enlarge the second member to $D^c$ to
bound this by $I(W:D^c)$. The first term on the right
bounds the cost with $W$ omitted.

Both gaps in \eqref{eq:sectorstrip} are at least a fixed
multiple of distance to the nearer endpoint. On the segment
this follows from the angles of the bisector with the rays
and the transverse intersection with $x=L$. For the strip
keep a sufficiently small fraction of this clearance. Across
it the same bound holds by the linear taper, and outside
the wedge the directions of $P,Q$ have a fixed gap to the
opposite parts. Thus Lemma~\ref{lem:cellgap} gives
\eqref{eq:straightsector}.

Reveal $Q$ in order of increasing angle $\alpha$ from zero to
$\eta$. Put $D_\alpha=D\cup\{\text{earlier sites}\}$.
At the entering site $t(\cos\alpha,\sin\alpha)$ let $d_\alpha(t)$
be the rotation mean of the increment given $D_\alpha$
minus that given $P D_\alpha$. Each difference is nonnegative.
Before averaging they sum to $I(P:Q\mid D)$. Unfolding the
translations and averaging over rotations thus bounds the
integral of $d_\alpha(t)$ against $t\dd t\dd\alpha$ by
\eqref{eq:straightsector}. Retain $0<t<L/2$.

Without $P$, the conditioning triangle lies in the wedge of
angle $\pi/8$ under the current ray, within distance $2L$ of
the origin. With $P$, the conditioning contains the lower
half-disk at the site relative to the ray, of radius $L/2$.
Indeed for $x<0$ the inclined line is below zero. Thus
$d_\alpha(t)\ge [p_{\pi/8}(t;2L)-b(L/2)]_+$. Integrating
and dividing by the fixed angle $\eta$ gives
\begin{equation}\label{eq:straightangle}
     \int_0^{L/2}\!t\big[p_{\pi/8}(t;2L)-b(L/2)\big]_+\dd t
                                    \le C\log(2L).
\end{equation}

Read the same sweep from the other end $z=(L,L\tan\alpha)$.
Without $P$, the triangle lies in the half-disk of radius $2L$
at the site. With $P$, the conditioning contains the wedge from
$z$ below the line and to the left of $x=L$, cut at distance
$16L$ from $z$. Its opening is $\pi/2-\alpha$ and the site
is at distance $u=L/\cos\alpha-t$ along its edge. Hence
\[
            b(2L)\le d_\alpha(t)+p_{\pi/8}(u;16L).
\]
For each $\alpha$, since $t\le u\le 2L$ and $|\dd u|=\dd t$,
\eqref{eq:straightangle} at size $8L$ gives
\[
 \int_0^{L/2}\!t\big[p_{\pi/8}(u;16L)-b(4L)\big]_+\dd t
 \le\int_0^{4L}\!u\big[p_{\pi/8}(u;16L)-b(4L)\big]_+\dd u
 \le C\log(2L).
\]
Integrate the preceding bound on $b(2L)$ against
$t\dd t\dd\alpha$ and use \eqref{eq:straightsector} to get
\[
                 \frac{\eta L^2}{8}\big(b(2L)-b(4L)\big)
                 \le C\log(2L).
\]
Sum over doublings using $b(\infty)=0$. This gives the first
bound of \eqref{eq:straightside}. In \eqref{eq:straightangle}
at size $2L$ we can now pay for $L^2b(L)$. Since
$p_\beta(t)\le p_{\pi/8}(t;4L)$ for $\beta\ge\pi/8$, $t<L$,
we have
\begin{equation}\label{eq:straightcorner}
          \int_0^L t p_\beta(t)\dd t\le C\log(2L).
\end{equation}

\subsection{The excess over the infinite angles}

Dilate $K$ about the midpoint of $OX$. Split its four sides in
half. For each half-side $i$ let $\ell_i$ be its length in $K$,
$\beta_i$ the angle at its vertex and $d_i$ the distance from the
dilation centre to its supporting line in $K$. These quantities
are uniformly bounded below by positive constants.
Write $h_i(t,r)$ for the mean increment on $rK$ at distance
$t$ along this half-side from the vertex. For $0<t<r\ell_i$,
\[
          p_{\beta_i}(t)\le h_i(t,r)\le b(c t)
\]
by containment in the angle and the presence of an inner
half-disk. The uniform $c>0$ follows also from the incident triangle
in $K$. At fixed $t$, dilation about the vertex exhausts
the angle, so $h_i(t,r)\to p_{\beta_i}(t)$. Define
\begin{equation}\label{eq:cornerturn}
    a(\beta)=\int_0^\infty p_\beta(t)\dd t,\qquad
    a_K=\sum_i d_i a(\beta_i).
\end{equation}
By the pointwise bound on $b$ these integrals are uniformly
finite for $\beta\ge\pi/8$. Dominated convergence in
\eqref{eq:cornerbalance} now gives $E(r)/r\to a_K$.

Subtract $a_K$ in the dilation formula. For almost every $r$,
\[
  \sum_i d_i\int_0^{r\ell_i}\big(h_i(t,r)-p_{\beta_i}(t)\big)\dd t
      = E'(r)-a_K+\sum_i d_i\int_{r\ell_i}^\infty p_{\beta_i}(t)\dd t .
\]
On integration from one to $M$, the first two terms on the
right cost $O(\log M)$ by \eqref{eq:kiteremainder}. Each
tail has the same bound by \eqref{eq:straightcorner} up to
$t=M$ and the pointwise bound on $b(c t)$ beyond. Every term
on the left is nonnegative. Consequently, for each half-side,
\begin{equation}\label{eq:kiteexcess}
     \int_1^M\!\int_0^{r\ell_i}
               (h_i(t,r)-p_{\beta_i}(t))\dd t\dd r\le C\log M .
\end{equation}

On a half-side from $O$ we have $h_i(t,r)\ge p_\beta(t;r)$
since the entire kite is within distance $r$ of $O$. This proves
\eqref{eq:cornerfar} with $c_0=1/4$. Now take $\beta=\pi$.
The marked vertex $O$ lies on a straight side, so
$p_\pi(t)=b(\infty)=0$, while $h_i(t,r)\ge b(r)$
by the diameter bound from the tested point. Thus
\eqref{eq:kiteexcess} directly bounds
$\frac14\int_1^M r b(r)\dd r$ by $C\log M$.
This proves \eqref{eq:straightside} and completes
Theorem~\ref{thm:cornerturn}.

\paragraph{Use on moving segments.}
Write $\dd\lambda_M(r)=\1_{[1,M]}(r)\dd r/(r\log M)$.
Suppose two nested convex polygons share a side of length
comparable to one. Within fixed disks of radius $d>0$ about
the endpoints they coincide with the same angles, each at
least $\pi/3$. At scale $r$ let $\delta h$ denote the difference
of the mean increments, smaller polygon first. For a common
normal velocity $|v|\le Cr$,
\begin{equation}\label{eq:rotateside}
       0\le\int\!\int_{\rm side}|v|\,\delta h
                       \dd\ell\dd\lambda_M(r)\le C'.
\end{equation}
At distance $t<dr/4$ from an endpoint with angle $\beta$,
$\delta h\le p_\beta(t;dr)-p_\beta(t)$ by convexity.
Apply \eqref{eq:cornerfar} with $R=dr$, using the one-cell
bound for $R<1$. In the middle, convexity and the two end
sectors give an inner half-disk of radius $c r$. Thus
$\delta h\le b(c r)$ there and \eqref{eq:straightside}
bounds the integral of $C r^2 b(c r)$. The constants remain
uniform as an angle opens to $\pi$.

%% file: 25-slits.tex
\chapter{Straight bands and gaps on a time graph}\label{ch:slits}
\begin{chapterguide}
A band of relative height $s$ costs at most $Cs$ against the
entire exterior, in logarithmic mean. The two signs of a
change are different. Removing a wedge keeps the region convex.
For an addition, use the chain rule at two crossing lines
\eqref{eq:crossbalance}. A finite dilation then cancels all
but the ends of the scale integral.
\par\smallskip
\road{sec:crossinglines}{The whole exterior}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:rectangles}{Two crossing lines}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:twopivots}{Covering the band}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:affineplane}{The spin measurements}.
\end{chapterguide}

\section{A straight interval against the entire remote region}
\label{sec:crossinglines}

Use the cell centres and the set function $S$ of
\sect{sec:straightside}. All regions in one formula are scaled
by the same $r$, rotated uniformly and translated uniformly
over a cell. Write $\mathbf E_M$ for this mean with
$\dd\lambda_M(r)=\1_{[1,M]}(r)\dd r/(r\log M)$, $M\ge2$.
Recall that $S$ includes the microscopic translation, the
step origin and the four choices of signs of the slope.
The bounds will be uniform in the cell size $W\ge1$.
Let
\[
 A_l=(-2l,2l)\times(-2l,0),\quad B_l=-A_l,\quad
 Z_l=(A_l\cup B_l)^c,\quad T_s=(-b,b)\times(0,s).
\]
Use $b=1$ unless specified. Suppress the subscript at $l=1$.
The dividing line is empty almost surely. By complement symmetry,
\begin{equation}\label{eq:bandcost}
  G_l= I(T_s:Z_l\mid A_l)
     =S(A_l T_s)-S(A_l)+S(B_l)-S(B_l\setminus T_s).
\end{equation}

\begin{theorem}\label{thm:crossinglines}
For $1\le b\le26/25$ and $0<s\le s_0=1/500$,
\begin{equation}\label{eq:crossinglines}
                        \mathbf E_M G_1\le C s .
\end{equation}
The same bound holds for the mean of the supremum of
$I(T:Z'\mid A D)$ over $T\subset T_s$ and disjoint $Z',D$
in $Z$, in the finite and cofinite algebra. Fixed common
rescalings change only the constant. The average over the
four signs of the slope may be omitted.
\end{theorem}

For $l>1$ subtraction gives
\begin{equation}\label{eq:crosschain}
   G_1-G_l= I(T_s:A_l\setminus A\mid A)
           +I(T_s:B_l\setminus B\mid B\setminus T_s).
\end{equation}
The first cost compares \emph{adding} the band to two regions,
the second \emph{removing} it. It suffices to bound their sum
for $l=2$ and to show that the residual $G_l$ disappears as
$l\to\infty$. We handle both signs at once.

\section{Two crossing lines in a rectangle}\label{sec:rectangles}

Use a pivot as origin and coordinates
\[
      X=x\cos\alpha+y\sin\alpha,\qquad
      Y=-x\sin\alpha+y\cos\alpha.
\]
The angle $\alpha$ is uniform on $(-1/100,1/100)$, independently
of the common placement. Only three sides of a rectangle enter.
For fixed $a=1/2$, $3\le b'\le6$ and $7/4\le d\le5$, put
\[
   D(a,b',d)=\{-a<X<b',\ Y>-d\},\quad
   D=D(a,b',d),\quad D^*=D(8a,b',8d).
\]
We enlarge the left and bottom distances first and the right
distance last, so $D\subset D^*\subset 8D$. For any of the
three regions use the subscript $u$ for its part below
$y=ux$. For $0<k\le1/100$ write
\[
 D_-=D_0\cap D_k,\qquad P=D_0\setminus D_k,\qquad
 Q=D_k\setminus D_0,\qquad Q'=D_0\setminus D_{-k}.
\]
\noindent\begin{minipage}[c]{.43\linewidth}
\centering
\begin{tikzpicture}[scale=1,font=\small]
 \fill[link!20] (-1.9,0)--(-1.9,-.76)--(0,0)--cycle
                     (0,0)--(3.5,0)--(3.5,1.4)--cycle;
 \fill[ruleline!10] (-1.9,-.76)--(0,0)--(3.5,0)--(3.5,-1.86)--(-1.9,-1.86)--cycle;
 \draw[ink] (-1.9,.4)--(-1.9,-1.86)--(3.5,-1.86)--(3.5,1.65);
 \draw[ink,semithick] (-1.9,0)--(3.5,0) (-1.9,-.76)--(3.5,1.4);
 \draw[link,dashed] (0,0)--(3.5,-1.4);
 \fill[ink] (0,0) circle (1.4pt);
 \node at (-1.33,-.25) {$P$}; \node at (2.6,.51) {$Q$};
 \node at (2.6,-.51) {$Q'$}; \node at (-.42,-1.25) {$D_-$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.54\linewidth}
The diagram has $\alpha=0$ and exaggerated slopes.
The shaded triangles $P$ and $Q$ are the parts on which
the two cuts disagree. Their common lower region is $D_-$.
The dashed ray bounds $Q'$ inside $D_-$.
The first enlargement adds $U=D^*_0\setminus D_0$ to
the horizontal cut. It leaves $Q,Q'$ fixed.
\end{minipage}

\begin{lemma}\label{lem:twochanges}
The same enlargement $U$ satisfies
\begin{equation}\label{eq:twochanges}
   \mathbf E_\alpha\mathbf E_M
     \big[I(Q:U\mid D_0)+I(Q':U\mid D_0\setminus Q')\big]\le Ck .
\end{equation}
\end{lemma}

\begin{proof}
First consider a comparison of two nested convex polygons,
rotating a common edge by a change of slope of size $k$.
In the applications below the edge goes from the pivot
to the fixed side of the rectangle. At lattice scale $r$
its length is comparable to $r$ and the normal speed per
unit slope is at most $Cr$. Both end angles are at least
$\pi/3$ and both polygons coincide with the same angle
within distance $c r$ of each end. Indeed the two slopes
and the tilt have absolute value at most $1/100$, and the
distances of the enclosing sides from the pivot lie between
$1/2$ and $48$. The moving ray ends on a side transverse to
it, away from all the changed sides. In particular in unscaled coordinates on the
right ray in $D,D^*$ we have $|Y|<1/4$ and on the left ray
in $D^*,8D$ we have $|Y|<1/4$. These bounds follow from
$|X|\le6$ on the first ray and $|X|\le4$ on the second.
Thus \eqref{eq:sidesweep} and \eqref{eq:rotateside} bound the
absolute difference of the two entropy changes in logarithmic
mean by $Ck$. This argument is for the placement means at
each scale, with a fixed $\alpha$.

The second term of \eqref{eq:twochanges} is such a difference.
In $D_0,D_0^*$ keep the left ray horizontal and lower the
right slope from zero to $-k$. Both regions stay convex and
lose precisely $Q'$.

\paragraph{The addition.}
Put $\mathcal B(D)=I(P:Q\mid D_-)$ and define the same
quantity on the enlargements. The first step keeps $Q$ fixed and
the second keeps $P^*=D_0^*\setminus D_k^*$ fixed. Write
\[
    V=D_-^*\setminus D_-,\qquad
    U'=(8D)_k\setminus D_k^*,\qquad
    V'=(8D)_-\setminus D_-^* .
\]
The chain rule twice gives
\begin{align}
 \mathcal B(D^*)-\mathcal B(D)
   &= I(Q:U\mid D_0)-I(Q:V\mid D_-),\notag\\
 \mathcal B(8D)-\mathcal B(D^*)
   &= I(P^*:U'\mid D_k^*)-I(P^*:V'\mid D_-^*).
 \label{eq:crossbalance}
\end{align}
For example $\mathcal B(D)$ is the increment from adding
$Q$ to $D_-$ minus that from adding it to $D_0$. The two
increments decrease by $I(Q:V\mid D_-)$ and $I(Q:U\mid D_0)$,
respectively.

Both terms with minus signs cost $O(k)$ by the convex
comparison. For $V$ keep the left slope $k$ and raise the right
slope from zero to $k$ in $D_-,D_-^*$. For $V'$ keep the
right slope zero and decrease the left slope from $k$ to
zero in $D_-^*,(8D)_-$. In either case the left slope stays at
least the right one. Drop the nonnegative term involving $U'$.
At each placement $\mathcal B(8D)$ uses exactly the regions
of $\mathcal B(D)$ at eight times the scale about the pivot.
The two scale integrals therefore cancel except at the ends.
Dropping the lower end gives
\begin{equation}\label{eq:crossend}
 \mathbf E_\alpha\mathbf E_M I(Q:U\mid D_0)
 \le Ck+\frac1{\log M}\int_M^{8M}
                    \mathbf E_\alpha B_\alpha(l)\frac{\dd l}{l},
\end{equation}
where $B_\alpha(l)$ denotes the placement mean of $\mathcal B(D)$
at scale $l$.

\paragraph{The angular average.}
We show
\begin{equation}\label{eq:crossangle}
           \mathbf E_\alpha B_\alpha(l)\le C k\log(2l),
                                  \qquad l\ge1 .
\end{equation}
Use coordinates $X,Y$ in which the three sides are fixed.
The overall rotation mean allows us to use one common placement
in these coordinates for the $\alpha$ integral. Write an open
interval of arguments for the corresponding sector in $D$,
at scale $l$. With $\theta=\arctan k$ put
\[
     p=-\pi+\theta-\alpha,\qquad q=-\alpha .
\]
Then $D_-,P,Q$ correspond respectively to
$(p,q),(p-\theta,p),(q,q+\theta)$. Enlarge $Q$ to
$(-1/10,1/10)$, taking $(-1/10,q)$ out of the conditioning.
By the chain rule the information is now at least as large,
and equals $f(p-\theta)-f(p)$ for
\[
                 f(t)=I\big((t,-1/10):(-1/10,1/10)\big).
\]
The function is nonincreasing. Integrating the difference
in $\alpha$ costs at most
\[
        \theta\,\big(f(-\pi-1/10)-f(-\pi+1/10)\big)
\]
before division by the fixed length of the angle interval.
The bracket is conditional information between two sectors
of opening $1/5$ given the sector between them. Cut the latter
along $X=0$ from the pivot to the bottom side. Use
\eqref{eq:sectorstrip} with a strip tapering linearly to the
two ends. The segment is at fixed angular separation from
the tested sectors and meets the bottom transversely with
clearance at least $l/2$ from the lateral sides. Thus both
terms in \eqref{eq:sectorstrip} cost $O(\log(2l))$ by
Lemma~\ref{lem:cellgap}. This proves \eqref{eq:crossangle}.
Substitution in \eqref{eq:crossend} proves the lemma.
\end{proof}

\section{Covering the band from two pivots}\label{sec:twopivots}

\begin{proof}[Proof of Theorem~\ref{thm:crossinglines}]
We first prove
\begin{equation}\label{eq:crossdoubling}
                 \mathbf E_M(G_1-G_2)\le Cs .
\end{equation}
Use $k=5s$. Reflect the second term of \eqref{eq:crosschain}
in the horizontal axis, allowed in the placement mean.
We must bound the costs against $A_2\setminus A$ of adding
$T_s$ to $A$ and removing its reflection $T^-_s$ from $A$.

Here are the two placements of Lemma~\ref{lem:twochanges}.
Use $x,y$ for the original coordinates. Choose the two frames to give
$H_1,H_2$ a common side in the rotated axes. For the first pivot
$(-5/4,0)$ put
\[
 X_1=(x+5/4)\cos\alpha+y\sin\alpha,\quad
 Y_1=-(x+5/4)\sin\alpha+y\cos\alpha .
\]
For the second pivot $(-5/4+(5/2)/\cos\alpha,0)$ reverse the
horizontal direction and use tilt $-\alpha$. Thus
\[
        X_2=5/2-X_1,\qquad Y_2=Y_1+(5/2)\tan\alpha .
\]
The two tilts have the same marginal distribution. In frame
$i$ call the lower region $D_0$ of the lemma $H_i$ and its
extension $D^*_0$ by $U$ the region $H_i^*$. Take
\[
 (a,b',d)_1=(1/2,3,7/4),\qquad
 (a,b',d)_2=(1/2,6,5).
\]
These choices give
\begin{equation}\label{eq:twopivotcover}
  H_1\subset A\subset A_2\subset H_2^*,\qquad
  H_1\subset H_2\subset H_1^* .
\end{equation}
Indeed the right sides of $H_1,H_2$ both lie on $X_1=3$.
The left sides are at $X_1=-1/2,-7/2$, and the left side
of $H_1^*$ at $-4$. In the bottom bounds the shift of $Y$
is below $3/100$ in modulus. For the outer inclusions
$H_1$ lies within $|x|,|y|<1.8$, and on $A_2$ one has
$-2.8<X_1<5.4$, $Y_2>-4.1$, as required.

Both pivots are at horizontal distance at least
$5/4-26/25>1/5$ from the band. Thus $Q$ covers $T_s$ and
$Q'$ covers $T_s^-$ in either frame. In \eqref{eq:crosschain}
at $l=2$, after the reflection, enlarge the remote argument to
$H_2^*\setminus H_1$, taking $A\setminus H_1$ from the
conditioning. The chain rule only increases each cost. Split
the enlargement at $H_2$. In the first step enlarge
$H_2\setminus H_1$ further to $H_1^*\setminus H_1$.
For each step enlarge $T_s$ to $Q$, or $T_s^-$ to $Q'$
taking $Q'\setminus T_s^-$ from the conditioning. We now
have exactly the two bounds of Lemma~\ref{lem:twochanges}
in each frame. The inequalities hold before the auxiliary
average. Translations of the pivot and the reversed horizontal
direction are absorbed by the placement mean. Averaging
proves \eqref{eq:crossdoubling}.

\paragraph{Summing over scales.}
In $G_j-G_{2j}$, $j=1,2,4,\ldots$, enlarge the band to
$(-j b,j b)\times(0,s)$, removing the extra part from the
conditioning in the removal term. Use \eqref{eq:crossdoubling}
at scale $jr$ and height $s/j$. By nonnegativity we may
extend the integral down from $j$ to one, giving
\[
          \mathbf E_M(G_j-G_{2j})\le
                  C\frac{s}{j}\frac{\log(jM)}{\log M}.
\]
The sum is bounded by $C's$.

\paragraph{Sending the exterior to infinity.}
For fixed $M$ we claim
\begin{equation}\label{eq:remotezero}
                      \lim_{l\to\infty}\mathbf E_M G_l=0 .
\end{equation}
It suffices here to work on a bounded interval of lattice
scales. For $l>2b$ enlarge $T_s$ to the triangle over
$(-l,l)$ of height $2s$. This increases $G_l$ by the
chain rule. Sweep its height $u$ from zero to $2s$.
In the complementary entropy formula the moving cut enters
twice, once with each choice of interior. Hence for fixed
$r$ the mean of the enlarged information is
\begin{equation}\label{eq:tentlimit}
 \int_0^{2s}\!\int_{-lr}^{lr}
    r\left(1-\frac{|x|}{lr}\right)
    \big(h_{\rm below}(x)+h_{\rm above}(x)\big)
                                                \dd x\dd u .
\end{equation}
Here $x$ is the abscissa in lattice units and the two
increments are taken on the graph of
$ru(1-|x|/(lr))$ with conditioning on the respective
parts of the square. In \eqref{eq:sidesweep} the arclength
factor cancels the projection onto the normal.

The sum is nonnegative by weak monotonicity. Split each
of the two sloping segments into two halves. Write $t$
for horizontal distance to the nearer end, extending the
integrand by zero past $lr/2$. Both conditioning sets
contain the corresponding half-disk about the crossing
point of radius $c t$. Thus the sum is at most $2b(c t)$,
integrable on $(0,\infty)$ by \eqref{eq:straightside}.

For fixed $r,u,t$ the slopes tend to zero. Even on the
halves next to a vertex the two local boundaries tend to
a straight line, since the Lipschitz constant of the
whole graph, continued by zero on the rest of the cut,
is $u/l$. The outer sides recede. After placing the crossing
at the origin, for almost every rotation every lattice
site in either open half-disk of any fixed radius $d$
on the limiting line is eventually on its prescribed side.
Discarding the other sites increases each increment.
By the one-cell bound and dominated convergence the upper
limit of the sum of the two means is at most $2b(d)$.
Let $d\to\infty$ and apply dominated convergence in
\eqref{eq:tentlimit}, first at fixed $r$ and then for
$1\le r\le M$. This proves \eqref{eq:remotezero}.

Summing the doubling estimates and using \eqref{eq:remotezero}
now gives \eqref{eq:crossinglines}. Use the
chain rule and discarding for the supremum
assertion. Fixed changes of scale follow by
substitution, paying for any extra bounded
range below one by the mean site count in
the attachment, proportional to $s$ there.
The quantities being bounded are nonnegative for each
tilt, so the sign average may now be
removed at fixed cost.
\end{proof}

\section{Return to the spin measurements at an affine end}
\label{sec:affineplane}

We specify the consequence for \emph{actual} conditional
information. Retain the bump, step origin, two translation
and rotation means. Fix the slope in microscopic lattice
coordinates and omit the sign average. As in
\sect{sec:cellbands}, $N=W r$.

\begin{theorem}\label{thm:cellband}
Use the straight band $T_s$, half square $A$
and exterior $Z$ at radius $r$ in cells. Use the affine
times and placements of Theorem~\ref{thm:crossinglines}
with the two translation means.
Then
\begin{equation}
 \frac1T\int_0^T
          \mathbf E F^\circ(T_s,Z\mid A)\big|_{r=e^w}\dd w
                            \le C s,\qquad T\ge\log 2 .
 \label{eq:cellband}
\end{equation}
The bound is uniform in $W\ge1$ and in $0<s\le s_0$.
There is also a bound at \emph{each} radius, with the same
placement mean, for $b=1$ and $s\le s_0/2$,
\begin{equation}\label{eq:bandradius}
          \mathbf E F^\circ(T_s,Z\mid A)\big|_r
                                      \le C s\log(2+r) .
\end{equation}
For large enough $r$ these averages use the actual conditional
information on the selected sites. They bound also the mean
supremum of $I(U:V\mid A D)$ on spins, with $U$ any matrix
factor in the cells of $T_s$ and $V,D$ disjoint tensor factors
of the remote system $Z$. If the graph agrees with the affine
time up to a constant on a neighbourhood of the square with
fixed relative margin, these comparisons hold with error
$O(e^{-cWr})$ at radius $r$. Thus \eqref{eq:cellband} applies
in upper limit as $T\to\infty$ with $W=W(T)$ arbitrary, omitting
bounded initial $r$. The integrated bound allows $1\le b\le26/25$.
\end{theorem}

\begin{proof}
Equation~\eqref{eq:crossinglines} with $M=e^T$ gives
\eqref{eq:cellband}. To pass to a single radius write
$G_1(r;b,s)$ for the integrand before averaging. At the same
placement, for $50r/51\le r'\le r$,
\begin{equation}\label{eq:bandnest}
                  G_1(r;1,s)\le G_1(r';51/50,2s).
\end{equation}
Indeed the smaller square has the larger band. Move the lost
part of the lower half from the conditioning to the exterior,
then enlarge both tested systems. Integrate in $\dd r'/r'$
and use \eqref{eq:cellband} at the wider base for $r\ge2$.
For $r<2$ use the one-cell bound and the mean band count $2sr^2$.
This proves \eqref{eq:bandradius} on whole cells. In fact, for
any compact interval $J\subset(0,\infty)$, before averaging,
\begin{equation}\label{eq:bandenvelope}
 \sup_{u\in J}G_1(ur;1,s)
        \le C\int_{\min(J)50/51}^{\max(J)}
                         G_1(vr;51/50,2s)\,\frac{\dd v}{v}.
\end{equation}
Use one centre and affine graph throughout. Thus the same
bound with $C_J$ holds even for the mean of this supremum.

For large enough $r$ there is no edge between $T_s$ and $Z$.
Thus \eqref{eq:hexretain} applies to the whole comparison.
On the original sites the bound by that comparison for subsets,
matrix factors and extra remote conditioning follows from the
quantum chain rule. The four finite complementary entropies
for the whole comparison use just the square. If the graph is
affine with a fixed margin around the square, at large $r$
all these sites still have a margin at least $c W r$. Their
agreement errors with the affine calculation are exponentially
small in $W r$ with polynomial prefactors in $W r$ by
\eqref{eq:unitstep}. Their sum is negligible as $r\to\infty$, uniformly in $W$,
so their mean over the log interval tends to zero. Any
constant height shift independent of $q$ is absorbed by
that uniform variable. Fixed changes of scale are allowed
by positivity and the mean count of centres in the band
on bounded intervals.
\end{proof}

One useful way of imposing the averages
is to rotate the whole configuration randomly
in space, including the graph and keeping the grid fixed. Use a reference
orthonormal frame tangent and normal to the
given edge in its spatial projection. Suppose
that before this rotation the two slope
components in this frame have a joint density
bounded by $D_0$ in the small allowed disk.
The same upper limit is then at most
$C D_0 s$. In fact the bound by the entire
exterior uses just the local square and the
affine graph. Increase the density to the
constant bound using nonnegativity. Changing
the slope variables to lattice axes with
the rotation now leaves Lebesgue measure
unchanged and independent of the angle.
The absolute position is immaterial by
the cell and step origin means. Apply
\eqref{eq:crossinglines} and integrate in
the slope. For local sizes depending on the slope or rotation
in a fixed compact range, apply the density argument to
\eqref{eq:bandenvelope} after centring by the translation and
step origin means. This statement allows a separate
local frame and separate slope marginals
at finitely many ends. The bound does not
claim a uniform estimate for one prescribed
nonzero slope relative to a prescribed edge.

%% file: 26-patches.tex
\chapter{Opening a slit between two changes of cut}\label{ch:patches}
\begin{chapterguide}
A slit separates the two changes, so that Theorem~\ref{thm:gapforms}
applies. Use the straight-band estimate at its two ends. The geometry and
the sign convention of \sect{sec:exactgap} apply throughout the disk
comparison.
\par\smallskip
\road{sec:graphends}{Changing the lifted slit near its ends}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:exactgap}{Mixed entropy at prescribed spacetime edges}.
\end{chapterguide}

\section{Changing the lifted slit near its ends}
\label{sec:graphends}

The modular inequality requires separation. To create it,
open a narrow slit across the common part of the disk.
Theorem~\ref{thm:cellband} controls the ends and
\sect{sec:slitpower} treats the middle. To count the ends
only once we compare the graph change and slit removal in
one interval, common to all factors in the two windows.

Use a common step origin in \eqref{eq:affineup} on small-slope
graphs supported in a bounded box in rescaled coordinates.
There are $N$ lattice steps per unit. Work in pure boxes and
pass to the plane by taking complements of the exterior systems
in the entropy formulas, as in \sect{sec:graphstrip}.
Take two separated windows $U,V$, the bounded common part $D$
outside them, $P=U V$ and $X=(D P)^c$. The windows are bounded
except in \sect{sec:oppositeframes}, where $V$ is an exterior.
Thus one of $P,X$ is bounded in either case. Use whole cells
classified by their centres, small compared with all margins.

Take a simple polygonal slit across $D$, interior except
at the two ends, which lie on straight boundary intervals.
It stays away from $P$. In a fixed square about either end
the centres in $D,X$ fill the respective half squares.
The two squares are separated from one another and $P$.
The original time $f$ is affine on a neighbourhood of each.
For each sufficiently small $s>0$ use a
second time $g=g_s$ with the following
properties.
\begin{itemize}
\item It differs from $f$ only inside
disks of radius $C s$ at the two ends
and on a compact subset of the interior
of $D$ away from $P$. The clearances for
this compact subset may depend on $s$.
The times differ by at most $C s$ within
the disks.
\item The slit lifted to the graph of
$g$ is polygonal in spacetime. Near
each end there is a nonempty closed
subinterval of the slit in the interior
of $D$, on an open neighbourhood of which
$g$ is constant. The initial pieces up to
and including these intervals are within
the respective disks, enlarging the fixed
$C$ if necessary.
\end{itemize}
Remove sites $W_h\subset D$ within distance $C h$ of the slit
so as to leave two separated parts $K,L$ of $D$ on the sides
of $U,V$ respectively. In a pure box the
complementary system thus changes from $X$ on $f$ to
$X W_h$ on $g$ outside the windows.

Take $E$ to be the union of the larger end disks of radii $C's$,
enlarged to whole cells, and set $X^+=X\cup E$, $X^-=X\setminus E$.
For a matrix factor $R$ in $P$ write
\begin{align}
       \Delta_E&= I_f(P:X^+)-I_f(P:X^-),\label{eq:graphdisk}\\
       d(R)&= I_g(R:X W_h)-I_f(R:X).\notag
\end{align}
Allow any $Y\subset D$ in the original end disks and put
\begin{equation}\label{eq:slitexcess}
  e(Y)=\sup_{R\subseteq P}\big(I_g(R:X W_h)-I_g(R:X Y)\big),
\end{equation}
where the supremum includes the trivial factor. For $Y$ empty
this is $I_g(P:W_h\mid X)$ by the chain rule. In
\sect{sec:gaplimit} we include the initial pieces of the slit
and their tip disks in $Y$. It need not lie in $W_h$.

\begin{lemma}[One interval for the exterior information]\label{thm:cellslit}
For $C'$ sufficiently large and the cell diameters sufficiently
small at fixed $s$, up to $o(1)$ as $N\to\infty$, uniformly in $R$,
\begin{equation}\label{eq:graphinterval}
 I_f(P:X^-)-I_f(P:X)
     \le d(R)\le I_f(P:X^+)-I_f(P:X)+e(Y).
\end{equation}
The interval has length $\Delta_E+e(Y)$. The cost $\Delta_E$
is at most the sum, over the ends and the two sides, of the
whole spin band costs of Theorem~\ref{thm:cellband} with
relative height $C''s$.
\end{lemma}

\begin{proof}
Up to $o(1)$ the two comparisons we need are
\[
 I_f(R:X^-)\le I_g(R:X)\le I_g(R:X Y)\le I_f(R:X^+).
\]
The actions agree with negligible error on $P$ and $X^-$ by
\eqref{eq:unitstep}. For the last inclusion the relative
motion on the original disks is at most $O(s)$ up to negligible
error. Elsewhere along $X$ the graphs agree with a margin
outside slightly enlarged disks. Use \sect{sec:graphstrip} for
simultaneous correction with the whole factor $P$ in each
inclusion. For an exterior window the graphs still differ only
in a bounded set. Sum the agreement errors on the unbounded
part using their exponential decay in distance from this set.
In \eqref{eq:graphcontinuity} use the dimension on the $R$ side
if $P$ is bounded and on the $X^+$ side otherwise. Its logarithm
is $O(N^2)$ uniformly in the box. The cell uncertainty fits in
the margins.

Bracket $I_g(R:X W_h)$ from below by $I_g(R:X)$ and from
above by $I_g(R:X Y)+e(Y)$. Subtract $I_f(R:X)$.
The two increments on $f$, from $X^-$ to $X$ and from $X$
to $X^+$, increase when $R$ grows to $P$, just as in
\eqref{eq:factorinterval}. This gives \eqref{eq:graphinterval}.

Split \eqref{eq:graphdisk} at $X$. Add the interior cells
of $E$ one end at a time starting at $X$. For the other
increment use complementary conditioning and add the exterior
cells of $E$ one end at a time starting at $D$. In each
term the local conditioning is a half square. The addition
fits in a band of relative height $C''s$ and the rest of
the conditioning and $P$ are in the remote system.
The chain rule gives the asserted bound even with all
remote sites included. This works for any fixed finite
number of separated ends.
\end{proof}

\section{Mixed entropy at prescribed spacetime edges}
\label{sec:exactgap}
For the rest of the disk comparison we work with a fixed
law $\mathbb P\in\mathcal K$. Write $\mathbb P_l=S_l\mathbb P$.
The two positive-width pieces will be compared by
Theorem~\ref{thm:timebands}. A change of units gives
\begin{equation}
       \mathcal I_{\mathbb P_l}(G:H')
                         =\mathcal I_{\mathbb P}(lG:lH').
 \label{eq:rayunits}
\end{equation}
Relabel the spin tests and apply the normalization factor,
which tends to a strictly positive number. This identifies the
vacuum spaces and preserves the plane comparisons in both
directions on the same meshes. Real time is multiplied by $l$.
Use the spacetime neighbourhood definition.

Use two closed patches at a uniform gap on one graph per
pair, with the common slope and support bounds of
Theorem~\ref{thm:timebands}. Then $\mathcal I$ is upper
semicontinuous under convergence of the law, uniform convergence
of the graph and convergence of the regions and their closed
complements up to vanishing enlargements. For an exterior keep
the variations bounded in space. The information of any pair
strictly inside the limiting patches in the sense of $\ll$
bounds the lower limit from below.

Indeed realize the laws on their own meshes and take a diagonal
with spin data converging to the limiting law. For the upper
bound choose each mesh fine enough that the lattice value on
slightly enlarged patches is at least the closed value up to
vanishing error by \eqref{eq:bandlower}. Let the enlargements
tend to zero and use \eqref{eq:bandupper} on the diagonal.
For the lower bound choose lattice values on the patches
themselves at most the closed values up to vanishing error
by \eqref{eq:bandupper}. Apply \eqref{eq:bandlower} inside.

\subsection{Four choices of the edge}

Here a disk is a closed topological disk with a spacetime
boundary. Start with a straight slit in a reference frame.
Its projection can bend in a second frame. The data $Q$ for
Theorem~\ref{thm:fixedgap} consist of four edges indexed by
$i,j\in\{0,1\}$. We also admit the local variants of
Lemma~\ref{lem:tailH}.

\begin{enumerate}
\item In the reference projection each edge is a radial graph
about zero with fixed positive lower and upper radii and a
fixed Lipschitz bound. Each has a time extension of small
absolute height and Lipschitz constant. Smallness here and
below can depend on the spatial bounds.

\item In a strip about $x=0$ the four disks coincide between
two straight edges with affine times. The two crossings with
$x=0$ are transverse. To the left the edge depends only on $i$,
to the right only on $j$, with both changes clear of the strip.
Our slit joins the crossings.

\item A \emph{presentation} specifies the frame, the extensions
of the four times and the separated windows $U,V$ of
\sect{sec:graphends}. Changes of the spatial region and of the
time function are confined to the respective windows, the latter
with positive margins. The extensions have common bounded support
after continuation and are affine in fixed squares about the ends.
The projected slit, with the auxiliary times below, stays a positive
distance from both windows and separates them.
\end{enumerate}
Compare presentations in the same units. Allow spatial rigid
motions, time shifts and sufficiently small boosts. Scaling $Q$
by $l$ at fixed law is equivalent to replacing $\mathbb P$ by
$\mathbb P_l$ at fixed $Q$, as in \eqref{eq:fixedunits}.
The windows and extensions can be chosen again subject to the
same bounds. We compare
presentations sharing a slit. We can also change the chord
in any one presentation whenever the same requirements hold.

\paragraph{Placement.}
Use the two translations, step origin and uniform rotation
of \sect{sec:affineplane}. At each end use a fixed slope in
lattice coordinates independent of the edge orientation, or
use the joint density hypothesis there. The auxiliary choices
are measurable and independent of the length parameter.
One option is a small boost with bounded density in its two
rapidity coordinates, followed by uniform spatial rotation.
Transport the assigned affine planes with the edges. At zero
slope and rapidity the derivative of the slope in the tangent
and normal frame with respect to rapidity is the identity in
the original local coordinates. Indeed the boost adds the
rapidity vector to the slope to first order and the spatial
tangent is unchanged to that order. For small slopes and
rapidities the derivative differs from the identity by less
than $1/2$ in norm. Integration on segments gives injectivity
on the small ball, and the inverse Jacobian is uniformly bounded.
A horizontal end already works with spatial rotation alone.

\paragraph{Outward order.}
At each fixed value of the other index, require the disk for
choice $0$ to lie in the disk for choice $1$ in projection.
For every point on the first boundary and every point on the
second, the time difference in absolute value must be at most
the spatial distance. This includes their common portions.
When both changes are ordered in this sense,
Theorem~\ref{thm:fixedgap} gives, for almost every radius $u$,
\begin{equation}
 4H_{\mathbb P}(u;Q)\ge
 \int_\R\left|\laa{L\Omega,
   (U_{01}(t)U_{11}(-t)-U_{00}(t)U_{10}(-t))M\Omega}
                           \right|^2 d\nu(t).
 \label{eq:exactgapforms}
\end{equation}
Here $\mathfrak A_{ij}$ is the algebra of the full closed patch
at scale $u$, $U_{ij}$ its vacuum modular group, and $\nu$ the
measure in Theorem~\ref{thm:gapforms}. The tests may be any
contractions $L\in\mathfrak A_{00}$, $M\in\mathfrak A_{11}'$.
We will use just two small balls, one in the common interior,
one far outside. We always take the mixed difference of lattice
entropies before taking a limit.

\subsection{A common slit in two presentations}

We need the same spacetime lift for two independent placements
and a horizontal portion near each end in \emph{each} frame.
Start by interpolating the end times affinely in $y$. Near
each end add a small multiple of $x$ to match the straight
edge times. The coefficient is small by transversality.
Taper the corrections to zero over a fixed distance by linear
interpolation on triangles.

At distances $s,2s$ in from each end place disjoint squares
of half-width $R=cs$ in the strict interior. Use centred
coordinates $z$ with first axis along the slit. In each square
the desired plane passes through the lifted centre, horizontal
in the first frame at distance $s$ and in the second at $2s$.
Write $\ell(z)$ for its height minus the original affine lift,
a linear function with small slope. Add $\ell(C_R(z))$, where
\begin{equation}\label{eq:slitclip}
 d(z)=(R-\|z\|_\infty)_+,\qquad
 (C_R(z))_j=\max\{-d(z),\min(z_j,d(z))\}.
\end{equation}
The map $C_R$ is $1$-Lipschitz in the maximum norm, equals
$z$ on the middle half and vanishes outside the square. Thus
the lift $a_s$ changes by $O(s)$ with a fixed factor in the
slope bound. On the slit it remains locally affine except
at the old breaks and $z_1=\pm R/2,\pm R$.

For $h$ sufficiently small at fixed $s$ remove $|x|<h$.
Write $G_i^s(h),H_j^s(h)$ for the closed graph pieces on the
two sides, with the prescribed times on the outer edges and
$a_s$ near the slit, including on $x=\pm h$. Put
\begin{equation}\label{eq:exactgapZ}
 Z_{\mathbb P}^s(h)=\sum_{i,j}(-1)^{i+j}
      \mathcal I_{\mathbb P}(G_i^s(h):H_j^s(h)).
\end{equation}
By Lemma~\ref{lem:edgeorder} only boundary values matter.
Transport all boundaries, including both sides of the slit.
Covariance gives the same sum in both frames. Projection after
a small boost is bi-Lipschitz on the graph, so the transported
width is comparable to $h$.

\paragraph{Joining the time graphs.}
Interpolate the transported $a_s$ with the original $f$ in
each frame. In spatial coordinates pulled back by projection
on the graph of $a_s$, take
\[
   w(y)=c'\min\{w_0,s+\dist(y,\{y_-,y_+\})\}
\]
between the end heights $y_-,y_+$. Use $a_s$ on $|x|\le w(y)$,
$f$ on $|x|\ge2w(y)$ and a cutoff of slope at most $C/w(y)$
between them. Beyond the ends keep the end width and taper
the change to zero over distance $Cs$.

Choose $c',w_0$ small. Transversality and clearance keep the
transition strictly inside $D$ off the end disks of radius $Cs$.
Agreement at the nearer end bounds the time difference by
$Cw(y)$ times the slope bound, with $C$ depending on these
choices. Thus small enough initial slopes and rapidities give
$f\to g$ as in \sect{sec:graphends}, common to all four choices.
Take the plateau squares inside the region of agreement.

\subsection{The four measurements in a common graph}

Enlarge $U,V$ to whole cells with the support margins.
Use the common graph $f$ with separate changes in the two
windows. Up to negligible errors the observations are
$A_i D B_j$ there. By \eqref{eq:unitstep} with one step origin,
the first relative unitary localizes in $U$, conjugating the
selected sites into a factor $A_i$. Likewise obtain $B_j$ in $V$.
Local agreement at each site and averaging as in \sect{sec:graphstrip}
show that the product implements the joint change up to phase
and negligible error. The same factors work on $g$ and the
slit pieces since these further changes are clear of both windows.

Put $H^\circ=S^\circ_{10}+S^\circ_{01}-S^\circ_{00}-S^\circ_{11}$.
The cut subtractions cancel up to $o(1)$ by \eqref{eq:hexlocal}.
Write $R_{ij}=A_i' B_j'$ for the complementary factors in $P$.
With bars denoting bump means, purity gives
\begin{align*}
 H^\circ
   &=-\sum_{i,j}(-1)^{i+j}\overline{S_f(R_{ij} X)}+o(1),\\
 Z:=\sum_{i,j}(-1)^{i+j}\overline{I_g(K A_i:L B_j)}
   &=-\sum_{i,j}(-1)^{i+j}\overline{S_g(R_{ij} X W_h)}.
\end{align*}
In the second line the single-index entropies cancel.
The states agree on $P$ up to negligible error. To compare
$S_f(R_{ij})$ and $S_g(R_{ij})$ when $V$ is an exterior, note
that $R_{ij}$ or its complement has log dimension $O(N^2)$.
Indeed the choice on $V$ selects a bounded or cofinite set
before the localized change of basis. For a cofinite choice use
purity after the unitary correction fixing $P$.
Thus $Z-H^\circ=\sum_{i,j}(-1)^{i+j}\overline{d(R_{ij})}+o(1)$.
There are two plus and two minus signs, so \eqref{eq:graphinterval} gives
\begin{equation}\label{eq:graphends}
             |Z-H^\circ|\le 2\,\overline{\Delta_E+e(Y)}+o(1).
\end{equation}
This uses no inclusion between the choices inside either window.

Undo the two localized unitaries in each summand. This gives
the information of the two actual slitted site sets on a
single graph for that pair, at another negligible cost by
\eqref{eq:graphcontinuity}. Thus Theorem~\ref{thm:timebands}
applies term by term. We bound the error in \sect{sec:gaplimit}.

\subsection{Order at positive width and recovery at zero width}

For ordered edges, \eqref{eq:chordorder} holds on the
original boundaries. Against a point of the common slit
boundary use the other patch's extension, which agrees there.
Thus $G_0^s\preccurlyeq G_1^s$ and $H_0^s\preccurlyeq H_1^s$
by Lemma~\ref{lem:edgeorder}. Hence \eqref{eq:exactgapZ} is
nonnegative by \eqref{eq:graphsuper}, and
Theorem~\ref{thm:gapforms} applies.

For later use, compare dilations about the spatial centre at time
zero. Write $r,t$ for the radius and time on the edge, and suppose
$\|t\|_{\rm Lip}\le\epsilon$ including the supremum. For $u<v$
on a compact positive interval, edge points $x=u r(n)n$ and
$y=v r(m)m$ satisfy
\begin{equation}\label{eq:edgemargin}
 |y-x|\ge c(v-u+|n-m|),\qquad
 |vt(m)-ut(n)|\le C\epsilon |y-x|.
\end{equation}
Both $x\mapsto x/|x|$ and $x\mapsto |x|/r(x/|x|)$ are
Lipschitz on the fixed annulus. For small $\epsilon$,
Lemma~\ref{lem:edgeorder} gives a spacelike margin $c'(v-u)$
to the larger exterior.
This persists if each edge varies in position and time by
$o(v-u)$ at each angle uniformly, with the same slope bounds.

\begin{lemma}[Recovery off a slit]\label{lem:slitjoin}
Fix a full disk as above with the same boundary times, dilated
by $u$. On the disk choose a fixed lift $f$ affine locally
along the interior of a simple polygonal slit except at finitely
many points. Off a countable set of radii the compact subpatches
of the graph over the interior missing the slit generate the
full closed algebra $\mathfrak A$.

In particular let $\mathfrak C_n$ be the closed patch algebras
with a tube about the slit removed, of width tending to zero.
Allow the lifts to vary with the same outer edge and to converge
uniformly to $f$ with the common slope bound. At those same
radii their modular groups converge strongly at every real
parameter to the modular group of $\mathfrak A$. Every contraction
of $\mathfrak A$ can be approximated strongly with adjoint by
contractions of $\mathfrak C_n$.
\end{lemma}

\begin{proof}
Call the join in the first assertion $\mathfrak D$. We first
show that it contains the algebra of a small spacetime
neighbourhood of each point of the graph over the interior.
Off the slit this is Lemma~\ref{lem:graphembed}. Along an
open affine piece take a small ball in its plane. Compact
subpatches of this ball missing the slit are in the join,
by the same lemma and plane covariance. Use
\eqref{eq:planetorn} to recover a smaller ball, then the
shadow inclusion of Theorem~\ref{thm:planeflight} to get
a neighbourhood.

At an exceptional point $z$ in spatial coordinates, take
the horizontal plane at $f(z)$. For $y\ne z$ on this plane
its shadow on the graph consists of $x$ satisfying
\[
        |x-y|\le |f(x)-f(z)|,\qquad
        |x-z|\le |y-z|/(1-\operatorname{Lip} f).
\]
It misses $z$ and, for $y$ close enough, all other exceptional
points. For a compact part of this punctured ball the shadow
thus has a slightly larger compact neighbourhood in the
interior already covered by the preceding argument. Use
plane additivity on horizontal generators in this cover and
Lemma~\ref{lem:graphembed} to recover the compact part. Now
remove the single point by \eqref{eq:planetorn}, and use
the shadow inclusion once more.

By \eqref{eq:edgemargin} each smaller dilate lies strictly
inside a small spatial contraction on the current graph. Compactness and plane additivity give
a tube about that contraction in $\mathfrak D$. Hence all
smaller dilates have algebra in $\mathfrak D$ by
Lemma~\ref{lem:graphembed}. Their algebras generate
$\mathfrak A$ except at countably many radii by
\sect{sec:graphmodular}.

By independence of the full extension $\mathfrak C_n\subset
\mathfrak A$, giving the commutant inclusion. By strict margins
every finite union of compact interior patches off the slit
has algebra in $\mathfrak C_n$ eventually. Bounded strong
approximation with adjoints in the join and
Lemma~\ref{lem:modularconvergence} now give both conclusions.
\end{proof}

%% file: 27-fixed.tex
\chapter{The mixed difference at fixed geometry}\label{ch:fixed}
\begin{chapterguide}
Take a spin limit at fixed cell resolution, then send the number of cells
to infinity. The quantitative step in Theorem~\ref{thm:fixedgap} is the
balance between \eqref{eq:fixedremove} and \eqref{eq:fixedwidth}. The
result concerns a single law on a fixed interval of radii.
\par\smallskip
\road{sec:straighttails}{Local changes on a disk}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:fixedgap}{Mixed information on a fixed interval of radii}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:slitpower}{A power estimate for an isolated polygonal slit}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:gaplimit}{The two errors and the limit of the four measurements}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:oppositeframes}{One exterior closure}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:fixedband}{The continuum cost of a straight band}.
\end{chapterguide}

\section{Local changes on a disk}
\label{sec:straighttails}

A closure is the rest of the boundary of
the disk after an arc has been prescribed.
If $A_0\to A_1$ is a change of that arc and $D,E$ are two
possible closures, the sign convention is
\begin{equation}\label{eq:tailH}
 H(A_0,A_1;D,E)
  =\big[S(A_1D)-S(A_0D)\big]-\big[S(A_1E)-S(A_0E)\big].
\end{equation}
We will use this notation also for the limiting cost.
We shall prove nonnegativity in the limit when both changes
are ordered outwards. The four cuts have common straight intervals in the gaps.

\begin{lemma}[Local geometry]\label{lem:tailH}
Consider the four disks of \eqref{eq:tailH} in the presentations
of \sect{sec:exactgap}, with the following allowances.
\begin{enumerate}
\item Each disk separately is a radial graph about an interior
point in space, between fixed positive radii with bounded Lipschitz
constant. The boundary times have small Lipschitz constant and small
absolute value in the corresponding units after a common time
translation on that disk. In particular we allow near circles and
rectangles of bounded aspect ratio with a small Lipschitz change
near the middle of one side.
\item The changes are in two disjoint windows with positive
clearance. There is a common simple polygonal slit inside, separating
the windows, transverse at the common straight ends and clear of
the windows. It has a common small-slope lift, piecewise affine, with
room for the plateaux of \sect{sec:graphends}. The same
requirements apply in each frame compared. The changes of the
extensions of the boundary times can be supported with margins
in the respective windows.
\end{enumerate}
For every sufficiently small $s>0$ the slit admits a common
lift and joined graphs as in \sect{sec:exactgap}. The lift has
a horizontal square of side comparable with $s$ in the first
frame at distance $s$ from each end, and one in the second
frame at distance $2s$, measured along the reference slit.
The new Lipschitz bounds are at most a fixed multiple of the
initial slope and rapidity bounds.

Remove a tube of width $h$ about the extended slit and dilate
by $u\in J\Subset(0,\infty)$. For each disk, using its own
centre and time origin, the displacement
$(u,h)\mapsto(u+\tau,h-a\tau)$ with fixed sufficiently large
$a$ puts both old pieces strictly inside the new ones with
spacelike margin at least $c\tau$. Here $0<a\tau<h$ and
$h$ is sufficiently small at fixed $s$.

In particular a nearly straight chart with a free inner strip
of depth comparable with the span and short common straight
intervals beyond the change admits a slit going in at both
ends and across under the change. The second window may cover
the rest of the boundary.
\end{lemma}

\begin{proof}
We give the modifications to the slit proof, since the two closures
can have very different sizes. Extend the slit slightly through
the two straight intervals. Use its distance tube of width $h$
in the reference projection. In the local chart one may take the
two initial segments normal to the unperturbed line. The middle
can be a parallel segment at depth a small fixed fraction of
the span. On the slit interpolate the end values linearly with
corrections in end triangles to agree with the prescribed affine
planes. One may start with this common interpolation in the
interior. For comparison with a second frame use the two small
plateaux at distances $s,2s$ as in Section~\ref{sec:exactgap}.
The cost in Lipschitz constant is bounded by a fixed multiple of
the initial small bound. Along the middle use a common extension
on a narrow strip. Interpolation off the strip can use width
proportional to distance from the ends capped at a constant, or
one can extend all the prescribed data at once. For
$L$-Lipschitz values $f$ on $A$ use
$\inf_{y\in A}(f(y)+L|x-y|)$. In the local chart take the windows
as narrow tubes of the two varying arcs, tapering towards the fixed
ends. The heights relative to common data are bounded by the slope
bound times distance to the fixed ends. This allows fixed factors
in the slope bound also when the common straight intervals are
short. The constants for slit removal may depend on their length.

Here is more detail on the slope allowance. Use a local chart
of span $l$ in which all the near arcs are graphs of small
spatial slope, with the remaining portions at distance at least
a fixed multiple of $l$ from the slit. Take the end legs inwards
and the middle at depth $c l$, for fixed small $c$. The spatial
height oscillation over the chart can be taken less than $cl/4$
by reducing the slope allowance. A point on the middle is at
distance at least $c' l$ from every boundary. For a point on an
end leg at depth $v$ this distance is at least $c' v$. Comparing
times via a nearer end thus costs a fixed factor in slope, even
when the common straight intervals are short. Take the windows
to include the regions between the respective alternatives and
narrow collars of the arcs. Where a window approaches an end,
its thickness relative to the boundary can be made at most a
small multiple of distance from that end. The positions and
times of the alternative boundaries already differ by at most
this order, by the graph bounds. Thus the same distance estimates
hold against the windows. Common data in the intervening strip
can be extended separately into the windows. To switch on the
transported slit interpolation use a width proportional to
$\min(l,s+v)$ with $v$ the distance to the nearer end. The
time difference on this strip is at most a fixed multiple of
its width times the slope bound, by agreement at the end.
The initial affine squares at the ends are fixed before
decreasing $s$. They can be small in units of $l$. The switch
outside disks of size $O(s)$ lies in the strict interior, as
required in \sect{sec:graphends}. The separately chosen
affine squares need no uniform lower size bound in units of $l$.

For the positive-width comparison each disk can use its own
radial centre and time origin. The explicit inequalities
\eqref{eq:widthsides} in \sect{sec:gaplimit} give the required
linear clearance, also at the bends of the polygonal slit.
\end{proof}
\paragraph{Matching the lattice entropies.}
In a comparison of individual cell entropies at fixed geometry
use the following convention for polygonal changes. Assign to a directed segment a plane of
small slope through it, using the same plane direction on parallel
translates. Make the assignments \emph{before} the random boost,
then transport them. We can use the plane of least slope in the
initial coordinates. Choosing that plane anew after a random boost
could lose an entire slope variable in the local estimate of
Section~\ref{sec:affineplane}. Use the transported plane in tapered
neighbourhoods of the open segment. At a vertex with the two
directions nearly parallel in
order of traversal, prescribe also the extension in a small disk
by the homogeneous extension between the two infinite tapered
sectors. For instance average the infimum and supremum extensions
with a common allowed Lipschitz constant. This last interpolation
can be made in the final frame. The prescriptions commute with translations,
positive dilations and central spacetime inversion with path reversal,
using transported assignments. The two tapered sectors may
be chosen with disjoint angular closures about the two
outward rays. Points on different sectors then have distance
at least a fixed multiple of the sum of their distances to
the vertex. The prescribed time difference is at most a
small multiple of this sum, so the extension has small
slope. Straight subdivisions with
identical assignments use that plane throughout. For a finite list
take the disks sufficiently small. One may always use a thinner
common neighbourhood of agreement. Two extensions agreeing in
such a neighbourhood of the entire cut have entropy difference
$o(1)$ as $N\to\infty$. Change first the interior and then the
exterior. By \eqref{eq:unitstep} the two relative unitaries localize
on their own sides up to exponentially small errors by the fixed
margin. Use the entropy bound on the bounded side. This specifies
the order-one convention at a vertex. An $O(1)$ error there would
be insufficient. Mixed differences may use the same conventions by
taking common extensions in the separating collars.

In particular when cancelling a finite list of single brackets
one can first mark every straight end used by any slit. Choose
the vertex disks small enough to miss fixed subintervals of all
these ends, and the end squares small enough to lie in the
assigned strips on those subintervals. Use the same aperture
and interpolation on all translated copies of a vertex. The
data near a vertex then depend on its incident directions and
assignments alone. Radii of agreement can be reduced throughout
the finite list. Where two configurations coincide along an
open straight interval use the common plane there. In comparing
at different scales one can transport the disks by the dilation,
since changing their radii at fixed prescription retains a
smaller disk of agreement. These choices are at fixed geometry
before taking the lattice limit. They allow the common windows
in the mixed differences without changing any single bracket
by more than $o(1)$. Only \emph{after} passing to the mixed
differences can one invoke frame invariance and choose new
admissible assignments.

\section{Mixed information on a fixed interval of radii}
\label{sec:fixedgap}

We keep a single spin limit $\mathbb P$, even one seen
only on an exceptional sequence. Comparing two cellular
resolutions gives a summable error and retains the sign
and the modular inequality.

Use a quadruple $Q$ of the edges specified in \sect{sec:exactgap},
including the separated windows, the permitted placements and
the fixed margins there. Multiply the spacetime geometry by $u$
in a compact interval $J\subset(0,\infty)$. Allow also
the polygonal slits of Lemma~\ref{lem:tailH}. We apply this
to two angular gaps in \sect{sec:broken}.
Write
\[
 H_{N,r}^\circ(u;Q)=S_{10}^\circ+S_{01}^\circ
                                  -S_{00}^\circ-S_{11}^\circ
\]
at length $uN$ in lattice steps, with cell size $W=N/r\ge1$,
thus at length $ur$ in cells. Use the two translations and
the common step and orientation variables of
Section~\ref{sec:cellbands}. The bump mean is in $S^\circ$.
Additional placements are independent of $u$. We specify a
fixed family of end charts and the smallness bounds needed
for their comparisons. The measure in $u$ below is ordinary
Lebesgue measure.

\begin{theorem}\label{thm:fixedgap}
For each $\mathbb P\in\mathcal K$ there is a
function $H_{\mathbb P}(u;Q)$ in $L^1_{\rm loc}((0,\infty))$
such that, along every sequence $N\to\infty$ with $X_N\to\mathbb P$,
\begin{equation}
 \limsup_{N\to\infty}\int_J
        \mathbf E\big|H_{N,r}^\circ(u;Q)-H_{\mathbb P}(u;Q)\big|
                                \dd u\ \le C_J r^{-\epsilon}
 \label{eq:fixedgap}
\end{equation}
for all sufficiently large $r$. One may take
$\epsilon=\lambda/(2+7\lambda)$ with $\lambda$ from Theorem~\ref{thm:tapered}.
The constants and the threshold on $r$ are uniform at fixed
radial, slope and support bounds, window clearances, placement
density bounds and end charts. For the slit fix bounds on
the number of pieces, lengths, angles, transversality and
separation of nonincident pieces, with positive lower margins
where needed. The changing arcs may flatten within these bounds.
The function is independent up to null sets of the presentations
in the same units as in \sect{sec:exactgap}. It is continuous
in $L^1(J)$ in the law and for uniformly converging edges with
converging slit data and these fixed margins. Further,
\begin{equation}
 H_{\mathbb P_l}(u;Q)=H_{\mathbb P}(lu;Q)=H_{\mathbb P}(u;lQ)
                                      \quad(l>0)
 \label{eq:fixedunits}
\end{equation}
as $L^1_{\rm loc}$ identities. It is additive under finite
subdivision in either change with fixed separating margins.
For ordered edges it is nonnegative and obeys the modular
lower bound \eqref{eq:exactgapforms} on the full patches for
almost every $u$.

In particular the limit in \eqref{eq:fixedgap} requires no
stationarity and the width of $J$ need not tend to infinity.
The estimate is in the resolution $r$ after passage to the spin
limit. It gives no prescribed rate in $N$.
\end{theorem}

\section{A power estimate for an isolated polygonal slit}
\label{sec:slitpower}

We must send the end modifications and the slit width
to zero together. We prove a power bound for continuum
information. No rate of convergence of the spin laws or
of their time evolutions will be used.

Use Theorem~\ref{thm:tapered} in units of $N$ lattice
steps. For a unit segment $J$ put $d(x)$ equal to the
distance to its nearer end. If $A$ lies within $C h$ of
$J$ and $\dist(x,B)\ge c\max(b,d(x))$ at $x\in A$, the
example after that theorem gives
\begin{equation}\label{eq:twotipthin}
                 I(A:B)\le C(h/b)^\lambda
             \qquad (N^{-1}\le h\le c' b,\quad b<1/10).
\end{equation}
The constants allow fixed changes of units and norms,
as well as arbitrary further plane pins.

\subsection{Opening a part of a segment}

We record the version of the physical spin measurement argument
needed below. Distances in this paragraph are in units of the
length of the part being opened. Use a graph of
\eqref{eq:affineup} which is constant within distance $10b$
of a unit segment $J$. It has the same sufficiently small
absolute slope bound as before. Let $W$ be sites in its $C h$
tube between the two perpendicular end cuts. The other systems
are $A,K$ on this same graph. They are disjoint from each
other and from $W$. Assume that for a fixed $c>0$,
\begin{equation}
  \dist(x,A)\ge c d(x)-C h,\qquad
  \dist(x,K)\ge c\max(b,d(x))\qquad (x\in W).
 \label{eq:cutpowergeometry}
\end{equation}
Let $A^+$ include $A$ and both disks of radius $b$ about the
ends, disjoint from $K$. Use bounded sets or at most one
closed exterior, allowing the radii of the bounding boxes to
depend on the geometry held fixed as the mesh tends to zero.

\begin{lemma}\label{lem:cutpower}
With sufficiently small $h/b$, uniformly for all matrix
factors $R_0$ in $K$,
\begin{equation}
          I_g(R_0:A W)\le I_g(R_0:A^+)+ C(h/b)^\lambda+o(1),
 \label{eq:cutpower}
\end{equation}
with the same $\lambda$ as in \eqref{eq:twotipthin}. The last term
tends to zero at fixed geometry and fixed $b,h$ as the number
of lattice steps per unit tends to infinity.
\end{lemma}

\begin{proof}
Use the finite pure boxes and recenter at the step time of
the plateau. Make the action exactly trivial within distance
$5b$ of $J$ by the correction of Section~\ref{sec:graphstrip},
using \eqref{eq:unitstep}. As in Proposition~\ref{prop:planeerase}, split $W=B T$
at distance $\delta b$ from $A$, with ties in $T$. Take $\delta$
small and fixed. By \eqref{eq:cutpowergeometry}, $B$ and its
$2\delta b$ neighbourhood lie inside the two end disks. Measure
the spins within $\delta b$ of $B$ outside $A W$. These sites
are in $A^+$. Thus \eqref{eq:stripincrement} applies with $S=A W$
and $Y=A^+\setminus W$, discarding the rest of $A^+$.

Fix an outcome. The unmeasured system $Z$ outside $A W$ has
clearance $\delta b$ from $B$. Bound $\eta_1$ of \eqref{eq:striptwo}
by $C(h/b)^\lambda$ using the fixed-gap part of
Theorem~\ref{thm:tapered} at scale $b$ in each end disk against
everything outside the clearance. The corrected plateau contains
the entire clearance neighbourhood. When splitting the two ends
keep the first in the remote system for the estimate at the second.
For $\eta_2$, at each $x\in T$ the gap to $A K$ is at least
$c_1\max(b,d(x))$ by the threshold and \eqref{eq:cutpowergeometry}.

This last gap holds with a smaller constant also for the
support comparison on the physical plane. Indeed at $z$ in
a sufficiently small multiple of that gap about $x$ the
difference of graph time from the recentering time, in
length units, is at most
$\operatorname{Lip}(g)(|z-x|+C h)$ plus one lattice step.
The inverse in \eqref{eq:unitstep} therefore misses $A K$
on these sites up to negligible error. Here and below, in a
smaller ball about $x$ one uses the gap at $x$ itself. Take
the union of all these smaller balls. It is bounded. The
averaging and correction of Section~\ref{sec:graphstrip} puts
$A K$ in the physical sites off that union to the same accuracy.
For precision, on the part of the exactly corrected plateau
belonging to $A K$ keep its physical factors. On the rest
of the tensor product use the correction for the remaining
factor of $A K$, testing against the sites of the union off
the plateau. Thus the further unitary correction fixes the
plateau, including all the measured sites and $W$. Its norm
error is uniform on the pinned vectors. The information
continuity estimate uses only bounded systems or their bounded
complements by purity, including after the pins. Consequently
$\eta_2=I(T:A K)$ has the bound of \eqref{eq:twotipthin} up to
negligible error, with the same pins as for $\eta_1$.
By \eqref{eq:stripchannel}, $\eta_1+\eta_2$ suffices for every
$R_0$. This gives \eqref{eq:cutpower}. Pass to the plane by
complements as in \sect{sec:graphstrip}.
\end{proof}

\subsection{Changing frame between removals}

Let $\Gamma_f$ be a small-slope graph as in
Theorem~\ref{thm:timebands}. On it take a polygonal arc with
spatial projection $J$ in a bounded box. Use the following
uniform hypotheses at $0<s<s_0$.
\begin{enumerate}
\item There are at most $m$ spacetime segments. Their spatial
lengths are at least $c s$, and distances between points of
$J$ are at least $c$ times the arclength between them.
\item A compact set or closed exterior $L$ satisfies
\begin{equation}
       \dist(x,L)\ge c\min(1,s+d_*(x))\qquad(x\in J),
 \label{eq:polymergap}
\end{equation}
where $d_*$ is distance along $J$ to the nearer of its
two ends.
\end{enumerate}
Put $\nu=2\lambda/p_-$. For $0<\eta\le s$ set
$\delta_*=s\eta^\nu$. Take $W$ in the $h$-tube
of $J$ together with disks of radius $\delta_*$ about its vertices,
including the two ends. We balance the cost of a strip
$(h/\delta_*)^\lambda$ in \eqref{eq:twotipthin} with the cost
$(\delta_*/s)^{p_-/2}$ of a disk in \eqref{eq:arcclear}.

\begin{theorem}\label{thm:graphthinpower}
For sufficiently small $s_0$ and $0<h\le \eta\delta_*$,
uniformly in the limiting spin law,
\begin{equation}
       \mathcal I_{\mathbb P}(\Gamma_f W:\Gamma_f L)
                                  \le C\eta^\lambda .
 \label{eq:graphthinpower}
\end{equation}
Here $W$ may be taken closed. The lattice upper limit at each
fixed geometry, including vanishing extra margins, obeys the
same bound.
\end{theorem}

\begin{proof}
We detail the two kinds of comparison used in the proof.
On a graph of slope at most $v<1$, any point $(t,x)$ with
$|t-f(x)|<(1-v)r$ is strictly inside the graph on the disk of
radius $r$ about $x$ in the sense of $\ll$. This follows by
subtracting $v|x-y|$ from the distance to an exterior point.
Thus on changing a graph by at most $a$ one can compare the
closed information with that on the new graph by enlarging
the affected patches by $C a$, using Lemma~\ref{lem:graphembed}.
One may use local bounds on the time difference separately
at each point. In particular the rest of a patch where times
are unchanged needs only an arbitrarily small positive buffer.

It suffices to prove the estimate for compact $L$, uniformly
in its extent. Indeed \eqref{eq:graphtruncate} then gives the
exterior case. Take the spatial enlargement smaller than $h$.
This at most doubles the tube width and vertex radii, and leaves
\eqref{eq:polymergap} with a smaller fixed constant. We allow
these factors in what follows. Thus every change of frame below
is the compact comparison of \sect{sec:graphinformation}.
In a new frame extend the graph off the transported patches
and their buffers with a cutoff far out. The size of the
support need only be fixed during each mesh limit.

By inclusion we may take $h=\eta\delta_*$.
Open the segments one at a time, leaving a
length $D\delta_*$ at each end of each segment, with $D$ a
sufficiently large fixed constant. Measure these lengths in
the original spatial chart. At a step move to a frame in which
the segment has constant time. A boost in its spatial direction
of speed equal to its signed time slope suffices. The spatial
maps on the graph are bi-Lipschitz with uniform bounds in both
directions, and the time slope is still sufficiently small,
by taking the original bound small. Return to the original
chart after each step. In particular no accumulation of
rapidities is needed.

Write $J_0$ for the part to be opened in this frame,
$\ell$ for its length, and $\rho=a\delta_*$ with $a>0$ small
and fixed. Interpolate the graph to the segment time within
$10\rho$ of $J_0$, returning to the old graph by $20\rho$.
Use a linear cutoff in the distance to $J_0$. The extra
Lipschitz cost is at most a fixed multiple of the slope
bound, since the change at a point is bounded by the old
slope times its distance from the full segment there.
This neighbourhood misses the vertex disks and the other
segments by the arclength comparison. The same is true
of the small disks near earlier end cuts, by choosing $D$
large and then $a$ small. It misses $L$ with a margin by
\eqref{eq:polymergap}.

By the strict comparison just proved we may take an enlarged
tube of width $C h$ on the new graph near $J_0$, with the
rest of the arc system enlarged by at most $C h$ as well.
In fact the original thin sites in the transition at either
end are still within $C h$ of the full constant-time segment
and the change there is only $O(h)$. Use positive buffers also
in the unchanged parts. The remote set may be enlarged by
$O(h)$. Apply the lower comparison of
Theorem~\ref{thm:timebands} on these enlarged sets, using a
further small buffer within the same allowances.

In the lattice estimate take $K$ the remote system and $A$
all the retained parts of the arc system outside the thin
portion between the two perpendicular cuts. Enlarge the latter
portion to a rectangular strip if necessary, assigning any
overlap to the strip. The two inequalities
\eqref{eq:cutpowergeometry} hold for that strip with lengths
in units of $\ell$ and $b=\rho/\ell$. For the first one, a
point on $J_0$ has arclength distance at least its distance
to the nearer cut from the unremoved parts beyond the cuts.
The portions in vertex disks and earlier cut disks retain
this lower bound up to a common factor by the choice of
$D,a$. For the second use \eqref{eq:polymergap}, since the
distance to the nearer cut is at most a fixed multiple of
the distance along the whole arc to its nearer end.
The changes of order $h$ are absorbed for $h$ sufficiently
small. We have $c' s\le\ell\le C$.

Apply Lemma~\ref{lem:cutpower} and then the upper comparison
of Theorem~\ref{thm:timebands}. This removes the portion at cost at most
\[
                   C(h/\rho)^\lambda
                      \le C'\eta^\lambda ,
\]
since $h=\eta\delta_*$ and $\rho=a\delta_*$.
On returning to the old graph, only the neighbourhoods
of the two cuts require $O(\rho)$ additions, since the part
on which the large time change could matter has been removed.
Indeed outside the new cut disks only the thin portions
past the cuts can meet the interpolation, with time change
$O(h)$ there. Apply the strict comparison once more.
Consequently the outstanding system fits in the remaining
thin tubes, with a fixed factor increase of width, the
original vertex disks with $O(h)$ buffers, and the disks
of radii $C\rho$ about the cuts. The constants may include
all the boundedly many width increases. At each step these
are comparisons of continuum informations. All shape
parameters are fixed for the intervening mesh limit.
This permits use of a fresh frame and mesh at the next step.

Finally only disks of radius $C'\delta_*$ about the vertices
remain. Different such disks and the remote system have gaps
at least $c' s$. By the chain inequality \eqref{eq:bandchain}
one can test each disk against all the others and the remote
system together. At the time of its centre, the plane shadow
of that disk has radius at most $C''\delta_*$ and the other
shadows have a gap at least $c''s$, by the slope bound.
For the shadow comparison one can use
Theorem~\ref{thm:planeflight} on the compact generating
patches, allowing a small positive enlargement. By the plane
lower comparison and the large-gap part of \eqref{eq:arcclear}
the cost is $C(\delta_*/s)^{p_-/2}=C\eta^\lambda$ per disk.
This proves \eqref{eq:graphthinpower}. The lattice assertion
is the upper comparison of Theorem~\ref{thm:timebands} on the original graph.
\end{proof}

\section{The two errors and the limit of the four measurements}
\label{sec:gaplimit}

\subsection{Simultaneously varying the end size and slit width}

Compare any two presentations in the same units with a common
reference slit, as in Section~\ref{sec:exactgap}. The presentation
parameters can be independent. Use the plateau construction
there at distances $s,2s$, and choose the affine subdivisions
on the slit with distances at least $c s$ between successive
breaks. In each initially affine end interval
\eqref{eq:slitclip} gives this spacing even if we keep all
four possible breaks per square. After the small boosts the spatial
distance along the slit is comparable in both directions to
its chord distance. For a simple polygonal slit this holds
in the original chart by the fixed angles and separation
from nonincident segments. Use a lift piecewise affine in
neighbourhoods of the segments, allowing finitely many
exceptional points as in Section~\ref{sec:exactgap}.

Take $r\le r'\le r^2$, with cell size $N/r'$ and use a slit
width $h\in[w,2w]$ in the undilated reference chart. We take
$0<\eta\le s$ and $r^{-1}\ll w\le c\eta\delta_*$ with $c$
sufficiently small. The tip disks will have radii of order
$\delta_*=s\eta^\nu$.
For a fixed $r$, send $N$ to infinity first. Write $Z^s_{N,r'}$
for the bump mean of the alternating sum of the four actual
slitted informations, in the order of \eqref{eq:exactgapZ}.
Let $Z_{\mathbb P}^s(u,h)$ be the continuum sum there on
the scaled slit pieces. It is the same in both presentations
for the chosen pair of parameters. We show
\begin{equation}
 \limsup_{N\to\infty}\int_J\mathbf E
          |H_{N,r'}^\circ(u;Q)-Z^s_{N,r'}(u,h)|\,\dd u
              \le C_J\big(s\log(2r)+\eta^\lambda\big).
 \label{eq:fixedremove}
\end{equation}
For this estimate alone no specific limiting law is needed.

Indeed the cost at the two original end disks, including the
comparison between the time graphs, is at most $C_J s\log(2r)$
in upper limit. Use the whole cell comparisons of
Lemma~\ref{thm:cellslit}. The initial half squares are fixed
before $s$ is chosen. Estimate $\Delta_E$ with the bands
of relative height $C s$ there.
Apply \eqref{eq:bandradius} and \eqref{eq:bandenvelope} at
radius $c_0 u r'$ in cells, where $c_0$ stays between fixed positive bounds.
Use the slope and orientation marginals of
\sect{sec:affineplane}. At fixed large $r'$ the local agreement
errors tend to zero since $W=N/r'\to\infty$. The cell uncertainty
in each half square is $O(1/r')$. This proves the stated cost
uniformly in $u\in J$ before integration.

It remains to choose $Y$ in \eqref{eq:slitexcess}.
Start with $I_g(R:X W_h)$ for any matrix factor $R$ in $P$.
In each of the two plateaux used by a presentation, open a
straight part of length comparable to $s$, with clearance
of this same order inside the constant-time neighbourhood.
The thin sites are within $Cw$ of the slit, including all cell
errors. Use the two tip disks of radius $c_2\delta_*$ per opened
part. The first inequality of \eqref{eq:cutpowergeometry}
follows from the separation along the slit, with $X$ of
Section~\ref{sec:graphends} at distance at least $c s$ from
that part and the additions $P$ at fixed positive distance.
Use the perpendicular cuts on the actual thin sites and
Lemma~\ref{lem:cutpower} at scale comparable to $s$,
with $K=P$ and $A$ the union of $X$ and the remaining
thin sites, including any tip disks already added. The two
comparisons hold with $R_0=R$ uniformly and cost at most
$C\eta^\lambda$ in upper limit, since the width allowance is
$C\eta^{1+\nu}$ and the tip radius is $c_3\eta^\nu$ in units
of the opened length. Take $Y$ to be the two initial pieces
with their disks, all within the original end disks, and $M$
to be the residual middle system with its disks. Then
\begin{align*}
 I_g(R:X W_h)&\le I_g(R:X Y M)+ C\eta^\lambda+o(1),\\
 e(Y)&\le I_g(M:X Y P)+ C\eta^\lambda+o(1).
\end{align*}
Indeed the difference on the right after subtracting
$I_g(R:X Y)$ is $I_g(M:R\mid X Y)\le I_g(M:X Y P)$ by
the chain rule.
The system $M$ is in a $Cw$ tube about the
middle polygonal arc with disks of radius $c_2\delta_*$ at its
two ends. It has clearance at least a fixed multiple of $s$
at each end from the respective initial piece and disk. Going
into the arc, its clearance from the other systems increases
at least as in \eqref{eq:polymergap}, by transversality near
the ends and the fixed interior margins farther in. Use
a slightly smaller constant there to allow the cell errors.
We can therefore bound its cost against the joint remaining
systems by Theorem~\ref{thm:graphthinpower}, taking $c$ and
$c_2$ small enough. In this application take
the whole closed exterior off the indicated clearance
neighbourhood. At fixed $s,w$ domination follows from
\eqref{eq:affinegap}. These estimates give
\eqref{eq:fixedremove} by \eqref{eq:graphends}, with
a single end cost $\Delta_E$ in the interval length.
The estimates allow the width mean used next.

\subsection{Averaging the uncertainty in the cell boundary}

We claim that along the specified sequence,
\begin{equation}
 \limsup_{N\to\infty}
 \int_J\frac1w\int_w^{2w}\mathbf E
          |Z^s_{N,r'}(u,h)-Z_{\mathbb P}^s(u,h)|
                   \dd h\,\dd u\le \frac{C_J}{r w^2}.
 \label{eq:fixedwidth}
\end{equation}
\paragraph{A bound for translates.}
Let $B$ be a fixed parameter box with one extra width interval
$[w,2w]$, $0<w\le1$. Suppose $0\le F\le M$ on the box and
the small translates below. For measurable, integrably dominated
$F_N$ suppose, for a fixed bounded vector $v$ and $\delta>0$,
\begin{equation}\label{eq:widthsqueeze}
 F(z-\delta v)\le\liminf_N F_N(z)
       \le\limsup_N F_N(z)\le F(z+\delta v),
 \qquad F(z-\delta v)\le F(z)\le F(z+\delta v).
\end{equation}
Then
\begin{equation}\label{eq:widthmean}
 \limsup_N\frac1w\int_B |F_N-F|\,\dd z
    \le\frac1w\int_B\big(F(z+\delta v)-F(z-\delta v)\big)\,\dd z
    \le C M\delta/w .
\end{equation}
The first step is reverse Fatou. In the second, cancel the overlap
of the two translates of $B$. The remaining volume is $O(\delta)$
by summing over faces. With no width variable drop both $1/w$
factors. Each pair of regions may use its own $v$.

\paragraph{Clearance at the boundary and slit.}
Apply this to one pair at $z=(u,h)$, with $F$ its continuum
information. Fix the frame and lift. Use $\iota=1$ for a disk
and, for later use in \sect{sec:oppositeframes}, $\iota=-1$
for its closed exterior. We move along
\[
             v=(\iota,-a),\qquad u'=u+\iota\tau,\quad h'=h-a\tau .
\]
Thus we expand the disk or shrink the hole, always narrowing
the slit. We claim that for fixed large $a$ each earlier piece
lies strictly inside the corresponding later one with spacelike
margin $c\tau$. Here $u,u'$ stay in a compact positive interval
and $w/2\le h,h'\le3w$.

Use the radial centre and time origin of the disk, translating
the whole pair together. Write $p(x)=|x|/r_0(x/|x|)$ for its
radial function, with $p(0)=0$. It is Lipschitz by the radial
bounds. Extend the slit at both ends, closing it to a simple
curve on the unused side of the boundary, inside the hole for
$\iota=-1$. By transversality the join can have fixed clearance.
Let $\sigma$ be signed distance to this curve. A segment between
opposite sides meets the curve, so $\sigma$ is $1$-Lipschitz.
At small widths the two parts are given by
\begin{equation}\label{eq:widthsides}
      \iota\big(u-p(x)\big)\ge0,\qquad \pm u\sigma(x/u)\ge uh .
\end{equation}
Signed distance $u\sigma(x/u)$ to the dilated curve is Lipschitz
in $u$ on the whole plane, with constant $C_0$ bounded by the
maximum radius of the curve. For equal signs compare corresponding
points of the curves. For opposite signs use an intermediate
dilation through $x$.

The first inequality gains slack $\tau$. The second gains at least
\[
             \big(a u'-\iota h-C_0\big)\tau .
\]
Choose $a$ so this is at least $\tau$. Both inequalities now
give spatial clearance $c_0\tau$, including at bends and ends.

For a point of the earlier piece and one outside the later piece,
at least one lies in a fixed disk. At that point the change in
time $u f(x/u)$ for a common extension $f$ is at most
$C\|f\|_{\rm Lip}\tau$, including the height in the norm.
Use the spatial slope for the rest of the segment. The margin is
at least
\[
     \big((1-\operatorname{Lip} f)c_0-C\|f\|_{\rm Lip}\big)\tau
                   \ge c\tau .
\]
This uses the common small slope and height bounds, uniform in
the end size $s$. For a bounded disk a small boost preserves the
estimate up to a fixed factor. Indeed transport the whole graph
with its exterior. The spatial projection is bi-Lipschitz, and
the margin is the invariant squared spacelike length divided by
spatial distance plus absolute time difference. A cutoff far
outside the bounded geometry leaves the comparison unchanged.

\paragraph{The lattice comparison.}
Take $\delta=D/r$ with $D$ sufficiently large and fixed.
Since $1/r=o(w)$ the translated widths stay in $[w/2,3w]$.
The site sets of the current pair lie between the spatial
contractions and enlargements by $C/r$ on the current graph,
uniformly over the cells and bumps. Enlargements of this size
are strictly inside the later patches, and the contractions
still strictly contain the earlier ones by the margin just
proved. Thus \eqref{eq:bandupper} on the enlargements and
\eqref{eq:bandlower} on the contractions give \eqref{eq:widthsqueeze}
for the lattice pair. A common placement translation can be
removed from the continuum pair. For varying translations first
pass to any convergent subsequence of positions.
The bounds hold also for the bump mean, since the same
inclusions sandwich every choice.

On both the mesh and the continuum the information is at most
$C/w$. Indeed each spatial boundary is covered by a bounded
number of rectifiable arcs of bounded total length. The outer
edge has the radial Lipschitz bound. The sides of a tube about
a polygonal slit lie in parallel segments and circles at the
vertices. Transport is uniformly Lipschitz. Apply
Corollary~\ref{cor:graphboundary} and its continuum consequence
after \eqref{eq:bandupper} with $d=cw$, allowing the cell
uncertainty in the gap. The mesh bound holds for all sufficiently
large $N$ at fixed $w$.

Use \eqref{eq:widthmean} with $M=C/w$ and $\delta=D/r$.
Summing over the four pairs and averaging the remaining
placements gives \eqref{eq:fixedwidth}.

The comparisons after \eqref{eq:rayunits} give measurability.
They also give \eqref{eq:widthsqueeze} with $F_N$ the continuum
information at laws converging to $\mathbb P$, for \emph{every}
sufficiently small fixed $\delta$. At fixed $w$ let $\delta$
decrease to zero in \eqref{eq:widthmean}. This gives continuity
in first mean on the rectangle. The same argument allows
uniformly converging edges with fixed margins and converging
slit data as in Lemma~\ref{lem:tailH}. Indeed the strict
comparisons survive small perturbations. For extensions one
may extract uniform limits using the common Lipschitz bound
and bounded support, since only the boundary values matter.

\subsection{Summing and passing to the closed patches}

\begin{proof}[Proof of Theorem~\ref{thm:fixedgap}]
Write $\|\cdot\|_1$ for integration over $J$ and expectation
over the indicated random choices. Given two independent
placements $a,b$, use a single reference slit with the two
plateaux and one common $h$ uniform on $[w,2w]$. Denote the
continuum sum by $Z_r^{ab}$. The superscripts on $H$ below
specify the lattice placement. Balance the isolated slit and
cell errors by taking
\[
   \eta=r^{-1/(2+7\lambda)},\qquad
   \delta_*=\eta^{3\lambda},\qquad w=c\eta\delta_*,\qquad
   (r w^2)^{-1}=c^{-2}\eta^\lambda .
\]
Then $s=\delta_*\eta^{-\nu}=\eta^{3\lambda-\nu}$. Since
$1<p_-\le5/4$, we have $0<\lambda\le1/24$ and
$\lambda<3\lambda-\nu<1$. Thus $\eta\le s$ and
$s\log(2r)\le C\eta^\lambda$.
For $r\le r'\le r^2$ put $X=H_{N,r}^{\circ,a}$,
$Y=H_{N,r'}^{\circ,b}$. By \eqref{eq:fixedremove} and
\eqref{eq:fixedwidth},
\begin{align}
 \limsup_{N\to\infty}
   \big(\|X-Z_r^{ab}\|_1+\|Y-Z_r^{ab}\|_1\big)
   &\le C_J\big(s\log(2r)+\eta^\lambda
                            +(r w^2)^{-1}\big)\notag\\
   &\le C'_J r^{-\lambda/(2+7\lambda)}.
                    \label{eq:twoslits}
\end{align}
All resolutions, placements and widths in this comparison
are chosen before taking the mesh limit. The bound on
$\limsup_N\|X-Y\|_1$ uses only that the two continuum sums
agree for each placement pair.

For a single prescription put $Z_r(\mathbb P,u)=\mathbf E Z_r^{ab}$
using two independent copies. With $r'=r$ the variables
$X,Y$ are independent at each $u$ and have the same mean $x_N(u)$.
Jensen's inequality gives
\[
  \|X-Z_r\|_1\le\|X-x_N\|_1+\|x_N-Z_r\|_1
                   \le\|X-Y\|_1+\|X-Z_r^{ab}\|_1 .
\]
The upper limit is $O_J(r^{-\epsilon})$ by
\eqref{eq:twoslits}. Comparing $X,Y$ now gives
$\|Z_r-Z_{r'}\|_{L^1(J)}\le C_J r^{-\epsilon}$. The constants
are uniform in the spin law. Sum on dyadic resolutions and
use the same comparison in between. This gives $H_{\mathbb P}$
and \eqref{eq:fixedgap}. The uniform approximation by $Z_r$
gives continuity in the law, also for converging geometries
with the common margins of \eqref{eq:fixedwidth}.

Restrictions to subintervals agree by uniqueness. Applying
\eqref{eq:twoslits} to different prescriptions proves independence
of presentation, also along chains of common chords. Additivity
follows by cancelling identical intermediate terms on the mesh.
For \eqref{eq:fixedunits} use \eqref{eq:rayunits} on the slit
pieces, or change to $N'=lN$, $r'=lr$ with identical cells.

For ordered data $Z_r^{ab}\ge0$ by \sect{sec:exactgap}.
Moreover \eqref{eq:twoslits} and \eqref{eq:fixedgap} give
$\|Z_r^{ab}-H_{\mathbb P}\|_1\le C_J r^{-\epsilon}$. Use
one pair of placements and one uniform variable $h/w$
through dyadic $r$. Summability gives almost sure convergence
for almost every $u$. In particular $H_{\mathbb P}\ge0$ there.

Fix such a radius outside the four countable exceptional sets
of Lemma~\ref{lem:slitjoin}, and a sample with convergence.
Use the reference frame. The lifts differ from one fixed lift
only in shrinking squares, by $O(s)$ there. That lemma gives
strong convergence of all four modular groups and approximates
each contraction of $\mathfrak A_{00}$ on the smaller slit
unions. Every contraction of $\mathfrak A_{11}'$ already belongs
to the required commutants. Apply Theorem~\ref{thm:gapforms}
and Fatou's lemma in the modular parameter. This yields
\eqref{eq:exactgapforms} for all the tests at that radius.
\end{proof}

\section{A bounded disk and the exterior of another disk}
\label{sec:oppositeframes}

We need two consequences of the slit comparison when the second
closure is on the other side of the arc. One is a bound uniform
in cell resolution for a straight band. The other is the sign
needed for the lower estimate in \sect{sec:localcaps}.

Let $D_i,V_i$ be bounded disks on opposite sides of a common
arc $A_i$, $i=0,1$. Write $E_i$ for the closed exterior of $V_i$.
The four regions in the comparison are now $D_i,E_i$. Require
the radial bounds of Lemma~\ref{lem:tailH} on $D_i,V_i$,
the same window and placement hypotheses, and a common
polygonal slit cutting off the same bounded piece next to
$A_i$ in $D_i$ and $E_i$. The remote window may contain the
whole exterior of a fixed disk. Work in one frame throughout.
Use one common end as time zero, absorbing the shift into $q$.
In either disk the height in its own units is then small by
the slope bound. Extend the times to vanish outside a larger
fixed disk.
By complement symmetry the mixed difference is
\[
   Y_{N,r}=
    S^\circ(D_1)-S^\circ(D_0)-S^\circ(V_1)+S^\circ(V_0).
\]
As before, ties have zero placement measure. Geometry here
is in the chosen frame. A small boost preserves the radial
bounds about the transported centre. In fact the projection
relative to that centre is $x\mapsto x+e(x)$ with $e(0)=0$
and $\operatorname{Lip} e$ small. On a radial graph $r(n)n$
the new direction is the normalization of $n+e(r(n)n)/r(n)$.
It differs from the identity by a map of small Lipschitz
constant, hence is bi-Lipschitz onto the circle.

\begin{lemma}\label{lem:oppositeframes}
Use the same frame, orientation and graph prescriptions at two
resolutions $r\le r'\le r^2$. Write $\|\cdot\|_1$ for the placement
mean integrated over $u\in J$. For sufficiently large $r$, with
$\epsilon$ as in Theorem~\ref{thm:fixedgap},
\begin{equation}\label{eq:fixedtwogrids}
         \limsup_{N\to\infty}\|Y_{N,r}-Y_{N,r'}\|_1
                                     \le C_J r^{-\epsilon}.
\end{equation}
If $D_0\le D_1$, $E_0\le E_1$ and $D_i\le E_i$ in the
outward order of \sect{sec:exactgap}, then
\begin{equation}\label{eq:exteriorsign}
         \limsup_{N\to\infty}\|(Y_{N,r})_-\|_1
                                     \le C_J r^{-\epsilon}.
\end{equation}
The constants are uniform at the same fixed margins.
\end{lemma}

\begin{proof}
Open the slit in this frame, using the same lift and width for
both grids. The pieces are the bounded pocket $G_i$ and a
remainder $H_0$ for $D_i$ or $H_1$ for $E_i$. The latter is a
closed exterior. Equation~\eqref{eq:graphends} applies since
the changes of time have bounded support. In \eqref{eq:fixedremove}
the system $P$ is now cofinite and $X$ bounded.
Lemma~\ref{lem:cutpower} allows this choice of $K=P$.
The middle arc still faces at most one exterior in
Theorem~\ref{thm:graphthinpower}. This gives the same removal
error, including the two end costs in the placement mean.

For \eqref{eq:fixedwidth} use \eqref{eq:widthsides} with
$\iota=1$ on $G_i,H_0$, centred at $D_i$, and $\iota=-1$
on $G_i,H_1$, centred at the hole $V_i$. The direction can
be chosen for each pair separately in \eqref{eq:widthmean}.
Theorem~\ref{thm:timebands} allows one closed exterior. The
cell uncertainty remains $O(1/r)$. Both boundaries have the
covering of Corollary~\ref{cor:graphboundary}, since even for
$H_1$ we need only the edge of the hole and the sides of the slit.
Thus \eqref{eq:widthmean} again costs $C_J/(r w^2)$. Along any
sequence realizing a spin law, both grids compare with the
same sum \eqref{eq:exactgapZ}. Use the choices in
\eqref{eq:twoslits} and then subsequence compactness to obtain
\eqref{eq:fixedtwogrids}. For ordered data the slit gives
$G_0\preccurlyeq G_1$ and $H_0\preccurlyeq H_1$ as in
\sect{sec:exactgap}, by Lemma~\ref{lem:edgeorder}. Each of the
four pairs has a positive gap on its own graph. Thus
\eqref{eq:graphsuper} makes the common sum nonnegative,
giving \eqref{eq:exteriorsign}. We use no change of frame on
an unbounded patch.
\end{proof}

\section{The continuum cost of a straight band}
\label{sec:fixedband}

The resolution estimate removes the dependence on $r$ in
\eqref{eq:bandradius} after passing to the spin limit. We first
work on an interval as in \eqref{eq:fixedgap}, then use
\eqref{eq:bandnest} to recover each radius.

Use $A_l,B_l,Z_l,T_s$ of Section~\ref{sec:crossinglines} with
the affine plane prescription and both translations of
Section~\ref{sec:cellbands}. At unit $uN$ with cell size $N/r$
put
\[
         G_l=F^\circ(T_s,Z_l\mid A_l),\qquad
                     \psi(s)=s\log(2/s)\quad(0<s\le1).
\]
Use a fixed sufficiently small slope in lattice coordinates
independently of the spatial orientation in the lattice.
Include the step origin mean. The following estimate allows a
small change of the slope with $N$.

\begin{theorem}\label{thm:fixedband}
For a compact interval $J\subset(0,\infty)$, uniformly in $r\ge1$
and sufficiently small $s>0$,
\begin{equation}
      \limsup_{N\to\infty}\mathbf E\sup_{u\in J} G_1
                                     \le C_J\psi(s).
 \label{eq:fixedband}
\end{equation}
Take the upper limit at fixed $r,s$, using a common centre,
placement and affine graph throughout $J$. For large $r$ the
information is the actual mean on the selected sites. The
bound applies locally with fixed margins of agreement as in
Theorem~\ref{thm:cellband}, including arbitrary remote factors
and extra remote conditioning. If the local charts vary with $u$,
use $\sup_{u\in J}\mathbf E$ instead of $\mathbf E\sup_{u\in J}$,
with the slope marginals of \sect{sec:affineplane}.
\end{theorem}

\begin{proof}
We first integrate in $u$ over $J$ for the slightly wider base
$(-b_0,b_0)$, $b_0=51/50$. Enlarge the band to a triangle $T$
on $[-b,b]$ of height $52s$ with apex over the midpoint,
where $b=26/25$. Indeed $52(1-b_0/b)=1$. By the chain rule and
\eqref{eq:bandcost},
\[
  G_1\le F^\circ(T,Z_1\mid A_1)
    = S^\circ(A_1 T)-S^\circ(A_1)
                       -S^\circ(B_1\setminus T)+S^\circ(B_1).
\]
Denote the right side by $Y_{N,r}$. The bound
$\|Y_{N,r}\|_1\le C_J s\log(2r)$ follows from
\eqref{eq:cellband} at height $52s$ and base $(-b,b)$.
Use positivity to extend the scale interval and the mean
cell count on any part below one.

Apply Lemma~\ref{lem:oppositeframes} to the two half-squares
with the triangle added to $A_1$ and removed from $B_1$. All
four disks are radial about their respective half-square centres
with common bounds. Indeed for small $s$ every line containing
a sloping side has distance at least $1/2$ from the centre,
with the centre on the interior side. Take a slit with
vertical end legs at $x=\pm3/2$ and middle at depth one in the
lower half-square. Its margins stay fixed as the triangle
flattens. Cut off the affine time well outside the square at
negligible cost by \eqref{eq:unitstep} and \eqref{eq:hexlocal}.
In \eqref{eq:fixedtwogrids} keep the same spatial rotation
and lattice slope on both grids. Thus the slope seen by the
rotated shape can vary with the angle. At the ends integrate
in the rotation at fixed lattice slope, as in \eqref{eq:fixedremove}.
If the slope varies with $N$, also take a convergent subsequence
of slopes. All strict margins in \eqref{eq:widthsqueeze} persist.

Choose $r_0=C_0 s^{-1/\epsilon}$ above the threshold in
\eqref{eq:fixedtwogrids}. For $r\le r_0$ the simple estimate
costs at most $C'_J\psi(s)$. For $r>r_0$ compare through
doublings from $r_0$ and a possible final shorter ratio. There
are finitely many comparisons before taking the mesh limit.
Their total error in upper limit is $O_J(r_0^{-\epsilon})=O_J(s)$.
This proves the integrated bound at all resolutions.

For the original base apply \eqref{eq:bandenvelope} before
taking the placement mean. The integrated estimate on the
larger interval at height $2s$ gives \eqref{eq:fixedband}.

For the local version proceed as in Theorem~\ref{thm:cellband}.
For large enough $r$ the
test on whole cells is exactly the original mean by
\eqref{eq:hexretain}, the relative action away from the
square has a fixed margin, and one uses the chain rule
before averaging. The agreement errors are uniform on $J$.
For varying charts, first centre the affine comparison using
the translation and step origin means at each $u$. The estimate
then holds for the supremum of the means. Chart sizes between
fixed positive multiples of $u$ are allowed by taking the larger
interval in \eqref{eq:bandenvelope} before the density comparison.
\end{proof}

\subsection{A whole band over a straight line}

\begin{lemma}[Whole band]\label{lem:wholeband}
In a square of side comparable with $L$, let the initial cut
be a straight divider with affine time. Allow either local
choice to change position and time by at most $e$ in the
middle eighth, with $e/L$ sufficiently small. Require small
time slopes. Bounded spatial slopes suffice in a horizontal
chart. Closures may differ outside the square with a fixed
buffer. For opposite closures take the complement of one disk
so that both interiors are locally below the divider.

In a smaller concentric square of comparable size take the
original lower and upper halves $A,B$, and write $Z$ for
the entire exterior of this square. Over the middle half of
its divider let $T_-\subset A,T_+\subset B$ be the bands of
height $C e$ on the two sides. In the pure finite box, on
the original graph, the difference of the two entropy increments
satisfies
\begin{equation}\label{eq:wholeband}
 \big|\Delta S_D-\Delta S_E\big|
       \le I(T_-:Z\mid B)+I(T_+:Z\mid A)+o(1).
\end{equation}
This holds on the actual sites as $N\to\infty$ at fixed
geometry and sufficiently large cell resolution. The band
height is independent of the number of pieces.
\end{lemma}
\begin{proof}
On the common graph affine over the square, extend the
changed times by cutting off the difference from the plane in
a strip of width $C_0 e$ over the middle quarter. The ratio of
height to width can be taken sufficiently small. Use the same
affine assignment on the straight continuation. By
\eqref{eq:unitstep} the relative unitaries and changed site
choices fit inside $T=T_-T_+$ up to negligible errors, taking
$C$ large enough to include the cell uncertainty. The remote
changes are localized in $Z$.

Put $A'=A\setminus T_-$. The entropies are now
$S(A' R_i Z_j)$ with $R_i$ a factor in $T$ and $Z_j$ a
factor in $Z$, including any common remote part. By
\eqref{eq:factoralternating} the absolute alternating sum is
at most $I(T:Z\mid A')$. Expand $T_-$ first and complement
its conditioning to get \eqref{eq:wholeband}. This keeps
the original divider at both ends of the band.
\end{proof}

\subsection{A long reference on one null plane}

Use $(u,v,y)=(x+t,x-t,y)$ with square $\dd u\dd v+\dd y^2$.
In $u=0$ take polygonal profiles $v=g(y)$ of small slope,
zero outside a bounded interval. For interior on the negative
$x$ side the outward order is increasing $v$. Continue both
straight ends to distance $K$ and close by three sides of a
rectangle at time zero. Denote this closure by $R_K$, allowing
bounded changes of aspect and small boosts with transported
ends. Use $w$ for the common dilation and $\|\cdot\|_J$ for
the norm in $L^1(J,\dd w)$.

\begin{corollary}\label{cor:fixedline}
In Lemma~\ref{lem:wholeband} the limiting mixed difference
has norm at most $C_J\psi(e/L)$ uniformly in the law and $L$.
For opposite closures the same bound holds in upper mean,
first $N\to\infty$ then $r\to\infty$. For a compact change
$g_0\to g_1$ in $u=0$ with closure $D$ and common straight
margins, continue both profiles to zero for $R_K$. Then
\begin{equation}
  F_{\mathbb P,D}(\cdot\,;g_0,g_1)
     =\lim_{K\to\infty}H_{\mathbb P}(\cdot\,;g_0,g_1;D,R_K)
 \label{eq:fixedF}
\end{equation}
exists in $L^1(J)$ and the interaction of two separated
changes on that reference tends to zero. This limit is
independent of the continuations and obeys \eqref{eq:fixedunits}
for changes of scale. It is continuous at fixed margins and
covariant under small frame changes preserving the slope and
slit margins. This covariance composes along finite chains
of such frames.
Hold the closure fixed off an interval in the
plane. The cost $F$ adds under successive changes. If $D$ is
ordered inside a long comparison closure through the common arcs
then $F_D(f,g)\ge0$ for $f\le g$. For $f\le g$ and $D$ ordered inside $E$ through
the same local intervals,
\[
            F_D(f,g)-F_E(f,g)=H(f,g;D,E)\ge0 .
\]
All inequalities are almost everywhere. In a fixed closure
write $J(f)=F_{\mathbb P,D}(w;f_*,f)$ using common data
towards the ends. Then for polygonal profiles
\begin{equation}
       J(f)+J(g)\ \ge\ J(\min(f,g))+J(\max(f,g)).
 \label{eq:tailsub}
\end{equation}
In particular two positive additions on disjoint intervals have
decreasing increments even if the intervals meet at their ends.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:fixedband} to both terms in
\eqref{eq:wholeband}. To take $L=1$ replace $N,r$ by
$LN,Lr$ with the same cells. The cut subtractions cancel
up to $o(1)$ by \eqref{eq:hexlocal}, also for complements.
This gives the upper mean bound. Use \eqref{eq:fixedgap}
for ordinary mixed differences, with the number of pieces
fixed until after this limit.

For $K'\ge K$ the two references therefore differ in cost
by at most $C_J\psi(e/K)$, uniformly for profiles of bounded
extent and height at most $e$. This proves convergence and,
by Theorem~\ref{thm:fixedgap}, continuity. At fixed $K$
transport the closure, the common change and the rectangle
together by a small boost preserving the margins. The same
theorem gives equal costs. The transported rectangle can
be replaced by a fresh one on the transported tails at cost
$O_J(\psi(e/K))$. Let $K\to\infty$ to obtain covariance.

Consider two changes on separated intervals of a compact
profile on $R_K$. Call their mixed difference $J_K$. Its
limit exists in $L^1(J)$. Indeed compare $K$ with $K'\ge K$
in the first increment, once for each choice on the second
interval. The two errors are $O_J(\psi(e/K))$ by the same
whole-band bound, taking $e$ to bound all four profiles.
This only requires a fixed bound on the extent of their
supports. A small boost
\[
                  (u,v,y)\longmapsto(bu,v/b,y),\qquad b>1,
\]
fixes the straight line. Transport both changes and replace
the transported rectangle as above. Hence the limit of $J_K$
is invariant under division of all four profiles by $b$.
Iterate with a fresh rectangle at each step. At fixed $K$
the interactions of the shrinking profiles tend to zero by
Theorem~\ref{thm:fixedgap}, with the same separating margins.
The uniform tail estimate gives zero in the limit as well.

Thus a change of compact continuation beyond the common margins
costs zero. For finitely many disjoint intervals telescope the
changes one interval at a time. The straight line at infinity
can also be changed. In the plane $u=0$ one straightens
$v=a y+c$ by the motion
\[
    u'=u,\qquad y'=y+a u/2,\qquad v'=v-a y-a^2u/4-c ,
\]
which preserves $\dd u\dd v+\dd y^2$. For small $a$, follow
the new continuation to distance $B$ and return to the old
line over lengths of order $B$. This is a compact change at
each fixed $B$. In the primed chart the two profiles on the
common interval have bounded height independent of $B$ and
are zero outside a fixed central part of it.
Comparison with the new reference therefore costs
$O_J(\psi(C/B))$ for $K$ sufficiently large compared with $B$.
Let $K$ and then $B$ tend to infinity.

With common tails, order and additivity follow at once from
Theorem~\ref{thm:fixedgap}. For \eqref{eq:tailsub} on separated
additions subtract the zero interaction on the long reference.
For intersecting supports take the minimum of
the two profiles as the baseline and replace the excess of
each above that minimum by its positive part after subtracting
$\epsilon$. The two excesses now have separated supports.
The new profiles are maxima of the minimum with the old
profile reduced by $\epsilon$, so their slopes obey the
same bounds. Pass to the limit by $L^1$ continuity at
fixed outer margins. The positive cone is closed in $L^1$.
\end{proof}

%% file: 28-mesh.tex
\chapter{Comparing cuts of a light cone}\label{ch:mesh}
\begin{chapterguide}
Use geometric means of adjacent radii to get equal spacelike lengths on
both sides of a moving support. Lemma~\ref{lem:innerpolygon} places a
regular polygon inside the cut. The error $\zeta_i s+s^{4/3}$ uses the
density discrepancy only at the vertex being moved. For constant radius the comparison reduces
the height of a change along a regular side.
\par\smallskip
\road{sec:alignedpolygons}{Null turns and the order of two edges}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:supportmove}{A displacement of one supporting plane}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:conemesh}{Discretizing a smooth cut of a cone}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:innerpolygon}{An inner regular polygon for a cut of variable radius}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:sideresponse}{Reducing a change on a regular side to bounded size}.
\end{chapterguide}

\section{Null turns and the order of two edges}
\label{sec:alignedpolygons}

A polygon in spacetime has a \emph{null turn} at a vertex
if the two incident edges lie in one null plane. Straight
subdivisions are allowed. We need regular polygons with this
property which tend, after rescaling, to a horizontal circle.

For large even $n$ put
\[
  \alpha=\pi/n,\quad c=c_n=\cot\alpha,\quad
  a=a_n=\tan\alpha,\quad u=x+t,\quad v=x-t .
\]
The spacelike square is $\dd u\,\dd v+\dd y^2$.
Write $\Lambda_b(u,v,y)=(bu,v/b,y)$ for a boost.
Take a regular spatial polygon of circumradius $(c+a)/2$
and give successive vertices times $(-1)^i a/2$. Each
spatial side has length $\sec\alpha$, hence spacelike
length one. Denote this polygon by $P_n$, and the version
with spacelike length $l$ per side by $P_n(l)$. Its time
origin can be shifted. Use vertex zero as origin and take
its outward radius along $x$. The vertices of $P_n$ in
$(x,y,t)$ are
\begin{equation}
   (-s_i,y_i,-a\,\1_{\{i\ {\rm odd}\}}),\quad
   s_i=(c+a)\sin^2(i\alpha),\qquad
   y_i=(c+a)\sin(i\alpha)\cos(i\alpha).
 \label{eq:alignedvertices}
\end{equation}
The first side has vector $e=(-2a,0,1)$ in $(u,v,y)$.

The null supports of $P_n$ are
\begin{equation}
    x\cos(2j\alpha)+y\sin(2j\alpha)-(-1)^j t
            \le (c+a)\sin^2(j\alpha)-a\,\1_{\{j\ {\rm odd}\}} .
 \label{eq:alignedsupport}
\end{equation}
The projected vertex directions before
translation differ by $2\alpha$ at each
step. The loss of spatial projection
from direction $j$ to vertex $i$ is
$(c+a)\sin^2((i-j)\alpha)$, which is
at least $a$ for different vertices.
This gives the inequalities and equality
at the three vertices $j-1,j,j+1$.
Each edge therefore lies on two consecutive
supports of opposite time signs.
This proves the null turn property. After normalization to
unit circumradius the alternating heights are $O(n^{-2})$.

\begin{lemma}[Order by supports]\label{thm:alignedpolygons}
If a second polygon satisfies all the supporting inequalities
of a translated, scaled and boosted copy of $P_n$, then it
is inside that copy in spatial projection. Each pair of
edge points, one on each polygon, satisfies
\begin{equation}
           |t_1-t_2|\le |(x_1,y_1)-(x_2,y_2)|.
 \label{eq:alignedorder}
\end{equation}
We call containment with this time inequality \emph{edge order}.
\end{lemma}

\begin{proof}
It suffices to check the supporting inequalities at the
vertices by linearity. Write $Q$ for the containing copy.
At a point on $Q$ use the two incident
supports, normalized to have unit spatial
normal. The opposing time signs are
preserved by the boost, giving
\eqref{eq:alignedorder}. Adding the two
normalized constraints eliminates time
and gives the supporting spatial half-plane
of that edge. The normals cannot sum to
zero since the two spacetime supports are
independent. These are the ordinary polygon
half-planes. In fact the projected edges
of $Q$ form a simple loop since its original
edge is a graph with Lipschitz time strictly
below one, so projection after a boost is
injective there. Each projected edge is
supporting by the same two inequalities
on $Q$ itself, with strict inequality at
the nonincident vertices. This also gives
convexity and the spatial inclusion.
\end{proof}

\begin{definition}[Near circles]\label{lem:tailscale}
Take a polygon near the
unit circle at time zero in the following sense. In spatial
polar coordinates its radial function minus one and its time
function have sufficiently small Lipschitz norms, including
the supremum. We also allow translations, small changes of
frame and fixed common changes of scale. Assume the two
oriented unit tangents at each vertex lie in one null plane
through zero. Call this the null turn condition. A straight
subdivision is permitted. Use the vertex convention following
Lemma~\ref{lem:tailH}.
\end{definition}

\section{A displacement of one supporting plane}
\label{sec:supportmove}

We compare polygons by moving just the supports of one time
orientation. It changes three vertices.
We describe it first for a positive end slope.
Near a vertex use the chart of \eqref{eq:alignedvertices}. Write
$a>0$ for the parameter of the turn. In $(u,v,y)$ take the
support $v=0$ and the adjacent planes
\begin{equation}
             u+2a(\pm y)-a^2v=0,\qquad z_\pm=\pm y-av .
 \label{eq:moveplanes}
\end{equation}
On either arm write $z$ for the corresponding $z_\pm$.
The straight arms start at $z=0$ and end at lengths $l_\pm$.
The next edges on these planes have the respective equations
$v=-p_\pm(z-l_\pm)$ with $p_\pm>0$ small. Use polygons near a
circle as in Definition~\ref{lem:tailscale} with these local data,
and fixed geometry before choosing $h>0$ sufficiently small.
In particular our regular polygons have $p_\pm>0$ by the
strict support inequality and the unit spacelike parameter
on the planes. Move the first support to $v=h$, keeping all
other planes. The common vertex is now at $y=0$, $u=a^2 h$
and the two starting parameters are $-a h$. At each end
the meeting point becomes $z=l_\pm-h/p_\pm$.

Thus for $p>0$ the old and new profiles at an end are
\begin{equation}
           v=\min(0,p(l-z)),\qquad v=\min(h,p(l-z)).
 \label{eq:moveend}
\end{equation}
On this plane increasing $v$ at fixed $z$ is outward, since
$x=-az+(1-a^2)v/2$ and $\pm y=z+av$.
For a nonzero signed slope $p<0$, the two profiles near the
end are instead
\begin{equation}
          \max(0,-p(z-l)),\qquad \max(h,-p(z-l))
 \label{eq:moveneg}
\end{equation}
and the shifted bend is past $l$. In both cases we keep the
cyclic list of intersections, including when the entire
polygon is nonconvex. Once all middle bends are nonzero,
sufficiently small changes preserve that list.

\section{Discretizing a smooth cut of a cone}
\label{sec:conemesh}

Use a common tip at $(x,t)=(0,1)$ and a cut
$x=r(\theta)n(\theta)$, $t=1-r(\theta)$, with $n$ the
unit vector of angle $\theta$ in radians. We use smooth
$r$ with $\|r-1\|_{C^1}$ sufficiently small. All higher
derivatives used in the estimates can have arbitrary finite
bounds. We can use this time orientation by reversal.
In particular we allow a change of sign of the curvature
in the other null direction.

\paragraph{Chords in polar coordinates.}
On a spacetime segment with spatial part $R(\theta)n(\theta)$
and time $T(\theta)$ set $z=(1/R,T/R)$. For endpoint angles
$a<b<a+\pi$ we have
\begin{equation}\label{eq:polarchord}
   z(\theta)=\frac{\sin(b-\theta)}{\sin(b-a)}z(a)
            +\frac{\sin(\theta-a)}{\sin(b-a)}z(b),
             \qquad a\le\theta\le b .
\end{equation}
Indeed the two coefficients expand $n(\theta)$ in $n(a),n(b)$.
Multiplying them by $R(\theta)/R(a),R(\theta)/R(b)$ respectively
gives the two affine weights on the chord. Their sum is one
and they interpolate the time. Conversely the formula with
positive first coordinate gives that chord. We will also use
its linearity in Lemma~\ref{lem:radialpath}.

\paragraph{The mesh.}
Take a cyclic mesh $\theta_j$ and put $n_j=n(\theta_j)$,
$e_j=n'(\theta_j)$. On the polyhedral cone
\[
                   t+\max_j n_j\cdot x=1
\]
write $x=X n_j+y e_j$ on face $j$. Then $t=1-X$ and
spacelike length there is $|\dd y|$. Put $Z_j=r(\theta_j)$
and mark $x=Z_j n_j$ in the middle of each face. For two
consecutive normals use the notation
\[
     2\beta_i=\theta_i-\theta_{i-1},\quad
     \phi_i=(\theta_i+\theta_{i-1})/2,\quad
     a_i=\tan(\beta_i/2),\quad
     R_i=\sqrt{Z_{i-1} Z_i}.
\]
Place a vertex $x=R_i n(\phi_i)$ between the two marks.
Join in order by straight spacetime segments.

\begin{proposition}\label{prop:conemesh}
This polygon has only null turns and at
each vertex between marks its two arms have identical
length $L_i=R_i\sin\beta_i$. For mesh spacings comparable
with $s\downarrow0$ the edges in spatial radial coordinates
approximate the smooth cut to $O(s^2)$ in position and
$O(s)$ in first derivatives on each open piece.
At a between-marks vertex
the chart of \eqref{eq:moveplanes} can be taken with
$a=a_i$. Put $L=L_i$ and $c=L/a$. In this chart the
common tip and the odd supporting inequalities are
\begin{equation}
  T=(-c a^2,-c,0),\qquad
       u+2wy-w^2 v\le c(w^2-a^2),\qquad
       w=\frac{z-\kappa_i a^2}{1-\kappa_i z},\quad
       z=\tan\frac{\theta_j-\phi_i}{2},
 \label{eq:coneodd}
\end{equation}
where
\begin{equation}
          \kappa_i=\frac{1}{a_i}
            \frac{\sqrt{Z_i}-\sqrt{Z_{i-1}}}
                 {\sqrt{Z_i}+\sqrt{Z_{i-1}}}
              =\frac{r'(\phi_i)}{r(\phi_i)}+O(s^2).
 \label{eq:conetilt}
\end{equation}
Use the limiting inequalities at infinity. We call the
planes of the cone odd and the planes of the turns
between marks even. Thus the latter are the ones moved
in a dilation about $T$.
\end{proposition}

\begin{proof}
In the frame of $n(\phi_i)$, with origin at the vertex,
use first the unadjusted null coordinates $(u_0,v_0,y_0)$.
The right arm runs from transverse coordinate $-L$ to zero
on face $i$, and the left arm from zero to $L$ on face
$i-1$. Their slopes in the respective $(y,X)$ coordinates
in order of traversal are
\[
 s_i^+=\frac{Z_i-R_i\cos\beta_i}{L_i}
             =\frac{\kappa_i+a_i}{1-\kappa_i a_i},
 \qquad
 s_i^-=\frac{R_i\cos\beta_i-Z_{i-1}}{L_i}
             =\frac{\kappa_i-a_i}{1+\kappa_i a_i}.
\]
The ordinary middle marks are already turns on one
face. To see the other turns, put
\[
      M_0=\begin{pmatrix}u_0&y_0\\y_0&-v_0\end{pmatrix},
 \quad A=\begin{pmatrix}1&-\kappa_i a^2\\-\kappa_i&1\end{pmatrix},
 \quad \begin{pmatrix}u&y\\y&-v\end{pmatrix}
       =(\det A) A^{-1}M_0 A^{-{\mathsf T}} .
\]
This is Lorentz since the negative determinant is the
spacelike square. It fixes the tip coordinates displayed
in \eqref{eq:coneodd}. The plane covectors $(1,z)$
transform to $(1,z)A$, giving that equation.
On the positive outgoing unit arm the original three
components $(u_0,v_0,y_0)$ of the tangent are
$(-2a,2\kappa_i,1+a\kappa_i)/(1-a\kappa_i)$.
They become $(-2a,0,1)$. On the other outgoing arm change
$\kappa_i$ to $-\kappa_i$ and reverse the transverse axis
in this calculation. This proves the null condition and
the chart formula. The frame change is small by
\eqref{eq:conetilt}.

At a bisector $R_i=r(\phi_i)+O(s^2)$ by Taylor expansion of
$\log r$, and the time there is $1-R_i\cos\beta_i$. Thus the
nodal errors in both entries of $z=(1/R,T/R)$ are $O(s^2)$.
On each half-face the two weights in \eqref{eq:polarchord}
differ from linear interpolation by $O(s^2)$, their derivatives
by $O(s)$. Since the span is comparable with $s$, this gives
the same errors in value and derivative for $z$ relative to
the smooth curve, hence for $R,T$. These estimates imply
\eqref{eq:capquadratic} at any one vertex in a tangent
frame with lengths comparable to $s$. One first uses
the tangent of the smooth curve, then a change of tangent
by $O(s)$, costing $O(s|y|)$.
\end{proof}

\subsection{What the sampling density has to match}

Use a positive density $w_0$ close to one in $C^1$ with fixed
higher derivative bounds, possibly depending on $s$. Choose
the normals by
\[
        \int_{\theta_{i-1}}^{\theta_i}w_0(\theta)\dd\theta=s.
\]
At the vertex between these two normals put
\begin{equation}\label{eq:localdensity}
      \gamma_i=(\log r-\log w_0)'(\phi_i),\qquad
      \zeta_i=|\gamma_i|.
\end{equation}
The discrepancy at this \emph{one angle} controls the comparison
at this vertex. In particular a change on another arc need not be
reflected in the density.

Fix the vertex, put $a=a_i$ and count the normals locally by
odd $j$, starting with $-1,1$ on the two incident faces. Write
$w_j$ for the coordinate in \eqref{eq:coneodd}. For any fixed
large $B$ choose an even $n$ with $\alpha=\pi/n$,
$A_*=\tan\alpha$, $b=A_*/a\in[B,2B]$. Then
\begin{equation}\label{eq:conedensity}
   |b w_j-\tan(j\alpha)|
      \le C_B\big(\zeta_i A_*^2 j^2 + A_*^3 |j|^3\big)
                         \qquad (|j|s\le c_B)
\end{equation}
for sufficiently small fixed $c_B$.

Indeed let $\theta(t)$ invert the integrated density, with
$t=0$ halfway through this interval of mass $s$. The normals
are at $\theta(js/2)$. Subtract the arithmetic mean $\phi_i$
of the two incident angles. The result is
\[
 j\beta_i+\theta''(0)(j^2-1)s^2/8+O(s^3|j|^3),
 \qquad \theta''(0)=-(\log w_0)'(\theta(0))\theta'(0)^2.
\]
Now $a=\theta'(0)s/4+O(s^3)$, $\phi_i=\theta(0)+O(s^2)$.
With $z$ the tangent of half this angular difference,
\eqref{eq:coneodd} and \eqref{eq:conetilt} give
\[
 w_j=z+\kappa_i(z^2-a^2)+O(s^3|j|^3)
     =j a+(j^2-1)a^2\gamma_i+O(s^3|j|^3).
\]
Thus it is the second-order term that vanishes when the
logarithmic derivatives match. Multiply by $b$ and expand
$\tan(j\alpha)$ to obtain \eqref{eq:conedensity}.

\subsection{A slit with its ends in two angular gaps}\label{sec:broken}

Consider the mesh of \sect{sec:conemesh} at angular step $s$
and four profiles $1+p_i+q_j$ with $p_0\le p_1$, $q_0\le q_1$,
the two changes supported in angular windows separated by
positive gaps. In both gaps the profile is one. Keep the spacing
$s$ fixed during the slit comparison. In the gaps take two
radial segments meeting at the centre and ending inside straight half-faces,
say halfway in angle between a mark and a bisector.
These directions can tend to any prescribed interior
gap directions. In units of the common radius the crossing
times are $O(s^2)$ and their tangential derivatives $O(s)$.
In a square centred at each crossing choose local coordinates
$z$ along and normal to the radial slit. The affine edge
assignment has the form $t_e+\ell_e(z)$ with slope $O(s)$.
Take $R$ a small fixed multiple of $s$ and put
\[
   t_e\min\{1,2d(z)/R\}+\ell_e(C_R(z))
\]
in the end square, and zero elsewhere along the slit.
It equals the assignment on the middle half, vanishes on
the square boundary and has slope $O(s)$. Take $s$ small enough
that neither square meets the other leg.

We can prescribe this lift in a thin neighbourhood of both
legs with a slope bound independent of their angle. Indeed
the lift is flat where they approach one another. At a point
$x$ on a leg at distance $d$ from its crossing $e$,
$\dist(x,\partial D)\ge c d$ for every projected disk $D$
by the radial Lipschitz bound. Hence for $y\in\partial D$,
\[
           |x-e|+|e-y|\le (1+2/c)|x-y|.
\]
Comparing times via $e$ therefore costs only a fixed factor
in slope. This works also in a sufficiently thin tube, using
the common affine assignment near $e$. Extend these values and
the edge times as in Lemma~\ref{lem:tailH}. Taper the collars of
the varying arcs within their respective windows. The time
changes vanish at the ends of each window and grow at most
linearly with distance from them, with small coefficient.

Transport this graph before adding the two plateaux of
\sect{sec:exactgap}. Only the small squares near each end
need to change. Their sizes tend to zero before the angular
spacing does. Increasing the sampled radii increases the
intermediate geometric means, hence the radial graphs by
\eqref{eq:polarchord}. The common graph $1-\max_j n_j\cdot x$
gives the time order. At the slit use the common extension.
Lemma~\ref{lem:slitjoin} allows the bend and the finitely
many interpolation points. Hence \eqref{eq:exactgapforms}
applies to the full patches for these four edges.

\section{An inner regular polygon for a cut of variable radius}
\label{sec:innerpolygon}

The comparison needed next is one-sided. In the notation of
Proposition~\ref{prop:conemesh} let $D$ be the outer cut.
It need not be convex. At one of the between-marks vertices
use \eqref{eq:coneodd}, and use $A_*,b$ of \eqref{eq:conedensity}.
All constants can depend on fixed smooth bounds on the profile
and density. Choose $B$ sufficiently large in terms of these
bounds, then let $s$ be sufficiently small. Put
\[
       \delta=K(\zeta_i s+s^{4/3}),\quad
       l=L(1-\delta),\quad
       P=\Lambda_{1/b}P_n(l)+\tau e,\quad
                   e=(-2a,0,1) .
\]
Here $P_n(l)$ is the regular polygon in its own vertex chart
with side length $l$, and $K$ is a sufficiently large fixed
constant. Use the time orientation of \sect{sec:alignedpolygons}.
Reflection in the transverse axis allows either matched end.

\begin{lemma}[Sliding the inner polygon]\label{lem:innerpolygon}
For $0\le\tau\le L-l$ the inner polygon lies inside the outer cut
in edge order. At zero slide both arms agree through length $l$.
At full slide the positive ends agree. The odd inequalities of
$D$ hold strictly on $P$ except possibly for the positive incident
plane and, at zero slide, the negative incident plane. In fact for
$|w|\ge 2a$ their slack in \eqref{eq:coneodd} is at least
$(L-l)w^2/(16a)$ even for $L-l<\tau\le 13(L-l)/12$.
For the opposite time inequality in the stated range
$0\le\tau\le L-l$, all contacts require $v=0$ on both edges
with equal $y$.
The slope $p_P$ at the positive end exceeds $|p_D|$,
where the convention at a negative slope is continuation
by the maximum instead of the minimum in \eqref{eq:moveend}.
\end{lemma}

\begin{proof}
The matching follows from $A_*/b=a$. For one time inequality
we put every point of $P$ below all the odd supports of $D$.
For the other we separate each point of $D$ by a single even
support of $P$.

\paragraph{Odd supports.}
To check the inequality
of an odd support at an inner vertex indexed by $m$ put
$q=bw$ and $\vartheta=\arctan q$ modulo $\pi$. The slack in
\eqref{eq:coneodd} is
\begin{equation}\label{eq:innerodd}
    \frac{l}{b}M_m(q)+(L-l)(w^2/a-a)-2(w-a)\tau ,
\end{equation}
where, writing $C_*=1/A_*$ here,
\begin{equation}\label{eq:innerangle}
 \frac{M_m(q)}{1+q^2}
     =(C_*+A_*)\sin^2(\vartheta-m\alpha)
                         -A_*\,\1_{\{m\ {\rm even}\}}.
\end{equation}
Indeed insert \eqref{eq:alignedvertices} in the boosted plane
inequality and use
$(1+q^2)\sin^2(\vartheta-m\alpha)
   =(\sin(m\alpha)-q\cos(m\alpha))^2$.
The formulas extend to infinity after division by $1+q^2$.

For odd $m$ the first term in \eqref{eq:innerodd} is nonnegative.
For even $m$ it can be negative only within angular distance
$\alpha$ of $m\alpha$, since $(C_*+A_*)\sin^2\alpha=A_*$.
In particular $M_m$ is nonnegative at every odd mesh angle.
At $w=a$ the two remaining terms sum to zero, at $w=-a$ to
$4a\tau$. All other normals have $|w|\ge2a$ for small $s$ by
the smooth density and \eqref{eq:coneodd}.

Write $\Delta L=L-l$. At $\tau=0,\Delta L$ the last two terms
are respectively $\Delta L(w^2-a^2)/a$ and $\Delta L(w-a)^2/a$.
For $|w|\ge2a$ each is at least $\Delta L\,w^2/(4a)$. This lower
bound persists between the two placements by affinity. A further
slide by at most $\Delta L/12$ costs at most
$3|w|\Delta L/12\le\Delta L\,w^2/(8a)$. It remains to bound the ratio
$(-M_m)_+/(q^2/A_*)$. For $|q|$ bounded below this is
$O_B(A_*^2)$ by \eqref{eq:innerangle}. For $|q|$ small the
normal has local odd index $j$ with $|q|\asymp |j| A_*$
and $|j|s\le c_B$. The negative part in \eqref{eq:innerangle}
is bounded by $A_*$ and is uniformly Lipschitz in $\vartheta$,
since on its support the absolute derivative is at most
$2(C_*+A_*)\sin\alpha$. It vanishes at $j\alpha$.
By \eqref{eq:conedensity},
\[
  \frac{(-M_m)_+}{q^2/A_*}
    \le C_B\min\big\{j^{-2},\ \zeta_i A_*+|j|A_*^2\big\}
    \le C'_B\big(\zeta_i A_*+A_*^{4/3}\big).
\]
The last bound splits at $|j|=A_*^{-2/3}$. Since $A_*\asymp_B s$,
choose $K$ large enough that $(l/b)(-M_m)_+\le\Delta L\,w^2/(16a)$.
Here $q^2/(b A_*)=w^2/a$. This proves the asserted margin,
with the same normalization at infinity as in \eqref{eq:innerangle}.

\paragraph{Even supports.}
Take $0\le\tau\le L-l$ again. The even supports of $P$
are
\begin{equation}
          v+2d(y-\tau)-d^2(u+2a\tau+R)\le0,\qquad
       d=b\tan(j\alpha)\ (j\text{ even}),\quad
                         R=\frac{l(1+A_*^2)}{b^2a}.
 \label{eq:innereven}
\end{equation}
Indeed the even tip in the native vertex chart has
$(u,v,y)=(-(C_*+A_*)l,0,0)$ by
\eqref{eq:alignedsupport}. Apply the boost and the slide.
At \emph{each} point of $D$ we claim at least
one left side is nonnegative. Only points of the original
two arms need the possibility of equality. For those arms
use $d=0$. On the continuation on the positive face,
where $u=-2ay+a^2v$ and $z=y-av$, the value at
$d_2=b\tan(2\alpha)$ is
\[
       (1+a d_2)^2 v+
                  2d_2(1+a d_2)(z-\tau-l).
\]
Here $d_2R=2l(1+a d_2)$. This is strictly positive
past $L$ on that face since $|p_D|\le C s$ while
$2d_2/(1+a d_2)=4 b^2a/(1+A_*^2)$.
The latter number is exactly $p_P$.
The negative side has a further favourable margin
from any positive slide. At $d=-d_2$ the shift in the
left side is $2d_2\tau(1-a d_2)\ge0$.

For points farther along the cut we give one estimate for
the rest of a fixed neighbourhood of the vertex. There
\[
    |v|+|u|\le C(s^2+y^2),\qquad
    u\le a^2 v-2a|y|\le C s^2
\]
by Proposition~\ref{prop:conemesh} and the two incident odd
inequalities. For the first bound, the tangents on consecutive
pieces differ by $O(s)$, and on the first arms $v=0$,
$u=-2a|y|$. Each continuation just treated has transverse
length $(1+O(s))L$, since adjacent face spacings have ratio
$1+O(s)$ and $z_\pm=\pm y-av$. Beyond these continuations
$Y=y-\tau$ thus satisfies $|Y|\ge(2-o(1))L$.

Take even $j$ with $j\alpha$ nearest to $\arctan(Y/(bR))$
and put $d=b\tan(j\alpha)$. The angular error is at most
$\alpha$. The tangent addition formula gives
\begin{equation}\label{eq:evenrounding}
 \frac{|R d-Y|}{|Y|}
  \le \frac{l(1+A_*^2)}{|Y|}
         \frac{1+(Y/(bR))^2}{1-A_*|Y|/(bR)}
  \le \tfrac12+o(1)<\tfrac23 .
\end{equation}
Indeed $bR A_*=l(1+A_*^2)$, $|Y|\ge(2-o(1))L$ and $|Y|$
is bounded. The quadratic term in the numerator contributes
$O_B(s)$ and the denominator tends uniformly to one.
Completing the square gives
\[
 v+2dY-d^2(u+2a\tau+R)
    \ \ge\ -C Y^2+
          \frac{Y^2-(R d-Y)^2}{R}-C s^2d^2>0 ,
\]
first choosing $B$ large so that $R\asymp B^{-2}$ is small,
then taking $s$ small. Off this neighbourhood the limiting
smooth cut has $u$ strictly negative, uniformly by the positive
radius bound and the small frame tilt. There we can use the
even direction nearest infinity, dividing by $d^2$ and
increasing $B$ for a strict margin.

\paragraph{Edge order.}
For each outer point there is now a pair of opposite
time signs, the incident odd support of $D$ and the
indicated separating even support of $P$. The inner
points satisfy both inequalities. Normalizing the
spatial normals gives the two time comparisons.
For equality on the even side we used $d=0$, which
requires both $v$ coordinates zero and equal $y$.
The spatial projection of $P$ is a convex polygon as
in Section~\ref{sec:alignedpolygons}. No outer point
can be in its interior, by the two separating inequalities
or by the spacelike condition along the boost to the
inner frame. For clarity, the two spatial half-planes
obtained after taking the time differences put the
whole projected $P$ on one side of a line through the
outer point by addition. If their normals cancel then
the two inequalities would put $P$ on one spacetime
plane, which is impossible. A point just inside the
common side is inside both projections. This proves
inclusion.
\end{proof}

\subsection{Transport through several small changes of frame}
\label{sec:cutbacks}
Here $B$ may be large. Compare local changes in successive
frames $\Lambda_d$, $1\le d\le b$, with successive ratios
sufficiently close to one. Only a common short arc has to
be transported. In particular its slope stays small since
$b$ is fixed before $s$ is taken small.
To preserve the sign we need \emph{ordered} intermediate
closures. Fix a large integer $J$. Retain only the even
parameters of \eqref{eq:innereven} with $|j|\ge J$, indexing
from zero in both directions. This omits the central direction
and a short interval on either side. Replace $R$ in those
inequalities by a parameter $R'\in[R,c]$. Always
interpret the inequality at infinity by continuity.
Cut $D$ back on its own odd cone by these planes.
In other words intersect the odd graph with the
opposite graph given by the retained inequalities
and take the inner of this edge and $D$ itself,
along the cone. Call the resulting cut $D(R')$.
It agrees with $D$ over the local comparison including
both adjacent ends. To see this, on $|y|\le 6L$ the
two departures from the tangent are $O(s^2)$, while
the smallest retained $|d|$ is of order $J b^2 a$.
The term $-d^2 R$ dominates the linear term and
these departures for large fixed $J$. Increase $J$
before decreasing $s$.

Here and in using this construction the odd cone,
spatially parametrized about its tip, has time function
$1-\max_j n_j\cdot x$ in the original outer coordinates.
The opposite graph has time the maximum of affine functions
of unit slope. Along any ray the difference, odd time
minus opposite time, is a concave piecewise linear
function, positive at the centre in the construction
with $s$ sufficiently small. It eventually becomes
negative, since the retained normals cover the circle
with small mesh for fixed $B,J$. Thus it has a unique
positive zero. This justifies the radial prescription.
For the positivity at the tip, in the vertex chart
substitute $u=-ca^2$, $v=-c$, $y=0$ in the retained
inequalities. They are all strict, including at infinity.
Cutting back is nested as $R'$ decreases because the
inequalities tighten. Inclusion on the same cone
implies the time order. Against $P$, on an uncut
portion use Lemma~\ref{lem:innerpolygon}, and at a
new edge point use the active odd plane and one
retained even plane. Both satisfy the required inequalities
on $P$. Thus the order with $P$ persists.

We verify simultaneous admissibility, in particular
that the required smallness of the original $C^1$
neighbourhood can be chosen independently of the higher
derivative bounds. In the adjusted frame of the vertex
put
\[
               d_0=\sqrt{c/R'},\qquad
       (\hat u,\hat v,\hat y)=(d_0^2 u/c,v/c,d_0 y/c).
\]
This is a boost and change of units. At $R'=R$ the boost
factor is $b/\sqrt{(1-\delta)(1+A_*^2)}$, differing from $b$ by
a factor tending to one. In this frame the odd and opposite
tips are respectively
\[
  (-d_0^2a^2,-1,0),\qquad
  (-1-2d_0^2a\tau/c,0,d_0\tau/c).
\]
Thus their spatial projections are within $O_B(s^2)$ of
$(-1/2,0)$ and their times within $O_B(s^2)$ of $1/2,-1/2$,
since $\tau\le L\delta=O(s^2)$. Use polar coordinates
$(\rho,\hat\theta)$ about $(-1/2,0)$. Constants with subscripts $B,J$
may also depend on the fixed smooth bounds.

\paragraph{The new edge.}
Each set of transformed normals has maximum angular gap
$\omega=O_{B,J}(s)$, including the omitted interval.
For $x$ measured from the corresponding projected tip,
\[
    0\le |x|-\max_j n_j\cdot x\le \tfrac12\omega^2|x|,
    \qquad \left|n_j-\frac{x}{|x|}\right|\le\omega
                      \quad(j\text{ active},\ x\ne0).
\]
On $1/4\le\rho\le3/4$ the difference of graph times is
therefore $1-2\rho+O_{B,J}(s^2)$. Its radial and angular
derivatives are $-2+O_{B,J}(s^2)$ and $O_{B,J}(s)$ on every
piece, since the radial loss is quadratic in the angular error.
Solving on each piece gives intersection radius
$1/2+O_{B,J}(s^2)$. The one-sided slopes of radius and time
are $O_{B,J}(s)$, including at all switches.

\paragraph{The surviving old edge.}
Compare first with the smooth vertex chart. Set $a=0$,
$c_0=2r(\phi_i)$ in place of $c$ and
$\kappa=r'(\phi_i)/r(\phi_i)$ in place of $\kappa_i$ in
the frame change of Proposition~\ref{prop:conemesh}.
Before the boost write the smooth cut as
\[
  (u,v,y)=c_0(-\xi^2 w,w-1,\xi w),\qquad
  w=\frac{1+f(\theta)}{1+\xi^2},\qquad \theta=2\arctan\xi .
\]
Here $f(0)=0$ by the choice of vertex, and
$\|f\|_{C^1}\le C\epsilon$ for $\|r-1\|_{C^1}\le\epsilon$
since the frame differs from the untilted one by $O(\epsilon)$.
Apply the hatted change of coordinates with the same $d_0$
and denominator $c_0$. Then
\[
  \hat\xi=d_0\xi,\qquad \hat\theta=2\arctan\hat\xi,\qquad
  2\rho=1-2\hat t=q(1+f),\qquad
  q=1+(d_0^2-1)\sin^2(\theta/2).
\]
These relations for radius and time hold for the old polygon
up to $O_B(s^2)$ in value and $O_B(s)$ in piecewise derivative
with respect to $\hat\theta$. Indeed $c-c_0$, the vertex shift
and the frame errors are $O(s^2)$ by \eqref{eq:conetilt} and
Proposition~\ref{prop:conemesh}. Apply that proposition to the
edges, using that the smooth angular map is a diffeomorphism
with derivative bounded below for fixed $B$. Thus the polygonal
map is increasing on every piece for small $s$.

Taking the inner edge commutes with this change of frame.
Projection after a boost is a homeomorphism on a one-Lipschitz
graph since the longitudinal spatial map has slope at least
the reciprocal boost factor. It carries the intersection of
the two enclosed regions to the intersection of their images.
Hence on every retained old piece $q(1+f)\le1+O_{B,J}(s^2)$.
With $D_0=d_0^2-1$ and $p=|\sin(\theta/2)|$ we have
$|f(\theta)|\le C\epsilon p$, so
$D_0 p^2\le C\epsilon p+O_{B,J}(s^2)$. Multiplying by $D_0$
and solving the quadratic gives
\begin{equation}\label{eq:boostedslope}
  D_0p\le C\epsilon+O_{B,J}(s),\qquad
  \left|\frac{\dd}{\dd\hat\theta}\big(q(1+f)\big)\right|
       \le C\epsilon/d_0+O_{B,J}(s).
\end{equation}
Indeed $|q'(\theta)|\le D_0p$, $\dd\theta/\dd\hat\theta=q/d_0$
and $1\le q\le1+C\epsilon+O_{B,J}(s^2)$. Thus
$|2\rho-1|+|\hat t|\le C\epsilon+O_{B,J}(s^2)$ on the old pieces
that survive. The estimates include both one-sided tangents at
a switch and extend to infinity by continuity. Thus $\epsilon$
can be chosen before the higher derivative bounds.

\paragraph{The chain of comparisons.}
In the starting frame both $D$ and $D(c)$ are near circles.
Choose finitely many decreasing $R'$ from $c$ to $R$ with
successive boost ratios close enough to keep both edges
admissible in each common frame. For the last pair $D(R),P$
use the inner frame since $d_0(R)/b\to1$. The projected order in each common frame
persists along the boost by the spacelike edge
inequality and the graph comparison, or by adding
the transformed separating inequalities as above.
At fixed mesh choose this finite chain before perturbing
any support. One can stop at $R'=(1+\eta)R$ with $\eta>0$
arbitrarily small. Every retained plane then holds strictly on
$P$, since its slack increases by $\eta R d^2$ in
\eqref{eq:innereven} and $d=0$ was omitted. The last boost
still overlaps the native frame of $P$.

\paragraph{Which edge is transported.}
The operation just described cuts back the \emph{closure}.
Impose a common change on the shared arc afterwards. In particular
the new arc need not satisfy the retained plane inequalities.
The next section checks the order after this operation for a regular
side. In \sect{sec:cutbalance} prior moves may change the lengths
of the arms. There we will cut back the current outer polygon on
its own odd cone before inserting the common change.

\section{Reducing a change on a regular side to bounded size}
\label{sec:sideresponse}

Here is the first use of Lemma~\ref{lem:innerpolygon}.
Take a constant profile. Repeated comparisons will reduce
the height of a local change relative to its side length.
This is the geometric step in the bound on \eqref{eq:fixedF}
proved in Theorem~\ref{thm:linearheight}.

\begin{lemma}\label{thm:sideresponse}
Use the frame of \eqref{eq:alignedvertices} at each regular polygon.
Choose a closed interval inside $(0,1)$. In either null plane
of an edge of $P_n$ change its straight
part over the interval by a continuous piecewise linear outward
null displacement of maximum ordinary length $d$ and sufficiently
small Lipschitz constant, leaving the endpoints fixed.
For each sufficiently large even $n$ one can transport
this change by successive ordered comparisons of sides to
a bounded range of large even sizes. A relative height
$d/L$ over a side of length $L$ in the original picture
becomes at most $C a_n d/L$. Throughout, the interval of
change stays in a fixed compact part of the side.
\end{lemma}
\begin{proof}
Let $m$ denote the current number of sides. By symmetry take
the side from vertex zero to one, and the plane containing
it and the next side. Straighten these supports by setting
\[
   U=u+2a_m y-a_m^2v,\qquad V=v,\qquad z=y-a_m v .
\]
The metric is $\dd U\,\dd V+\dd z^2$. The side is $U=V=0$,
$0\le z\le L$, and the polygon satisfies $U,V\le0$ by
\eqref{eq:alignedsupport}. On $U=0$ a displacement at fixed $z$
has ordinary length comparable with $|\Delta V|$, since
\begin{equation}
        (\Delta u,\Delta v,\Delta y)=(-a_m^2,1,a_m)\Delta V .
 \label{eq:sidevec}
\end{equation}

Up to scale the polygon is the construction of
Proposition~\ref{prop:conemesh} with $r=w_0=1$ and $m/2$
equally spaced normals. Indeed the marks and the intervening
vertices have spatial radius one, with respective times
$0,1-\cos(2\pi/m)$. The side length is $\sin(2\pi/m)$
and $\kappa_i=\zeta_i=0$. In the units of its current side
length $L$, apply Lemma~\ref{lem:innerpolygon} at zero
slide, with a fixed large $B$. We obtain a regular
polygon of size $n<m$ with $b=a_n/a_m\in[B,2B]$ and
side length
\[
                 l=L(1-\delta),\qquad
                 \delta=K(4\pi/m)^{4/3}.
\]
The inner side agrees through this length. Use the ordered
cutbacks of \sect{sec:cutbacks} to reach the native frame of
the inner polygon. First cut back, then attach the same profile
$g$ to each closure, leaving common straight margins at both ends.

All unchanged pieces still satisfy $U,V\le0$. The inner
polygon shares both supports, and each cutback point lies on
a segment from the odd tip to the original polygon. At the
tip $U=0$, $V=-c$. The square from such a piece to $(0,g(z'),z')$ is
\[
                 (-U)(g(z')-V)+(z-z')^2\ge0 .
\]
Two points in the changed part have square $(z-z')^2$.
Replacing the same interior interval on both edges by the
same small-slope graph preserves projected order, even when
$g$ exceeds the clearance from a retained plane. Taking $g=0$
off the interval also compares the polygon with the whole
straight line. The other three sides of a sufficiently long
rectangle are strictly spacelike to the polygon. Thus the
long reference is an outward comparison for each profile.

In each overlap frame use Lemma~\ref{lem:tailH} with transverse
legs in the straight margins and a middle segment in the free
inner strip. Under $\Lambda_d$ the coefficient $a_m$ becomes
$d a_m$, so $z$ is unchanged and \eqref{eq:sidevec} gives
the profile $g(z)/d$. Its slope only decreases. At $d=b$
we have $a_n=b a_m$. Relative to the new side length the
height acquires a factor $1/(b(1-\delta))$ and the positions
of both ends a factor $1/(1-\delta)$.

Stop in a fixed range of sufficiently large even sizes.
The ratios of successive sizes are bounded away from
one and infinity. Hence $\sum\delta$ is at most a
constant times the lower stopping size to the power
$-4/3$. Take this size large enough that the intervals
of change stay inside a common compact subinterval of
$(0,1)$. The product of the $1/b$ factors telescopes
to $a_m/a_{\rm stop}$ for the original $m$. This gives
the claimed $O(a_m)$ bound.
\end{proof}

%% file: 29-height.tex
\chapter{The cost of changing one arc}\label{ch:height}
\begin{chapterguide}
Theorem~\ref{thm:linearheight} removes the logarithm in the band cost on a
regular side. Compare with small polygons on either side of a general cut.
Aligning two straight margins gives Theorem~\ref{thm:shortarc},
a cost of order $s^2$ on an arc of length $s$.
\par\smallskip
\road{sec:linearheight}{A linear height bound at a single spin law}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:localcaps}{A local comparison on either side of a cut}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:fixedcaps}{Changing an entire short arc at an individual law}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:scalecurve}{Replacing a short part of a polygon}.
\end{chapterguide}

\section{A linear height bound at a single spin law}
\label{sec:linearheight}
The straight-band bound above contains a logarithm of
the inverse height. We remove it for changes within a side
by repeating a smaller comparison. The linear dependence is
essential because we differentiate at fixed angular mesh.

\begin{theorem}\label{thm:linearheight}
Let $P_n(L)$ have sufficiently large even size $n$ and
spacelike side length $L$. Measure heights and slopes in the
alternating-time frame of \eqref{eq:alignedvertices}.
On one side take a nonnegative piecewise linear outward change
$g$ of height at most $d$ in either null plane. Assume a sufficiently
small slope and support in a fixed compact subinterval of the
open side in relative coordinates.
Then
\begin{equation}
   0\le F_{\mathbb P,P_n(L)}(w;0,g)\quad\text{a.e.},\qquad
     \|F_{\mathbb P,P_n(L)}(\cdot\,;0,g)\|_J
                                  \le C_J a_n d/L .
 \label{eq:linearheight}
\end{equation}
The constants may depend on the compact interior interval
of the side, and are uniform in $n,L,d$ and $\mathbb P$.
\end{theorem}

\begin{proof}
Take $d=\max g$, so $d/L$ is bounded by the slope assumption.
Apply Lemma~\ref{thm:sideresponse} with actual lengths.
At a step comparing $m$ with $n<m$, the relative
height acquires the factor $1/(b(1-\delta))$.
At each link of \sect{sec:cutbacks} use the same long
reference for the two ordered closures. Corollary~\ref{cor:fixedline}
compares the costs in this frame, then transports the second
cost to the next frame. Each boost requires only the two
overlapping frames for that intermediate closure. Thus the cost
is nonnegative by the supporting-line comparison and bounded
above by the transported cost in the stopping range.
The total factor on relative height is
$O(a_m)$ for original size $m$.

Change units to give the stopping side length one. The spin
law in the new units still belongs to $\mathcal K$. Straighten
the side, with supports $U,V\le0$, spacelike parameter $z$ and
displacement $g$ on $U=0$ in the $V$ direction. If
$d_0=\max g$, we have $d_0\le C a_m d/L$. We will bound the
cost by $C_J d_0$ using repeated increments of a single fixed
profile. The case $d_0=0$ is immediate.

Let $P$ be a stopping polygon. Take a smaller homothetic
copy $D$ with centre of homothety in the interior of its
side and fixed ratio $\lambda<1$ sufficiently close to
one. Its side contains the given interval strictly in
its interior. Take a polygonal cutoff $\chi$, supported
in the interior of this shorter side, equal to one in
a neighbourhood of the interval, $0\le\chi\le1$. Let
$D(t)$ have the change $V=t\chi$ on this side. For all
sufficiently small $t\ge0$ we have the edge order
\begin{equation}
                 D(t)\ \le\ P+(0,t,0)
                    \quad\text{in }(U,V,z).
 \label{eq:heightinside}
\end{equation}
In fact the two incident supports of the translated
polygon are $U\le0,V\le t$ and hold on $D(t)$. All other
supports have a fixed strict margin on $D$ before
translation, by homothety and strictness at the centre
of homothety. They retain the inequality for small $t$.
The two-support argument of
Lemma~\ref{thm:alignedpolygons} gives the order. The
closures have their common arc at level $t$ through
the interval and the margins inside the plateau. The
small increment there by $g$ is the same in both pictures.
It is outward on their plane. In particular the only
outer arcs that need comparison with one another away
from this common change are those of
\eqref{eq:heightinside}. One can also check order after
the common change directly. Against points in the same
plane use the transverse separation, and from an interior
compact portion of the side there is a strict spacelike
gap to the rest off that plane. For the latter, at zero
height possible equality uses one of the two incident
supports. On either support the two consecutive edges
project in order with unit speed in its transverse
coordinate, so equality with an interior point of the
side occurs only at that point.

For every nonnegative profile on the short side with the
stated small slopes and unchanged end intervals the
relative cost increases with the profile. Indeed the
unmodified part of $D$ lies in $U,V\le0$, and a long
comparison can use $U=0$ with nonnegative $V$ and the
common zero tails. Thus the sign follows from
Corollary~\ref{cor:fixedline}. By addition and order,
for $t+d_0\le t_0$ with $t_0>0$ sufficiently small, we get
almost everywhere
\begin{align*}
 F_{\mathbb P,D}(w;t\chi,(t+d_0)\chi)
 &\ge F_{\mathbb P,D}(w;t\chi,t\chi+g)\\
 &\ge F_{\mathbb P,P}(w;0,g).
\end{align*}
The second inequality uses \eqref{eq:heightinside} and
translation invariance, including the freedom of return
on the long reference. The first uses $g\le d_0\chi$.
The stopping sizes form a finite set. We may fix $\lambda,\chi$
and $t_0$ there, since all transported changes stay in one compact
interior interval. Choose the original size sufficiently large
that $d_0\le t_0/2$, using the bounded initial height ratio $d/L$.
Sum over $t=i d_0$, $0\le i<\lfloor t_0/d_0\rfloor$, and use
monotonicity for the last fraction. This gives
\[
 0\le F_{\mathbb P,P}(w;0,g)
       \le \frac{2d_0}{t_0}\,F_{\mathbb P,D}(w;0,t_0\chi).
\]
The right-hand profile is fixed. Its cost is bounded in
$L^1(J)$ uniformly over the compact space of laws by the
continuity in Corollary~\ref{cor:fixedline}. This proves
\eqref{eq:linearheight}.
\end{proof}

\section{A local comparison on either side of a cut}
\label{sec:localcaps}
Write $w$ for the dilation variable of
Theorem~\ref{thm:fixedgap} so that $u=x+t$, $v=x-t$ can
again denote the two null coordinates. All norms below
are in $L^1(J,\dd w)$ for a fixed compact interval in
$(0,\infty)$. Constants can depend on $J$. They are
uniform in $\mathbb P$ and under a common change of physical
lengths by \eqref{eq:fixedunits}.
In this section the constants can depend on fixed geometric
bounds. We work on shapes of macroscopic size one. The large
parameter in a local comparison will be the number of sides of
a small auxiliary regular polygon. The comparison will apply
to cuts that are not convex.

\subsection{Individual lattice costs}

Write $[S(D)]$ for the mean of $S^\circ(D)$ in
Theorem~\ref{thm:fixedgap}, with the following convention. Its
length unit is $wN$, its cell size $N/r$, and the bracket
takes the placement mean at fixed $w$, including both
time orientations and a small preliminary boost with
rotation invariant bounded density. Use the same boost
distribution on each finite list. Assign the planes and
homogeneous vertex extensions as after
Lemma~\ref{lem:tailH}, before transport, with the
assignment on a straight piece depending only on its
direction. The local equality convention applies to
the actual cell selections by Lemma~\ref{thm:cellslit}.
Different applications can use narrower end squares
at fixed geometry. We write
\[
     \mathfrak b(Y)=\limsup_{r\to\infty}
                   \limsup_{\substack{N\to\infty\\ X_N\to\mathbb P}}
                            \|Y\|_J .
\]
One can take this along each given realizing sequence.
All assertions below will be uniform in that choice.
An estimate on $\mathfrak b$ of a difference need not
define the two terms in isolation.

\subsection{The opposite side}

\begin{lemma}[Exterior comparison]\label{lem:outsidecap}
Let $D_i,V_i$ be bounded disks as in Lemma~\ref{lem:tailH},
on opposite sides of the same local arc $A_i$ for $i=0,1$.
The change $A_0\to A_1$ is outward for $D$ and inward for $V$
in edge order. Assume $D_i$ is ordered inside the closed
exterior of $V_i$, with a common local slit on the $D$ side.
Keep the same straight margins and time assignments there.
For $d_D=[S(D_1)]-[S(D_0)]$ and $d_V=[S(V_1)]-[S(V_0)]$,
\begin{equation}\label{eq:outsideorder}
                   \mathfrak b\big((d_D-d_V)_-\big)=0 .
\end{equation}
For profiles $g_i$ in one null plane this gives
\[
 F_{\mathbb P,D}(w;g_0,g_1)+F_{\mathbb P,V}(w;g_1,g_0)\ge0
                            \qquad\text{for a.e. }w ,
\]
using the local inside of each bounded disk.
\end{lemma}

\begin{proof}
With $E_i$ the closed exterior of $V_i$, these are precisely
the ordered choices of Lemma~\ref{lem:oppositeframes}.
Use that lemma in the final lattice frame. Complement symmetry
identifies $d_D-d_V$ with the placement mean of $Y_{N,r}$.
By convexity of the negative part and \eqref{eq:exteriorsign},
$\|(d_D-d_V)_-\|_J$ costs at most $C_J r^{-\epsilon}$ in upper
limit as $N\to\infty$. Send $r$ to infinity to obtain
\eqref{eq:outsideorder}.

For the second assertion take opposite long rectangles $R,R'$ with the same
local returns and tail length $K$. With all increments in
the original direction write
\[
    d_D-d_V=(d_D-d_R)+(d_{R'}-d_V)+(d_R-d_{R'}).
\]
By Theorem~\ref{thm:fixedgap} the first two differences
have limits at fixed $K$. As $K$ increases these approach
the stated $F$ values, while the last difference costs
$O_J(\psi(e/K))$ for fixed profile height bound $e$ by
Corollary~\ref{cor:fixedline}. This proves the assertion.
\end{proof}

\subsection{Comparing with two small regular polygons}

Here is the local geometric hypothesis. Use a fixed small
chart with the positive $x$ direction outwards. Use $y$
along a straight spacelike tangent and $u=x+t$, $v=x-t$.
The near part of the cut and every version being compared
are graphs in $y$, with
\begin{equation}
       |u(y)|+|v(y)|\le A(r^2+y^2),\qquad |y|\le r_0 .
 \label{eq:capquadratic}
\end{equation}
They have a common small slope bound. The rest of the boundary
has fixed clearance and a strict spacelike gap from the origin
of the chart. Require the radial and slit hypotheses of
Lemma~\ref{lem:tailH}.
For near circles these follow locally from the slope bounds
of Definition~\ref{lem:tailscale}, without a null turn condition.
Rectangular closures as in Lemma~\ref{lem:tailH} are allowed too.
Here $r\downarrow0$ and $A,r_0>0$ are fixed. Assume $u=0$
throughout $|y|\le r$ and $\operatorname{Lip}(v)\le A r$ there.
The polygonal graphs may have arbitrarily many vertices.

The following test for edge order will also be used in the
next section. Suppose an auxiliary point $(X,y,T)$ satisfies
\begin{equation}\label{eq:pointgap}
              x(y)-X\ge 2|t(y)-T|.
\end{equation}
Then the time inequality holds against the whole chart. For
$y'$ in that chart the small slopes give
\[
 |t(y')-T|\le\tfrac12|x(y')-X|
       +\big(\tfrac12\operatorname{Lip}(x)+\operatorname{Lip}(t)\big)|y'-y|
 \le\tfrac12\big(|x(y')-X|+|y'-y|\big).
\]
Use the fixed clearance against points outside the chart,
taking the auxiliary disk sufficiently small.

\begin{proposition}\label{prop:localplane}
For a change of the graph within the plane
supported in $|y|\le \eta r$ with fixed $0<\eta<1$ one has
\begin{equation}
                \|F_{\mathbb P,D}(\cdot\,;g_0,g_1)\|_J\le C_A r^2 .
 \label{eq:localplane}
\end{equation}
Here and below dependence on the other fixed geometric
bounds and $\eta$ is implicit. Consequently two versions of the
remote closure give the same bound with a factor two on
the mixed difference, without an order on the closures.
\end{proposition}

\begin{proof}
We first treat an ordered change in $|y|\le s/20$, where
$s=\epsilon r$ for a small absolute $\epsilon>0$. Fix a
small $\rho>0$ in terms of the chart bounds. Take $P_n(s)$
with native spatial circumradius $R=s(c_n+a_n)/2\in[\rho,2\rho]$
by choosing $n$ even of order $\rho/s$. Use an asterisk for
the native chart of \eqref{eq:alignedvertices}. Straighten the
first side and lower it by putting
\begin{equation}\label{eq:sidechart}
 \begin{split}
       u&=u_*+2a y_*-a^2 v_* ,\qquad v=v_*-M r^2,\\
       y&=y_*-a v_*-s/2,\qquad a=a_n,\quad M=4A+1 .
 \end{split}
\end{equation}
This motion preserves $\dd u\,\dd v+\dd y^2$. Its linear
part differs from the identity by $O(s/\rho)$. By the two
incident supports, $u\le0$, $v\le-Mr^2$ on the entire polygon,
with equality in both on the side $|y|\le s/2$.

Copy the given graph on $|y|\le s/4$. Continue it down to the
straight side by $|y|=5s/12$, staying below the given graph in
$u=0$. On each return take the maximum of $-Mr^2$ and the
value at $|y|=s/4$ minus $C_A r$ times distance from that end.
This works for $C_A$ large by the Lipschitz bound. Each of
the two modifications is a nonnegative displacement of size
$O_A(r^2)$ supported in the interior of the side.

\paragraph{Order on the entire polygon.}
At an unmodified point put $D_*=-x_*$. Its projection lies
in the native circumdisk, hence
\[
  0\le D_*\le 2R,\qquad y_*^2\le 2R D_*,
    \qquad |t_*|\le as .
\]
Consequently $|y-y_*|\le C s$, and \eqref{eq:sidechart} gives
\begin{equation}\label{eq:diskdepth}
 |u+D_*|+|v+D_*|\le
     C\big(s^2/\rho+s\sqrt{D_*/\rho}\big)+M r^2 .
\end{equation}
Where $D_*\ge r^2/(64\rho)$, division by $D_*$ bounds the
right side by $C(\epsilon^2+\epsilon)+64M\rho$. Take this at
most $1/8$. At the same $y$ the given graph satisfies
$|u(y)|+|v(y)|\le A(r^2+y^2)\le C_A\rho D_*$
by the circumdisk bound. Take this at most $D_*/8$ as well.
Thus \eqref{eq:pointgap} applies, including on the back.

Where $D_*<r^2/(64\rho)$ we have $|y_*|\le r/4$, hence
$|y|\le r/2$ for small $\epsilon$. For $|y'|\le r$ the two
coordinates of the given graph are $0$ and $v(y')\ge-Mr^2$.
The supports give $\Delta u\,\Delta v+(\Delta y)^2\ge0$.
On the modified side the same conclusion follows from
$\Delta u=0$, and at equal $y$ the profiles are ordered by
construction. For $|y'|>r$ in the chart use
$|y'-y|\ge r/2$. The time gap at $y$ is $O_{A,\rho}(r^2)$
and grows at most by $\operatorname{Lip}(t)|y'-y|$. This proves edge
order for each alternative. The short changes preserve the
radial charts and inner strips since their slopes are $O_A(r)$.

\paragraph{The two bounds.}
Write $P$ for the straightened polygon and $b_i$ for the
two nonnegative profiles measured from its original side.
On the common arc $b_i=g_i+Mr^2$. By order and additivity
in Corollary~\ref{cor:fixedline}, almost everywhere
\[
  F_D(g_0,g_1)\le F_P(b_0,b_1)
       = F_P(0,b_1)-F_P(0,b_0) \le F_P(0,b_1).
\]
For the last sign and the bound on the right transport back
by \eqref{eq:sidechart}. The height is $O_A(r^2)$ in the
native frame and the spacelike parameter on the side changes
only by translation. Theorem~\ref{thm:linearheight} gives
$\|F_P(0,b_i)\|_J\le C(s/\rho)O_A(r^2/s)=O_A(r^2)$.

On the opposite side build the same polygon with the change
reversed. In this case the original disk is inside the closed
exterior of the modified polygon. Lemma~\ref{lem:outsidecap}
bounds $-F_D(g_0,g_1)$ above by that polygon's increment, which
has the same upper estimate. This proves the norm bound for
ordered changes. For unordered changes pass through the minimum.

Finally cover $[-\eta r,\eta r]$
by a bounded number of intervals of the size used in
the first comparison, with local radius a small fixed
multiple of $(1-\eta)r$. Recentre at the midpoints.
The bounds hold with changed fixed constants, since the
transverse shifts are $O(r)$ and the heights are $O_A(r^2)$.
For an ordered pair write its excess as the maximum of
nonnegative polygonal functions supported in the intervals.
For example take trapezoids equal to $C_A r^2$ on a cover,
falling to zero in the remaining margins, and cap each at
the excess. Add these functions by successive maxima so
every changed slope remains $O_{A,\eta}(r)$. Each step has
the required support. Summing gives \eqref{eq:localplane}.
\end{proof}

\subsection{Starting from a straight interval}

\begin{corollary}\label{cor:localturn}
Use the local chart of Proposition~\ref{prop:localplane} with
ordered remote closures. Suppose initially $u=v=0$ on
$|y|\le r$. Change both coordinates on $|y|\le\eta r$, for
fixed $0<\eta<1$, with heights $O_A(r^2)$ and slopes $O_A(r)$.
Then the mixed difference has norm at most $C_{A,\eta}r^2$.
We assume the same small-slope presentations and margins
for all four cuts.
\end{corollary}

\begin{proof}
Choose $\eta<\eta_1<\eta_2<\eta_3<1$ and $h=\pm M r^2$.
First put $v=h$ on $|y|\le\eta_2 r$, returning linearly to
zero at $\eta_3 r$ on either side. Then put $u=h$ on
$|y|\le\eta_1 r$, returning to zero strictly before $\eta_2 r$.
Each step costs $O_{A,\eta}(r^2)$ by
Proposition~\ref{prop:localplane}, exchanging $u,v$ and
translating the plane for the second step.

For large fixed $M$ these two paths bracket the change in
edge order. On the central plateau both coordinate differences
have the same sign, so $\Delta u\,\Delta v+(\Delta y)^2\ge0$.
The returns have the same comparison with the original straight
line. Their transverse gap of at least $(\eta_1-\eta)r$ from
the change dominates the $O_A(r^2)$ time differences. Farther
out use the small slopes and fixed remote margins. By sign
and additivity for $H$ in \eqref{eq:tailH}, the desired
mixed cost lies between the costs from the line to these two
paths. This gives the bound.
\end{proof}

\section{Changing an entire short arc at an individual law}
\label{sec:fixedcaps}
We compare two changes by straightening them to the same path.
The number and positions of their corners may differ.

\subsection{Arbitrary arcs with straight collars}

In the local chart of \eqref{eq:capquadratic} with $s$ in
place of $r$, suppose the two alternatives are polygonal,
of extent $O(s)$ in $y$, with
\[
      |x|+|t|\le A s^2,\qquad |x'|+|t'|\le A s
\]
on this portion. At either end use a common straight collar
of length at least $c s$. The two collars need not be
collinear. Use the same alternatives on either of two
closures on the same side, with a common part extending
into both collars. Use the quadratic bounds and fixed
clearances of \eqref{eq:capquadratic} for the two closures,
and the radial and slit hypotheses of Lemma~\ref{lem:tailH}.
In particular the small slopes and free inner strip of
its local chart are available. Constants are allowed to
depend on the fixed bounds and $c$.

\begin{theorem}\label{thm:shortarc}
With these conventions,
\begin{equation}
              \|H_{\mathbb P}(\cdot\,;Q)\|_J\le C s^2.
 \label{eq:shortarc}
\end{equation}
The bound requires no order between the two alternatives
or between the two closures. It does not depend on the
number of corners in the changed part. For the estimate
one can also use a flat straight continuation with an
eventual rectangular closure of fixed size, provided
the same chart bounds hold.
\end{theorem}

\begin{proof}
\emph{An inner closure.}
We first reduce to ordered remote closures. Add a small
disk inside both, with the given alternatives across the front.
Use the circle of fixed radius $\rho$ centred at $(-\rho,0)$
and time zero, with negative $x$ pointing inwards. Keep
the arcs through part of their straight collars. On an outer
fraction of each collar use a single segment from that line
to the front of the circle, spanning a transverse distance
comparable to $s$. Use inscribed chords of length at most
$s$ on the rest of the circle. Centre the working interval
so that $|y|\ge c's$ on the two connectors. A shift of $O(s)$
in $y$ is harmless. Reserve shorter collars for the changes below.

Every vertex on the remaining circle has $-x\ge c''s^2/\rho$
by the choice of connectors. The chords retain this bound and
satisfy $y^2\le 2\rho(-x)$ throughout, since they lie in the
disk. Thus $A(s^2+y^2)\le C_{A,c}\rho(-x)$.
For sufficiently small $\rho$ this gives \eqref{eq:pointgap}
against each original graph. Both the horizontal gap and the
time difference interpolate linearly on a connector, since it
runs opposite a straight collar and starts with both gaps zero.
Hence \eqref{eq:pointgap} holds there too. The common front
has zero gaps. This proves edge order. The polygon remains
radial since the front changes have height $O_\rho(s^2)$
and slope $O_\rho(s)$. It satisfies the same local bounds
with changed constants. By additivity we can subtract the two
comparisons against this common inner closure.

\emph{Aligning the straight intervals.}
Let $L,R$ be the lines of the left and right collars.
Extend $L$ through the entire chart. On the working interval
and both collars it still has height $O(s^2)$ and slope $O(s)$.
For each alternative make the following two replacements.
\begin{enumerate}
\item Inside the right collar take an interval of length
comparable to $s$, leaving straight margins of that order
on both sides. Replace its middle third by $L$ at the same
$y$ coordinates and use straight connectors on the outer
thirds. This change starts on $R$.
\item The path now contains two intervals of $L$ on
opposite sides of the original change. Straighten everything
between their midpoints to $L$. The resulting path is
the same for both alternatives.
\end{enumerate}

Use the first change forwards and the second backwards.
Straighten the starting line by a rotation and boost of
size $O(s)$ and a normal translation of size $O(s^2)$.
The change is supported in a span $O(s)$
with unused straight margins at least $c''s$ on both sides.
Thus we can centre the span and use Corollary~\ref{cor:localturn}
with $r\asymp s$ and a fixed $\eta<1$. The connectors satisfy
the same height and slope bounds by their lengths.
The frame changes preserve \eqref{eq:capquadratic} since
$s|y|\le(s^2+y^2)/2$. All modifications are common to the two
closures and leave the connectors to the inner disk fixed.
The same gaps therefore preserve order, radial charts and the
inner strip. Use the outer margins for additivity and the
smaller ones for the individual bounds, by
Theorem~\ref{thm:fixedgap}. The four bounds per ordered
comparison give \eqref{eq:shortarc} regardless of the
number of intervening corners.
\end{proof}

\subsection{Comparison of individual lattice costs}

\begin{corollary}\label{cor:shortclosure}
Let $d_D=[S(D_1)]-[S(D_0)]$ be the cost
of a change as in Theorem~\ref{thm:shortarc}. Translating
the common local data and using any other admissible
closure $D'$ with those data, even on the opposite side,
gives
\begin{equation}
                      \mathfrak b(d_D-d_{D'})\le C s^2.
 \label{eq:shortclosure}
\end{equation}
The prescription on the common pieces, including the two
margins, must agree up to translation. Moreover $d_D-d_{D'}$
has a limit in $L^1(J)$ continuous in the spin law and
in the edges at fixed margins. The limit is independent
of the matching prescription and invariant under admissible
common changes of frame. These limit properties hold also
for any fixed compact change between straight margins allowing
the two returns to a common line used below.
\end{corollary}

\begin{proof}
With the same local side use translation invariance and
Theorems~\ref{thm:fixedgap} and \ref{thm:shortarc}. For
opposite sides first change each continuation to a
rectangle of fixed size, closing on its original side.
In a chart with the reference tangent horizontal continue
the two common end lines back to the horizontal tangent
over lengths comparable with $s$ and keep the rest straight.
This departure from the tangent has size $O(s^2)$ and
slope $O(s)$ in both space and time. For the limit assertion
alone, bounded height with admissible slopes suffices. Use the same return
on the two rectangles. Close the rectangles at a large
distance $K$ with tails of length $K$. On each side the
bound \eqref{eq:shortarc} for comparison to such a rectangle
is uniform in $K$. Indeed the auxiliary disk and the local
quadratic bounds in that proof stay fixed. The remote
clearance only improves. Apply Corollary~\ref{cor:fixedline}
in a square of size comparable to $K$ to the two opposite
rectangles. Its error is $C_J\psi(C s^2/K)$.
Use the tangent plane on the straight tails in the
sense of any one admissible affine assignment there.
For precision, the local extensions at the intervening
vertices can be retained inside the band by choosing
their neighbourhoods sufficiently small at the fixed
geometry. Away from that neighbourhood continue to the
affine graph of the tails within width $C s^2$ by the
cutoff of Lemma~\ref{lem:wholeband}. In a transported
chart the reference line and its plane are transported
together. Thus the slope density hypothesis is satisfied
in the lattice placement mean. Let $K$ increase to give
\eqref{eq:shortclosure}.

For fixed compact data the opposite-rectangle error is
$C_J\psi(C'/K)$, locally uniformly at fixed margins.
At each fixed large $K$ the two remaining comparisons
on the same side have continuous limits by
Theorem~\ref{thm:fixedgap}. Their difference is Cauchy as
$K$ increases, uniformly in the law. Transport the two
rectangles, line and returns together to obtain invariance.
This proves the limit assertions without taking a limit
of either individual cost.
\end{proof}

\section{Replacing a short part of a polygon}
\label{sec:scalecurve}
Use $D_n$ for the regular polygon of even size $n$ with
spatial circumradius one, $n$ sufficiently large. Its side
length and one other useful factor are
\begin{equation}
        l_n=\frac{2}{c_n+a_n}=\sin(2\pi/n),\qquad
           d_n=c_n l_n=\frac{2}{1+a_n^2}.
 \label{eq:scaleside}
\end{equation}
A displacement $h$ of the even supports of $zD_n$ therefore
increments its radius by $h/d_n$, up to a time translation.

\subsection{Changing the mesh of a smooth curve}

Let $\Gamma$ be a smooth curve as in Definition~\ref{lem:tailscale}
for the radial and time bounds, with a fixed bound on the
second derivatives. For an approximation $D_s$ suppose
its straight segments subtend angles in $[c s,C s]$ at
the spatial centre, and in polar coordinates its positions
and its first derivatives on open pieces agree with those of
$\Gamma$ to $O(s^2)$ and $O(s)$ respectively. Such meshes
include those of Proposition~\ref{prop:conemesh}, as well
as the regular polygons of \eqref{eq:alignedvertices} with
spatial circumradius one, for $s=1/n$.

\begin{lemma}\label{thm:scaledmesh}
Two such approximations with steps $s$ and $s/2\le t\le s$
are connected by $O(1/s)$ local replacements. Each replacement
leaves straight margins of lengths comparable to $s$. In the
frame straightening the tangent both alternatives have
position error $O(s^2)$ and slopes $O(s)$. The number of
segments in each replacement is bounded.
\end{lemma}
\begin{proof}
Partition the parameter circle
into intervals of length between $A s$ and $2 A s$, with
$A$ large compared with the two upper spacing bounds.
Reserve an interval of length $A s/3$ centred at each
partition point. First change the interior between
successive reserved intervals, installing the second
path there and retaining the first one in the middle
of the reserved intervals. At each transition join the
two by a single straight spacetime segment, using an angle
gap comparable to $s$. To make the lengths explicit, at
each partition point use the two location ranges on
each side with angular distances
\[
            [A s/24,A s/12],\qquad [A s/8,A s/6]
\]
from the point. In the first choose a cut on the old
path and in the second a cut on the new one, each at
distance at least $c' s$ from a vertex on its own path.
This is possible by the spacing bounds. Join these cuts.
The first series of changes thus has straight margins
on the old path. Next replace the remaining old parts
and both connectors about each partition point by the
new path, with straight margins now on the installed
new parts. Each change has boundedly many segments and
all the needed lengths are bounded below by a fixed
multiple of $s$, on including short parts of the margins.

In the small frame straightening the tangent of $\Gamma$
at the middle of any of these changes, the two paths
have positions $O(s^2)$ off the tangent and slopes $O(s)$.
For the connectors this follows by the endpoint errors
and the lower bound on their span. On the whole local
chart the quadratic bound follows from the second derivative
bound and the mesh errors. All intermediate contours are
radial, with the free strip, small slopes and fixed remote
margins, by the bounds on $\Gamma$ and the same estimates.
\end{proof}

%% file: 30-normalization.tex
\chapter{Corner terms and the normalization of a disk}\label{ch:normalization}
\begin{chapterguide}
Doubling a disk cancels the term proportional to length. The table
\eqref{eq:finiteK} subtracts a local contribution at each corner. The two
passages through a square frame fix the remaining constant. For the
estimate under refinement go to Lemma~\ref{lem:cutA}.
\par\smallskip
\road{sec:framecuts}{Two openings in a polygonal frame}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:finitecorners}{Corner subtractions at bounded precision}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:cutprimitive}{One subtraction for every cut on the cone}.
\end{chapterguide}

\section{Two openings in a polygonal frame}
\label{sec:framecuts}
Mixed differences of two changes on a disk would miss
a common constant per boundary component. To recover it
we change the number of components. Cut two passages
through a square frame. With no passages the frame has
two boundary components. With one passage it has one.
With both passages it splits into two disks. The alternating
sum therefore counts a common constant with coefficient
$1+1-2-2=-2$. We first specify which combinations admit
a limit. All the regions in this experiment are horizontal
before the placement.
\subsection{A convention for convergence of combinations}

Use the cell means of Corollary~\ref{cor:shortclosure}, with
length unit $wN$ and cell size $N/r$. First send $N$ to infinity
at fixed resolution $r$, then let $r$ increase. Write
$Y\in\mathcal L$ if the combination $Y$ of such means admits a
continuous map $\mathbb P\mapsto f_{\mathbb P}\in L^1_{\rm loc}(0,\infty)$
such that on every compact interval $J\subset(0,\infty)$
\begin{equation}\label{eq:frameequiv}
   \lim_{r\to\infty}\limsup_{N\to\infty}
       \|Y-f_{\mathbb P}\|_{L^1(J,\dd w)}=0
                  \qquad\text{whenever } X_N\to\mathbb P.
\end{equation}
This is a vector space. Its members have unique limits because
each law in $\mathcal K$ is realized. We allow a further mean
over bounded parameters with a fixed distribution. Replacing
all lengths by $b$ times those lengths amounts to using $bN,br$
and sends the limiting law to $\mathbb P_b$.

The preliminary boost range can be taken as small as needed on a
fixed finite list. Use a common choice for all raw
cancellations, with rotation invariant smooth density,
a rotation in space and the two time orientations.

\subsection{An alternative to monotonicity in radius}

Consider horizontal simple polygonal boundaries, with
a finite number of components and holes allowed. In
a fixed small interval of an extra real parameter $p$,
move each oriented edge parallel to itself outwards
by $p$, continuing the intersections at consecutive
vertices. Outward is relative to the region being
used. Redundant collinear subdivisions can be kept.
Use an interval about zero sufficiently small that
all edge lengths remain positive and there are no
new intersections. Use its normalized Lebesgue
measure. Each region increases with linear clearance
in $p$. Indeed near a straight side use its supporting
line. At a vertex use the intersection of the two
moving half-planes at a convex corner and their union
at a reentrant corner. In these fixed local charts
every ball of radius less than the increase of $p$
about an earlier point is inside the later set.
Shrink the parameter interval if necessary using
the fixed nonincident distances. One may also use
a fixed positive multiple of this speed, or reverse
all the signs for an individual comparison.

We use separated changes with straight common margins,
a common slit of finitely many segments transverse at
its boundary ends and with fixed margins from the two
changing windows. The slit may have several components.
Require that after deleting a narrow tube of that slit
there are two separated groups of patches, one for each
window, also when one of these groups is disconnected.
In our applications the slit either crosses a common
strip completely or cuts off a short local arc. Its
ends are in straight intervals, with a fixed extension
past the crossings. One can use a slit varying Lipschitz
continuously in $p$ with uniform geometry. In the
local use any one of the four regions may instead be
radial with the common bounds of Lemma~\ref{lem:tailH}.
The same alternatives for the positive width comparisons
can be used for either of two different closures of
the same arc.

\begin{lemma}\label{lem:framemotion}
With this extra mean, the alternating sum
for the separated changes satisfies
\begin{equation}
                     [S_{10}]+[S_{01}]-[S_{00}]-[S_{11}]
                                      \in\mathcal L .
 \label{eq:framemotion}
\end{equation}
For two separated components the information also has
a limit in this sense if both admit the same strictly
increasing comparison in $p$. This includes a bounded
polygon against a closed exterior with a positive gap.
All conclusions allow first making a sufficiently small
common boost and using its transported affine assignment.
\end{lemma}

\begin{proof}
We can compare the two grids in a \emph{single} placement.
Only convergence of the mean is needed. Project the affine
graph in the lattice frame after the common boost, before the
dilation by $w$. Its time $f$ is affine on the whole working
region and can be cut off far away. Write $\kappa$ for its slope.

\paragraph{One lift for both grids.}
At each transverse end place one square at distance $s$
in from the crossing, with half-width $cs$ small enough for
interior clearance. In coordinates $z$ along and normal to the
slit, subtract $\nabla_z f\cdot C_{cs}(z)$ from the time, using
\eqref{eq:slitclip}. This makes the middle half horizontal.
The resulting time $g_p$ satisfies, uniformly in $s$,
\begin{equation}\label{eq:frameplateau}
 \|g_p-f\|_\infty\le C\kappa s,\quad
 \operatorname{Lip}(g_p)\le C\kappa,\quad
 \|g_p-g_{p'}\|_\infty\le C\kappa |p-p'| .
\end{equation}
Indeed the crossing, centre and axes are Lipschitz in $p$
by transversality and the length bounds. Thus on the bounded
working region $z$ varies by $O(|p-p'|)$ and $\nabla_z f$
by $O(\kappa |p-p'|)$. Use the unit Lipschitz bound on $C_{cs}$.

Apply Lemma~\ref{thm:cellslit} with one end disk at every crossing.
On each original half square the affine plane is transported
before the uniform rotation. Its slope has the bounded density
of \sect{sec:exactgap}, uniformly in $p$. Thus \eqref{eq:bandradius}
costs $C s\log(2r)$ for all ends together at resolutions between
$r$ and $r^2$. Open the horizontal intervals on $g_p$. For
the remaining middle arcs $M_j$ use the chain rule
\[
 I\Big(\bigcup_j M_j:Z\Big)
      \le\sum_j I\Big(M_j:Z\cup\bigcup_{i<j}M_i\Big),
\]
where $Z$ comprises the exterior, the initial pieces and the
windows of \eqref{eq:slitexcess}. Different slits have fixed
positive separation. Thus \eqref{eq:polymergap} still holds,
and Theorem~\ref{thm:graphthinpower} costs $C\eta^\lambda$.
This gives \eqref{eq:fixedremove} for the two groups, including
disconnected groups.

\paragraph{Positive width.}
Work in the projected plane. At fixed $w$ vary $p$ and the
width $h\in[b,2b]$ along $(1,-a)$. Let $J_p$ be the extended
slit, with all components included. For $\tau>0$,
\[
 \dist(x,J_{p+\tau})-(h-a\tau)
   \ge \dist(x,J_p)-h+(a-C)\tau
\]
by the Hausdorff displacement. Take $a>C+1$. Every point of
either earlier piece stays on its side, since the inequality
holds throughout the move. It gains linear clearance from the
tube and from the outer and hole boundaries by the parallel
motion. The spatial projection of the original plane is linear
and bi-Lipschitz. Thus a point outside the later piece has
distance $d\ge c_0\tau$ from this point before dilation by $w$.
Their times differ by at most $C\kappa(d+\tau)$ by
\eqref{eq:frameplateau}. A small enough boost gives the strict
margin for \eqref{eq:widthsqueeze}.

Use $\tau=D/r$, with $D$ large enough to absorb the cell
uncertainty uniformly on $J$. Both parameter translates fit
for $1/r=o(b)$ and a closed averaging interval inside the range
of motion.
For a radial member use \eqref{eq:widthsides} in scale and
width at fixed $p$ instead. Each pair may use its own direction
in \eqref{eq:widthmean}. The gap is at least $c b$ and the
total boundary length is bounded, so Corollary~\ref{cor:graphboundary}
gives $C/b$ as in \eqref{eq:fixedwidth}. After averaging the
width the error is $C_J/(r b^2)$. The same squeeze gives
continuity in the law at fixed width interval.

With $b,s,\eta$ chosen as in \eqref{eq:twoslits}, one averaged
continuum sum approximates both cell means for $r\le r'\le r^2$
to upper error $C_J r^{-\epsilon}$ in $L^1(J)$. Sum at dyadic
resolutions and compare in between to obtain \eqref{eq:frameequiv}
and continuity.

For two separated components use the strict comparison
directly, with no slit cost and fixed positive gap.
For an exterior use Theorem~\ref{thm:timebands}
for the upper and lower comparisons and the purity
formula there. Only the bounded member enters the
dimension estimate. Removal of the edge subtractions
from these informations is exact for sufficiently
large resolution, by \eqref{eq:hexretain}. The
estimate \eqref{eq:widthmean} without a width variable costs
$C/r$ in first mean,
and the same continuity proof applies.
\end{proof}

In local uses we also allow a wider horizontal graph chart
than in Section~\ref{sec:straighttails}. Specifically all
oriented segment directions can lie in a fixed compact
part of an open semicircle, so that their spatial slopes
in a common chart have a finite bound. Take a small
positive clearance past the two ends and a free strip
behind the graph. For an arc of a simple polygon over
a fixed interval this can be arranged locally by taking
a polygonal line just inside and parallel in the graph
coordinates, with two transverse legs in the common
margins. For reference closures on that side one can
take a rectangle with top replaced by the short graph
and with centre far enough below it. Indeed for a
change over $|y|\le l$ of slope at most $A$ in graph
coordinates $(x,y)$, closing below $x=0$, use depth
and both widths greater than $10(1+A)l$ after
centering. The scalar product of the outward normal
of the graph with the vector from the centre is then
strictly positive, including for the two normals at
any break, by the graph formula. This gives the
radial hypotheses with fixed bounds. Use the horizontal
assignment before the boost. The allowed small
steepness in \emph{time} can be chosen after the
finite spatial bounds. Thus the slit comparison is
valid for such horizontal replacements as well.

\subsection{A change in the number of boundary components}

Start with the square $O=[-4,4]^2$ around the square hole
$I=[-2,2]^2$. Take the closed rectangles $A,B$ above and below
the hole, of full width eight. The two remaining bars have
width two and height four. Write $D_{ij}$ for the union of
$A,B$ and the bars selected by $i,j$ on the left and right.
Thus $D_{00}=A\cup B$, $D_{11}=O\setminus I^\circ$, and each
of $D_{10},D_{01}$ is a square with a rectangular notch.

Use the parallel motion above, so $O$ has half-width $4+p$
and $I$ half-width $2-p$. The passages always have the full
height of $I$. In particular $A,B$ remain rectangles.

\begin{center}
\begin{tikzpicture}[x=3.8mm,y=3.8mm,font=\small]
 \foreach \i/\j/\k/\name/\sign in
  {0/0/0/{A\,\cup\, B}/{-2},1/0/1/{D_{10}}/{+1},
   0/1/2/{D_{01}}/{+1},1/1/3/{O\setminus I^{\circ}}/{-2}}{
   \begin{scope}[xshift={\k*41mm}]
     \fill[link!15] (-4,-4) rectangle (4,-2) (-4,2) rectangle (4,4);
     \foreach \a/\b in {-1/\i,1/\j}{
       \ifnum\b=0
         \draw[ink,semithick] ({4*\a},-2)--({2*\a},-2)
                               ({4*\a},2)--({2*\a},2);
       \else
         \fill[link!15] ({4*\a},-2) rectangle ({2*\a},2);
         \draw[ink,semithick] ({4*\a},-2)--({4*\a},2)
                               ({2*\a},-2)--({2*\a},2);
       \fi
     }
     \draw[ink,semithick] (-4,2)--(-4,4)--(4,4)--(4,2)
         (-2,2)--(2,2) (-2,-2)--(2,-2)
         (-4,-2)--(-4,-4)--(4,-4)--(4,-2);
     \draw[densely dashed,link,thick] (0,4.35)--(0,1.65)
                                       (0,-4.35)--(0,-1.65);
     \node at (0,-5.1) {$\name$};
     \node[ink] at (0,0) {$\sign$};
   \end{scope}
 }
\end{tikzpicture}

\small The dashed slits separate the left and right changes.
The signed counts refer to boundary components.
\end{center}

\begin{proposition}\label{prop:framecuts}
At these moving boundaries, for any fixed
common scale, we have
\begin{equation}
        [S(D_{10})]+[S(D_{01})]
             -[S(A)]-[S(B)]-[S(O)]-[S(I)]\in\mathcal L .
 \label{eq:framecuts}
\end{equation}
\end{proposition}

\begin{proof}
Use two straight slits on $x=0$ across the two horizontal
bars, extended past both ends, and place the windows
on the left and right. This gives \eqref{eq:framemotion}.
In the $00$ term replace the union by the two separate
entropies, since the information of $A,B$ has a limit
by Lemma~\ref{lem:framemotion} with increasing $p$.
For the $11$ term take the complement. The two
components are now the inner square and the exterior
of the outer one. Their information has a limit by
the same lemma with \emph{decreasing} $p$. At the
lattice level the complement is formed on whole cells
and the same prescription is used on each boundary,
so the two entropy terms are exactly those displayed,
by the symmetry and cut formula of
Theorem~\ref{thm:hexentropy}. Boundary ties have
measure zero. This proves the proposition.
\end{proof}

\section{Corner subtractions at bounded precision}
\label{sec:finitecorners}

We subtract local corner terms at the given resolution.
We need convergence only for certain combinations, together
with a bound on their limits. Write $Y\sim Y'$ if $Y-Y'$ is,
up to terms vanishing in $\mathfrak b$ for every law and
realizing sequence, a finite linear combination of differences
\begin{equation}\label{eq:closurecost}
   d_D(P,Q)-d_{D'}(P,Q),\qquad
   d_D(P,Q)=[S(QD)]-[S(PD)] ,
\end{equation}
where $P,Q$ have the same straight margins, and $D,D'$
are admissible closures on either side. Matching data
may be translated. Each such difference has a limit
by Corollary~\ref{cor:shortclosure}. In the horizontal
charts with an additional parameter use
Lemma~\ref{lem:framemotion} for the same-side comparisons
in its proof. The opposite rectangles use a single
affine plane, so Lemma~\ref{lem:wholeband} still applies
at bounded spatial slopes. Thus $Y\sim Y'$ implies
$Y-Y'\in\mathcal L$. More importantly each use of
\eqref{eq:closurecost} in a chart at scale $s$ with
the bounds of Theorem~\ref{thm:shortarc} costs at most
$C_J s^2$ in $\mathfrak b$.

\subsection{A table of incoming and outgoing rays}

Take a chart in which all the directions in a local
calculation project monotonically along one straight
direction with slope bounded in absolute value. For
the horizontal calculations of Section~\ref{sec:framecuts}
use any fixed finite bound. In the nonhorizontal
calculations take the directions close to a common
horizontal direction with the small time slopes as
in Lemma~\ref{lem:tailH}. Give a spacetime direction
$e$ its fixed plane assignment through the segment,
using least slope before transport. Use the vertex
convention following that lemma. A direction always
refers to the direction in order of traversal,
independent of length.

Choose an incoming path for each direction $e$ in
a finite list, from a common starting point to zero,
ending on the straight ray of direction $e$. Similarly
choose an outgoing path of each direction $f$, from
zero to a common endpoint. The two sets of paths are
chosen independently, on the two sides of the
transverse coordinate zero. Require common straight
margins at their far ends. For instance after fixed
short lengths on the rays, return by straight pieces
to the common line in the chart and include intervals
on that line. Use a common large rectangular closure.
Let $M(e,f)$ denote the resulting single bracket.
Define the symmetric table
\begin{equation}
 K(e,f)=\tfrac12\big(M(e,f)+M(f,e)-M(e,e)-M(f,f)\big).
 \label{eq:finiteK}
\end{equation}
In particular $K(e,e)=0$. For each occurrence one may
use just the two directions in question.

\begin{lemma}\label{lem:finiteK}
The following identities hold modulo $\sim$.
\begin{enumerate}
\item The mixed difference in the two arguments of the
table $M$ is independent of the specified rays' lengths,
their continuations, and the common closure. It gives
the same mixed difference for incoming and outgoing
arcs in the given chart. One can also use changes at
either side of an arbitrary point of a path with the
same local data.
\item $K$ is independent of those choices and equals $M$
up to addition of a row function and a column function.
It is invariant under common multiplication of all
lengths by a positive number. For horizontal directions
$K(-f,-e)\sim K(e,f)$.
\item For a change of arc from one polygonal path to
another with the same two endpoints, correct its cost
by subtracting the change in the sum of $K$ over the
vertices, including the two junctions at the endpoints.
The corrected cost is independent of the two continuing
arms and of the more distant closure, including the
choice of the local side by taking complements.
\end{enumerate}
Here the closures of the actual paths must allow the
local slit comparison with straight margins. This
includes the horizontal offset mean of
Lemma~\ref{lem:framemotion} and the near circles of
Definition~\ref{lem:tailscale}.
\end{lemma}

\begin{proof}
To isolate the two arms at a junction, put
\[
 \partial M(e,e';f,f')=
        M(e',f')-M(e',f)-M(e,f')+M(e,f).
\]
Only the initial straight rays matter in this expression modulo
$\sim$. Indeed first move the common closure to a large rectangle
by \eqref{eq:closurecost} on the two row changes. To compare two
sets of paths, continue the far ends independently to common
margins on a larger rectangle. Retain an initial ray shorter than
both straight portions for each direction. Changing the rest of
one row path gives a change separated from both column choices
by the retained interval. Its contribution to $\partial M$ is
one term of \eqref{eq:closurecost}. Do this for both rows, then
for both columns. The argument also localizes the comparison
at any junction of an actual path. For a pair of directions
the permissible transverse axes form an interval. A small change
of axis admits common connectors and margins, so the comparison
works across overlapping charts. In particular a horizontal
pair may use either a narrow or a wide chart.

\paragraph{Removing the row and column.}
Since $2K(e,f)=-\partial M(e,f;e,f)$, this proves independence
of the table $K$, including under changes of length.
Choose the outgoing templates to be the central spacetime
inverses of the incoming ones with traversal reversed. Inversion
preserves the placement mean and interchanges $e,f$, reversing
the local side. By \eqref{eq:closurecost} on opposite sides,
$M(e,f)-M(f,e)$ is its own negative modulo $\sim$.
Hence for these choices
\[
                    K(e,f)\sim M(e,f)-\tfrac12 M(e,e)
                                            -\tfrac12 M(f,f).
\]
It follows that $\partial M\sim\partial K$ for all choices.
Equivalently with $N=M-K$ and a fixed direction $o$,
$N(e,f)\sim N(e,o)+N(o,f)-N(o,o)$. For horizontal directions
simultaneous negation is rotation by $\pi$, giving reversal
by symmetry of $K$.

\paragraph{Restoring the arms.}
Vary the incoming arm from $e$ to $e'$ at the left endpoint
of a replacement with first directions $f,f'$. Keep short
margins and make the four continuations on a rectangle.
The raw increment changes by $\partial M(e,e';f,f')$, the
junction correction by $\partial K(e,e';f,f')$. Thus their
difference is unchanged modulo $\sim$. Interchange the roles
at the right endpoint. Farther changes with the arms fixed
use \eqref{eq:closurecost} directly.
\end{proof}

In the lemma each family of local comparisons can be
chosen over a small interval of the additional parameter
$p$. The horizontal arm directions of the parallel
motion are fixed, and one can put the junction at zero
by translation at each $p$. For the comparison in $p$ undo
that translation on the actual disk, using invariance of the
placement mean. All reference comparisons
may use rectangles radial at fixed $p$, so there is no
condition on the speed of their artificial segments.
All hyperplane assignments for the actual cancellations
are chosen before the random boost.

\subsection{Reversing a path and doubling a disk}

For a simple polygonal disk $D$ define
\begin{equation}
             A(D)=2[S(D)]-[S(2D)]-
                       \sum_{v\in\partial D}K(e_v,f_v),
 \label{eq:finiteA}
\end{equation}
where the sum is over the vertices and $e_v,f_v$
are the two directions there. Use either traversal
for a horizontal disk.

\begin{lemma}\label{lem:finiteA}
Under a local replacement in a chart
of Lemma~\ref{lem:finiteK}, with both margins in the
chart, $A$ is unchanged modulo $\sim$. For paths of at
most $m$ segments this uses $O(m)$ terms \eqref{eq:closurecost}
with bounded coefficients.
\end{lemma}

\begin{proof}
Write $d(P,Q)$ for the change from path $P$ to $Q$ corrected
by the change of the sum of $K$, including both end junctions.
Use one symmetric table on the directions in this chart.
By Lemma~\ref{lem:finiteK} we may use any continuing arms.

\paragraph{One reversal.}
Let $P^*$ list the displacements of $P$ in reverse order,
without negating them. Choose equal straight continuing arms in
the chord direction. Central spacetime inversion about the chord
midpoint followed by reversal of traversal interchanges $P,P^*$.
The internal corner sum is unchanged by symmetry of $K$ and
the end corrections have the same sum. The placement mean
is invariant under this inversion. Restoring the local side
by \eqref{eq:closurecost} therefore gives
\[
                     d(P,P^*)\sim -d(P,P^*)\sim 0 .
\]
This works on any consecutive part of a path. Only the two
junctions need to be adjusted to use the chosen arms, costing
a bounded number of terms by Lemma~\ref{lem:finiteK}.
No boost invariance of a single corner is used.

\paragraph{Two copies.}
Changing one copy at a time gives $d(PP,QQ)\sim 2d(P,Q)$.
The corrections at the common joint telescope exactly.
Reverse the second copy of $P$, obtaining $PP^*$. If
$P=xR$ begins with the displacement $x$, the next step is
\[
               x\,\underbrace{R R^* x}_{\text{reverse}}
                      \ \longmapsto\ x x\, R R^* .
\]
Repeat on the remaining path. This pairs equal displacements
in at most $m$ reversals in all. They coalesce at zero cost
since $K(e,e)=0$. Every intermediate path is still a graph
in the same chart on a sufficiently large rectangle.
Do the same for $Q$. Thus
\begin{equation}\label{eq:pathdoubling}
                       d(2P,2Q)\sim 2d(P,Q).
\end{equation}
The corner sum on either doubled path agrees with its original
sum modulo $\sim$, using one change of template per corner.
Substituting in \eqref{eq:pathdoubling} gives the assertion for
$A$, with the stated count.
\end{proof}

\subsection{Connecting radial polygons}

We will need to change the shape of a polygon while keeping
one placement law. The following coordinates preserve straight
spacetime segments under interpolation.

\begin{lemma}\label{lem:radialpath}
Two horizontal radial polygons with fixed positive radius bounds
and a fixed Lipschitz bound are connected by finitely many
replacements of Lemma~\ref{lem:finiteA}. The same holds for
spacetime polygons with radius and time sufficiently close
to $1,0$ in Lipschitz norm. Intermediate turns can be arbitrary
in the corresponding charts. The slope allowances are independent
of the smallest angular gap.
\end{lemma}

\begin{proof}
Subdivide at the union of the vertex angles and add more
angles as needed. Write $R,T$ for the radius and time on each
polygon. By \eqref{eq:polarchord} linear interpolation between
their two functions $z=(1/R,T/R)$ is exactly
polygonal throughout. Inverting $z$ preserves fixed radius and
Lipschitz bounds up to fixed factors, and similarly for small
departures from $(1,0)$. Move one vertex at a time through a
sufficiently small fraction of the interpolation. By
\eqref{eq:polarchord} a partial step of size $\delta$ perturbs
the simultaneous path in Lipschitz norm by at most
$C\delta/\min(b-a)$. Take finitely many steps using this
fixed list.

For a move at angle $\alpha$, the projection of the oriented
spatial derivative on $n'(\alpha)$ is
\[
              R\cos(\theta-\alpha)+R'\sin(\theta-\alpha).
\]
By making the maximum gap small this is bounded below on both
incident segments and the two neighbouring segments. The two
alternatives with short margins are therefore graphs in one
chart, with small slopes in the near-circle case. Shorten the
steps and margins if necessary for a free strip, using the
positive radii and separation from the rest of this fixed
polygonal list. Each move is a single admissible replacement.
The minimum gap can affect the widths of the margins and the
number of steps, while the slope bounds stay fixed.
\end{proof}

\subsection{Determining the remaining constant}

\begin{theorem}\label{thm:finiteA}
One can fix a single boost distribution for which,
for every sufficiently large even $n$, the combination
\eqref{eq:finiteA} has a cell limit,
\begin{equation}
                              A(D_n)\in\mathcal L .
 \label{eq:finiteAresult}
\end{equation}
Here $D_n$ is the unit-circumradius polygon of
\eqref{eq:scaleside}. This assertion concerns each
fixed choice of the comparison templates in $K$.
\end{theorem}

\begin{proof}
Four of the six disks in Proposition~\ref{prop:framecuts} are
rectangles. We reduce $D_{10}$ to $O$ by two replacements of
Lemma~\ref{lem:finiteA}, and use reflection for $D_{01}$.
\par\medskip
\noindent\begin{minipage}[c]{.32\linewidth}
\centering
\begin{tikzpicture}[x=5.3mm,y=5.3mm,font=\small]
  \fill[link!12] (-4,-4)--(4,-4)--(4,-2)--(-2,-2)--(-2,2.5)
                --(4,3.5)--(4,4)--(-4,4)--cycle;
  \draw[ink,semithick] (4,2)--(-2,2)--(-2,-2)--(4,-2)--(4,-4)
                --(-4,-4)--(-4,4)--(4,4)--(4,3.5);
  \draw[link,very thick] (-2,2)--(-2,2.5)--(4,3.5);
  \draw[link,thick,densely dashed] (4,-2)--(4,3.5);
  \node at (1,0) {\footnotesize notch};
  \fill[ink] (-2,2.5) circle (1.2pt) (4,3.5) circle (1.2pt)
             (4,2) circle (1.2pt) (4,-2) circle (1.2pt);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.65\linewidth}
At $p=0$ traverse the notch from $(4,-2)$ to $(-2,-2)$,
then to $(-2,2)$ and $(4,2)$, with upward vertical margins.
First replace the top of the notch by the segment from
$(-2,5/2)$ to $(4,7/2)$, extending the left vertical side.
Both paths over this part, including the margins,
increase in $x+y$.

\smallskip
Now straighten the entire notch to the dashed segment.
On the three pieces of the tilted notch the increments
of $8y-x$ are $6,36,2$. This coordinate increases also
on the new straight segment and both margins.
\end{minipage}

\medskip
The shaded disk lies in both $D_{10}$ and $O$. In each chart
move its arc slightly inwards and join it to the common margins
by transverse legs. This gives the required slit. Under the
parallel motion the two endpoints of the tilted segment move
by $(p,(1-\sqrt{37})p/6)$. Thus it stays above the horizontal
one and the projection inequalities and vertical margins persist.
The closure comparisons therefore satisfy
Lemma~\ref{lem:framemotion}.

\paragraph{One fixed polygon.}
Centre each rectangle and connect it to a fixed fine regular
horizontal polygon $D_*$ of unit circumradius by
Lemma~\ref{lem:radialpath}. Rotate $D_*$ so its vertices and
those of each rectangle have distinct polar angles at $p=0$. With a fixed
further subdivision the minimum gap stays positive on a small
closed interval of $p$, so the same finite list of steps works.
These comparisons are radial at fixed $p$. Fix a single boost
law small enough for this finite family and for the uniform
slope bounds in the near-circle charts.

Apply \eqref{eq:framecuts} at sizes one and two. In the
combination of the $A$'s, the corner terms cancel up to
elements of $\mathcal L$. Indeed at most one of the two bar
choices affects the rays at each corner, so the same pair
of directions occurs with opposite coefficients. For the
hole use reversal in Lemma~\ref{lem:finiteK}. Consequently
\begin{equation}\label{eq:finiteconstant}
 A(D_{10})+A(D_{01})-A(A)-A(B)-A(O)-A(I)\in\mathcal L .
\end{equation}
Every term differs from $A(D_*)$ by an element of $\mathcal L$
by the replacements just proved. Their coefficients sum to
$-2$. Thus $A(D_*)\in\mathcal L$, and the mean in $p$ drops
out because $D_*$ is fixed. This is precisely where the change
in the number of boundary components is needed.

Use Lemma~\ref{lem:radialpath} again, now from $D_*$ to $D_n$
in spacetime. The alternating vertex times are $O(1/n^2)$ up to
translation and the time slopes are $O(1/n)$. Thus one fixed
$D_*$ and the same boost law work for every large even $n$.
This proves \eqref{eq:finiteAresult}.
\end{proof}

\section{One subtraction for every cut on the cone}
\label{sec:cutprimitive}

For a null turn the two rays in \eqref{eq:finiteK} can
be continued in their common null plane. In this case
one can remove the scale dependence of the corner
subtraction. We use $D_n$ as in \eqref{eq:scaleside}.

\subsection{A comparison at one null turn}

Use one straight line in the plane as reference, for
instance along the first ray, and make the compact
returns for the two incoming and outgoing choices
in that plane. The two paths on either side can be
taken as graphs of small slope in the transverse
spacelike coordinate. Close on a rectangle with both
tails and depth of order $A$ in this chart, and denote
\eqref{eq:finiteK} with these choices by $K_A(e,f)$.
We keep the assignment of the incident rays the same
as on the original polygon.

\begin{lemma}\label{lem:nullconstant}
At a fixed null turn use $\mathfrak b$
of Corollary~\ref{cor:shortclosure}. The following
limits are uniform in the spin law.
\begin{enumerate}
\item For $A'\ge A$ with the same compact returns,
$\mathfrak b(K_A-K_{A'})\to0$ as $A\to\infty$.
\item Two choices of the compact returns with identical
initial rays give the same subtraction up to an error
tending to zero in $\mathfrak b$ as $A\to\infty$.
In particular replacing the entire corner comparison
including its rectangle by its dilation by $b>0$ changes
the subtraction by such an error.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first assertion group the four terms into two
changes of compact profile. The difference on the two
rectangles for each change is bounded by
$C_J\psi(C/A)$ by Corollary~\ref{cor:fixedline}. For
the second assertion first use a common straight line
at infinity. Changing the incoming returns beyond
an unchanged interval to the vertex gives two mixed
differences with the outgoing changes. The changes
are separated by those intervals and are in one
null plane, so these differences tend to zero on
the long reference by the same corollary. Repeat
with the outgoing returns. Changing the straight
line used at infinity, if necessary, is the change
of straight direction in that corollary, applied to
each of the two compact costs, with fixed common
returns through the required margins first. For a
dilation use the original line and a fixed common
portion on each ray short enough to work at both
sizes. The comparison needs no estimate of a single
vertex at two different resolutions.
\end{proof}

\subsection{Passing from polygons to smooth cuts}

For a polygon $D$ with null turns on the route from a
regular polygon to a mesh of $\Gamma(r)$, put
\begin{equation}\label{eq:cutA}
 \mathcal A_{\mathbb P}(D;w)
  =\lim_{L\to\infty}\lim_{\rm cells}
   \left(2[S(D)]-[S(2D)]-\sum_{v\in\partial D}
                                      K_L(e_v,f_v)\right).
\end{equation}
Use the cell limit of \eqref{eq:frameequiv} on each
compact positive interval $J$ of the length multiplier
$w$. This multiplier is the same throughout, including
on all changes, returns and references. The table is
zero at a straight subdivision. When only an increment
is used, common corners outside the change cancel and
may be arbitrary admissible turns.

\begin{lemma}\label{lem:cutA}
The limits in \eqref{eq:cutA} exist. At
fixed geometry they are continuous in the law in
$L^1(J)$. For null-turn approximations of a smooth
cut with the position, slope and spacing bounds of
Lemma~\ref{thm:scaledmesh}, of step $s$, one has
\begin{equation}
 \sup_{\mathbb P\in\mathcal K}
 \|\mathcal A_{\mathbb P}(D;\cdot)
             -\mathcal A_{\mathbb P}(\Gamma(r);\cdot)\|_J
                                                  \le C_J s
                                         \label{eq:cutlimit}
\end{equation}
with a common limit for all such approximations.
On a constant profile of radius $a$ this is the limit for
the unit circle at $\mathbb P_a$.

At fixed mesh the increments under local replacements
with straight margins are independent of the admissible
presentation, covariant under the allowed frame changes
and reflections, and continuous in the vertices with fixed
margins and positive segment lengths. This includes a
middle mark becoming straight. The increment between two
cuts that differ only locally needs the null-turn
assumption only where their corners change.
\end{lemma}

\begin{proof}
\emph{Fixed meshes.}
Start from $D_n$ in Theorem~\ref{thm:finiteA}. In the coordinates
of Definition~\ref{lem:tailscale} use Lemma~\ref{lem:radialpath}
to reach the prescribed mesh. This includes nonuniform spacings
and sufficiently fine approximations in Lemma~\ref{thm:scaledmesh}.
At each step transfer the existence of the cell limit by
Lemma~\ref{lem:finiteA}. Use a single finite table at each
intermediate corner until it cancels. No null turn condition
is needed there. Use the prescribed $K_L$ at initial and final
null turns. Lemma~\ref{lem:nullconstant} gives the Cauchy bound
as $L\to\infty$, uniformly in the spin law.

\emph{Local increments.}
The difference for each replacement is, at finite $L$, a
sum of terms \eqref{eq:closurecost}, by the stronger
relation $\sim$ in Lemma~\ref{lem:finiteA}. These terms
are independent in the limit of the matching prescription
and covariant under common changes of frame, including
transport of the auxiliary rays and connectors. For the
initial and final corners one can choose the transported
null plane and rays by Lemma~\ref{lem:nullconstant}.
Thus a local increment can be calculated in a new frame
whenever its comparisons are admissible there. No separate
corner term has been transported through a limit.

For a spatial reflection first rotate to a lattice
axis, using the reflected assignments. Reversal of
traversal exchanges the incoming and outgoing choices
with their directions reversed and leaves the symmetric
combination \eqref{eq:finiteK} unchanged with the same
physical return paths. This gives the reflection statement.
For continuity keep short template rays of fixed length,
with the continuations on each side extended separately
to common fixed endpoints. Each term \eqref{eq:closurecost}
is continuous in the limit, with fixed separating margins.
Straight subdivisions can keep two copies of the same ray
with identical data. As two incident rays coalesce the
compact null returns may use one ray as reference and
converge to that straight line, regardless of which null
plane is used. The long-rectangle errors are uniform by
Corollary~\ref{cor:fixedline}. For moving polygons use
again the local steps at the vertices and then on the
sides. The tables at auxiliary vertices cancel. This
proves continuity including through a straight turn.

\emph{Cost of a replacement.}
For two meshes at comparable steps as in
Lemma~\ref{thm:scaledmesh}, each replaced portion has a
bounded number of segments with lengths between fixed
multiples of $s$. In the chart straightening the tangent,
all the slopes are $O(s)$ and departures from the tangent
are $O(s^2)$. We claim that the difference of the expressions
inside \eqref{eq:cutA} at each replacement costs $C_J s^2$
in $\mathfrak b$, uniformly for sufficiently large $L$.
For intermediate vertices use fixed finite tables which
cancel on summing.

Here are the margins for applying \eqref{eq:shortclosure}
to \eqref{eq:closurecost}. Doubling, reversing and inverting
the paths preserve the orders of the lengths, slopes and
departures because the segments are monotone in the same
transverse coordinate. Use short continuing arms of length
$c' s$ in all templates, with $c'$ less than one quarter
of the common lower length bound in units of $s$. Return
to a common tangent line over lengths comparable with $s$
and use a rectangle of fixed size and depth. When a row
is changed beyond its ray, the retained part of length
$c's$ separates this change from the outgoing one. The
column changes have the same margin. Between successive
charts of a corner the origins differ by $O(s)$ and
the directions by $O(s)$, so on this interval the change
of tangent costs only $O(s^2)$ in height. Hence the same
bounds apply to comparisons of the returns, also between
a template and its double using the shorter common rays.
All these curves obey \eqref{eq:capquadratic} with fixed
constants. At an original or final null turn take the two
rays and returns in their common null plane with one incident
line as reference. Replacing the rectangle by the long
one of $K_L$ costs at most $C_J s^2$ for each of the two
compact changes, uniformly in $L$, by
Corollary~\ref{cor:shortclosure}. Its inner comparison
circle and local constants stay fixed as the remote
clearances increase. The number of terms per replacement
is bounded by Lemma~\ref{lem:finiteA}. This proves the claim.

There are $O(1/s)$ replacements. After summing, take the
cell limit and then $L\to\infty$. The difference of the
two mesh values is $O_J(s)$ in first mean, uniformly
in the spin law. Use intermediate meshes of null turns
from Proposition~\ref{prop:conemesh} at successive halvings.
The geometric sum proves \eqref{eq:cutlimit} for every
allowed approximation. On smooth bounded families start
on a fixed sufficiently fine mesh, where the estimates
are uniform by continuity on compact data. A constant
profile gives the regular meshes up to translation and
scaling. The unit rule in \eqref{eq:frameequiv} and
Lemma~\ref{lem:nullconstant} give the stated identity.
\end{proof}

%% file: 31-maximum.tex
\chapter{Selecting a conformal law}\label{ch:maximum}
\begin{chapterguide}
Compare a dilation of a mesh to successive changes of a regular polygon.
Theorem~\ref{thm:cutbalance} controls the two ends.
Theorem~\ref{thm:sweepbound} bounds each mixed cost by radial slopes.
Those slopes integrate to a continuous function of the law.
At a maximum of a weighted sum, all the mixed costs vanish, giving
the identity needed in \chap{generators}.
\par\smallskip
\road{sec:cutbalance}{Comparing increments of a single disk reading}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:sweepbound}{A bound by radial changes alone}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:sweepchoice}{Selection on the space of spin laws}.
\end{chapterguide}

\section{Comparing increments of a single disk reading}
\label{sec:cutbalance}
The doubled polygon in \eqref{eq:cutA} cancels the
contribution proportional to side length. We undo the
doubling on differences of costs, where boundedness fixes
the answer. The resulting slope will be compared to
that of a smaller regular polygon.

\subsection{Two increments and one derivative}

Use $\mathcal A_{\mathbb P}(D;w)$ of \eqref{eq:cutA}
and put
\begin{align}
 \mathcal B_{\mathbb P}(D;w)
      &=\sum_{j\ge0}2^{-j-1}
            \mathcal A_{\mathbb P_{2^j}}(D;w),
                                          \label{eq:cutBseries}\\
 B(D)&= B_{\mathbb P}^{\varphi}(D)
       =\int\varphi(w)\mathcal B_{\mathbb P}(D;w)\,\dd w .
                                          \label{eq:cutread}
\end{align}
Here $\mathbb P_b$ means change of unit by $b$
with spin variance restored. The test $\varphi$
is smooth with compact support in $(0,\infty)$. Write
$A^\varphi_{\mathbb P}(D)=\int\varphi(w)\mathcal A_{\mathbb P}(D;w)\dd w$,
and $B_\varphi(\mathbb P)$ for $B$ on the unit circle.
The series in \eqref{eq:cutBseries} is the unique bounded
solution of
\begin{equation}\label{eq:cutBrec}
  2\mathcal B_{\mathbb P}(D;\cdot)
     -\mathcal B_{\mathbb P_2}(D;\cdot)
            =\mathcal A_{\mathbb P}(D;\cdot).
\end{equation}
Boundedness here is in $L^1(J)$ uniformly over $\mathcal K$
for each compact $J\subset(0,\infty)$. Indeed after $m$ terms
the remainder in the iteration is
$2^{-m}\mathcal B_{\mathbb P_{2^m}}$. The right side has this
boundedness by Lemma~\ref{lem:cutA} and compactness. Thus the
series converges uniformly in the law, preserving continuity
and the $O_J(s)$ error of the mesh approximation.

Let $\Delta B$ denote an increment under a compact
change of arc with fixed straight margins.
We allow arbitrary admissible unchanged turns
off the arc when using just the increment, by
the local assertion in Lemma~\ref{lem:cutA}.
Write $H^\varphi$ for the measured mixed cost
with signs $10+01-00-11$, and $F^\varphi$ for
the corresponding cost against the long
rectangle for a change lying on one null plane.

\begin{lemma}\label{lem:cutbalance}
The difference of two increments
on two closures is $H^\varphi$. The increment
for a change entirely on a single null plane
with its straight margins there is $F^\varphi$.
For a polygon or smooth cut write
\[
        g_D(q)=\frac{\dd}{\dd q}B(qD),\qquad q>0 .
\]
Then $g_D$ is smooth, continuous in the law
and has the following estimates, uniformly over
fixed smooth families of near-round cuts. With
$\Gamma$ a smooth cut and $D_s$ its mesh,
\begin{align}
   |\partial_q^j g_D(q)|&\le C_{j,\varphi}q^{-1-j},\notag\\
   |\partial_q^j(g_{D_s}-g_\Gamma)(q)|
                          &\le C_{j,\varphi}s q^{-1-j}.
                                          \label{eq:cutslope}
\end{align}
For a list of support moves effecting a dilation
from $qD$ to $(q+t)D$ about the tip with legal
intermediate cuts, the sum of their increments
is $\int_q^{q+t} g_D(z)\,\dd z$ in any order.
\end{lemma}

\begin{proof}
In $A_{\mathbb P}^\varphi$ the mixed difference is $2H^\varphi$
minus $H^\varphi$ at $\mathbb P_2$, since all
corner tables cancel. In the plane case compare
the change on the long rectangle. The corrected
increment of that reference tends to zero. In
the reversals in \eqref{eq:pathdoubling} all continuations
and returns can be taken on the plane. Each
error is then a separated interaction on the
long line or a comparison of opposite rectangles,
both tending to zero by Corollary~\ref{cor:fixedline}.
Indeed all path displacements after the reversals
lie in the plane. Take the finitely many compact
returns there first, continuing the long sides on a
common line. Then send the tail lengths to infinity.
The same corollary permits doubling these lengths or
changing the reference line.
Thus the first increment is $2F^\varphi$ minus
$F^\varphi$ at $\mathbb P_2$. In either formula
sum \eqref{eq:cutBseries}. After $m$ terms the error is
$2^{-m}$ times the same $H^\varphi$ or $F^\varphi$ at
$\mathbb P_{2^m}$. At fixed geometry each is bounded on
$\mathcal K$ by compactness and continuity in
Theorem~\ref{thm:fixedgap} and Corollary~\ref{cor:fixedline}.

The unit rule gives
\[
 B(qD)= \int q^{-1}\varphi(w/q)
                    \mathcal B_{\mathbb P}(D;w)\,\dd w .
\]
This follows also by keeping the cells identical
and changing both the base length and the
resolution. The long null templates can be
dilated with the polygon by Lemma~\ref{lem:nullconstant}.
Differentiate only the
test. On $1/2\le q\le2$ this gives both estimates
by the first-mean bounds. At an arbitrary scale
use $B_{\mathbb P}^\varphi(lqD)
=B_{\mathbb P_l}^\varphi(qD)$. The same argument
gives continuity of the derivatives on the smooth
paths used below, by uniform approximation with
a fixed mesh. The dilation assertion is telescoping
on that mesh, using time translation for the
choice of tip.
\end{proof}

\subsection{The comparison and the delays}

We prove the upper estimate needed below directly
for these readings. The following notation is
local to one move. $D$ is a mesh polygon of
\sect{sec:conemesh}, with step $s$ in the angular
density $w_0$, and nonzero middle bends. At the
vertex between marks of angle $\phi_i$ with half-gap $\beta$ use
\[
 a=\tan(\beta/2),\quad L=\sqrt{Z_- Z_+}\sin\beta,\quad
 c=L/a,\quad h=ct,\quad
 \zeta_i=|(\log r-\log w_0)'(\phi_i)| .
\]
Here $Z_\pm$ are the two sampled radii and $t$
is the proposed fractional increase in the radius
about the tip. Write $W$ for the polygon just
before this even support moves in a dilation.
The previous moves may be in any order. Denote
its increment by $\Delta_h B(W)$.

Fix $k$ sufficiently large, choose even $n$ with
$b=\tan(\pi/n)/a\in[k,2k]$, and put
\[
 \delta=C_*(\zeta_i s+s^{4/3}),\qquad l=L(1-\delta),
 \qquad Q=\frac{l}{\sin(2\pi/n)},\qquad
 d_n=\frac2{1+\tan^2(\pi/n)}.
\]
Take $C_*$ sufficiently large for Lemma~\ref{lem:innerpolygon}. The unit regular
polygon in its own frame is denoted by $D_n$.

\begin{theorem}\label{thm:cutbalance}
For $\varphi\ge0$ and all sufficiently
small $t>0$ at the given geometry,
\begin{equation}
 \Delta_h B(W)\le
       \frac{2}{n}\left[B\big((Q+h/(b d_n))D_n\big)
                       -B(QD_n)\right]+ C h\delta .
                                         \label{eq:cutbalance}
\end{equation}
The constant in the error depends on the smooth bounds,
$k$ and $\varphi$. Only the threshold on $t$ can deteriorate
as a middle bend tends to zero at fixed mesh.
The same unperturbed inner regular polygon suffices
for the comparison and the estimate on both delays.
\end{theorem}

\begin{proof}
Compare the middle of the move at zero slide and each end
after sliding to match that end. The slides delay the two
linear falls separating the middle from the ends. We charge
both delays to the middle on the regular polygon. Advancing
the pair of falls together gives the telescoping bound
\eqref{eq:bothdelays}.

Use the local chart
\[
   v=0,\qquad u+2a(\pm y)-a^2v=0,\qquad
               z_\pm=\pm y-av
\]
on the two initial arms. Here the square is
$\dd u\,\dd v+\dd y^2$. Write $I$ for the inner
regular polygon of side $l$ transported into
this chart by $\Lambda_{1/b}$, and $P$ for any
of the polygons just before a push in its regular
procedure. A native push of height $h/b$ is of
height $h$ here. We compare local increments in
admissible frames using the ordered closures of
\sect{sec:cutbacks}.
Only the common local change is transported.
At each step the inner increment minus the outer one
is $H^\varphi\ge0$ by Lemma~\ref{lem:cutbalance}.
Successive comparisons telescope because each intermediate
increment has the same value in the two overlapping frames
by Lemma~\ref{lem:cutA}. Rotate the regular procedure by
an even number of vertices to use any of its $n/2$ moves
at the chosen vertex. The other even planes have either
their initial or their final offsets.

\paragraph{Cutting back after earlier moves.}
At fixed mesh, the vertices of $W,P$ differ by $O_D(t)$ from
those of $D,I$ respectively. This follows by solving the same
finite list of transverse intersections. The odd planes in each
procedure are unchanged. Write $I_\tau,P_\tau$ for the slides
by $\tau(-2a,0,1)$ in the common chart. At each comparison use
\begin{equation}\label{eq:currentcuts}
  W\succeq W_\tau(R'_1)\succeq\cdots\succeq W_\tau(R'_m)
                  \succeq P_\tau .
\end{equation}
Here $W_\tau(R')$ cuts \emph{$W$} back on its odd cone by the
retained even planes of $I_\tau$ in \eqref{eq:innereven}, with
$R$ replaced by $R'$. In particular these closures have the
current bends of $W$ on both arms. Use the chain at the limiting
slide, zero or $L-l$, ending at $R'_m=(1+\eta)R$ for small
fixed $\eta>0$. The actual slide differs by $O_D(t)$.

The first comparisons are radial order on the same odd graph.
All retained inequalities are strict on $I_\tau$ at the last
step by \sect{sec:cutbacks}, so they still hold on $P_\tau$ for
small $t$. Their clearance over $|y|\le6L$ near the chosen vertex
and the small slope bounds in the overlapping frames also persist.
Indeed the odd and even graphs defining the cutbacks are unchanged
up to translation of the latter, and the old pieces have slopes
varying continuously with the offsets. At a new switch one uses
the one-sided bounds for both active pieces. Thus for the last
comparison every point on a retained face is covered by the
separating argument of Lemma~\ref{lem:innerpolygon} once the odd
supports hold. On uncut portions one must check the actual
contacts. We do this below, inserting the same local profiles
after each cutback. The unchanged turns of the intermediate
closures need no null condition by Lemma~\ref{lem:cutA}.

For each transfer below keep straight intervals on both sides
of the common change. In every overlap frame the arc has length
$O(L)$ and small slopes. The near-circle bounds give a free
inner strip of comparable depth, so Lemma~\ref{lem:tailH} supplies
a separating slit. Choose the end squares inside the straight
intervals at the given mesh and $t$, before any limiting step.
Their size may shrink with $t$ or with a subsequent truncation
parameter. Only the sign is used here.

\paragraph{Decomposition of the move.}
On each polygon put a plateau at height $h$ on each arm with a
linear fall to zero over length $L/20$ starting at $x_\pm$
in the respective $z_\pm$ coordinates. Write
$\boldsymbol x=(x_+,x_-)\in[2L/5,L/2]^2$.
First make this central change, then complete the two ends
in a fixed order. Write the resulting decomposition as
\[
    \Delta_h B(W)=C_W(\boldsymbol x)+E_W^+(\boldsymbol x)
                                         +E_W^-(\boldsymbol x)
\]
and likewise for $P$. The total increment is independent of
$\boldsymbol x$ because the final cut is the displaced support.
All new turns are in the incident null planes or on $v=h$.
The central increases satisfy
$C_W(\boldsymbol x)\le C_P(\boldsymbol x)$ by the mixed sign
at slide zero.
We detail the order check since $W$ can be nonconvex.
At fixed mesh it suffices to check neighbourhoods of the
pairs in null contact at $t=0$. On the remaining compact
set of pairs the spacelike gap stays positive for small $t$.
Projected intersections are contacts too. Equality in the
time bound from an odd support requires both points on that
plane with equal transverse coordinate. By Lemma~\ref{lem:innerpolygon} only the two
incident planes can occur. They still support $P$. On either
plane the two arms agree up to their shorter length
$l+O_D(t)$. The inner continuation falls before the outer
one, with steeper fall if both fall. The opposite contacts
have $v=0$ and equal $y$ on the original arms. Near the centre
the middle profiles coincide. Thus the profiles have the
required time and spatial order, both before and after the
central change. In each contact chart the interior stays on
the same side of the two ordered graphs, giving projected
containment.

\paragraph{Each end with a delayed ramp.}
Reflect to treat the positive arm. In $z=z_+$
let the positive lengths be $l_P,L_W$ and the
next lines be $v=-p(z-l_P)$ and $v=-q(z-L_W)$,
respectively, with $p>|q|$, $p>0$. In this
paragraph $q$ is a signed slope. Slide the inner
cut in direction $(-2a,0,1)$ by
\[
 \tau=L_W-l_P+
       \begin{cases}
          0,&q>0,\\
          10h(1/p+1/|q|),& q<0 .
       \end{cases}
\]
In particular $\delta L/2\le\tau\le13\delta L/12$ for
small enough $t$ at fixed nonzero bend. Compute both slides
$\boldsymbol\tau=(\tau_+,\tau_-)$ this way. They depend only
on the initial bends. Use fall positions $\boldsymbol x$ for $P$
and $\boldsymbol x+\boldsymbol\tau$ for $W$, both in the indicated
square. On the arm under comparison the two falls now match
after the slide. Keep the opposite arm at the prescribed stage,
with its own delay if its fall is still present. Both end
increments are changes on a single null plane.

Use \eqref{eq:currentcuts} with this slide.
For $|w|\ge2a$ the odd slack in Lemma~\ref{lem:innerpolygon}
absorbs the $O_D(t)$ perturbation. At $w=-a$ the slide supplies
$4a\tau$, and $w=a$ remains an exact support. The modified
right portions lie in this plane, with the left ones on its
inner side. For the opposite time sign check the limiting
contacts at $v=0$ and equal $y$.
On the right the two pieces are on the same plane.
At the centre both levels are $h$ and the two profiles
of $u$ there are $-2a|y|+a^2h$ and
$-2a(\tau+|y-\tau|)+a^2h$. Thus nesting uses
$|y|\le|y-\tau|+\tau$. On the left put $z=-y-av$
in the common chart. The cross square is
\[
          (z_W-z_P)^2+4a\tau(v_W-v_P).
\]
Indeed $u_P=2ay_P+a^2v_P-4a\tau$ while $u_W=2ay_W+a^2v_W$.
Near the remaining contacts take $|z_W-z_P|<\tau/2$.
If the left fall is present, its arguments measured from the
start of the fall are
\[
                z_W-x_- -\tau_-,\qquad z_P+\tau-x_- .
\]
The first minus the second is less than $-\tau/2-\tau_-$.
Thus delaying the opposite fall preserves $v_W\ge v_P$, by
monotonicity of the fall. Near the inner bend the outer arm still
extends farther by $L-l+\tau+O_D(t)$, and the inner continuation
falls. This gives the same inequality there, also when this end
has already been completed.
In projection the left line of the inner polygon at a common
$y$ lies inward by $2a\tau$ at height zero, which absorbs small
perturbations at fixed mesh. Away from all these contacts use
the strict inequalities at the limiting slide. The only remaining
check is profile order on the right, where $U=u+2ay-a^2v=0$.
There the square is $(z_W-z_P)^2$ and increasing $v$ at fixed
$z$ is outward by \sect{sec:supportmove}.

For the residual changes on the \emph{inner}
arm we have nonnegative $F^\varphi$ for outward
changes between the old and final levels.
Indeed in arm coordinates
$U=u+2ay-a^2v,\ V=v,\ Z=y-av$ relative to
the placed inner vertex the cut satisfies
$U\le0,\ V\le h$. For the long comparison use
$U=0$ and height $h$ beyond the matching portion,
following the far bend briefly before returning
upwards. The square against the point at $Z'$
of this line is
\[
              (Z-Z')^2-U\big(V_{\rm line}(Z')-V\big).
\]
At height $h$ this is nonnegative. At zero displacement
contact with the straight line requires $Z=Z'$ and either
$U=0$ or $V=0$. The latter support is attained only on
the two arms. For the lowered portion choose a compact
interval of $Z'$ strictly after the centre through the
positive bend, ending before the next vertex. All contacts
there lie in the relative interior of the two-edge path
in $U=0$. Against the remaining edges there is a strict
margin, so we may follow the bend a short way, return
upwards and then take $t$ small. On the plane use profile
order and transverse distance. Return to zero beyond the
polygon as allowed by Corollary~\ref{cor:fixedline}.

\emph{Positive end slope.}
For $q>0$ the two bends match at $z_0=L_W=l_P+\tau$.
Past $z_0$ the inner continuation lies below the outer one
since $p>q$. Up to the bend the outer increase is
$\min(h,q(z_0-z))_+$ locally, at most the inner increase. Truncate the outer increase
just before the bend by also bounding it there
by $2q(L_W-z-\epsilon)_+$. Transfer this common
change to $P$ using order, and then use the
nonnegative residual on $P$. Send $\epsilon$
to zero by continuity of $F^\varphi$ within
its fixed larger interval.

\emph{Negative end slope.}
Here $q=-d<0$. The outer completion extends past the bend
$z_0=L_W$. Write $f,g$ for the starting and completed
profiles, with the delayed fall. In units
\[
             \xi=d(z-z_0)/h,\qquad V=v/h
\]
they are $\xi_+$ and $\max(1,\xi)$ near this bend.
The outer line is already rising at $\xi=1$, whereas the
shifted inner line is still at zero. To transfer the change we
need a straight interval common to both lines beyond its support.

\noindent\begin{minipage}[c]{.43\linewidth}
\centering
\begin{tikzpicture}[x=7.8mm,y=6.1mm,font=\small]
  \fill[link!14] (-1.5,0)--(-1.5,1)--(1,1)--(0,0)--cycle;
  \draw[ruleline,->] (-1.7,0)--(6.9,0) node[below] {$\xi$};
  \draw[ruleline,->] (0,-.4)--(0,6.65) node[left] {$V$};
  \draw[ink,semithick] (-1.5,0)--(0,0)--(6.3,6.3);
  \draw[link,very thick,densely dashed] (-1.5,1)--(1,1)--
         (2,0)--(3,0)--(6,6)--(6.3,6.3);
  \foreach \x in {0,1,2,3,6}{
    \draw[ink] (\x,0)--(\x,-.15) node[below] {$\x$};
  }
  \draw[ruleline,dotted] (1,0)--(1,1) (6,0)--(6,6);
  \node[above left] at (3.5,3.5) {$f$};
  \node[link,right] at (4.3,2.6) {$g_*$};
  \node[link,above] at (-.85,1) {$1$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.54\linewidth}
Define the dashed profile $g_*$ to agree with $g$ up to
$\xi=1$. Join the four points
\[
              (1,1),\ (2,0),\ (3,0),\ (6,6)
\]
and then follow $f$. For small $h$ this fits on the
continuation and the largest new slope in the original
coordinates is $2d$. We have $f\vee g_*=g$. Thus
\eqref{eq:tailsub}, applied to $f,g_*$, gives
\[
   F_W^\varphi(f,g)\le F_W^\varphi(f\wedge g_*,g_*).
\]
This preserves the shaded change and lowers both
profiles beyond it. They now vanish on $[2,3]$.
\end{minipage}

\medskip
Transfer this pair through the common zero interval,
keeping both profiles zero until the shifted inner bend and
then following the old inner continuation. From $\xi=3$ to the shifted bend the outer continuation
is nonnegative and the inner one is zero. Past the shifted
bend the inner continuation is negative. Thus profile order
holds throughout the contact region. Moreover
\[
    l_P+\tau-h/p=z_0+9h/p+10h/d>z_0+3h/d .
\]
Throughout the lowered portion up to $\xi=3$, the completed
inner end has height $h$ and the old one is at zero. Thus the
transferred pair lies in order between the initial and final
profiles on $P$.
The increments from the start to the first profile and from
the second to the finish are nonnegative. By additivity the
transferred cost is at most $E_P^+(\boldsymbol x)$.
For both signs of $q$, after reflection for the other arm, we have
\begin{equation}\label{eq:cutdelay}
      E_W^\pm(\boldsymbol x+\boldsymbol\tau)
                              \le E_P^\pm(\boldsymbol x).
\end{equation}
This uses no monotonicity of the end costs on $W$.

\paragraph{Advancing both ramps together.}
Compare the central moves at the \emph{same} later positions
$\boldsymbol x+\boldsymbol\tau$ on both polygons. For the end
moves use \eqref{eq:cutdelay}. Adding gives
\[
  \Delta_h B(W)-\Delta_h B(P)
        \le C_P(\boldsymbol x+\boldsymbol\tau)-C_P(\boldsymbol x).
\]
The left side is independent of both positions. Set
\[
   N=\left\lfloor\frac{L}{10\max(\tau_+,\tau_-)}\right\rfloor,
   \qquad \boldsymbol x_j=(2L/5,2L/5)+j\boldsymbol\tau .
\]
Then $N\ge c'/\delta$ on fine meshes and both coordinates stay
in $[2L/5,L/2]$ for $0\le j\le N$. Sum for $0\le j<N$ to get
\begin{equation}\label{eq:bothdelays}
  N\big(\Delta_h B(W)-\Delta_h B(P)\big)
        \le C_P(\boldsymbol x_N)-C_P(\boldsymbol x_0).
\end{equation}

Only two changes on $P$ remain. Work in its native frame and
advance one fall at a time on the right of \eqref{eq:bothdelays}.
For its initial and final positions take profiles $b_0,b_N$
on the corresponding side of the original inner polygon $I$.
In the common coordinates let both rise linearly from zero to
$h$ on $[3L/10,7L/20]$, stay at $h$ up to the specified position,
then make the same fall and stay at zero.

For either position the modified $I$ is inside the corresponding
central cut of $P$ on its own odd cone. Indeed the earlier pushes
on the regular polygon were outward. They leave the interior
interval of these falls unchanged. The central cut is at height
$h$ across the rise and agrees through the fall, with straight
margins on both sides. Hence the mixed sign and additivity bound
this advance by
\[
  F_I^\varphi(0,b_N)-F_I^\varphi(0,b_0)
     \le F_I^\varphi(0,b_N)
     \le C\tan(\pi/n)\frac{h}{b l}\le C' h .
\]
Here \eqref{eq:linearheight} applies to the unperturbed polygon
with native height $h/b$ and support a fixed fraction of $l$
away from the ends. Use $\tan(\pi/n)=ba$, $l=c a(1-\delta)$.
Apply the same bound on the other arm and divide
\eqref{eq:bothdelays} by $N$. We obtain
\[
                \Delta_h B(W)\le\Delta_h B(P)+C h\delta .
\]
Average over
the $n/2$ steps of the native regular procedure.
The native tip offset is $Q d_n$, and the full
procedure increases its radius by $h/(b d_n)$.
Lemma~\ref{lem:cutbalance} gives
\eqref{eq:cutbalance}.
\end{proof}

\section{A bound by radial changes alone}
\label{sec:sweepbound}
Apply the support comparison of \sect{sec:cutbalance} on
a single mesh for both choices on the second arc. The
purpose of the mesh density is to make the total error
in that comparison small after division by the amount
of the dilation.
Write $\mathbb P_b$ for the spin law in units $b$
with the spin variance restored. On the cone
$t+\lvert x\rvert=1$, use smooth positive profiles
$r$ close to one in first norm and the cut
$\Gamma(r)$ of time $1-r(\theta)$. Write
$\overline f=\int_0^{2\pi} f(\theta)\,\dd\theta/(2\pi)$.
Fix a nonnegative $\varphi\in C_c^\infty((0,\infty))$.
Use the slopes $g_D=g_{\mathbb P,\varphi,D}$ of
Lemma~\ref{lem:cutbalance}, with $g$ for the circle.
For large fixed $k$ put
\begin{equation}
   D_{r,k}^{\varphi}(\mathbb P)
        =\overline{r\,g(r/k)}-g_{\Gamma(r)}(1).
                                           \label{eq:sweepD}
\end{equation}
This is continuous in the law. We need an upper bound for
the mixed cost in terms of these differences along a path.

Use two closed angular windows with positive gaps
on both sides. Take $p_0\le p_1$ supported in the
interior of the first and $q_0\le q_1$ in the second.
Use smooth functions with a common sufficiently
small first norm bound. Denote the resulting four
profiles $1+p_i+q_j$ by $Q$. Write
$H_{\mathbb P}^\varphi(Q)$ for the mixed cost,
with signs $10+01-00-11$, integrated over the
common length multiplier $w$ against $\varphi(w)$.
Here one uses the full two-window comparison of
\sect{sec:fixedgap} followed by the limit of
the common uniform meshes. Put
\begin{align*}
 p(u)&=p_0+u(p_1-p_0),&
 r_j(u)&=1+p(u)+q_j,\\
 d&=\max_\theta\frac{p_1-p_0}{1+p_0},&
 m(u)&=\max_\theta\frac{p_1-p_0}{r_1(u)}
              =\frac{d}{1+ud}.
\end{align*}

\begin{theorem}\label{thm:sweepbound}
Fix common smooth bounds for the admissible paths $r_j(u)$.
For every sufficiently large $k$ depending only on these bounds
and every $\mathbb P\in\mathcal K$,
\begin{equation}
   0\le H_{\mathbb P}^\varphi(Q)
           \le \int_0^1 m(u)\,
                D_{r_1(u),k}^{\varphi}(\mathbb P)\,\dd u .
                                           \label{eq:sweepbound}
\end{equation}
The mass of the weight is $\|\log((1+p_1)/(1+p_0))\|_\infty$.
The smaller second arc $q_0$ enters only the smooth bounds.
\end{theorem}

\begin{proof}
First, on any common mesh the mixed cost is
the alternating sum of the four readings by
Lemma~\ref{lem:cutbalance}. The corner tables
cancel, since the two changes have disjoint
supports. This holds as a density in $w$ by
arbitrary testing. Thus the smooth mixed limit
has first-mean error $O_J(s)$ and is continuous
in the law. It has the same sign and additivity
as the fixed-mesh costs. We can compare one
mesh with another by the four absolute estimates
even if they have no common normals.

\paragraph{One mesh for both second arcs.}
Divide $[0,1]$ into $M$ equal parts. On each $[a,b]$ use
the density $w_0=r_1(a)$ and divide its integral into $M^3$
equal parts. The mesh step $s\asymp M^{-3}$ balances the two
terms in the length loss of Lemma~\ref{lem:innerpolygon}.
Keep this mesh fixed for both closures throughout $[a,b]$.
Then even with the $O(s)$ perturbation of profiles below,
\[
     \max_i\zeta_i(r_1(u))\le\|(\log w_0-\log r_1(u))'\|_\infty
                                    \le C/M .
\]
For $r_0(u)$ we will need this bound only on the first window,
where the two profiles coincide.

Write $D_j$ for the two polygons at $u$.
As in \sect{sec:conemesh}, on the common graph
$t+\max_i n(\theta_i)\cdot x=1$ put the marks at
radii $Z_i=r_j(u)(\theta_i)$ in directions $\theta_i$.
Between two consecutive marks put a vertex at
the angular midpoint $\phi_i$ with radius
$\sqrt{Z_{i-1}Z_i}$. These vertices carry the even
supports. In each comparison we use the same
ordering of the supports. Call active all those
with $\phi_i$ in a fixed closed subinterval
of the first window containing the supports of
both $p$'s in its interior. Leave positive buffers
on either side.

\paragraph{Domination of one step.}
Suppose $d>0$, since otherwise the cost is zero.
For now assume all middle bends of both polygons
are nonzero. Take $v>0$ sufficiently small at
this geometry, with $u+v\le b$, and put $t=m(u)v$.
On each $D_j$ multiply the offsets of just the
active even supports, measured from the common tip,
by $1+t$. Move one support at a time, preserving
the list of intersections. Denote the result by
$E_j$. In the edge order,
\begin{equation}
             D_j(u)\ \le\ D_j(u+v)\ \le\ E_j .
                                           \label{eq:sweepedge}
\end{equation}
Indeed each sampled radius increases by a factor
between one and $1+t$, and so does each geometric
mean. Positivity of the two weights in \eqref{eq:polarchord}
gives the first inclusion and the upper comparison to the
full dilation. All times come from one Lipschitz cone graph.
In the buffered interior the partial operation is
exactly the full dilation. All planes at each
intersection there are either through the tip
or moved by this dilation. The change in the
sampled polygon is supported there for small $s$.

At the ends of the block we need only comparison
to the initial polygon. On a fixed odd face,
the line cut by an even plane moves by homothety
from the tip or stays still. On each fixed ray
its radius therefore increases or stays constant.
The branches join continuously when a mark passes
the ray. At fixed geometry the lengths stay positive
and angular order is preserved for sufficiently
small moves. Equivalently one can take the minimum
at one sign of the bend and the maximum at the
other, as in \sect{sec:supportmove}. Both operations
preserve order. The common graph is one-Lipschitz,
giving the time comparison as well. This proves
\eqref{eq:sweepedge} for either sign of every bend.

\paragraph{Use the complementary supports once.}
Let $F_s(u)$ be the mixed cost from the first arc
at $a$ to that at $u$ against the two second arcs
at this mesh. Let $A_j$ be the sum over the active
moves of the increments $\Delta_{h_i}B$, each
calculated on the polygon
just before the move. Complete the procedure on
$D_1$ by moving the inactive supports as well,
with sum $I_1$. We have
\begin{align}
 0\le F_s(u+v)-F_s(u)
       &\le A_0-A_1 \notag\\
       &= A_0+I_1-\int_1^{1+t}g_{D_1}(z)\,\dd z .
                                          \label{eq:sweepcomp}
\end{align}
The upper bound follows by additivity and positivity
for the excess change to the endpoints $E_j$ in
\eqref{eq:sweepedge}. The two lists of active moves
have identical local changes including the end slopes.
Each mixed increment is the difference of the
two increments of $B$. The last line follows
by completing the list on the larger closure,
using Lemma~\ref{lem:cutbalance}. We shall bound
the two sums with positive signs in this line
term by term.

\paragraph{One comparison for each summand.}
Use the initial data of $D_1$ for \emph{all}
the summands. Put
\[
 \beta_i=\tfrac12(\theta_i-\theta_{i-1}),\quad
 a_i=\tan(\beta_i/2),\quad
 L_i=\sqrt{Z_{i-1}Z_i}\sin\beta_i,\quad
 c_i=L_i/a_i,\quad h_i=c_i t.
\]
The displacement $h_i$ in the local chart is
precisely that for a dilation by $1+t$. Use the
inner polygons of \sect{sec:innerpolygon}. With
a sufficiently large fixed constant $C_*$ put
\[
 \delta_i=C_*(\zeta_i s+s^{4/3}),\quad
 b_i=\frac{\tan(\pi/n_i)}{a_i}\in[k,2k],\quad
 Q_i=\frac{L_i(1-\delta_i)}{\sin(2\pi/n_i)},\qquad
 d_n=\frac{2}{1+\tan^2(\pi/n)}.
\]
Choose even $n_i$ by rounding down so $b_i\to k$
uniformly. In the notation $g_n$ for the regular
polygon of unit spatial circumradius, the upper
estimate of Theorem~\ref{thm:cutbalance} reads
\begin{equation}
 \Delta_{h_i} B(W_i)\le
   \frac{2}{n_i}\int_{Q_i}^{Q_i+h_i/(b_i d_{n_i})}
                 g_{n_i}(z)\,\dd z+C h_i\delta_i .
                                         \label{eq:sweeppush}
\end{equation}
Here $W_i$ includes the preceding moves. For $I_1$ this applies
directly. At every active support the two
profiles coincide on a neighbourhood of $\phi_i$, including the
two sampled radii and the adjacent arms. Thus $D_0$ has the
same $a_i,L_i$ and the same local discrepancy $\zeta_i$ of
\eqref{eq:localdensity}. This is why the very same bound works
for $A_0$. A supremum over the entire second profile could
leave an error of order one after summation. The constants
in the geometric comparison allow the smooth bounds of both
profiles and the threshold for moving a support is taken at
the fixed mesh.

\paragraph{Summing the support estimates.}
First fix the mesh and let $t\downarrow0$. The threshold for
$t$ may depend on every bend. By \eqref{eq:sweeppush} the upper
limit of $(A_0+I_1)/t$ is at most
\[
 \sum_i \frac{2c_i}{n_i b_i d_{n_i}}g_{n_i}(Q_i)
                               +C\sum_i c_i\delta_i .
\]
Every index appears once. There are $O(M^3)$ indices, $c_i=O(1)$
and $\delta_i=O(M^{-4})$. The second sum is $O(1/M)$.
For the first sum use the exact weight
\begin{equation}\label{eq:sweepweight}
 \frac{2c_i}{n_i b_i d_{n_i}}
     =\frac{2Q_i}{n_i(1-\delta_i)}
     =\frac{L_i}{\pi}\frac{2\pi/n_i}{\sin(2\pi/n_i)} .
\end{equation}
Indeed $b_i a_i=\tan(\pi/n_i)$. Rounding gives $b_i=k+O(s)$.
The geometric mean and the sine give
$L_i/\beta_i=r_1(u)(\phi_i)+O(s^2)$ and hence
$Q_i=r_1(u)(\phi_i)/k+O(s)$. By \eqref{eq:cutslope}
$g_{n_i}(Q_i)=g(r_1(u)(\phi_i)/k)+O(s)$. Since
$\beta_i/\pi$ is the normalized angular width, the first sum
is $\overline{r_1(u)\,g(r_1(u)/k)}+O(s)$ by quadrature.
Likewise $g_{D_1}(1)=g_{\Gamma(r_1(u))}(1)+O(s)$.
Use $t=m(u)v$ in \eqref{eq:sweepcomp} to get
\begin{equation}\label{eq:sweepsum}
 \limsup_{v\downarrow0}\frac{F_s(u+v)-F_s(u)}{v}
       \le m(u)\big(D_{r_1(u),k}^\varphi(\mathbb P)+C/M\big).
\end{equation}
All constants are uniform on the parts.

\paragraph{Zero bends and integration.}
At a mark with $Y_i=Z_i^{-1/2}$ a zero bend means
\begin{equation}\label{eq:middlebend}
 \frac{Y_{i-1}-Y_i\cos\beta_i}{\sin\beta_i}
 +\frac{Y_{i+1}-Y_i\cos\beta_{i+1}}{\sin\beta_{i+1}}=0 .
\end{equation}
Indeed this is $Y_i$ times incoming minus outgoing slope
on face $i$ by the two formulas in Proposition~\ref{prop:conemesh}.
At the frozen mesh replace $r$ by $1+\lambda(r-1)$ with
$1-s<\lambda<1$. The left side is analytic in $u,\lambda$
up to $\lambda=0$, where it is $a_i+a_{i+1}>0$. Thus for
all but finitely many such $\lambda$, all bends of both
polygons are nonzero at the start of the part. Each is
then analytic in $u$ with only finitely many zeros on $[a,b]$. The estimates apply with the perturbed
$m$ and profiles since the discrepancy changes by $O(s)$.

Between exceptional points subtract the primitive of the
continuous right side of \eqref{eq:sweepsum}. The resulting
function is nonincreasing by the upper right derivative test.
Continuity of the mixed cost extends the inequality across
the exceptional points and permits $\lambda\to1$.
Pass to the smooth costs at the ends of all parts. Their
total replacement error is $O(Ms)=O(M^{-2})$ and the integrated
error in \eqref{eq:sweepsum} is $O(M^{-1})$. The increments
telescope by additivity in the first window. Let $M\to\infty$
to obtain \eqref{eq:sweepbound}.
\end{proof}

\section{Selection on the space of spin laws}
\label{sec:sweepchoice}

For each smooth four-cut experiment $Q$ choose $k$ as in
Theorem~\ref{thm:sweepbound}. Let $\varphi$ range over the
nonnegative smooth tests of compact support in $(0,\infty)$.

\begin{lemma}\label{lem:sweepflow}
Let $r=r_1(u)$ in the integrand. With $B_\varphi$ the
reading on the unit circle put
\begin{equation}\label{eq:sweepL}
 L(\mathbb P)=
 \int_0^1 m(u)\left[
       k\,\overline{B_\varphi(\mathbb P_{r(\theta)/k})}
       -B_{\mathbb P}^\varphi\big(\Gamma(r)\big)
                     \right]\dd u .
\end{equation}
Both $L$ and its logarithmic derivative under change of unit
are continuous on $\mathcal K$, and
\begin{equation}\label{eq:costprimitive}
       0\le H_{\mathbb P}^\varphi(Q)
       \le \dot L(\mathbb P)
       :=\left.\frac{\dd}{\dd v}L(\mathbb P_{e^v})\right|_{v=0}.
\end{equation}
\end{lemma}
\begin{proof}
The two derivatives inside the brackets
are $k\,\overline{(r/k)g(r/k)}$ and $g_{\Gamma(r)}(1)$ by
Lemma~\ref{lem:cutbalance}. The same lemma gives continuity
and uniform bounds along the compact path. Thus we may
differentiate under both integrals. The difference is
\eqref{eq:sweepD}, giving \eqref{eq:costprimitive} by
\eqref{eq:sweepbound}.
\end{proof}

\subsection{A single function}

\begin{theorem}\label{thm:sweepchoice}
There is a continuous real function
$\mathcal F$ on $\mathcal K$ with continuous
logarithmic derivative $\dot{\mathcal F}$ along
changes of unit, such that
\begin{equation}
  \dot{\mathcal F}\ge0,\qquad
  \dot{\mathcal F}(\mathbb P)=0
  \ \Longrightarrow\quad
  \mathbb P\text{ satisfies Hypothesis M}.
                                         \label{eq:sweepzero}
\end{equation}
At every maximum $P$ the spin is conformally covariant.
For every $\mathbb Q\in\mathcal K$,
\begin{equation}
      \mathbb Q_{b_j}\longrightarrow P,\quad b_j\to0
                           \quad\Longrightarrow\quad
      \mathbb Q=P .
                                        \label{eq:sweepback}
\end{equation}
These assertions use only comparisons on limiting
orbits. There is no hypothesis of uniqueness.
\end{theorem}

\begin{proof}
For each $Q,\varphi$ the set of laws with
$H_{\mathbb P}^\varphi(Q)>0$ is open by the continuity proved
in Theorem~\ref{thm:sweepbound}. The weak topology on
$\mathcal K$ is second countable. Indeed characteristic functions
on a countable dense set of Schwartz tests separate its points,
embedding the compact space in a countable product of disks.
Take a countable subfamily covering the union of all these open
sets. Write $H_i,L_i$ for the selected costs and the corresponding
functions in \eqref{eq:sweepL}. Set
\[
   c_i=\frac{2^{-i}}{1+\|L_i\|_\infty+\|\dot L_i\|_\infty},
   \qquad \mathcal F=\sum_i c_i L_i ,
\]
with $i$ starting at one and an empty sum equal to zero.
Both the series and its derivative converge uniformly. Hence
$\dot{\mathcal F}\ge\sum_i c_i H_i\ge0$ by \eqref{eq:costprimitive}.
Suppose $\dot{\mathcal F}(\mathbb P)=0$. Every selected cost then
vanishes at $\mathbb P$, so by the cover the same holds for
every smooth experiment and every nonnegative test.

\paragraph{Choosing a radius from outside.}
Fix four cuts of Hypothesis~M at radius $w_*>0$. Choose its
Lipschitz allowance once, small enough for the first norm bound
in Theorem~\ref{thm:sweepbound} and the graph slope bound.
The lift in \sect{sec:broken} is flat where the slit legs
approach one another. Thus the allowance is independent of
the two angular gaps. Only the mesh threshold
and comparison constants need depend on the gaps.
Use the orientation $t+|x|=1$ before scaling, by translating
and reversing time as necessary. Dilate about the spatial
centre at time zero, so the tip moves too. Choose a nonnegative
test with $\varphi(w_*)>0$. For every smooth two-window
experiment $Q$ its common uniform meshes $Q_s$ satisfy
\begin{equation}\label{eq:outeraverage}
 \lim_{s\downarrow0}\int \varphi(w)\,
                         H_{\mathbb P}(w;Q_s)\,\dd w
      = H^\varphi_{\mathbb P}(Q)=0 ,
\end{equation}
by the definition of the smooth cost. The integrand is
nonnegative almost everywhere.

For $\delta\downarrow0$ smooth the prescribed Lipschitz changes
by a common positive angular mollifier to uniform error $\delta^2$,
preserving the order and leaving room in both gaps.
At this fixed smoothing choose a mesh with edge errors at most
$\delta^2$ by Proposition~\ref{prop:conemesh} and integral in
\eqref{eq:outeraverage} at most $\delta^2$. The weight is bounded
below on $[w_*+\delta,w_*+2\delta]$. Hence we can choose $w$ there
with $H_{\mathbb P}(w;Q_s)\le C\delta$ where \eqref{eq:exactgapforms}
holds, by Theorem~\ref{thm:fixedgap} with the slit of \sect{sec:broken}.
No uniform control of higher smooth norms is needed.

The mesh disks contain the prescribed disks in projection since
the radii increase by at least $c\delta$ against an error
$O(\delta^2)$. By \eqref{eq:edgemargin} their boundary times
satisfy \eqref{eq:chordorder} with margin $c'\delta$. Thus each
prescribed algebra lies in the corresponding mesh algebra.
Take the uniformly converging time extensions of
\sect{sec:conewave}. Lemma~\ref{lem:edgeorder} now gives strong
convergence of all four modular groups, even though the meshes
need not be nested.

Take contractions $L,M$ on a common interior ball and a distant
exterior ball with strict margins. By Fatou's lemma in
\eqref{eq:exactgapforms} the limiting integral is zero. The
matrix element vanishes for every time by continuity and full
support of $\nu$ away from zero. Each ball has cyclic vacuum
by \sect{sec:cyclicball}. This proves \eqref{eq:conemarkov}
at the prescribed radius.

This proves \eqref{eq:sweepzero}. By Theorem~\ref{thm:diskspin}
such a law is conformally covariant and hence fixed by all
changes of unit after variance normalization.

Compactness gives a maximum $P$. The whole orbit lies in
$\mathcal K$, so the derivative vanishes at $P$. Under
\eqref{eq:sweepback}, monotonicity gives
$\mathcal F(\mathbb Q)\ge\mathcal F(P)$, making $\mathbb Q$
another maximum. Its orbit is constant, so $\mathbb Q=P$.
\end{proof}

We now have a conformal subsequential limit and the one-sided
property \eqref{eq:sweepback}. To exclude departures from this
law we next estimate derivatives on the lattice.

%% file: 32-blocks.tex
\chapter{Finite observations in a separating layer}\label{ch:blocks}
\begin{chapterguide}
One expansion bounds the effect of distant pins here and
the size of connected supports in \chap{cells}
(Lemma~\ref{lem:abtree}). Theorem~\ref{thm:readingswap} gives
screening after measurement. Lemma~\ref{lem:allocations} uses it
to localize the response in \chap{prediction} and \chap{stress}.
\par\smallskip
\road{sec:meshwall}{Conditional probabilities through a grid of observations}\enspace\textcolor{ruleline}{/}\enspace
\road{eq:posteriorerror}{Sign readings}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:readingswap}{Screening at prescribed readings}\enspace\textcolor{ruleline}{/}\enspace
\road{eq:bandcomparison}{Resampling}\enspace\textcolor{ruleline}{/}\enspace
\road{eq:siteallocation}{A tensor identity}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:assignobservations}{One observation}.
\end{chapterguide}

\section{Conditional probabilities through a grid of observations}
\label{sec:meshwall}

To control the lattice law near the conformal limit $P_*$ we
will differentiate moment ratios. A local tensor computes this
derivative. Identifying its translation charges and detecting
its trace both require us to split a response among separated
blocks, given only finite readings of noisy spin averages.

Work at any limiting law $P$. Write $S_n(X)=\laa{\Phi_X}$ for
its moment density at distinct positions $X=(x_1,\ldots,x_n)$
and $k(r)$ for the pair at distance $r$. Use $p=p_-=1+\epsilon$
from \eqref{eq:patchpowers}, decreasing $\epsilon>0$ once for
all estimates requiring a common exponent.

\subsection{An almost filled separating layer}

Separate $A,B$ by a compact set covered by open sets
$O,P_1,\ldots,P_m$. If each $P_i$ has diameter at most
$C\delta a$ and distance at least $ca$ from both regions,
then for small $\delta$,
\begin{equation}
             \Lambda(A,B\mid O)\le C' m\delta^p .
 \label{eq:thinstrips}
\end{equation}
Take bounded nonnegative tests $X,Y$ on $A,B$. Reveal the
$P_i$ in turn after observing $O$. The successive conditional
means $X_i,Y_i$ are martingales. By Lemma~\ref{lem:logdep} each
increment in absolute value is bounded by
$C\delta^{p/2}$ times the preceding mean.
Thus at each step the conditional expectation
of $X_i Y_i$ given the preceding observations
is between $(1\pm C\delta^p)X_{i-1}Y_{i-1}$.
After the last step the two tests are conditionally
independent by Theorem~\ref{thm:collarmarkov}. Iteration
and logarithms prove \eqref{eq:thinstrips}.
This use of \emph{both} increments accounts for
the full exponent $p$.

\subsection{A grid of open blocks}

Take closed axis-parallel cubes of side $s$ with disjoint
interiors and centres $c_i$. Delete a margin $\delta s$ on
each face to get open blocks $A_i$, with $\delta>0$ fixed
sufficiently small. On a finite family $I$ let $X_i$ be the
entire spin observation on $A_i$, of law $\mu_i$. For $J\subset I$
write $p_J$ for the joint density relative to
$\bigotimes_{i\in J}\mu_i$. By the clearances and
Lemma~\ref{lem:logdep} it is bounded above and below by positive
constants for each finite $J$.

Call a region regular if tiled by cubes on one grid of step $s$.
Write $L_m(i)=\{j:|c_i-c_j|_\infty\le ms\}$ for $m\ge0$.
For $i\in J$ the log conditional density of $X_i$ relative to
$\mu_i$ given the other observations in $J$ is
\[
              h_i(J)=\log p_J-\log p_{J\setminus i}.
\]

\subsection{One expansion for finite and infinite grids}
\label{sec:patchrule}

Recording the patches revealed at each crossing gives exponential
decay in the distance to changed pins. In \chap{cells} we use
the same expansion for decay in the number of cells, even for
changes branching in many directions.

Measure lengths in grid units. At a grid vertex $j$ write
$Q_r(j)$ for the open cube of maximum radius $r$. Write $O$
for the pinned open set. In the regular region in use suppose
it includes the blocks $A_i$ with at most one exception. We may
add arbitrary other open sets to $O$. Work with regular conditional
probabilities for the countable families of smears used in
\eqref{eq:logdep}. Overlapping patches observe the same field. The mesh
version is given in \sect{sec:latticeblocking}.

\paragraph{One crossing.}
For an open patch $D\subset Q_2(j)$ write $K_D(O)$ for its
conditional law given the pins. Put
\[
  O_j=O\cap Q_{14}(j),\qquad
  H_j=\{x:9.9<|x-j|_\infty<10.1\},\qquad K_D^0=K_D(O_j).
\]
The geometry is used only inside $Q_{16}(j)$. Given also
$H_j$, the law is $K_D(O_j,H_j)$ by Theorem~\ref{thm:collarmarkov}.
Indeed the restrictions of the pins to the two sides and the
collar generate their joint observations by partitions of unity.

Use one of the walls $\partial Q_{4.5}(j)$ and $\partial Q_{7.5}(j)$
that misses the exceptional cell. On each face the fixed coordinate
is halfway between parallel grid planes. Thus only boundedly many
strips of width $O(\delta)$ and length $O(1)$ can remain unpinned.
Cover them by $O(1/\delta)$ patches of diameter $O(\delta)$.
Set $\xi=C\delta^{p-1}$ and $\alpha=\xi/2$. For a large fixed
$C$, \eqref{eq:thinstrips} gives
\begin{equation}\label{eq:abdelta}
   (1-\alpha)K_D^0\le K_D(O_j,H_j)\le (1+\alpha)K_D^0 .
\end{equation}
Indeed $e^{C'\delta^{p-1}}-1=O(\delta^{p-1})$. By averaging,
the same bounds hold for $K_D(O)$, also if $D$ overlaps $O$.

\paragraph{A choice between two probability laws.}
With probability $1-\alpha$ we can draw from $K_D^0$
without sampling the collar. For the other case use
\begin{equation}\label{eq:branchlaw}
   R_D=\frac{K_D(O_j,H_j)-(1-\alpha)K_D^0}{\alpha},
   \qquad 0\le R_D\le 2K_D^0 .
\end{equation}
It has mass one by subtraction. To use it, cover $H_j$
by its intersections $D_1,\ldots,D_M$ with the cubes
$Q_{3/2}(j')$ at $|j'-j|_\infty=10$, in a fixed translated
order. Thus $M=21^3-19^3$. The conditional chain rule gives
\begin{equation}\label{eq:abexpand}
 K_D(O)=(1-\alpha)K_D^0+
      \alpha\int R_D\prod_{l=1}^M K_{D_l}(O,D_1,\ldots,D_{l-1}).
\end{equation}
At each child the previously drawn patches are extra pins.
The branch probability $\alpha$ is independent of their values.

\begin{lemma}[Expansion by patches]\label{lem:abtree}
Choose $\delta$ small enough that $\xi\le1/(64M)$.
On the infinite regular grid $K_D(O)$ is a sum of nonnegative
kernels $K_\tau$ over finite rooted ordered trees. A leaf
uses the first term of \eqref{eq:abexpand}, a branch the
second with $M$ children. The one-vertex tree contributes
$K_\bullet=(1-\alpha)K_D^0$.
Declare all cells within $16$ steps in maximum norm of each
vertex, indexing a cell by its lower corner. Their union $S(\tau)$
is connected by nearest-neighbour edges and contains the root cell.
For $q(\tau)$ branches and some fixed $a>0$,
\begin{align}
 0\le K_\tau&\le\xi^{q(\tau)}K_\bullet,\qquad
      |S(\tau)|\le 33^3(1+M q(\tau)),\notag\\
 \sum_\tau e^{a|S(\tau)|}(2\xi)^{q(\tau)}
         &\le 1+\frac1{4M}.                         \label{eq:abtreeweight}
\end{align}
Each kernel uses only pins in its declared cells. For $m\ge32$
suppose the grid is regular in $Q_{m+2}(j)$ and the pin hypothesis
holds for centres in $Q_m(j)$. Then for every open $B$ outside
$Q_m(j)$,
\begin{equation}\label{eq:meshwall}
                     \Lambda(D,B\mid O)\le C e^{-cm}.
\end{equation}
\end{lemma}

\begin{proof}
Make independent branch choices with probability $\alpha$.
Stop at depth $n$, using the actual conditional law at every
node of that depth. Assume the geometry at each expanded
node. The chain rule \eqref{eq:abexpand} recovers the true
law at the root for every such truncation.

\paragraph{Consistent observations.}
Use one version of each conditional law on its restricted pins,
also for a repeated occurrence of that restriction. There are
only countably many restrictions and orders in these expansions.
The countable smear coordinates allow regular conditional laws,
and on the grid we can take translates of the same versions.

For each fixed tree shape the output is a probability dominated
by $2K_D^0$ whenever the root has been expanded. To see this
induct from the bottom. At a branch the successive child draws
are absolutely continuous with respect to the true joint law
given the pins. Indeed, after each prefix of these draws, the
next law is either the true one or dominated by twice its local
law, hence by $2/(1-\alpha)$ times the true one by
\eqref{eq:abdelta}. This proves absolute continuity by induction
on the prefix. In particular overlapping draws agree on their
common fields and the bound on $R_D$ still holds almost surely.
Integrating that bound against the child \emph{probabilities}
gives $2K_D^0$ at the parent, with no product of domination
constants. At a leaf the assertion is immediate.

\paragraph{Depth and size.}
The expected number of nodes at depth $n$ is $(M\alpha)^n$.
Thus the tree is finite almost surely and the contribution
of unfinished shapes at depth $n\ge1$ is at most
\begin{equation}\label{eq:patchtail}
                    2(M\alpha)^n K_D^0 .
\end{equation}
A finished tree with $q$ branches and $l=1+(M-1)q$ leaves
has probability $\alpha^q(1-\alpha)^l$. Multiplying its
output by that probability gives $K_\tau$. For $q\ge1$ use
$2\alpha^q\le\xi^q$ and $l\ge1$ to obtain the claimed bound.

The declared cubes overlap along every edge. Charge each of
the $1+Mq$ nodes $V=33^3$ cells, even on overlaps. The weighted
sums through successive depths are bounded by iteration from
zero of
\[
                   T\longmapsto e^{aV}(1+2\xi T^M).
\]
Choose $aV\le1/(16M)$. For $0\le T\le1+1/M$ the image is at
most $(1+1/(8M))(1+3/(32M))\le1+1/(4M)$ since $T^M\le e<3$.
This proves \eqref{eq:abtreeweight}.

For the finite assertion take $n=\lfloor m/16\rfloor$.
Each expanded vertex is within $10(n-1)$ of $j$. Thus all
local restrictions used there fit inside $Q_m(j)$. The finished
terms are identical with and without $B$ among the pins.
Both laws dominate $K_\bullet$ and each remaining part obeys
\eqref{eq:patchtail} against the same $K_D^0$. Their log ratio
is therefore $O((M\alpha)^n)$. Use the conditional formulation
of \eqref{eq:logdep}.
\end{proof}

\begin{lemma}[Exponential screening before measurement]\label{lem:cellprior}
With a fixed sufficiently small
margin and constants independent of $I$,
\begin{align}
   \|h_i(J)\|_\infty &\le C,\notag\\
   \|h_i(I)-h_i(L_m(i))\|_\infty
                    &\le C e^{-cm}
 \label{eq:cellprior}
\end{align}
where the second estimate requires regularity
through distance $(m+10)s$ of $c_i$.
The same estimate holds with $I$ replaced
by any $J$ containing $L_m(i)$.
\end{lemma}

\begin{proof}
The first assertion uses Lemma~\ref{lem:logdep}
with the clearance $\delta s$ from all
other blocks. It also shows equivalence with product measure.

For the second, take $D=A_i$ in \eqref{eq:meshwall} at a vertex
of cell $i$, pin the blocks in $L_m(i)\setminus i$ and use $B$
for the other blocks of $J$. The available radius is $m-O(1)$.
By \eqref{eq:logdep} the log density change is
$h_i(J)-h_i(L_m(i))$. For bounded $m$ use the first assertion.
\end{proof}

\section{A finite set of readings on each cube}
\label{sec:cellreadings}
We approximate the hidden field on a block by a finite
list of smooth smears in independent noise.
The accuracy required of the list is measured by its
effect on the surrounding observations.
\subsection{A uniform measure of the effect of changing one block}

Take a thin open cubical collar $H_i$ about
the boundary of the cube of side $(1-\delta)s$
at $c_i$, say within maximum distance $\delta s/8$
of that boundary. It lies in the original
cube and separates $A_i$ from all other blocks.
Let $\mu_{H_i}$ be the law on this collar and
$k_i(x,t)$ the joint density of block and
collar relative to the product. Define
\begin{equation}
      d_i(x,x')=\int |k_i(x,t)-k_i(x',t)|\dd\mu_{H_i}(t).
 \label{eq:celldistance}
\end{equation}
For every $J$ containing $i$ we have
\begin{equation}
    |\log p_J(x,z)-\log p_J(x',z)|\le C d_i(x,x')
 \label{eq:cellchange}
\end{equation}
for almost all values in product measure,
writing $z$ for the other variables.
Indeed by Theorem~\ref{thm:collarmarkov} the conditional
density at $x$ given $z$ is the integral of $k_i(x,t)$ against
the conditional collar law given $z$. This law has density
at most $C$ relative to $\mu_{H_i}$ by the clearance and
Lemma~\ref{lem:logdep}. Now use \eqref{eq:cellprior} to take
logarithms. The same distance works for any number of exterior
assignments. Equivalence of laws allows independent replacements
in these essential bounds.

\subsection{The required accuracy}

Observe each block $X_i$ through a channel of strictly
positive likelihoods with independent randomness between
blocks. Denote the reading by $Y_i$, its law by $\nu_i$
and the law of $X_i$ given $Y_i=y$ in this one block
by $\pi_i^y$. Define
\begin{equation}\label{eq:cellprecision}
        e_i(y)=\iint d_i(x,x')\dd\pi_i^y(x)\dd\pi_i^y(x').
\end{equation}
This is the mean change of the collar law between posterior
draws. Use the superscript $\mathrm{ext}$ when measuring
\eqref{eq:celldistance} on the whole open exterior at maximum
radius $(1/2-3\delta/4)s$. This only increases $d_i,e_i$ since
restriction to the collar takes conditional expectations.

\subsection{Finite experiments on a normalized block}
For a limiting law $P$ use
\begin{equation}\label{eq:datanorm}
     \lambda_P(b)=\|b^{-3}\Phi(h(\cdot/b))\|_2,
            \qquad h(x)=e^{-|x|_2^2}.
\end{equation}
By \eqref{eq:continuumcomparison} it is comparable to
$\sqrt{k(b)}$ uniformly in $P,b$. Integrate over two separated
balls for the lower bound and use the integrable singularity
and Gaussian tails for the upper bound. As in \sect{sec:statement},
$S_b P$ is the law of $\Phi(b\,\cdot)/\lambda_P(b)$.

\begin{lemma}[Finite readings at every outcome]\label{lem:uniformdata}
Given $\varepsilon>0$, a finite list of experiments suffices
for every limiting law $P$ and every side $s$. Choose one
experiment from the list using only $S_s P$. It has finitely
many outcomes and
\begin{equation}\label{eq:uniformdata}
     e_i^{\mathrm{ext}}(y)\le\varepsilon\quad\text{for all }y,
     \qquad
     f_{ik}(x)=s^{-3}\lambda_P(s)^{-1}f_k((x-c_i)/s).
\end{equation}
Here $f_{ik}$ are its smooth compact tests inside the block.
Its likelihoods are trigonometric polynomials in the smears
$\Phi(f_{ik})$ with a common positive lower bound. Cube
symmetries and spin reversal permute the outcomes.
\end{lemma}

\begin{proof}
Fix $P$ on the unit block. Approximate the density
$k_P^{\rm ext}$ of block and exterior in $L^2$ of the product
law by $D(x,t)=\sum_j T_j(x)g_j(t)$, where $T_j(x)$ is the
sine or cosine of an interior smear $x(f_j)$ and $g_j$ is a
bounded Lipschitz cylinder. Use cylinder approximation and
uniqueness of Fourier transforms on finite lists of smears.

For each $T_j$ and its symmetry images read $N$ signs with
\begin{equation}\label{eq:binaryreading}
      \Pr(\pm1\mid x)=\tfrac12(1\pm T_j(x)/2).
\end{equation}
Call the record $Z$. All signs are independent given $x$.
Replace $T_j$ in $D$ by twice its sample mean to get
$\widehat D$. Each replacement is unbiased with conditional
variance at most $4/N$. Thus
\begin{equation}\label{eq:posteriorerror}
  \E[e_i^{\rm ext}(Z)^2]
      \le 2\E\|k_P^{\rm ext}(x,\cdot)-\widehat D(Z,\cdot)\|_2^2
      \le 2\|k_P^{\rm ext}-D\|_2^2+\frac8N\sum_j\|g_j\|_2^2 .
\end{equation}
Indeed by Jensen the squared cost is at most the mean squared
$L^2$ distance of two densities given $Z$. This equals twice the
conditional variance. Bound it by predicting with $\widehat D$
and use independence of the errors.

Take $0<\varepsilon<1$. Call a label good if its cost is at most
$\varepsilon/4$. Choose $D$, then $N$, so the others have total
probability $\rho<\varepsilon/16$ by \eqref{eq:posteriorerror}.
When one of
these occurs, draw a fresh label from the law of $Z$ given
that it is good. At each retained label the new posterior
is a mixture with weight $1-\rho$ on the original posterior
and $\rho$ on the common exceptional law. Since $d_i^{\mathrm{ext}}\le2$,
the cost is at most $\varepsilon/4+4\rho\le\varepsilon/2$.
The likelihoods remain trigonometric polynomials, the operation
respects the symmetries and each retained label has probability
at least $4^{-N_{\rm tot}}$ given any spin, for $N_{\rm tot}$ trials
in total.

\paragraph{Stability of a fixed experiment.}
For each fixed cylinder sum $D$ as above, the error
$\|k_P^{\rm ext}-D\|_2$ is continuous in the law. Indeed
Theorem~\ref{thm:kernellimit} gives this along mesh sequences.
For varying limiting laws use a diagonal sequence, approximating
the $j$th law by a mesh with error at most $1/j$ in this norm
value and on the first $j$ tests of a countable determining
family. Tightness identifies the limit.

Replacing $k_P^{\rm ext}$ by $D$ in the cost of any one label
changes it by at most
\begin{equation}\label{eq:readmetric}
         2\,\Pr(Y_i=y)^{-1/2}\|k_P^{\rm ext}-D\|_2 .
\end{equation}
Use the triangle inequality on the two draws and Cauchy--Schwarz.
Each posterior density against the prior integrates to one and
is at most $\Pr(Y_i=y)^{-1}$.
The cost computed with $D$ is continuous by weak convergence
on two independent blocks and an independent exterior, weighting
the blocks by the normalized likelihoods. This argument also
works for varying likelihoods with a common positive lower
bound and joint convergence with the cylinder tests. Approximate
at the fixed law \emph{after} choosing the channel, then use
continuity of the norm error. Thus the same experiment works
in a neighbourhood. A finite subcover of $\mathcal K$ gives
the list, with its common lower bound. Scaling to $S_s P$ gives \eqref{eq:uniformdata}.
\end{proof}

\section{Screening at prescribed readings}
\label{sec:readingswap}

Take a regular annulus as in \sect{sec:meshwall},
$R<|x-z|_\infty/s<R+L$, $R\ge0$, $L\ge L_0$,
with $L_0$ a fixed large constant. Partition by the radii of the
cell centres. Write $G$ for the blocks in the middle third
and $U,V$ for the inner and outer ends. Each includes
the blocks in its third. It can also contain the field on an open
region beyond the annulus at positive distance from the blocks
\emph{of the annulus}. Treat this extra field as one variable,
including any blocks it covers. The density bounds for it from
Lemma~\ref{lem:logdep} need only be finite. We can exhaust an
unbounded exterior by bounded regions.

\begin{theorem}[Screening across a band]\label{thm:readingswap}
Prescribe readings $y$ on $G$ with $e_i(y_i)\le\varepsilon$
at each site for sufficiently small fixed $\varepsilon$. Set
$E_{R,L}=C(1+R+L)^2 e^{-cL}$. For nonnegative tests $F,H$ on
opposite ends with positive finite means,
\begin{equation}\label{eq:readodds}
 \left|\log\frac{\E[FH\mid y]}{\E[F\mid y]\E[H\mid y]}\right|
                                      \le E_{R,L}.
\end{equation}
This holds also after separate positive weights at the ends,
including independent local noises. Thus readings beyond the
annulus, even within an extra spin region, can be prescribed by
weighting that end by their likelihood. The constants are independent
of the sizes of the ends.

In particular, let prescriptions $Y,Y'$ agree on $G$ and one
end, with either allowed to omit readings on the remaining end.
Write $\Pi_Y$ for the posterior. For a bounded test $Q$ of the
unchanged end including its prescribed readings,
\begin{equation}\label{eq:readingswap}
  \left|\int Q\dd\Pi_Y-\int Q\dd\Pi_{Y'}\right|
                      \le C E_{R,L}\|Q\|_\infty .
\end{equation}
\end{theorem}

\begin{proof}
Write $u,x,v$ for the hidden variables in $U,G,V$.
Given $x$ the two ends already satisfy
\begin{equation}\label{eq:bandprior}
 \left\|\log p_I+\log p_G-\log p_{U\cup G}
                        -\log p_{V\cup G}\right\|_\infty
                         \le C(1+R+L)^2 e^{-cL}.
\end{equation}
Indeed take a narrow collar about radius $R+L/2$. Its log
dependence on $V$ given $G$ has this bound by covering it with
$O((1+R+L)^2)$ unit cubes and applying \eqref{eq:logchain}
and \eqref{eq:meshwall}. Each cube has order $L$ layers around
it. The collar separates the ends, so averaging the conditional
prediction from the collar given $G,U$ preserves the bound.

\smallskip\noindent\emph{A common update on the middle sites.}
Let $\mu=\bigotimes_{i\in G}\pi_i^{y_i}$ and
$Z(u,v)=\int p_I(u,x,v)\dd\mu(x)$. We estimate the change of
$\log Z(u',v)-\log Z(u,v)$ as $v$ changes to $v'$. For $0\le t\le1$
use the probability
\[
  \rho_v(\dd x)\ \propto\
          p_I(u,x,v)^{1-t}p_I(u',x,v)^t\,\dd\mu(x).
\]
All comparisons of densities and oscillations below are essential
ones in the finite product measures. In particular they hold
for almost every choice of endpoints by Fubini.

Put $a_i=|c_i-z|_\infty/s-R-L/3$ and $b_i=L/3-a_i$ for $i\in G$.
The single-site conditional of $\rho_v$ relative to $\pi_i^{y_i}$
has log density, up to normalization, equal to the same convex
combination of the two $h_i(I)$ from Lemma~\ref{lem:cellprior}.
Replace $I$ there by $L_{m_i}(i)$ with $m_i=\lfloor b_i/4\rfloor$.
The resulting update $K_i$ ignores $v$. A common truncation
lets us sum influences on the regular grid alone, regardless
of the size of the outer end. Its total variation distance
to either true update is at most
\begin{equation}\label{eq:bandlocal}
                         \beta_i=C e^{-c b_i}
\end{equation}
by \eqref{eq:cellprior}, including normalization. At $m_i=0$
use the trivial bound. The neighbourhoods stay in the regular
annulus since $m_i\le L/12$. The extra end fields are allowed
in \eqref{eq:cellprior} since they lie in the distant set of
\eqref{eq:meshwall}.

Changing another middle coordinate $j$ changes this update in
total variation by at most
\begin{equation}\label{eq:bandinfluence}
      M_{ij}= C\min\{\varepsilon,e^{-c|c_i-c_j|_\infty/s}\},
                    \qquad M_{ii}=0.
\end{equation}
Indeed, truncate once more just before reaching $j$ for the
exponential estimate. For the other one write $q$ for the
normalized density of $K_i$ relative to $\pi_i^{y_i}$. It is
bounded by \eqref{eq:cellprior}, and \eqref{eq:cellchange} gives
$|q(x_i)-q(x_i')|\le C d_i(x_i,x_i')$. Integrating in both
variables yields $\int |q-1|\dd\pi_i^{y_i}\le C\varepsilon$
uniformly in the other sites. Compare both updates to this same
one-site law.

\smallskip\noindent\emph{Propagation of the errors.}
Let $\omega_i f$ be the essential oscillation of a bounded real
test when only coordinate $i$ changes. Put $w_i=e^{-\kappa b_i}$,
with $\kappa>0$ smaller than the decay exponents above. Since
$|b_i-b_j|\le |c_i-c_j|_\infty/s$, summability on the grid and
\eqref{eq:bandinfluence} give $\sum_j M_{ij}w_j\le w_i/2$ for
$\varepsilon$ sufficiently small. Put $[f]_w=\sum_i w_i\omega_i f$ and
$K=N^{-1}\sum_{i\in G}K_i$ with $N=|G|$.

Resampling $i$ removes its oscillation. For $j\ne i$,
$\omega_j(K_i f)\le\omega_j f+M_{ij}\omega_i f$ by varying
first the integrand and then the measure. Thus
$[K_i f]_w\le [f]_w-w_i\omega_i f/2$. Averaging and using
\eqref{eq:bandlocal} yields
\[
       [Kf]_w\le(1-1/(2N))[f]_w,\qquad
       |\rho_v(f-Kf)|\le (C/N)[f]_w .
\]
The same bounds hold for $v'$. The total oscillation of $K^n f$
tends to zero, since it is bounded by the sum of the individual
oscillations on this fixed finite set. Telescoping gives
\begin{equation}\label{eq:bandcomparison}
     |\rho_v f-\rho_{v'} f|\le\frac{2C}N\sum_{n\ge0}[K^n f]_w
                        \le 4C\sum_i e^{-\kappa b_i}\omega_i f .
\end{equation}

\smallskip\noindent\emph{Relative probabilities.}
The derivative in $t$ of the log normalizing integral is
$\rho_v f_v$, where $f_v(x)=\log p_I(u',x,v)-\log p_I(u,x,v)$.
We have $\omega_i f_v\le C e^{-c a_i}$. Indeed in the difference
at $i$ only $h_i(I)$ enters, and truncating it at
$\lfloor a_i/4\rfloor$ removes all dependence on $U$.
Also $\|f_v-f_{v'}\|_\infty\le C(1+R+L)^2 e^{-cL}$ by
\eqref{eq:bandprior}. Apply \eqref{eq:bandcomparison} to $f_v$,
then change $f_v$ to $f_{v'}$ and integrate from zero to one.
As $a_i+b_i=L/3$ and $N\le C L(1+R+L)^2$, decreasing the
exponent absorbs $L$ and gives
\[
  \left|\log\frac{Z(u',v)Z(u,v')}{Z(u,v)Z(u',v')}\right|
                    \le C(1+R+L)^2e^{-cL}.
\]
The end law given the middle readings has density proportional
to $Z$. Multiply the two-sided product comparison by the same
separate weights on both copies and by $F,H$ on the first copy.
Integration gives \eqref{eq:readodds}, also by truncation for
integrable tests. In particular reweighting one end changes the
law on the other by a density between $e^{\pm E_{R,L}}$.
Compare both prescriptions with the same unweighted end.
This gives \eqref{eq:readingswap} for $E_{R,L}\le1$, and for
larger errors the trivial bound suffices.
\end{proof}

\section{Localizing the contribution of one observation}
\label{sec:assignobservations}

Split the prediction at $j$ among readings at $i$. A column
recovers the prediction, a row measures the effect of the reading.
Parity controls the cost of moving a smooth weight from $j$ to $i$.

For an open set $O$ use the exterior test seminorm
\begin{equation}
    \|U\|_{O}^*=\sup_{\E|X|\le1}|\E[U X]| ,
             \qquad X\text{ bounded and measurable on }O .
 \label{eq:outsidetest}
\end{equation}
This equals $\|\E[U\mid O]\|_\infty$. By Lemma~\ref{lem:logdep}
it is at most $C\E|U|$ when the clearance from $O$ is at least
a fixed fraction of the support diameter. The pairing then
extends to all integrable tests on $O$.

For centred spin-even $U$ in a ball of radius $s$, take $O$
outside the concentric ball of radius $r\ge C_0 s$. Then
\begin{align}
    \|U\|_O^*&\le C(s/r)^p\E|U|, &p&=p_-=1+\epsilon>1,
                                                    \label{eq:unieven}\\
    \|U\|_O^*&\le C(s/r)^{p+1}\E|U|
                     &&\text{if $U$ is also odd under point reflection.}
                                                    \label{eq:univector}
\end{align}
Use \eqref{eq:evenlimit} and \eqref{eq:evenwindows} with
\eqref{eq:patchpowers}. Decompose a point-odd function into
coordinate reflection parities about the centre. Each projection
contracts the first norm and is odd in at least one coordinate
if nonzero. Constants absorb the change from cubes to balls.

\paragraph{One tensor identity for the sites.}
On a finite set $J$ let $E_i$ average coordinate $i$ against
a fixed reference probability. All other coordinates, even
outside $J$, stay fixed. Use these independent averages also
when the physical law is correlated. Write $E_J=\prod_{i\in J}E_i$
and $T_i(t)=(1-t)E_i+tI$. For bounded $f$ set
\begin{equation}\label{eq:siteallocation}
    \mathcal B_i^J f=\int_0^1 (I-E_i)
              \prod_{j\in J\setminus i}T_j(t) f\,\dd t,\qquad i\in J .
\end{equation}
Differentiate $\prod_{j\in J}T_j(t)$ and integrate to obtain
\begin{equation}\label{eq:blockdifference}
 \sum_{i\in J}\mathcal B_i^J f=f-E_J f,\qquad
 \|\mathcal B_i^J f\|_\infty\le\omega_i f\le2\|f\|_\infty .
\end{equation}
Here $\omega_i f$ bounds the absolute difference when only
$i$ changes. Average this difference to get the estimate,
using essential bounds in product measure or pointwise bounds
for continuous functions. On a product of centred factors indexed
by $\varnothing\ne S\subset J$ each $i\in S$ gets $1/|S|$ of
the product, since the integrand contributes $t^{|S|-1}$.

The rule commutes with reference averages and respects
relabelling with the reference laws. On $f_S$ depending only
on $S$, possibly extending beyond $J$, it vanishes for $i\notin S$
and otherwise equals $\mathcal B_i^{J\cap S}f_S$. In particular
we may enlarge $J$ by unused sites. In \chap{cells} and
\chap{analytic} we apply this rule to log densities.

\paragraph{The two sums.}
Use the exterior of a Euclidean ball, $O_r(x)$, and the
grid of side $a$ with the same finite experiment from
Lemma~\ref{lem:uniformdata} on every block. Choose its
accuracy as in Theorem~\ref{thm:readingswap}. Put
\[
 J_i=L_m(i),\qquad K_i=L_{\lfloor m/4\rfloor}(i),\qquad
              [G]=\E[G\mid\Phi]-\E G,
\]
where $m$ is a large integer. The brackets average the
reading noises and centre in the true law. Apply
$\mathcal B_i^J$ of \eqref{eq:siteallocation} to readings,
using their single-site laws $\nu_i$ for the independent draws.

A variable $U_j$ may use the spin block and reading at $j$
and a spin region in the gaps within $2a$ of $c_j$ in maximum
norm, at distance at least $c a$ from all blocks. Suppose
$\|U_j\|_\infty\le M$. Set
\begin{align}
 P_j(J)&=\E[U_j\mid Y_J],\qquad
 W_{ij}=\begin{cases}
      [\mathcal B_i^{J_i} P_j(J_i)]& j\in K_i,\\
       0& j\notin K_i,
       \end{cases}
 & D_i(U)&=\sum_j W_{ij}.
 \label{eq:allocations}
\end{align}

\begin{lemma}[Sums by site and by reading]\label{lem:allocations}
For centred $U_j$, the entries are supported within $Cma$
of $c_i$, satisfy $\sum_j\|W_{ij}\|_\infty\le CM$, and for
$r\ge C_0ma$,
\begin{equation}\label{eq:sumcolumn}
    \left\|\sum_i W_{ij}-U_j\right\|_{O_r(c_j)}^*
                                            \le CM e^{-cm}.
\end{equation}
Suppose also that grid translations and point reflections at
centres permute the $U_j$ with their sites, and that each $U_j$
is even under simultaneous reversal of spins and readings.
For smooth compactly supported $f$ and $O$ at distance $r>0$
from its support, as $ma\to0$,
\begin{equation}\label{eq:sumrow}
 \left\|\sum_j f(c_j)U_j-\sum_i f(c_i) D_i(U)\right\|_{O}^*
 \le C_{f,r} M a^{p-3}\big(e^{-cm}+a^2\big).
\end{equation}
One may replace $D_i(U)$ by any centred spin-even observation
within $Cma$ of $c_i$ differing from it by at most $CM e^{-cm}$
in supremum norm, with a possible decrease of $c$.
\end{lemma}

\begin{proof}
Each entry costs at most $4M$ by \eqref{eq:blockdifference}.
We need two comparisons from \eqref{eq:readingswap}.
For $j\in K_i$, $P_j(J_i)$ and $P_j(J_j)$ differ by at most
$CM e^{-cm}$ in supremum by the common annulus of radii
$ma/3,ma/2$ about $c_j$. Apply $\mathcal B_i^{J_i\cup J_j}$
to their difference. By restriction this replaces $J_i$ by
$J_j$ in the entry at the same cost up to a constant.

If $i\in J$ and $|c_j-c_i|_\infty\ge ma/4-3a$, use instead
the annulus of radii $ma/12,ma/6$ about either centre,
assuming $J$ contains it. Vary only the reading at $i$. The
extra spin region at $j$ stays on the unchanged end, so
\begin{equation}\label{eq:farreading}
      \|\mathcal B_i^J P_j(J)\|_\infty
                    \le\omega_i P_j(J)\le CM e^{-cm}.
\end{equation}
Thus in column $j$ we may use $J_j$ throughout and include
all $i\in J_j$, decreasing $c$ to absorb powers of $m$.
The sum gives $[P_j(J_j)]$ up to $CM e^{-cm}$ in supremum
by \eqref{eq:blockdifference}, since centring removes $E_{J_j}P_j(J_j)$.

For a nonnegative exterior test $X$ of first norm one, the
remaining error in the pairing is the mean conditional
covariance of $U_j,X$ given $Y_{J_j}$. By \eqref{eq:readodds}
through the first annulus its absolute value before averaging
is at most $CM e^{-cm}\E[X\mid Y_{J_j}]$. Use positive and
negative parts for signed tests. This proves \eqref{eq:sumcolumn}.

\paragraph{From columns to rows.}
Write $E_j=U_j-\sum_i W_{ij}$. The difference in \eqref{eq:sumrow}
is the sum of $f(c_j)E_j$ over $j$ and $(f(c_j)-f(c_i))W_{ij}$
over $i,j$.
After averaging the reading noise each $E_j$ is a centred
spin-even observation supported within $Cma$ of $c_j$. Condition
it on the open collar of radii $2C_0ma,3C_0ma$, increasing $C_0$
if necessary. This preserves exterior pairings by
Theorem~\ref{thm:collarmarkov} and costs at most $CM e^{-cm}$
in supremum by \eqref{eq:sumcolumn}. By \eqref{eq:unieven}
its pairing with a unit test on $O$ costs
$C_r M e^{-cm}(ma)^p$ when $f(c_j)\ne0$. The same bound holds
directly for the allowed change of a row.

For the second sum use successive neighbourhoods. Write
$W^{(k)}$ for \eqref{eq:allocations} with $k$ in place of $m$ and put
$W^{(0)}=0$. For $1\le k\le m$,
\begin{equation}\label{eq:rowlayers}
   V^{(k)}_{ij}=W^{(k)}_{ij}-W^{(k-1)}_{ij},\qquad
   \|V^{(k)}_{ij}\|_\infty\le CM e^{-ck},
   \qquad V^{(k)}_{ij}=0\quad(j\notin L_{\lfloor k/4\rfloor}(i)).
\end{equation}
For an old entry apply the first comparison to the two nested
sets, both containing the annulus of radii $ka/3,ka/2$ about $c_j$.
For a new entry the centre distance is $ka/4$ and
\eqref{eq:farreading} applies. For bounded $k$ use the entry bound.
Summing $C(1+k)^3$ entries per layer proves the asserted row bound.

In row $i$ of layer $k$ expand $f(c_j)$ about $c_i$. The linear
sum is centred, spin-even and odd about $c_i$. Its first norm costs
$C_f M e^{-ck}a(1+k)^4$, the centred spin-even remainder
$C_f M e^{-ck}a^2(1+k)^5$. Use \eqref{eq:univector} and
\eqref{eq:unieven} respectively at radii $Cka,r/2$. The cost is
$C_{f,r}M a^{p+2} e^{-ck}(1+k)^{p+5}$. Sum over $k$ and $O_f(a^{-3})$
sites, decreasing $c$ to absorb $m^p$ in the column estimate.
This gives \eqref{eq:sumrow}.
\end{proof}

%% file: 33-prediction.tex
\chapter{The translation current and its exterior bound}\label{ch:prediction}
\begin{chapterguide}
Theorem~\ref{thm:exactcurrent} gives the contact at a spin.
Forward shifts \eqref{eq:logshift} identify the derivative even at
equal times. Lemma~\ref{lem:boundedrep} gives bounded
spin representatives.
Theorem~\ref{thm:gapcharges} shows that the charges fix the tensor.
Lemma~\ref{lem:twoexteriors} retains the size of an exterior
prediction in the limit, giving Theorem~\ref{thm:microscopicstress}.
\par\smallskip
\road{sec:current}{An additive current for each direction of translation}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:exterior}{Bounded spin representatives for an edge}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:gapcharges}{Uniqueness from the charges in gaps between blocks}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:microscopicstress}{A uniform third power for the microscopic tensor}.
\end{chapterguide}

\section{An additive current for each direction of translation}
\label{sec:current}

Return to the transfer matrix \eqref{eq:UV} in \chap{transfer}.
All matrix norms in this calculation are operator norms.
Choose one coordinate as $t$. We will give a single assignment
to oriented lattice edges, independent of the region whose
flux is measured. The negative sign in \eqref{eq:weighted}
will give the positive divergence after summation by parts.
We first work in a finite transverse
square with free sides and infinite time. Normalize $T$ as in
Section~\ref{sec:generator}, and take $\beta=\beta_c$.

\subsection{Energy and its spatial transport}

At a site $x$ of the layer put
\[
    k_x=-\gamma X_x+\tfrac12\sum_{e\ni x}h_e,\qquad
    e_x=k_x-\omega(k_x)\1,\qquad H=\sum_x e_x.
\]
The last identity uses \eqref{eq:sumH} and $H\Omega=0$.
All $e_x$ are real symmetric and invariant under simultaneous
spin flip. For a positive coordinate edge $b$ of the layer,
let $\lambda_b(x,y)$ be the oriented number of traversals
of $b$ averaged over the shortest lattice paths from $x$ to
$y$, counting a reverse traversal negatively. These paths
stay in the square. Use
\begin{align}
       j_b&=\tfrac12\sum_{x,y}\lambda_b(x,y)[e_y,e_x],
       &\quad \operatorname{div}_{\rm sp}j(x)&=[H,e_x].
 \label{eq:spatialcurrent}
\end{align}
The divergence is outgoing minus incoming. The formula follows
by cancellation at the internal vertices of each path.
For a spatial edge $b$ define the real skew-symmetric matrix
\begin{equation}
       l_b=\int_{\R} p(u)\alpha(u)j_b\dd u,\qquad
       p(u)=\frac2\pi \log\coth(\pi |u|/2).
 \label{eq:averaged}
\end{equation}
Here and below $b$ in a subscript on a current denotes an
edge, unrelated to the spin normalization $b_R$.

\begin{lemma}[Transport over a unit interval]\label{lem:unittransport}
For $\mathcal B(A)=(A T+T A)/2$ we have
\begin{align}
       \mathcal B(l_b)&=\int_0^1 T^s j_b T^{1-s}\dd s,
       & T e_x-e_x T&=-\mathcal B(\operatorname{div}_{\rm sp}l(x)).
 \label{eq:oneinterval}
\end{align}
The norms of $k_x,j_b,l_b$ are bounded uniformly. Each has
an operator-norm limit under exhaustion, and its approximation
on a free square of radius $m$ about the indicated site or
edge has error $C e^{-m/16}$ in this norm. For $e_x$ use the
same approximation with its expectation taken in the original state.
\end{lemma}
\begin{proof}
The positive kernel $p$ has Fourier transform
$2\tanh(v/2)/v=1/f(v)$, the reciprocal of the multiplier in
\eqref{eq:logkernel}, including at zero. Indeed differentiate
in distributions, using
$p'(u)=-2/\sinh(\pi u)$ in principal value and the
transform in Section~\ref{sec:operator}. The kernel is
integrable near zero and decays exponentially at infinity.
The first identity now follows entrywise in the energy
basis. Integrate the derivative of $T^s e_x T^{1-s}$, using
\eqref{eq:spatialcurrent}, to get the second identity.
Reality follows by pairing opposite real times.

Take $1/8<c<c'<\kappa$ as in Theorem~\ref{thm:operator}.
Expand $k_x$ in successive differences on graph balls of
integer radii $a\ge0$ about $x$, starting from zero before
radius zero. Each term costs $C e^{-c'a}$ by
\eqref{eq:HSlocal} and \eqref{eq:sumH}. Intersect all balls
with the original square. Scalar centering drops out of
commutators.

In $j_b$ a commutator of two such terms of radii $a,d$ vanishes
unless $|x-y|_1\le a+d$. A shortest path using $b$ then has
both endpoints within $a+d$ of $b$. Hence the entire term is
unchanged on cutting down to the square of radius $m$ about $b$
if $2(a+d)+2\le m$. This also preserves all shortest paths.
There are only polynomially many choices for fixed $a+d$.
Summing the remaining terms with weight $C e^{-c'(a+d)}$
gives error $C e^{-cm/2}$.

For $l_b$ expand $j_b$ itself in successive square differences,
now of cost $C e^{-cs/2}$ at radius $s$. For $s\le m$ compare
their evolutions with and without the crossing bonds of the
radius $m$ square. By \eqref{eq:timecut} and the norm bound
the error on that term is at most
\[
 C e^{-cs/2}\min\{1,(1+m)e^{\pi|u|-c(m-s)}\}
 \le C\sqrt{1+m}\,e^{-cm/2}e^{\pi|u|/2}.
\]
This is integrable against $p(u)$. Sum over $s\le m$ and use
the norm tail for $s>m$. The slack in $c>1/8$ absorbs the
polynomial factor, giving the stated estimate and norm limits.
\end{proof}

\subsection{A lattice divergence and its contact}

Time increases from left to right in each matrix product.
The row index of $T$ is the earlier layer. Use integer times for
the spins and label the gap from $n$ to $n+1$ by $g=n+1/2$. For a product of spins, insertion
of $[A]_g$ means replacing $T$ in this gap by $\mathcal B(A)$.
Use the following currents on positive edges, extending by
antisymmetry to the reverse orientations.
\begin{align}
 I_t(n+1/2,x)&=[e_x]_{n+1/2},\notag\\
 I_b(n)&=\tfrac12\left([l_b]_{n-1/2}+[l_b]_{n+1/2}\right).
 \label{eq:edgecurrents}
\end{align}
In the second line $b$ already encodes the spatial direction
and position. These insertions have zero vacuum mean.
At a gap they are also ordinary functions of the two spin
layers. For a finite matrix $A$ use
\begin{equation}
       [A]_g(s,s')=\frac{(A T+T A)_{s,s'}}{2 T_{s,s'}},
               \qquad s=\sigma_n,\quad s'=\sigma_{n+1}.
 \label{eq:classicaledge}
\end{equation}
The denominator is strictly positive. When $A$ acts on
a patch, the ratio depends only on the patch and its
nearest neighbours in those layers. For instance every
term of $A T$ changes the first layer on the patch alone.
Only the incident transverse and crossing factors survive
division. This observation also applies at infinite width
to every finite approximation of the matrices.

\begin{theorem}[Exact divergence]\label{thm:exactcurrent}
In the matrix element with an arbitrary spin
list, the divergence of \eqref{eq:edgecurrents} at $(n,x)$
has precisely the effect of replacing the product $S$ of
the spins in layer $n$ by $[S,e_x]$. For a point spin at
$y$ in that layer its term in the product rule is bounded
in norm by $C e^{-c|x-y|_1}$. Summing that term over $x$
replaces $Z_y$ by $[Z_y,H]$. These assertions persist under
exhaustion in matrix elements of the given lists.
\end{theorem}
\begin{proof}
Fix $x$ and put $D=\mathcal B(\operatorname{div}_{\rm sp}l(x))$.
By \eqref{eq:oneinterval},
\[
        \mathcal B(e_x)=e_x T-D/2=T e_x+D/2 .
\]
Use the first expression in the forward gap and the second in
the backward gap. The two $D/2$ terms cancel the spatial
divergence at $n$, leaving
\[
       TS\mathcal B(e_x)-\mathcal B(e_x)ST
               +\tfrac12(TS D+D ST)=T[S,e_x]T .
\]
The commutator bound follows by truncating $k_x$ short of
$y$, and summation gives the asserted total. The infinite
width passage follows from the norm tails, the local
ratios \eqref{eq:classicaledge} and convergence for fixed
spin functions. For a local matrix at an integer layer
one may use a neighbouring gap with one-sided insertion
$A T$ in the numerator. The exponential bound on the
commutators permits summation over the entire layer.
\end{proof}

In particular the bulk divergence is exponentially small
in lattice distance from a fixed spin list. To interpret the
contact we need derivatives at a lattice tuple, even on the
boundary of several time orders.

\subsection{Derivatives when spins share a layer}

\begin{lemma}[A commutator at a marked spin]\label{lem:ordered}
Let $z_a=(n_a,y_a)$, $1\le a\le N$, be the sites of $N$ spins
in increasing time order, with arbitrary order on ties. Suppose
$X=(z_a/R)_a$ stays in a compact set of distinct configurations.
In the ordered transfer product replace spin $a$ by $R[Z_{y_a},H]$.
Write $C_{R,a}$ for the width limit of this matrix element
times $b_R^N$. With $P_R$ the polynomial of Lemma~\ref{lem:tuplechart}
at parameter $\lfloor R^{1/4}\rfloor$ about $X$, for every $B>0$,
\begin{equation}\label{eq:rayderiv}
            C_{R,a}=\partial_{x_a^t}P_R(X)+O_B(R^{-B}).
\end{equation}
Thus along each spin subsequence the limit is
$\partial_{x_a^t}S_N(X)$ locally uniformly.
\end{lemma}

\begin{proof}
Let $\mathcal S_i$ evaluate a function after shifting all spins
in slots $k>i$ one lattice step forward in time. Thus $\mathcal S_0$ translates the whole
list and $\mathcal S_N=I$. All nonnegative powers preserve the order.
On a polynomial of degree at most $m$ in physical coordinates,
\begin{equation}\label{eq:logshift}
 h_m(t)=\sum_{j=1}^m\frac{(1-t)^j}{j},\qquad
 h_m(\mathcal S_i)=-\frac1R\sum_{k>i}\partial_{x_k^t}.
\end{equation}
Indeed $\mathcal S_i=\exp(R^{-1}\sum_{k>i}\partial_{x_k^t})$,
and the logarithm terminates by nilpotence. Subtract at consecutive cuts to isolate a single mark.

The same polynomial in $T$ approximates $H=-\log T$.
For $0<t\le1$ and any integer $K\ge1$ the geometric tail gives
\begin{equation}\label{eq:gapnewton}
 0\le t^{K+1}(-\log t-h_m(t))
      \le\frac{t^K(1-t)^{m+1}}{m+1}\le C_K m^{-K-1}.
\end{equation}
Use this at finite width. Move $T^{-K-1}$ to the right vacuum,
conjugating each intervening spin by at most $K+1$ inverse steps.
Lemma~\ref{lem:oneunit} bounds the cost uniformly. This argument
requires no positive gap adjacent to the mark.

A factor $T$ just after the spin realizes $\mathcal S_a$.
Just before the spin it realizes $\mathcal S_{a-1}$. This includes both ends since
$T\Omega=\Omega$. Using lattice values $D_{R,N}$ from
\sect{sec:analyticlists}, we get in the width limit
\[
 C_{R,a}=R\big(h_m(\mathcal S_a)-h_m(\mathcal S_{a-1})\big)D_{R,N}(X)
              +O_{K,N}(R^{1+3N/2}m^{-K-1}).
\]
The width limit itself follows by first fixing $m$ and then
letting $m\to\infty$ at fixed $R$.

Take $m=\lfloor R^{1/8}\rfloor$. On all the nodes used above
replace $D_{R,N}$ by $P_R$ and then by its Taylor polynomial of
degree $m$ about $X$. The errors are $C e^{-c R^{1/4}}$ and
$C(Cm/R)^{m+1}$ respectively, by the chart bound on a complex
ball of fixed radius. The coefficient sum is at most $C R 2^m$, so both errors
remain $O_B(R^{-B})$.
Apply \eqref{eq:logshift} and take $K$ large to obtain
\eqref{eq:rayderiv}. The charts converge with their derivatives
on smaller balls by holomorphic compactness and identification
on the real grid by Riemann summation against the limiting
moment measures.
\end{proof}

\section{Bounded spin representatives for an edge}
\label{sec:exterior}
The denominator in \eqref{eq:classicaledge} can make an
operator of norm one on $n$ sites cost an exponential in $n$
as a spin function. We need to multiply currents constructed
in different transfer directions. For this we will replace
the ratio by its conditional mean at distance comparable to
the diameter of the patch.

\subsection{Opening a layer inside a box}

At time zero let $A$ act on a finite patch $S$. To put it
just after the spins on that layer, use
\[
            F_A(s,s')=(AT)_{s,s'}/T_{s,s'}
\]
on times zero and one. As in \eqref{eq:classicaledge} only
incident bonds enter. This defines the same function for all
sufficiently wide cylinders. In tests disjoint from $S$ the
placement relative to other spins on the layer is immaterial.

\begin{lemma}[The outer spins of a box]\label{lem:boundedrep}
Let $A$ be real and $S\subset Q_m(x)$ with $m\ge1$ and
$x$ on the layer. Take a rectangular box symmetric in time
about zero with $x$ inside at distance at least $L\ge C_0 m$
from its boundary. Let $a(A)$ be the conditional mean of
$F_A$ given the boundary spins. Then
\begin{equation}\label{eq:boundedrep}
  \|a(A)\|_\infty
  \le\cosh\!\left(C\sqrt{A_L/A_m}\right)\|A\|
  \le (1+C' A_L/A_m)\|A\|.
\end{equation}
Time reflection takes $a(A)$ to $a(A^{\mathsf T})$. For any
exterior test, including one on the boundary, replacement
by $a(A)$ is exact. Simultaneous replacements in disjoint
boxes work also with different choices of time.
\end{lemma}
\begin{proof}
Open the middle layer on $S$ as in \eqref{eq:openedplane}.
For boundary assignment $\xi$, take $\alpha_\xi$ from the
upper half and $\beta_\xi$ from the lower. We have
\[
                     a(A)(\xi)=\operatorname{tr}(A R_S(\xi)).
\]
Indeed the denominator of $F_A$ cancels the first upper
transfer. Its numerator then changes the upper assignment
from $u$ to $v$ in the term $A_{uv}$, including the upper
half of the layer bonds. The spins off $S$ in that layer
are summed with the same assignment in the two halves.
This gives the displayed trace, and reflection transposes
$R_S(\xi)$.

By Corollary~\ref{cor:twoassigned} the log cross ratio of
assignments on $S$ and the boundary costs at most
$C\sqrt{A_L/A_m}$ even with all other layer spins pinned.
Thus \eqref{eq:openednorm} and trace duality give
\eqref{eq:boundedrep}. The replacement statements follow
by conditional independence across the fixed boundaries.
\end{proof}

For $e_x$ and $l_b$ take successive differences $A_m$ of
the approximants of Lemma~\ref{lem:unittransport}, starting
from zero. They have radius $O(m)$ and norm $O(e^{-cm})$.
Choose the patches and boxes equivariantly under layer
symmetries, averaging the choices centred on either endpoint
in the edge case. Preserve transpose and spin-flip parity.
Use boxes of radius a sufficiently large fixed multiple of
$m$. Then
\begin{equation}\label{eq:arep}
        a=\sum_{m\ge1} a(A_m),\qquad
        \|a(A_m)\|_\infty\le C e^{-cm}.
\end{equation}
Denote the resulting real spin functions by $\mathsf e_x$
and $\mathsf l_b$. Both are centred, spin-even and have
approximants of radius $D$ with uniform error $C e^{-cD}$.
Time reflection fixes $\mathsf e_x$ and reverses $\mathsf l_b$.
The energy summands are centred separately.

In a transfer pairing with finitely many spins at distance
at least $D$, the replacement error is $O(e^{-cD})$ before
normalization. Indeed take the summands with boxes of radius
at most $D/4$, use Lemma~\ref{lem:boundedrep}, then sum the
two tails by matrix and supremum norms respectively. The same
proof works for finitely many insertions in one transfer
direction at mutual distances at least $D$, including products
across a reflection. At distinct times the one-sided ratios
give the matrix product. At equal times the truncated patches
have no mutual incident bonds, so the ratios multiply to the
ratio for the product matrix.

\subsection{Signs and edge averages}

For translation in direction $t$ choose that direction as
transfer time. Write
\begin{equation}\label{eq:microB}
  B_{tt}(z)=-\mathsf e(z),\qquad
  B_{\mu t}(z)=-\mathsf l_{(z,z+e_\mu)}
                          \quad(\mu\ne t).
\end{equation}
The second function is at integer time $z_t$. The nine
entries are unsymmetrized. Under point inversion the
diagonal entry is even at its site. The other entry is even
about the edge midpoint since time reflection and reversal
of the transverse edge each change the sign. In particular
inversion about zero moves its anchor to $-z-e_\mu$ with no
sign.

Define the spin representative $\mathsf I_{\mu t}(z)$ on the
edge from $z$ to $z+e_\mu$ by
\begin{equation}\label{eq:microaverage}
 -\mathsf I_{\mu t}(z)=
 \begin{cases}
    \tfrac12(B_{tt}(z)+B_{tt}(z+e_t)),&\mu=t,\\
    \tfrac14(B_{\mu t}(z-e_t)+2B_{\mu t}(z)
                            +B_{\mu t}(z+e_t)),&\mu\ne t .
 \end{cases}
\end{equation}
The minus sign gives the convention in \eqref{eq:weighted}.
In tests at distance $D$ the error in replacing the matrix current
by $\mathsf I$ is $O(e^{-cD})$ before normalization. Indeed
$\mathcal B$ averages the two endpoint placements, and the spatial
current also averages over the two adjacent gaps. Moving an insertion
from just before to just after the spins on the same layer costs
$O(e^{-cD})$ by truncation short of those spins. Now use
\eqref{eq:arep}. At contacts keep \eqref{eq:edgecurrents}.

\subsection{The translation charge on separated tests}

For a smooth compactly supported scalar velocity $v$ write
$v_q=v(q/R)$ and
\begin{equation}
      C_R(v)=-R\sum_{q\in\Z^3}\sum_{\mu=1}^3
                 (v_{q+e_\mu}-v_q)\,\mathsf I_{\mu t}(q).
 \label{eq:weighted}
\end{equation}

\begin{theorem}[The charge across a gap]\label{thm:contactall}
Suppose $v$ is constant in neighbourhoods of the distinct
limiting spin positions $z_i/R\to x_i$, with possibly different
constants. Then in each spin subsequence
\[
     b_R^N \E\left[C_R(v)\prod_i\sigma_{z_i}\right]
         \longrightarrow \sum_i v(x_i)\partial_{x_i^t} S_N(X).
\]
This holds uniformly on separated compact subsets of those
neighbourhoods. For smooth spin smears with mutually disjoint
compact supports there, the right side after integration is
$-\sum_i \E[\Phi(\partial_t(v f_i))\prod_{j\ne i}\Phi(f_j)]$.
\end{theorem}
\begin{proof}
All active edges are at distance at least $cR$ from the
spins. By \eqref{eq:arep} restoring the matrix insertions
costs at most $C R^4 b_R^N e^{-cR}$. Summation by parts
gives the divergence at each site times $Rv_q$. By
Theorem~\ref{thm:exactcurrent} only layers containing a spin
contribute. For the term at the
$i$th spin we may replace the velocity on its layer by the
constant $v(x_i)$, with exponentially small error. Indeed
away from a fixed neighbourhood the commutator has an
exponentially summable tail beginning at distance $cR$.
The sum on that layer replaces the spin by $[Z,H]$ in its
ordered product. Lemma~\ref{lem:ordered} now gives the
first assertion, regardless of ties. Riemann summation
and integration by parts prove the second.
\end{proof}

\section{Uniqueness from the charges in gaps between blocks}
\label{sec:gapcharges}

A column of the translation tensor is determined by its
charges, given locality, parity and a bound on growth. This
will give both the third power for the lattice current and
uniqueness of its limit at each spin law. We use neither
scale symmetry nor symmetry between tensor indices.

Here are the precise locality assumptions.
Let $A=(A_i)_{1\le i\le3}$ be three centred
point insertions on one of the spin laws.
They pair linearly with integrable observations
at positive clearance and have consistent
bounded conditional means there, as in
\eqref{eq:outsidetest}. The point pairings
are continuous in position off the observations.
In addition suppose that for $0<s\le1$
each $A_i(x)$ can be replaced, in all
pairings outside $B(x,s)$, by an observation
in that ball of supremum at most
\begin{equation}
                         C s^{-d}.
 \label{eq:gapgrowth}
\end{equation}
The representative may depend on $s$.
It suffices throughout to have this property
on cubes in place of balls, up to changing
constants. We call these insertions local
with growth at most $d$ here. Assume each entry is translation
covariant, spin-even and even under point inversion about its
centre. All these conditions are on the pairings. They require
no simultaneous choice of representatives.

\begin{theorem}[Zero translation charges]\label{thm:gapcharges}
Assume $d<p+2$ with $p>1$
as in \eqref{eq:unieven}--\eqref{eq:univector}.
Suppose
\begin{equation}
        \sum_i\laa{A_i(\partial_i v)\,X}=0
 \label{eq:gapzero}
\end{equation}
for every smooth compactly supported scalar
$v$ and all spin observations at positive
distance from $\supp\nabla v$. They may be
on different constant regions of $v$. Then
all exterior pairings of $A$ vanish. In
particular the translation tensor is unique
in this class, also among tensors given
only in a fixed system of axes. The same
conclusion holds using \eqref{eq:gapzero}
just on products of spin smears at the
indicated separation.
\end{theorem}

We give the density argument for the last sentence, also for
later use. The left side is continuous on $L^1$ tests at fixed
clearance by \eqref{eq:gapgrowth}. Products of smooth smears
in any open region, including the empty product, span a dense
subspace in each finite $L^q$ there. Indeed an annihilator
has zero Fourier transform on each finite collection of smears
by exponential moments. Use cylinder density. One can require
disjoint compact supports within each product. Split the smears
by a fine smooth partition of unity and omit terms having two
labels in touching patches. The error in any even moment tends
to zero by integrating the locally integrable Wick bound on
shrinking neighbourhoods of diagonals. This also allows each
smear to lie in just one constant region of $v$.

\subsection{Putting the test in the gaps}

Write $A(\nabla v)=\sum_i A_i(\partial_i v)$
and use similar notation for vector tests.
Fix a component $k$, a smooth compactly
supported scalar $f$ and a bounded spin
observation $X$ with positive clearance from
the support. It suffices to treat a support
in a ball of radius $r$ with clearance at
least $r$, by a finite partition of unity.
Take $r\le1$ fixed, and send the mesh $a$
to zero.

Use the uniform grid of side $a$ with centres $c_j$,
margin $\delta$ and the finite readings of
\sect{sec:assignobservations}. There is a smooth partition
of unity $\chi_j$ such that $\chi_j$ is one
on a neighbourhood of its block, supported
within maximum distance $(1+\delta)a/2$
of $c_j$, and the support of each gradient
has distance at least $c\delta a$ from
every block. Take translates of an even
one-dimensional cutoff with the two adjacent
transitions complementary, and form the
product in the three coordinates. All
derivatives of order $l$ cost $C_l a^{-l}$.
In particular point reflection about any
centre permutes the tests with their blocks.

In pairings with $X$ one can replace $f$
by $\sum_j f(c_j)\chi_j$ at cost $O_{f,r}(a)\E|X|$.
Indeed the error is uniformly $O_f(a)$ with
fixed bounded support and the point bound
at fixed clearance applies. For each relevant
$j$ use \eqref{eq:gapzero} on
$v=(x_k-c_{jk})\chi_j$. This gives
\begin{equation}
   \laa{A_k(f) X}
    =-\sum_j f(c_j)\laa{R_j X}+O_{f,r}(a)\E|X|,
 \qquad R_j=A\big((x_k-c_{jk})\nabla\chi_j\big).
 \label{eq:gapfirst}
\end{equation}
The insertion $R_j$ is now in the gaps.
It is centred, spin-even and even under
reflection about $c_j$. It has a representative
bounded by $C a^{3-d}$ in a neighbourhood of
the gaps of radius $c'\delta a$, still
disjoint from the blocks. Indeed split the
gradient support into a fixed number of
patches of sufficiently small relative
diameter. For each patch use the point
representatives inside a common small ball
and integrate against the test.

For precision about this integration, use
Riemann sums with representatives in the
ball. They are uniformly bounded by the
sum of the absolute weights times the
point bound. Any weak star limit in the
bounded functions on the ball gives the
desired integral on the exterior by continuity
of the pairings. We use this convention for
all gap tests below. The same support
argument gives cost $C a^{2-d}$ for
$A(\nabla\chi_j)$. By \eqref{eq:gapzero}
the latter has conditional mean zero
given \emph{any} finite set of the blocks.

The same holds given any finite set of readings. We may
choose the gap representatives by translation from one cell,
averaging over the two required symmetries.

\begin{proof}[Conclusion of Theorem~\ref{thm:gapcharges}]
Use $U_j=-R_j$ in Lemma~\ref{lem:allocations} with
$M=C a^{3-d}$. Inversion permutes these variables with their
blocks by Corollary~\ref{cor:rotations}. The parity bounds
\eqref{eq:unieven}--\eqref{eq:univector} hold in $P$ by
\eqref{eq:evenlimit}. In row $i$ the conditional mean of
$A(\nabla\chi_j)$ is zero, so we may replace $c_{jk}$ by
$c_{ik}$ in every summand before taking the difference.
Thus
\begin{equation}\label{eq:gaprow}
 \sum_{j\in K_i}P_j(J_i)=
 -\E\left[A\left((x_k-c_{ik})\nabla\sum_{j\in K_i}\chi_j\right)
                                                \,\middle|\,Y_{J_i}\right].
\end{equation}
The gradient on the right is confined to the outer boundary
of this group of cubes. Split it into $O((1+m)^2)$ gap patches
at maximum distance at least $ma/4-3a$ from $c_i$.
Each costs $C(1+m)M$ by the same argument as for $R_j$.
After $\mathcal B_i^{J_i}$, \eqref{eq:farreading} gives
$\|D_i(U)\|_\infty\le CM e^{-cm}$, reducing $c$ to absorb
powers of $1+m$.

We may therefore use zero as the row in \eqref{eq:sumrow}.
Choose $m=\lceil C_* \log(1/a)\rceil$ with $C_*$ large enough
that $e^{-cm}\le a^2$. By \eqref{eq:gapfirst},
\[
        |\laa{A_k(f)X}|\le C_{f,r}\big(a+a^{p+2-d}\big)\E|X|.
\]
This tends to zero because $d<p+2$. Vary the test and use
continuity of the point pairings.
\end{proof}

\section{A uniform third power for the microscopic tensor}
\label{sec:microscopicstress}
We return to the critical cubic lattice. The two main inputs
are the uniqueness statement of Theorem~\ref{thm:gapcharges}
and the strong convergence of Theorem~\ref{thm:kernellimit}.
If the normalized current is unbounded, divide by its
successive maxima. The new insertion would have zero charge and a prediction
bounded away from zero. The two inputs rule this out.

Write $\mathcal E_s$ for the lattice spins
at $|z|_\infty\ge s$, and use the exterior
seminorm \eqref{eq:outsidetest} also on
this probability space.

\begin{theorem}[Microscopic stress]\label{thm:microscopicstress}
There is a constant $C$ such that
\begin{equation}
     \max_{\mu,t}\|B_{\mu t}(0)\|_{\mathcal E_s}^*
                    \le C s^{-3}\qquad(s\ge1).
 \label{eq:microexterior}
\end{equation}
Along every sequence of
bulk limits $X_R\Rightarrow\Phi\sim P$ the
point insertions
\[
                   R^3 B_{\mu t}(z),\qquad z/R\to x,
\]
converge on separated products to
$\mathcal T^P_{\mu t}(x)$. This includes
arbitrary finite lists of these entries
in any choices of time and of the ordinary
spins $b_R\sigma_y$, at distinct limiting
positions. The convergence is locally uniform
off coincidences. The limit is determined by the spin law.
It transforms as a Euclidean two-tensor, has representatives
of size $C s^{-3}$ as in \eqref{eq:gapgrowth} for all $s>0$
and satisfies the translation identity \eqref{eq:microcharge}
with $\gamma=1$. The same limits hold for $-\mathsf I$ in
\eqref{eq:microaverage}. No scale symmetry is assumed.
\end{theorem}

\subsection{Passing exterior bounds to a spin law}

The next lemma will also apply to a current divided by a
small number. It keeps a lower bound on the lattice norm
even when the tests attaining it are supported on rare events.
For $u>0$ write $\mathcal B_u$ for the limiting spin field
on $|x|_\infty>u$ as in \sect{sec:kernellimit}.

\begin{lemma}[Two exterior radii]\label{lem:twoexteriors}
On a spin subsequence let $W_R(z)$ be translates of a lattice
spin function $W_R(0)$ with polynomially bounded supremum.
Suppose that, for each fixed $u>0$, truncation to the cube
of radius $uR$ costs less in supremum norm than any inverse
power of $R$, and
\[
                 q_R(u)=\|W_R(0)\|_{\mathcal E_{uR}}^*
                                  =O_u(1).
\]
After extraction $W_R$ converges in separated pairings to
a translation covariant point insertion $W$ with continuous
pairings off the observations. For every $s>0$ it has a
representative inside the ball of radius $s$ against the
exterior, of supremum at most $\liminf_R q_R(s/8)$. Moreover,
with $q(u)=\|W(0)\|_{\mathcal B_u}^*$,
\begin{equation}\label{eq:microdetect}
       q(a)\le\liminf_R q_R(a)\le\limsup_R q_R(a)\le q(b)
                                  \qquad(0<b<a).
\end{equation}
For any fixed finite collection of such sequences one has
joint convergence on separated products, locally uniformly
in the positions. Ordinary spins $b_R\sigma_z$ may be included.
\end{lemma}

\begin{proof}
At zero test against a countable determining algebra of bounded
Lipschitz cylinders on each open exterior of rational radius.
Use the $q_R$ bounds and convergence of first norms to extend
the limits to consistent bounded functionals on $L^1$ of these
exteriors. This gives convergence on every bounded continuous
cylinder there by approximation, also on polynomials in smears
by uniform moment bounds. At $z_R/R\to x$ translate the smears.
Their changes tend to zero in first mean when their smooth test
functions converge with common compact support. Work throughout
at slightly reduced clearance. This gives convergence at moving
points and continuity, also on fixed exterior $L^1$ observations
by cylinder approximation. Testing on the open exterior at $a$
gives the first inequality in \eqref{eq:microdetect} by density.

\paragraph{Two varying observations.}
For $0<u<v$ let $U_R,V_R$ be uniformly bounded variables in
the cube of radius $uR$ and the exterior at $vR$, respectively.
Extract weak limits on the corresponding open regions, meaning
\begin{equation}\label{eq:microweak}
      \E[U_R D(X_R)]\longrightarrow\E[U D(\Phi)]
\end{equation}
for bounded continuous inner cylinders $D$, and likewise
for $V_R$ on exterior cylinders. The same countable extraction
works, preserving supremum bounds. Then
\begin{equation}\label{eq:micropair}
                    \E[U_R V_R]\longrightarrow\E[U V].
\end{equation}
Indeed integrate on two independent copies against the
density $1+P_{uR,vR}$, rounding the radii.
Approximate the limiting density in second mean by finite
sums of products of bounded continuous cylinders. By
\eqref{eq:kernelapprox} the lattice error has the same
limiting second norm. Apply Cauchy--Schwarz on the two
copies and use \eqref{eq:microweak} for each product.
In particular
\begin{equation}\label{eq:microreplace}
 \limsup_R\sup_{\|V_R\|_\infty\le1}
     |\E[(U_R-D(X_R))V_R]|\le\|U-D(\Phi)\|_1 ,
\end{equation}
by extracting exterior tests approaching the upper limit.
Theorem~\ref{thm:kernellimit} allows moving centres throughout.

\paragraph{An inner boundary.}
Truncate $W_R(0)$ well inside the cube of radius
$\lceil sR/8\rceil$ and condition on its boundary. The resulting
$U_R$ represents the truncation against the exterior by the
lattice Markov property. Its supremum is at most
$q_R(s/8)+o(1)$ by conditioning and the truncation error.
Along a subsequence attaining the lower limit take
\eqref{eq:microweak} with $u=s/4$. By \eqref{eq:micropair}
the limit represents $W(0)$ against every open exterior at
$v=s/2$, first on cylinders and then by density. This suffices
for the Euclidean ball of radius $s$, since $\sqrt3/2<1$.
Representatives may be chosen separately at each radius.

\paragraph{An outer boundary.}
Along a subsequence attaining the upper limit in
\eqref{eq:microdetect}, take bounded tests $Y_R$ on
$\mathcal E_{aR}$ of first norm at most one with
$\E[W_R(0)Y_R]\ge q_R(a)-o(1)$. Choose $b<\rho<a$ and
project $Y_R$ onto the boundary at radius $\lfloor\rho R\rfloor$.
The projection $V_R$ has first norm at most one and supremum
bounded by $C_{a,\rho}$ by Corollary~\ref{cor:twoassigned}.
Use the inner boundary construction with $s=b$. Separation
and the Markov property give
\[
     \E[W_R(0)Y_R]=\E[U_R V_R]+o(1)\longrightarrow
                    \E[U V]=\laa{W(0)V}.
\]
Here take further weak limits with $u=b/4$ and $v=b$.
The first norm of $V$ is at most one by testing against
cylinders of supremum one. This proves the last inequality
of \eqref{eq:microdetect}.

\paragraph{Products.}
At distinct limiting positions use disjoint small cubes with
separated enlargements. Truncate inside, then project each
factor to its own boundary. The truncation errors absorb all
other polynomial bounds, and the projections preserve the
product expectation. Extract weak limits of the bounded
projections on slightly larger cubes. Each is a representative
against the other cubes by \eqref{eq:micropair}. Replace
them one at a time by continuous cylinders bounded by the
same constants, using \eqref{eq:microreplace} and clipping.
The product of cylinders converges by the spin limit. Thus
the limit is the expectation of the product of representatives.
It is independent of the choices, by replacement in each slot
against the others, comparing with smaller cubes if necessary.
The argument works for every convergent sequence of separated
positions, giving continuity and local uniformity.

For $b_R\sigma_z$ the supremum after projection is bounded
by $C b_R\sqrt{A_{\lfloor c R\rfloor}}=O_c(1)$ at any fixed
relative radius $c>0$ by \eqref{eq:plusshell}. Its limit is
the spin insertion by point convergence on separated lists
and the disjoint smear density argument in \sect{sec:gapcharges}.
\end{proof}

\subsection{The charge after division by a running maximum}

\begin{proof}[Proof of Theorem~\ref{thm:microscopicstress}]
Let $h(s)$ be the maximum in \eqref{eq:microexterior}.
Take $H_R\ge1$ on a spin subsequence with $H_R^{-1}\to\gamma$
and suppose
\begin{equation}\label{eq:microrecord}
              s^3 h(s)\le C_0 H_R\qquad(1\le s\le R,\
                                                    s\text{ integral}).
\end{equation}
Apply Lemma~\ref{lem:twoexteriors} to
$B^R_{\mu t}(z)=R^3 B_{\mu t}(z)/H_R$.
Indeed \eqref{eq:arep} gives the truncations and
$q_R(u)\le C\max(1,u^{-3})$ by monotonicity of $h$.
Write $A_{\mu t}$ for the resulting insertions. They have
growth at most three and the parities of
Theorem~\ref{thm:gapcharges}, since a bounded shift of an
anchor has no effect on the limit.

Take $v$ as in \eqref{eq:gapzero} and a product
$F_R$ of lattice spin smears with smooth tests
on the indicated constant regions, each with
a single constant velocity on its support.
We may take disjoint supports. By
Theorem~\ref{thm:contactall} and
\eqref{eq:microaverage},
\begin{align}
 \frac1{H_R}\E[C_R(v) F_R]
       &\longrightarrow -\gamma\sum_j
          \E\!\left[\Phi(\partial_t(v f_j))
                                   \prod_{l\ne j}\Phi(f_l)\right],
                                                   \notag\\
 \frac1{H_R}\E[C_R(v) F_R]
       &\longrightarrow \sum_\mu
                   \laa{A_{\mu t}(\partial_\mu v) F},
       \qquad F=\prod_j\Phi(f_j).
 \label{eq:microcharge}
\end{align}
For the second limit use the Riemann sum
with weights $R^{-3}R(v_{z+e_\mu}-v_z)$
and observations $B^R$ at bounded shifts
of $z$. Their pairings converge uniformly
over this compact set by Lemma~\ref{lem:twoexteriors}.

Two profiles for the same $P,\gamma$ therefore have difference
satisfying \eqref{eq:gapzero}, by the disjoint smear version.
Apply Theorem~\ref{thm:gapcharges} with $d=3<p+2$. They agree
on every exterior. In particular
\begin{equation}\label{eq:microid}
             \gamma=0\quad\Longrightarrow\quad A_{\mu t}=0 .
\end{equation}

If $s^3 h(s)$ is unbounded on the positive integers, take
integer radii $R$ with
\[
        H_R=R^3 h(R)=\max_{1\le s\le R}s^3 h(s)
                                   \longrightarrow\infty .
\]
Fix a maximizing entry on a spin subsequence. For that
entry $q_R(1)=1$, so \eqref{eq:microdetect} gives
$\|A_{\mu t}(0)\|_{\mathcal B_{1/2}}^*\ge1$, contrary to
\eqref{eq:microid}. This proves \eqref{eq:microexterior}.

We can now take $H_R=1$ in
\eqref{eq:microrecord} with a fixed $C_0$.
There is only one profile for the given law by
\eqref{eq:microcharge} and uniqueness. Denote it by
$\mathcal T^P$. The construction gives local representatives
at \emph{every} radius $s>0$, since \eqref{eq:microexterior}
now gives the bound also beyond $R$. This proves convergence
of single insertions on all exterior cylinders along the given
spin subsequence.

By linearity in $t$, a linear combination of columns carries
the charge of translation in the corresponding direction.
Rotating or reflecting both indices and the spin tests therefore
preserves \eqref{eq:microcharge} by Corollary~\ref{cor:rotations}.
Uniqueness gives tensor covariance. Lemma~\ref{lem:twoexteriors}
now gives convergence on all separated products. The bounded
shifts in \eqref{eq:microaverage} preserve each limit.
\end{proof}

%% file: 34-stress.tex
\chapter{Variations of the lattice moments and the stress tensor}\label{ch:stress}
\begin{chapterguide}
The same subtraction \eqref{eq:microcontact} gives the variation
of a spin ratio under dilation (Theorem~\ref{thm:meshvariation})
and rotation. Theorem~\ref{thm:tracedetection} recovers the
local insertion from these responses, giving decay of the skew
part (Theorem~\ref{thm:torque}) and the trace identity
(Corollary~\ref{cor:zerotrace}).
\par\smallskip
\road{sec:commoncurrent}{A single current for changes of coordinates}\enspace\textcolor{ruleline}{/}\enspace
\road{eq:pairward}{One subtraction for all velocities}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:tracedetection}{Recovering a local insertion from integrated responses}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:torque}{Rotations and the quadratic fields}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:tracebridge}{The trace at a similarity-covariant law}.
\end{chapterguide}

\section{A single current for changes of coordinates}
\label{sec:commoncurrent}

The calculation is the same for rotations, dilations and the
quadratic conformal vector fields. Move all entries of the
translation current to sites. This gives an exact summation by
parts and lets us identify the error at a spin by cubic symmetry.

Write $\tau_i$ for the positive shift along $e_i$ and put
\[
 \delta_i=\tfrac12(\tau_i-\tau_i^{-1}),\qquad
 L_i=\tfrac14(2+\tau_i+\tau_i^{-1}),\qquad L=L_1L_2L_3.
\]
Use the edge representatives $\mathsf I_{ij}$ of
\eqref{eq:microaverage} with the same choices in all three
frames up to signed permutations. Define
\begin{equation}\label{eq:common}
 \mathsf B_{ij}=-\left(\prod_{k\ne i}L_k\right)
                    \tfrac12(1+\tau_i^{-1}) \mathsf I_{ij},\qquad
 U=\operatorname{tr}\mathsf B,\qquad
 Z=\tfrac12(\mathsf B-\mathsf B^{\mathsf T}).
\end{equation}
This is a site tensor under signed permutations. Since
$\delta_i(1+\tau_i^{-1})/2=L_i(1-\tau_i^{-1})$, we have
\begin{equation}\label{eq:doublediv}
 \sum_{z,i,j}(\delta_i w_j)(z)\,\mathsf B_{ij}(z)
    =-\sum_{z,i,j}\big((\tau_i-1)L w_j\big)(z)\,\mathsf I_{ij}(z),
 \qquad U=L\sum_i B_{ii}
\end{equation}
for every finitely supported velocity $w$. The trace formula
uses the diagonal average in \eqref{eq:microaverage}.

Theorem~\ref{thm:microscopicstress} holds for this average as
well. The shifts are bounded. Each entry is centred, spin-even,
bounded and approximable on cubes with exponentially small
supremum errors in the radius. In the separated limit
$R^3\mathsf B$ gives the translation tensor. For
$\mathcal E_r$ the spins at $|z|_\infty\ge r$,
\begin{equation}\label{eq:microinput}
       \|\E[\mathsf B_{ij}(0)\mid\mathcal E_r]\|_\infty\le C r^{-3}.
\end{equation}
For the trace $H=U$ and the three upper triangular entries
$H=Z_{ij}$, $i<j$, put
\begin{equation}\label{eq:meshD}
 \begin{split}
    d_H(r)&=r^3\|\E[H(0)\mid\mathcal E_r]\|_\infty,\qquad
                 w_\eta(b)=\max(b,b^{-1})^\eta,\\
    D_{\eta,H}(R)&=\max\left\{R^{-\eta},
            \sup_{r\in\Z,\ r\ge1}\frac{d_H(r)}{w_\eta(r/R)}\right\}.
 \end{split}
\end{equation}
Write $d=d_U$, $D_\eta=D_{\eta,U}$. The functions $d_H$ and $D_{\eta,H}$ are bounded,
and $D_{\eta,H}(bR)\le w_\eta(b)D_{\eta,H}(R)$ for $R,bR\ge1$.

\subsection{A velocity constant near each spin}

Fix an even list $p=(p_1,\ldots,p_n)$ on the lattice, with
$X=p/R$ in a compact set of distinct points. Use any spin
multiplier $\rho_R\asymp A_R^{-1/2}$. Write
\[
 [H]_p=\rho_R^n\E[H\prod_a\sigma_{p_a}],\qquad
 F_R(X)=[1]_p
\]
and interpolate $F_R$ multilinearly in all $3n$ coordinates.
A derivative at a face may be taken in any adjoining box.
By Lemma~\ref{lem:tuplechart}, $F_R$ and its first derivatives
are within $O_X(1/R)$ of a single chart polynomial and its
derivatives in each box. Indeed the grid errors for degree
parameter $\lfloor R^{1/4}\rfloor$ are smaller than any power,
and the chart has bounded second derivatives. The multiplier
is held fixed in all spatial derivatives.

Let $v$ be a conformal vector field of degree at most two
with bounded coefficients. Write
\[
 G_{ij}=\partial_i v_j,\qquad
 G=\kappa\,\mathbf 1+\Omega,\qquad
 \kappa=\tfrac13\operatorname{div}v,\qquad
 \Omega^{\mathsf T}=-\Omega .
\]
Choose a smooth radial cutoff $\chi$ equal to one on the unit
ball, decreasing to zero by radius two. Put $\chi_l(x)=\chi(x/l)$.
Take $l=\sqrt R$, $M$ much larger than $R$, and
\[
 w(z)=R v(z/R)\chi_M(z)
        -\sum_a R\big(v(z/R)-v(p_a/R)\big)\chi_l(z-p_a).
\]
We claim, uniformly in $M$, that
\begin{equation}\label{eq:torquegrid}
 \sum_{z,i,j}(\delta_i w_j)(z)[\mathsf B_{ij}(z)]_p
       =\sum_a v(x_a)\cdot\nabla_a F_R(X)+O_X(R^{-1}).
\end{equation}
Indeed use \eqref{eq:doublediv}. The first differences of $Lw$
at distance $s$ from the nearest mark cost $C_X(1+s/R)$ and
vanish up to $s=l-O(1)$. By \eqref{eq:arep} replacing
$\mathsf I$ by the exact current costs at most
$C_X\sum_{s\ge l-O(1)}(1+s)^3 e^{-cs}$ before normalization. By
Theorem~\ref{thm:exactcurrent}, summing by parts at a spin
in transfer direction $j$ inserts the commutator
$[Z_{\rm spin},H_j]$ of its multiplication matrix with the
layer generator, weighted by $R v_j(x_a)$. The velocity can
be frozen at the mark since the layer commutators have
exponential tails. This also holds by the product rule with
other spins on that layer.

By \eqref{eq:rayderiv} the commutator with its factor $R$
agrees with the chart derivative to any prescribed inverse
power, including at ties. The change of multiplier
costs the bounded factor $(\rho_R/b_R)^n$. Passing to the
multilinear interpolant gives the $O_X(R^{-1})$ in
\eqref{eq:torquegrid}.

\subsection{The coefficient at a marked site}

Here are the estimates for an entry $H$ of $\mathsf B$ or
a fixed linear combination. On scale $r$ write $q(r)=1$,
or $q(r)=D_{\eta,H}(r)$ for $H$ as in \eqref{eq:meshD}.
At clearance comparable to
$r\ge l/2$ truncate $H$ at a small fraction of $r$ and
predict on a slightly larger cube boundary. The result has
supremum at most $C r^{-3}q(r)$, by \eqref{eq:microinput}
or \eqref{eq:meshD} and the lattice Markov property. The
rapid errors are summable even with any fixed polynomial
normalization. Centre the approximations and use the same
choice up to signed permutations. Predict each spin on
a disjoint boundary at the available scale $s$, with cost
$C\sqrt{A_s}$ by Theorem~\ref{thm:plusshell}.

\begin{enumerate}
\item In a ball of radius $C R$ at clearance $cR$ from the marks,
the sum of absolute normalized pairings costs $C_X q(R)$.
On a dyadic annulus of radius $r\ge C_X R$ about zero it costs
$C_X (R/r)^{p_-} q(r)$ by \eqref{eq:evenwindows} with the
product of spin predictions in a fixed central cube of size
$O_X(R)$. For weights growing as $1+r/R$ the series still converges
when $p_->1+\eta$, since $q(r)\le (r/R)^\eta q(R)$ for $r\ge R$.
\item About a mark $p_a$ take a bounded weight $g_r$ supported
at distances between $cr$ and $Cr$, $l/2\le r\le c_X R$,
with $c_X$ sufficiently small. For a fixed $0<\zeta<1$
common to \eqref{eq:spinfactor} and \eqref{eq:spinouter},
\begin{equation}\label{eq:microshell}
 \sum_y g_r(y)[H(p_a+y)]_p
   =a_r F_R(X)+O_X((r/R)^\zeta q(r))+O_N(R^{-N}),
 \qquad |a_r|\le C q(r).
\end{equation}
The coefficient depends only on $H,r$ and the profile. To
see this multiply the sum of representatives by the central
spin prediction on a small shell of radius comparable to $r$.
This odd observation has first norm at most $C q(r)\sqrt{A_r}$.
Take $a_r$ to be its coefficient \eqref{eq:allcoeff} against
one remote spin. With the other normalized spins predicted
at scale $c'_X R$, the error costs
\[
 C_X\rho_R(r/R)^\zeta\sqrt{A_R/A_r}\,q(r)\sqrt{A_r}.
\]
All bounds scale with $\|g_r\|_\infty$. The coefficient is
unchanged on averaging the whole insertion over signed
permutations about the mark, by \eqref{eq:allcoeff}.
\end{enumerate}

Write $h_l(z)=1-\sum_a\chi_l(z-p_a)$. With one bounded number
$c_l^0$ independent of the list, velocity and spin multiplier,
\begin{align}
 \sum_a v(x_a)\cdot\nabla_a F_R(X)
  &=c_l^0 F_R(X)\sum_a\kappa(x_a)\notag\\
  &\quad+\sum_z h_l(z)
      [\kappa(z/R)U(z)+\Omega(z/R):Z(z)]_p+O_X(R^{-\zeta/2}).
 \label{eq:microfluxchart}
\end{align}
Indeed, let $M\to\infty$ in \eqref{eq:torquegrid} by item 1.
The centred differences are exact on the quadratic velocity.
The extra weights at a mark, with $y=z-p_a$, are
\[
 G_{ij}(x_a)\chi_l(y)-
       \delta_i\big((G(x_a)^{\mathsf T}y)_j\chi_l(y)\big).
\]
The error is $O_X(l/R)$ on that annulus by Taylor expansion,
and has the same cost by item 2. In \eqref{eq:microshell}
the coefficient of the displayed terms summed over $i,j$
is linear in $G(x_a)$ and invariant under conjugation by signed
permutations. Their average sends $G$ to $\kappa\mathbf 1$.
This gives exactly $c_l^0\kappa(x_a)$, proving the formula.

\section{Comparing the original lattice across radii}
\label{sec:meshtrace}
A change of scale can be small in every limit and still build up
over a long sequence of radii. We measure it on the original lattice,
with no rate assumed for convergence to any limiting law.

Write $S(RX)$ for the multilinear interpolation of the
unnormalized moment at a separated even list $X$ of length
$n$. Put $Y=(0,e_1)$, $K_R=S(RY)$ and
\[
 m_X(R)=S(RX)K_R^{-n/2},\qquad
 \dot m_X(R)=\frac{\dd m_X(R)}{\dd\log R}.
\]
These ratios are locally absolutely continuous, with one-sided
derivatives allowed at changes of the mesh box. Since
$K_R\asymp A_R$, bounded rounding costs $O_X(R^{-1})$.
Along a subsequence giving $P$, the ratio tends to
$M_X(P)=F_P(X)k_P(1)^{-n/2}$, where $F_P(X)=\lat{\Phi_X}_P$
and $k_P(b)=F_P(0,be_1)$.

\subsection{One subtraction for all the velocities}

From now through the proof of Theorem~\ref{thm:torque} take
$\rho_R=K_R^{-1/2}$, so $F_R(X)=m_X(R)$. Put
\begin{equation}\label{eq:pairvelocity}
 \begin{split}
  \Delta_{\rm pair}(R)&=-\tfrac12\,\partial_{\log R}^+\log K_R,\\
  W_R(v,X)&=\sum_a\big(v(x_a)\cdot\nabla_a F_R(X)
                +\Delta_{\rm pair}(R)\kappa(x_a)F_R(X)\big).
 \end{split}
\end{equation}
The right logarithmic slope is bounded by the chart estimate
and the pair lower bound. For $v(x)=x$ we have
$W_R(v,X)=\dot m_X(R)$ with derivatives from increasing radius.
Other choices of adjacent derivatives cost $O_X(1/R)$.

For $H=U$ or $Z_{ij}$, $i<j$, and an affine weight $g$ with
bounded coefficients, define at vertices $X=p/R$ and then
extend by multilinear interpolation in $X$
\begin{align}
 J_{R,H}(g,X;s)&=\sum_z h_{sR}(z)g(z/R)[H(z)]_p,\notag\\
 \mathcal J_{R,H}(g,X;s)
    &=J_{R,H}(g,X;s)
        -\tfrac12 F_R(X)\sum_a g(x_a)\,J_{R,H}(1,Y;s).
                                                   \label{eq:microJ}
\end{align}
In the second line interpolate the whole expression from
the vertices. The reference term $J_{R,H}(1,Y;s)$ always
uses the interpolated pair. For $Z_{ij}$ it is zero, by
reflecting a coordinate in $\{i,j\}\setminus\{1\}$.

Write $s_0=l/R=R^{-1/2}$. Apply \eqref{eq:microfluxchart}
to dilation of the reference pair. Interpolation gives
\[
       -2\Delta_{\rm pair}(R)
          =2c_l^0+J_{R,U}(1,Y;s_0)+O(R^{-\zeta/2}).
\]
Indeed $F_R(Y)=1$ and the spatial derivative here holds
$\rho_R$ fixed. Replacing $c_l^0$ in \eqref{eq:microfluxchart}
gives, for every velocity under consideration,
\begin{equation}\label{eq:pairward}
 W_R(v,X)=\mathcal J_{R,U}(\kappa,X;s_0)
        +2\sum_{i<j}\mathcal J_{R,Z_{ij}}(\Omega_{ij},X;s_0)
        +O_X(R^{-\zeta/2}).
\end{equation}
The calculation is at vertices. On each grid box the chart
bounds give error $O_X(1/R)$ for interpolating $W_R$ from
the vertices with any adjacent derivatives.

\paragraph{Enlarging the holes.}
Fix $0<\eta\le\eta_0<\min(\zeta/2,p_--1)$. For
$s_0\le s\le c_X$ with $c_X>0$ small enough we have
\begin{equation}\label{eq:holemove}
 |\mathcal J_{R,H}(g,X;s)-\mathcal J_{R,H}(g,X;s_0)|
                           \le C_X s^{\zeta-\eta}D_{\eta,H}(R).
\end{equation}
Double the hole radii successively from $l$ to $sR$, with
the last ratio at most two. At radius $r$ about a mark $p_a$
write $g(z/R)=g(x_a)+O(r/R)$. For the constant part the
coefficient of \eqref{eq:microshell} is the same at every
mark and at each end of the reference pair. It cancels
exactly in \eqref{eq:microJ}. The remainder costs
$C_X(r/R)D_{\eta,H}(r)$ by the same estimate. Thus the total
cost, including the errors in \eqref{eq:microshell}, is at most
\[
 C_X\sum_{l\le r\le sR}^{\rm dyadic}
          (r/R)^\zeta D_{\eta,H}(r)+O_X(R^{-2})
       \le C'_X s^{\zeta-\eta}D_{\eta,H}(R).
\]
We used $D_{\eta,H}(R)\ge R^{-\eta}$. Again interpolate only
after cancellation. At fixed $s=c_X$ the right side of
\eqref{eq:microJ} costs $C_XD_{\eta,H}(R)$ by item 1 of
\sect{sec:commoncurrent}. Hence this bound holds also at $s_0$.

\paragraph{Dilation and rotation.}
Take
\[
      v_U(x)=x,\qquad v_{Z_{ij}}(x)=\tfrac12(x_i e_j-x_j e_i).
\]
In each case only one term survives in \eqref{eq:pairward}.
For later use, \eqref{eq:holemove} gives
\begin{equation}\label{eq:microcontact}
 W_R(v_H,X)=\mathcal J_{R,H}(1,X;s)
       +O_X\big(R^{-\zeta/2}+s^{\zeta-\eta}D_{\eta,H}(R)\big).
\end{equation}

\begin{theorem}[Variation on the lattice]\label{thm:meshvariation}
For $0<\eta\le\eta_0$ and any separated even list,
\begin{equation}\label{eq:meshvariation}
                 |\dot m_X(R)|\le C_X D_\eta(R)\qquad(R\ge1).
\end{equation}
Constants are uniform on compact sets of distinct
configurations at fixed order.
\end{theorem}
\begin{proof}
Use $H=U$ and $s=c_X$ in \eqref{eq:microcontact}.
Then $R^{-\zeta/2}=o(D_\eta(R))$. Enlarge the constant
on bounded intervals of $R$.
\end{proof}

\subsection{The insertion at a large relative value}

For either $H$ take integer radii $R\to\infty$ on a spin
subsequence with law $P$, and $a_R>0$ such that
$D_{\eta,H}(R)\le C a_R$. After extraction,
\[
                        A^R(z)=R^3 H(z)/a_R
\]
converges in separated products to a centred spin-even
translation covariant insertion $A$ in $P$, with the symmetries
of $H$. At every radius $u>0$ it has a representative in the
ball against the exterior obeying
\begin{equation}\label{eq:microlimit}
          \|\text{representative}\|_\infty
                        \le C u^{-3} w_\eta(u).
\end{equation}
Indeed $a_R\ge cR^{-\eta}$ preserves the truncation bounds
in Lemma~\ref{lem:twoexteriors}. At fixed $u$, for $r=\lceil uR\rceil$,
\[
     q_R(u)=(R/r)^3 d_H(r)/a_R\le C(R/r)^3 w_\eta(r/R).
\]
Use the lemma at $u/8$ for \eqref{eq:microlimit} and
\eqref{eq:microdetect} for
\begin{equation}\label{eq:keepprediction}
       \|A(0)\|_{\mathcal B_{1/2}}^*\ge\limsup_R d_H(R)/a_R .
\end{equation}

\section{Recovering a local insertion from integrated responses}
\label{sec:tracedetection}

The trace enters a change of scale as an integral with a subtraction
at each spin. We show that if all such responses vanish, the local
insertion vanishes. The same argument will apply to a component of
the antisymmetric current.

Let $P$ be a limit law. Take $0<\zeta<1$ common to
\eqref{eq:microshell} and \eqref{eq:spinouter}. For this section
call an insertion $A$ \emph{admissible} for $\eta$ if it is
centred, translation covariant, spin-even, invariant under point
inversion about its centre and continuous on separated spin lists.
At each radius $u>0$ it must admit a representative inside the
ball against the exterior as in \eqref{eq:microlimit}, of norm at
most $Cu^{-3}w_\eta(u)$. We take $0<\eta<\min(p_--1,\zeta)$.

Consequently a test $g((\cdot-y)/r)$ on a fixed bounded region in
these units costs $C w_\eta(r)\|g\|_\infty$ against a unit first
norm test at fixed positive relative clearance. Its representative
can be put in any fixed relative enlargement of its support. Cover
by a bounded number of smaller balls and integrate, or take bounded
weak limits of Riemann sums there. In particular the representative
can be put between two separated collars surrounding an annulus.

\subsection{An absolutely convergent subtraction}

Use the reference pair $Y=(0,e_1)$ with $K=k_P(1)$.
To subtract its contribution once at each marked spin,
divide space between the two reference marks. For $y\in Y$
let $D_y$ be the points closer to $y$ than to the other mark,
ignoring the bisecting plane. For $z\ne0$ put
\begin{equation}\label{eq:contactcoefficient}
       C_A(z)=\frac{1}{2K}
         \sum_{y\in Y}\1_{D_y}(y+z)\lat{A(y+z)\Phi_Y}.
\end{equation}
A summand is used only on the indicated set. This function
is even by point inversion through the midpoint. For small
$z$ both marks contribute, each with the insertion at the
same displacement $z$ from the mark.

\paragraph{The leading spin.}
For $0<r=|z|_2\le c b$, $b\le1$, and $H$ an integrable
observation exterior to $Q_b$,
\begin{equation}\label{eq:smalltrace}
 \left|\lat{A(z)\Phi(0)H}-C_A(z)\lat{\Phi(0)H}\right|
     \le C r^{-3-\eta}(r/b)^\zeta\sqrt{k(b)}\,\E|H|.
\end{equation}
Use two odd tests in $Q_{2r}$. Take $F_2=V_{P,r/10}$ for
the spin at zero and $F_1$ its product with a spin-even
representative of $A(z)$ in the ball of radius $r/10$ about
$z$. Thus $\|F_2\|_1\le C\sqrt{k(r)}$ and
$\|F_1\|_1\le C r^{-3-\eta}\sqrt{k(r)}$. For $H'$ average the
predictions of the spins at $\pm e_1$ on the boundaries of
their own cubes of radius $1/10$. Thus $H'$ lies outside
$Q_{1/2}$ and costs $C\sqrt K$. By \eqref{eq:spinformulas}
and translation of the two reference marks, the pairing
matrix with columns $H,H'$ is
\[
   \begin{pmatrix}
       \lat{A(z)\Phi(0)H} & K C_A(z)\\
       \lat{\Phi(0)H}     & K
   \end{pmatrix}.
\]
Apply \eqref{eq:mixedminor} at radii $2r$ and $b,1/2$.
Here $d_1d_2\asymp\sqrt{k(b)K}/k(r)$ by the shell bounds.
The determinant divided by $K$ gives \eqref{eq:smalltrace}.

In particular, with $p=p_-$,
\begin{equation}\label{eq:contactdifference}
 |C_A(z)|\le C
 \begin{cases}
     r^{-3-\eta}, & r\le1,\\
     r^{-3+\eta-p},& r>1 .
 \end{cases}
\end{equation}
At bounded separation use the upper right entry bound
near zero and local boundedness elsewhere, since $y+z$ is at
distance at least $r$ from both reference marks in its summand.
At large $r$ use a centred spin-even representative near $y+z$
of size $C r^{-3+\eta}$ and gain $C r^{-p}$ by
\eqref{eq:unieven} on the product of the two spin predictions
in a fixed cube, subtracting its mean.

\paragraph{The response.}
For a separated spin list $X=(x_1,\ldots,x_n)$ and compactly
supported Lipschitz $g$, define
\begin{equation}\label{eq:localrenormalization}
 L_g(X;Z)=\int_{\R^3}\left(
     g(z)\lat{A(z)\Phi_X Z}-
     \lat{\Phi_X Z}\sum_i g(x_i) C_A(z-x_i)\right)\dd z .
\end{equation}
Here $Z$ is an integrable spin observation at positive clearance
from the support and marks. The first term is used only on the
support. We omit $Z$ when $Z=1$ and then allow also $g=1$.
Write $L_1^A$ when specifying the insertion. It vanishes for
the empty list by centring and for odd lists by spin reversal.

\begin{theorem}[Detection by separated lists]\label{thm:tracedetection}
Let $P$ be a limit law and $A$ an admissible insertion in $P$
for some $0<\eta<\min(p_--1,\zeta)$. If $L_1^A(X)=0$ for every
separated even spin list $X$, then $A=0$ in all separated pairings.
\end{theorem}

To pass from lists to finite readings we need control as the
order increases and the spins collide.

\begin{lemma}[Integrating through collisions]\label{lem:integratedcontact}
Let $0<a\le1$. Suppose $\supp g$ and the marks lie in
a cube of radius $C_0 a$, with
$\|g\|_\infty+a\operatorname{Lip}(g)\le1$, and $Z$ has
clearance at least $c_0a$ from the support and the marks.
Set $l_i=\min(a,\min_{j\ne i}|x_i-x_j|_2)$. The integral
of the absolute value of the integrand in
\eqref{eq:localrenormalization} is at most
\begin{equation}\label{eq:integratedcontact}
     C^{n+1}\left(a^{-\eta}+\sum_i l_i^{-\eta}\right)
                        \prod_i\sqrt{k(l_i)}\,\E|Z|.
\end{equation}
The constant depends on the fixed geometry $C_0,c_0$.
The same bound holds for $g=1$, $Z=1$ with $a=1$ on a
fixed bounded region of lists.
\end{lemma}

\begin{proof}
Write $P_X=\prod_i\sqrt{k(l_i)}$. Represent the spins on
disjoint small cubes of radii $c' l_i$. Their product
costs at most $C^n P_X$ in supremum. The point pairings are
measurable away from coincidences, first for disjoint smear
polynomials in the exterior by continuity, then for $Z$ by
first mean approximation and the bounds at fixed clearance.

Near $x_i$, for $r=|z-x_i|_2<c l_i$ with $c$ small, combine
the first term of \eqref{eq:localrenormalization} with the
$i$th subtraction. Use \eqref{eq:smalltrace} with $b$ a
fixed small multiple of $l_i$ and the other spin predictions
times $Z$ as the exterior test. Its first norm is at most
$C^n P_X\E|Z|/\sqrt{k(l_i)}$. The combined term is bounded by
\begin{equation}\label{eq:tracepoint}
       C^{n+1}P_X\E|Z|\,r^{-3-\eta}
                    \left((r/l_i)^\zeta+r/a\right).
\end{equation}
The second summand uses $|g(z)-g(x_i)|\le r/a$.
Since $\eta<\zeta<1$, integration costs $C l_i^{-\eta}$
besides the common factors. Outside this ball the $i$th
subtraction costs the same by \eqref{eq:contactdifference}.

It remains to integrate the first term outside all these
balls. Choose $c'$ much smaller than $c$. Represent $A(z)$
at a small fraction of the nearest distance capped at $a$.
The representative misses all the spin cubes and $Z$ and
has supremum at most
\[
             C\left(a^{-3-\eta}+
                      \sum_i |z-x_i|_2^{-3-\eta}\right).
\]
Integrating on the support outside the balls gives
\eqref{eq:integratedcontact}. For $g=1$ treat the bounded
part in the same way. At large distance the product of
spin predictions gives the same gain as for
\eqref{eq:contactdifference}, by centring the product when
$n$ is even. Odd orders vanish.
\end{proof}

\paragraph{Smooth and sharp holes.}
Let $\chi_r$ be the cutoff of \sect{sec:commoncurrent} or
the indicator of the ball of radius $r$. For small $r$ put
\begin{equation}\label{eq:referenceholes}
 B_r=\int(1-\chi_r(z))C_A(z)\dd z
     =\frac1{2K}\int\prod_{y\in Y}(1-\chi_r(z-y))
                            \lat{A(z)\Phi_Y}\dd z .
\end{equation}
The equality follows by splitting into $D_y$ and translating.
Uniformly on compact sets of separated positions with fixed
clearance to $Z$,
\begin{align}
 L_g(X;Z)
  &=\int g(z)\prod_i(1-\chi_r(z-x_i))\lat{A(z)\Phi_X Z}\dd z
                                                     \notag\\
  &\quad-B_r\sum_i g(x_i)\lat{\Phi_X Z}
                               +O_{X,g,Z}(r^{\zeta-\eta}).
 \label{eq:traceholes}
\end{align}
Indeed the difference is the sum of integrals in the small
holes of the combined terms in \eqref{eq:tracepoint}, weighted
by $\chi_r$. Thus $L_1^A(Y)=0$ and the same subtraction works
at every radius tending to zero. The estimates allow integration
in the positions, defining $L_g$ on products of spin smears by
multilinearity.

\subsection{A finite reading and a bounded representative}

The next elementary estimate will also let us subdivide
singular averages on a grid in \sect{sec:gridtangent}.

\begin{lemma}[Ordering the marks]\label{lem:nearest}
Let $x_1,\ldots,x_n$ be independent draws, $n\ge1$, possibly from
different measures, each with $\mu(B(x,r))\le C r^d$ for
$0<r\le1$. Set $u_i=\min(1,\min_{j\ne i}|x_i-x_j|)$ and
$u_*=\min_i u_i$. For $p,\theta\ge0$, $p+\theta<d$, and
$0<t\le1$,
\begin{equation}\label{eq:nearest}
 \E\left[\1_{\{u_*\le t\}} u_*^{-\theta}
                         \prod_i u_i^{-p/2}\right]
             \le C_1^n(n!)^{p/d} t^{d-p-\theta}.
\end{equation}
\end{lemma}
\begin{proof}
Order the marks uniformly at random. Let $r_i$ be the distance
from $x_i$ to the nearest \emph{earlier} mark, capped at one,
with value one for the first. For fixed distinct points, a
chosen nearest neighbour of $x_i$ precedes it with probability
$1/2$. Thus $\E_{\rm order}\log(1/r_i)\ge\tfrac12\log(1/u_i)$.
Jensen gives
\[
        \prod_i u_i^{-p/2}
                 \le \E_{\rm order}\prod_i r_i^{-p},
               \qquad \min_i r_i=u_* .
\]
Fix the order and number the points accordingly. Conditionally
on all earlier points, $\Pr(r_i\le s)\le\min(1,C i s^d)$ for
$0<s\le1$, enlarging $C$ if necessary. By integration,
\[
 \E_{i-1} r_i^{-p}\le C' i^{p/d},\qquad
 \E_{i-1}[\1_{\{r_i\le t\}}r_i^{-p-\theta}]
                     \le C' i t^{d-p-\theta}.
\]
Sum over the index attaining the minimum and integrate in
reverse order, using the second estimate at that index only.
Absorb the factor $n^2$ in $C_1^n$.
\end{proof}

For smears in one cube of scale $a$, with densities bounded
by $C a^{-3}/\sqrt{k(a)}$, integrate \eqref{eq:integratedcontact}.
In unit coordinates $u_i=l_i/a$ the factors $\sqrt{k(a)}$
cancel at cost $C^n\prod_i u_i^{-p_+/2}$. Use
Lemma~\ref{lem:nearest} with $d=3$, $p=p_+$, $\theta=\eta$
and $t=1$ on normalized volume. Absorbing $1+n$ in the
exponential constant gives
\begin{equation}\label{eq:boundtrig}
         a^{-\eta}C^{n+1}(n!)^{p_+/3}\E|Z|.
\end{equation}
Consequently one can
use finite trigonometric polynomials of
the normalized smears in place of products
of spins, with the Taylor expansions absolutely
summable in the bounds above. At fixed $a$
and on a fixed finite collection of cells,
the same is true of $L_1$ by the version
of the lemma on a bounded region, with a
different constant to the power $n+1$.

Use the grid of side $a$ with margin $\delta_0 a$ from
\sect{sec:cellreadings}. At each site use the same experiment of
Lemma~\ref{lem:uniformdata} for $S_a P$ at the precision of
Theorem~\ref{thm:readingswap}. Write $p_{i,y}(\Phi)=\Pr(Y_i=y\mid\Phi)
\ge p_0>0$. For a finite set $J$ of readings put
\begin{equation}\label{eq:tracechannel}
      p_y=\prod_{i\in J}p_{i,y_i},\qquad
      S_J(g)(y)=\frac{L_g(p_y)}{\E p_y}.
\end{equation}
Use the convergent series above, applying $L_g$ to each list.
The response is linear in $g$ and centred since $\sum_y p_y=1$.

Take a smooth partition of unity $\psi_i$ by translates of a
cube-symmetric bump supported within margin $\delta_0 a/8$
of cube $i$. Normalize overlapping nonnegative bumps by their sum.
A thin open cubical collar surrounds this enlargement with
clearance $ca$ from it and from all other reading blocks.
For $g_i$ supported in the enlargement put
$|g_i|_a=\|g_i\|_\infty+a\operatorname{Lip}(g_i)$. We claim
\begin{equation}\label{eq:localtracechannel}
    S_J(g_i)=\E[U_i(g_i)\mid Y_J],\qquad
    \|U_i(g_i)\|_\infty\le C a^{-\eta}|g_i|_a ,
\end{equation}
with $U_i$ using only the collar, the spin block and reading at
$i$, independently of $J$.

Fix a local label $y_i$. By \eqref{eq:boundtrig} the functional
$Z\mapsto L_{g_i}(p_{i,y_i};Z)$ on $L^1$ of the collar has a
representative $V_{i,y_i}$ bounded by $C a^{-\eta}|g_i|_a$.
It also represents the functional beyond the collar. Indeed in
both terms of \eqref{eq:localrenormalization} take separated
representatives inside the collar and replace $Z$ by its conditional
mean on the collar by Theorem~\ref{thm:collarmarkov}.
Integrate the difference by \eqref{eq:integratedcontact}.

For $i\in J$ put $p'=\prod_{j\in J\setminus i}p_{j,y_j}$. Then
\[
       L_{g_i}(p_y)=L_{g_i}(p_{i,y_i};p')=\E[V_{i,y_i}p'] .
\]
For the first equality move exterior smears into the list of
marks. With disjoint supports this follows by smoothing the
exterior point spins as in \eqref{eq:spinformulas} and integrating
at fixed clearance. Their subtractions vanish since $g_i$ is
zero there. For overlaps, partition the smears into patches of
diameter $t$ and discard terms with two touching patches. At
fixed scale and order these terms vanish in $L^2$ of the
exterior by the Wick bound, as in \sect{sec:gapcharges}. On the
list side they cost $O(t^{3-p_+-\eta})$ by
\eqref{eq:integratedcontact} and \eqref{eq:nearest}. Pass to the
trigonometric series by absolute convergence on both sides.

Thus $U_i(g_i)=V_{i,Y_i}/p_{i,Y_i}(\Phi)$ satisfies
\eqref{eq:localtracechannel}, by multiplying by the indicator of
$Y_J=y$ and averaging the noises. For $i\notin J$ sum over its
label. Since $\sum_y p_{i,y}=1$, the same summation gives
\begin{equation}\label{eq:channelrecover}
                  \E[U_i(g_i) Z]=\lat{A(g_i)Z}
\end{equation}
for any bounded spin test beyond the collar. The construction
respects grid translations, point inversion and spin reversal.

\subsection{Reconstruction in the exterior norm}

\begin{proof}[Conclusion of Theorem~\ref{thm:tracedetection}]
We first reconstruct $A$ from the global responses, without a
vanishing assumption. Take $f\in C_c^\infty(Q_1)$, $O$ the open
exterior of $Q_5$ and $U_j=U_j(\psi_j)$ from
\eqref{eq:localtracechannel}. It is centred by
\eqref{eq:channelrecover} and meets the hypotheses of
Lemma~\ref{lem:allocations} with $M=C a^{-\eta}$, since the
collar is in the gaps. For the sets in \eqref{eq:allocations} put
\[
       Z_i=\left[\mathcal B_i^{J_i} S_{J_i}(1)\right],
       \qquad m=\lceil C_* \log(1/a)\rceil .
\]
These are centred spin-even observations within $Cma$ of $c_i$.
We claim, for $C_*$ large enough, that
\begin{equation}\label{eq:tracefinite}
 \left\|A(f)-\sum_i f(c_i)Z_i\right\|_O^*
                       \le C_f a^{p_--1-\eta}.
\end{equation}

By \eqref{eq:localtracechannel} the row $D_i(U)$ is given by
the same expression as $Z_i$ with $\sum_{j\in K_i}\psi_j$ in
place of one. To compare them use the cutoff
$\chi_L(\cdot-c_i)$ with $L=a e^{\alpha m}$ and small fixed
$\alpha>0$. Take $m$ large, so it equals one on the supports
at $j\in K_i$ and all measured blocks in $J_i$. In the partition
of this cutoff at most $C e^{3\alpha m}$ other pieces occur.
Each has bounded $|\cdot|_a$ and after $\mathcal B_i^{J_i}$
costs at most $C a^{-\eta} e^{-cm}$ by \eqref{eq:farreading}
with the band about $c_i$. At unmeasured sites use the collar
alone. Take $3\alpha<c$.

Beyond the cutoff there are no contacts. For each dyadic
$l\ge L$ the annular difference $\chi_{2l}-\chi_l$ about
$c_i$ has a centred spin-even representative of size
$C w_\eta(l)$ at distance of order $l$ from the measurements.
In pairing with it take the spin-even part of $p_y/\E p_y$
and subtract one. This costs at most two in first norm with
support of radius $Cma$. By \eqref{eq:unieven} each annulus
costs at most
\[
       C w_\eta(l)(ma/l)^{p_-}
            \le C a^{-\eta}m^{p_-}(l/a)^{\eta-p_-}.
\]
The sum is $O(a^{-\eta}e^{-c'm})$ since $\eta<p_-$. The
reading difference and centring cost a fixed factor. This
proves the row replacement bound of Lemma~\ref{lem:allocations}.

Replacing $f$ by $\sum_j f(c_j)\psi_j$ costs $C_f a$ by the
point bound at fixed clearance. Apply \eqref{eq:channelrecover}
and \eqref{eq:sumrow} with the rows $Z_i$, increasing $C_*$
so $e^{-cm}\le a^2$. This proves \eqref{eq:tracefinite}.

If all $L_1^A(X)$ vanish, absolute convergence for the reading
probabilities gives $S_J(1)=0$ for every finite $J$ at every
outcome. Thus all $Z_i$ vanish. Sending $a$ to zero gives
$\|A(f)\|_O^*=0$. Repeat with any
fixed pair of cubes of radii $u,5u$ at any centre, keeping the
subtraction in the original coordinates. Constants may depend
on $u$. Partitioning a test now gives vanishing at arbitrary
positive clearance. For point pairings use continuity on
separated spin lists, then polynomial density on each exterior
and the point bound.
\end{proof}

\subsection{The limit of the lattice derivative}

Let $A$ be the insertion of \eqref{eq:microlimit}, with
$D_{\eta,H}(R)\le C a_R$. For $H=U$, $a_R=1$ it is
$\Theta^P=\sum_i\mathcal T^P_{ii}$ by
Theorem~\ref{thm:microscopicstress}. For either choice of $H$,
since $L_1^A(Y)=0$ we have
\begin{equation}\label{eq:microderlimit}
       \frac{W_R(v_H,X)}{a_R}
                      \longrightarrow k_P(1)^{-n/2} L_1^A(X).
\end{equation}
In particular for $H=U$ the numerator is $\dot m_X(R)$.
More generally, in the original $R$ units,
\begin{equation}\label{eq:scaledpair}
 \frac{W_{bR}(v_H,X)}{a_R}\longrightarrow k_P(b)^{-n/2}
 \left(L_1^A(bX)-\frac{nF_P(bX)}{2k_P(b)}L_1^A(bY)\right)
\end{equation}
uniformly on compact positive intervals of $b$ and compact
sets of separated lists at fixed order.

Keep $s$ fixed in \eqref{eq:microcontact} at radius $bR$ and
truncate the outside at $L R$. After division the two sums
in \eqref{eq:microJ} converge as Riemann sums by
Lemma~\ref{lem:twoexteriors} with marks at $bX,bY$ and holes
of radius $bs$, using $b_R^2K_{bR}\to k_P(b)$. The tail costs
$O_X(L^{\eta-p_-})$ by item 1 of \sect{sec:commoncurrent}.
The remaining error is $O_X(s^{\zeta-\eta})$ in the limit,
since $D_{\eta,H}(bR)\le w_\eta(b)D_{\eta,H}(R)$ and
$R^{-\zeta/2}=o(a_R)$. In \eqref{eq:traceholes} the two
terms with $B_{bs}$ cancel exactly. Send $L$ to infinity and
$s$ to zero. All estimates hold for moving marks and $b$ in
the indicated sets. By Theorem~\ref{thm:tracedetection}, if
$A\ne0$ the limit in \eqref{eq:microderlimit} is nonzero
for some list.

\section{Rotations and the quadratic fields}
\label{sec:torque}

\begin{theorem}[Decay of the antisymmetric current]\label{thm:torque}
For some $\alpha>0$ and every $i,j$,
\begin{equation}\label{eq:torque}
     \|\E[Z_{ij}(0)\mid\mathcal E_R]\|_\infty\le C R^{-3-\alpha}.
\end{equation}
\end{theorem}

\begin{proof}
Take $H=Z_{12}$ by cubic symmetry. For every separated list,
\begin{equation}\label{eq:torquerot}
                W_R(v_H,X)=O_X(R^{-\beta_X}),\qquad \beta_X>0.
\end{equation}
Indeed $\kappa=0$. By Theorem~\ref{thm:allmesh} the chart
varies by at most $C_X R^{-\gamma_X}$ on a short rotation
orbit, with $0<\gamma_X\le1$, including rounding. Use a
difference quotient at $R^{-\gamma_X/2}$ and the bounded
second derivatives. The exponent can depend on the order.

Fix $0<\eta\le\eta_0$. If the conclusion fails, take
$0<\epsilon_j\le\eta$ tending to zero and positive integers
$s_j$ with $s_j^{\epsilon_j}d_H(s_j)>j$. Choose an integer
$R=R_j\ge1$ maximizing $d_H(s)/w_\eta(s/s_j)$, possible since
$d_H$ is bounded. Then
\begin{equation}\label{eq:torquepeak}
     a_R=d_H(R)=D_{\eta,H}(R),\qquad R^{\epsilon_j} a_R>j .
\end{equation}
Comparison with $s_j$ gives the strict inequality since
$w_\eta(R/s_j)\ge(s_j/R)^{\epsilon_j}$. Submultiplicativity
gives $d_H(s)\le w_\eta(s/R)a_R$, and $a_R>R^{-\eta}$.
Thus $R\to\infty$ and $R^{-\beta}/a_R\to0$ for every fixed
$\beta>0$.

Pass to a spin subsequence and extract $A$ as in
\eqref{eq:microlimit}. By \eqref{eq:keepprediction} it is nonzero.
It is admissible, since in particular $Z_{12}$ is even under
point inversion. But \eqref{eq:torquerot} and \eqref{eq:microderlimit}
give $L_1^A(X)=0$ for each list, contradicting
Theorem~\ref{thm:tracedetection}.
\end{proof}

The limiting tensor is therefore symmetric at every spin law by
Theorem~\ref{thm:microscopicstress}. For the full conformal
velocity we can now bound all terms in \eqref{eq:pairward} by
the cost of the trace alone.

\begin{corollary}[The slope of the pair]\label{cor:commonvelocity}
For every conformal velocity $v$ of degree at most two with
bounded coefficients, and all sufficiently small $\eta>0$,
\begin{equation}\label{eq:commonvelocity}
 \sum_a v(x_a)\cdot\nabla_a F_R(X)
   +\Delta_{\rm pair}(R) F_R(X)\sum_a\kappa(x_a)=O_X(D_\eta(R)).
\end{equation}
This holds on compact sets of separated points, including between
grid vertices and for all adjacent derivatives, with any fixed
spin multiplier $\rho_R\asymp K_R^{-1/2}$ at radius $R$.
\end{corollary}

\begin{proof}
For $\eta\le\min(\alpha,\eta_0)$, \eqref{eq:torque} gives
$D_{\eta,Z_{ij}}(R)\le C R^{-\eta}\le C D_\eta(R)$.
Apply \eqref{eq:pairward} and the bound after \eqref{eq:holemove}.
Changing the spin multiplier scales both terms on the left
by the same bounded factor $(\rho_R\sqrt{K_R})^n$.
\end{proof}

\section{The trace at a similarity-covariant law}
\label{sec:tracebridge}
\begin{corollary}[Vanishing trace]\label{cor:zerotrace}
Let $P$ be a limiting spin law covariant under similarities with
spin dimension $\Delta$. Then $k(r)=c_\sigma r^{-2\Delta}$,
$1<2\Delta<3/2$ by \eqref{eq:continuumcomparison}, and
\begin{equation}\label{eq:measuredtrace}
             \Theta^P=\sum_i\mathcal T^P_{ii}=0
\end{equation}
in all exterior pairings. Along any spin subsequence at integer
radii with limit $P$,
\begin{equation}\label{eq:microzero}
 P\text{ similarity covariant}\ \Longrightarrow\
          \Theta^P=0\ \Longrightarrow\ d(R)\longrightarrow0 .
\end{equation}
\end{corollary}
\begin{proof}
Use \eqref{eq:microderlimit} with $a_R=1$. Its left side tends to
$\left.\partial_{\log b}\right|_{b=1}
  (F_P(bX) k_P(b)^{-n/2})$.
Indeed with $b_R$ held fixed, the interpolated spin lists at
$bX,bY$ converge with their first derivatives near $b=1$, by
point convergence, the bounded second derivatives in
Lemma~\ref{lem:tuplechart} and the interpolation estimate of
\sect{sec:commoncurrent}. The denominator stays positive.
Similarity covariance makes this derivative zero. Thus
$L_1^{\Theta^P}(X)=0$ on all separated lists, giving
\eqref{eq:measuredtrace} by Theorem~\ref{thm:tracedetection}.
Finally \eqref{eq:microdetect} gives
$\limsup_R d(R)\le\|\Theta^P(0)\|_{\mathcal B_{1/2}}^*=0$.
\end{proof}

%% file: 35-radial.tex
\chapter{Radial states at one conformal law}\label{ch:radial}
\begin{chapterguide}
Assume scalar conformal covariance at one law. The key identification is
Lemma~\ref{lem:spheregerm}. With it, Lemma~\ref{lem:logdep} gives the
trace estimate by covering one sphere. The generator bound
\eqref{eq:wordenergy} controls derivatives of a whole preparation across a
fixed gap.
\par\smallskip
\road{sec:radial}{Reflection in a sphere}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:spheregerm}{The probability space on the sphere}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:counting}{Discrete dimensions and the number of states}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:generatorsradial}{Generators on finite-energy states}.
\end{chapterguide}

\section{Reflection in a sphere}
\label{sec:radial}

Fix one limiting law $P$ for the next two chapters. At a
maximum Theorem~\ref{thm:sweepchoice} gives Hypothesis M,
so Theorem~\ref{thm:diskspin} supplies the following hypothesis.
We have yet to establish convergence to $P$.
\begin{definition}[Hypothesis C for a given limit]\label{conj:C}
The limiting spin densities transform under
Möbius maps as those of a scalar of dimension $\Delta$ with
$\frac12<\Delta<\frac34$. In particular $k(r)=c_\sigma r^{-2\Delta}$
with $c_\sigma>0$.
\end{definition}

Let $\iota x=x/|x|^2$. Use the vector $|X\rangle$ for a list of
point spins inside the unit sphere and use the empty vector of
insertions $|\varnothing\rangle$ for the vacuum. The inner
product is
\begin{equation}
 \langle Y|X\rangle=
           \prod_{y\in Y}|y|^{-2\Delta}\, S(\iota Y,X).
 \label{eq:radip}
\end{equation}
A spin at zero on the reflected side denotes the continuous
limit, also written as a spin at infinity. Identical positions
in a single list are excluded. This defines a Hilbert space
$\mathcal H$ after null quotient and completion. In fact a
Möbius map carrying the sphere to a plane conjugates $\iota$
to the plane reflection. By Hypothesis C the weights in
\eqref{eq:radip} give exactly the plane reflection kernel
after a factor for each inside spin. This proves positivity
and gives the physical identification with the spin
reflection space. It also proves smoothness at any appearance
of infinity, by choosing the map regular at all finitely
many positions concerned in the corresponding charts.
The vector $|X\rangle$ is locally real analytic in its points.
Indeed difference quotients for derivatives are Cauchy by
applying them in both slots of the analytic real kernel, and
the Cauchy bounds on its coefficients give convergence of
the vector Taylor series on a smaller polydisc. We use complex
linear combinations with the first slot conjugate linear.

\section{The probability space on the sphere}
\label{sec:spheregerm}

Let $\mathcal G_r$ be the germ of the sphere of radius $r$ about
zero. We identify all such probability spaces by dilation. Explicitly,
send a test of $\Phi$ to the same test of $r^\Delta\Phi(r\,\cdot)$.

\begin{lemma}[The sphere germ]\label{lem:spheregerm}
The map taking an inside preparation $F$ to $\E[F\mid\mathcal G_1]$
extends to a unitary identification
\[
                     \mathcal H=L^2(\mathcal G_1).
\]
Under this map prediction from $\mathcal G_{e^{-t}}$ to
$\mathcal G_1$ gives the radial dilation semigroup $e^{-tD}$.
\end{lemma}

\begin{proof}
Let $U_g$ act on random variables by substituting
$\lambda_g^\Delta g^*\Phi$ for $\Phi$. This preserves their
joint laws, first for smears away from the pole by moment
determinacy. Deleting a point leaves the field sigma algebra
unchanged, by cutting that point out of each smear and using
local integrability of the covariance. Applying this also to
$g^{-1}$ makes $U_g$ unitary on $L^2(P)$.
If $g$ is regular near a sphere $S$, it carries neighbourhoods
of $S$ to a neighbourhood basis of $gS$. Thus with $\mathcal G(S)$
its germ,
\begin{equation}\label{eq:germtransport}
    U_g\E[F\mid\mathcal G(S)]=
               \E[U_gF\mid\mathcal G(gS)].
\end{equation}
Indeed the isometry carries one conditioning subspace onto
the other. Dilations act strongly continuously on ordinary
$L^2$, first on bounded Lipschitz cylinders and then by density.

The germ belongs to each open side. Indeed a small dilation inwards
takes a germ variable to the inside sigma field, and these images
converge in second norm. Dilate outwards for the other side. Inversion
gives a unitary involution $I=U_\iota$ preserving $L^2(\mathcal G_1)$. The
radial form $\E[\overline{I F}F]$ is nonnegative on inside smear
polynomials by \eqref{eq:radip}. To pass from points to smears,
integrate first on compact subsets of distinct configurations. Wick
domination bounds the discarded terms by integrals of products of
locally integrable pairs. Equivalently the vector integrand has
integrable norm, since applying Wick to its squared norm gives a finite sum of products.
Within either list each pairing uses each variable at most once.
Mixed pairs are bounded for lists in a compact subball, also at the
origin in the inverted chart. Taking the square root, the two
internal factors are integrable by Cauchy--Schwarz. These polynomials are dense in ordinary inside
$L^2$ by the exponential moment bound, applied to every finite family
of smears. Conversely each point vector is a reflected norm limit of
such smear vectors by continuity of the kernel at its configuration.
Thus the form is nonnegative on the germ and $I$ acts there as the
identity.

By Theorem~\ref{thm:collarmarkov} the two open sides are independent
given the germ. For inside polynomials $F,G$ we therefore have
\[
        \E[\overline{I G}F]=
       \E\big[\overline{\E[G\mid\mathcal G_1]}\E[F\mid\mathcal G_1]\big].
\]
This gives the isometry with dense range since the germ lies inside.
After scaling by $s=e^{-t}$, separate the smaller preparation from
the unit sphere by $\mathcal G_s$. This gives the stated prediction,
with action
\begin{equation}\label{eq:Dsemi}
                s^D|X\rangle=s^{|X|\Delta}|sX\rangle
                \qquad (0<s\le1)
\end{equation}
on point lists by smoothing. Here $|X|$ counts labels. These
contractions are symmetric by \eqref{eq:radip}, compose by
\eqref{eq:Dsemi} and are strongly continuous by density. This
justifies the notation with a self-adjoint generator $D\ge0$.
Write $E_D(I)$ for its spectral projections.
\end{proof}

\paragraph{The spin projection.}
The single spin $|\sigma\rangle$ at zero has energy $\Delta$
and squared norm $c_\sigma$. We identify the two coefficients
of \eqref{eq:spinouter} on spheres. First,
$\E[V_{P,1/2}\mid\mathcal G_1]=|\sigma\rangle$
by the central smear in \eqref{eq:spinformulas}. In particular
this state is bounded. For $F\in L^2(\mathcal A_a)$ also measurable
in the open ball of radius $R$, let $w_R$ be its
prediction there in unit coordinates. Then
\begin{equation}\label{eq:remoteprojection}
         \E[F W_{P,a}]=\frac{R^\Delta}{c_\sigma}
                                \langle\sigma|w_R\rangle .
\end{equation}
Indeed the pairing of $F$ with a spin at $y$ divided by $k(|y|)$
is $R^\Delta\langle \iota(y/R)|w_R\rangle/c_\sigma$ for $|y|>R$,
by dilation and \eqref{eq:radip}. This identity holds under
smearing, first on inside polynomials and then by second norm
approximation. The bra tends in norm to $\langle\sigma|$ as
$|y|\to\infty$. Average with the remote smear of
\eqref{eq:spinformulas} to obtain \eqref{eq:remoteprojection}.

\begin{lemma}[The first states]\label{lem:firststates}
Write $\mathcal H_\pm$ for the even and odd spin parities.
On $\mathcal H_+$ off the vacuum, $D\ge2\Delta$. On $\mathcal H_-$
off $|\sigma\rangle$, $D\ge\Delta+c$ for some $c>0$.
\end{lemma}
\begin{proof}
For $v$ in the unit germ let $v_s$ be its copy at radius $s$.
We have $\mathcal G_s\subset\mathcal A_{2s}$ and
$\mathcal G_1\subset\mathcal B_{1/2}$ since the unit sphere lies
outside the cube of radius $1/2$. For small $s$, restrict
\eqref{eq:spinouter} to these germs. With $P_\sigma$ the orthogonal
projection onto the spin, \eqref{eq:remoteprojection} at $R=s$
gives
\begin{equation}\label{eq:sphereodd}
   \|s^D v-s^\Delta P_\sigma v\|_\infty
              \le C s^{\Delta+c}\|v\|_1,\qquad v\in\mathcal H_- .
\end{equation}
Here $v_s$ belongs to the open inside by Lemma~\ref{lem:spheregerm}.
For centred $v\in\mathcal H_+$ \eqref{eq:evenlimit}
gives $\|s^D v\|_\infty\le C s^{2\Delta}\|v\|_1$, since
$k(1/2)/k(2s)=(4s)^{2\Delta}$. Both estimates bound the second
norm operator on the respective complements, giving the spectral
claims as $s\downarrow0$.
\end{proof}

\begin{lemma}[The cost of spatial variation]\label{lem:oddenergy}
If a spin-even state $v$ has zero average under $O(3)$, then for
sufficiently small $s>0$,
\begin{equation}\label{eq:oddenergy}
          \|s^D v\|_\infty\le C s^{1+2\Delta}\|v\|_1 .
\end{equation}
Thus every spin-even state of energy below $1+2\Delta$ is
invariant under $O(3)$. In particular no spin-even state odd
under $x\mapsto-x$ has energy two.
\end{lemma}
\begin{proof}
For a state odd under one plane reflection through zero use
\eqref{eq:evenlimit} with $j=1$ on the same two germs as
before, rotating the cubes to this plane. For general $v$,
each $g\in O(3)$ is a product of at most three such reflections.
Indeed align the vectors of an orthonormal frame in order, each
time reflecting in the orthogonal complement of their difference
if a change is needed. Pass from $v$ to $gv$ one reflection at
a time. Each increment $hu-u$ is odd under its reflection $h$
and costs at most $2\|v\|_1$ in first norm. Average $v-gv$
over $g$ to obtain \eqref{eq:oddenergy},
testing first against bounded functions. The average commutes
with $D$, giving the energy assertion as in Lemma~\ref{lem:firststates}.
\end{proof}

\section{Discrete dimensions and the number of states}
\label{sec:counting}
\begin{theorem}[Counting all radial states]\label{thm:counting}
The dilation Hamiltonian $D$ has pure point spectrum with
finite multiplicities and no finite accumulation. In fact
\begin{align}
  \log\dim E_D([0,L])\mathcal H
                      &\le C(1+L^{2/3}),\qquad L\ge0,
                                                  \label{eq:radcount}\\
  \log\operatorname{Tr}e^{-tD}
                      &\le C(1+t^{-2}),\qquad t>0 .
                                                  \label{eq:radtrace}
\end{align}
The count includes all descendants and both parities.
\end{theorem}
\begin{proof}
\phantomsection\label{cut:sphere}Let $k_t$ denote the joint
density on the germs at radii $e^{-t}$ and one, relative to the
product of their marginals. This is precisely the integral kernel
of $e^{-tD}$ on the common probability space $(\mathcal G_1,\mu)$.
As in Lemma~\ref{lem:planeband}, use an area bound for the log
density. For $0<t\le1$ take open collars of thickness $t/100$ about the
two spheres. Cover the outer one by at most $Ct^{-2}$ patches of
diameter at most $t/10$. Lemma~\ref{lem:logdep} and the chain
rule \eqref{eq:logchain} bound the density on the collars by
$e^{Ct^{-2}}$. Restriction to the germs preserves this bound.
Consequently
\begin{equation}\label{eq:spherehs}
 \operatorname{Tr}e^{-2tD}
     =\|e^{-tD}\|_{\rm HS}^2
     =\int k_t^2\,d(\mu\otimes\mu)
     \le \|k_t\|_\infty\le e^{Ct^{-2}} .
\end{equation}
The compact self-adjoint operator $e^{-tD}$ has zero kernel as a
linear map. Its eigenvectors hence give a complete energy basis.
Now $\dim E_D([0,L])\mathcal H\le\exp(2tL+Ct^{-2})$. Take
$t=(1+L)^{-1/3}$. Monotonicity of the trace supplies the remaining
large times.
\end{proof}

\paragraph{A bounded representative at each energy.}
For a unit eigenvector $a$ of energy $\lambda$, the compatible
family $r^{-\lambda}a$ on spheres of radius $r$ has
\begin{equation}\label{eq:radrepresent}
 \|r^{-\lambda}a\|_\infty
                \le r^{-\lambda}\exp(C(1+\lambda^{2/3})).
\end{equation}
In fact $a=e^{t\lambda}e^{-tD}a$, so \eqref{eq:spherehs} gives
$\|a\|_\infty\le e^{t\lambda+Ct^{-2}}\|a\|_1$ for $0<t\le1$.
Use $t=(1+\lambda)^{-1/3}$.

\begin{lemma}[Energy from growth on spheres]\label{lem:localenergy}
Use the identification of Lemma~\ref{lem:spheregerm}. Suppose
an insertion at the origin gives compatible vectors $w_r$ on all
spheres. In other words,
\[
          w_s=(r/s)^D w_r\quad(0<r<s).
\]
If $\|w_r\|\le C r^{-\lambda}\max(r,r^{-1})^\beta$ for all
$r>0$, with $\beta\ge0$, then $w_1$ lies in the energy interval
$[\lambda-\beta,\lambda+\beta]$. In particular if the only
possible energy there is $\lambda$, then $w_r=r^{-\lambda}w_1$.
\end{lemma}

\begin{proof}
Write $E_\nu=E_D(\{\nu\})$. Then
$E_\nu w_r=r^{-\nu} E_\nu w_1$ for every $r$, including $r<1$
by applying the transfer to $w_r$. For $\nu<\lambda-\beta$
let $r\to\infty$ and for $\nu>\lambda+\beta$ let $r\downarrow0$.
Theorem~\ref{thm:counting} exhausts the space by these projections.
\end{proof}

\section{Generators on finite-energy states}
\label{sec:generatorsradial}
On the span of point vectors and jets use the infinitesimal
generators $P_i,K_i,J_{ij}$ in the convention of
\cite[(1.1)]{moriwaki},
\begin{align*}
 P_i|X\rangle&=\sum_{x\in X}\partial_{x_i}|X\rangle,\qquad
 J_{ij}|X\rangle=\sum_{x\in X}
                   (x_j\partial_{x_i}-x_i\partial_{x_j})|X\rangle,\\
 K_i|X\rangle&=\sum_{x\in X}
         \big(2x_i(x\cdot\partial_x+\Delta)-|x|^2\partial_{x_i}\big)
                                                             |X\rangle .
\end{align*}
Here $D|X\rangle=\sum_{x\in X}(x\cdot\partial_x+\Delta)|X\rangle$
by \eqref{eq:Dsemi}. On jets, differentiate the whole right side
in the labels. Thus the operators on the labels compose in reverse
order. Differentiating the inversion and weights in \eqref{eq:radip}
gives $\langle P_i u,v\rangle=\langle u,K_i v\rangle$. Rotations
are skew. These pairings ensure that the formulas respect null
vectors. In particular
\begin{equation}
 [K_i,P_j]=2\delta_{ij}D-2J_{ij},\qquad
 [D,P_i]=P_i,\qquad [D,K_i]=-K_i.
 \label{eq:alg}
\end{equation}

To pass to finite energy, write $E_\nu=E_D(\{\nu\})$ with zero
at missing energies. Let $X$ have degree $b$, equal to $1$ for
$P_i$, $-1$ for $K_i$ and zero for $D,J_{ij}$. Write $X^\sharp$
for its formal adjoint. On jets,
$X e^{-tD}=e^{bt}e^{-tD}X$ by \eqref{eq:Dsemi}. Pair against
another jet and compare coefficients of $e^{-t\nu}$. This gives
\[
           \langle X^\sharp u,E_\nu v\rangle
                =\langle u,E_{\nu+b}Xv\rangle .
\]
Indeed Cauchy--Schwarz gives absolute convergence. Theorem~\ref{thm:counting}
lets us isolate the least exponent by dividing out its exponential
and letting $t\to\infty$, then repeat. By density $E_{\nu+b}Xv$
depends only on $E_\nu v$. Projected jets span each finite-dimensional
eigenspace, so we define
\begin{equation}\label{eq:intertwine}
                  X E_\nu v=E_{\nu+b}Xv .
\end{equation}
This preserves adjoint pairings and, by iteration, commutators.
Use the closed operator on $\{u:\sum_\nu\|X E_\nu u\|^2<\infty\}$.
Its adjoint is the corresponding operator for $X^\sharp$, as is
seen by testing each energy separately. Finite energy sums are a
core by truncation. The operators agree with the jet formulas,
since \eqref{eq:intertwine} recovers every component of $Xv$.

On the energy-$E$ subspace one has
\begin{equation}
           \|P_i\|_E^2\le (E+1/2)^2,\qquad
           \|K_i\|_E=\|P_i\|_{E-1}
 \label{eq:PKenergy}
\end{equation}
with zero at missing target energies. Indeed
$\|P_i v\|^2=\|K_i v\|^2+2E\|v\|^2$ by \eqref{eq:alg}.
Induct down by integers using $(E+1/2)^2-(E-1/2)^2=2E$.
Rotations on the spin lists act unitarily by covariance and
commute with $D$. Thus on each energy space the weights in any
coordinate plane are integers, since a full turn is the identity.
We show that their absolute values are at most $E$. On the joint kernel of the
$K_i$ use
\[
       0\le\|(P_i\pm\ii P_j)v\|^2
                  =4E\|v\|^2\mp 4\langle v,\ii J_{ij}v\rangle
                  \qquad(i\ne j).
\]
The remaining space is the span of the images by the $P_i$ from
energy $E-1$. A rotation in any coordinate plane preserves this
span. In complex coordinates the three translations have rotation
weights $0,1,-1$. Thus the largest absolute weight increases by at
most one, proving the bound by induction.
It follows that for each fixed $t>0$ and
any word $U$ of length $p$ in these generators
and $D$,
\begin{equation}
             \|U e^{-tD}\|\le C_t^{p+1}p! .
 \label{eq:wordenergy}
\end{equation}
Indeed distinct input energies have orthogonal outputs by
\eqref{eq:intertwine}. Starting at energy $E$, the $j$th letter
acts at energy at most $E+j-1$, so it costs at most $E+j-1/2$.
Thus the whole word costs at most $(E+p)^p$. Multiply by $e^{-tE}$
and use $x^p\le p!a^{-p}e^{ax}$ with $a=\min(t,1)$.
Spectral truncation thus gives the bound on the whole space,
also for derivatives of point lists by \eqref{eq:intertwine}.

%% file: 36-products.tex
\chapter{Local fields and the operator product}\label{ch:products}
\begin{chapterguide}
Construct each field on its own sphere. The same prediction
bound \eqref{eq:sphereoperator} controls nested products in
\eqref{eq:treeweight} and the vector tail in \eqref{eq:vectortail}.
Lemma~\ref{lem:measuredstate} identifies the stress tensor and
\eqref{eq:allfieldcharges} gives its flux.
\par\smallskip
\road{sec:products}{Products at independent radii}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:slotaction}{Action on a field}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:expansions}{Convergent expansions}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:stressstate}{Identification and normalization of the stress tensor}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:correlationmaps}{The correlation maps}.
\end{chapterguide}

\section{Products at independent radii}
\label{sec:products}

For an energy eigenvector $v$ of eigenvalue $\lambda$, write
$\mathcal A_v(z)$ for the prescription that puts the variable
$r^{-\lambda}v$ on the germ of the sphere about $z$ of radius $r$.
Here and below we translate and dilate the unit germ, with the
scalar weights of \sect{sec:spheregerm}. Use linearity for finite
sums of eigenvectors.

\paragraph{Prediction across disjoint spheres.}
Take $m$ input spheres, at most one output sphere, and a region
at positive distance from them. Require only that the spheres
are disjoint as surfaces. Write $\omega_i,\eta$ for the input and
output germs in unit coordinates, with common law $\mu$. The joint
law of the germs and the field on the region has bounded density
relative to the product of the individual germ laws and the law
on the region. Separate one thin collar at a time from all the
remaining sets by Lemma~\ref{lem:logdep}, then restrict to the
germs. In particular
\begin{equation}\label{eq:germproduct}
          \Big\|\prod_i f_i(\omega_i)\Big\|_2
                     \le C\prod_i\|f_i\|_2 .
\end{equation}
For an integrable test $F$ on the region we also have
\begin{equation}\label{eq:sphereoperator}
       Q_F f=\E[F f(\omega_1,\ldots,\omega_m)\mid\eta],
       \qquad \|Q_F\|_{\rm HS}\le C\|F\|_1 .
\end{equation}
Indeed integrating the joint density against $F$ gives a kernel
bounded by $C\|F\|_1$ from $L^2(\mu^{\otimes m})$ to $L^2(\mu)$.
Omit conditioning for scalar output and take the input space to
be the scalars for $m=0$. Constants are uniform on compact
families with the indicated separations.

\begin{theorem}[Local fields]\label{thm:products}
For distinct centres choose disjoint closed balls. The expectation
of the product of these variables is independent of the chosen
radii. It is symmetric under permutations of the labelled points
and real analytic in their positions. The prescription gives a
vector in every strictly enclosing ball. A single insertion at zero
in the unit ball gives $v$.

Each insertion is a limit of finite linear combinations of rescaled
spin lists, the scales tending independently to zero. Convergence
holds also in reflected norm, locally uniformly with all derivatives
in the centres. This convergence persists under independent
M\"obius motions regular at the centres, with the scalar weight
on each spin, as long as the images remain distinct and on the
prescribed side of any output surface.
\end{theorem}

\begin{proof}
First take bounded preparations $G_i$ inside the disjoint
balls, a bounded exterior test $F$ and, for vector output, a
strictly enclosing sphere. With the separations of
\eqref{eq:sphereoperator},
\begin{equation}\label{eq:ballreplace}
 \E\!\left[F\prod_i G_i\,\middle|\,\eta\right]
       =Q_F\left(\bigotimes_i \E[G_i\mid\omega_i]\right).
\end{equation}
Test against a bounded function of $\eta$. For each ball all
other factors are exterior, including any earlier predictions
on their own spheres. Thus Theorem~\ref{thm:collarmarkov}
permits one replacement at a time. The argument includes
scalar output. Truncation on nonnegative tests and
\eqref{eq:sphereoperator} extend it to $G_i\in L^2$, $F\in L^1$.

For a field at the centre, prediction from radius $s<r$ to $r$
sends $s^{-\lambda}v$ to $s^{-\lambda}(s/r)^D v=r^{-\lambda}v$
by Lemma~\ref{lem:spheregerm}. Use \eqref{eq:ballreplace} to
compare any two choices through their componentwise minimum.
This proves independence of radii for the expectation and for
the vector on an enclosing sphere.

\smallskip\noindent\emph{Spin preparations.}
The point lists in the unit ball span a dense subspace. Its image
under $E_D([0,\lambda])$ is the whole range, by finite dimensionality
(Theorem~\ref{thm:counting}). Thus a finite linear combination $w$
of lists satisfies $E_D([0,\lambda])w=v$, killing every lower
energy at once. Replace each list $|X\rangle$ in $w$ by
$a^{|X|\Delta-\lambda}\Phi_{z+aX}$ with its original coefficient.
In the ball of radius $r>a$ about $z$ the vector is
$a^{-\lambda}(a/r)^D w$ by \eqref{eq:Dsemi}. If there is no
energy in $(\lambda,\lambda+\delta)$ then
\begin{equation}\label{eq:productball}
   \big\|a^{-\lambda}(a/r)^D w-r^{-\lambda}v\big\|
                   \le r^{-\lambda}(a/r)^\delta\|w-v\|.
\end{equation}
The single spin at zero gives $\mathcal A_{|\sigma\rangle}$.

For point lists in \eqref{eq:ballreplace}, first smooth the spins
in disjoint tiny balls. Their predictions converge in second norm
by \eqref{eq:radip}. Apply \eqref{eq:sphereoperator} to the
differences in \eqref{eq:productball}, one factor at a time.
This proves simultaneous convergence of correlations and vectors.

\smallskip\noindent\emph{Moving an entire preparation.}
The radius of analyticity must be independent of the distances
within each shrinking list. Fix two concentric balls per slot,
with log radius ratio $t>0$ and disjoint larger closed balls.
Use the coordinates of the larger ball. An inner spin vector $w'$
gives $e^{-tD}w'$ there. Take local parameters $u_1,\ldots,u_{10}$
at the identity by composing the ten generator flows. These are
coordinates since their velocities form a basis. Differentiating
a list with its scalar weights gives the corresponding ordered
words on $e^{-tD}w'$ by \sect{sec:generatorsradial}. Hence the
degree-$j$ terms in its Taylor series have total norm at most
\[
 \|w'\|C_t^{j+1}\sum_{|\alpha|=j}\frac{j!}{\alpha!}|u^\alpha|
          = C_t\|w'\|\big(C_t\textstyle\sum_i|u_i|\big)^j
\]
by \eqref{eq:wordenergy}.
At small real parameters the list stays in the larger ball. The
series agrees with the transported vector there, first as an analytic
germ and then throughout a smaller fixed box by real analyticity of
each finite list. Thus the map from inner vectors to outer vectors
is bounded and analytic on that box, including for the norm limits.
Near a fixed regular map $g$, write the motion as $g\circ h$
with $h$ near the identity. Apply this calculation to $h$,
then use \eqref{eq:germtransport} for $g$. The image balls
need not be concentric. Choose the original balls small enough
for their images to have disjoint closures. Finitely many
such charts cover each compact family.

Apply \eqref{eq:sphereoperator} to the resulting vector series,
shrinking the parameter box for derivatives. For reflection in a
plane, use a fixed change of chart taking the prepared side to
a ball. It preserves the reflected norm with the spin weights by
\eqref{eq:radip}. Symmetry passes from spin lists.
\end{proof}

\subsection{The action on fields}\label{sec:slotaction}

Let $g$ be regular at $z$ and write $Dg(z)=\lambda O$, $O\in O(3)$.
Moving all the spins of a preparation by $g$ with their scalar
weights, keeping the numerical coefficients fixed, gives the rule
\begin{equation}\label{eq:fieldmotion}
       \mathcal A_v(z)\ \longmapsto\
       \mathcal A_{\lambda^D U_O e^{b\cdot K}v}(gz),\qquad
                 b=\tfrac12\nabla\log\lambda_g(z).
\end{equation}
Here $U_O$ rotates or reflects the unit germ. The exponential is a
polynomial on $v$, since each $K_i$ lowers energy by one.

Indeed in coordinates centred at $z$ and $gz$ we have
\[
  g(z+x)-gz=\lambda O k_b(x),\qquad
  k_b(x)=\iota(\iota x-b)=
     \frac{x-|x|^2 b}{1-2b\cdot x+|b|^2|x|^2}.
\]
After removing $\lambda O$, conjugation by inversion gives a
similarity fixing infinity with linear part the identity, hence a
translation. The denominator is the reciprocal length factor of
$k_b$, giving the stated $b$. Similarities act as claimed by the
definition on spheres. For $k_{tb}$, take output radius $r$ about
zero. The $j$th derivative at $t=0$ of a transported preparation
is $(r b\cdot K)^j$ on its vector there, since $k_{tb}(rx)/r=
k_{trb}(x)$. By convergence in a smaller ball and \eqref{eq:wordenergy}
the limit is
\[
       (r b\cdot K)^j r^{-D}v=r^{-D}(b\cdot K)^j v .
\]
Thus the Taylor polynomial gives \eqref{eq:fieldmotion} near zero.
Theorem~\ref{thm:products} gives analyticity along $0\le t\le1$,
using sufficiently small preparations throughout. This proves the
rule also at $t=1$, separately in each slot.

For the generator $X$ of a flow with vector field $\xi$, let
$\mathcal L_{\xi,z}$ differentiate the transport in one slot. Then
\begin{equation}\label{eq:slotaction}
 \mathcal L_{\xi,z}\mathcal A_v(z)
           =\mathcal A_{X_z v}(z),\qquad X_z=e^{-z\cdot\operatorname{ad}P}X .
\end{equation}
For translations the same derivative argument in a ball about $z$
gives $\partial_{z_i}\mathcal A_v(z)=\mathcal A_{P_i v}(z)$, using
$r^{-1}P_i r^{-D}=r^{-D}P_i$. For the other generators at zero
differentiate \eqref{eq:fieldmotion}. At $z$ the recentered
velocity is $\xi(z+\cdot)$, corresponding to $X_z$ by
\eqref{eq:alg} and rotation of translations. For example
\[
 (K_i)_z=K_i+2z_i D+2\sum_j z_j J_{ji}
                   +2z_i(z\cdot P)-|z|^2P_i .
\]

\section{Convergent expansions}
\label{sec:expansions}
\begin{corollary}[Expansion across a sphere]\label{cor:fieldexpansion}
Let $v$ be the vector of a group of fields on a sphere of radius
$r$. Leave an empty annulus out to radius $R>r$. Let $F$ be an
exterior product strictly outside $R$, with scalar output or with
prediction on a further sphere strictly enclosing all insertions.
In either case one can replace the group by fields at the centre.
For an orthonormal energy basis $De_j=\lambda_j e_j$ the
coefficient of $\mathcal A_{e_j}$ is $r^{\lambda_j}\langle e_j,v\rangle$.
With $Q_F$ acting from the sphere at $R$ as in \eqref{eq:sphereoperator},
the sum of norms from energy $L$ satisfies
\begin{equation}\label{eq:vectortail}
 \sum_{\lambda_j\ge L}(r/R)^{\lambda_j}
           |\langle e_j,v\rangle|\,\|Q_F e_j\|
          \le (r/R)^L\|v\|_2\|Q_F\|_{\rm HS}.
\end{equation}
For scalar output $\|Q_F\|_{\rm HS}$ is the second norm of
the exterior prediction on the sphere at $R$.
\end{corollary}
\begin{proof}
By \eqref{eq:ballreplace} the original value is $Q_F(r/R)^D v$.
Insert the energy basis. A field $\mathcal A_{e_j}$ at the centre
contributes $R^{-\lambda_j}Q_F e_j$, giving the stated coefficients.
Cauchy--Schwarz gives \eqref{eq:vectortail}. Both norms are locally
bounded by \eqref{eq:germproduct} and \eqref{eq:sphereoperator}
with the radii fixed inside the gap.
\end{proof}

\subsection{Several disjoint expansions}

For each edge $e$ of a finite tree of nested balls leave an empty
annulus of log radius ratio $t_e>0$. The outer balls of siblings
have disjoint closures strictly inside the inner sphere of the
parent. Put direct insertions on small disjoint balls in the
spaces between annuli. At the root allow an integrable exterior
test and either scalar output or prediction on a further sphere.
Impose the strict separations of \eqref{eq:sphereoperator}
at each vertex.

Let $F_v$ be the product of the direct insertions at vertex $v$,
including any exterior test at the root. Form the array
\[
 A_v((j_e)_{e\ni v})=
   \E\!\left[F_v\,\overline{e_{j_p}}\,
                     \prod_{e\ \mathrm{child}} e_{j_e}\right].
\]
Here $p$ is the edge to the parent. Its variable lies on the inner
sphere of that annulus and the child variables on their outer
spheres. Omit the parent factor at the root and for vector output
condition there on the output germ. By \eqref{eq:sphereoperator}
these arrays satisfy $\|A_v\|_{\ell^2}=\|Q_{F_v}\|_{\rm HS}
\le C_v\|F_v\|_1$, using vector norms in the root array if needed.

Successive applications of \eqref{eq:ballreplace} give the
terms $T_{\mathbf j}=e^{-\sum_e t_e\lambda_{j_e}}\prod_v A_v$.
Each index occurs at the two ends of its edge. Thus
\begin{equation}\label{eq:treeweight}
 \sum_{\mathbf j} e^{\sum_e t_e\lambda_{j_e}}\|T_{\mathbf j}\|
   =\sum_{\mathbf j}\prod_v \|A_v((j_e)_{e\ni v})\|
   \le \prod_v\|A_v\|_{\ell^2}.
\end{equation}
Indeed sum first over a leaf index by Cauchy--Schwarz. Replace
its neighbour's array by its second norm in that index. Its
second norm over the remaining indices is unchanged. Repeat to
the root. Hence any order of summation gives the same result.
Summing from the leaves by prediction recovers the product.

With fixed spheres one can also differentiate in the insertion
positions. Keep the small preparation balls fixed locally.
By Theorem~\ref{thm:products} their vectors vary analytically
in second norm. By \eqref{eq:germproduct} the products $F_v$
then vary analytically in first norm, using the joint density
bound for the exterior test. Hence the arrays are analytic in
$\ell^2$. Inequality \eqref{eq:treeweight} makes the expansion a
bounded multilinear map into the indicated weighted sum space,
so derivatives converge there too. For a test abutting an
outer sphere reduce its radius slightly within the empty
annulus. This retains any strictly smaller exponent there.

\section{Identification and normalization of the stress tensor}
\label{sec:stressstate}

We identify the field constructed in \chap{stress} within the
space just obtained. This also fixes its normalization in every
Ward identity.
\begin{lemma}\label{lem:measuredstate}
The field $\mathcal T$ corresponds
to a dimension-three primary in the radial
spin space. Its single insertion with any
ordinary spin list is the field of that state
from Theorem~\ref{thm:products}.
\end{lemma}

\begin{proof}
For a component at zero and each $r>0$ project any of its
local representatives inside radius $r/2$ onto $\mathcal G_r$.
The prediction $w_r$ depends only on the point pairing, since
this germ is contained in the open exterior of radius $r/2$.
Theorem~\ref{thm:microscopicstress} gives
$\|w_r\|_\infty\le Cr^{-3}$. At $s>r$ use the same representative
for both spheres. The predictions compose by the germ Markov
property, giving $w_s=(r/s)^D w_r$. Lemma~\ref{lem:localenergy}
with $\lambda=3$ and $\beta=0$ gives
\[
                 w_r=r^{-3}v_{ij},\qquad Dv_{ij}=3v_{ij}.
\]
For an ordinary exterior spin list replace each spin on a
small disjoint sphere. The prediction $w_r$ gives precisely
the joint product with these representatives. Translation
therefore identifies every single tensor insertion.

The states $v_{ij}$ are spin-even and transform as a polar
tensor by Theorem~\ref{thm:microscopicstress}. Its antisymmetric
part vanishes by Theorem~\ref{thm:torque} and its trace by
\eqref{eq:measuredtrace}. Each $K_k v_{ij}$ is therefore even
under spin reversal and odd under $x\mapsto-x$. Its energy
would be two by \eqref{eq:alg}. Lemma~\ref{lem:oddenergy} rules
this out, so the states are primary.
\end{proof}

For disjoint balls one can use all the local predictions
simultaneously by \eqref{eq:germproduct}. This
identifies all separated products of $\mathcal T$ with those
of $\mathcal A_{v_{ij}}$.

\paragraph{Translation flux.}
For a spin list $\Phi_X$ at distinct points, Theorem~\ref{thm:products}
now gives analyticity with a tensor at every additional point.
The two limits of \eqref{eq:microcharge} with $\gamma=1$
therefore yield
\begin{equation}\label{eq:stressflux}
 -\int_{\partial U} n_i(z)\,\laa{\mathcal T_{ij}(z)\Phi_X}\dd S(z)
              =\sum_{x_a\in U}\partial_{x_a^j} S_n(X)
\end{equation}
for smooth bounded $U$ with no mark on the boundary.
Here $S_n(X)=\laa{\Phi_X}$ is the $n$-spin function and
the repeated $i$ is summed over outward normal components.
Indeed take disjoint spin smears, with the velocity constant in
direction $j$ near the enclosed marks and zero near the remaining
ones. Integrate by parts in the spin tests and let each tend to a
unit point mass. Then take smooth cutoffs tending to $\one_U$,
whose gradients tend to the negative outward normal times area.
Taking $U$ free of marks gives conservation in spin correlations,
hence in all separated products by Theorem~\ref{thm:products} and
its locally uniform approximation by spin lists.
In particular $\mathcal T$ is nonzero. A sphere containing one of
two spins has a translation charge equal to a derivative of
$c_\sigma |x-y|^{-2\Delta}$, nonzero in the direction of $x-y$.

\begin{corollary}[Ward identities]\label{cor:allfields}
For $\mathcal X=\prod_j\mathcal A_{a_j}(z_j)$ and any conformal
Killing field $\xi$, if $U$ is smooth and bounded with no mark on
its boundary, then
\begin{equation}\label{eq:allfieldcharges}
    -\int_{\partial U} n_i(x)\xi_k(x)
            \laa{\mathcal T_{ik}(x)\mathcal X}\dd S(x)
               =\sum_{z_j\in U}\laa{\mathcal L_{\xi,z_j}\mathcal X}.
\end{equation}
Here the derivative acts on just the indicated slot.
\end{corollary}

\begin{proof}
Start with spin marks. For a M\"obius map $g$ close to the identity
write $Dg=\lambda O$, $O$ orthogonal. By Lemma~\ref{lem:measuredstate}
the exponential in \eqref{eq:fieldmotion} fixes the tensor state.
Its preparation thus transforms into
\[
           \lambda(x)^3 O_{ai}(x)O_{bk}(x)
                         \mathcal T_{ab}(g x).
\]
Simultaneous transport preserves the correlations by the spin
identity and passage to the limit.

Apply \eqref{eq:stressflux} for constant velocity $c$ in $gU$,
multiplying by the length factors of the original spins. The area
factor $\lambda^2$ and the tensor weight $\lambda^{-3}$ leave the
velocity $\xi=\lambda^{-1}O^{\mathsf T}c$ after rotating the normal.
On the spin side, conjugate translation by $g$ and use the chain
rule for length factors. This is exactly differentiation at the
enclosed marks by the same $\xi$, including the derivative of the
scalar weight. Equivalently pull the displaced marks back by $g^{-1}$
before differentiating.

Take $g=k_{t e_i}$ for small $t$ of either sign. Writing
$\xi_X$ for the velocity of $X$, differentiation of $k_{-t e_i}$
at $gx$ gives
\begin{equation}\label{eq:pullcharges}
 (Dg(x))^{-1}e_j=e_j+2t\big(\xi_{J_{ij}}(x)-\delta_{ij}x\big)
                      +(2\delta_{ij}-1)t^2\xi_{K_j}(x).
\end{equation}
The linear coefficients give rotations and dilation, the quadratic
ones all special conformal fields. This proves the identity on
spin lists. For general slots use their small spin preparations.
Each is wholly inside or outside $U$. The derivative on all marks of
one preparation is its transported derivative. Use
Theorem~\ref{thm:products} on these derivatives and uniformly on the
compact integration surface.
\end{proof}

\section{The correlation maps}
\label{sec:correlationmaps}

We state explicitly the algebraic content of the construction.
We use the notation and definitions of Moriwaki \cite{moriwaki},
(1.1) and Definitions 1.8 and 2.1.
Let
\[
         \mathcal V_{\rm fin}=\bigoplus_\lambda
                    \ker(D-\lambda),\qquad
         \overline{\mathcal V}_{\rm fin}
                         =\prod_\lambda\ker(D-\lambda)
\]
with the direct sum algebraic. The vacuum
is the empty insertion.

\begin{theorem}[The system carrying the charge]\label{thm:stressfields}
Under Hypothesis C the finite
radial states with their correlation maps
form a $3$-CC system. Its inner product is
positive after the physical null quotient,
and the normalized stress acts by the
conformal charges. The state multiplicities
obey \eqref{eq:radcount}.
\end{theorem}
\begin{proof}
\emph{Module and vacuum.}
The jet actions of \sect{sec:generatorsradial} satisfy (1.1) of
\cite{moriwaki} by differentiation in reverse order. In particular
$[P_\mu,K_\nu]=-2(\delta_{\mu\nu}D+J_{\mu\nu})$ by \eqref{eq:alg}.
The relations pass to $\mathcal V_{\rm fin}$ by \eqref{eq:intertwine}.
Theorem~\ref{thm:counting} gives a real diagonal spectrum with
finite total multiplicity below any bound. Rotations of spin lists
integrate the $J_{ij}$ to $SO(3)$ on each energy space. This gives
(C1)--(C3). All generators kill the vacuum, which spans the
zero-energy space by Lemma~\ref{lem:firststates}. The adjoints
satisfy $P_i^*=K_i$ on finite energies by \eqref{eq:intertwine}.
The restricted dual is the direct sum of the duals of the
energy spaces.

\smallskip\noindent\emph{Correlation maps.}
For distinct positions $x_i$ and finite-energy labels $a_i$, take
a sphere at zero of radius $R>\max_i|x_i|$. Let $u_R$ be the
vector of the list there, in unit coordinates. Thus the positions
are $x_i/R$ and the labels $R^{-D}a_i$. Define
\begin{equation}\label{eq:stressY}
       Y_{x_{[n]}}(a_{[n]})=R^D u_R
                            \in\overline{\mathcal V}_{\rm fin}
\end{equation}
componentwise. Prediction between spheres gives independence of
$R$. A single label at zero gives $Y_{(0)}(a)=a$. The maps are
multilinear and symmetric under simultaneous permutations.
A vacuum label inserts the constant one on its sphere. Against the restricted dual they are
real analytic by Theorem~\ref{thm:products}, locally fixing $R$.
The vacuum coefficient is the ordinary correlation.

\smallskip\noindent\emph{Translation and covariance.}
Inserting $P_\mu a_j$ differentiates $x_j^\mu$ by
\eqref{eq:slotaction}. For each generator $X$ we have
\begin{equation}\label{eq:stressCC}
      X Y_{x_{[n]}}(a_{[n]})=
          \sum_j Y_{x_{[n]}}\left(
                \left(e^{-x_j\cdot\operatorname{ad}P}
                              X\right)_j a_{[n]}\right).
\end{equation}
The left side is defined by the finite energy shifts. Indeed,
simultaneous transport acts on $u_R$ by $R^{-D} X R^D$, first
for spin lists by the jet formulas and then for general fields
by approximation inside a smaller sphere and \eqref{eq:wordenergy}.
Differentiating one slot at a time gives the right side by
\eqref{eq:slotaction}. In particular
\begin{equation}\label{eq:translatefields}
          Y_{w+x_{[n]}}(a_{[n]})=e^{w\cdot P}Y_{x_{[n]}}(a_{[n]}).
\end{equation}
Indeed along $tw$ differentiation gives $w\cdot P$. On projection
to energy $\nu$ every derivative of order $j>\nu$ vanishes by
\eqref{eq:intertwine}, so the exponential is componentwise finite.

\smallskip\noindent\emph{Strong cluster decomposition.}
For a nonempty list $X$ relative to a centre $w$ and exterior
list $Z$, suppose
$\max_{x\in X}|x|<\min_{z\in Z}|z-w|$.
Allow $Z$ empty with minimum infinity. For labels $a,b$ on
the respective lists and a restricted dual vector $\xi$,
\begin{equation}\label{eq:cluster}
 \langle \xi,Y_{(Z,w+X)}(b,a)\rangle
   =\sum_\lambda
      \langle \xi,Y_{(Z,w)}(b,E_D(\{\lambda\})Y_X(a))\rangle .
\end{equation}
Choose $r<R$ strictly in the gap about $w$, put the exterior
fields on small balls outside $R$ and enclose the whole list
strictly in a sphere of radius $S$ about zero. In
Corollary~\ref{cor:fieldexpansion} the input is
$v=r^{-D}Y_X(a)$ and the output is $S^{-D}Y_{(Z,w+X)}(b,a)$.
The coefficient of $e_j$ in the expansion at $w$ is therefore
$\langle e_j,Y_X(a)\rangle$. Group equal energies and pair the
output with $S^D\xi$ to get \eqref{eq:cluster}. The absolute
bound \eqref{eq:vectortail} holds locally with fixed radii
and $r/R<1$, also when $Z$ is empty. A finite cover gives
uniform convergence on compact subsets. This verifies
(2.3) and completes the check of Definition~2.1. The charge
assertion follows from Lemma~\ref{lem:measuredstate} and
Corollary~\ref{cor:allfields}.
\end{proof}

%% file: 37-selection.tex
\chapter{Spin averages at consecutive resolutions}\label{ch:selection}
\begin{chapterguide}
We now return to the original lattice near a fixed conformal law. Choose
averages with a gap to every cell face and exact subdivision.
Lemma~\ref{lem:everyreading} gives accuracy even at rare outcomes. This
lets us use Theorem~\ref{thm:readingswap} at a prescribed reading.
\par\smallskip
\road{sec:finitecomparison}{Averages which subdivide exactly}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:latticeblocking}{A common topology for the mesh and its limits}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:twolaws}{Accuracy at every outcome}.
\end{chapterguide}

\paragraph{Two changes of size.}
From here on a \emph{conformal law} is a member of $\mathcal K$
satisfying Hypothesis~C (Definition~\ref{conj:C}), including
$1/2<\Delta<3/4$. We follow the lattice through the radii $K^n$.
For consecutive radii we need only the linear identity for
subdivision of a spin average. For a larger change by $B=K^l$
we will construct two analytic maps. Let $Q$ be the spin law
at the fine size, $Q_B=S_B Q$ at the coarse size, and $\pi_Q$
the law of a noisy observation in every cell. Write $s=f(Q)$
for the log density of the reading at zero given the others.
For any local test $h$ the two maps satisfy
\[
 \begin{array}{rcll}
        s &\longmapsto& T(s)=f(Q_B)
                 &\quad\text{change of the conditional law},\\
        h &\longmapsto& U_s h,\qquad \pi_Q h=\pi_{Q_B}(U_s h)
                 &\quad\text{transfer of a test}.
 \end{array}
\]
These are \eqref{eq:analyticstep} and \eqref{eq:abtestlaw}.
At a conformal law $P$, $U_{f(P)}$ has the spectrum of radial
transfer on its nonzero spectral subspaces. The derivative
$DT(f(P))$ also counts the $B^3$ possible locations of a
perturbation. This difference will single out energy three
in Theorem~\ref{thm:gridresponse}.

\section{Averages which subdivide exactly}
\label{sec:finitecomparison}

We need exact subdivision and the face clearance of \chap{blocks}.
Use axis-parallel cubes and take $0<\delta<1/4$ small enough
for Lemma~\ref{lem:abtree} with the rounding allowance below.

Divide each axis of the unit cube into $K=8$ equal intervals
and keep the $J=4$ central ones. Give each of the $4^3$ retained
cubes equal mass and repeat inside each. Equivalently, choose all
the base-eight digits of the three coordinates independently and
uniformly in $\{2,3,4,5\}$. The resulting probability $\omega$ is
supported in $[2/7,5/7]^3$, strictly inside the open block. Its
exponent is
\begin{equation}\label{eq:principalchoice}
              d=3\log_K J=2>p_++1/4 .
\end{equation}
Thus there is room for the extra singularity in \eqref{eq:nearest}.
For a cube $D$ use the affine copy $\omega_D$.
Call these the principal measures, and call sides $K^j$,
$j\in\Z$, principal. We take the aligned grids with vertices
in $K^j\Z^3$, using translations when needed.
A ball of relative radius $u\le1$ has mass at
most $C u^d$, by counting cubes at the last
step with side at least $u$. For a law $P$ write
\[
  \ell_P(a)=\|\Phi(\omega_D)\|_{L^2(P)},\qquad
  X_D^P=\Phi(\omega_D)/\ell_P(a),\qquad a=\text{side of }D.
\]
Here $P\in\mathcal K$, so translation invariance makes $\ell_P$
independent of the placement. Use smooth approximation to define
the variables. The bound on balls and the upper singularity
power $p_+<3/2$ give uniform integrability at the
diagonal for the variance integral in local units.
Convolving the measure with a positive smooth bump
of shrinking support preserves the ball bound with
a fixed constant. The variance thus converges also
on differences by taking the cross integral.
Wick domination gives uniform exponential moments
and passage in every finite probability norm.
For all $P$,
\begin{equation}
    \ell_P(a)\asymp\sqrt{k_P(a)},\qquad
    \E_P\exp(c|X_D^P|^2)\le C .
 \label{eq:cantorspin}
\end{equation}
Use two fixed separated subcubes of positive mass
for the lower bound. These observations and
separated point convergence also give continuity
of every fixed joint distribution of the $X_D^P$
in $P$. Supports of different averages may overlap
in this argument. We can recover ordinary smooth
smears of the spin as limits of Riemann sums of
these averages before division by $\ell_P(a)$.
Indeed sums with weights bounded by a constant
times the volumes of the cells on a fixed compact
set have the same uniform ball bound at absolute
radii at most one. Below one cell size use the
bound in that cell and its neighbours, and above
it count cells. The same two-measure argument
gives convergence in second mean whenever the
sum measures converge weakly to the desired test
times Lebesgue measure.

\section{A common topology for the mesh and its limits}
\label{sec:latticeblocking}
For an integer $r\ge1$ use the piecewise constant
field
\[
     \Phi^{[r]}(x)=\widehat b_r\sigma_{\lfloor r x\rfloor},
   \qquad
     \widehat b_r^{-1}=\left\|\int h(x)
                   \sigma_{\lfloor r x\rfloor}\dd x\right\|_2 .
\]
Write $\mathsf L^{[r]}$ for its law. Use half-open cells.
Replacing a Schwartz test on each mesh cube by its value at the
lower corner costs $O(1/r)$ in any fixed polynomially weighted
supremum norm. The test bound of Lemma~\ref{lem:contacts},
first for $h$ and then for each test, gives $\widehat b_r/b_r\to1$
in the notation of \eqref{eq:field} and the same limits along the
same subsequences. The integral normalization makes changes of
scale exact. In particular, with $S_B$ as in
\sect{sec:statement},
\begin{equation}\label{eq:latticeblocking}
                   S_B \mathsf L^{[r]}=\mathsf L^{[Br]}
\end{equation}
for every positive integer $B$.
Unit cell shifts act by lattice translations.
Use weak convergence of these laws, with the uniform test bounds
of Lemma~\ref{lem:contacts}. This is a compact metrizable space
when we take all $\mathsf L^{[r]}$, $r\in\Z_{\ge1}$, and their limits
$\mathcal K$. For example take the joint laws on finite subsets of
a countable dense collection of real Schwartz tests. Tightness and
moment determinacy identify their limits. At $r=K^n$ write
$Y_n=\mathsf L^{[K^n]}$. If $Y_{n_i}\to Q$ with $n_i\to\infty$, then
$Y_{n_i+j}\to S_{K^j}Q$ for every fixed integer $j$.

For each fixed separated even list $X$, the ratio
$M_X(Q)=F_Q(X)k_Q(1)^{-|X|/2}$ of \sect{sec:meshtrace} is
continuous on $\mathcal K$. If $Q_i\to Q$, take integer
$r_i\ge i$ so that $\mathsf L^{[r_i]}$ lies within $1/i$ of $Q_i$
and $m_X(r_i)$ within $1/i$ of $M_X(Q_i)$. This is possible
by rounding a sequence giving $Q_i$ and by separated point
convergence in \sect{sec:analyticlists}. The selected laws
converge to $Q$, so $m_X(r_i)\to M_X(Q)$.

These ratios also separate the laws in $\mathcal K$. There is
no diagonal mass by \eqref{eq:contact}. Integrating the pair ratio
against $h\otimes h$ recovers $1/k_Q(1)$ since $\Phi(h)$ has
variance one. The remaining moments follow by spin reversal
and integration, and determine the law by Lemma~\ref{lem:contacts}.

Use the same principal measures $\omega_D$ and
take $\Phi^{[r]}(\omega_D)$ by direct integration.
For $\ell_{\mathsf L^{[r]}}(s)$ take the cube with lower
corner zero. This also gives the norm at integer translates.
Write $\mathcal I_B$ for the $B^2$ unit cells retained in
$[0,B]^3$, $B=K^l$. In both descriptions, for every integer
translate $D$ of that cube,
\begin{equation}\label{eq:exactsubdivision}
    \Phi(\omega_D)=B^{-2}\sum_{i\in\mathcal I_B}
                         \Phi(\omega_{D_i}),
\end{equation}
where $D_i$ are the correspondingly translated unit cells.
Indeed the measures satisfy this identity. It holds also for
the mesh field by integrating the spin on each mesh cube against
its mass. For a subcell at fixed depth $j\le l$ the same formula
uses $(B/K^j)^2$ unit cells and their reciprocal weight.

For any fixed principal cell side $s$ and
placement, the averages converge jointly with
the field on every subsequence converging to
a bulk law. The exponential bounds of
\eqref{eq:cantorspin} apply, and for $s\ge1$
the ratio $\ell_{\mathsf L^{[r]}}(s)/\ell_{\mathsf L^{[r]}}(1)$
is between $c s^{-p_+/2}$ and $C s^{-p_-/2}$.
In fact for separations $z$ of size at most
$s$ the lattice pair in the scaled coordinates
is at most
\[
         C (A_{rs}/A_r)
              \left(\frac{s}{|z|+1/r}\right)^{p_+}.
\]
Use the shell comparisons of the lattice
pair, including the bounded distances in lattice
units. At distances comparable to $s$ the pair
is comparable to $A_{rs}/A_r$ when $rs$ is
sufficiently large. The ball bound for $\omega_D$
thus makes the diagonal cost at most
$C (A_{rs}/A_r)\eta^{d-p_+}$ for relative
distances less than $\eta\le1$, uniformly
including the mesh. The same argument works
for cross terms with a positive smoothing of
the measure. The proof after
\eqref{eq:cantorspin} gives the convergence
and exponential estimates by Wick domination.
We use $s$ smaller than one only at the fixed
finitely many relative depths in a unit cell.
All assertions for those cells apply on taking
$r$ sufficiently large.
\subsection{Conditional estimates uniform in the mesh}

Observe the spins of every mesh cube meeting the open set.
For $1/r\ll\delta$, \sect{sec:patchrule} applies uniformly
in the number of cells.

First, \eqref{eq:logsmall} follows on the lattice from
\eqref{eq:conditionalodds} and \eqref{eq:patchpowers} with arbitrary
pins. Use the same finite subdivision for bounded ratios as in
Lemma~\ref{lem:logdep}. Infinite pinned regions follow by exhaustion.
Second, cells meeting a full collar separate by the nearest-neighbour
property. At a wall of radius $4.5$ or $7.5$, the mesh sites whose
closed cubes touch the wall also separate. We can choose a wall a
fixed distance from the possible missing cell. Enlarge the strips
in \sect{sec:patchrule} by $2/r$ on both sides. For $1/r\ll\delta$
these still need only $O(1/\delta)$ patches of diameter $O(\delta)$,
with clearance of order one from the tested regions. All wall sites
outside those patches are pinned. Thus the two-increment argument
of \eqref{eq:thinstrips} gives \eqref{eq:abdelta} with
$\xi=C\delta^{p-1}$ for a common constant. The enlarged cells
meeting a local restriction still have their labels in the declared
cube of radius $16$. With this $C$ in the choice of margin, both
\eqref{eq:abtreeweight} and \eqref{eq:meshwall} follow unchanged.
The same reasoning applies to the smaller collar separating a block
in \eqref{eq:cellchange}, whose fixed clearance is of order $\delta$.

\section{Accuracy at every outcome}
\label{sec:twolaws}

Take the block $A$ of a unit cell with margin $\delta$.
Use the cost \eqref{eq:cellprecision} with the full exterior
of the concentric cube of radius $1/2-3\delta/4$.

\begin{lemma}[A channel on principal averages]\label{lem:everyreading}
Fix $\varepsilon>0$ and $P\in\mathcal K$. On a neighbourhood
of $(P,1)$ use signals
\begin{equation}\label{eq:subinput}
                  u\Phi(\omega_D)/\ell_Q(1)
\end{equation}
at $(Q,u)$, on finitely many principal subcells $D$ strictly
inside $A$. A fixed finite channel of trigonometric polynomials
in these signals, with a common positive lower bound, gives
\begin{equation}\label{eq:everyreading}
         e_i^{\mathrm{ext}}(y)\le\varepsilon
                                       \qquad\text{for every } y .
\end{equation}
The neighbourhood includes the sufficiently fine step laws
there. Cube symmetries and spin reversal act on outcomes by
permutations.
\end{lemma}

\begin{proof}
Choose at $(P,1)$ the experiment of Lemma~\ref{lem:uniformdata}
with cost at most $\varepsilon/4$. In each smooth smear use
the Riemann sums after \eqref{eq:cantorspin}, multiplying the
linear combination of \eqref{eq:subinput} by the fixed number
$\ell_P(1)$. The supports have clearance to the faces, so
fine enough subcells lie strictly inside $A$. Use the same
subdivision for the whole symmetry orbit. The new likelihoods
converge in first mean at $P$, with the same positive lower
bound. Thus the single-block posteriors converge in total
variation at every label. Since the distance is bounded by
two, one finite subdivision gives cost at most $\varepsilon/2$.

Keep this channel fixed. Apply the stability argument of
\eqref{eq:readmetric}. The uniform diagonal estimate of
\sect{sec:latticeblocking} gives joint convergence of
the signals with the smooth cylinder tests as $(Q,u)\to(P,1)$,
including the step laws. For the latter, the two lattice
regions used in the density are between concentric cubes
or exteriors with the same limiting radii. Their squared
kernel norms are bracketed by projection. Thus the error
against a fixed cylinder sum converges by
Theorem~\ref{thm:kernellimit}, also for a centre rounded by
one mesh step. This proves \eqref{eq:everyreading}.
\end{proof}

Thus for small $\varepsilon$, \eqref{eq:readodds} holds at every
prescription, also on fine meshes, since this exterior contains
the collar used there.

%% file: 38-cells.tex
\chapter{Connected expansions on an observation grid}\label{ch:cells}
\begin{chapterguide}
Start with the patch expansion of Lemma~\ref{lem:abtree}. Use
it for hidden blocks here and for cells including the gaps in
\chap{analytic}. In both cases we pay for every cell in each
connected support. Proposition~\ref{prop:abobs} gives the estimate
after measurement.
\par\smallskip
\road{sec:abtrees}{Hidden conditional densities}\enspace\textcolor{ruleline}{/}\enspace
\road{eq:abdlrfinite}{Density ratios}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:abgas}{Logarithms after the readings}.
\end{chapterguide}

\section{Hidden conditional densities}
\label{sec:abtrees}

For a term on every cell of a cube of radius $r$ a fixed
cost per cell can grow as $e^{Cr^3}$. This is why we kept
the weight on the whole support in \eqref{eq:abtreeweight}. Tile space by
$i+[0,1]^3$, $i\in\Z^3$. As in \sect{sec:meshwall}, let
$X_i$ be the field on the open block $A_i$ with margin $\delta$
and let $\mu_i$ be its law. Use either a limiting spin law or
a sufficiently fine mesh as in \sect{sec:latticeblocking}.
Throughout the chapter a declared support $S$ consists of
finitely many cells connected by nearest-neighbour edges.
Its weight $e^{a|S|}$ counts even the cells added to connect it.

We use Lemma~\ref{lem:abtree} at the lower corner of a cell in
two ways.
\begin{enumerate}
\item Take $D=A_i$ with the other blocks pinned. The expansion
will give the interaction below.
\item Pin all the $X_i$ and use as $D$ the whole cell with a
small open enlargement covering its faces, or the corresponding
mesh spins. This includes the gaps needed in \eqref{eq:abmarkbound}.
For a finite list of cells reveal them in order, adding earlier
ones to the pins. Choose the tree shapes independently with
the probabilities in Lemma~\ref{lem:abtree}, then compose the
corresponding probability laws in that order. This is valid
by the same absolute continuity for every prefix of draws.
The declared cubes include the labels of earlier cells whose
enlargement meets a local restriction. Disjoint groups of
supports therefore use no sampled variables of one another.
Omitting the other group leaves the same local versions, so
the integrations separate for a product test.
\end{enumerate}

For the first choice write $O$ for the pins $X_{k\ne i}$.
Put
\[
        h_i=\log\frac{d K_{A_i}(O)}{d\mu_i}.
\]
For clarity, all supremum bounds on finite functions of
hidden coordinates are essential suprema with respect
to the product of their individual laws. Every finite
joint law is equivalent to this measure, by revealing
the blocks one by one and using the fixed clearance
between them. The same argument applied conditionally
to any finite group given every other block gives
a density bounded above and below by constants
depending on the number of blocks. This follows
first for finitely many conditions, then by martingale
convergence. In particular almost sure identities for
the hidden variables remain valid after replacing
any fixed finite number by variables with product
law.

\begin{proposition}\label{prop:abprior}
There is a translation-covariant expansion
\begin{equation}\label{eq:abh}
        h_i=\sum_{S\ni i} h_{i,S}(X_S),\qquad
           \sum_{S\ni i} e^{a|S|}\|h_{i,S}\|_\infty\le C,
\end{equation}
over connected \(S\), with \(C\) allowed to depend
on the fixed margin. There are also functions
\(\phi_i=\sum_{S\ni i}\phi_{i,S}(X_S)\) with the
same bounds, up to constants, such that the
conditional law in a finite set \(D\) given its
exterior has density relative to
\(\bigotimes_{i\in D}\mu_i\) proportional to
\begin{equation}\label{eq:abdlr}
           \exp\sum_{i,S:\,S\cap D\ne\varnothing}\phi_{i,S}.
\end{equation}
Let \(d_i\) be the distance between hidden observations
on \(A_i\) defined by the first norm of the difference
of their densities on the enclosing collar in \eqref{eq:celldistance}.
One may use the full exterior at this same clearance
to increase it. Changing one variable \(x_j\) to \(x'_j\)
in the \emph{sum} \(\phi_i\) costs at most
\(C d_j(x_j,x'_j)\) for almost every such comparison.
The same bound holds on projecting the sum to finitely
many coordinates by independent reference integration,
in the sense detailed below.
\end{proposition}

\begin{proof}
Use $D=A_i$ in Lemma~\ref{lem:abtree}. Write
$k_\bullet=\dd K_\bullet/\dd\mu_i$, bounded above and below
by positive constants by the clearance estimate. Then
\begin{equation}\label{eq:leaflog}
 h_i=\log k_\bullet+\log(1+z_i),\qquad
 z_i=\sum_{\tau\ne\bullet}\frac{\dd K_\tau}{\dd K_\bullet}.
\end{equation}
Each derivative depends only on $S(\tau)$ and is bounded by
$\xi^{q(\tau)}$. For instance take the ratios on successive
finite generating partitions of the root variable and pass
to the martingale limit. The joint law on the support is
equivalent to product measure, giving the essential bound
there. By \eqref{eq:abtreeweight}, removing the one-vertex
term leaves weighted sum of norms at most $1/(4M)$.
Products correspond to unions of supports connected through
$i$, with weight at most the product of weights. Hence the
power series for $\log(1+z_i)$ converges absolutely in this
norm and gives \eqref{eq:abh}.

\paragraph{From one-site conditionals to a density.}
Use \eqref{eq:siteallocation} with the block marginals $\mu_j$.
Put
\begin{equation}\label{eq:abphi}
   \phi_{i,S}=\mathcal B_i^S h_{i,S},\qquad \phi_i=\sum_{S\ni i}\phi_{i,S}.
\end{equation}
The declared support is unchanged and the norm costs a factor at most two.
In a finite cube $\Lambda$ let $L_\Lambda$ be the log density
given the exterior, relative to the product of the marginals.
For $i\in\Lambda$, $L_\Lambda-h_i$ is independent of coordinate
$i$ by the one-site conditional density formula. Thus
\begin{equation}\label{eq:abdlrfinite}
 L_\Lambda-E_\Lambda L_\Lambda
   =\sum_{i\in\Lambda}\mathcal B_i^\Lambda h_i
   =\sum_{i\in\Lambda,\,S\ni i}
                       \mathcal B_i^{\Lambda\cap S} h_{i,S}.
\end{equation}
Here $E_\Lambda$ averages only the interior. The first equality
uses \eqref{eq:blockdifference}, the second its restriction rule.

Compare two assignments differing only on a fixed $D\subset\Lambda$.
Terms missing $D$ cancel. For $S\subset\Lambda$ the summand is
exactly $\phi_{i,S}$. The absolute sum of the majorants is finite since
\[
 \sum_{i,S:\,S\cap D\ne\varnothing}\|h_{i,S}\|_\infty
       \le |D|\sum_{S\ni0}|S|\,\|h_{0,S}\|_\infty ,
\]
by counting translates. Hence all terms reaching outside
$\Lambda$ cost $o(1)$ as the cubes grow. This gives the ratios
on $D$, hence \eqref{eq:abdlr} by normalization. All replacements
before the limit involve only finitely many variables.

\paragraph{Changing one hidden observation.}
Let $\pi^F$ retain a finite set $F$ and integrate the other
variables independently against their marginals in each term.
For $J=L_m(i)$, \eqref{eq:abh} gives
$\|\pi^J h_i-h_i\|_\infty\le Ce^{-am}$ in the true law. Indeed
every changed term reaches outside $J$. On exhausting the
grid, the bounded densities $\exp h_i(J)$ converge by the
martingale theorem, with $x_i$ sampled independently from
$\mu_i$. The positive lower bound permits taking logs. Hence
\eqref{eq:cellprior} gives $\|h_i(J)-h_i\|_\infty\le Ce^{-cm}$.
Thus $\|\pi^J h_i-h_i(J)\|_\infty\le Ce^{-cm}$ also in finite
product measure by equivalence.

Now \eqref{eq:cellchange} bounds the change of $h_i(J)$ at $j$
by $C d_j(x_j,x'_j)$, applied to both log densities. On the
lattice use the rounded collar of \sect{sec:latticeblocking}.
For fixed $F\subset J$ containing $j$, apply $\pi^F$ and let
$m\to\infty$. This gives the change bound for $\pi^F h_i$.
By commutation and restriction,
$\pi^F\phi_i=\mathcal B_i^F\pi^F h_i$ if $i\in F$, and is zero
otherwise. Each reference average preserves the change bound,
so the difference costs at most a factor two. This proves the
claim for $\pi^F\phi_i$. Exhaustion using the same exponential
tail gives it for $\phi_i$.
\end{proof}

Write $\pi_L$ for this projection onto the cube of radius $L$
about the root $i$ of each term. Separate $\phi_i$ into
$\pi_L\phi_i$ and a residual series on its original connected sets.
For every \(0<a'<a\),
\begin{equation}\label{eq:abresidual}
 \sum_{i,S:\,0\in S}e^{a'|S|}
       \| \phi_{i,S}-\pi_L\phi_{i,S}\|_\infty
                  \ \longrightarrow\ 0
\end{equation}
uniformly in all our laws as \(L\to\infty\).
Indeed each nonzero summand has \(|S|\ge L\),
and the additional \(|S|\) for changing the root
is absorbed at any smaller exponent. The small
size in \eqref{eq:abresidual} is useful even though
the one term \(\pi_L\phi_i\) need not be small.

\section{Logarithms after the readings}
\label{sec:abgas}

We need an estimate in which the number of coordinates
in a local term continues to be charged after recording
noisy measurements of each block. The proof uses an
absolutely convergent expansion for a gas of finite
connected sets. We include the estimates needed for
arbitrary additional terms, since some of them later
involve measurements at two sizes.

\subsection{An elementary connected expansion}

Use a finite or countable list of labels \(e\), each
with a nonempty finite connected support \(S_e\).
For finite subfamilies \(J\) of distinct labels let
\(W(J)\) be a complex number, or a function of data
on their supports. The empty weight is one. Require
that it factor between connected components for
intersection of the supports. Suppose
\[
     |W(J)|\le\prod_{e\in J}c_e,\quad c_e\ge0,\qquad
     \sup_i\sum_{e:\,i\in S_e}c_e e^{6b|S_e|}\le b,
                        \qquad 0<b<1 .                \tag{C}\label{eq:labelsmall}
\]
Use supremum norms for functions. The zero weight
is allowed for a forbidden family, provided the
factorization holds.

\begin{lemma}[Removing one site]\label{lem:abgas}
For a finite list set
\[
        Z(z)=\sum_J W(J)\prod_{e\in J} z_e,\qquad
        \log Z(z)=\sum_{m\ne0} L_m z^m
\]
with one variable per label and log branch zero at the origin.
The logarithm converges absolutely on $|z_e|\le1$ and $Z$ is
nonzero there. A coefficient uses only labels with $m_e>0$,
whose intersection graph must be connected for it to be nonzero.
Writing $S(m)=\bigcup_{m_e>0}S_e$, we have
\begin{equation}\label{eq:logsite}
        \sup_i\sum_{m:\,i\in S(m)}\|L_m\|_\infty
                       e^{4b\sum_e m_e|S_e|}\le b .
\end{equation}
The norm can include a supremum over parameters with common
majorants in \eqref{eq:labelsmall}. On countable lists the same series gives local
differences of logarithms for changes confined to labels meeting
a fixed finite set.
\end{lemma}

\begin{proof}
Work first with formal series. Set all variables absent from
a monomial to zero. If the remaining labels split into two
nonintersecting groups, $Z$ factors and its logarithm adds,
so a mixed coefficient vanishes.

\paragraph{Removing a label.}
Write $d_e=c_e e^{5b|S_e|}$. In a finite list $J_0$ let $T_e$
be the sum of $\prod_{f\in U} d_f$ over connected families
$U\subset J_0$ containing $e$. We claim $T_e\le d_e e^{b|S_e|}$.
Remove $e$. Each remaining component contains a label $f$
meeting $S_e$. Choose one such $f$ per component. Dropping
disjointness and using the sums $T'_f$ on $J_0\setminus\{e\}$ gives
\[
      T_e\le d_e\prod_{f:\,S_f\cap S_e\ne\varnothing,\ f\ne e}
                    (1+T'_f)\le d_e e^{b|S_e|}.
\]
The last step is induction on the list size and \eqref{eq:labelsmall}. Thus
the sum over connected $U$ with $i\in S_U=\bigcup_{e\in U}S_e$
is at most $b$ by summing over a label at $i$.

\paragraph{Removing a site.}
Let $Z_D$ use just the labels with $S_e\subset D$ and put
$H_{D,i}=\log Z_D-\log Z_{D\setminus\{i\}}$. This difference
keeps exactly the terms meeting $i$. Give series the sum norm
on the left of \eqref{eq:logsite} without the restriction at $i$,
including the constant. The weight is multiplicative, so the norm
is submultiplicative. We show $\|H_{D,i}\|\le b$ by induction on
$|D|$. In any family touching $i$ there is a unique connected
component $U$ touching it. Factoring off this component gives
\[
 e^{H_{D,i}}=1+
   \sum_{U:\,i\in S_U\subset D}
       W(U)\left(\prod_{e\in U}z_e\right)
                 \frac{Z_{D\setminus S_U}}{Z_{D\setminus\{i\}}} ,
\]
where $U$ runs over connected families. The last ratio costs
at most $e^{b(|S_U|-1)}$ by removing the other sites of $S_U$
in turn and exponentiating the negatives of the smaller differences.
The sum after one therefore has norm at most
\[
 e^{-b}\sum_{U:\,i\in S_U\subset D}\prod_{e\in U}d_e
                        \le b e^{-b}\le 1-e^{-b}.
\]
The log series gives the induction bound. This proves
\eqref{eq:logsite}. Absolute convergence permits exponentiation
on the closed polydisk, giving $Z$ there. Every coefficient
stabilizes once the list contains its labels. Thus the same bound
holds on a countable list by increasing finite sums. In a local
difference the other terms cancel, giving the stated exhaustion.
\end{proof}

\subsection{Local norms}

For a compact metric space \(\mathcal Y\) of readings
at each cell and \(\gamma>0\), use the complex
space \(\mathcal B_\gamma\) of functions on the
product with norm
\begin{equation}\label{eq:abnorm}
 \|f\|_\gamma^{\rm conn}
    =\inf\left\{\sum_{S\ni0}e^{\gamma|S|}\|f_S\|_\infty:
                         f=\sum_{S\ni0} f_S \right\}.
\end{equation}
Here $f_S$ is continuous on the entries in the finite connected
set $S$. The space is complete as the quotient of a weighted
direct sum by the closed kernel of summation in uniform norm.
Multiplication has norm at most one by union at the root. So
does averaging one entry against a probability. We need two
consequences.
\begin{enumerate}
\item Freeze outside the cube of radius $l$ at a reference
reading. For $\gamma'>\gamma$ this changes $f$ in $\mathcal B_\gamma$
by at most $2e^{-(\gamma'-\gamma)l}\|f\|_{\gamma'}^{\rm conn}$
by connectedness. On the frozen cube uniform convergence suffices
since one can charge the whole cube. Thus a family bounded in
$\mathcal B_{\gamma'}$ is relatively compact in $\mathcal B_\gamma$
if so in uniform norm, or if equicontinuous on each frozen cube.

We can also interpolate every remaining coordinate by a finite
continuous partition of unity of mesh $1/l$, evaluating at a point
of each set. The resulting finite-rank map $\mathcal J_l$ contracts
each component in supremum norm without enlarging its support.
Convergence on cylinders, density and finite nets give
\begin{equation}\label{eq:gridapprox}
 \mathcal J_l f\to f\quad\text{in }\mathcal B_\gamma
                 \quad\text{uniformly on compact sets}.
\end{equation}
\item For real $f$ bounded by $C$ in $\mathcal B_{\gamma'}$ and
any fixed probability $\nu_0$ on the entry at zero,
$f-\log\int e^f\,d\nu_0$ is bounded in $\mathcal B_{\gamma''}$
for some $\gamma''>0$ depending only on $C,\gamma'$.
Indeed freeze as above, writing $f=f_l+g$, with $g$ arbitrarily
small in $\mathcal B_{\gamma'/2}$ for large $l$. The log integral
of $e^{f_l}$ costs at most $C$ in supremum norm on the cube.
Average $e^g-1$ against the probability proportional to
$e^{f_l}\nu_0$. This costs at most a factor $e^{\gamma''(2l+1)^3}$
in $\mathcal B_{\gamma''}$ since it suffices to adjoin the cube
to each support. Take $l$ large and then $0<\gamma''<\gamma'/2$
small for a bound below $1/2$. Use the log series for one plus
this average. This also gives analyticity near each real $f$ and
preserves relative compactness after decreasing the exponent.
One may absorb a one-site marginal density at zero in $\nu_0$
before normalization.
\end{enumerate}

\subsection{The hidden conditional law with accurate observations}

Give each cell an outcome \(w_i\) with strictly
positive likelihood \(F_i(w_i,X_i)\) relative
to a fixed reference measure, independently
given the field. For a prescribed \(w_i\) put
\[
  m_i(w_i)=\int F_i(w_i,x)\,d\mu_i(x),\qquad
  d\nu_i^{w_i}(x)=m_i(w_i)^{-1}F_i(w_i,x)\,d\mu_i(x).
\]
The reference can include counting measure.
For now require continuity of the likelihood
in first mean at fixed law, and upper and positive
lower bounds on the \(m_i\) for the chosen
channels. For independent \(x,x'\) of law \(\nu_i^{w_i}\)
we impose the same accuracy as in \eqref{eq:everyreading},
now for the collar distance,
\begin{equation}\label{eq:abprecision}
             \mathbb E\, d_i(x,x')\le\varepsilon
                                   \qquad\text{for every }w_i .
\end{equation}
We choose \(\varepsilon\) using only the spatial estimates.

In a finite set \(D\), given its exterior
hidden variables, use the interaction
\eqref{eq:abdlr} and multiply by the likelihoods
in \(D\). Use the independent \(\nu_i^{w_i}\)
in \(D\) as the product reference. As in
\eqref{eq:abresidual} split the potentials at
radius \(L\). For the main local term use also
\[
 \begin{split}
   c_i&=\mathbb E_{\rm prod}\,\pi_L\phi_i,\qquad
   f_i=\exp(\pi_L\phi_i-c_i)-1,\\
   f_{i,S}&=\exp(\phi_{i,S}-\pi_L\phi_{i,S})-1 .
 \end{split}
\]
Unintegrated exterior variables in these formulas
are fixed at the prescribed values. The declared
support of \(f_i\) and \(c_i\) is the cube of
radius \(L\) about \(i\). More precisely at the
boundary include each main term if its cube
meets \(D\), and every residual term if its
declared \(S\) meets \(D\). This changes the
exponent in \eqref{eq:abdlr} only by an exterior
constant, which cancels in all ratios. For a
residual term its projected part may be charged
to \(S\), as that projection only deletes variables.

Choose \(b>0\) small compared to the exponent
in \eqref{eq:abresidual}, and keep some room
in \eqref{eq:labelsmall}, say a bound \(b/8\) for each of the two
classes of labels. This can be done as follows.
For the residuals use their supremum bounds
and choose \(L\) large, since \(|e^v-1|\le
|v|e^{|v|}\) and \eqref{eq:abresidual} holds.
For the main terms, compare \(\pi_L\phi_i\) with its value
on an independent draw in \(D\), keeping the exterior fixed.
Changing one coordinate at a time in Proposition~\ref{prop:abprior}
and using \eqref{eq:abprecision} gives
\[
   \mathbb E_{\rm prod}|f_i|
     \le C \mathbb E_{\rm prod}|\pi_L\phi_i-c_i|
     \le C_L\varepsilon,\qquad \|f_i\|_\infty\le C .
\]
The first inequality uses the uniform bound on the potential.
These estimates hold for almost every exterior by equivalence
to product on finite sets, also after tilting. Colour the centres
by residues
modulo \(2L+1\) in the three coordinates,
with \(q_L=(2L+1)^3\) colours. The terms of
each colour use disjoint variables. Hence
for any subcollection \(J\) of main labels
\begin{equation}\label{eq:abgood}
  \left(\mathbb E_{\rm prod}\prod_{i\in J}|f_i|^2\right)^{1/2}
       \le\prod_{i\in J}\|f_i\|_{2q_L}
       \le (C_L\varepsilon^{1/(2q_L)})^{|J|}.
\end{equation}
Thus \(\rho=C_L\varepsilon^{1/(2q_L)}\) can be made as small as
desired by choosing the accuracy after \(L\). Take
\(q_L e^{6b q_L}\rho\le b/8\). The second norm
in \eqref{eq:abgood} leaves room for additional
insertions. All thresholds were chosen before
the actual channels. They are independent of
the number of outcomes.

Expand the product of \(1+f\) in the integral.
Use the expectation of each product for the
weight \(W(J)\). The product reference gives
factorization for disjoint supports. The bounds
just proved give \eqref{eq:labelsmall}, including an absolutely
summable estimate when the set \(D\) is finite
but infinitely many residual terms meet it.
Thus Lemma~\ref{lem:abgas} applies. The same
calculation allows varying the channels from
site to site, provided they meet the same accuracy
condition.

\begin{proposition}\label{prop:abobs}
The conditional log density of a
reading at zero given all the others, with its
one-site marginal log density subtracted, belongs
to \(\mathcal B_{\gamma_0}\) for a fixed \(\gamma_0>0\),
with a uniform bound. It is the limit of the log
density given the readings in expanding cubes.
For the log ratios at zero the error from distance
\(l\) onwards is \(O(e^{-c l})\) uniformly in
the outcomes. The same convergence of ratios holds
with arbitrary additional exterior observations
that are conditionally independent of the interior
blocks given the exterior \(X\). Prescribing the
readings on the entire grid also determines a
unique limiting posterior on each finite set of
the \(X_i\), independent of exterior assignments
in the essential sense above.
\end{proposition}

\begin{proof}
Compare two prescriptions differing only at zero.
Condition first on the hidden blocks outside a
finite cube. The log ratio is the change in the
log of \(m_0\), the sum of changes of the \(c_i\)
whose cubes contain zero, and the change of the
connected expansion of the logarithm. Every
nonzero change in that expansion has a declared
support containing zero. Terms other than the
first thus have uniform connected sum bound with
exponent \(2b\). Their dependence on the readings
is continuous by the first mean continuity of the
likelihoods and boundedness of the hidden
interactions.
All terms with support strictly inside the cube
have their infinite-grid values. Those reaching
the boundary have exponentially small sum by
the count of cells on a connecting path. This
statement applies also to the finitely many
\(c_i\) by enlarging the constant for small
cubes. The limiting ratio is therefore independent
of the exterior assignments. Integrate out the
exterior with the same positive weights in the
two experiments. Bounds on each ratio pass to
the ratio of the integrals. Using a reference
outcome at zero and normalizing with its true
single-site probability measure gives the
assertion about the log density by the second
observation following \eqref{eq:abnorm}.

To see the posterior assertion insert
\(1+\lambda H\) for a bounded local function
\(H\) of the hidden blocks, declaring one finite
connected support containing its arguments. For
\(|\lambda|\) sufficiently small this is one
extra label in \eqref{eq:labelsmall}, uniformly on the unit ball
of bounded functions with this support. The
coefficient of \(\lambda\) in the log integral
is the posterior expectation. The same argument
and the Cauchy estimate show convergence in
total variation on every fixed set of blocks.
The limits are consistent by exhaustion. On any fixed set $D'$
each finite-volume posterior has density at most
$e^{C|D'|}$ against the product of the one-site posteriors
$\nu_i^{w_i}$ there. Indeed condition on all the other hidden
variables and bound the oscillation in \eqref{eq:abdlr} by
summing the terms meeting $D'$. This bound passes to the limit.

The limiting law has the stated conditional probabilities.
In the conditional expectation on $D'$ truncate the exponent
in \eqref{eq:abdlr} to supports in a large cube. The omitted
oscillation tends to zero uniformly in essential supremum by
\eqref{eq:abh} and \eqref{eq:abphi}. This changes the normalized
kernel by $o(1)$ in variation. Test against an exterior cylinder
and use finite-set total variation convergence before removing
the truncation. Conversely, in any law with these conditionals
and finite-set absolute continuity the same bounds apply almost
surely. The estimate for $H$ is uniform in the exterior, hence
averaging and exhausting give uniqueness.
\end{proof}

In any such product integral a further factor dominated by
$\prod_{i\in T}H_i(X_i)$ costs at most
$\prod_{i\in T}\|H_i\|_{L^2(\nu_i^{w_i})}$. Indeed apply
Cauchy--Schwarz and independence, retaining the previous
majorants by \eqref{eq:abgood}. Truncation uses the last
density bound. This allows one square-integrable factor per
affected cell.

%% file: 39-analytic.tex
\chapter{An analytic change of scale}\label{ch:analytic}
\begin{chapterguide}
Fix one conformal law. Theorem~\ref{thm:aboperator} makes a change of
scale $B=K^l$ analytic in the conditional log density. Check the complex
inverse \eqref{eq:abinverse}, the removal of the exterior in
Lemma~\ref{lem:removeoutside} and the single factor per marked
cell in \eqref{eq:abmarkbound}. The bound \eqref{eq:clusterbudget}
gives the local derivatives. One sign \eqref{eq:unitsign} fixes
the unit on the ball of radius $c B^{-3}$ in \eqref{eq:chartbound}.
Proposition~\ref{prop:auobspec} identifies the spectrum on
tests. Theorem~\ref{thm:abfixed} then recovers spin moments.
\par\smallskip
\road{sec:abheat}{An observation that can be integrated at either size}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:aboperator}{An analytic change of scale on the critical lattice}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:abobservables}{Transferring tests of the observations}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:gridspectrum}{The spectrum on the observation space}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:abequations}{Recovering spin moments}.
\end{chapterguide}

\section{An observation that can be integrated at either size}
\label{sec:abheat}

Fix a conformal limit $P$. The two experiments of
\chap{selection} have to agree exactly on the lattice. We
construct a function of the fine readings whose conditional
mean given the spins is a prescribed coarse likelihood. For
the finite label alone this function must be positive on all
fine data. For a joint reading an integrable majorant will
suffice. The distinction enters in Lemma~\ref{lem:removeoutside}.

\paragraph{Order of choices.}
Keep the margin $\delta$ and the subdivision $K,J$ fixed.
Choose the accuracy in \eqref{eq:abprecision} by
\eqref{eq:abgood} and Theorem~\ref{thm:readingswap}, then
the finite channel below. This channel fixes the spin unit.
Choose the exponent $\gamma$ in \eqref{eq:abnorm} before
the large step $B=K^l$. After that choice
we restrict to a neighbourhood of $P$ on which $Q$ and
$Q_B=S_B Q$ use this same channel. This includes the step
fields of \sect{sec:latticeblocking}.

\subsection{The channel and its accuracy}

Use the principal measures $\omega_D$ of \sect{sec:finitecomparison}.
We keep $P$ for the fixed conformal law. At input $Q$ use
$\ell_Q$ for the second norm at both sizes. The division by
$\lambda_Q(B)$ in $Q_B=S_B Q$ cancels between the field and
its norm. By \sect{sec:latticeblocking} the
exponential moment \eqref{eq:cantorspin} holds also on step laws,
and uniformly for principal $B\ge1$,
\begin{equation}\label{eq:absize}
 c B^{-p_+/2}\le\ell_Q(B)/\ell_Q(1)
                           \le C B^{-p_-/2}.
\end{equation}
Use gains $u,v$ near one in the fine signals $u\Phi/\ell_Q(1)$
and coarse signals $v\Phi/\ell_Q(B)$, respectively.
In a unit cell $D$ put $x_0=u\Phi(\omega_D)/\ell_Q(1)$.
Choose the finite experiment of Lemma~\ref{lem:everyreading}
at $(P,1)$ with cost less than $\varepsilon/18$, where
$\varepsilon$ is the required accuracy in \eqref{eq:abprecision}.
Append a sign, independent given the spins, with
\begin{equation}\label{eq:unitsign}
                    \Pr(+\mid x_0)=\tfrac12+\tfrac14\cos x_0 .
\end{equation}
This sign will fix the unit. It respects the symmetries and
multiplies the cost by at most nine, since the density of each
of the two posterior draws changes by at most a factor three.
Write $F_f^{\rm fin}(x)$ for the resulting finite likelihood.
It is a trigonometric polynomial with a fixed positive lower
bound, in the subcell signals and $x_0$. The latter uses only
the cleared support in \eqref{eq:principalchoice}. Work on a
compact interval about one inside the given neighbourhood and
inside $(0,\sqrt2)$.

Independently given the spins, append a real reading $y$.
With probability $1-\theta$ take $y=\alpha x_0+Z$
with $Z$ standard normal. Otherwise draw a fresh centred normal
of standard deviation four. Keep the choice hidden. Set
\[
       B=K^l,\qquad \theta=B^{-10},\qquad
       \alpha=B^{-1/8}.
\]
We shall take $l$ large. Write $g_\sigma$ for the centred normal
density of standard deviation $\sigma$. Use as reference $\nu$
counting measure on the finite labels times the law of $y$ at
\emph{zero signal}, with density
$q_B=(1-\theta)g_1+\theta g_4$. The joint likelihood is
\begin{equation}\label{eq:abreading}
 \begin{split}
 F_w(x)&=F_f^{\rm fin}(x)\chi_y(x_0),\qquad w=(f,y),\\
 \chi_y(z)&=1+t_y\big(e^{\alpha yz-\alpha^2z^2/2}-1\big),\qquad
 t_y=\frac{(1-\theta)g_1(y)}{q_B(y)} .
 \end{split}
\end{equation}
Compactify the real line by its two endpoints, taking
$\chi_{\pm\infty}=1$. Both signals use the same unit $u$.

\paragraph{Uniform bounds at every reading.}
For every fixed $\eta>0$ and all sufficiently large $B$,
\begin{equation}\label{eq:zeronoise}
 \begin{aligned}
 |\chi_y(z)-1|&\le C_\eta\alpha\sqrt{\log B}\,e^{\eta |z|^2}
                                      &&(z\in\mathbb C),\\
 \chi_y(x)^{-1}&\le C_\eta e^{\eta x^2} &&(x\in\mathbb R).
 \end{aligned}
\end{equation}
Indeed, for $|y|\le D\sqrt{\log B}$ use
$|e^a-1|\le |a|e^{|a|}$ and $\alpha\sqrt{\log B}=o(1)$.
For real arguments the convex combination is at least
$\min(1,e^{\alpha yx-\alpha^2x^2/2})$. Outside this range
take $D$ large enough that
\[
       t_y\le 4 B^{10} e^{-15y^2/32}\le e^{-cy^2}\le 1/2 .
\]
Absorb $\alpha |yz|$ in $cy^2/2+C\alpha^2|z|^2$ in the
first bound and use $\chi_y(x)\ge 1/2$ in the second.

By \eqref{eq:cantorspin} and the fixed positive minimum of
the finite likelihood, uniformly in $w$ and $B$,
\begin{equation}\label{eq:likelihoodcost}
 \|F_w\|_{L^2(\mu)}+\|1/F_w\|_{L^2(\mu)}\le C,\qquad
                 c\le m(w)=\int F_w\,d\mu\le C .
\end{equation}
Here $\mu$ denotes the one-block law, at either scale.
The joint posterior retains a uniform sub-Gaussian tail on
the fixed signals. Its distance in total variation from the
posterior given $f$ alone is $O(\alpha\sqrt{\log B})$ by
the first bound in \eqref{eq:zeronoise} and normalization.
Since $d_i\le2$, the slack in \eqref{eq:abprecision} covers
this change for two independent draws.

\subsection{Coordinates and their normalization}

Write $s(P,u)$ for the conditional log density of the reading at
zero given the others, relative to $\nu$. By
Proposition~\ref{prop:abobs} and \eqref{eq:likelihoodcost} it has
uniformly bounded $\mathcal B_{\gamma_0}$ norm. For fixed $B$ it
depends continuously on the law and unit in $\mathcal B_\gamma$,
$0<\gamma<\gamma_0$, including convergence from the lattice.
Here are details that also give continuity of $\partial_u s$
in uniform norm on a smaller interval.

The finite Fourier sum grows at most as $C e^{C|\operatorname{Im}x|}$.
Thus for complex signals
\begin{equation}\label{eq:entirelikelihood}
                 |F_w(x)|\le C_\eta e^{\eta |x|^2}
\end{equation}
by \eqref{eq:zeronoise}. This holds for arbitrarily small fixed
$\eta>0$ once $B$ is large enough. The same type of bound holds
for the first two derivatives in $u$ by Cauchy's formula on a
fixed disk. On $q$ cells use clearance to bound their joint
hidden law by $C^q\bigotimes_i\mu_i$. Hence the same $\eta$
works for products of any fixed length. Truncating the signals
gives uniform convergence of finite-box densities and derivatives
in the outcomes, by continuity on compact sets. The densities
are at least $c^q$ by the lower clearance bound and
\eqref{eq:likelihoodcost}. Uniform convergence of finite log
conditionals as the box grows follows from
Proposition~\ref{prop:abobs}. Now use item one after
\eqref{eq:abnorm}.

For the derivative, condition on all sites except the one or
two hit by differentiation. On these sites clearance again
compares the hidden law with the product in both directions,
at constant cost. Thus each differentiated term divided by
the joint density is bounded. The second derivative of its
log costs at most $C(1+q)^2$, also for finite log conditionals
by subtraction. Successive differences of log conditionals
on cubes of radii $m,m+1$ are $O(e^{-cm})$. A difference
quotient of step $e^{-cm/2}$ and the second derivative bound
give $O((1+m)^6 e^{-cm/2})$ for their first derivatives.
This proves the asserted continuity.

\paragraph{Fixing the unit before choosing the step.}
Use $s^{\rm fin}$ for just the finite labels. All preceding
continuity assertions hold for this channel alone. Moreover,
at any configuration $f$ of finite labels,
\begin{equation}\label{eq:unitendpoint}
            s(Q,u)((f,+\infty))=s^{\rm fin}(Q,u)(f),
\end{equation}
where every real entry is $+\infty$. This is exact on finite
boxes by $\chi_{+\infty}=1$ and the integral of the real
likelihood at the central site being one. Pass to continuous
versions by uniform convergence.

The function $u\mapsto s^{\rm fin}(P,u)$ cannot be constant.
Indeed a one-site conditional determines all finite conditional
laws at a fixed exterior. Switch one site at a time, adding the
differences of its log density, then normalize. Positivity and full
support give continuous versions everywhere. The argument works
also for joint readings. Let the conditioning cube exhaust the
grid, retaining just the central marginal. By the relative spin
window of Corollary~\ref{cor:spinwindowslimit}, that marginal
converges uniformly in the exterior to its unconditional law.
First use any finite prescription as a nonnegative weight on
distant spins, then exhaust and use continuity. Thus constancy
would make the probability in \eqref{eq:unitsign} constant after
averaging. But for $X=x_0/u$ we have
\[
 -\partial_u \E\cos(uX)=\E[X\sin(uX)]
     \ge u\E X^2-\tfrac16 u^3\E X^4\ge u-u^3/2>0
\]
by variance one and Wick domination.

Choose an interior $u_0$ and a finite-label configuration $f^*$
where the gain derivative is nonzero. By \eqref{eq:unitendpoint},
$w^*=(f^*,+\infty)$ works for every sufficiently large step.
Define $u(Q)$ near $u_0$ and $f(Q)$ by
\begin{equation}\label{eq:chartunit}
 s(Q,u(Q))(w^*)=s(P,u_0)(w^*),\qquad f(Q)=s(Q,u(Q)).
\end{equation}
The scalar equation uses only $s^{\rm fin}$. Its derivative
is continuous and bounded away from zero locally, so $u(Q)$
exists uniquely and continuously, also on nearby mesh laws.
This gain is independent of $B$. We call the resulting choice
of coordinates the chart.

\subsection{An exact one-block inverse}

There are two operations to undo, an occasional replacement of
a reading by a fresh draw and the addition of normal noise.
We do the first by subtraction and the second by a circular mean.

\paragraph{The matrix of averages.}
In one coarse cell take the rows of \eqref{eq:exactsubdivision}
for the whole cell and the finitely many subcells of the channel.
Write $W$ for this matrix after omitting zero columns. Each row
averages $\asymp B^2$ entries, so the number $N$ of active fine
cells is $O(B^2)$ and $\|W\|_{\rm HS}\le C/B$. Each active cell
lies strictly inside the coarse block for large $B$, by the fixed
clearance of the principal measures.

Let $\xi$ have entries $\alpha x_0$ at the active sites, the means
of the informative normal components. Set
\[
     A_\lambda=(\lambda/\alpha)W,\qquad
     \lambda_0=\frac{v\ell_Q(1)}{u\ell_Q(B)},\qquad A_*=A_{\lambda_0}.
\]
The actual coarse signal vector is $A_*\xi$. At fixed $\lambda$
the matrix $A_\lambda$ is independent of $Q$. By \eqref{eq:absize},
\begin{equation}\label{eq:signalnorm}
   \|A_*\|_{\rm HS}\le C\,\frac{\lambda_0}{\alpha B}
      \le C B^{p_+/2-7/8}=o(B^{-1/8}).
\end{equation}

\paragraph{Cancel the reset at each site.}
Write $\Gamma_\sigma$ for the law with density $g_\sigma$.
To a real reading $z$ associate the signed measure
\[
             \kappa_z=\frac{\delta_z-\theta\Gamma_4}{1-\theta}.
\]
It has mass one. Given the spins, its expectation at site $j$
is exactly the normal law with mean $\xi_j$ and variance one.
For a coarse likelihood $F$ (joint or finite only) define
\begin{equation}\label{eq:abinverse}
 G_{F,\lambda}(z)=
  \int F\big(A_\lambda(\zeta+\mathrm i\eta)\big)
      \prod_{j=1}^N \kappa_{z_j}(\dd\zeta_j)\,\Gamma_1(\dd\eta_j).
\end{equation}
Only the real readings of the active sites enter. We compactify
the \emph{output} of this inverse, indexing $F$ by $w$, including
$y=\pm\infty$. The fine inputs $z_j$ integrated here are finite
almost surely.

\paragraph{Cancel the remaining noise.}
For $|\lambda/\lambda_0-1|<c_*$ with $c_*>0$ small and fixed,
\begin{equation}\label{eq:abexact}
   \mathbb E[G_{F,\lambda}(z)\mid\text{spins}]=F(A_\lambda\xi).
\end{equation}
Indeed independence leaves the expectation of
$F(A_\lambda(\xi+Z+\mathrm i\eta))$ for independent standard
normal vectors $Z,\eta$. A common phase preserves $Z+\mathrm i\eta$
in law. Averaging the entire function in this phase gives the
value at zero noise. The estimates below justify the integrations,
including for complex $\lambda$. All formulas hold on the mesh.

\begin{lemma}\label{lem:abnormal}
For \(B\) large enough and \(c_*>0\)
small and fixed, the following assertions hold.
\begin{enumerate}
\item The inverse for a finite label alone is
strictly positive and bounded above and below
uniformly in all fine real outcomes at real
\(\lambda\) in the indicated interval.
\item For the joint outcome the inverse and
its changes are analytic in \(\lambda\).
For a whole block write \(d\pi_X(z)\) for the
product of the fine real noises with their actual
signals, given the coarse block field \(X\).
There is a measurable \(H(X)\), independent
of \(w\), such that, on a slightly smaller
complex disk,
\begin{align}
 \int |G_{w,\lambda}|\,d\pi_X
        &\le H(X), \notag\\
 \int |G_{w,\lambda}-G_{w,\lambda_0}|\,d\pi_X
        &\le C|\lambda/\lambda_0-1| H(X),\notag\\
 \int H(X)^4\,d\mu(X)&\le C .                    \label{eq:abheatbound}
\end{align}
It suffices to include the active columns in
the integrals. In particular
\[
 \left\|H/F_w\right\|_{L^2(\nu^{w})}
                          \le C
\]
with \(F_w\) evaluated at the actual coarse signals
and \(\nu^w\) their one-block posterior. The constant
is independent of $B$. The same bound holds for finite labels alone. For a fixed
\(B\) all needed integrals are continuous in
the compactified output, uniformly on the
smaller disk. No positivity of the joint inverse
on individual fine outputs is asserted.
\end{enumerate}
\end{lemma}

\begin{proof}
For real $\lambda$, integrating $\eta$ on a finite label
multiplies the Fourier coefficient of frequency $q$ by
$\exp(\|q^{\mathsf T}A_\lambda\|^2/2)$. Thus it gives
$F(A_\lambda\zeta)+o(1)$ uniformly, by \eqref{eq:signalnorm}
and the fixed finite list of frequencies. With the variation
norm (total mass of the absolute measure),
\begin{equation}\label{eq:resetcost}
 \left\|\bigotimes_j\kappa_{z_j}-\delta_z\right\|_{\rm var}
   \le \left(\frac{1+\theta}{1-\theta}\right)^N-1
   =O(B^{-8}).
\end{equation}
Indeed expand each $\kappa_{z_j}$ about $\delta_{z_j}$ at
cost at most $2\theta/(1-\theta)$ for each change. This proves
the first assertion by the fixed positive minimum of $F$.

For either channel, \eqref{eq:entirelikelihood} gives, for
arbitrarily small fixed $\delta_1>0$ and then $B$ large,
\begin{equation}\label{eq:abmajor}
 \big|F(A_\lambda(\zeta+\mathrm i\eta))\big|\le
    C_{\delta_1}\exp\!\big(\delta_1|A_*\zeta|^2
                          +\delta_1|A_*\eta|^2\big).
\end{equation}
Replace each $\kappa_{z_j}$ by its absolute measure. Normalized
to mass one, this keeps $z_j$ or draws from $\Gamma_4$, with
probabilities $1/(1+\theta)$ and $\theta/(1+\theta)$.
The total product mass is $1+O(B^{-8})$. At fixed $z$, given
these choices, the normal part of $A_*\zeta$ has covariance
bounded by $16 A_*A_*^{\mathsf T}$. Thus \eqref{eq:signalnorm}
gives integrability and holomorphy on the disk. The same estimate
justifies the phase average for \eqref{eq:abexact}, using
$|A_*(Z+\mathrm i\eta)|^2=|A_*Z|^2+|A_*\eta|^2$.

Define $H(X)$ by integrating the right side of \eqref{eq:abmajor}
against the absolute measures, $\Gamma_1^{\otimes N}$ and the
actual fine noise given $X$. To bound its fourth moment condition
on both sets of choices, in the absolute measures and in the actual
channel. Now $A_*\zeta$ has the same covariance bound for its
normal part, while its mean given the spins uses a subset of each
signal with the original nonnegative weights. By positivity of the
pair its variance under the spin law is at most the full variance.
Wick domination bounds every even moment by the normal moment
with that variance. The number of rows is fixed, so the two
squared norms in \eqref{eq:abmajor} have a common exponential
moment for a small coefficient, uniformly in all choices.
Choose $4\delta_1$ below this coefficient and apply Jensen.
This gives \eqref{eq:abheatbound}, using Cauchy's formula on a
smaller disk for the difference. Finally, by \eqref{eq:likelihoodcost},
\[
     \int (H/F_w)^2\,d\nu^{w}
      =\frac1{m(w)}\int H^2/F_w\,d\mu
      \le \frac{\|H\|_4^2\|1/F_w\|_2}{m(w)}\le C .
\]
Continuity at fixed $B$, including both endpoints, follows by
dominated convergence with these same bounds. For uniformity
in the multiplier take the supremum of the differences on a
smaller closed disk before integration, using continuity of
\eqref{eq:abreading} on bounded sets of complex arguments.
\end{proof}

\section{An analytic change of scale on the critical lattice}
\label{sec:aboperator}

Here and throughout this section, a map of complex
Banach spaces is analytic if locally it has a
norm-convergent power series of continuous homogeneous
polynomials. By a compact analytic map in a neighbourhood
we mean one with relatively compact image on a
sufficiently small ball. We use the observations of
Section~\ref{sec:abheat} and the norm
\eqref{eq:abnorm}.
For laws write $Q_B=S_B Q$ in the remainder of this chapter.
The finite channel, chart equation and exponents are fixed
before $B$. The real reading and the base density $s_*=f(P)$
depend on $B$.

\begin{theorem}[Analytic step at a conformal law]\label{thm:aboperator}
There are $\gamma,c,C>0$ such that for each sufficiently large
$B=K^l$ there is a compact analytic map $T$ on
$B^3\|s-s_*\|_\gamma<c$ in $\mathcal B_\gamma$ with
\begin{equation}\label{eq:analyticstep}
               T(f(Q))=f(Q_B),\qquad T(s_*)=s_* .
\end{equation}
The identity holds for all limiting spin laws near $P$ and
for all sufficiently fine step fields $Q=\mathsf L^{[r]}$ there,
with $Q_B=\mathsf L^{[Br]}$. The corresponding multiplier
$\lambda_{\rm ch}(f(Q))=u(Q_B)\ell_Q(1)/(u(Q)\ell_Q(B))$
also extends analytically to this ball. There,
\begin{equation}\label{eq:chartbound}
    \|T(s)-s_*\|_\gamma+
         |\lambda_{\rm ch}(s)/B^{\Delta(P)}-1|
                 \le C B^3\|s-s_*\|_\gamma .
\end{equation}
The neighbourhood of laws $Q$ in \eqref{eq:analyticstep}
may depend on $B$.
\end{theorem}

\paragraph{Plan of the proof.}
First let the output unit vary. At $P$ take units $u,v$, with
$\lambda_0=v\ell_P(1)/(u\ell_P(B))$. Vary $\lambda$ near
$\lambda_0$ and the input about $s(P,u)$. For an actual input
$s(P,u)+g=s(Q,\tilde u)$ and real $\lambda$ the required output is
\begin{equation}\label{eq:abrawmap}
          s\left(Q_B,\
               \lambda\tilde u\,\frac{\ell_Q(B)}{\ell_Q(1)}
                                                   \right)
\end{equation}
when both units are in their prescribed intervals.

We compute a ratio between two outcomes at the origin, in this order.
\begin{enumerate}
\item Change the fine conditional law in a finite cube $D^f$.
Its fine exterior can retain the old law, with a positive weight.
Screening on the \emph{coarse} grid removes its influence at zero
(Lemma~\ref{lem:removeoutside}).
\item For complex changes, first extend that exterior weight to
infinity at fixed $D$. This puts accurate observations in every
coarse cell. The expansion of \chap{cells} now applies, with
one extra factor per affected cell \eqref{eq:abmarkbound}.
\item Let $D$ grow. Only connected terms reaching zero enter
the ratio. Bound them by \eqref{eq:clusterbudget}, normalize by
\eqref{eq:rawnormalized}, then fix the unit by \eqref{eq:chartunit}.
\end{enumerate}

\subsection{A finite change with positive exterior weights}

Let $D$ be a finite cube of coarse cells about zero and $D^f$
its fine cells. Write $z$ for the fine data, including the finite
labels. Apply \eqref{eq:siteallocation} with reference probability
$\varpi=\nu/\nu(\mathcal Y)$ at each site. For $i\in D^f$ put
\begin{equation}\label{eq:abinput}
       \psi_{i,D}^g=\mathcal B_i^{D^f}(\tau_i g),\qquad
       \Psi_D^g=\sum_{i\in D^f}\psi_{i,D}^g .
\end{equation}
The exterior stays fixed. On a component $g_S$ the first function
uses only $i+S$ and costs at most $2\|g_S\|_\infty$.

For an actual change let $L$ be the change of log density in
$D^f$ given the same fine exterior. Then $L-\tau_i g$ is
independent of the outcome at $i$. As in \eqref{eq:abdlrfinite},
\[
                       \Psi_D^g=L-E_{D^f}L .
\]
Thus $e^{\Psi_D^g}$ changes the conditional density up to a
factor depending only on the exterior. These identities hold for
every exterior. Indeed the finite ratios obtained from one-site
conditionals have continuous versions by \sect{sec:abheat}, with
positive lower and finite upper bounds at fixed $B,D$. Normalize
and use full support to extend the almost sure identities.

For each \(k\in D\) prescribe a coarse joint
outcome \(w_k\), including \(k=0\). In a larger
cube \(H\) outside \(D\) prescribe a fixed
\emph{finite label only}. Set
\[
       E_{H,D}=\prod_{k\in H\setminus D}
                             G_{f_*,\lambda_0}(z|_k),
\]
using the finite-label inverse and the fine
outputs in that coarse cell. This is strictly
positive as a function of fine exterior data,
by Lemma~\ref{lem:abnormal}. Under the actual
reference experiment in \(P\) define
\begin{align}
  Z_{D,H}(g,\lambda;w)
       &=\mathbb E_P\left[E_{H,D}\exp(\Psi_D^g)
                       \prod_{k\in D} G_{w_k,\lambda}(z|_k)
                                                  \right],\notag\\
  Z_D(g,\lambda;w)
       &=\lim_{H\uparrow\mathbb Z^3}
           \frac{Z_{D,H}(g,\lambda;w)}
                          {Z_{D,H}(0,\lambda_0;w)} .    \label{eq:abpartition}
\end{align}
The denominator in the ratio is positive by \eqref{eq:abexact}.
The choice of the finite label outside $D$ ensures positivity
\emph{before} the fine noises are integrated. Inside $D$ we will only use absolute bounds on the joint inverse
until \eqref{eq:abexact} applies.

\begin{lemma}[Removing the fine exterior]\label{lem:removeoutside}
Let $s(P,u)+g=s(Q,\tilde u)$ be an actual input, and take a
real $\lambda$ as in \eqref{eq:abrawmap}. Let $D$ be a cube
of radius $N$ sufficiently large. Take $I$ in its concentric
cube of radius $N/4$. For a bounded test $h$ of the fine readings in $I$
write $Z^h_{D,H}$ for the first integral in \eqref{eq:abpartition}
with $h(z)$ inserted. In the fine experiment at $Q,\tilde u$ set
\[
       N_D(h,w)=\E_{Q,\tilde u}
                  \left[h(z)\prod_{k\in D}G_{w_k,\lambda}(z|_k)\right].
\]
For $\widehat w=w$ off $I$, uniformly in the outcomes and $H\supset D$,
\begin{equation}\label{eq:removeoutside}
 \frac{Z^h_{D,H}(g,\lambda;\widehat w)}{Z_{D,H}(g,\lambda;w)}
    =\frac{N_D(h,\widehat w)}{N_D(1,w)}
                  +O\big(C^{|I|} e^{-cN}\big)\|h\|_\infty .
\end{equation}
Both denominators are positive. The constants are independent
of $B,I$ in the given range.
\end{lemma}

\begin{proof}
Condition first on the fine exterior of $D^f$ in the reference
experiment. The factor $e^{\Psi_D^g}$ changes the fine conditional
density inside to that of $Q,\tilde u$, times a positive scalar
depending only on the exterior. We first compare the two integrals
at fixed exterior in this latter law.

Start with only finitely many prescribed exterior readings.
At fixed spins integrate the fine noises inside $D^f$. By
\eqref{eq:abexact} the cells in $D\setminus I$ contribute the
same positive coarse likelihoods to both integrals. On $I$ the
denominator uses the product $F_I$ of the true likelihoods at
$w$. The numerator uses
\[
   W_I=\E_{Q,\tilde u}\!\left[h(z)
            \prod_{k\in I}G_{\widehat w_k,\lambda}(z|_k)
                  \,\middle|\,\text{spins}\right],\qquad
   |W_I|\le\|h\|_\infty\prod_{k\in I}H_Q(X_k)
\]
by Lemma~\ref{lem:abnormal} at the actual multiplier. Here $X_k$
refers to a coarse hidden block. The test may also use the gaps
in the full cells. Only its majorant uses the hidden blocks alone.
Under the common conditioning the integral of $|W_I|$ is bounded
by $C^{|I|}\|h\|_\infty$ times that of $F_I$. Indeed clearance
compares the joint law of the $X_k$ given the other prescribed
data to the product law, and we have \eqref{eq:abheatbound}
and \eqref{eq:likelihoodcost}.

Apply \eqref{eq:readodds} in the annulus of radii $N/3,2N/3$,
moving each face to the nearest coarse grid plane. Group the
entire open inner cube into one variable. It contains the full
cells of $I$ with room to spare. The remaining readings inside
this cube act by their positive likelihoods. On the outer end
group the region beyond the annulus in the same way, including
the fine exterior of $D^f$. Both regions have clearance from
the blocks of the annulus. The prescribed middle readings satisfy
\eqref{eq:abprecision} at every outcome. Compare the integrals
with and without the exterior prescription, separately for
$F_I$ and the positive and negative parts of the real and imaginary
parts of $W_I$. Truncation allows integrable weights. Each nonzero
integral after the common conditioning changes by a relative
$O(e^{-cN})$. The bound on $|W_I|$ thus gives the absolute error
in \eqref{eq:removeoutside}. Without the exterior the quotient
is exactly $N_D(h,\widehat w)/N_D(1,w)$.

This comparison holds at every full fine exterior. Indeed at
fixed $D$ the continuous conditional densities on $D^f$ given
the full exterior vary uniformly little among extensions of
a growing finite prescription. The finite conditionals are
averages of these extensions, with the equality valid everywhere
by continuity and full support. The inverse product is integrable
against the product fine reference by \eqref{eq:abmajor}.
The conditional denominator in the changed law is at least
$c^{|D|}$ by clearance and \eqref{eq:likelihoodcost} before
the limit. Thus the bound persists. Finally average over the
reference exterior with weights
given by the conditional denominator, the positive scalar above
and $E_{H,D}>0$. This preserves the error estimate.
\end{proof}

Take $h=1$, $I=\{0\}$ and compare $w$ to the configuration $w^0$
with a fixed reference outcome at zero. By \eqref{eq:abexact},
$N_D(1,w)$ is the true coarse density. Its central ratio is bounded
above and below and converges uniformly to the conditional ratio
by Proposition~\ref{prop:abobs}. Thus the log ratio of $Z_{D,H}$
at $w,w^0$ converges to the difference of \eqref{eq:abrawmap} at
these configurations. Apply this also at $g=0,\lambda=\lambda_0$.

It remains to show that
\begin{equation}\label{eq:abrootlimit}
     \lim_{D\uparrow\mathbb Z^3}
        \left(\log Z_D(g,\lambda;w)-
                        \log Z_D(g,\lambda;w^0)\right)
\end{equation}
is a compact analytic function of \(g,\lambda\)
in a ball about \(0,\lambda_0\), with values in
a stronger connected norm with exponent strictly
larger than \(\gamma\). The logarithms will be
taken by expansion about one. Adding the reference output ratio
and normalizing at zero will give the desired map
\eqref{eq:rawnormalized}.

\subsection{Expanding at the true coarse posterior}

For the moment write the fine perturbation as
\(g=\sum_S g_S\) with only finitely many supports,
and give these components the direct-sum norm
in \eqref{eq:abnorm}. All translations in
\(\Psi_D^g\) use the same \(g_S\).
In expanding \eqref{eq:abpartition} distinguish changes
of the fine conditional from changes of the coarse likelihood.
\begin{enumerate}
\item A fine label \((i,S)\), \(i\in D^f\), inserts
\[
                  \exp(\psi_{i,D}^{g_S})-1
\]
with supremum at most \(C\|g_S\|_\infty\) on the
unit ball. Its declared coarse support \(T_e\)
consists of the coarse cells meeting \(i+S\)
in fine indices, including ones outside \(D\).
\item A coarse label \(k\in D\) replaces
\(G_{w_k,\lambda_0}\) by
\(G_{w_k,\lambda}-G_{w_k,\lambda_0}\) with
declared support \(T_e=\{k\}\).
\end{enumerate}
A family of these labels marks the union \(T\)
of their coarse supports. A coarse cell is counted
only once in \(T\), including when a number of
fine changes use it. We may take \(H\) to contain
all marked cells.

For each such family integrate the fine readings
of all unmarked cells first. Since their conditional
noises are independent at fixed spins,
\eqref{eq:abexact} leaves the ordinary likelihoods
of the prescribed coarse observations. Put them
back also on the marked cells by dividing the
integrand there by the true single-cell likelihoods,
which are strictly positive. After division by \(Z_{D,H}(0,\lambda_0;w)\) we can
evaluate the term by conditioning in two stages.
\begin{enumerate}
\item Use the hidden field conditioned by the joint
coarse outcomes in \(D\) and the finite labels
in \(H\setminus D\).
\item On its marked cells integrate all the fine
readings with their actual fine noise kernels.
In the integrand use the fine changes, and on
each marked cell \(k\) use just one multiplier.
It is \(G_{w_k,\lambda_0}/F_{w_k}\) if there
is no coarse change there and
\((G_{w_k,\lambda}-G_{w_k,\lambda_0})/F_{w_k}\)
if there is one. Here the exterior notation
means the finite label and \(F_{w_k}\) is
evaluated at the actual reference signals.
\end{enumerate}

\paragraph{One copy of each reading.}\phantomsection\label{cut:cell}
Several perturbations of the fine data can meet in a single
cell. In the notation of arithmetic tensor geometry
\cite[Section~2]{atg}, their shared index is the reading of
that cell. Fix the spins and all fine data outside it. Write $p_k$ for the conditional
law of the data $z$ of that cell, $M_k$ for the multiplier above
and $h_1,\ldots,h_j$ for the fine changes meeting it. The local
contraction is
\[
                 \int M_k(z)\prod_{i=1}^j h_i(z)\,\dd p_k(z).
\]
On a finite alphabet the array identifying the $j$ copies is
$\sum_z p_k(z)M_k(z)\,e_z^{\otimes j}$, with $e_z$ the coordinate
vectors. For the continuous data one can take bounded simple
functions on a common refining partition, then use integrability
of $M_k$. Thus only one likelihood ratio is required even when
many changes use this cell. This is exactly the single factor
allowed by the second-norm estimate after
Proposition~\ref{prop:abobs}.

The fine label changes can include finite outputs
at sites not used in any inverse. Integrating
the fine noises therefore leaves a function
of the fields in the entire marked cells,
including their gaps between \(A_i\)'s.
Its modulus is at most
\begin{equation}\label{eq:abmarkbound}
      \prod_{(i,S)\ {\rm chosen}} C\|g_S\|_\infty
       \prod_{k\ {\rm changed}} C|\lambda/\lambda_0-1|
       \prod_{k\in T} H(X_k)/F_{w_k}(X_k)
\end{equation}
by Lemma~\ref{lem:abnormal}. The last factors
involve only the interior hidden blocks, since
the inverse arguments use only the cleared
signals there. The entire calculation is uniform
in the real output values. It applies to finite
labels alone on \(T\setminus D\).

Given \(X\), the posterior and ordinary law
give the same conditional distribution of
these additional fields. Use the second construction
of \sect{sec:abtrees}, in lexicographic order on $T$, to integrate one whole cell
at every marked site. This adds to each marked
\(k\) a tree \(\tau_k\) with support \(S(\tau_k)\)
and multiplies the right side of \eqref{eq:abmarkbound}
by
\[
                        \prod_{k\in T}\xi^{q(\tau_k)} .
\]
Indeed the majorant already depends only on $X$.
For each tree the other fields are integrated against a
probability, and the tree's own probability is at most
$(\xi/2)^{q(\tau_k)}\le\xi^{q(\tau_k)}$ by
Lemma~\ref{lem:abtree}. A term now uses
\(X\) only on the declared union of these
supports. This substitution handles the parts
of the fine perturbation in the gaps. Treating
it as a function of the \(X_k\) alone before
the substitution would not be justified.

At fixed finite family the limit as \(H\) grows
exists. In the last representation apply
Proposition~\ref{prop:abobs} to each fixed set
of hidden blocks, including the finite supports
of the trees. The density bound on these fixed sets
and \eqref{eq:abheatbound} justify truncation
of the integrands. The tree weights are summable.
The result is the same with the posterior obtained
from \eqref{eq:abdlr} in increasing volumes,
given exterior hidden fields and prescribed
coarse likelihoods throughout the volumes.
One can equally take these latter integrals
with finite restrictions on the tree sizes
first. We will always take these hidden volumes
to contain the fixed finite supports before
passing to their limit.

We have also justified passage from finitely
many fine components to general \(g\) at fixed
\(D\) in \eqref{eq:abpartition}. To give the
bound explicitly, truncating \(g\) in uniform
norm changes \(\exp\Psi_D^g\) by at most
\(C_{D,B}\) times the error on bounded balls.
Against the positive exterior \(E_{H,D}\),
the conditional expectation of the product
of absolute inverse factors in \(D\) is bounded
by \(C_{D,B}\) after conditioning on the
exterior observations. Indeed the exterior
weights use fine noises and spins off \(D\).
Integrate the noises inside and use
\eqref{eq:abheatbound} with the upper product
density bound on \(X_D\) given the exterior
spin data, by clearance. In the denominator
the inverse factors integrate to the true likelihoods
by \eqref{eq:abexact}. The lower clearance bound and
\eqref{eq:likelihoodcost} thus give at least $c^{|D|}$
times the exterior expectation.
All these bounds are independent of \(H\).
They are needed only at fixed \(D\).

\subsection{Controlling the number of changes}

We now estimate the logarithms without a cost
depending on \(D\). Use the hidden expansion of
Section~\ref{sec:abgas} in the last posterior
representation. Write the expectation as the
ratio of two such integrals. In the numerator
keep all the families of changes just described,
including the empty family. In the denominator
keep only the empty family. The factors
\(\prod m_i\) and the exponentials of the constants
\(c_i\) are the same on both sides.
In a product integral with any chosen main local
and residual labels, use \eqref{eq:abgood} and
Cauchy--Schwarz against \eqref{eq:abmarkbound}
with its tree factors. Thus the original small
majorants for the hidden labels persist. For
the marks the additional cost is at most
\begin{equation}\label{eq:abmarked}
      \prod_{e\ {\rm chosen}} d_e\,
          \prod_{k\in T} C\xi^{q(\tau_k)},
 \quad
 d_e=\begin{cases}
       C\|g_S\|_\infty & e=(i,S),\\
       C|\lambda/\lambda_0-1| & e=k .
      \end{cases}
\end{equation}
There is one factor in the last product per
distinct marked cell, by independence in the
product law of the \(X_k\).

Here are the labelling and counting details
for applying Lemma~\ref{lem:abgas}. Order the
original marks by any fixed total order. At
each \(k\in T\) assign its one tree to the
least chosen mark with \(k\in T_e\). Enlarge
a mark label by specifying at each \(k\in T_e\)
either a tree or a blank. Use a zero weight
unless the least-mark rule holds and no
original mark is repeated. The declared
support of a decorated mark is the union of
\(T_e\) and the supports of its assigned trees.
It is connected since \(T_e\) is connected
and each added support contains its root.
The majorant for a decorated mark is \(d_e\)
times the factors of \eqref{eq:abmarked}
assigned to it. The empty option costs one.
This gives exactly the expansion, and it
factors across disjoint supports. Indeed the
least-mark test only compares marks meeting
at some \(k\), so forbidden choices do not
affect disjoint components. The integrals
of the fine noises factor across different
marked cells before applying the changes on
their declared sets. The tree integrations
separate between components as in
\sect{sec:abtrees}. Finally all hidden
integrations use a product measure and the
only additional factors are the indicated
hidden labels. These facts prove the required
factorization also if some changes touch the
edge of \(D\).

Keep \(b\) from \eqref{eq:labelsmall} small enough that \(10b<a\),
using \(a\) of Lemma~\ref{lem:abtree}. First
sum the majorants of decorations of one original
mark with extra weight \(\exp(8b|S_{\rm dec}|)\).
Write $q_e$ for the total number of branches in the trees
assigned to this label, zero for a hidden label. Include also
$2^{q_e}$ in the weight. By \eqref{eq:abtreeweight} the sum
is at most
\begin{equation}\label{eq:abdec}
                      d_e C_2^{|T_e|}
\end{equation}
for a fixed \(C_2\ge1\). If the decorated support
is required to hit a site \(j\), the sum with
the weight in \eqref{eq:labelsmall} has the additional bound
\(\exp(-2b\,\mathrm{dist}(j,T_e))\) times
\eqref{eq:abdec}, by connectedness. Thus it
suffices to sum \eqref{eq:abdec} for marks
covering any given site before decoration,
using the finite sum of the exponential in
the distance over all lattice displacements.

For a fine connected support \(i+S\),
\begin{equation}\label{eq:abwalk}
                     |T_e|\le C_3(1+|S|/B).
\end{equation}
Indeed traverse a spanning tree of \(S\)
twice and divide the walk into pieces of at
most \(B\) unit steps. Each piece visits at
most a fixed number of coarse cubes. For
fixed rooted \(S\) at most \(B^3 |S|\)
translates meet a given coarse cube. Hence
for any fixed small \(\gamma>0\) one can
choose \(B\) so large that
\[
       C_3 B^{-1}\log C_2<\gamma/2 .
\]
The per-site sums in \eqref{eq:labelsmall} for the extra labels
are therefore bounded by
\begin{equation}\label{eq:absum}
            C\left(B^3\sum_S e^{\gamma|S|}
                    \|g_S\|_\infty+|\lambda/\lambda_0-1|\right).
\end{equation}
Here $C$ is independent of $B$. The second half of the exponent
absorbs $|S|$. Each coarse label has just one possible root at
a given cell and contributes to the scalar term. The factor
$B^3$ counts possible fine roots. No further power is needed
for a cell shared by many changes, by \eqref{eq:abmarkbound}
and Lemma~\ref{lem:abnormal}.

Take the change small enough in \eqref{eq:absum} to keep \eqref{eq:labelsmall}
even with the majorants multiplied by $2^{q_e}$. Apply
Lemma~\ref{lem:abgas} to the numerator and denominator, with a
variable for each label, including its decoration. For the
coefficients of either logarithm we obtain
\begin{equation}\label{eq:clusterbudget}
  \sup_i\sum_{m:\,i\in S(m)}
      2^{\sum_e m_e q_e}
      e^{4b\sum_e m_e|S_e|}\|L_m\|_\infty\le b.
\end{equation}
Here $S_e$ is the full declared support. This is
\eqref{eq:logsite} with the variables scaled by $2^{q_e}$.
Set all variables to one. Only terms with an extra label
remain in the difference of the logarithms. For fixed \(D\) such a label
always meets \(D\), since the fine labels
include their root. Its entire cluster can
therefore be summed by the estimate of the
lemma, at a cost proportional to \(|D|\).
This proves the logarithm representation
of \(Z_D\) first for finitely many changes
and bounded tree sizes after taking the
hidden volumes to infinity. In taking the
other limits use the same absolute majorants.
Restricting the tree size separately at each
marked site preserves both the factorization
and the bounds.
For fixed finitely many fine components
and fixed \(D\) the finite polynomial of
choices with all trees included agrees with
\eqref{eq:abpartition} by the posterior
calculation. Approximation and the fixed-\(D\)
bound then give the same logarithm for
general decompositions. These logarithms
start at zero for the unperturbed inputs.

\subsection{The limit, analyticity and compactness}

Subtract now the same expression at \(w^0\).
Only terms with connected support at zero
can survive. Dependence on the coarse data
occurs inside the declared supports in the
one-block references, the local factors
\(c_i,f_i\), and the marked likelihoods and
inverses. Thus by Lemma~\ref{lem:abgas} the
difference has a uniform sum bound with
exponent \(2b\) about zero, independent of
\(D\). Its terms on any fixed support agree
eventually with those in the calculation on
the whole grid. To see this take \(D\) to
contain the support and its nearest neighbours.
The same fine marks occur there. The restriction
rule in \eqref{eq:siteallocation} makes
\eqref{eq:abinput} independent of further
enlargements of $D$ for these marks. The tree rules
use only their declared cells. All coarse
measurements on that support now use the true
joint channel. Consequently the error in
\eqref{eq:abrootlimit} in any norm of exponent
less than \(2b\) is exponentially small in the
radius of \(D\). This establishes the limit
and a bound there uniform on small balls of
\eqref{eq:absum}.

We supply the functional-analytic details
for this use of the expansion. For fixed finite
labels all the integrals are analytic in the
perturbations and continuous in the outputs.
Indeed the changes in the fine input enter as
exponentials of bounded linear evaluations,
and the normal integrations use
\eqref{eq:abmajor} and \eqref{eq:abheatbound}.
The tree kernels do not depend on the outputs
or on the perturbation. In taking variation
of the output values in a fixed term, the
product densities from the \(\nu_i^{w_i}\)
multiply the integrand. The denominators
\(F_{w_k}\) at marked sites cancel with those
densities. The remaining marginal denominators
are bounded below by \eqref{eq:likelihoodcost}. Thus at fixed
support the integrals converge uniformly in
bounded fine tests by first mean convergence
of the finite factors, with a common integrable
majorant from the proof of Lemma~\ref{lem:abnormal}.
The same argument works for the absolute
variation kernels of a fixed family of trees.
This gives continuity up to both endpoints of
each reading, including uniform equicontinuity
there for a fixed finite collection of terms as
the fine test functions vary in the stated ball.

For a fixed complex line in the direct-sum input,
use on a sufficiently small disk a common
summable majorant by taking in \eqref{eq:absum}
the sum of the norms at its centre and the
norms of the directions times the disk radius,
component by component. The resulting series
is holomorphic on that line, in each connected
norm of exponent below \(2b\). Together with
the uniform bound on the ball this gives the
power series in the direct-sum input. In detail,
on every finite-dimensional slice apply iterated
Cauchy integrals on a polydisk. The degree \(k\)
coefficients are consistent homogeneous polynomials
on these slices, bounded on each unit vector by
\(C r^{-k}\) by a circle of radius \(r\) within
the ball. Polarization gives continuous multilinear
forms on the whole space, and the polynomials
sum uniformly on smaller balls.

The limit is independent of the decomposition
of \(g\), by \eqref{eq:abpartition} at fixed
\(D\) and the log branch at zero. For the log
identity use also scaling of the perturbations
on the segment to zero to fix the same branch.
The analytic map therefore descends to the
norm \eqref{eq:abnorm}. For example its homogeneous
coefficients at zero depend only on the sum of
the components, by the same assertion on lines,
and their bounds descend by the infimum. Polarize
again to obtain the analytic expansion on a
quotient ball.

For compactness, truncate both $\sum m_e q_e$ and
$\sum m_e|S_e|$ at $N$ in terms meeting zero. By
\eqref{eq:clusterbudget} the error in the norm of exponent $2b$
is $O(2^{-N}+e^{-2bN})$, uniformly on the ball. The second
sum bounds the size of the union and the number of labels
with repetitions. At fixed $B$ only finitely many fine supports
and roots remain. The first sum bounds the sizes of the trees.
The finitely many resulting terms are equicontinuous in the
coarse readings, uniformly on the input ball. Compact closure in
supremum norm thus gives compact closure in the connected norm
by charging the finite union of supports. This truncation uses the sum estimate for
each input, uniformly in that input. Taking a separate supremum
over the ball for each component would lose this estimate.

\paragraph{Normalization and size of the neighbourhood.}
Take $\beta=\min(b,\gamma_0)$ and fix $0<\gamma<\beta$ before
choosing $B$. Write $R$ for \eqref{eq:abrootlimit}. In
$\mathcal B_\beta$ its norm is bounded by a constant times
\eqref{eq:absum} on a smaller ball, by the power series and
$R(0,\lambda_0)=0$. The reference output $s_0=s(P,v)$ has
uniformly bounded norm there. The normalized map is
\begin{equation}\label{eq:rawnormalized}
       s_0+R-\log\left(1+\int e^{s_0}(e^R-1)\,d\nu(w_0)\right).
\end{equation}
Indeed $\int e^{s_0}\,d\nu(w_0)=1$ at every exterior. Since
$\nu$ has fixed finite mass, the algebra bound after
\eqref{eq:abnorm} makes the log series converge uniformly on
\begin{equation}\label{eq:rawradius}
        B^3\|g\|_\gamma^{\rm conn}+|\lambda/\lambda_0-1|<c
\end{equation}
with $c>0$ independent of $B$. This gives a compact analytic
map into $\mathcal B_\gamma$ by continuity of the operations
there and compactness of $R$. On actual inputs the comparison
of ratios and real normalization give \eqref{eq:abrawmap}.

\begin{proof}[Completion of Theorem~\ref{thm:aboperator}]
Take $u=v=u_0$ at $P$, so $\lambda_0=B^{\Delta(P)}$.
Put $\lambda=\lambda_0(1+t)$. Let $\Phi(g,t)$ be
\eqref{eq:rawnormalized} minus $s_*$ evaluated at $w^*$.
Then $\Phi(0,0)=0$, and by \eqref{eq:abrawmap} and
\eqref{eq:unitendpoint},
\[
          d_0=\partial_t\Phi(0,0)
                  =u_0\partial_u s^{\rm fin}(P,u_0)(f^*)\ne0 .
\]
This number is independent of $B$. In the variables $(B^3g,t)$
the bound on \eqref{eq:rawnormalized} is uniform on a fixed ball.
Cauchy's inequalities therefore make $t\mapsto t-\Phi(g,t)/d_0$
a contraction on a small fixed closed disk about zero for
$B^3\|g\|_\gamma$ sufficiently small. Indeed take the derivative
bound $1/2$ first, then make the value at zero smaller than half
the radius. Its fixed point is analytic by uniform iteration and
$|t|\le C B^3\|g\|_\gamma$. Put
$\lambda_{\rm ch}(s_*+g)=\lambda_0(1+t)$. Substitution gives
compactness and \eqref{eq:chartbound} by the same Cauchy bounds.

For $g=f(Q)-s_*$ the actual multiplier in the statement
stays close to $\lambda_0$ by continuity. It solves the
equation since the law $Q_B$ has our chosen unit there.
Substitution gives $T$ with the required properties.
For the step fields the rescaling is exact by
\eqref{eq:latticeblocking}.
\end{proof}

\section{Transferring tests of the observations}
\label{sec:abobservables}

\subsection{A common bound for local derivatives}
\label{sec:localderivatives}

For the rest of this chapter write $\mathcal B_\gamma(a)$ for the
normed space in \eqref{eq:abnorm} with every support containing
$a$ instead of zero. A fine site $a$ has coarse root
$\bar a=\lfloor a/B\rfloor$, componentwise. In
\eqref{eq:abpartition} allow $q\ge1$ extra parameters $\zeta_i$,
one for each of the following operations on the numerator.
\begin{enumerate}
\item Insert $1+\zeta_i h_i$ with
$\|h_i\|_{\mathcal B_\gamma(a_i)}\le1$ at a fine site $a_i$.
\item At one fine site $a_i\in D^f$ add
$\zeta_i\psi^{g_i}_{a_i,D}$ to the exponent, with
$\|g_i\|_\gamma\le1$.
\item In one output cell $k_i\in D$ add $\lambda_0\zeta_i$ to
the multiplier. Add increments at the same cell before applying
the inverse.
\end{enumerate}
Use root $\bar a_i$ in the first two cases and $k_i$ in the
third. Write $E$ for the set of these roots. As before divide
by the unperturbed integral and take $H$ to the whole grid.

\begin{lemma}[Local derivatives]\label{lem:localderivatives}
Take $M_D$ to be the coefficient of $\zeta_1\cdots\zeta_q$ in
the resulting logarithm. Let $\ell(E)$ be the smallest number
of cells in a connected support containing $E$. For each $k\in E$,
\begin{equation}\label{eq:localderivatives}
          \|M_D\|_{\mathcal B_b(k)}
                 \le (Cq)^q e^{-3b\ell(E)}.
\end{equation}
Here $b>\gamma$ is the exponent of condition \eqref{eq:labelsmall}. If one also
differences the answer in the outcome at zero, the bound holds
with $E\cup\{0\}$ in place of $E$, including $k=0$.
The constants are uniform in the sites and $D$, on a smaller
ball in \eqref{eq:rawradius}. For fixed sites these coefficients
converge as $D$ exhausts the grid. They are analytic in the base
perturbations and multilinear in the inserted tests and directions.
At fixed $B$ their limits form a relatively compact family in
$\mathcal B_\gamma(k)$ as these inputs vary over the indicated
balls.
\end{lemma}

\begin{proof}
The second operation reduces to the first. Only the linear
coefficient in $\zeta_i$ is used, so insert
$1+\zeta_i\psi^{g_i}_{a_i,D}$ instead. By \eqref{eq:abinput}
this test has norm at most two in $\mathcal B_\gamma(a_i)$.
For each fixed $g_i$ it converges there as $D$ grows, by restriction
on each finite support and the summable tail.

For a test choose a component $\zeta_i h_{i,S}$ from a connected
decomposition. Allow at most one choice, a local rule since they
all contain $\bar a_i$ in their declared coarse sets. The single
factor per cell in \eqref{eq:abmarkbound} and the assignment of
trees in \eqref{eq:abmarked} are unchanged.

With decompositions of cost at most three, the increase in the
left side of \eqref{eq:labelsmall} is bounded by
\[
                        C\sum_{i=1}^q|\zeta_i|.
\]
Indeed for each fine mark use \eqref{eq:abdec} and \eqref{eq:abwalk}
as in \eqref{eq:absum}, now at a fixed root with no sum over
translations. For coarse marks use the change estimate in
\eqref{eq:abheatbound}. Thus circles $|\zeta_i|=c_0/q$ suffice.

Every surviving log term contains all marked roots. A difference
at zero forces its support to contain zero as well. In the
bound \eqref{eq:clusterbudget}, keep $b$ for the norm. The
other $3b$ pays for $\ell(E)$ since $\sum m_e |S_e|\ge|S(m)|$.
Cauchy's formula gives
\eqref{eq:localderivatives}. Terms on bounded sets stabilize,
and the same slack controls tails. The proof of
\eqref{eq:abrootlimit} gives convergence, analytic dependence and
compactness. In particular on a fixed support the inserted tests
are functions of the fine data, so the uniform continuity
estimate in the coarse outputs uses only the test suprema.
Independence of the decompositions follows at fixed $D$ from
the integral before taking the logarithm.
\end{proof}

\subsection{The transfer on tests}

We now use the same change of scale on
\emph{tests} of the data. There are two issues.
The inverse in \eqref{eq:abinverse} may have
signs. Also the critical system itself has no
known uniform spatial exponential mixing. The
point of using the principal cells is that
a fixed test near a grid \emph{vertex} lies
entirely outside the signals used at a
sufficiently large size. At that size we will
obtain genuine conditional expectations.

Use \(\mathcal B=\mathcal B_\gamma\), suppress the
superscript on its norm and use \(s\) for the
variable input to Theorem~\ref{thm:aboperator}.
Write \(T(s)\) for its map and
\(\pi_Q\) for the actual probability law of
the readings at $Q$ in the chart \eqref{eq:chartunit}.

\begin{lemma}[A test through one step]\label{lem:abtest}
On a smaller complex neighbourhood
there is an analytic operator \(U_s\), linear
from the input \(\mathcal B\) to the output
\(\mathcal B\), with \(U_s1=1\). It has a
uniform bound into some strictly stronger
\(\mathcal B_{\gamma'}\) with \(\gamma'>\gamma\).
It is compact into \(\mathcal B\), jointly
for bounded tests and inputs in that neighbourhood.
On actual laws, for \(s=f(Q)\),
\begin{equation}\label{eq:abtestlaw}
 \int (U_s h)(w)\,a(w_\Lambda)\,d\pi_{Q_B}(w)
  =\int h(z)
       \left(\int a(w_\Lambda)
                \prod_{k\in\Lambda}G_{w_k,\lambda_{\rm ch}(s)}(z|_k)
                         \,d\nu^\Lambda(w)\right)d\pi_Q(z)
\end{equation}
for any finite array \(\Lambda\), bounded Borel
test \(a\), and \(h\in\mathcal B\).
In particular \(\pi_Q=\pi_{Q_B} U_s\) on
\(\mathcal B\).
\end{lemma}

\begin{proof}
For $U_s h$ take the limiting coefficient in
Lemma~\ref{lem:localderivatives} with one test $h$ at zero, then
substitute the analytic multiplier $\lambda_{\rm ch}(s)$.
At finite volume this coefficient is the ratio of the integral
with $h$ inserted to the same integral without $h$, giving
$U_s1=1$. Linearity, the stronger bound with $\gamma'=b$ and
compactness follow from the lemma. The Cauchy bounds in $s$
are uniform on the unit ball of tests, giving analyticity in
operator norm.

At an actual input take first a continuous cylinder $h$ and
set $\lambda=\lambda_{\rm ch}(s)$. By
Lemma~\ref{lem:removeoutside} with $\widehat w=w$, the log derivative
$U_s h$ is the uniform limit of $N_D(h,w)/N_D(1,w)$. Integrate
against the true density $N_D(1,w)$ times $a(w_\Lambda)$ for
$D\supset\Lambda$. We have
\begin{equation}\label{eq:inverseone}
              \int G_{w,\lambda}(z)\,\dd\nu(w)=1 .
\end{equation}
Indeed the total mass of the likelihoods is one, also at
complex signals by continuation of the normal integral.
The operations in \eqref{eq:abinverse} preserve constants.
All interchanges on fixed $D$ use \eqref{eq:abmajor}. Hence the
cells of $D\setminus\Lambda$ integrate out and we obtain
\eqref{eq:abtestlaw}. Continuous
cylinders are dense in \(\mathcal B\) by the
defining absolutely convergent decompositions.
Both sides are continuous in that norm, on
the right by the absolute bounds at fixed
\(\Lambda\). This proves the lemma.
\end{proof}

\subsection{Two observations at different sizes}

We need to iterate the test operator only at $P$. Put
$U=U_{s_*}$ and $\pi=\pi_P$. Let $h$ be a continuous
cylinder on a cube of fine cells of radius $m$ at the grid
vertex zero. In each coarse cell
call the fine cells for the active columns
in \eqref{eq:abinverse} its children, using
the union for all possible outcomes of the
chart. A finite test \(a\) of readings at
level \(n\) uses only a finite set of descendants
at level zero in a backward calculation with
these kernels.

If these descendants avoid the support of \(h\),
then for every bounded Borel test \(a\) on the
specified level-\(n\) sites,
\begin{equation}\label{eq:abseparated}
   \int U^n h\, a\,d\pi
         =\mathbb E_P[h(z)\,a(w^{[n]})].
\end{equation}
On the right the two sets of readings are
made directly on the same underlying spins
with independent noises at the two sizes.
For one step this is \eqref{eq:abtestlaw} and
\eqref{eq:abexact}, by the disjointness at
level zero. For the induction apply
\eqref{eq:abtestlaw} just at the last step.
Its inner integral is a test on the children
at level \(n-1\), possibly unbounded. By the
induction hypothesis the two finite measures
with insertion of \(h\) agree there on Borel
sets. The new test is integrable against the
ordinary law of these readings by
Lemma~\ref{lem:abnormal} and clearance between
the last coarse blocks. The absolute variations
of the two measures with insertion are bounded
by constants times that ordinary law, by
boundedness at each fixed step. Consequently
we may apply the identity to this test as
well. On the right integrate out those
independent level-\((n-1)\) noises. The
one-step identity \eqref{eq:abexact} yields
\eqref{eq:abseparated}. This avoids requiring
any estimate on a product of absolute inverse
kernels over many levels.

The top-level children, with their complete
cells, have a fixed relative clearance from
the boundary of each top-level cube, by the
choice of the signals and \(B\). All their
descendants remain inside them. Every top
cell is bounded by grid planes of spacing
\(B^n\) with zero a vertex of this grid.
Thus for \(m+1\le c B^n\), with a small fixed
\(c\), the avoidance condition holds for
\emph{every} finite top test. In particular \eqref{eq:abseparated} holds for any two
fixed cylinders and all sufficiently large $n$.

\section{The spectrum on the observation space}
\label{sec:gridspectrum}

The operator on readings need not be self-adjoint. Once a test
fits into the gap at a vertex, its further transfers can be read on
spheres. We first bound the error of an energy cutoff in $L^2(\pi)$.
Compactness then gives the same exponent in the connected norm.
Cells have integer lower corners, with zero a grid vertex. Let
$\mathcal G$ be the group of signed coordinate permutations about
the vertex and spin reversal. Use the equivariant finite observations
of Lemma~\ref{lem:everyreading} and reverse the sign of the real
output under spin reversal. A reflection in coordinate $j$ replaces
the cell index $i_j$ by $-1-i_j$. This is a symmetry even of the mesh
experiment at integer radii, by the shifted lattice reflection and
zero mass on the cell faces. The choice of the configuration $w^*$
merely fixes a scalar.
The group acts boundedly in each connected norm, since moving
the root only requires adjoining a path of bounded length.
At every actual input, $U_s$ commutes with $\mathcal G$.
Indeed \eqref{eq:abinverse} is equivariant under permutations
of children and changes of sign, and the laws in
\eqref{eq:abtestlaw} have these symmetries. Use continuity and
full support to identify the functions. For spectral projections
at general inputs use the analytic compact operator
\[
             L_s=|\mathcal G|^{-1}\sum_{g\in\mathcal G}g^{-1}U_s g .
\]
This leaves the map $T$ and the equations for the states unchanged.

\paragraph{Two maps at a grid vertex.}
Let $\mathcal F_{\rm grid}$ be the sigma field of all unit readings at $P$.
By clearance every signal stays outside a fixed sphere of radius
$r>0$ about zero. For $v\in\mathcal H$ write $v_r$ for its copy on
that sphere and set $C_r v=\E_P[v_r\mid\mathcal F_{\rm grid}]$.
This is a contraction into $L^2(\pi)$. In the other direction take
a continuous cylinder $h$, integrate out the noises and predict
on a sphere of radius $R$ strictly enclosing its signals. Call
the resulting vector in unit coordinates $w_R(h)$. For each
energy $\nu$ put
\begin{equation}\label{eq:physicalcolumns}
 H_\nu=\ker(D-\nu),\qquad
 a_\nu(h)=R^\nu E_D(\{\nu\})w_R(h),\qquad
 b_\nu v=r^{-\nu}C_r v\quad(v\in H_\nu).
\end{equation}
Both definitions are independent of the admissible radius by
Lemma~\ref{lem:spheregerm}. For $b_\nu$, test against finitely
many readings and condition on the intervening sphere.

\begin{proposition}[Physical multiplicities]\label{prop:auobspec}
At $s_*$ the nonzero spectrum of $U=L_{s_*}$ consists of the
$B^{-\nu}$ for radial energies $\nu$, with the same multiplicities
and no Jordan blocks. The maps $a_\nu,b_\nu$ extend to bounded
maps between $\mathcal B$ and $H_\nu$ in the indicated directions.
The spectral projection $P^{(\nu)}$ at $B^{-\nu}$ satisfies
\begin{equation}\label{eq:columnid}
    P^{(\nu)}=b_\nu a_\nu,\qquad a_\nu b_\nu=1,\qquad
                   a_\nu U=B^{-\nu}a_\nu .
\end{equation}
All identifications respect $\mathcal G$. For each $d>0$,
\begin{equation}\label{eq:gridpower}
 \left\|U^j-\sum_{\nu<d} B^{-j\nu} b_\nu a_\nu\right\|_{\mathcal B\to\mathcal B}
                \le C_d B^{-jd},\qquad j\ge0 .
\end{equation}
\end{proposition}

\begin{proof}
\emph{A cutoff in second norm.}
For a fixed cylinder $h$, take $j_0$ large enough for the
avoidance in \eqref{eq:abseparated} and $R<rB^{j_0}$. For
$j\ge j_0$ every finite outer test is then allowed. In outer
units the inner sphere has radius $R B^{-j}$, so prediction
through the gap gives the vector identity
\begin{equation}\label{eq:auobsrad}
              U^j h=C_r (R/(rB^j))^D w_R(h)
                              \quad\text{in }L^2(\pi).
\end{equation}
On a component $h_S$ of \eqref{eq:abnorm} take
$R=C(1+|S|)$, since $S$ is connected through zero. This gives
$\|a_\nu(h_S)\|\le R^\nu\|h_S\|_\infty$. Thus $a_\nu$ extends
boundedly to $\mathcal B$. Indeed for a cylinder freeze the
entries outside a cube containing its support in any decomposition.
This preserves the sum and each declared support. On the fixed
cube $a_\nu$ is continuous in uniform norm, so we can sum the
bounds and take the infimum. Then use density of cylinders.

For $1+|S|\le c B^j$ and $c$ sufficiently small, \eqref{eq:auobsrad}
applies to $h_S$. Removing energies below $d$ leaves second norm
at most $(R/(rB^j))^d\|h_S\|_\infty$. For larger supports
bound $U^j$ by $\|U\|^j$ on $\mathcal B$ and the finitely many
columns by their polynomial bounds. Hence, with the stronger
exponent $\gamma'>\gamma$ of Lemma~\ref{lem:abtest},
\begin{equation}\label{eq:gridsecond}
 \left\|U^j h-\sum_{\nu<d}B^{-j\nu} b_\nu a_\nu h\right\|_2
                   \le C_d B^{-jd}\|h\|_{\gamma'} .
\end{equation}
Indeed the larger supports cost at most
$C_d(1+\|U\|)^j e^{-c' B^j}\|h\|_{\gamma'}$
by the spare exponent $\gamma'-\gamma$.

\paragraph{Seeing every direction.}
Fix $d$. As in \eqref{eq:productball}, project the interior spin
lists on \emph{all} energies below $d$. Choose finitely many
giving a basis there, avoiding zero by continuity so that inversion
gives finite exterior lists. The latter separate the same space
by \eqref{eq:radip}.

Replace each list by averages on distinct small principal cells,
on one common grid. The vectors and reflected functionals converge
by continuity of the kernel on the separated configurations. Thus
both ranks persist at one sufficiently small mesh. At side $s$ the conditional mean of one real reading is
$(1-\theta)\alpha u_0\Phi(\omega_D)/\ell_P(s)$, with independent
noises at distinct cells. Continuous truncations converge
in ordinary second norm and hence after prediction.

Dilate the grid of side $s$ to unit size. The comparison sphere
now has radius $1/s$. Apart from a nonzero scalar for each list,
\eqref{eq:physicalcolumns} multiplies the interior projection at
energy $\nu$ by $s^{-\nu}$. The exterior functional gains $s^\nu$.
Indeed for $v\in H_\nu$,
\[
      r^{-\nu}\E_P[v_r\mid\mathcal G_{1/s}]
                             =s^\nu v_{1/s}
\]
by Lemma~\ref{lem:spheregerm}, and the tested signals are all
outside this sphere. Thus $h\mapsto(a_\nu(h))_{\nu<d}$ on
cylinders is onto, and the functionals
$v\mapsto\pi[\overline h\, b_\nu v]$ separate $H_\nu$.

\paragraph{Passage to the connected norm.}
For a cylinder $h$ apply \eqref{eq:gridsecond} to both sides
of $U^{j+1}h=U^j(Uh)$, using $Uh\in\mathcal B_{\gamma'}$.
Compare powers $B^{-j\nu}$ in increasing energy. Injectivity of
$b_\nu$ and density give $a_\nu U=B^{-\nu}a_\nu$, so
$Y_d=\bigcap_{\nu<d}\ker a_\nu$ is invariant. Applying
\eqref{eq:gridsecond} to $Uh$ at $j-1$ replaces $\|h\|_{\gamma'}$
by $C\|h\|_\gamma$ for $j\ge1$.

Compactness of $U$ gives, for every $\epsilon>0$,
\begin{equation}\label{eq:gridcompact}
       \|Uh\|_\gamma\le\epsilon\|h\|_\gamma+C_\epsilon\|Uh\|_2 .
\end{equation}
Otherwise some unit vectors $h_n$ would have $\|Uh_n\|_2\to0$
and $\|Uh_n\|_\gamma>\epsilon$. A convergent image subsequence
would give a nonzero continuous function vanishing almost surely,
contrary to full support.

For $h\in Y_d$ the second norm estimate gives
$\|U^j h\|_2\le C_d B^{-jd}\|h\|_\gamma$. Apply
\eqref{eq:gridcompact} at each step with $\epsilon=B^{-d}/2$.
Multiplying by $B^{d(j+1)}$ gives a geometric recursion, hence
$\|U^j|_{Y_d}\|\le C'_d B^{-jd}$.

For $\nu<d$ choose a cylinder $h$ with $a_\nu h=v\in H_\nu$
and all other columns below $d$ zero. Then $(B^\nu U-1)h\in Y_d$.
Successive differences of $B^{j\nu}U^j h$ thus have norm
$O_h(B^{-j(d-\nu)})$. The limit in $\mathcal B$ is $b_\nu v$
by \eqref{eq:gridsecond}, an eigenvector with the same columns as
$h$ below $d$. These lifts are bounded by finite dimensionality.
Subtracting them leaves $Y_d$, giving \eqref{eq:gridpower} and,
since $d$ is arbitrary, the spectrum and \eqref{eq:columnid}.
Prediction respects the stated symmetries.
\end{proof}

\section{Recovering spin moments}
\label{sec:abequations}

\begin{theorem}[Recovering spin moments]\label{thm:abfixed}
Near $s_*$ there is an analytic $\pi(s)\in\mathcal B^*$ with
$\pi(s)1=1$, $\pi(s)U_s=\pi(s)$ and $\pi(f(Q))=\pi_Q$ for
nearby conformal laws $Q$. On this same neighbourhood the spin
dimension and all moments of fixed finite arrays on aligned
principal grids extend analytically in $s$. A common translation
is allowed. Use unit variance at side one and retain that unit
at every size.
\end{theorem}
\begin{proof}
By \eqref{eq:gridpower} at $d=\Delta(P)$ and
Lemma~\ref{lem:firststates}, $U_{s_*}^j$ tends to projection on
the constants with error $O(B^{-j\Delta(P)})$ in operator norm.
On the quotient by constants choose a power of norm below $1/4$.
On a smaller complex neighbourhood the same power of $U_s$ has
quotient norm below $1/2$. Thus $U_s^n$ costs $C q_1^n$ there
modulo constants, $q_1<1$. Evaluate $U_s^n h$
at a fixed configuration. Since $U_s1=1$, successive values differ
by at most $C' q_1^n\|h\|_\gamma$. Their limit is analytic in dual
norm and invariant, uniquely so at mass one by the contraction.
Use Lemma~\ref{lem:abtest} for actual fixed laws.

For an ordered array $I=(i_1,\ldots,i_m)$ of distinct sites and
$w\in\mathcal Y^I$, write $z^{[b]}$ for $z$ with the entries
$i_b,\ldots,i_m$ replaced by their values in $w$. For
$s\in\mathcal B$, $\rho\in\mathcal B^*$ set
\begin{equation}\label{eq:abremove}
   p_I(s,\rho;w)=\rho\!\left[
        \exp\left(\sum_{b=1}^m (\tau_{i_b}s)(z^{[b]})\right)\right].
\end{equation}
For actual $s=f(Q)$ and $\rho=\pi_Q$ this is the density of
the observations in $I$ relative to $\nu^I$. Indeed condition out
$i_1,\ldots,i_m$ in order. Each step substitutes the remaining
integration variables in all preceding factors, giving exactly
the indicated suffixes.

The map $(s,\rho)\mapsto p_I$ is analytic into $C(\mathcal Y^I)$
and linear in $\rho$. Translation costs $e^{\gamma|i|_1}$ by
adjoining a path. Substitution at fixed $w$ contracts the norm
and is continuous in $w$ by cylinder approximation. Thus the
algebra exponential converges in $\mathcal B$ uniformly in $w$
on bounded balls. The order in \eqref{eq:abremove} is fixed when
the inputs are varied away from actual laws.

For signal $x_i=u\Phi(\omega_{D_i})/\ell_Q(1)$ put
\[
     r(t,y)=\frac{e^{-t^2/(2\alpha^2)}}{1-\theta}
                   \big(e^{ty/\alpha}-\theta e^{8t^2/\alpha^2}\big).
\]
This is \eqref{eq:abinverse} in one variable applied to the
exponential with multiplier $1/\alpha$. Direct normal integration
gives conditional mean $e^{t x_i}$ at fixed spins. Thus integrating
$\prod_{i\in I}r(t_i,y_i)$ against $p_I(s,\pi(s))\,d\nu^I$ gives
the generating function in signal units on conformal laws. It is
analytic in $s$ and entire in the $t_i$ by the normal tails.
Divide each signal by the analytic square root of its one-site
second moment, positive at the base, which recovers the gain $u$
on actual conformal laws. At conformal laws $\lambda_{\rm ch}=B^{\Delta_Q}$,
so the dimension is $\log\lambda_{\rm ch}/\log B$. Multiply a moment
of order $q$ by $\lambda_{\rm ch}^{jq}$ for mesh $B^{-j}$.
For mixed principal sides subdivide first to a common such mesh
by \eqref{eq:exactsubdivision}, allowing repeated sites.
\end{proof}

%% file: 40-linear.tex
\chapter{Linearization at one conformal law}\label{ch:linear}
\begin{chapterguide}
The derivatives \eqref{eq:audstep} and \eqref{eq:gridDU} use the
same observation operator. For the dimension-three projection see
\eqref{eq:gridframe}. Lemma~\ref{lem:gridsum} gives summability
before spatial averaging in Theorem~\ref{thm:gridresponse}.
Theorem~\ref{thm:gridtangent} then separates the variations by
finitely many moments.
\par\smallskip
\road{sec:ausystem}{Identities at finitely many scales}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:sepobservations}{Several separated observations under one change of scale}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:columns}{Radial columns and the frame at three}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:audstep}{Differentiating the actual change of scale}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:gridresponse}{A sum of covariances on the original observation grid}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:gridtangent}{The rank at dimension three from a single step}.
\end{chapterguide}

\section{Identities at finitely many scales}
\label{sec:ausystem}

Fix a conformal law $P$ and use its chart at both ends of
$B=K^l$. Write $s_*=f(P)$, $\pi_*=\pi=\pi_P$,
$\mathcal B=\mathcal B_\gamma$, $U=U_{s_*}$. We linearize in
the space of observations. To ensure that the directions being
tested respect the spin measurements, we impose the identities of
actual data on every fixed finite set of levels.

Use the group $\mathcal G$ and the averaged test operator
$L_s$ of \sect{sec:gridspectrum}.
\subsection{The variables and the identities}

At level $j\in\Z$ use length $K^j$ and state
\[
         \mathbf a_j=(s_j,\rho_j)\in\mathcal B\times\mathcal B^*
           \quad\text{near }\mathbf a_*=(s_*,\pi).
\]
On actual data these entries are the conditional log density and
the unconditional observation law. Work over the reals, using
complex extensions for analyticity. Each function need only be
defined near the base in the finitely many variables it uses.

Read a continuous cylinder $h$ by $\rho_j h$. For a test on a
finite array $I$ use also the integrated rule
\[
      \int h(w)\, p_I(s_j,\rho_j;w)\,\dd\nu^I(w)
\]
of \eqref{eq:abremove}. This rule is analytic for every
$h\in L^1(\nu^I)$. It applies also to analytic integrands
locally bounded by $C\exp(c_0\sum_i y_i^2)$, $c_0<1/32$,
by normal tails and Cauchy's formula. The two rules agree on
actual laws for bounded continuous cylinders. Use the integrated
rule to recover the gain $u_j$ by the one-cell second moment
as in Theorem~\ref{thm:abfixed}.

In particular use the products of \(r(t_i/u_j,y_i)\)
of Section~\ref{sec:abequations}. This gives the
entire generating function \(M_j(t)\) of the
unit-variance principal averages in any fixed list
of distinct cells at level \(j\), on actual data.
The coefficients with repeated indices give
the corresponding moments. Define \(b_j\)
by taking the log of the positive second norm
of the average on the \(J^3\) retained children
of one \(K\)-cell, computed from \(M_j\).
Put \(c_0^{\rm len}=0\) and \(c_{j+1}^{\rm len}-c_j^{\rm len}=b_j\).
On actual data \(c_j^{\rm len}\) is the log ratio of the spin
units \(\ell(K^j)/\ell(1)\), equal to \(-j\Delta\log K\) at the base.

An \emph{identity} is a scalar real analytic germ at the constant
sequence $\mathbf a_*$ in finitely many of the variables. We require
vanishing on both conformal and lattice data.
\begin{enumerate}
\item At each sufficiently close conformal limit in the chart,
take the same state at every level.
\item On the cubic lattice based at $K^n$, take the indicated
levels $n+j$. Require vanishing for all sufficiently large $n$
when the corresponding laws are sufficiently close to $P$
and the states lie in the prescribed neighbourhood.
\end{enumerate}
Both the threshold on $n$ and the neighbourhood may depend on
the germ. We use three families of identities, together with their
linear combinations and analytic multiples. Vector identities are
read componentwise.
\begin{enumerate}
\item Normalization, the equation at the
configuration \(w^*\) fixing the unit, the
one-site conditioning identities tested against continuous
cylinders, agreement of the two rules on these cylinders and
invariance of $\rho_j$ under $\mathcal G$.
\item The exact changes of size of the averages
by subdivision, including all moment identities
and symmetries in the spin variables. Translation
and reflection use aligned grids. In particular
a change of level on a cell average has the
scalar factor given by the \(c_j^{\rm len}\).
For specified labels $f_i$ and real frequencies $t_i$, evaluate
$\prod_i\1_{\{f_i\}} e^{\mathrm i t_i y_i}$ by the integrated
rule. Equate the answer to the spin expectation of the product of
\begin{equation}\label{eq:labelfourier}
 F^{\rm fin}_{f_i}(x_i)
  \left[(1-\theta)e^{-t_i^2/2} e^{\mathrm i t_i\alpha x_{i,0}}
                   +\theta e^{-8t_i^2}\right]
\end{equation}
over these sites, by \eqref{eq:abreading}. Here $x_i$ is the
signal vector at site $i$ in units with gain $u_j$. Expand
the finite Fourier sums and subdivide on one common finer
principal grid at level $h$. Each term uses $M_h$ evaluated
at an argument depending analytically on $u_j$ and
$c_h^{\rm len}-c_j^{\rm len}$.
\item The step identities
\begin{equation}\label{eq:aualljumps}
          s_{j+l}=T(s_j),\qquad
          \rho_j h=\rho_{j+l}U_{s_j}h,\qquad h\in\mathcal B .
\end{equation}
Use Theorem~\ref{thm:aboperator} and Lemma~\ref{lem:abtest}.
The multiplier for this step is
$\lambda_{\rm ch}(s_j)=(u_{j+l}/u_j)\exp(c_j^{\rm len}-c_{j+l}^{\rm len})$.
\end{enumerate}
For lattice fields these statements use the
exact step observations. All offsets and
refinements in an individual identity are fixed
as \(n\) increases. The relevant mesh sizes
are then integral in the lattice, including
the finite subgrids used in each calculation.
There is no assertion of full continuous
translation symmetry on a finite lattice.

\subsection{Linearization across all levels}
Choose $\eta>0$ so small that $q_1K^{\eta l}<1$ for the quotient
contraction in the proof of Theorem~\ref{thm:abfixed}, and so that
there is no radial energy in $[3-3\eta,3+3\eta]$ other than three.
Use Theorem~\ref{thm:counting}. Also take $\eta$ smaller
than $\min(p_--1,\zeta,1/4)$ with $\zeta$ from
\eqref{eq:mixedminor}. This one choice works for the projection
estimate and for summation at the marks.
\begin{definition}\label{def:aulinear}
A variation is a sequence of pairs
\(\dot{\mathbf a}_j=(g_j,p_j)\) in the real spaces above
such that
\begin{equation}\label{eq:auvar}
     \|g_j\|_\gamma+\|p_j\|_{\mathcal B^*}
                   \le C K^{\eta |j|},\qquad
     D R(\mathbf a_*)[\dot{\mathbf a}]=0
                \quad\text{for every identity } R .
\end{equation}
Here \(\mathbf a_*\) in an identity denotes its constant
assignment. Write \(v_j=\dot{\log u_j}\) and
\(d_j=\dot c_j^{\rm len}\).
\end{definition}

In bounds on variations take $C$ proportional to the growth
norm in \eqref{eq:auvar}. Translation by an integer number of levels
preserves the class of variations, since the
defining actual identities are valid also on
rebasing the whole experiment. We will show
that every such variation is constant as a
sequence of pairs. The scalars \(d_j\) need
not be constant because their origin was
fixed at level zero.

\section{Several separated observations under one change of scale}
\label{sec:sepobservations}
To differentiate $U_s$ we need to control two simultaneous
insertions. Later we will use any fixed number of insertions,
including lists near widely separated vertices. We prove the
estimate once, at the step $B=K^l$ of Lemma~\ref{lem:abtest}.
Use $\mathcal B(a)=\mathcal B_\gamma(a)$ and
$\bar a=\lfloor a/B\rfloor$ as in \sect{sec:localderivatives}.
An unrooted constant can always be charged to one
cell.
At any fixed finite list of vertices products of tests
are legitimate in the original rooted space, by adding
paths to zero. The following estimate avoids charging
long paths at every step.

\begin{lemma}[Separated roots]\label{lem:seproots}
For $q$ tests $h_i\in\mathcal B(a_i)$
and $s$ in a fixed small complex ball at $s_*$ write
\begin{equation}\label{eq:sepcluster}
    U_s\left(\prod_i h_i\right)=
       \sum_{\mathcal P}\prod_{D\in\mathcal P}
                                  C_D(s;(h_i)_{i\in D}),
\end{equation}
the sum being over set partitions, with
$C_{\{i\}}=U_s h_i$. The factors can be taken
multilinear, analytic in $s$, with
\begin{equation}\label{eq:seproot}
  \|C_D\|_{\mathcal B(\bar a_j)}
       \le C_q e^{-3b\ell(\{\bar a_i:i\in D\})}
                   \prod_{i\in D}\|h_i\|_{\mathcal B(a_i)}
                    \qquad (j\in D).
\end{equation}
The constants do not depend on the locations.
The operator commutes with translation by $B a$
on the input and $a$ on the output.
\end{lemma}

\begin{proof}
In Lemma~\ref{lem:localderivatives} insert
$\prod_i(1+z_i h_i)$ at the specified sites. For $C_D$ take
the coefficient of $\prod_{i\in D}z_i$ in the limiting logarithm.
Exponentiating and extracting the coefficient of $\prod_i z_i$
gives \eqref{eq:sepcluster}. Indeed at finite volume the integral
with all factors divided by the one without them has coefficient
equal to the ratio with the product test inserted. This passes
to the limit by the same lemma. The estimate \eqref{eq:seproot}
follows from \eqref{eq:localderivatives} by multilinearity.
Translate the fine sites by $Bv$ and the coarse sites by $v$.
The reference law, the averages in \eqref{eq:abinput} and the
inverses \eqref{eq:abinverse} transform together. The auxiliary
order of reveals in \sect{sec:abtrees} can be translated too.
For the limit it makes no difference that the exhausting cubes
have moved, by stabilization on fixed supports and the uniform
tail in \eqref{eq:clusterbudget}. Thus $U_s\tau_{Bv}=\tau_v U_s$
even for complex perturbations. This uses no rotation symmetry of $s$.
\end{proof}

\begin{corollary}\label{cor:sepproduct}
For $p$ successive operators at
any inputs in this ball apply their product to
$\prod_{i=1}^q h_i$. If the final roots
$\lfloor a_i/B^p\rfloor$ lie within distance $D_0$
of zero, the result has norm at most
\begin{equation}\label{eq:sepproduct}
          C_{D_0,q}\, C_q^p\prod_i\|h_i\|_{\mathcal B(a_i)}
\end{equation}
at zero. If we restrict the first partition
to those that merge at least two sites, the
bound has the extra factor
$\exp(-c\min_{i\ne j}|\bar a_i-\bar a_j|)$.
For a single test the restricted sum is zero.
Both estimates apply to the analytic dependence
on all the level inputs. On a smaller ball they
also bound differences with an additional factor
$C\max_i\|s_i-s'_i\|$, up to the analogous changes
in the tests.
\end{corollary}

\begin{proof}
At every merge retain one of the roots. Repeated
integer division with floor gives the indicated
final location, even for negative indices. There
are at most $q$ factors and a bounded number of
partitions at each step. Apply
\eqref{eq:seproot} successively and pay the
bounded cost of joining the final roots to zero.
The difference estimate follows by Cauchy's
formula on the product ball with the maximum norm.
\end{proof}

\section{Radial columns and the frame at three}
\label{sec:columns}
Use the columns $a_\nu$ of \eqref{eq:physicalcolumns}, putting
$a_\nu=0$ at missing energies. For a cylinder $h$ supported
in the ball of radius $m$ about the vertex, prediction on a
sphere of radius $2(m+1)$ gives
\[
                    \|a_\nu(h)\|\le [2(m+1)]^\nu\|h\|_\infty .
\]
On all of $\mathcal B$ we have $a_\nu U=B^{-\nu}a_\nu$
by \eqref{eq:columnid}.

Through energy three, each $\mathcal G$-invariant vector is
a scalar primary. Indeed $K_i$ lowers energy by one and reverses
point parity. Its image is spin-even and point-odd of energy at
most two, hence zero by Lemma~\ref{lem:oddenergy}. In each
coordinate plane the rotation weights are integers of absolute
value at most three by \sect{sec:generatorsradial}. A quarter
turn fixes only weight zero. Thus the vector is fixed under all
rotations in these planes and hence under $O(3)$, since the
group also includes a reflection.

Let $\Pi$ be the projection onto invariants, $k=k(P)$ their
multiplicity at three, and $s$ a conditional near $s_*$. For
$L_s$ on invariant tests take the resolvent projection $P_s$ on
a small circle about $\rho=B^{-3}$, extended by first applying
the group average. By the Neumann series on this circle, $P_s$
is analytic near $s_*$. It has rank $k$ by continuity, allowing
$k=0$. Use the analytic frame
\begin{align}
     P_s&=E_s u_s,\qquad u_s E_s=1,\qquad
      R_s=u_s L_s E_s,\notag\\
     L_s E_s&=E_s R_s,\qquad u_s L_s=R_s u_s,\qquad
                                     R_{s_*}=\rho\,1 .
                                           \label{eq:gridframe}
\end{align}
Use \eqref{eq:columnid} to normalize $u_*=\Pi a_3$ in
orthonormal physical coordinates. Choose $k$ fixed cylinder
lifts of this basis, project them by $P_s$ to get $E_s$
and put $u_s=(u_*E_s)^{-1}u_*P_s$.

\subsection{Translations of columns}

\begin{lemma}[Translation of a radial projection]\label{lem:gridordinary}
Write $\tau_v$ for translation of a test from zero to $v\in\Z^3$.
For $h\in\mathcal B$ and every energy $\nu$,
\begin{equation}\label{eq:translatecolumn}
       a_\nu(\tau_v h)=
          \sum_{j=0}^{\lfloor\nu\rfloor}
                      \frac{(v\cdot P)^j}{j!}\,a_{\nu-j}(h),
\end{equation}
where $P$ in $v\cdot P$ denotes the translation generators.
\end{lemma}

\begin{proof}
For a point list its column at $\nu$ is the energy-$\nu$
component of \eqref{eq:stressY}. Thus \eqref{eq:translatecolumn}
is \eqref{eq:translatefields} at this energy.

Integrate first against smooth spin tests in a fixed ball.
The identity then holds for smear polynomials by the integrability
in Lemma~\ref{lem:spheregerm}. For a cylinder the noise average
is an ordinary local $L^2$ variable. Approximate it in that norm
by these polynomials with one common ball, using a larger $R$
to enclose its translates as well. Translation is isometric
and prediction is contractive. This gives the identity on
cylinders, and \eqref{eq:columnid} and boundedness of $\tau_v$
give it on $\mathcal B$.
\end{proof}

Projecting \eqref{eq:translatecolumn} onto invariant vectors gives
\begin{equation}\label{eq:primaryrow}
             \Pi a_\nu\tau_v=\Pi a_\nu,\qquad 0\le\nu\le3 .
\end{equation}
Indeed $P_i^*=K_i$, and every such vector is primary. We will
need this identity for arbitrary tests, including those without
any symmetry. Its extension to higher Taylor orders at energy
three is Theorem~\ref{thm:gridtranslation}.

\section{Differentiating the actual change of scale}
\label{sec:audstep}
We need the infinite-grid version of \eqref{eq:abinput}.
For a cylinder $h_S$ use the same reference $\varpi$ and put
\[
 V_i h_S=\begin{cases}
      \mathcal B_i^S h_S&i\in S,\\
      0&i\notin S.
    \end{cases}
 \qquad V=V_0,\qquad V_i=\tau_i V\tau_{-i}.
\]
By \eqref{eq:blockdifference} this definition is independent
of the declared support and extends by uniform approximation.
It has norm at most two both in supremum and in each connected
norm, since it preserves supports. Every symmetry preserving the
reference laws transports $V_i$ to the operator at the image site.

For $h\in\mathcal B_{\gamma'}$ with the stronger exponent of
Lemma~\ref{lem:abtest}, decreased if needed, put
\[
                 \mathcal D h=\sum_{k\in\Z^3} V\tau_k h .
\]
On $h_S$ only $k\in-S$ enter. By \eqref{eq:blockdifference},
\begin{equation}\label{eq:auallocate}
     \mathcal D h_S=\sum_{i\in S}\tau_{-i}V_i h_S,\qquad
     \sum_{i\in S}V_i h_S=h_S-\int h_S\,\dd\varpi^{\otimes S} .
\end{equation}
Each translated support in the first sum contains zero,
so its absolute cost in $\mathcal B$ is at most
$2|S| e^{\gamma|S|}\|h_S\|_\infty$. The stronger exponent
gives convergence. Norms without exponents use $\gamma$.

\begin{proposition}\label{prop:audstep}
There exists an analytic
\(H_s\in\mathcal B_{\gamma'}\) such that
for all \(g\in\mathcal B\)
\begin{equation}\label{eq:audstep}
 V DT(s)g=
       \mathcal D\left(\sum_{i\in\{0,\ldots,B-1\}^3}
                      U_s\tau_i Vg + (D\lambda_{\rm ch}(s)g)H_s\right).
\end{equation}
Here \(U_s\) is the operator before averaging
and \(\lambda_{\rm ch}(s)\) is the scalar in the
proof of Theorem~\ref{thm:aboperator}.
Write $D_k U_s$ for the derivative obtained by varying only
the multiplier in output block $k$ at the common value
$\lambda_{\rm ch}(s)$.
For any $g,h\in\mathcal B$ and all $s$ in the neighbourhood,
the full derivative satisfies
\begin{align}
 DU_s[g]h
   &=\sum_{a\in\Z^3}
        \big[U_s(h\,\tau_a Vg)-(U_s h)(U_s\tau_a Vg)\big]\notag\\
   &\hspace{3em}+(D\lambda_{\rm ch}(s)g)\sum_{k\in\Z^3} D_k U_s h ,
                                                       \label{eq:gridDU}
\end{align}
both series converging absolutely in $\mathcal B_{\gamma'}$.
For an actual step from $s$ to $s'=T(s)$ we also have
\begin{equation}\label{eq:gainsite}
 \E_{s'}[D_k U_s h+(U_s h)\tau_k H_s\mid w_{\ne k}]=0
\end{equation}
under the actual output law. If the next step from $s'$ to
$T(s')$ is also in the chart, then
\begin{equation}\label{eq:auzeroH}
                  U_{s'} H_s=0 .
\end{equation}
\end{proposition}

\begin{proof}
First treat the coarse multiplier as an independent parameter
at each cell, with common initial value $\lambda_{\rm ch}(s)$.
Write $H_s$ for the derivative of the log numerator of
\eqref{eq:abpartition} in the multiplier at zero, in the limit
of Lemma~\ref{lem:localderivatives}. This is the third operation
there with coefficient divided by $\lambda_0$. At $k$ the
derivative is $\tau_k H_s$ by translation.
The mixed coefficient with a test $h$ at zero, divided by the
same factor, is $D_k U_s h$. Thus $H_s$ is analytic in $s$ in
the stronger norm, and
\[
            \|D_k U_s h\|_{\gamma'}\le
                       C e^{-c|k|}\|h\|_\gamma .
\]

\paragraph{Differentiation in the input.}
Write $g$ for the direction at $s$. The term at fine site
$a=Bk+i$ inserts $\psi^g_{a,D}$ in the numerator. In the limit
this is the test $\tau_a Vg$. Indeed \eqref{eq:abinput} gives
that term on each fixed connected support once $D^f$ contains
the translate, by restriction. The corresponding logarithmic derivative with the
multiplier held fixed is therefore
\[
                     U_s\tau_a Vg=\tau_k U_s\tau_i Vg.
\]
With a further test $h$ at zero the mixed coefficient is
$U_s(h\,\tau_a Vg)-(U_s h)(U_s\tau_a Vg)$, by taking the
coefficient in the logarithm as in Lemma~\ref{lem:seproots}.

For $V DT(s)g$ we may apply $V$ directly to the differentiated
log numerator. The reference denominator is fixed, and both
the term with the origin fixed and the log normalization are
independent of the outcome there. Hence only terms meeting the
origin survive. For $DU_s[g]h$ the test itself marks the origin.
In both cases \eqref{eq:localderivatives} bounds a fine
contribution by $C e^{-c|\bar a|}\|g\|_\gamma$ in the stronger
norm, with a further $\|h\|_\gamma$ in the second case.
The same decay holds for a coarse change at $k$ with $k$ in
place of $\bar a$. The bounds are uniform before taking $D$ to
the whole grid, so we may differentiate at every site and sum.
This proves \eqref{eq:audstep} and \eqref{eq:gridDU} by the chain
rule, for arbitrary $g$ in the analytic extension.

\paragraph{The conditional mean at one output.}
To prove \eqref{eq:gainsite} keep all output values except
$w_k$ fixed. Write $Z$ for the finite numerator in
\eqref{eq:abpartition} and $Z^h$ for the same expression with
the fine test $h$ inserted. Use \eqref{eq:inverseone} before
differentiating. The integral of $Z^h$ against $\nu(\dd w_k)$
is independent of the multiplier at $k$. Thus
\[
 0=\frac{\int D_k Z^h\,\dd\nu(w_k)}{\int Z\,\dd\nu(w_k)}
   =\int\left[D_k(Z^h/Z)+(Z^h/Z)D_k\log Z\right]
          \frac{Z\,\dd\nu(w_k)}{\int Z\,\dd\nu(w_k)} .
\]
At the actual parameters $Z>0$ by Lemma~\ref{lem:removeoutside}.
Take first the exterior cutoff and then the box to infinity.
The probability in this display tends uniformly in density
to the actual one-site conditional by \eqref{eq:removeoutside}
applied to changes of the outcome at $k$. The ratios and
derivatives in brackets converge uniformly by
Lemma~\ref{lem:localderivatives}, with a test and multiplier
mark together for the mixed derivative.
For the first limit at fixed $D$ divide $Z$ and $Z^h$ by
the same unperturbed integral in \eqref{eq:abpartition}.
It is independent of the multiplier change at $k$. The
fixed-volume majorant after \eqref{eq:abmarkbound} is
uniform in the exterior cutoff. Cauchy's formula thus passes
the derivatives to the limit, where the connected expansion
gives nonvanishing and bounds independent of $D$ for
the displayed ratios. This gives
\eqref{eq:gainsite}.

Take $h=1$. Its image is one for any multiplier at $k$,
so $\tau_k H_s$ has mean zero given all other readings.
The block with lower corner zero at this
output size is a corner child of a block at
the \emph{next} size. Its reading is absent
from every inverse in that next step, by
the strict clearance of the active columns.
Thus the inner integral on the right of
\eqref{eq:abtestlaw} for the next step
is independent of that reading. It is
integrable by the one-step estimates.
This gives \eqref{eq:auzeroH} by continuous
testing and full support.
\end{proof}

\section{A sum of covariances on the original observation grid}
\label{sec:gridresponse}

Here we prove the two facts about linearization
needed in the graph and the metric. Only the
ordinary law $P$ is involved. Write $\pi=\pi_*$ and $U=U_{s_*}$
and keep $V$ from \sect{sec:audstep}. All radial coefficients
use spheres centred at the vertex.

Consider a sequence of first variations
$(g_j,p_j)$ of the conditional and probability
functional respectively, with
\begin{align}
 \|g_j\|_\gamma+\|p_j\|_{\mathcal B^*}
                   &\le C K^{\eta |j|},\qquad j\in\Z,\notag\\
 g_{j+l}&=DT(s_*)g_j,\qquad p_j1=0,\qquad
 p_j h=p_{j+l}U h+\pi\big(DU_{s_*}[g_j]h\big).
                                                   \label{eq:gridlinear}
\end{align}
Assume $p_j$ is $\mathcal G$-invariant. Here $DU$
includes the change of the multiplier. Choose
$\eta>0$ sufficiently small for the gaps around
three and for $q_1 K^{\eta l}<1$ in the quotient
estimate of Theorem~\ref{thm:abfixed}. At first no
changes of size other than the one step $B=K^l$
are needed. Define
\[
       f_j=\frac1{|\mathcal G|}\sum_{\sigma\in\mathcal G}
                         \sigma Vg_j-\pi(Vg_j).
\]
Use $a_\nu$ for the physical column at energy $\nu$
and $\Pi$ for projection on the invariant vectors.

Call a test $F\in\mathcal B$ admissible here if
$\Pi a_\nu(F)=0$ for $0<\nu<3$. By \eqref{eq:primaryrow}
all translation differences are admissible.

\begin{lemma}[Summation before spatial averaging]\label{lem:gridsum}
For spin-even $h\in\mathcal B$ and admissible $F$, the sum
\[
       \mathfrak C_h(F)=\sum_{i\in\Z^3}
                  \operatorname{Cov}_\pi(h,\tau_i F)
\]
converges absolutely and defines a bounded bilinear form on these
spaces. For every $g\in\mathcal B$ and $k\in\Z^3$,
\begin{equation}\label{eq:griddifference}
                    \mathfrak C_h((\tau_k-1)g)=0 .
\end{equation}
\end{lemma}

\begin{proof}
Retain the centred spin-even part $F_+$ of $F$ and set
$p=2\Delta>1$. For $0<\nu<1+p$ the vector $a_\nu(F_+)$ is
$O(3)$-invariant by Lemma~\ref{lem:oddenergy}. Thus
$a_\nu(F_+)=\Pi a_\nu(F)=0$ by admissibility, since $\Pi$
includes spin reversal and $1+p<3$. The centred test therefore
has zero columns below $\sigma=1+p$. For centred spin-even
cubic invariant input the same reasoning gives $\sigma=3$.

Take $h$ a cylinder on a cube of radius $m\ge1$ about zero.
We claim for $R=|i|\ge C_0m$ that
\begin{equation}\label{eq:griddecaypair}
       |\operatorname{Cov}_\pi(h,\tau_i F)|
           \le C\|F\|_\gamma\, R^{-\sigma}(m/R)^p\,\pi|h|.
\end{equation}
Choose a fixed small $c>0$. Retain the components of $F$ with
signals inside the ball of radius $cR/2$, centring each separately.
Terms reaching further cost $C e^{-c'R}\|F\|_\gamma$ in supremum
and in each fixed column, by the polynomial column bound in
\sect{sec:columns} and connectedness. Integrate out the noises
of the retained part and predict it on the sphere of radius $cR$.
Its second norm is at most $C R^{-\sigma}\|F\|_\gamma$. Indeed all
columns below $\sigma $ are exponentially small by subtraction. At
energies at least $\sigma $, a component supported at radius $n$ costs
$C((1+n)/R)^\sigma $ times its supremum by prediction from an enclosing
sphere. Sum with the exponential weights. For $\sigma=3$ this also
gives an error $C R^{-3-\xi}\|F\|_\gamma$ after removing the
energy-three projection, if $3+\xi$ lies below the next energy.

Translate this prediction to $i$. It gives the same pairing with
$h$ by the germ Markov property and independence of the noises
on the two regions. Apply the two-cube estimate
\eqref{eq:evenwindowslimit} with radii $O(m)$ and $2cR$.
It gives the factor $C(m/R)^p\pi|h|$ against the first norm of
the prediction. This proves \eqref{eq:griddecaypair}, absorbing
the omitted exponential tail.

Since $\sigma+p\ge1+2p>3$, the sum beyond $L\ge C_0m$ costs
$C\|F\|_\gamma m^p L^{3-\sigma-p}\pi|h|$. The inner $O(m^3)$ terms
each cost $C\|F\|_\gamma\pi|h|$. Sum over a connected decomposition
of $h$, taking the even part term by term. This proves the norm
assertion. For $k\ne0$ sum the differences in \eqref{eq:griddifference}
along each coset of $\Z k$. They telescope to zero because
$\operatorname{Cov}_\pi(h,\tau_i g)\to0$ as $|i|\to\infty$ for
every $g$, by finite approximation and \eqref{eq:evenwindowslimit}.
Absolute convergence of the differences justifies this order.
\end{proof}

\begin{theorem}[Response on a uniform grid]\label{thm:gridresponse}
There is no component of $f_j$
at energies below three. Its column
$A_j=a_3(f_j)=\Pi a_3(Vg_j)$ satisfies $A_{j+l}=A_j$.
For $h\in\mathcal B$,
\begin{equation}\label{eq:gridresponse}
      p_j h=\sum_{i\in\Z^3}\operatorname{Cov}_\pi
                                      (h,\tau_i f_j).
\end{equation}
The series converges absolutely. For a continuous
cylinder in a cube of radius $m\ge1$ about zero,
\begin{align}
 \sum_i|\operatorname{Cov}_\pi(h,\tau_i f_j)|
        &\le C K^{\eta |j|} m^3 \pi|h|,\notag\\
 \sum_{|i|>L}|\operatorname{Cov}_\pi(h,\tau_i f_j)|
        &\le C K^{\eta |j|}(m/L)^{2\Delta}\pi|h|,
                    \qquad L\ge C_0 m .           \label{eq:gridrelative}
\end{align}
In particular the derivative on a finite array
has a density with respect to its probability law,
bounded in absolute value by $C K^{\eta |j|}m^3$.
\end{theorem}

\begin{proof}
Fix $0<\nu\le3$ and write $u=\Pi a_\nu$.
Use Proposition~\ref{prop:audstep} at the base law.
Write $\dot\lambda_j=D\lambda_{\rm ch}(s_*)g_j$, $H$ for
the log numerator derivative with respect to
the multiplier in the single coarse block zero,
and put $C_B=\{0,\ldots,B-1\}^3$. Then
\begin{align}
  F_j&=\sum_{c\in C_B} U\tau_c Vg_j+\dot\lambda_j H,\qquad UH=0,\notag\\
  Vg_{j+l}&=\mathcal D F_j,\qquad
                   \mathcal D h=\sum_{i\in\Z^3} V\tau_i h .
                                                   \label{eq:gridallocate}
\end{align}
The first sum has the stronger connected norm.
For each component $h_S$, \eqref{eq:auallocate} and
\eqref{eq:primaryrow} give $u\mathcal D h_S=u h_S$ since $u$
kills constants. Sum using the stronger norm. As $uU=B^{-\nu}u$
and $UH=0$, we have $uH=0$. Apply $u$ to \eqref{eq:gridallocate}
and use \eqref{eq:primaryrow} again to obtain
\[
                u Vg_{j+l}=B^{3-\nu}u Vg_j.
\]
Forward growth excludes every $0<\nu<3$
by discreteness and the choice of $\eta$.
The constant was subtracted. At three this
is the asserted periodicity. The invariant
vectors there are scalar primaries by \sect{sec:columns}.

At the base the two applications of \eqref{eq:gainsite}, to
$h$ and to the constant test, give
\begin{equation}\label{eq:gridgain}
           \pi(D_k U h)=-\pi[(Uh)\,\tau_k H],\qquad \pi H=0.
\end{equation}

\paragraph{Summing the derivative.}
Put $P_j h=\mathfrak C_h(f_j)$ for any $h$. At each site
only its spin-even part contributes. Thus \eqref{eq:griddecaypair}
with $\sigma=3$ gives \eqref{eq:gridrelative} before any spatial
averaging, since $\|f_j\|_\gamma\le C K^{\eta |j|}$. In particular
$\|P_j\|\le C K^{\eta |j|}$. Permutation of the displacements
makes $P_j$ invariant. Take $h$ invariant for the next calculation.
Each of $Vg_j$, $U\tau_c Vg_j$, $H$ and $F_j$ is admissible
by the column calculation above. Apply $\pi$ to
\eqref{eq:gridDU}, using \eqref{eq:gridgain} and $\pi U=\pi$.
The two products of means in each fine difference cancel.
With $i=Bk+c$ the second covariance uses
$U\tau_i Vg_j=\tau_k U\tau_c Vg_j$. Thus
\[
   \pi(DU_{s_*}[g_j]h)
        =\mathfrak C_h(Vg_j)-\mathfrak C_{Uh}(F_j).
\]
All sums on the right converge absolutely by Lemma~\ref{lem:gridsum}.
For an invariant first argument the sum is unchanged by averaging
the second over $\mathcal G$, since the group permutes the
displacements. Hence the first term is $P_jh$.

In the second term replace $F_j$ by $\mathcal D F_j$. Indeed on
a component $g_S$ this change, up to a constant, is
$\sum_{k\in S}(\tau_{-k}-1)V_k g_S$ by \eqref{eq:auallocate}.
Every difference gives zero by \eqref{eq:griddifference}, and
the stronger norm of $F_j$ permits the sum in $\mathcal B$.
By \eqref{eq:gridallocate} the second term is therefore
$P_{j+l}(Uh)$. We obtain
\[
            P_j h=P_{j+l}(U h)+\pi(DU_{s_*}[g_j]h).
\]
Thus $p_j-P_j$ is propagated by $U$ on
invariant tests and kills constants. After
$n$ steps its value on $h$ costs at most
$C K^{\eta |j|}(q_1 K^{\eta l})^n\|h\|_\gamma$.
It vanishes. Both functionals are invariant
on all tests, so averaging proves
\eqref{eq:gridresponse}. On a fixed array \eqref{eq:gridrelative} extends the sum to
$L^1(\pi)$ by density. When the agreement identity is imposed,
this extension coincides on $L^1(\nu^I)$ with differentiation
of \eqref{eq:abremove}. Indeed both give finite signed measures
with continuous densities against $\nu^I$ by the integrated rule
and equality on continuous tests. For a varying test add the
expectation of its derivative.
\end{proof}

\section{The rank at dimension three from a single step}
\label{sec:gridtangent}

Take the variations of Definition~\ref{def:aulinear}. Differentiating
\eqref{eq:aualljumps} gives \eqref{eq:gridlinear}. Now use the
one-site, gain, cylinder, symmetry and moment identities there.
Subdivision by $K$ will compare consecutive levels, even though
the analytic step covers $l$ levels at once.

\begin{theorem}[The ordinary rank]\label{thm:gridtangent}
Every such sequence is constant,
and the normalized principal moments at level
zero separate the variations. With the physical
normalization in \eqref{eq:gridframe} the map
from the variation to $A_0=u_* Vg_0$ is injective.
More precisely, the derivatives in common spin
units of every principal array of side $K^b$,
$b\in\Z$, are obtained by integrating the same
pair-subtracted insertion of $A_0$.
\end{theorem}

\begin{proof}
First subtract the change of a reference pair. The cancellation
at an isolated spin is the same minor as in \eqref{eq:smalltrace}.
The resulting estimate \eqref{eq:gridnearcell} survives averaging
over descendants, even when several marks occupy one cell. We
can then restore the variance and compare consecutive levels.

Use spin units of variance one in a unit principal cell. Let $F$
be the moment in these units, $Y=(0,e_1)$ and $n=|X|$ even.
Write $A=A_0$ and let $A(z)$ denote the field that prepares
$A$ on the unit sphere about $z$. Define
\begin{align}
 I_s(X)&=\int_{\min_i|z-x_i|>s}
                          \lat{A(z)\phi_X}\,\dd z,\notag\\
 J(X)&=\lim_{s\downarrow0}
              \left(I_s(X)-\frac{n F(X)}{2F(Y)}I_s(Y)\right).
                                               \label{eq:gridtangent}
\end{align}
This is the response \eqref{eq:localrenormalization} in the
present spin unit. Indeed $A$ is invariant under point inversion
and spin reversal, and \eqref{eq:radrepresent} at energy three
gives the local bound required for \eqref{eq:traceholes}.
Use sharp holes there. We must show that the differentiated
grid moments give this same response, including at collisions
created by subdivision.

\paragraph{One sequence of fine levels.}
Fix any target level $b\in\Z$. Use its cell side as length one
and its principal average as the variance unit. Use the
\emph{same} fine levels $j=-ml$ for every $b$, so that
\begin{equation}\label{eq:responserescale}
     a=K^{j-b}=K^{-b}B^{-m}\to0,\qquad
     A_j=A_0,\qquad K^{\eta|j|}=K^{-b\eta}a^{-\eta}.
\end{equation}
The periodicity of $A_j$ suffices, even when $b$ is not a
multiple of $l$. Constants may depend on this fixed $b$.

For a list $Z$ of $n$ cell centres of mesh $a$ in a bounded
region let $F_a(Z),T_a(Z)$ be the moment of the principal
averages and its derivative in the chosen units. At multiplicity
$q$ use $\partial_t^q r(t/u_j,y)|_{t=0}$ with $u_j$ at the
base value. Denote the product times $a^{-n\Delta}$ by $h_Z$.
Then $\pi h_Z=F_a(Z)$. The change of units per spin is
$\exp(c_j^{\rm len}-c_b^{\rm len})/u_j$ on the observed signal.
Thus Theorem~\ref{thm:gridresponse} gives
\begin{equation}\label{eq:gridfine}
 T_a(Z)=n(d_j-d_b-v_j) F_a(Z)+
           \sum_{i\in\Z^3}\pi[h_Z\,\tau_i f_j].
\end{equation}
In particular when a site occurs twice use
the second polynomial there, since squaring
the first would also square the noise. The
polynomial estimate $\pi|h_Z|\le C_n a^{-n\Delta}$
follows from the fixed moments in cell units.

\paragraph{The same subtraction at each vertex.}
For each mark $z_i$ put
\[
   l_i=\max(a,\min(1,\min_{h\ne i}|z_i-z_h|_2)),\qquad
   l_*=\min_i l_i,\qquad W=\prod_i l_i^{-\Delta}.
\]
Fix two cells with centres $Y_a$ at distance one tending to $Y$.
Write
\[
       J_a(Z)=T_a(Z)-\frac{nF_a(Z)}{2F_a(Y_a)}T_a(Y_a).
\]
We prove, with the $\eta$ of \eqref{eq:auvar},
\begin{equation}\label{eq:gridnearcell}
 |J_a(Z)|\le C W l_*^{-\eta}
 \quad\text{for all }Z,\qquad
 J_a(Z)\longrightarrow J(X)
 \quad\text{if }Z\to X\text{ separated}.
\end{equation}
Constants may depend on $n$ and the bounded region. Use
Euclidean distances here. For a grid vertex $y$ and for
a displacement $d$ from a cell centre to a vertex define
\begin{align*}
   P_a(y;Z)&=a^{-3}\pi[h_Z\,\tau_{y/a} f_j],\\
   C_a(d)&=\frac1{2F_a(Y_a)}
        \sum_{u\in Y_a}\1_{D_u}(u+d)P_a(u+d;Y_a),
\end{align*}
where $D_u$ assigns each vertex to the nearer reference
centre, breaking ties once for all. The denominator stays
away from zero. The displacement set is the same at every
mark. Therefore \eqref{eq:gridfine} gives the exact identity
\begin{equation}\label{eq:gridincrement}
     J_a(Z)=a^3\sum_{y\in a\Z^3}
           \left(P_a(y;Z)-F_a(Z)\sum_i C_a(y-z_i)\right).
\end{equation}
The change of spin unit and gain has cancelled. The summand
has the form of \eqref{eq:localrenormalization}.

\paragraph{Bound at a vertex.}
Let $z_i$ be any nearest mark to $y$ and $r=|y-z_i|_2$,
so $r\ge a/2$. For $r\le1$ we claim
\begin{align}
 |P_a(y;Z)|&\le C W r^{-3-\eta},\notag\\
 |P_a(y;Z)-F_a(Z) C_a(y-z_i)|
     &\le C W r^{-3-\eta}\min\{1,(r/l_i)^\zeta\}.
 \label{eq:gridshellerror}
\end{align}
In the second estimate the gain $\zeta>\eta$ is that of the
minor in \eqref{eq:mixedminor}.

At a cell with $l_h\ge C_0a$, integrate out its noise and
predict its spin average on a cube of radius $c_0 l_h$
about $z_h$. Take $c_0$ small and then $C_0$ large so these
cubes are disjoint and the cells lie in their inner halves.
For any $x$ in the cell, the exterior of the cube lies in the
exterior at radius $c_0l_h/2$ about $x$. Predict a point spin
first on this latter exterior, then on the former. By
Theorem~\ref{thm:spintangent} this costs $C l_h^{-\Delta}$
in supremum. Integrate against the principal measure, using
the smoothed predictions of \eqref{eq:spinformulas} and passage
in second mean as in \eqref{eq:cantorspin}. This gives the
same bound for the average against tests beyond the cube.
The remaining polynomials cost $C_n a^{-\Delta}$
per occurrence in each required finite norm by
\eqref{eq:cantorspin} and the noise moments. In particular
$|F_a(Z)|\le C W$ by H\"older, also with repetitions.

\paragraph{Support of the variation.}
Put $R=r/a$. Retain in $f_j$ the centred spin-even components
supported within $\epsilon R$ cell widths of the vertex,
including the full cells. Use one decomposition of cost
$C a^{-\eta}$ averaged over the symmetries. Call this
truncation $f^{[R]}$ and take $\epsilon$ so small that
$f^{[R]}=0$ for $R\le100$. It has remainder of supremum
$C a^{-\eta}e^{-cR}$. Split $a^{-3}\tau_{y/a} f_j$ by
support sizes $s=r,2r,4r,\ldots$ as follows.
\begin{itemize}
\item At $s=r$ use $f^{[R]}$. The sphere of radius $\kappa r$
about $y$, $\epsilon\ll\kappa\ll1$, misses all marked cells
when this term is nonzero. Average the noises and predict
on the sphere. Including $a^{-3}$ the projection is, in the
sphere's units,
\begin{equation}\label{eq:gridfarcell}
          G=(\kappa r)^{-3} A+
                 O_{L^2}(r^{-3}a^{-\eta}R^{-\xi}),
                  \qquad \xi>\eta .
\end{equation}
Indeed $A_j=A_0$ here and the proof of
Theorem~\ref{thm:gridresponse} bounds the discarded columns
and the part above three.
\item At $s>r$ use $f^{[s/a]}-f^{[s/(2a)]}$. Including $a^{-3}$
its supremum is at most $C a^{-3-\eta}e^{-cs/a}$.
\end{itemize}
Thus at size $s$ the second norm is bounded by $C q_s$, where
\[
    q_r=r^{-3}(1+r^{-\eta}),\qquad
    q_s=q_r e^{-c' s/a}\quad(s>r).
\]
For $s>r$ this bound absorbs any fixed polynomial in $s/a$
by taking $c'$ smaller. Write $P_{a,s}$ for the contribution
to $P_a$.

\paragraph{An isolated mark.}
Suppose $s<c_*l_i$ for a sufficiently small constant $c_*$.
The mark occurs once and its cell is separated from the others.
Translate this mark to zero, keeping the vertex displacement
$d=y-z_i$. Do the same at each mark of the reference pair.
Both contribute in $C_a(d)$, since $|d|\le s<c_*$. For this
size alone write
\[
        C_{a,s}(d)=\frac{1}{2 F_a(Y_a)}
                   \sum_{u\in Y_a}P_{a,s}(u+d;Y_a).
\]
The inner tests are the same in the three translated lists.
Take $H$ to be the single spin average predicted at radius $s/8$
and let $Q$ include the variation at size $s$. Use only nonzero
sizes, so $s>100a$. For $s=r$ take $Q=G H$. For $s>r$
average the product of the variation and the original single
polynomial over their noises jointly. Both inner variables
are odd, supported in $Q_{4s}$ and satisfy
\[
         \E|H|\le C s^{-\Delta},\qquad
         \E|Q|\le C q_s s^{-\Delta}.
\]
In the second case the exponential absorbs the loss $(s/a)^\Delta$.

Let $D$ be the product of the remaining marks, averaged over
their noises and predicted as above. Let $D'$ be the mean of
the two corresponding reference tests. They are exterior
at radii comparable to $l_i$ and one, respectively, with
$\E|D|\le C W l_i^\Delta$ and $\E|D'|\le C$. Thus
\[
  \E\left[\begin{pmatrix}Q\\ H\end{pmatrix}
                  \begin{pmatrix}D&D'\end{pmatrix}\right]
       =\begin{pmatrix}
         P_{a,s}(y;Z) & F_a(Y_a) C_{a,s}(d)\\
         F_a(Z)       & F_a(Y_a)
       \end{pmatrix}.
\]
Use \eqref{eq:mixedminor} at inner radius $4s$. The column
factors are $O((s/l_i)^\Delta)$ and $O(s^\Delta)$.
They cancel $s^{-2\Delta}l_i^\Delta$ from the four first
norms. Bound the upper left entry directly and divide the
determinant by $F_a(Y_a)$ to obtain
\begin{align*}
   |P_{a,s}(y;Z)|&\le C W q_s,\\
   |P_{a,s}(y;Z)-F_a(Z) C_{a,s}(d)|
                       &\le C W q_s(s/l_i)^\zeta .
\end{align*}

\paragraph{All other sizes.}
For $s\ge c_*l_i$ we need only $|P_{a,s}|\le C W q_s$.
This includes every repeated mark, for which $l_i=a$.
At $s=r$ the
prediction cubes clear the sphere by taking $c_0$ small
relative to $c_*$. Indeed $|y-z_h|\ge|z_i-z_h|/2$ for $h\ne i$.
Use the second norm of $G$ and the product bound above.
At $s>r$ predict only at $l_h>C_1s$ with $C_1$ large. The
remaining polynomials cost at most $C(1+s/a)^{n\Delta}$
extra, absorbed in $q_s$. These estimates apply to the
reference list at either assigned mark as well, using the
isolated estimate there if $s<c_*$. Sum over sizes using
$\sum_{s\ge r} q_s(s/r)^\zeta\le C q_r$ on this dyadic list.
For $s\ge c_*l_i$ the missing gain costs at most a constant
times $(s/l_i)^\zeta$. This proves \eqref{eq:gridshellerror}.

For $r>1$ the bound $C W q_r$ suffices on bounded regions.
Beyond a fixed multiple of one plus the list diameter, gain
an extra $r^{-2\Delta}$ at $s=r$ by \eqref{eq:evenwindowslimit}
against the centred $G$ and the product of predicted marks.
The other sizes already have exponential decay.

\paragraph{Summation and the limit.}
Sum \eqref{eq:gridincrement} as for \eqref{eq:integratedcontact}.
In the ball of radius $c_*l_i$ about each mark combine the
first term with its own subtraction. On each dyadic shell
of radius $r$ there are $O((r/a)^3)$ vertices when nonempty.
The combined cost summed inside the ball is at most
$C W l_i^{-\eta}$ since $\zeta>\eta$. Outside its ball each
subtraction has the same bound, as does the first term
assigned to that mark outside all the balls. This proves
the bound in \eqref{eq:gridnearcell}.

For $Z\to X$ separated, the contribution inside holes of
radius $t$ is $O_X(t^{\zeta-\eta})$ for small $t$, including
the bounded terms from the other subtractions. At fixed
clearance \eqref{eq:gridfarcell} gives the insertion $A(y)$
since $\xi>\eta$, the other sizes vanish and the predicted
marks are uniformly bounded. The spin averages converge in
these pairings by continuity on separated configurations.
Thus the sum off the holes converges to the integral in
\eqref{eq:localrenormalization} there. The reference bisectors
have zero volume and the tails at infinity are uniformly
summable. Let $t$ decrease to zero to finish \eqref{eq:gridnearcell}.

\paragraph{Subdivision with repetitions.}
Fix a list of principal cells at one level. Draw a point
$x_i$ independently for each occurrence of a cell and let
$z_i$ be the centre of its side-$a$ descendant containing $x_i$.
Write $\mathcal I$ for this averaging and $\mathcal I_0$ for
two draws in the unit cell. With $u_i,u_*$ as in
Lemma~\ref{lem:nearest}, $u_i\le(1+\sqrt3)l_i$ even when
two descendants coincide. By \eqref{eq:gridnearcell} and
\eqref{eq:nearest} with $d=2$, $p=2\Delta$ and $\theta=\eta$,
\begin{equation}\label{eq:gridcollision}
 \mathcal I\left[\1_{\{u_*\le t\}}
       \big(|F_a(Z)|+|J_a(Z)|\big)\right]
                    \le C t^{2-2\Delta-\eta},\qquad 0<t\le1 .
\end{equation}
The exponent exceeds $1/4$. In particular coincidences of
descendants cost $O(a^{2-2\Delta-\eta})$. Off these small
neighbourhoods we have bounded convergence. Thus the averages
tend to $\mathcal I F,\mathcal I J$, also for repeated cells.

\paragraph{The variance at the target level.}
By \eqref{eq:exactsubdivision}, $\mathcal I_0 F_a=1$ and
$\mathcal I_0 T_a=0$. These are the variance and its derivative
in the unit chosen at $b$. Hence $\mathcal I_0 J_a=
-T_a(Y_a)/F_a(Y_a)$. Eliminating this ratio gives
\begin{equation}\label{eq:commonresponse}
 \mathcal I T_a=\mathcal I J_a-\tfrac n2
                         (\mathcal I F_a)\mathcal I_0 J_a
               =\mathcal I J-\tfrac n2(\mathcal I F)\mathcal I_0 J .
\end{equation}
Indeed the left side is the derivative on the original list
by exact subdivision, independent of the fine level. Thus we
may take the limit on the right. With $b=0$ this gives all
principal arrays in common units. For the same list of unit
cells in the coordinates of any $b$, the right side always uses
the same $F$ and the same insertion $A_0$ by \eqref{eq:responserescale}.
Every level therefore has the same normalized moment derivatives.

\paragraph{The kernel of the moment map.}
Suppose the normalized moment derivatives vanish at level zero,
hence at every level. Then every $\dot b_j$ and $d_j$ is zero.
At fixed arguments $\dot M_j=0$, since this entire function
has zero Taylor coefficients. Thus in \eqref{eq:labelfourier}
only the change of the gain $u_j$ remains. By \eqref{eq:gridrelative}
the derivative of the integrated rule is the Fourier
transform of the corresponding finite signed marginal of $p_j$.
The product formula gives the same transform for
$v_j\partial_{\log u}\pi_{P,u}$ at the base. Both measures live
on Euclidean space, since the first is dominated by a
multiple of the base law and the second differentiates its
explicit densities. Fourier uniqueness gives equality on cylinders.
It extends to $\mathcal B$ since differentiation of the likelihood
given the spins costs $C|S|$ in absolute mass on a support $S$.
Indeed differentiate one factor at a time and use the first
moments of the signals. The bound is uniform in nearby gains.

Write $K_*h$ for integration at zero with conditional log density
$s_*$. Differentiating the one-site identity on a continuous
cylinder $h$ now gives
\[
 \pi(hg_j)=p_j(h-K_*h)=v_j\partial_{\log u}\pi_{P,u}(h-K_*h)
                       =v_j\pi(h\,\partial_{\log u}s(P,u)).
\]
For the last equality differentiate the same identity at fixed
spin law, using \sect{sec:abheat}. Continuity and full support
give $g_j=v_j\partial_{\log u}s(P,u)$. At $w^*$ the left side
vanishes and the gain derivative is nonzero, so $v_j=0$.
All pairs vanish. This proves separation at one
level, hence injectivity by $A_0$. The difference
of the sequence and its one-level shift has
zero normalized moment derivatives, so vanishes
as well. This proves constancy, even though the
step used in \eqref{eq:gridlinear} has length $l$.
\end{proof}

%% file: 41-visits.tex
\chapter{Moment coordinates on a visit}\label{ch:visits}
\begin{chapterguide}
Theorem~\ref{thm:augraph} gives coordinates near one conformal law.
Lemma~\ref{lem:tworesponses} identifies the derivative on the grid
with the rescaled lattice trace. Thus one trace measurement per level
controls the coordinate error. Equation~\eqref{eq:visitprofile}
recovers every intermediate trace measurement to first order.
\par\smallskip
\road{sec:localpassages}{Moment coordinates near one conformal law}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:offsets}{A bound at every offset}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:passagepeak}{The trace on a visit to one conformal law}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:auinvert}{Approximate inversion before taking a limit}.
\end{chapterguide}

\section{Moment coordinates near one conformal law}
\label{sec:localpassages}

Fix a conformal accumulation law $P$. Only in the final application
in \sect{sec:assembly} do we use its maximizing property.
Consider $Y_n=\mathsf L^{[K^n]}$ in the topology of \sect{sec:latticeblocking}.
By a visit we mean a consecutive set of indices at which these
laws stay in a specified neighbourhood of $P$. On approach to $P$
means along every sequence $n\to\infty$ with $Y_n\to P$. Along
such a sequence all fixed offsets realize $P$ too.

Choose a neighbourhood $\mathcal O$ with closure inside the chart
and the domain of Theorem~\ref{thm:abfixed}. For $Y_n\in\mathcal O$
use the state $\mathbf a_n=(s_n,\pi_n)=(f(Y_n),\pi_{Y_n})$ of
\sect{sec:ausystem}, writing $\pi_n$ for the actual law denoted
there by $\rho_n$. Use the sum norm of $\mathcal B\times\mathcal B^*$.
On approach to $P$ we have $\mathbf a_n\to\mathbf a_*$ in norm.
Indeed \eqref{eq:chartunit} gives the first component. For the
second, the finite observation densities converge uniformly as
shown after \eqref{eq:entirelikelihood}. In the unit ball of
\eqref{eq:abnorm} the terms reaching outside a cube of radius $m$
cost $O(e^{-\gamma m})$ in supremum norm, uniformly.

Write $\pi(s)$ for the invariant functional of
Theorem~\ref{thm:abfixed} and set
\[
      \mathcal R(s)=T(s)-s,\qquad
      \iota(s)=(s,\pi(s)),\qquad
      \widehat R(s)=R\big((\iota(s))_{j\in\mathbb Z}\big).
\]
Here $R$ is any identity of \sect{sec:ausystem}. Repeating the
same state gives zero on conformal laws. On the lattice we
need to estimate the error in making this replacement.

\paragraph{Two measures of change.}
Choose $0<\beta<\eta$ small enough for \sect{sec:meshtrace}
and all further upper bounds below. With $d$ from
\eqref{eq:meshD}, put
\begin{equation}\label{eq:visitdiscount}
 t_i=d(K^i),\qquad
 \varepsilon_n=\max\left\{K^{-\beta n},
         \sup_{i\ge0}K^{-\beta|n-i|}t_i\right\}.
\end{equation}
Call $n$ a peak if $t_n=\varepsilon_n$. Since
$r^{-3}d(r)$ is nonincreasing by conditioning on a smaller
sigma field, $d(r)\le K^3 t_i$ for $K^i\le r<K^{i+1}$. Thus
\begin{equation}\label{eq:visittrace}
 \varepsilon_{n+j}\le K^{\beta|j|}\varepsilon_n,\qquad
 D_\beta(R)\le K^{3+\beta}\varepsilon_n
                    \quad(K^n\le R\le K^{n+1}).
\end{equation}
To include changes on the grid, use
\begin{equation}\label{eq:auJ}
 \delta_i=\begin{cases}
    \|\mathbf a_{i+1}-\mathbf a_i\| & Y_i,Y_{i+1}\in\mathcal O,\\
    1 & \text{otherwise},
 \end{cases}
 \qquad
 e_n=\max\left\{\varepsilon_n,
    \sup_{i\ge0}K^{-\beta|n-i|}\delta_i\right\}.
\end{equation}
Use $\delta_i=1$ also on a fixed initial segment. Both discounts
are bounded and $e_{n+j}\le K^{\beta|j|}e_n$. Both tend to zero
on approach to $P$ by \eqref{eq:microzero}, norm convergence
at every fixed offset and uniform decay of the discounted tails.

\begin{theorem}[Coordinates for a visit]\label{thm:augraph}
In a neighbourhood of $P$ there are $r\le k(P)$ monomial moments
of the unit-variance principal array, translated to vanish at $P$,
and an analytic map $s^\circ$ of $r$ real variables into $\mathcal B$
near zero, with the following properties.
\begin{enumerate}
\item Every nearby \emph{conformal} law $Q$ has conditional
coordinate $s^\circ(x(Q))$, where $x(Q)$ is this vector of moments.
Its dimension and every fixed principal array moment extend
analytically in $x$.
\item For all sufficiently late indices in a smaller neighbourhood,
with $x_n$ the actual moment coordinates of $Y_n$,
\begin{equation}\label{eq:augraph}
     \|s_n-s^\circ(x_n)\|_\gamma+
          \|\pi_n-\pi(s^\circ(x_n))\|_{\mathcal B^*}\le C e_n .
\end{equation}
For every identity one has
\(\widehat R(s^\circ(x_n))=O_R(e_n)\) near \(P\).
The last assertion for each individual germ
is meant on its own neighbourhood.
\end{enumerate}
\end{theorem}

\begin{proof}
For offsets $j$ up to either exit from $\mathcal O$, excluding
the exit, summing \eqref{eq:auJ} gives
$\|\mathbf a_{n+j}-\mathbf a_n\|\le C K^{\beta|j|}e_n$.
Near $P$ for late $n$, the interval through $n+l$ lies
in $\mathcal O$. Thus by \eqref{eq:aualljumps},
\[
  \mathcal R(s_n)=s_{n+l}-s_n=O(e_n),\qquad
  (\pi_n-\pi(s_n))(1-U_{s_n})=(\pi_{n+l}-\pi_n)U_{s_n}.
\]
The functionals on both sides kill constants. Modulo constants
$1-U_{s_n}$ has a uniformly bounded inverse by the geometric
bound in Theorem~\ref{thm:abfixed}. We get
\begin{equation}\label{eq:audifference}
   \|\pi_n-\pi(s_n)\|_{\mathcal B^*}\le C e_n,\qquad
   \|\iota(s_n)-\mathbf a_{n+j}\|\le C K^{\beta|j|}e_n .
\end{equation}
For each fixed identity all its offsets are available on
approach to $P$. Applying it on the lattice first gives
\begin{equation}\label{eq:aurest}
                   \widehat R(s_n)=O_R(e_n).
\end{equation}

\paragraph{Choosing moment coordinates.}
Only the derivative at $s_*$ is needed for this choice. Work in
the real space $\mathcal B$ and put
\[
 L=DT(s_*),\quad E=\ker(L-I),\quad Y=(L-I)\mathcal B,\quad
 Z=E\cap\bigcap_R\ker D\widehat R(s_*).
\]
The space $E$ is finite dimensional, and $Y$ is closed with
finite codimension. Indeed $L$ is compact as a norm limit of
difference quotients of the compact map $T$, uniformly on the
unit ball by analyticity. By \eqref{eq:gridapprox} we can take
$F=\mathcal J_N L$ of finite rank with $\|L-F\|<1/2$. On $\ker F$ the operator
$I-L$ agrees with the isomorphism $I-(L-F)$. Its image there is
closed of finite codimension. This gives both assertions.

Each $g\in Z$ gives the constant variation $D\iota(s_*)g$
by definition of the repeated identities. Conversely every
variation is constant by Theorem~\ref{thm:gridtangent}, with
first component $g\in E$. Its second component is
$D\pi(s_*)g$. Indeed differentiating the invariance of $\pi(s)$
and subtracting from the second equation of \eqref{eq:aualljumps}
leaves an invariant functional of mass zero, which vanishes
by contraction modulo constants. The other identities now give
$g\in Z$.

Thus $r=\dim Z\le k(P)$. By Theorem~\ref{thm:gridtangent} we
can choose $r$ monomial moments $x(\mathbf a)$, centred at $\mathbf a_*$, for
which $D(x\circ\iota)(s_*)$ maps $Z$ isomorphically to $\R^r$.
Choose a finite list $R_1,\ldots,R_{m-r}$, $m=\dim E$, whose
repeated differentials form a basis of the annihilator of $Z$
in $E^*$. Set $\Psi=(\widehat R_1,\ldots,\widehat R_{m-r})$.
Let $Q_Y$ be a bounded projection onto $Y$, obtained by lifting
a basis of the finite-dimensional quotient. Consider
\begin{equation}\label{eq:momentinverse}
 \mathcal C(s)=
 \big(x(\iota(s)),\Psi(s),Q_Y\mathcal R(s)\big)
       \ \in\ \R^r\times\R^{m-r}\times Y .
\end{equation}
Its derivative is invertible. The last row maps onto $Y$
with kernel $E$, and the first two together give an isomorphism
on $E$. The bounded inverse theorem and the analytic inverse
function theorem give a local analytic inverse. Define
\[
                      s^\circ(x)=\mathcal C^{-1}(x,0,0).
\]
In particular $x(\iota(s^\circ(x)))=x$ on the entire parameter
neighbourhood, and $Ds^\circ(0)$ maps $\R^r$ onto $Z$.

Every nearby conformal law gives zero in the last two slots
of \eqref{eq:momentinverse}. This proves item one using
Theorem~\ref{thm:abfixed}. On the lattice,
\[
      \mathcal C(s_n)=(x_n,0,0)+O(e_n)
\]
by \eqref{eq:audifference}, \eqref{eq:aurest} and the residual
bound. The local Lipschitz estimates for the inverse and $\pi$
give \eqref{eq:augraph}. Apply \eqref{eq:aurest} once more
for any individual identity.
\end{proof}

\section{A bound at every offset}
\label{sec:offsets}

Write $\mathbf a^\circ(x)=\iota(s^\circ(x))$. By the construction in
\eqref{eq:momentinverse}, the columns $A_i=\partial_i \mathbf a^\circ(0)$
form a basis for the variations, and the differential of the
chosen moments is inverse on them. This includes $r=0$.

\begin{proposition}[First order on a visit]\label{prop:passagedata}
On approach to $P$, write
$v_n=x_{n+1}-x_n$. We have
$|v_n|=O(e_n)$ and
$v_{n+1}-v_n=o(e_n)$.
At each fixed $j$ we have
$\mathbf a_{n+j}-\mathbf a_n=j\,D\mathbf a^\circ(0)v_n+o(e_n)$.
For offsets up to either exit from $\mathcal O$,
excluding the exit,
\begin{equation}\label{eq:passagewindow}
        \|\mathbf a_{n+j}-\mathbf a^\circ(x_n)\|
                \le C K^{\beta |j|}e_n .
\end{equation}
The estimates apply on visits in a sufficiently
small neighbourhood for late indices, with the
little-oh terms arbitrarily small relative to
$e_n$ by shrinking that neighbourhood
and taking a tail.
\end{proposition}

\begin{proof}
Equation~\eqref{eq:passagewindow} follows from \eqref{eq:augraph}
and \eqref{eq:audifference}. For the other assertions we use
compactness after dividing by the discount.
\paragraph{Divided changes.}
On approach to $P$ put
\[
   (g_{n,j},p_{n,j})=
       (\mathbf a_{n+j+1}-\mathbf a_{n+j})/e_n .
\]
At fixed $j$ the norm is at most $K^{\beta|j|}$ by
\eqref{eq:auJ}. Subtract \eqref{eq:aualljumps} at adjacent
levels and linearize at $\mathbf a_*$. In norm,
\begin{align*}
 g_{n,j+l}&=L g_{n,j}+o(1),\\
 p_{n,j}&=p_{n,j+l}U+\pi\,D U_{s_*}[g_{n,j}]+o(1).
\end{align*}
Here $L=DT(s_*)$ is compact as above, and $U^*$ is compact
since $U$ is the operator norm limit of $\mathcal J_m U$
by Lemma~\ref{lem:abtest} and \eqref{eq:gridapprox}.
Thus the first line gives relative compactness of the $g$'s
at every fixed offset, then the second gives the same for
the $p$'s. Take a subsequence converging at all offsets.

For any fixed identity, subtract it at levels $n+1$
and $n$ and divide by $e_n$. All its arguments converge
to $\mathbf a_*$, so its differential annihilates the limiting
sequence. Since $\beta<\eta$, the limit is a variation. By
Theorem~\ref{thm:gridtangent} it is constant. If this constant
is $D\mathbf a^\circ(0)v$, then $v_{n+j}/e_n\to v$ for every
fixed $j$ by differentiating the chosen moments. Every subsequence
admits this extraction. Summing over fixed offsets gives
\begin{align}
   |v_n|&\le C e_n,\qquad
                   v_{n+1}-v_n=o(e_n),\notag\\
   \mathbf a_{n+j}-\mathbf a_n&=j\,D\mathbf a^\circ(0)v_n+o(e_n).
                                      \label{eq:passageaffine}
\end{align}
No lower bound on the central change has been
used.
\end{proof}

\section{The trace on a visit to one conformal law}
\label{sec:passagepeak}

The grid and the lattice give two derivatives of the same ratios
of moments. We show that they agree. This will let us replace
$e_n$ by the trace discount $\varepsilon_n$ throughout.

\begin{lemma}[The two derivatives]\label{lem:tworesponses}
On approach to $P$ set $R=K^n$.
Pass to a subsequence with $v_n/e_n\to v$. In separated
pairings, the insertions $R^3 U/e_n$ of the lattice trace
converge to the field of the energy-three vector
\begin{equation}\label{eq:tworesponses}
                    A=\frac1{\log K}\,u_* V Ds^\circ(0)v
\end{equation}
in the physical coordinates of \eqref{eq:gridframe}.
\end{lemma}
Here $U$ denotes the trace in \eqref{eq:common}, and $V$ gives the
contribution at zero in \eqref{eq:auallocate}.

\begin{proof}
First extract as in \eqref{eq:microlimit}. We may divide by
$e_n$ since $D_\beta(R)\le C e_n$ by \eqref{eq:visittrace}.
The resulting insertion has representatives at radius $u$
of size at most $C u^{-3}\max(u,u^{-1})^\beta$.

Predict a representative strictly inside each sphere onto
its germ. Exterior tests determine the prediction by
Lemma~\ref{lem:spheregerm}. Using one inner representative for
two spheres gives the compatibility in Lemma~\ref{lem:localenergy}.
Choose $\beta$ below the gaps on both sides of three. The
insertion is then the field of a spin-even cubic invariant
vector $A$ of energy three, allowing $A=0$.

\paragraph{One subtraction for both derivatives.}
For any such vector $C$ and any separated even list $X$ put
\[
  M(X)=F(X) F(Y)^{-m/2},\qquad
  \mathcal V_C(X)=J_C(X) F(Y)^{-m/2},
  \qquad m=|X|,\quad Y=(0,e_1),
\]
where $F$ uses the spin units of \sect{sec:gridtangent} and
$J_C$ denotes \eqref{eq:gridtangent} with insertion $C$.
Then $\mathcal V_C(Y)=0$. This expression is independent of
the spin unit and agrees with $k_P(1)^{-m/2}L_1^C(X)$
in \eqref{eq:microderlimit} by \eqref{eq:traceholes} with
sharp holes. The field of $C$ is admissible for
Theorem~\ref{thm:tracedetection}. Energy three gives centring,
the symmetries give both parities, and \eqref{eq:radrepresent}
at radius $u/2$ gives a representative in the ball of radius $u$
of norm $O_C(u^{-3})$ by Lemma~\ref{lem:spheregerm}.
Theorem~\ref{thm:products} gives continuity off coincidences.
Thus $\mathcal V_C$ is continuous on separated lists by
\eqref{eq:traceholes} and determines $C$.

For $m_X$ as in \sect{sec:meshtrace} we get
\begin{equation}\label{eq:visitreading}
 m_X(bR)\longrightarrow M(X),\qquad
 \dot m_X(bR)/e_n\longrightarrow\mathcal V_A(X)
                    \qquad (1\le b\le K).
\end{equation}
The convergence is uniform in $b$ and on compact sets of
separated lists. Use \eqref{eq:scaledpair} and express both
terms by \eqref{eq:traceholes} with common hole radius $bs$.
The subtractions cancel. Changing variables by $b$ cancels
the volume against energy three and the pair unit cancels
the scaling of the spins.

\paragraph{Comparison on fixed cells.}
Fix a large integer $p$ and take cells of side $K^{-p}$
containing the marks of $X$ and, separately, of $Y$. Use the same
cell choice on faces. Let $Z,Z'$ be the respective lists drawn
from the principal measures there, and use bars for their means.
For a function $H$ of lists write
\[
  \mathcal D_p H=
  \overline{M(Z')}^{-m/2}
  \left(\overline{H(Z)}
    -\frac{m\,\overline{M(Z)}}{2\overline{M(Z')}}\,
                                            \overline{H(Z')}\right).
\]
This is differentiation of the ratio of the two cell moments
at $M$. The denominator is positive. At lattice radius $bR$
with $b=1,K$ the ratio equals
$\overline{m_Z(bR)}/\overline{m_{Z'}(bR)}^{m/2}$
up to $O_{X,p}(1/R)$ by Lemma~\ref{lem:tuplechart}.
Integrate \eqref{eq:visitreading} in log radius. The change
in the ratio divided by $e_n$ tends to
$(\log K)\mathcal D_p\mathcal V_A$ since $1/R=o(e_n)$.

The same ratio is an analytic reading at levels $n-p$ and
$n-p+1$. Their state difference divided by $e_n$ tends to
$D\mathbf a^\circ(0)v$ by \eqref{eq:passageaffine}. Apply
Theorem~\ref{thm:gridtangent} at level $-p$ to this constant
variation. Its insertion is $C=u_* V Ds^\circ(0)v$.
All changes of common spin unit cancel in the ratio,
including the term with $\mathcal I_0 J$ in \eqref{eq:commonresponse}. Thus the same limit is $\mathcal D_p\mathcal V_C$.
Let $p\to\infty$. Since $M(Y)=1$ and both responses vanish
at $Y$, we obtain
\[
                 \mathcal V_C(X)=(\log K)\mathcal V_A(X)
\]
for every separated even list. Detection proves
\eqref{eq:tworesponses}, independently of the extraction.
Here a vector with zero exterior pairings is zero by
Lemma~\ref{lem:spheregerm}. The map $v\mapsto C$ is injective by Theorem~\ref{thm:gridtangent}
and the choice of coordinates.
\end{proof}

Write $A(v)$ for the vector on the right of \eqref{eq:tworesponses}.
Its exterior prediction defines a norm on moment space, with bounds
\begin{equation}\label{eq:tracenorm}
       N(v)=\|\mathcal A_{A(v)}(0)\|_{\mathcal B_1}^* ,
       \qquad
       2^{-3}\|A(v)\|_2\le N(v)\le 2^3\|A(v)\|_\infty .
\end{equation}
For the upper bound represent the insertion at radius $1/2$.
For the lower bound predict it on the sphere of radius two,
which lies in the open exterior of the unit cube. Use
\eqref{eq:radrepresent} and the injectivity just proved.

\begin{lemma}[The size of a step]\label{lem:visitpeak}
As the lattice law approaches $P$ we have, for integer radii,
\begin{equation}\label{eq:visitprofile}
   \sup_{K^{n-1}\le r\le K^{n+1}}
           |d(r)-N(v_n)|=o(\varepsilon_n).
\end{equation}
For late indices in a sufficiently small neighbourhood of $P$,
\begin{equation}\label{eq:visitpeak}
             e_n\le C\varepsilon_n,\qquad
             |v_n|\ge c\varepsilon_n\quad\text{at peaks}.
\end{equation}
In particular there are no late peaks there if there are no
moment coordinates.
\end{lemma}

\begin{proof}
We first prove \eqref{eq:visitprofile} with $e_n$ in place of
$\varepsilon_n$. Extract $v_n/e_n\to v$ by \eqref{eq:passageaffine}.
Apply Lemma~\ref{lem:twoexteriors} to $R^3 U/e_n$ with $R=K^n$.
By Lemma~\ref{lem:tworesponses} and dilation, the limiting norm
on the exterior of the cube of radius $u$ is
\[
          q(u)=u^{-3}N(v).
\]
Hence \eqref{eq:microdetect} gives $q_R(u)\to q(u)$ by letting
the smaller radius increase to $u$. Convergence is uniform on
$[1/K,K]$ by monotonicity of $q_R$ and continuity of $q$.
For integer $r$ and $u=r/R$, $u^3 q_R(u)=d(r)/e_n$.
Since $N(v_n)/e_n\to N(v)$, this proves the assertion at
scale $e_n$ on every such subsequence.

It remains to eliminate the grid from the discount.
If $e_n/\varepsilon_n$ were unbounded on approach to $P$,
take a sequence on which it tends to infinity. A level $m$
attaining the maximum in \eqref{eq:auJ} then satisfies
\[
 e_n=K^{-\beta|m-n|}\delta_m,\qquad e_m=\delta_m,\qquad
 \varepsilon_m\le K^{\beta|m-n|}\varepsilon_n=o(\delta_m).
\]
Indeed $e_m\le K^{\beta|m-n|} e_n$. Boundedness of $\delta_m$
and the baseline give $m\to\infty$.

The level $m$ may be far away, but $Y_m\to P$. Sum
\eqref{eq:meshvariation} along the intervening scales, using
\eqref{eq:visittrace} on the whole lattice. For each fixed
separated even list $X$ this gives
\[
 |m_X(K^m)-m_X(K^n)|
 \le C_X K^{\beta|m-n|}\varepsilon_n=o(1).
\]
The ratios separate the limits by \sect{sec:latticeblocking}.
Now $t_m=o(e_m)$, so the estimate just proved at scale $e_m$
gives $N(v_m)=o(e_m)$. By \eqref{eq:passageaffine},
$\delta_m\le C|v_m|+o(e_m)=o(e_m)$, a contradiction.
This proves $e_n\le C\varepsilon_n$ and \eqref{eq:visitprofile}.
At a peak $N(v_n)=(1+o(1))\varepsilon_n$, as required.
\end{proof}

Henceforth we use \eqref{eq:passagewindow} and
\eqref{eq:passageaffine} with $\varepsilon_n$ in place of $e_n$.

\section{Approximate inversion before taking a limit}
\label{sec:auinvert}

For \(R=K^n\) take the physical lattice spin in
units of the second norm of its principal average
at radius \(R\). Thus one spin is
\[
         \sigma_{\lfloor R x\rfloor}/l_R,\qquad
         l_R=\left\|\int\sigma_{\lfloor R x\rfloor}
                               d\omega_{[0,1]^3}(x)\right\|_2.
\]
Use the multilinear interpolation of the corresponding
moment of \(m\) spins at a list \(X\), denoted by
\(F_R(X)\), and put
\[
 \Delta_n=-\frac{\log(l_{KR}/l_R)}{\log K}
          =-\frac{b_0(s_n,\pi_n)}{\log K}
\]
by Section~\ref{sec:ausystem}. This is a bounded
number. By \eqref{eq:absize} and the pair
bounds, \(l_R\asymp\sqrt{A_R}\) in the lattice
notation of \eqref{eq:units}.

\begin{lemma}[Local inversion error]\label{lem:visitinversion}
On approach to $P$, for distinct points $X=(x_1,\ldots,x_m)$ off
zero, $I x=x/|x|^2$ and $h>0$,
\begin{equation}\label{eq:auinvert}
 \left|F_R(X)-
    \prod_{i=1}^m (h/|x_i|^2)^{\Delta_n} F_R(h I X)\right|
                                     \le C_{X,h}\varepsilon_n.
\end{equation}
The constants are uniform on compact subsets of these configurations
and multipliers. Bounded rounding is allowed at every mark.
\end{lemma}
\begin{proof}
First compare the dimension in cell units with the slope of
the reference pair. Average $F_R(bx,by)$ over the principal
measures of two fixed separated unit cells with integer corners.
Call the result $P_R(b)$ for $1\le b\le K$. It is bounded
away from zero. By Corollary~\ref{cor:commonvelocity} for
dilation with $\eta=\beta$, using \eqref{eq:visittrace},
\begin{equation}\label{eq:pairslope}
 -2\Delta_{\rm pair}(R)\log K
       =\log\frac{P_R(K)}{P_R(1)}+O(\varepsilon_n)
       =-2\Delta_n\log K+O(\varepsilon_n).
\end{equation}
For the first equality integrate the logarithmic derivative
in $b$ with $R$ fixed. For the second, the endpoint averages
are the normalized cell moments at $n,n+1$, the latter times
$l_{KR}^2/l_R^2$. Rounding costs $O(1/R)$ by the chart bounds.
The normalized moments differ by $O(\varepsilon_n)$ by
\eqref{eq:passagewindow}, since they are analytic readings.

Hence for any conformal vector field $v$ of degree at most two
with bounded coefficients and $\kappa=\operatorname{div}v/3$,
\begin{equation}\label{eq:auward}
  \sum_i v(x_i)\cdot\nabla_i F_R(X)
      +\Delta_n\left(\sum_i\kappa(x_i)\right) F_R(X)
                                           =O_X(\varepsilon_n).
\end{equation}
Use \eqref{eq:commonvelocity} on even lists, with any choice
of adjacent derivatives. On odd lists the left side vanishes.

To integrate \eqref{eq:auward}, choose a unit vector $e$
at angular distance at least $c_m>0$ from all $-x_i/|x_i|$
by excluding $m$ small caps. With $k_b$ of \sect{sec:slotaction}
and $O_e$ reflection in $e^\perp$, direct substitution gives
\[
      k_{-e}(x-e)-e=O_e I x,\qquad
      \lambda_{k_{-s e}}(x-e)=|(1-s)e+s x|^{-2}.
\]
Translate by $-e$, follow $k_{-s e}$ for $0\le s\le1$, then
translate by $-e$ again. The denominator stays bounded away
from zero. Distances change by the geometric mean of the two
length multipliers, so the paths stay in a compact set of
separated lists. Remove $O_e$ by a coordinate reflection, exact
on the interpolant, and a rotation of angle at most $\pi$.
Finish by dilating by $h$.

Along each flow the log derivative of the length multiplier
is $\kappa$ at the moving point. Thus the derivative of the
moment times the product of the multipliers to power $\Delta_n$
is $O_{X,h}(\varepsilon_n)$ by \eqref{eq:auward}. This holds
almost everywhere, including on faces by tangential differentiation.
Integration gives \eqref{eq:auinvert}. Rounding costs $O_X(1/R)$
by Lemma~\ref{lem:tuplechart}.
\end{proof}

%% file: 42-pairing.tex
\chapter{Inversion and a positive form at dimension three}\label{ch:pairing}
\begin{chapterguide}
The one-form \eqref{eq:gridform} pairs the change $T(s)-s$ with
a tangent vector to the moment coordinates after projecting both
to dimension three. To control its exterior derivative we need
two symmetries at accuracy $\varepsilon_n$. Inversion makes the
transfer symmetric for a positive pairing \eqref{eq:gridpairing}.
Translation makes all $B^3$ contributions to the projected
derivative equal to first order \eqref{eq:gridadjoint}. We extract both symmetries
from distant spin lists using a finite difference in scale.
\par\smallskip
\road{sec:vertexspin}{The spin at one vertex}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:analyticpoints}{Analytic readings at fixed dyadic points}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:residualforms}{Testing an estimate at each Taylor order}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:gridpairing}{The first interaction with a distant list}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:gridtranslation}{Moving the inner test on the fine grid}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:gridform}{An analytic metric and the projected step}.
\end{chapterguide}

\section{The spin at one vertex}
\label{sec:vertexspin}
To use inversion we must recover point spins as the grid varies.
The one-dimensional spin space gives a common normalization.

Let $y_a$ be the real reading in \eqref{eq:abreading}, including
its mixture, in a cell $a$ adjacent to the origin. Put
\[
    h=\frac18\sum_{a\in\{-1,0\}^3}
                   y_a\exp(-\tau y_a^2)
\]
with $\tau>0$ fixed sufficiently small. This test
is continuous on the compactified outputs. It is
invariant under cubic symmetries about the vertex,
and its conditional expectation on spins is odd.
The letter $h$ here denotes a reading, distinct
from the Gaussian test used to normalize the field.

Remove the constant component by setting
$\mathring U_s f=U_s f-\mathbf1\pi(s)f$. On spin-odd tests at an actual
input this equals $U_s f$. Indeed $U_s$ preserves spin parity
by \sect{sec:gridspectrum}, and uniqueness in
Theorem~\ref{thm:abfixed} makes $\pi(s)$ spin symmetric.

\begin{lemma}[One vertex and a spectral gap]\label{lem:vertexspin}
For complex $s$ near $s_*$ the operator $\mathring U_s$ has a simple
leading eigenvalue $\lambda(s)$ with
$\lambda_*=\lambda(s_*)=B^{-\Delta(P)}$.
Its projection $P_{\sigma,s}$ satisfies $P_{\sigma,*}h\ne0$.
Both are analytic and for some $0<q_0<1$,
\begin{equation}\label{eq:vertexpower}
      \left\|\lambda(s)^{-p}(\mathring U_s)^p-P_{\sigma,s}\right\|_{\rm op}
                 \le C q_0^p .
\end{equation}
\end{lemma}

\begin{proof}
At $s_*$ apply \eqref{eq:gridpower} and Lemma~\ref{lem:firststates}.
For the coefficient, choose a cube containing the signal, integrate
out the noises and put $b(h)=\E_P[h W_{P,a_0}]$ as in
\eqref{eq:spinformulas}. On a sphere of radius $R$ enclosing it,
\eqref{eq:remoteprojection} gives
\[
      a_\Delta(h)=R^\Delta
             \frac{\langle\sigma|w_R(h)\rangle}{c_\sigma}|\sigma\rangle
                 =b(h)|\sigma\rangle .
\]
Before the cutoff $\exp(-\tau y_a^2)$ the conditional mean of $y_a$
is a positive multiple of a principal average. Its coefficient is
strictly positive since the ratios of pairs with bounded initial
positions tend uniformly to one as the other point goes to infinity.
This persists for small $\tau$ by boundedness of $W_{P,a_0}$ and
the finite moments of $y_a$. Hence $P_{\sigma,*}h=b_\Delta a_\Delta(h)$
is nonzero by \eqref{eq:columnid}.

Use a small circle about $\lambda_*$ and a circle about zero
enclosing the remaining spectrum with radius less than $\lambda_*$.
The Neumann series on the circles gives the analytic rank-one
projection and \eqref{eq:vertexpower} on a smaller ball.
\end{proof}

\subsection{Normalization along a varying sequence}

Write $P_{\sigma,*}=(P_{\sigma,*}h)\ell$, so $\ell h=1$ and
$\ell \mathring U_{s_*}=\lambda_*\ell$. For a fixed input use
\[
      e(s)=\frac{P_{\sigma,s}h}{\ell P_{\sigma,s}h},
      \qquad U_s e(s)=\lambda(s)e(s),\qquad \pi(s)e(s)=0 .
\]
Indeed $\pi(s)\mathring U_s=0$. For actual steps $s_i$ near $s_*$,
$i=-t,\ldots,-1$, start with $h_{-t}=h$ and take
\[
           r_i=\ell U_{s_i}h_i,\qquad h_{i+1}=U_{s_i}h_i/r_i .
\]
All these tests remain odd. At the constant input $s_*$ every
divisor is $\lambda_*$. For varying inputs we need the same
divisors at every vertex.

\begin{lemma}[Following the spin]\label{lem:vertextrack}
The tests stay bounded and $0<c\le r_i\le C$. If
$\|s_{-j}-s\|_\gamma\le C\delta B^{\beta j}$ for $1\le j\le t$
with $s$ near $s_*$ and $\beta$ sufficiently small, then
\begin{equation}\label{eq:vertextrack}
     \|h_{-j}-e(s)\|_\gamma
                \le C'\big(q^{t-j}+\delta B^{\beta j}\big),
                  \qquad 0\le j\le t,
\end{equation}
for a fixed $q<1$. The same bound holds for
$|r_{-j}-\lambda(s)|$ when $1\le j\le t$.
\end{lemma}

\begin{proof}
Work on $\ell f=1$. On the difference space $\ker\ell$ use
the equivalent norm
\[
 |g|'=\sup_{p\ge0} \xi^{-p}\lambda_*^{-p}
                      \|(\mathring U_{s_*})^p g\|_\gamma,
                       \qquad q_0<\xi<1 ,
\]
finite by \eqref{eq:vertexpower}. At the base the map
\[
                 f\longmapsto \mathring U_s f/(\ell \mathring U_s f)
\]
has constant divisor $\lambda_*$ and contracts distances by
$\xi$. On a fixed closed ball about $e(s_*)$ containing $h$
in its interior, nearby inputs keep the divisor within
$\lambda_*/2$ of $\lambda_*$ and give contraction by any
preassigned $q\in(\xi,1)$. Indeed the numerator, denominator
and their first derivatives converge uniformly on the ball.
The ball stays invariant since the centre is fixed at the base.
The map is uniformly Lipschitz in $s$.

At step $-j$ compare with the fixed point $e(s)$. The next
error in this norm is at most $q$ times the present one plus
$C\delta B^{\beta j}$. Sum the geometric series with $qB^\beta<1$.
Applying $\ell$ to the unnormalized step gives the divisor bound.
\end{proof}

\section{Analytic readings at fixed dyadic points}
\label{sec:analyticpoints}

Two quantities will be compared on the same fine grid. One
is the joint expectation of the bounded tests $h$ attached to
the marked vertices. The other is the result of transporting
a single normalized spin eigenfunction at each mark. The
individual spin multipliers in the two computations may differ.
Taking a ratio with the reference pair will cancel them.

\subsection{Transport of a list}

Take a fixed list $Z=(z_1,\ldots,z_m)$ of distinct dyadic points.
Let $d\ge0$ be such that $B^d Z$ is integral. For $p\ge d$ put
\[
 F_p^s(Z)=\lambda(s)^{-mp}\,U_s^p
              \left(\prod_i\tau_{B^p z_i}e(s)\right).
\]
Define the analytic point expressions by
\begin{equation}\label{eq:analyticpoints}
    g_Z(s)=\lim_{p\to\infty}F_p^s(Z),\qquad
    \mathcal P_s(Z)=\pi(s)g_Z(s).
\end{equation}

\begin{lemma}\label{lem:analyticpoints}
The limit exists in $\mathcal B$ locally uniformly near $s_*$
and $\mathcal P_s(BZ)=\lambda(s)^m\mathcal P_s(Z)$.
For a sequence as in Lemma~\ref{lem:vertextrack}, starting
at $-t$ with $t\ge d$, write
\[
 \mathcal V_p=U_{s_{-1}}\cdots U_{s_{-p}},\qquad
 D_p=\prod_{j=1}^p r_{-j},\qquad
 F_p=D_p^{-m}\mathcal V_p\left(\prod_i
                  \tau_{B^p z_i}h_{-p}\right) \quad(d\le p\le t).
\]
With $\delta,\beta$ as in that lemma,
\begin{equation}\label{eq:pointtrack}
       \|F_t-g_Z(s)\|_\gamma\le C_Z(\delta+q_2^t)
\end{equation}
for a single $q_2<1$ independent of the order and positions.
In particular, at the constant sequence $s_*$ one may use $h$
itself in place of $e(s_*)$ in \eqref{eq:analyticpoints}.
\end{lemma}

\begin{proof}
For $p>d$ the difference $F_p^s-F_{p-1}^s$ contains exactly
the terms with a merge in the first step. Indeed all roots
are multiples of $B$, so the singleton partition gives
$F_{p-1}^s$ by translation and the eigenvalue equation.
Apply Corollary~\ref{cor:sepproduct} to get
\begin{equation}\label{eq:pointmerges}
       \|F_p^s-F_{p-1}^s\|_\gamma
                   \le C_Z D^p\exp(-c_Z B^{p-1}).
\end{equation}
The final roots $\lfloor Z\rfloor$ are bounded. The estimate
is uniform on a small complex ball and the terms are analytic.
This proves convergence. Apply $\pi(s)U_s=\pi(s)$ and shift $p$
by one for the scaling identity.

For $F_p-F_{p-1}$ the same cancellation uses
$U_{s_{-p}}h_{-p}=r_{-p}h_{-p+1}$. The difference from the
stationary increment is bounded by the right side of
\eqref{eq:pointmerges}, with $D$ enlarged, times
\[
                   C_Z(q^{t-p}+\delta B^{\beta p}).
\]
Indeed apply Lemma~\ref{lem:vertextrack} to the initial
factors and the divisors, and the difference estimate of
Corollary~\ref{cor:sepproduct} to the operators. Differencing
the inverse divisors one by one costs at most another exponential
in $p$ since they stay bounded away from zero. At $p=d$ we
have the same comparison of $F_d,F_d^s$ with a fixed constant.
Sum over $p$ and include the remaining stationary tail. The
double exponential absorbs every fixed $D$, so any $q_2$
strictly between $q$ and one works. At $s_*$ all the divisors are $\lambda_*$, proving the last
assertion.
\end{proof}

\paragraph{The ordinary value at every energy.}
At $s_*$ the limit has a direct interpretation. Using the map
\eqref{eq:stressY} with a spin in every slot, we have
\begin{equation}\label{eq:pointcolumn}
 a_\nu(g_Z(s_*))=b(h)^m E_D(\{\nu\})Y_Z(|\sigma\rangle^{\otimes m}),
       \qquad \mathcal P_{s_*}(Z)=b(h)^m S_m(Z).
\end{equation}
Indeed start with $h$ by Lemma~\ref{lem:analyticpoints}. Move
$a_\nu$ through $U_{s_*}^p$ by \eqref{eq:columnid}, gaining $B^{-p\nu}$.
Evaluate the remaining column on a sphere of radius $B^p R$,
where $R>\max_i|z_i|$. Its prefactor becomes $R^\nu$.
In coordinates at size $B^p$ the tests are now at the points
$z_i$, each at scale $B^{-p}$ with multiplier $\lambda_*^{-p}$.

To see their limit take $A$ large enough to enclose the unit test.
On a fixed sphere of radius $r$ about its mark the normalized
prediction is
\[
       \lambda_*^{-p}(A B^{-p}/r)^D w_A(h)
            = b(h)r^{-\Delta}|\sigma\rangle + O_{A,r}(B^{-cp})
\]
in second norm by Lemma~\ref{lem:firststates} and
\eqref{eq:remoteprojection}, since the test is odd. Take disjoint
such spheres inside the enclosing sphere. The product converges
in second norm by \eqref{eq:germproduct}, hence so does its prediction.
This proves the first formula. Its vacuum component is the second
since $a_0(f)=\pi(f)|\varnothing\rangle$.

\subsection{Comparison with the actual spin}

Denote by $F_{K^n}(Z)$ the lattice spin moment in
principal units at side $K^n$, as in
\sect{sec:auinvert}. No interpolation
is necessary at a fixed dyadic list for large $n$.
Write $Z_0=(0,e_1)$.

\begin{theorem}\label{thm:pointreadout}
For every fixed separated dyadic
list of even order $m$ we have
$\mathcal P_{s_*}(Z_0)>0$ and, on approach to $P$,
\begin{equation}\label{eq:pointreadout}
 \frac{F_{K^n}(Z)}{F_{K^n}(Z_0)^{m/2}}
   =
 \frac{\mathcal P_{s^\circ(x_n)}(Z)}
      {\mathcal P_{s^\circ(x_n)}(Z_0)^{m/2}}+O_Z(\varepsilon_n).
\end{equation}
In $\mathcal P_{s^\circ(x_n)}$ the subscript denotes the
conditional component of $\mathbf a^\circ(x_n)$.
\end{theorem}

\begin{proof}
Use a fine radius $r=K^n B^{-t}$ with
$t=\lceil C_1\log(1/\varepsilon_n)\rceil$.
Take $C_1$ large and then $\beta$ small with
$C_1\beta\log B<1$. Since $\varepsilon_n\ge K^{-\beta n}$
we have $n-lt\to\infty$ and $r\to\infty$.
Moreover, by Lemma~\ref{lem:visitpeak},
\[
 \max_{0\le j\le lt}\delta_{n-j}
       \le B^{\beta t}e_n\le C B^{\beta t}\varepsilon_n=o(1).
\]
An exit marker in \eqref{eq:auJ} would have value one.
Thus the entire interval stays in the chart. Write $R_0=K^n$. At each site $R_0 z_i$
take the test $h$ on the fine observations at
radius $r$, and call the joint expectation of
these tests $L(Z)$. For different positions the
tests use disjoint supports for all large $t$.

\paragraph{First, the physical comparison.}
With the independent noises integrated out the
test in one neighbourhood has a common odd spin
conditional mean $H_r$ up to translation. Let
$b_r^{\rm loc}$ be its remote coefficient in
\eqref{eq:allcoeff}. Then
\begin{equation}\label{eq:pointcoefficient}
               b_r^{\rm loc}\asymp 1/l_r,\qquad
               l_r\asymp \sqrt{A_r},
\end{equation}
where $l_r$ is the second norm of the principal
average. Indeed before the factor
$\exp(-\tau y_a^2)$ the remote coefficient of
each reading is exactly $(1-\theta)\alpha u/l_r$
in the channel notation of \eqref{eq:abreading}.
Each single spin in the averaging support has
coefficient one by the limiting ratio at infinity
for a fixed displacement, which follows also from
Lemma~\ref{lem:tuplechart} and the lower pair
bound in spin units. The first-mean change is
$O(\tau)$ by the uniform third absolute moment
of the observations. The bound on the remote
coefficient in Theorem~\ref{thm:spinfactor} proves
\eqref{eq:pointcoefficient} by taking $\tau$
small enough once. The parameter $u$ stays
in a fixed compact positive interval.

On conditioning outside a cube of radius a
small fixed multiple of $R_0$ at the site,
the conditional mean of $H_r$ has size
$O_Z(l_{R_0}/l_r)$, and replacing it by that
of $b_r^{\rm loc}$ times the central spin costs
$O_Z(B^{-\eta t} l_{R_0}/l_r)$ in supremum
for some $\eta>0$. This is
Theorem~\ref{thm:spinfactor}, its exterior version
by duality, and the one-spin prediction bound
in Theorem~\ref{thm:spintangent}. Choose the cubes
disjoint with one layer between them. Given the
complement of their interiors the replacements
can be made together by the lattice Markov
property. Keeping the other small factors in
each difference gives
\begin{equation}\label{eq:pointphysical}
      L(Z)=(b_r^{\rm loc} l_{R_0})^m
                       \left(F_{R_0}(Z)+O_Z(B^{-\eta t})\right).
\end{equation}
At the ordinary law \eqref{eq:pointcolumn} gives
$\mathcal P_{s_*}(Z_0)=b(h)^2c_\sigma>0$.

\paragraph{Second, the observation calculation.}
Write $s=s^\circ(x_n)$ and let relative index $-p$ refer to
level $n-lp$. By \eqref{eq:passagewindow} the hypothesis of
Lemma~\ref{lem:vertextrack} holds with $\delta=\varepsilon_n$.
The input $h$ has mean zero in the actual law by spin reversal.
The step identities \eqref{eq:aualljumps} now give exactly
$D_t^{-m}L(Z)=\pi_n F_t$, since $B^t Z$ is integral.
Use \eqref{eq:pointtrack} and
$\|\pi_n-\pi(s)\|=O(\varepsilon_n)$ to obtain
\begin{equation}\label{eq:pointobserved}
        D_t^{-m} L(Z)=\mathcal P_s(Z)+O_Z(\varepsilon_n+q_2^t).
\end{equation}
All divisors are the same for every vertex, including the
two reference marks. Both $q_2$ and the single-spin exponent
in \eqref{eq:pointphysical} can be fixed before choosing the
lists or a finite order of Taylor expansion below.

Choose $C_1$ sufficiently large for both
$B^{-\eta t}$ and $q_2^t$ to be $O(\varepsilon_n)$.
Choose the discount as indicated above, ensuring
$\varepsilon_n B^{\beta t}\to0$. For the reference pair the normalized values
$F_{R_0}(Z_0)$ and $\mathcal P_s(Z_0)$ stay bounded away
from zero. Taking ratios in \eqref{eq:pointphysical} and
\eqref{eq:pointobserved} proves
\eqref{eq:pointreadout}. The two common amplitude
factors never had to be compared at relative
accuracy $\varepsilon_n$.
\end{proof}

\section{Testing an estimate at each Taylor order}
\label{sec:residualforms}
Return to the moment coordinates near $P$. Let $\mathcal O$ be the
ring of real analytic germs at zero in these coordinates, $\mathfrak m$
its maximal ideal, and
\[
  I=\{f\in\mathcal O : f(x_n)=O(\varepsilon_n)
                     \text{ on approach to }P\}.
\]
This is an ideal contained in $\mathfrak m$ since
$P$ occurs on the progression by the rounding argument in
\sect{sec:assembly}. The following test
lets us establish estimates at the visits by exact computation
in the finite real algebras
\begin{equation}\label{eq:gridjet}
        A=\mathcal O/(I+\mathfrak m^{d+1}),\qquad d=0,1,\ldots
\end{equation}

\begin{lemma}[Testing in norm]\label{lem:residualjet}
For an analytic germ $f$ with values in a real Banach space $E$,
the bound $\|f(x_n)\|=O(\varepsilon_n)$ on approach to $P$ holds
if and only if its image in $A\otimes E$ is zero for every $d$.
\end{lemma}
\begin{proof}
Necessity follows by applying scalar functionals, which separate
the coefficients in any basis of $A$. To prove sufficiency, assign
positive rationally independent weights to the variables. Monomials
have distinct weights with finite initial intervals. For nonzero
elements of $I$ take the monomials of least weight. The resulting
set is closed under taking multiples and has finitely many minimal
elements under divisibility. Indeed any infinite list of exponents
has a subsequence nondecreasing in each coordinate, by extraction
one coordinate at a time. Choose $p_i\in I$ with these minimal
leading monomials $e_i$ and leading coefficients one.

Divide the series for $f$ by assigning each divisible term to the
first $e_i$ that divides it. In the sum of coefficient norms weighted
by $t$ to the monomial weight, take $t>0$ so small that the series
converge absolutely and $\|p_i-e_i\|_t\le\|e_i\|_t/2$. Replacing
$e_i$ by $p_i$ in the division leaves an error of norm at most
$\|f\|_t/2$, besides the indivisible terms. Iterate on this error.
The quotient series for $p_i$ has norm at most $2\|f\|_t/\|e_i\|_t$.
Thus
\[
               f=\sum_i a_i p_i+R
\]
with analytic $E$-valued coefficients and $R$ supported on
indivisible monomials. The remainder is linear, and each of its
coefficients uses only a finite initial interval since the errors
strictly increase in weight.

On scalar elements of $I$ the remainder belongs to $I$, hence
vanishes by its support. Every coefficient of $R$ therefore vanishes
when the images in \eqref{eq:gridjet} are zero, by scalar evaluation
and by taking $d$ large enough for that coefficient. The finite sum
gives the required estimate. This includes $I=0$ with the sum empty.
\end{proof}

\subsection{Stationary identities}
\label{sec:gridstationary}

Recall $\mathbf a^\circ(x)=(s^\circ(x),\pi(s^\circ(x)))$ from
\sect{sec:offsets}. By Theorem~\ref{thm:augraph} and
Lemma~\ref{lem:visitpeak},
\begin{equation}\label{eq:gridq}
 s^\circ(0)=s_*,\qquad s^\circ(x_n)-s_n=O(\varepsilon_n)
\end{equation}
on approach to $P$. For fixed analytic expressions
in $s$ substitute $s=s^\circ(x)$. Apply Lemma~\ref{lem:residualjet}
also with spaces of bounded operators as targets.

At each fixed order use $\mathcal B_A=A\otimes\mathcal B$
and any fixed coefficient norm. Equality on actual
inputs of analytic functions of finitely many states
gives equality in $A$ on the repeated stationary
input $(s^\circ(x),\pi(s^\circ(x)))$ by
\eqref{eq:passagewindow} and \eqref{eq:gridq}.
In particular in $A$ we have
\begin{align}
      U=L,\qquad \pi U=\pi,\qquad
      \pi\tau_v=\pi,\qquad \pi\sigma=\pi,\qquad
      U\tau_{Bv}=\tau_v U\qquad(v\in\Z^3,\ \sigma\in\mathcal G).
                                              \label{eq:gridstationary}
\end{align}
Use the functional $\pi=\pi(s^\circ(x))$. For instance
$\pi_n$ is invariant under all fixed lattice-cell
shifts at level $n$, and evaluating the same
identity on this stationary input costs
$O_v(\varepsilon_n)$. The last equality also
holds before passage to $A$ by
Lemma~\ref{lem:seproots}. Here and below an
unsubscripted operator within $A$ is the evaluation
of the corresponding analytic germ there.
The vertex $e$ is spin-odd and invariant under
spatial symmetries in $A$, by the circle projection
on the simple eigenvalue applied to $h$, using
\eqref{eq:gridstationary}. All uses of observation identities at this
order are at fixed lists or involve convergent
Banach estimates. No positivity of a coefficient
of positive order is used.
With $b_0$ as in \sect{sec:ausystem} define
\[
       \Delta(x)=-b_0(\mathbf a^\circ(x))/\log K .
\]
Let $\Delta_A$ be its image in $A$. We now use the local inversion
estimate of \sect{sec:auinvert} only at fixed lists.
\begin{corollary}[Inversion on the stationary coefficients]
\label{cor:pointinversion}
In $A$ let $\mathcal P(Z)$ and
$\lambda$ denote the images of the germs
$\mathcal P_{s^\circ(x)}(Z)$ and $\lambda(s^\circ(x))$.
Then
\[
      \lambda=B^{-\Delta_A},\qquad
      \mathcal P(Z)
        =\prod_{z\in Z}(h_0/|z|^2)^{\Delta_A}
                              \mathcal P(h_0 I_0 Z),
           \qquad I_0 z=z/|z|^2
\]
whenever $Z$ and its image are separated dyadic
lists of even order off zero and $h_0>0$ is fixed.
\end{corollary}
\begin{proof}
On the original lattice inversion has error
$O_{Z,h_0}(\varepsilon_n)$ by Lemma~\ref{lem:visitinversion}. Its
exponent differs from $\Delta(x_n)$ by $O(\varepsilon_n)$
by the analytic unit formula and
\eqref{eq:passagewindow}. Divide the lattice
identity by the same reference pair on both
sides and apply Theorem~\ref{thm:pointreadout}.
This puts the discrepancy of the analytic
readings in $I$, since the reference factor
is a unit. For a pair
away from the origin compose two inversions
to give the dilation by $B$, choosing for
example $(e_1,2e_1)$ and the unit inversion
first. Compare with
$\mathcal P(B Z)=\lambda^2\mathcal P(Z)$ for
this pair. Cancel its nonzero ordinary value
and take the square root with positive ordinary
part. The assertions are for each fixed list
separately. No estimates through a shrinking
analytic neighbourhood as the denominator of
the points increases have been used.
\end{proof}

\section{The first interaction with a distant list}
\label{sec:gridpairing}

Recall the dimension-three frame \eqref{eq:gridframe}. Write
$k=k(P)$ and $\rho=B^{-3}$. From here through the end of the chapter
assume $r>0$, so that $k>0$ by Theorem~\ref{thm:augraph}.

Take $k$ separated dyadic lists $Z_a$ of even
orders $m_a$ in $1/3<|z|<1/2$, with independent
ordinary projections on the invariant space at
three. Ordinary density and analytic continuation
give such lists. Put
\[
          Z_i'=h_0 I_0 Z_i,\qquad I_0 z=z/|z|^2,
                  \qquad 2<|z'|<3 \quad (z'\in Z_i').
\]
One can choose $h_0$ arbitrarily close to one so
all the $Z_i'$ are dyadic. Clear the denominators
of the finitely many rational inverted coordinates
by a common positive integer and multiply this
integer by a suitable dyadic rational. Use the
analytic weights
\[
   w_i(s)=\prod_{z\in Z_i}
         (h_0/|z|^2)^{-\log\lambda(s)/\log B}.
\]
Average over the spatial cubic group on each
list separately, including its test expressions
below. In forming products of two lists always
use two independent averages.

For each inner list take the analytic test $g_a(s)=g_{Z_a}(s)$
of \eqref{eq:analyticpoints}, with the indicated averaging. Let
$b\ge1$ be large enough that $B^b$ clears all inner and outer
denominators. At every outer point put the same test $\psi$,
translated from the origin. For $j\ge b$ set, suppressing $s$,
\begin{equation}\label{eq:gridfar}
 A_{i,j}[\psi] f=w_i\lambda^{-m_i j}
      \pi\left(f\prod_{z\in Z'_i}\tau_{B^j z}\psi\right),
              \qquad A_{i,j}=A_{i,j}[e] .
\end{equation}
In the spatial average move the list of points, keeping $\psi$
fixed. We will use $e$ and its translates. Group the terms by
the first level at which two tests interact.

\begin{lemma}[Decomposition on one grid]\label{lem:gridfar}
Write $\widehat U=\lambda^{-1}U$. There are rows
$\ell_{i,p}[\psi]$, homogeneous of degree $m_i$ in $\psi$ and
analytic in $s$ on a fixed complex ball, with
\begin{align}
 A_{i,j}[\psi]
     &=\sum_{p=b}^j\ell_{i,p}[\widehat U^{j-p}\psi]\,U^{j-p},
                                           \label{eq:gridseries}\\
 \|\ell_{i,p}[\psi]\|&\le C e^{-c B^p}\|\psi\|_\gamma^{m_i}.
                                           \label{eq:outertest}
\end{align}
In particular $\ell_{i,p}=\ell_{i,p}[e]$ gives
$A_{i,j}=\sum_{p=b}^j\ell_{i,p} U^{j-p}$. Moreover
\begin{equation}\label{eq:gridpoints}
 A_{i,j}g_a=w_i\lambda^{-m_i j}\mathcal P_s(Z_a,B^j Z_i')
                                      +O(e^{-cB^j}) .
\end{equation}
Constants may depend on the fixed lists.
\end{lemma}

\begin{proof}
Put $\ell_{i,b}[\psi]=A_{i,b}[\psi]$. For $p>b$ put
\[
       \ell_{i,p}[\psi]=A_{i,p}[\psi]-A_{i,p-1}[\widehat U\psi]U .
\]
Apply $\pi U=\pi$ once in the first term. In \eqref{eq:sepcluster}
the singleton partition is exactly the second term, since all
outer roots are multiples of $B$. For the other partitions take
$p-1$ further steps before applying $\pi$. The final roots are
bounded and the first-step distances are at least $c_0 B^{p-1}$.
By Corollary~\ref{cor:sepproduct} the row norm costs at most
$C D^p\exp(-c_1 B^{p-1})\|\psi\|_\gamma^{m_i}$. This gives
\eqref{eq:outertest}, including the fixed bottom row after
increasing $C$. Iterate the defining difference to obtain
\eqref{eq:gridseries}. For $\psi=e$ use $\widehat U e=e$.

\paragraph{Inserting the inner list.}
Take the approximant at depth $t\ge b$. For $0\le r\le t$ let
\[
 G_{r,t}=\lambda^{-m_a(t-r)}U^{t-r}
                 \left(\prod_{z\in Z_a}\tau_{B^t z}e\right)
        =F_{t-r}^s(B^r Z_a).
\]
The product at depth $t$ gives $G_{t,t}$ and $G_{0,t}\to g_a$.
By \eqref{eq:gridseries} for the outer row at $j+t$,
\begin{align}
 w_i\lambda^{-m_i j}\pi F_t^s(Z_a,B^j Z_i')
   &=\lambda^{-m_a t} A_{i,j+t} G_{t,t}\notag\\
   &=A_{i,j} G_{0,t}
      +\sum_{r=1}^t\lambda^{-m_a r}\ell_{i,j+r}G_{r,t}.
                                           \label{eq:innerrow}
\end{align}
Only the last sum needs an estimate.

Joining the final roots to zero costs at most $\exp(C B^r)$
since each path has length $O(1+B^r)$. Thus
$\|G_{r,t}\|_\gamma\le C\exp(C B^r)$ uniformly in $t$. Indeed for
fixed $r$ start at depth $q=\max(0,b-r)$ in $F_q^s(B^r Z_a)$.
This requires at most $b$ steps. Each subsequent increment at
depth $q$ costs at most
\[
              C e^{C B^r}D^q \exp(-c B^{q+r-1})
\]
by the proof of \eqref{eq:pointmerges}, retaining the final
joining cost and the first-step separation. These bounds sum
uniformly after removing $e^{C B^r}$. Hence the last sum in
\eqref{eq:innerrow} costs at most
\[
        C\sum_{r\ge1} D^r \exp(C B^r-c B^{j+r})
                                     \le C'e^{-c'B^j}
\]
for all large $j$. Let $t\to\infty$ to get \eqref{eq:gridpoints}.
All bounds on the complex ball pass to each fixed Taylor order
by Cauchy's formula, including \eqref{eq:outertest} for bounded
inputs over the algebra by multilinearity in the outer slots.
\end{proof}

\subsection{Extracting energy three by finite differences}

Define the analytic matrices with columns and rows respectively
\begin{align}
       C_a(s)&=u_s g_a(s),&
       {\check C}_i(s)&=\sum_{p=b}^\infty
                     \ell_{i,p}(s)E_s R_s^{-p}.
                                           \label{eq:gridmatrices}
\end{align}
The series converges normally since $R_s$ stays invertible
with bounded inverse. Let $A_j$ denote the matrix of rows
$A_{i,j}$. Write $\mathsf S$ for the forward shift in $j$.

\begin{lemma}[Isolation at a fixed Taylor order]\label{lem:filter}
Work in \eqref{eq:gridjet} at order $d$. Choose $D_0>3$
strictly below the next radial energy. There is a real polynomial
$q$ such that, in row norm over the algebra,
\begin{equation}\label{eq:gridfilter}
          (q(\mathsf S) A)_j={\check C} R^j u+O(B^{-D_0j}).
\end{equation}
After division by $\rho^j$, $\rho=B^{-3}$, the main term is
a polynomial in $j$ of degree at most $d$.
\end{lemma}

\begin{proof}
By \eqref{eq:gridstationary} the rows are invariant, so we
can average the input over $\mathcal G$ first. Use $U=L$ in
this algebra. On the invariant space let $P_\nu$ denote the
spectral projection near $B^{-\nu}$ for each ordinary energy
$\nu\le3$, so $P_3=E u$. On each such summand,
\[
              (L-B^{-\nu})^{d+1}P_\nu=0.
\]
Indeed $(L-B^{-\nu})P_\nu$ has zero constant coefficient
by Proposition~\ref{prop:auobspec}, and the maximal ideal
has zero $(d+1)$st power. Take
\[
   q(t)\equiv0\pmod{(t-B^{-\nu})^{d+1}}\quad(\nu<3),\qquad
   q(t)\equiv1\pmod{(t-\rho)^{d+1}} .
\]
Multiply the product of the first moduli by the Taylor polynomial
of its reciprocal through order $d$ at $\rho$. There are only
finitely many factors by Theorem~\ref{thm:counting}.

On the complement of these summands the powers of $L$ cost
$O(B^{-D_0j})$. Use a resolvent integral on $|z|=B^{-D_0}$
in a small complex neighbourhood, using \eqref{eq:gridpower} at
the base and the Neumann series nearby. Take the coefficients
by Cauchy's formula. Thus
\[
                   L^j q(L)=E R^j u+O(B^{-D_0j}).
\]
Apply $q(\mathsf S)$ to \eqref{eq:gridseries}. For $p\le j$
this inserts $q(L)$ after $L^{j-p}$. Terms with $p>j$ cost
$O(e^{-c B^j})$ by the row bound. Summing the power errors costs
at most $C B^{-D_0j}\sum_{p\ge b}e^{-c B^p}B^{D_0 p}$.
In the main term extend the sum to infinity at the same cost,
using at most exponential growth of $R^{-p}$. This gives
\eqref{eq:gridfilter}. Finally $N=\rho^{-1}R-1$ has entries
in the maximal ideal, so
\begin{equation}\label{eq:gridpolynomial}
               \rho^{-j}R^j=\sum_{a=0}^d\binom ja N^a .
\end{equation}
\end{proof}

\begin{proposition}\label{prop:gridpairing}
The matrices $C(s),{\check C}(s)$ in \eqref{eq:gridmatrices} are
invertible near the base, and ${\check C}_*=h_0^{-3}C_*^{\mathsf T}$.
There is an analytic real symmetric matrix $S_s$
positive definite near the base with $S_*=1$
such that on the given visits
\begin{equation}\label{eq:gridpairing}
   S_s R_s-R_s^{\mathsf T} S_s=O(\varepsilon_n),
                          \qquad s=s^\circ(x_n).
\end{equation}
\end{proposition}

\begin{proof}
Work in any algebra \eqref{eq:gridjet}. The point matrix on
the right of \eqref{eq:gridpoints} is symmetric. In fact
inversion with multiplier $h_0 B^j$ sends
$(Z_a,B^j Z_i')$ to $(B^j Z_a', Z_i)$.
The factor in Corollary~\ref{cor:pointinversion} is
$w_a\lambda^{-j m_a}\lambda^{j m_i}/w_i$, exactly the change
of prefactor. The independent group averages commute with
this exchange. Thus for $g$ the column map with entries $g_a$,
the skew part of $A_j g$ costs $O(e^{-c B^j})$.

Apply $q(\mathsf S)$ and divide by $\rho^j$. By
\eqref{eq:gridfilter} the skew part of ${\check C}(\rho^{-j}R^j)C$
tends to zero. Each coefficient is a polynomial in $j$
by \eqref{eq:gridpolynomial}, hence that skew part vanishes
identically. The values at $j=0,1$ show that
\begin{equation}\label{eq:gridtwomatrices}
                     {\check C}C\quad\text{and}\quad {\check C}RC
                      \quad\text{are symmetric in }A .
\end{equation}

\paragraph{Ordinary value and normalization.}
At $s_*$ write $|Z_a\rangle_h$ for the invariant sphere
preparation of $Z_a$ with each spin multiplied by the coefficient
$b(h)$ of Lemma~\ref{lem:vertexspin}. By \eqref{eq:pointcolumn} the
column $C_a(s_*)$ is exactly its energy-three projection. Thus
$C_*$ is invertible by the choice of lists. The same formula
identifies the point matrix at the base.
With $t=h_0 B^j$ its $(i,a)$ entry is
\begin{equation}\label{eq:gridradial}
  w_i(s_*)\lambda_*^{-j m_i}\mathcal P_{s_*}(Z_a,B^j Z_i')
             = {}_h\langle Z_i|t^{-D}|Z_a\rangle_h .
\end{equation}
In fact \eqref{eq:Dsemi} and \eqref{eq:radip} give, before
averaging and with $b(h)^{m_a+m_i}$ suppressed,
\begin{align*}
 \langle Z_i|t^{-D}|Z_a\rangle
    &=t^{-m_a\Delta}\prod_{z\in Z_i}|z|^{-2\Delta}
                                    \,S(I_0 Z_i,Z_a/t)\\
    &=t^{m_i\Delta}\prod_{z\in Z_i}|z|^{-2\Delta}
                                    \,S(B^j Z_i',Z_a).
\end{align*}
The last weight is $w_i(s_*)\lambda_*^{-j m_i}$.
Apply $q(\mathsf S)$ in degree zero
and divide by $\rho^j$. The lower energies vanish, the higher
ones tend to zero by the gap, and energy three gives
$h_0^{-3}C_*^{\mathsf T}C_*$. By \eqref{eq:gridfilter} this
equals ${\check C}_* C_*$, proving the formula for ${\check C}_*$.

Take $S_s$ to be the symmetric part of
$h_0^3 C(s)^{-\mathsf T} {\check C}(s)$. Its value at the base is one,
so it stays positive definite nearby. Multiplying the two
matrices in \eqref{eq:gridtwomatrices} by $C^{-\mathsf T}$
and $C^{-1}$ on the left and right shows that in every $A$,
$S=h_0^3 C^{-\mathsf T}{\check C}$ and $S R$ is symmetric.
Lemma~\ref{lem:residualjet} gives \eqref{eq:gridpairing}.
\end{proof}

\section{Moving the inner test on the fine grid}
\label{sec:gridtranslation}

At the conformal law \eqref{eq:primaryrow} gives translation
invariance at energy three. Near this law let $Q_s$ be the sum of
the spectral projections of $L_s$ near $B^{-\nu}$ for $\nu\le3$
on the whole test space, including both spin parities.

\begin{theorem}[Translation at energy three]\label{thm:gridtranslation}
For fixed $v\in\Z^3$ put $D_s=u_s(\tau_v-1)$ on $\mathcal B$.
On approach to $P$,
\begin{equation}\label{eq:gridtranslation}
            \|D_{s^\circ(x_n)}\|=O_v(\varepsilon_n).
\end{equation}
In fact, at every input $s$ near $s_*$ it suffices to control
the translation on the complementary space,
\begin{equation}\label{eq:rowdifference}
         \|D_s\|\le C_v\|D_s(1-Q_s)\|
                  = C_v\|u_s\tau_v(1-Q_s)\|.
\end{equation}
\end{theorem}

\begin{proof}
We have $u_s Q_s=u_s$ by \eqref{eq:gridframe}. All rows in
\eqref{eq:rowdifference} kill spin-odd tests.

\paragraph{Excluding a contribution below the cutoff.}
Let $\mathcal P_0$ be point reflection and
$\Sigma_v=\sum_{j=0}^{B-1}\tau_{jv}$. We have the exact identities
\begin{equation}\label{eq:shiftrow}
         D_s L_s=R_s D_s\Sigma_v,\qquad
         D_s\mathcal P_0=-D_s\tau_{-v}.
\end{equation}
Indeed $L_s\tau_{Bv}=\tau_v L_s$ by Lemma~\ref{lem:seproots}
since this relation is preserved by each cubic conjugation.
Use $u_s L_s=R_s u_s$, $\tau_{Bv}-1=(\tau_v-1)\Sigma_v$ and
$u_s\mathcal P_0=u_s$.

If \eqref{eq:rowdifference} failed, take $s\to s_*$ with
$\|D_s(1-Q_s)\|=o(\|D_s\|)$ and $D_s\ne0$. The rows
$D_s/\|D_s\|$ have a subsequence converging in norm, since
$Q_s\to Q_*$ and $Q_*$ has finite rank. The limit $H=H Q_*$
has norm one. Choose the largest $\nu\le3$ with $H b_\nu\ne0$
using \eqref{eq:columnid}. We have $a_\mu b_\nu=0$ for
$\mu\ne\nu$ by disjointness of the projections, and $a_\nu b_\nu=1$.
Thus \eqref{eq:translatecolumn} gives $H\tau_{jv}b_\nu=H b_\nu$
for every integer $j$. The first identity of \eqref{eq:shiftrow}
in the limit on $b_\nu$ gives
\[
       B^{-\nu} H b_\nu=\rho B H b_\nu .
\]
Hence $\nu=2$. The second identity forces $H b_2$ to be odd
under point reflection. But $H$ kills spin-odd tests and
$b_2$ intertwines both parities. A nonzero $H b_2$ therefore
requires a spin-even, point-odd state at energy two, contrary
to Lemma~\ref{lem:oddenergy}.

\paragraph{Moving the shift to the outer tests.}
It remains to bound the right side of \eqref{eq:rowdifference}.
Work in any algebra \eqref{eq:gridjet}. By \eqref{eq:gridstationary}
we have $U=L$. For $D_0$ as in Lemma~\ref{lem:filter} the same
contour estimate on the complement of $Q$ gives
\begin{equation}\label{eq:griddecay}
             \|U^p(1-Q)\|_A\le C_A B^{-D_0p}.
\end{equation}
Translation invariance of $\pi$ gives
$A_{i,j}\tau_v f=A_{i,j}[\tau_{-v}e]f$ for every fixed $v$.
This leaves the roots at $B^j z$. The test $\psi=\tau_{-v}e$
is centred since $\pi\tau_{-v}=\pi$. Consequently
\begin{equation}\label{eq:shiftedspin}
               \sup_{p\ge0}\|\widehat U^p\psi\|_A\le C_{A,v}.
\end{equation}
Indeed on the centred test these are the powers of
$\lambda^{-1}\mathring U$ in $A$ since $\pi U=\pi$. Apply Cauchy's
formula to \eqref{eq:vertexpower} on a small complex ball.

For $f$ with $Qf=0$, combine \eqref{eq:gridseries},
\eqref{eq:outertest} and \eqref{eq:griddecay} to get
\[
     |A_{i,j}\tau_v f|_A
       \le C_{A,v}\|f\|_A\sum_{p=b}^j e^{-c B^p} B^{-D_0(j-p)}
       \le C'_{A,v}\|f\|_A B^{-D_0j}.
\]
The same decay holds after applying $q(\mathsf S)$. Hence by
\eqref{eq:gridfilter} the polynomial ${\check C}(\rho^{-j}R^j)u\tau_v f$
tends to zero as $j\to\infty$. Its value at $j=0$ vanishes and ${\check C}$ is invertible.
We have proved
\begin{equation}\label{eq:gridfactor}
            u\tau_v(1-Q)=0
                   \qquad\text{for every }v\in\Z^3.
\end{equation}

Lemma~\ref{lem:residualjet} applied to the operator on the left
of \eqref{eq:gridfactor} gives an $O_v(\varepsilon_n)$ bound
in norm at $s^\circ(x_n)$. Equation~\eqref{eq:rowdifference}
finishes the proof.
\end{proof}

\section{An analytic metric and the projected step}
\label{sec:gridform}

Let $T$ be the analytic map on log conditionals
for the change from level $n$ to $n+l$.
With the contribution $V$ at zero in \eqref{eq:auallocate}, set
\begin{equation}\label{eq:gridW}
                          W_s g=u_s Vg .
\end{equation}
For $s=s^\circ(x)$ as in \eqref{eq:gridq} define
\begin{align}
   J(x)&=W_s Ds^\circ(x),\qquad
     F(x)=W_s(T(s)-s),\notag\\
   M(x)&=J(x)^{\mathsf T}S_s J(x),\qquad
   \alpha(x)=\frac1l F(x)^{\mathsf T}S_s J(x)\,\mathrm dx .
                                              \label{eq:gridform}
\end{align}
At zero, \eqref{eq:tworesponses} identifies $J(0)v/\log K$
with the trace insertion in the direction of the limiting step $v$.
Suppose there is at least one moment coordinate.

\begin{theorem}\label{thm:gridform}
These are analytic germs, with $M(x)$
symmetric positive definite on a neighbourhood of
zero. One has $F(0)=0$, $DF(0)=0$. On approach
to the one conformal law $P$,
\begin{align}
   \alpha(x_n)&=M(0)v_n+o(\varepsilon_n),&
   |\mathrm d\alpha(x_n)|&=O(\varepsilon_n),
                                               \label{eq:gridvisit}
\end{align}
identifying covectors with column vectors.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:gridtangent} gives full column
rank of $W_* Ds^\circ(0)$, since the chosen moments
are inverse coordinates on the graph and the
columns at zero are constant variations.

Together with Proposition~\ref{prop:gridpairing}
this proves positivity. The constant variation
equations give $DT(s_*)Ds^\circ(0)=Ds^\circ(0)$, proving
the two vanishing assertions.

\paragraph{The derivative of the observation step.}
We first give a bound at any two successive actual steps with
inputs $z$ and $z'=T(z)$ in the chart. Only the six unit shifts
enter. Put
\[
                 d_z=\max_{e\in\Z^3,\ |e|=1}\|u_z(\tau_e-1)\|_{\rm op}.
\]
We claim
\begin{equation}\label{eq:gridadjoint}
 \|W_z DT(z)-B^3 R_z W_z\|_{\rm op}
                   \le C_B\big(d_z+\|z'-z\|_\gamma\big).
\end{equation}
Here the norm tests every direction in $\mathcal B$, including
ones which need not come from laws.

First estimate the allocation $\mathcal D$ in \eqref{eq:auallocate}.
For a component $h_D$ supported on a connected $D\ni0$,
\[
  u_z(\mathcal D h_D-h_D)
                    =\sum_{i\in D}u_z(\tau_{-i}-1)V_i h_D .
\]
Indeed the $V_i h_D$ sum to $h_D$ up to a constant, and
$u_z$ kills constants since $L_z1=1$. Walk from zero to $i$ inside
$D$ in fewer than $|D|$ steps. At each vertex $k$ the translated
difference $\tau_{-k}V_i h_D$ still has a support $D-k$ containing
zero. Thus the right side costs at most
$2d_z |D|^2e^{\gamma|D|}\|h_D\|_\infty$. Summation gives
\begin{equation}\label{eq:unitshift}
        |u_z(\mathcal D h-h)|\le C d_z\|h\|_{\gamma'}
                          \qquad(\gamma'>\gamma).
\end{equation}

By Proposition~\ref{prop:audstep}, $V DT(z)g=\mathcal D h$ with
\[
 h=\sum_{i\in\{0,\ldots,B-1\}^3}U_z\tau_i Vg
                       +(D\lambda_{\rm ch}(z)g)H_z,\qquad
 \|h\|_{\gamma'}\le C_B\|g\|_\gamma .
\]
At actual inputs $U_z=L_z$, so $u_z U_z=R_z u_z$.
For each of the finitely many $i$, telescoping unit shifts gives
$u_z\tau_i Vg=W_zg+O_B(d_z\|g\|_\gamma)$. For the remaining term
use $U_{z'}H_z=0$ by \eqref{eq:auzeroH}. Thus
\[
      u_z H_z=R_z^{-1}u_z(U_z-U_{z'})H_z=O_B(\|z-z'\|_\gamma).
\]
Together with \eqref{eq:unitshift} this proves \eqref{eq:gridadjoint}.

Take $z=s_n$ and $s=s^\circ(x_n)$. By \eqref{eq:gridq} and
\eqref{eq:passagewindow}, both $z$ and $z'$ are within
$O(\varepsilon_n)$ of $s$. Hence $d_z=O(\varepsilon_n)$ by
Theorem~\ref{thm:gridtranslation} and analyticity. The same
comparison in \eqref{eq:gridadjoint} yields
\[
      W_s(DT(s)-1)=(B^3 R_s-1)W_s+O_{\rm op}(\varepsilon_n).
\]
Also $T(s)-s=O(\varepsilon_n)$ by analytic
comparison and \eqref{eq:passagewindow}.
In particular
\[
     F(x_n)=O(\varepsilon_n),\qquad
     DF(x_n)=(B^3 R_s-1)J(x_n)+O(\varepsilon_n).
\]
When differentiating \eqref{eq:gridform},
terms with derivatives of $S_s,J$ are already
$O(\varepsilon_n)$. The remaining matrix
$J^{\mathsf T}S_s(B^3 R_s-1)J/l$ is symmetric
up to $O(\varepsilon_n)$ by
\eqref{eq:gridpairing}. This proves the
exterior derivative estimate.

\paragraph{The value of the form.}
Let $r_n=s^\circ(x_n)-s_n$ just in this paragraph.
Since $T(s_n)=s_{n+l}$, Taylor expansion yields
\begin{align*}
  F(x_n)&=J(x_n)(x_{n+l}-x_n)
          + W_s\big(DT(s)r_n-r_{n+l}\big)
          +O(\varepsilon_n^2).
\end{align*}
Use the divided changes of \eqref{eq:passageaffine}.
They give $x_{n+l}-x_n=l v_n+o(\varepsilon_n)$
and $s_{n+l}-s_n=l Ds^\circ(0)v_n+o(\varepsilon_n)$.
Since $x_n\to0$ and $x_{n+l}-x_n=O(\varepsilon_n)$,
the change of $s^\circ$ equals $Ds^\circ(0)(x_{n+l}-x_n)$
up to $o(\varepsilon_n)$. Thus $r_{n+l}-r_n=o(\varepsilon_n)$.
Finally \eqref{eq:gridadjoint} at
$z=z'=s_*$ gives $W_*(DT(s_*)-1)=0$ by \eqref{eq:primaryrow}.
The entire middle term is $o(\varepsilon_n)$.
This finishes \eqref{eq:gridvisit}.
\end{proof}

%% file: 43-limit.tex
\chapter{The length of a visit}\label{ch:limit}
\begin{chapterguide}
Where the discounted trace exceeds the contributions of both
endpoints, the indices form one interval of peaks. The one-form of
Theorem~\ref{thm:gridform} gives a potential whose signed power
increases throughout this interval. Two geometric sums cover the ends.
\par\smallskip
\road{sec:smallcurl}{A potential for an analytic one-form}\enspace\textcolor{ruleline}{/}\enspace
\road{eq:visitends}{The middle interval}\enspace\textcolor{ruleline}{/}\enspace
\road{eq:visitstep}{Gain on a peak}.
\end{chapterguide}

\section{A potential for an analytic one-form}
\label{sec:smallcurl}

We only control $\mathrm d\alpha$ at visited points. Use Euclidean
norms throughout, including for the coefficients of forms.
\begin{lemma}[A weighted error bound]
\label{lem:smallcurl}
Suppose that $\alpha$ is a real
analytic one-form near $0\in\R^r$ and put
\[
        w=(|\alpha|^2+|\mathrm d\alpha|^2)^{1/2}.
\]
If $w(0)=0$, there exist a Lipschitz function $H$ on a ball
about zero and constants $C<\infty$, $0<\theta\le1$ such that
\begin{align}
 |H(y)-H(x)-\textstyle\int_{[x,y]}\alpha|
         &\le C\max(|x|,|y|)\int_{[x,y]} w\,\mathrm d\ell,
                            \label{eq:smallcurlsegment}\\
 |H(x)|&\le C w(x)^{1+\theta} .
                            \label{eq:smallcurlvalue}
\end{align}
The first integral is oriented from $x$ to $y$.
\end{lemma}

\begin{proof}
Use two paths, a contraction to define $H$ and a gradient
curve to bound its value.

\paragraph{The contraction.}
By the Lipschitz conic structure theorem of Valette
\cite[Theorem~3.5 and Remark~3.6, pp.~799--800 and~804]{valette},
for finitely many subanalytic set germs at zero a single
radius-preserving Lipschitz homeomorphism $L$ of a small closed
ball takes the straight cones on their links to the respective sets.
Part~(i) of that theorem gives
\[
         r_s(z)=L(s L^{-1}(z)),\qquad
         \operatorname{Lip}(r_s)\le C_0 s\quad (0\le s\le1).
\]
The speed in $s$ is at most $\operatorname{Lip}(L)|z|$ by radius
preservation. We use no Lipschitz estimate for $L^{-1}$ at zero.

Use the two graphs $u=w(x)$ and
$u=0$ in $\R^{r+1}$. They are semianalytic, since
$w^2$ is analytic. Starting at $(x,w(x))$ write
the horizontal projection of its contraction as
$c_s(x)$. The vertical coordinate is $w(c_s(x))$.
Compare with the contraction of $(x,0)$ to obtain
\[
 w(c_s(x))\le C_0s w(x),\qquad
 \operatorname{Lip}(c_s)\le C_1s,\qquad
 |\partial_s c_s(x)|\le C_1 |x|
\]
where the last estimate applies almost everywhere
in $s$. We have used the local Lipschitz bound on
$w$. Shrink the ball in the $x$ variables so both
graphs remain in the original domain.

Set
\[
         H(x)=\int_0^1\alpha(c_s(x))[\partial_s c_s(x)]\dd s .
\]
It vanishes on $w=0$. To compare two values, join the moving
endpoints by the straight segment
$z(s,t)=(1-t)c_s(x)+tc_s(y)$. Let $J(s)$ be the integral of
$\alpha$ on this segment. It is Lipschitz. Whenever both endpoints
are differentiable, differentiating under the integral and
integrating by parts in $t$ gives
\[
   J'(s)=\big[\alpha(z)[\partial_s z]\big]_{t=0}^{t=1}
       +\int_0^1 \mathrm d\alpha(z)[\partial_s z,\partial_t z]\dd t .
\]
Here $|\partial_s z|\le C\max(|x|,|y|)$,
$|\partial_t z|\le Cs|y-x|$ and, by comparison with $c_s(x)$,
$w(z)\le Cs(w(x)+|y-x|)$. Integration in $s$ gives
\[
 \left|H(y)-H(x)-\int_{[x,y]}\alpha\right|
       \le C\max(|x|,|y|)\,|y-x|\big(w(x)+|y-x|\big).
\]
Sum over equal subdivisions of $[x,y]$ and let the mesh go to
zero. The squared lengths sum to zero in the limit and the
remaining Riemann sum gives \eqref{eq:smallcurlsegment}. In
particular $H$ is locally Lipschitz.

\paragraph{The gradient curve.}
Apply the analytic \L{}ojasiewicz gradient
inequality \cite[Theorem~1, p.~3277]{feehan} to
the analytic function $g=w^2$. Its value and differential vanish at zero.
Thus $|\nabla g|\ge c g^\nu$ for some $1/2\le\nu<1$
in a neighbourhood of zero.

The negative gradient path from $x$
to $g=0$ has length at most
$g(x)^{1-\nu}/(c(1-\nu))$. Indeed, until it hits
zero, the derivative of $g^{1-\nu}$ along it
is at most $-c(1-\nu)|\nabla g|$. Start in a
ball small enough that the length bound keeps
the path inside both previous neighbourhoods.
If the path runs for infinite time, it has a limit
by that bound, and $g$ there must be zero by the
gradient inequality. Since $|\alpha|\le w$, polygonal
approximation on each finite interval in \eqref{eq:smallcurlsegment}
bounds the change of $H$ by $C\int w\,\dd\ell$ along the path. As $w$ decreases to zero,
\[
       |H(x)|\le C w(x)g(x)^{1-\nu}=C w(x)^{1+2(1-\nu)} .
\]
This gives \eqref{eq:smallcurlvalue} with $\theta=2(1-\nu)$.
\end{proof}

\section{Length with possibly large exit steps}
\label{sec:exitlength}

Use the notation of \sect{sec:localpassages}. Fix the common
discount $\beta>0$ small enough for the preceding estimates.
Recall from \eqref{eq:visitdiscount} that
$\varepsilon_i$ dominates the trace measurement $t_i=d(K^i)$,
with equality at a peak.

\begin{theorem}[Control on an arbitrary visit]\label{thm:exitlength}
At any conformal accumulation law $P$ there are a neighbourhood,
a cutoff, $C<\infty$ and $0<\theta\le1$ such that
\begin{equation}\label{eq:exitlength}
       \sum_{i=a}^b\varepsilon_i
            \le C(\varepsilon_a^\theta+\varepsilon_b^\theta)
\end{equation}
whenever every index in $[a,b]$ is after the cutoff and in the
neighbourhood. No condition is placed on the other accumulation laws.
\end{theorem}

\begin{proof}
Write $v_i=x_{i+1}-x_i$ and $q=K^{-\beta}<1$.
By Proposition~\ref{prop:passagedata} and Lemma~\ref{lem:visitpeak},
on approach to $P$ we have
\begin{equation}\label{eq:exitform}
  |v_i|\le C\varepsilon_i,\qquad
  t_{i\pm1}=t_i+o(\varepsilon_i),\qquad
  |v_i|\ge c\varepsilon_i\ \text{at peaks}.
\end{equation}
All little-oh estimates below can be made as small as needed
throughout a visit by shrinking the neighbourhood and taking a
tail. This also keeps all required fixed offsets in the larger
chart, even at an endpoint. Otherwise a sequence approaching
$P$ would have one fixed offset outside the chart, contradicting
\sect{sec:latticeblocking} since $S_tP=P$ for all $t>0$.

\paragraph{The middle interval.}
For every $a\le i\le b$ we have exactly
\begin{equation}\label{eq:visitends}
    \varepsilon_i=\max(t_i,q_i),\qquad
    q_i=\max(q^{i-a}\varepsilon_a,q^{b-i}\varepsilon_b).
\end{equation}
Indeed $q_i\le\varepsilon_i$ by \eqref{eq:visittrace}. The
baseline and all terms from outside the interval factor through
an endpoint. Boundedness of $t_j$ and geometric decay ensure
attainment of the maximum. Suppose a maximizing index $j$
in \eqref{eq:visitdiscount} lies in $[a,b]$. It is a peak,
since a larger value of $\varepsilon_j$ would increase the
maximum at $i$ by \eqref{eq:visittrace}. At a peak,
\begin{equation}\label{eq:visitmiddle}
            t_{j\pm1}=(1+o(1))t_j>q\,t_j
\end{equation}
by \eqref{eq:exitform}. Thus $j=i$, since otherwise its
neighbour towards $i$ gives a strictly larger term. This proves
\eqref{eq:visitends}.

Let $I=\{i\in[a,b]\cap\Z:\varepsilon_i>q_i\}$.
All are peaks. By \eqref{eq:visittrace} the strict inequality
against $q^{i-a}\varepsilon_a$ persists to the right and that
against $q^{b-i}\varepsilon_b$ persists to the left. Thus if
nonempty, $I=[u,v)\cap\Z$ with $a<u<v\le b$. In either case
\[
       \sum_{i\in[a,b]\setminus I}\varepsilon_i
          \le\sum_{i=a}^b q_i\le
          \frac{\varepsilon_a+\varepsilon_b}{1-q}.
\]
This suffices if $I$ is empty, including when there are no
moment coordinates.

\paragraph{Gain on the middle interval.}
Suppose $I\ne\varnothing$. By Theorem~\ref{thm:gridform},
$\alpha(0)=0$, $D\alpha(0)=0$ and, with $G=M(0)$ positive definite,
\[
        \alpha(x_i)=Gv_i+o(\varepsilon_i),\qquad
        w(x_i)=O(\varepsilon_i)
\]
in the notation of Lemma~\ref{lem:smallcurl}. Write $H_i=H(x_i)$.
On $[x_i,x_{i+1}]$ the Lipschitz bound gives $w=O(\varepsilon_i)$.
As $D\alpha$ tends to zero, $\alpha$ varies there by
$o(\varepsilon_i)$. The maximum radius tends to zero too.
Hence \eqref{eq:smallcurlsegment} gives on approach to $P$
\begin{equation}\label{eq:visitgain}
       H_{i+1}-H_i=v_i^{\mathsf T}Gv_i+o(\varepsilon_i^2).
\end{equation}
In particular this difference is at least $c\varepsilon_i^2$ on
$I$, by \eqref{eq:exitform}.

Put $h_i=\operatorname{sgn}(H_i)|H_i|^{\theta/(1+\theta)}$.
By \eqref{eq:smallcurlvalue}, $|h_i|\le C\varepsilon_i^\theta$.
Since $\varepsilon_{i+1}\le q^{-1}\varepsilon_i$, the inverse
function $h\mapsto h|h|^{1/\theta}$ has derivative bounded by
$C\varepsilon_i$ between $h_i$ and $h_{i+1}$, even across zero.
It follows that
\begin{equation}\label{eq:visitstep}
     h_{i+1}-h_i\ge c'\varepsilon_i\qquad (u\le i<v).
\end{equation}
Both $u-1$ and $v$ lie outside $I$, so
$\varepsilon_u\le q^{-1}q_{u-1}$ and $\varepsilon_v=q_v$.
Telescoping gives
\[
    c'\sum_{i\in I}\varepsilon_i
    \le h_v-h_u\le C\big(q_{u-1}^{\theta}+q_v^\theta\big)
                     \le 2C(\varepsilon_a^\theta+\varepsilon_b^\theta).
\]
Add the geometric sums, using $\theta\le1$ and boundedness of the
discounts. This proves \eqref{eq:exitlength}.
\end{proof}

%% file: 44-finite.tex
\chapter{From rational cubes to the spin field}\label{ch:finite}
\begin{chapterguide}
Plus pins select the coupling by Theorem~\ref{thm:plusshell}.
The sample has free boundary. Use \eqref{eq:patchpowers} to balance
boundary and temperature errors in \eqref{eq:pinpair}. One choice
of signs gives \eqref{eq:finitesample} at the same scale as $X_r$.
Then apply Theorem~\ref{thm:onelimit}.
\par\smallskip
\road{sec:boxmoments}{Coupling the signs of two models}\enspace\textcolor{ruleline}{/}\enspace
\road{sec:pinrule}{A cube calibrated by its central spin}.
\end{chapterguide}

\section{Coupling the signs of two models}
\label{sec:boxmoments}

\begin{lemma}\label{lem:signcoupling}
On a finite graph consider zero-field Ising laws with couplings
$J\ge J'\ge0$ and pairs $G,G'$. For any weights $w_x\ge0$ there
is one coupling of the spins $\sigma,\sigma'$ such that
\begin{equation}\label{eq:signcoupling}
 \E\left|\sum_x f_x(\sigma_x-\sigma'_x)\right|^2
   \le \sum_{x,y} w_x w_y\big(G(x,y)-G'(x,y)\big)
                \qquad (|f_x|\le w_x).
\end{equation}
There is equality for $f=w$.
\end{lemma}

\begin{proof}
Use the open bonds of \sect{sec:vector}. By the conditional
odds comparison there, couple the graphs so that each component
$C$ for $J$ is a union of components $D$ for $J'$. Give the
$D$ independent fair signs. In each $C$ independently pick one
$D\subseteq C$ with probability $w(D)/w(C)$, where $w(D)$
is the sum of its weights. If $w(C)=0$ pick any one. Give
all of $C$ the sign of the chosen $D$. The signs for the
larger components are again independent and fair given both graphs.

Given the graphs and the smaller signs, the conditional mean
of $\sum w_x\sigma_x$ is $\sum w_x\sigma'_x$. Subtract the
second moments to obtain equality. For the inequality, condition
instead on the graphs and the choices, and average over the
signs. Every entry of the second moment matrix of
$\sigma-\sigma'$ is nonnegative. For two unchosen components
$D,F$ in the same $C$ the entry is $1+\one_{D=F}$, from the
common chosen sign and the two subtracted signs. All other
entries vanish. This proves the bound for every $f$ at once.
\end{proof}

\section{A cube calibrated by its central spin}
\label{sec:pinrule}

Put $v=\tanh\beta$, $v_c=\tanh\beta_c$. In $Q_N$ let $p_N(v)$
be the central mean with the inner boundary layer fixed to plus.
Write $\mathbb P_N^-$ for the \emph{free} law with weights
\begin{equation}\label{eq:pinlow}
  \prod_{\{x,y\}\subset Q_N,\ x\sim y}(1+v_N^-\sigma_x\sigma_y),
       \qquad v_N^-=\max_{0\le j<N^2,\ j\in\Z}
          \frac j{N^2}\left(1-p_N(j/N^2)^2\right).
\end{equation}
Use the value of the maximum. Clearing denominators gives integer weights.

\begin{lemma}\label{lem:pinlow}
For $N\ge2$ we have $0<v_N^-<v_c$ and
\begin{equation}\label{eq:pintemp}
    v_c-v_N^-\le N^{-2}+v_c p_N(v_c)^2,\qquad
    t_N:=\beta_c-\operatorname{arctanh}v_N^-\le C A_N .
\end{equation}
\end{lemma}

\begin{proof}
For $\beta>\beta_c$ the plus pins dominate the infinite plus
mean by conditioning. Using the common critical point of
\sect{sec:prediction}, Duminil-Copin and Tassion
\cite[Theorem~2.1(1)]{dt} give $p_N(v)^2\ge 1-(\beta_c/\beta)^2$. Since
$\tanh\beta/\beta$ decreases, $v(1-p_N(v)^2)\le(\beta_c/\beta)^2\tanh\beta<v_c$.
At $v_c$ use $p_N(v_c)>0$ by a path to the boundary. Below it
use $v<v_c$. Every positive grid point gives a positive value
by finite energy.

Round $v_c$ down and use monotonicity of $p_N$ by Griffiths
with a plus ghost. This gives the first bound. For the second
use Lipschitz continuity of $\operatorname{arctanh}$ on $[0,v_c]$
and \eqref{eq:patchpowers} with Theorem~\ref{thm:plusshell},
\begin{equation}\label{eq:pinscales}
 c(R/s)^{p_-}\le A_s/A_R\le C(R/s)^{p_+},\quad
 G(x)\le C A_{1+|x|_\infty},\quad p_R(v_c)^2\le C A_R .
\end{equation}
Here $1\le s\le R$ and $1<p_-<p_+<3/2$, so $N^{-2}\le C A_N$.
\end{proof}

For integers $r\ge12$ take $N=r^2$ and $h_r(x)=(1+|x|^2/r)^{-r}$.
With $\sigma'\sim\mathbb P_N^-$ set
\begin{equation}\label{eq:pinfield}
   d_r^-=\left\lceil\left\|\sum_{z\in Q_N} h_r(z/r)\sigma'_z
                       \right\|_2\right\rceil,\qquad
   X_r^-=\frac1{d_r^-}\sum_{z\in Q_N}\sigma'_z\,\delta_{z/r}.
\end{equation}
The ceiling uses only comparisons of squares.

\begin{theorem}[Finite construction]\label{thm:pinfield}
The fields $X_r^-$ converge to $\Phi$ in law and in all joint
Schwartz moments.
\end{theorem}

\begin{proof}
Delete the bonds leaving $Q_m$, $m\le N$, at criticality.
The pair loss in $Q_{m/2}$ is at most $C A_m$ by \eqref{eq:box}.
In the free cube lower the coupling by $t_N$. Differentiation on
$ab$ inserts $\sigma_a\sigma_b$ in covariance with $\sigma_x\sigma_y$.
By \eqref{eq:wick} this costs at most $G(x-a)G(y-b)+G(x-b)G(y-a)$.
Summing by Cauchy--Schwarz gives $C\sum_{Q_{3m}}G^2\le C m^3 A_m^2$
by \eqref{eq:pinscales} on doubling shells and $2p_+<3$.
Restoring the rest of $Q_N$ increases pairs. Hence
\begin{equation}\label{eq:pinpair}
 0\le G(x-y)-\E_N^-\sigma'_x\sigma'_y
      \le C\big(A_m+t_N m^3 A_m^2\big)
                         \qquad (x,y\in Q_{m/2}).
\end{equation}
Take $m=Lr$ with $2\le L\le r$ integral. Write $p=p_-$.
By \eqref{eq:pinscales}, $A_m/A_r\le C L^{-p}$ and
$t_N r^3 A_r\le C r^{3-3p}$ since $N=r^2$. Thus the pair loss in
\eqref{eq:pinpair}, divided by $A_r$, costs at most
\[
           C\big(L^{-p}+L^{3-2p} r^{3-3p}\big).
\]
Balance the two terms by taking
\begin{equation}\label{eq:pinbalance}
    L=\lfloor r^\delta\rfloor,\qquad
    \delta=\frac{3(p-1)}{3-p}\in(0,1).
\end{equation}
For large $r$ this gives a loss at most $C A_r L^{-p}$
on $Q_{Lr/2}$.

Couple $\sigma'$ to critical spins by Lemma~\ref{lem:signcoupling}
with $w_z=w(z/r)$ on $Q_N$, zero elsewhere, where
$w(x)=(1+|x|^2)^{-3}$. Start on a larger free cube with the smaller
couplings zero on extra bonds. Take a limit of joint marginals on
$Q_N$ and extend the critical spins by conditioning, using uniqueness
from \sect{sec:prediction}. We claim that
\begin{equation}\label{eq:finitesample}
             \sup_{|f|\le w}\|X_r^-(f)-X_r(f)\|_2
                            \le C r^{-p\delta/2}.
\end{equation}

Write $\widetilde X_r$ for $X_r^-$ with denominator $s_r$.
By pair domination $\|\widetilde X_r(w)\|_2\le\|X_r(w)\|_2\le C$.
The critical tail beyond $Q_{Lr/2}$ costs $O(L^{-3})$ in these
units. Indeed each shell at $2^j r$ uses $O(2^{3j})$ translates
of $Q_r$, each of bounded second norm before weighting by
$O(2^{-6j})$.

In \eqref{eq:signcoupling} the pairs inside $Q_{Lr/2}$ cost
$C r^6 A_r L^{-p}\le C s_r^2 L^{-p}$ since $\sum w_z=O(r^3)$.
Bound the others by critical pairs. Cauchy--Schwarz with the tail
gives $C s_r^2 L^{-3}$. Including the omitted critical spins
outside $Q_N$ therefore gives
$\|\widetilde X_r(f)-X_r(f)\|_2\le C L^{-p/2}$ for $|f|\le w$.

Finally $0\le h_r-h\le (|x|^4/2r)h_r\le(C/r)w$ by
$\log(1+t)\ge t-t^2/2$ and $h_r\le h_{12}$. Thus
\[
  |d_r^-/s_r-1|\le s_r^{-1}
           +\|\widetilde X_r(h_r)-X_r(h)\|_2
                     \le C(L^{-p/2}+r^{-1})
\]
since $h\le Cw$ and diagonal pairs give $s_r\ge c r^{3/2}$.
As $p\delta/2<1$, this proves \eqref{eq:finitesample}.

Every Schwartz test is dominated by a multiple of $w$.
The critical pair bound and Wick domination give tightness and
uniform integrability as in Lemma~\ref{lem:contacts}.
Theorem~\ref{thm:onelimit} identifies the limit.
\end{proof}